\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Proof length and the choice of axioms},pdfauthor={Jesse Geneson},bookmarksopen,bookmarksopenlevel=1}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{corollary*}{Corollary}
\newcounter{question}
\newcommand{\question}[1]{\par\addvspace{10pt}\refstepcounter{question}\noindent\textbf{Problem \thequestion.}\label{#1}\enspace\ignorespaces}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Spec}{\mathcal U}
\newcommand{\N}{\mathbb N}
\newcommand{\num}[1]{\overline{#1}}
\newcommand{\kk}{k_0}
\title{Proof length and the choice of axioms}
\author{Jesse Geneson}
\date{}
\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
Given a formula of Peano arithmetic and $k$, can we decide whether the formula has a proof tree with at most $k$ inferences? Parikh gave an algorithm for addition and multiplication as ternary relations and asked about binary functions. For Kleene's postulates we show that the answer is no. Even given a tree with 42 inferences we cannot decide whether 41 suffice. Santos and Kahle asked about the usual axiom of universal instantiation. For their postulates with ordinary induction we cannot decide whether 592 inferences suffice even given a tree with 593.

Count one line per axiom or inference. For Kleene's postulates we have decidability through ten lines. Given a program and its input we can write down a 113-line proof sequence. It is shortest if the program runs forever. If the program halts, the minimum is 112 lines.

One new schema of tautologies can make the three-line problem undecidable without changing the theorems. With modus ponens and generalization, finitely many axiom schemata for Peano arithmetic can make any given $m\ge3$ the only undecidable line bound.

In a finite language take Kleene's predicate calculus with reflexivity and substitution of equals. Add finitely many individual axioms having a model. Every fixed line bound is decidable if and only if all functions have arity at most one. For ZF with its axiom schemata in the language of membership every fixed line bound is decidable. Adding a symbol for binary union changes this if ZF has a model. We have formalized our results in Lean.

\end{abstract}

\begingroup
\setlength{\abovedisplayskip}{7pt plus 2pt minus 4pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 4pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\section{Introduction}

In 1973 Parikh \cite[Theorem~1(a)]{P} gave an algorithm to decide, given a formula of Peano arithmetic and $k$, whether it has a proof tree with at most $k$ inferences. He used ternary relations for addition and multiplication. Parikh \cite[p.~36]{P} asked whether this result holds for binary functions.

For Kleene's postulates \cite[Section~19, pp.~81--83]{K}, listed in Appendix~\ref{seq:system}, the answer is no. Even given a proof tree with 42 inferences we cannot decide whether 41 suffice (Theorem~\ref{tree:main}). An algorithm as in Parikh's question would decide this from the conclusion alone.

Axioms cost zero \cite[p.~32]{P}. Parikh also mentions counting lines \cite[p.~29, note~1]{P}, one per axiom or inference. A sequence allows reuse of earlier lines. In a tree we count each copy. Intermediate formulas may have free variables. For relations Parikh's algorithm also works for lines in a tree. In Lemmas A and B of \cite{P} consider just trees with at most $k$ vertices.

Why specify the postulates? Parikh \cite[pp.~31--32]{P} allowed different axiom schemata. If $t+0=t$ is an axiom for every term $t$, then $0+0=0$ takes one line. Kleene fixes $a$ in $a+0=a$. For $0+0=0$ we need seven lines in a sequence and eight in a tree (Section~\ref{decision}).

Fix $k$. Can we decide whether a given sentence has a proof in at most $k$ lines? We call this problem \emph{bounded provability}. A solution would tell us whether we can shorten a given $(k+1)$-line proof of a sentence. The converse can fail even for Peano arithmetic (Section~\ref{bounds}).

For Kleene's postulates we can decide whether three lines suffice. Adding one schema of tautologies can make this undecidable without changing the rules or theorems (Theorem~\ref{three}).

\emph{Why can't we try all three-line proofs?} Put $U(x)=(x=x)\to((0=0)\to(x=x))$. For any closed term $t$, $U(t)$ has axiom form $A\to(B\to A)$. From $U(t)$ and the axiom $U(t)\to\exists x\,U(x)$, modus ponens gives $\exists x\,U(x)$. The first two lines can be arbitrarily long. Here $t=0$ works. How far must we search in general?

Write $L_k(\Pp)$ for the sentences provable in at most $k$ lines in a system $\Pp$. Suppose we can check proofs coded by binary strings and count lines. For fixed $k$, $L_k$ is decidable if and only if there is a total computable function $b$ on sentences such that each $F\in L_k$ has a proof with at most $k$ lines and at most $b(F)$ bits.

Given $b$, test all strings of at most $b(F)$ bits. Conversely, put $b(F)=0$ if $F\notin L_k$. Otherwise find a proof within $k$ lines and take its size in bits. For the uniform version with symbols see Santos and Kahle \cite[proof of Theorem~3.34 and Theorem~3.35]{SK}.

For Kleene's postulates no such $b$ exists for sequences at $k=112$. Even given a 113-line proof and told that 111 lines do not suffice, we cannot decide whether 112 do.

\begin{theorem}\label{seq:main}
Use Kleene's postulates for Peano arithmetic (Appendix~\ref{seq:system}). For each $k\ge112$ and each computably enumerable set $X$ of nonnegative integers, we can compute from $n$ a $(k+1)$-line proof sequence of a sentence $F_n$ whose shortest proof sequence has length
\[
                  \begin{cases}
                   k&\text{if }n\in X,\\
                   k+1&\text{if }n\notin X.
                  \end{cases}
\]
\end{theorem}

\begin{theorem}\label{tree:main}
For proof trees Theorem~\ref{seq:main} holds for $k\ge78$ lines or $k\ge41$ inferences.
\end{theorem}

\begin{theorem}\label{short}
For Kleene's postulates we can decide whether $k$ lines suffice to prove a given formula for each $k\le10$, in sequences and trees. For trees we have decidability through four inferences. Adding finitely many formulas as axioms preserves decidability through eight lines in sequences and trees.
\end{theorem}

Number the programs. Let $X$ be the indices of those that halt on 0. We can write down the longer proof without running program $n$. A test for shortening it would tell us whether $n$ halts on 0. This answers Parikh's question at 41 inferences. Each $F_n$ is logically valid. Six logical postulates suffice for the given sequence and a shortest one (Section~\ref{seq:construction}).

How small can $k$ be? Call the least $k$ with $L_k(\Pp)$ undecidable the \emph{undecidability threshold} $\kk(\Pp)$, taking $\kk=\infty$ if there is none. Theorems~\ref{seq:main}--\ref{short} give the bounds
\[
       11\le\kk^{\rm seq}\le112,\qquad 11\le\kk^{\rm tree}\le78
\]
for sequences and trees. Counting inferences in trees gives $5\le\kk\le41$. The same intervals apply given a proof of length $k+1$. We do not know the exact values or whether giving the proof changes them.

Although $L_k\subseteq L_{k+1}$, $L_k$ can be undecidable and $L_{k+1}$ decidable. For other postulates of Peano arithmetic, 112 can be the only undecidable line bound for both sequences and trees (Corollary~\ref{sets:spectrum}).

\subsection*{Other proof systems}\label{intro:systems}

Richardson \cite[Section~II]{R} obtained decidability for semantic tableaux counting quantifier steps, and Farmer \cite{F} for arithmetic with modified universal instantiation.

Buss \cite[Main Theorem~1]{B} proved undecidability for a fixed bound on distinct sequents. Baaz and Zach \cite[Section~3]{BZ} proved undecidability of saving one line with restricted cuts. For explicit bounds in Buss's calculus with arbitrary cuts see Theorem~\ref{buss:shortening}.

For each computably enumerable $X$, Yukami \cite[Remark~3]{Y} gives a computable sequence of sentences $A_n$ and a bound $m$. From his arithmetic axioms, $A_n$ has a sequent proof with every branch of length at most $m$ if and only if $n\in X$. His argument for Peano arithmetic needs a uniform bound on proofs of two families of equations \cite[p.~205]{Y}. Hrube\v s \cite[Theorem~3]{Hr} bounded the number of steps for multiplication of numerals in arithmetic with truncated subtraction and induction in the expanded language.

Santos and Kahle \cite[pp.~478 and 499]{SK} ask whether we can decide, given a formula of Peano arithmetic and $k$, whether $k$ inferences suffice with the usual axiom $\forall x\,A(x)\to A(t)$. Here $t$ replaces free occurrences of $x$ without capture. They use $\to,\neg,\forall$, modus ponens and generalization. They count inferences in a tree \cite[p.~481 and proof of Theorem~3.14]{SK}. A \emph{proof skeleton} records the axiom schema at each leaf and the rule at each internal vertex. For a sequence record also which earlier lines each inference uses.

Ordinary induction keeps the induction variable distinct from the free parameters. With just the conditions printed for the induction axiom PA1 \cite[p.~479]{SK}, 37 inferences suffice for every formula (pp.~\pageref{sk:indvar}--\pageref{sk:all}).

\begin{theorem}\label{sk:main}
Use the postulates of Santos and Kahle with ordinary induction (Appendix~\ref{sk:appendix}). For $k\le5$ we can decide whether a sentence has a proof tree with at most $k$ inferences (Theorem~\ref{sk:fivelow}). For each $k\ge592$ this is undecidable even given a tree with $k+1$ inferences. The skeletons of the given proof and of a $k$-inference proof in the yes case can be fixed in advance for each $k$. Even in predicate logic without equality one unary predicate, one constant and one binary function suffice for undecidability (Section~\ref{sk:factor}).
\end{theorem}
Thus no algorithm works for variable $k$ either. With or without the given tree the first undecidable bound lies between 6 and 592.

A tree with fewer inferences can have more lines. Our tree with 593 inferences has 595 lines. Our tree with 592 inferences in the yes case has 1133 lines (p.~\pageref{sk:lineexample}).

\subsection*{How much can we shorten a proof?}

Suppose a proof is either shortest or at least 1000 times as long as necessary. Can we decide which? Does it help to have a proof in a second system and know that the answers agree?

\begin{theorem}\label{sk:apart}
Fix positive integers $k<m\le1+(k/48)^2$. We are given two $m$-line proof trees of the same sentence, one in Kleene's system and one in that of Santos and Kahle with ordinary induction. Even if we know that one of the following holds we cannot decide which.

\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item In each system there is a proof tree with at most $k$ lines.
\item In neither system is there a proof sequence with fewer than $m$ lines.
\end{enumerate}
The result also holds if we count only inferences in the given trees and in part 2, still counting all lines in part 1.
\end{theorem}

Take $m=1000k$ with $k\ge2\,304\,000$. A test for either system alone would solve the problem by ignoring the other proof. Even an estimate of the shortest length within a factor of 30 would distinguish the cases since $30k<1000k/30$. The test need only halt under the promise.

For sequences, list the given trees and, in case 1, the short trees in proof order. Case 2 already excludes shorter sequences. We prove Theorems~\ref{sk:main} and~\ref{sk:apart} in Appendix~\ref{sk:appendix}. See Section~\ref{sk:factor} for the counts and \eqref{sk:range} for a wider range.

\subsection*{Changing the language or the axioms}

Do we need arithmetic? In the calculus with equality of Section~\ref{eq:system} a constant and a binary function suffice. Even given a 46-line proof we cannot decide whether 45 lines suffice. In a finite language with all functions of arity at most one, a single algorithm works for all bounds (Theorem~\ref{eq:main}).

Buss \cite[Section~3]{BS} asked whether a binary function forces undecidability for every schematic formulation of Peano arithmetic or first-order logic. Farmer obtained uniform decidability with modified instantiation \cite{F,SK}.

With modus ponens and generalization we can choose finitely many axiom schemata for Peano arithmetic so that each line bound is decidable. We can do this with or without one algorithm for all bounds (Corollary~\ref{sets:anyuniform}).

The first undecidable bound can be 3 given a sentence, 4 given any proof and 5 given a proof one line over the bound (Corollary~\ref{sets:twothresholds}). For sentences alone we classify the sets of undecidable bounds for any computably enumerable first-order theory in a finite language with equality (Corollary~\ref{sets:spectrum}). We use the same rules and primitive recursive axioms invariant under permutations fixing a finite set of variable names pointwise.

\subsection*{How can we rule out all shorter proofs?}

For Kleene's postulates there are only finitely many proof skeletons for each $k$. How do we fill in the formulas and terms? In $\forall x\,A(x)\to A(t)$ both $A(x)$ and $t$ can be unknown. Parikh \cite[Lemma~A]{P} reduced bounded provability to second-order unification. Goldfarb \cite[p.~229]{G} proved the latter undecidable and pointed out that Parikh's question remained open.

Orevkov \cite{Or} proved that even without equality it can be undecidable whether a formula has a proof with a given skeleton. Kraj\'i\v cek and Pudl\'ak \cite[Theorem~5.1]{KP} obtained undecidability for one fixed skeleton and sequents $A\Rightarrow A,P(S^n0)$. Yet we can always add $P(S^n0)$ on the right of $A\Rightarrow A$ by one weakening. Thus ruling out one skeleton does not rule out a short proof.

Given $X,n$ as in Theorem~\ref{seq:main}, take the six equations of Lemma~\ref{seq:lem:interpolation}. The first five always have a common solution and all six do just when $n\in X$. Solving all six saves one line. We use one universal premise six times in a sequence (Section~\ref{seq:construction}) and give six implications the same existential consequent in a tree (Section~\ref{tree:construction}). From \emph{any} proof within the line bound we recover a solution by Lemmas~\ref{seq:extract} and~\ref{tree:extract} (Appendices~\ref{seq:reverse} and~\ref{tree:reverse}). For the inference bound see Section~\ref{tree:inferences}.

How many symbols can saving one line cost? See Section~\ref{decision}. We prove Theorem~\ref{short} in Appendix~\ref{small}. For open problems see Section~\ref{questions} and for a guide see p.~\pageref{guide}. The Lean proofs are in~\cite{Lean}.

\section{Substitution instances of an equality}\label{equations}

From $\forall x\,A(x)$ we get $A(t)$ in two more lines by $\forall x\,A(x)\to A(t)$ and modus ponens, provided no variable in $t$ becomes bound in the substitution. When are six equalities instances of one equality?

Use $0$, successor $S$, addition and multiplication. We want $t_i=r_i$ from $M(x)=N(x)$ by putting $s_i$ for $x$, for $1\le i\le6$. We need $M(s_i)$ to be $t_i$ and $N(s_i)$ to be $r_i$ symbol by symbol. For instance, $S0+0$ and $S0$ are different terms.

We will choose two of the $r_i$ so that necessarily $N(x)=x$. Then $s_i=r_i$ for every $i$, so we need only find a \emph{context} $G$ such that $G(r_i)=t_i$ for every $i$. A context is a term with zero or more holes, and $G(r)$ is the result of putting $r$ in every hole. For example, if $G=\square+\square$, then $G(r)=r+r$.

When all twelve terms are given, try each way of replacing occurrences of $r_1$ in $t_1$ by holes and check the other five pairs. Now allow unknowns $z_1,\ldots,z_q$ in the $t_i$ and $r_i$. We use one assignment of terms throughout. We can take these terms and $G$ to have no variables by replacing all remaining variables by 0.

\begin{lemma}\label{seq:lem:interpolation}
Let $X$ be a computably enumerable set of nonnegative integers. Given $n$ we can construct six equations
\[
                         G(r_i)=t_i,\qquad 1\le i\le6,
\]
in one context $G$ and 22 unknown terms $z_1,\ldots,z_{22}$. The $r_i,t_i$ use only $0,S,+,\cdot$ and the unknowns. The equations have a solution if and only if $n\in X$. The first five equations have a common solution independent of $n$.

The $r_i$ have distinct positive values for every assignment of natural numbers to the unknowns. We can take $r_1=\alpha$ and $r_6=\beta$, where
\[
                    \alpha=S0+0,\qquad \beta=S^4(\alpha)+(S^80)\cdot\alpha.
\]
\end{lemma}

See p.~\pageref{seq:combine} for the proof of Lemma~\ref{seq:lem:interpolation}. Levy and Veanes \cite[Corollary~11]{LV} proved undecidability with one unary context. Here we need six equations in one context and 22 unknown terms, with a solution of the first five independent of $n$.

Why did we choose $\alpha$ and $\beta$?

\begin{lemma}\label{instances}
For the terms in Lemma~\ref{seq:lem:interpolation} the equations have a solution if and only if we can choose terms for the unknowns so that the six equalities $t_i=r_i$ are substitution instances of one equality.
\end{lemma}

\begin{proof}
Given a solution use the equality $G(x)=x$, where $x$ is new. Conversely, suppose the six equalities are instances of $M(x)=N(x)$. Since $N(x)$ has both $\alpha$ and $\beta$ as instances, either $N(x)=x$ or its outermost symbol is $+$. In the latter case the right summand must be $x$ since $0$ and $(S^80)\cdot\alpha$ have different outermost symbols. Thus $s_6=(S^80)\cdot\alpha$. The left summand of $N(x)$ must also contain $x$, since the left summands of $\alpha$ and $\beta$ differ. Then $S^4(\alpha)$ would contain a product.

Thus $N(x)=x$ and $s_i=r_i$. Replace $x$ in $M(x)$ by a hole at every occurrence to get $G$. We can put $0$ for any extra variables.
\end{proof}

How can we combine two contexts into one? Following Levy and Veanes \cite[Theorem~9]{LV}, suppose we want $C(\alpha)=U$, $C(\beta)=V$, $D(\alpha)=U'$ and $D(\gamma)=V'$. Here $\gamma$ is a third given term. With new unknowns $z,w$ ask for
\[
   G(\alpha)=U\cdot U',\qquad G(\beta)=V\cdot z,\qquad G(\gamma)=w\cdot V'.
\]
Given $C,D$ take $G=C\cdot D$, $z=D(\beta)$ and $w=C(\gamma)$. Conversely, since $\alpha$ is a sum, the outer product in $G(\alpha)$ belongs to $G$ itself. Its two factors give $C,D$. We have saved one equation at the cost of two unknowns.

\section{Proof sequences}\label{seq:construction}

We construct the sequences in Theorem~\ref{seq:main} using six of the postulates in Appendix~\ref{seq:system}, numbered as in Kleene \cite[p.~82]{K}. Axioms 1a and 3 are
\[
          A\to(B\to A),\qquad A\to(B\to A\land B).
\]
By modus ponens (rule 2) we \emph{detach} the minor premise $A$ from the major premise $A\to B$ to obtain $B$. Rule 9 gives $A\to\forall x\,B$ from $A\to B$ if $x$ is not free in $A$. Axioms 10 and 11 are
\[
           \forall x\,A(x)\to A(t),\qquad A(t)\to\exists x\,A(x).
\]
We require $t$ to be free for $x$ in $A(x)$, so no variable in $t$ becomes bound. The names of bound variables are part of the formula. In arbitrary proofs rule 12 also allows us to infer $\exists x\,A\to B$ from $A\to B$ if $x$ is not free in $B$.

We want an entry $P(t,r)$ that we can prove even when $t=r$ is false. Let $R$ be the closed instance $\forall w\,\neg(0=0)\to\neg(0=0)$ of 10. Put
\[
             V(t,r)=(t=r\to R),\qquad P(t,r)=\forall w\,V(t,r),
\]
where $w$ does not occur in the terms. The quantifier keeps $P$ from serving as a major premise. Once we have $R$, three more lines give $P(t,r)$. Use $R\to V(t,r)$ from 1a, apply 9 and detach $R$.

Suppose we already have $\forall x\,P(x+x,x)$. Then $P(0+0,0)$ costs just two more lines by 10 and 2. So does $P(S0+S0,S0)$, although $S0+S0=S0$ is false. In general, take $x\ne w$ fresh for $G$. From $\forall x\,P(G(x),x)$ we get $P(G(r),r)$ in two more lines for any $r$ without $w$.

Fix $X,n$ as in Theorem~\ref{seq:main}. Choose a solution of the equations in Lemma~\ref{seq:lem:interpolation} if one exists. As in Section~\ref{equations} we may take it to contain no variables. Substitute its terms for the unknowns. We keep the same notation after substitution. Start with
\[
 \begin{array}{rll}
 (1)& R&10\\
 (2)& R\to V(G(x),x)&1\mathrm a\\
 (3)& R\to P(G(x),x)&9\\
 (4)& R\to\forall x\,P(G(x),x)&9\\
 (5)& \forall x\,P(G(x),x)&2.
 \end{array}
\]
We obtain all six $P_i=P(t_i,r_i)$ in $5+2\cdot6=17$ lines. Using the fixed solution of the first five equations we get $P_1,\ldots,P_5$ in 15 lines. Since we already have $R$, three more lines give $P_6$ for the same choice of terms. Thus 18 lines always suffice, and 17 suffice if $n\in X$.

How can we force a short proof to give all six entries for one choice of terms? We conjoin the entries and quantify the unknowns. A proof can bypass a conjunct. From axiom 3, $A\to(T\to A\land T)$, rule 12 gives $\exists y\, A\to(T\to A\land T)$ for a fresh $y$. We could use $\exists y\, A$ where we expected $A$. Repeating an entry gives us another chance to recover it without costing us a second proof of it.

Fix $k\ge112$ and write $k=68+2q+\epsilon$, where $q\ge22$ and $\epsilon$ is 0 or 1. Add unused unknowns to give $q$ in all. To write the sentence we leave the unknowns $z_1,\ldots,z_q$ in the $P_i$, taking them to be distinct variables different from $x,w$.

In the second row of the table $j$ stands for $P_j$. We use the following list $T_0,\ldots,T_{13}$.
\[
\begin{array}{r|rrrrrrrrrrrrrr}
i&0&1&2&3&4&5&6&7&8&9&10&11&12&13\\
T_i&2&3&1&4&5&2&3&6&4&5&2&3&1&6
\end{array}
\]
We repeat $P_1,P_6$ at the end since $r_1$ and $r_6$ have the fixed values 1 and 13. See the example on p.~\pageref{seq:fourbreaks} for the role of the order.

Put $W_0=T_0$ and define
\[
 A_i=W_{i-1},\qquad C_i=A_i\land T_i,\qquad W_i=\forall w\,C_i\qquad(1\le i\le13).
\]
For even $k$ we omit the last universal quantifier. Thus we take
\[
 F_n=\exists z_1\cdots\exists z_q\,B_n,\qquad
 B_n=\begin{cases} C_{13}&\epsilon=0,\\ W_{13}&\epsilon=1.\end{cases}
\]
We have $p=13$ conjunctions, $b=12+\epsilon$ universal quantifiers on conjunctions and $d=q$ existential quantifiers.

Substitute the closed terms from a solution and start with the 17 lines. From $A_i$ and $T_i$ we obtain $W_i$ in four more lines,
\[
\begin{array}{ll}
 A_i\to(T_i\to C_i)&3\\
 T_i\to C_i&2\\
 T_i\to W_i&9\\
 W_i&2.
\end{array}
\]
For even $k$ we detach $T_{13}$ after the second line in the last group, saving one line. Introduce each existential quantifier by 11 and 2, starting with $z_q$ and ending with $z_1$. The whole proof takes
\[
              17+3p+b+2q=68+2q+\epsilon=k.
\]
Starting with 18 lines gives a computable proof of length $k+1$ for every $n$. For $q=22$ and $\epsilon=0$ the conjunctions and their universal quantifiers cost $12\cdot4+3=51$ lines. Introducing the 22 existential quantifiers takes another 44 lines. Thus for the same $F_n$ we get
\[
\begin{array}{rcll}
18+51+44&=&113&\text{for every }n,\\
17+51+44&=&112&\text{if }n\in X.
\end{array}
\]
Can we recover a solution from \emph{any} proof sequence of $F_n$ with at most $k$ lines?

\begin{lemma}\label{seq:extract}
Every proof sequence of $F_n$ with at most $k$ lines has $k$ lines. Fix any justification for each line. For one choice of terms for the unknowns the sequence obtains all six $P(t_i,r_i)$ by detachment using 10 and the same universal premise.
\end{lemma}

In Appendix~\ref{seq:reverse} we give two counts. For $k=112$ the conjunctions, quantifiers and their uses account for 94 lines. We need one more for the last conjunction and one for an axiom ending in a negated equality. Of the 16 lines left we first account for at least 15 without insisting that the six entries use the same terms for the unknowns. Failure to recover the entries with a single choice would cost at least two more. Counting the same 16 lines again with this choice forces the common universal premise.

\begin{proof}[Proof of Theorem~\ref{seq:main}]
Suppose $k$ lines suffice for $F_n$. Lemma~\ref{seq:extract} gives a shortest proof of $k$ lines. Substitution leaves connectives and binder names unchanged. Thus the common premise is of the form $\forall y\,\forall w\,((M=N)\to R')$. If $y=w$, substituting for $y$ would leave the scope of the outer quantifier unchanged, whereas the right sides $\alpha$ and $\beta$ differ. Hence all six equalities are instances of $M=N$ by substitution for $y$. By Lemmas~\ref{seq:lem:interpolation} and~\ref{instances}, $n\in X$. Starting with 17 lines gives the converse, and starting with 18 gives the required proof for every $n$.
\end{proof}

\section{Proof trees}\label{tree:construction}

Unfolding the sequence of Section~\ref{seq:construction} into a tree repeats the proof of the universal premise for each entry. Instead we use axiom 6 (Appendix~\ref{seq:system}). Two detachments give $A\lor D\to B$ from $A\to B$ and $D\to B$. Thus we can combine six cases with conclusion $B$ and prove just once that $B$ implies our conclusion.

Fix $k\ge78$. Take the $m=6$ equations of Lemma~\ref{seq:lem:interpolation} and write $k=L+5m+2+2q$, where $L=2$ for even $k$ and $L=3$ for odd $k$. For $k=78,79$ we have $q=22$. For larger $k$ add unused unknowns to give $q$ in all.

For trees we redefine $P$ and $F_n$. Put
\[
             J=L+5m,\qquad A=(a+0=a),\qquad C=\forall^{J-1}\forall a\,A,
\]
where $A$ is postulate 18. All the quantifiers indicated by exponents are vacuous. Put
\[
\begin{aligned}
 P(t,r)&=\exists^L((t=r)\land C),\qquad D_1=P(t_1,r_1),\\
 E_i&=P(t_i,r_i)\lor D_{i-1} &&(2\le i\le m),\\
 D_i&=\exists E_i &&(2\le i<m).
\end{aligned}
\]
Each $\exists$ in the display stands for $\exists w$, with exponents indicating repetitions. We use $w$ also for the vacuous universal quantifiers, with $a,w,z_1,\ldots,z_q$ distinct. Put
\[
                F_n=\exists z_1\cdots\exists z_q(E_m\to C).
\]

Each case implies $C$ since $C$ is a conjunct inside vacuous quantifiers. Thus $F_n$ is logically valid even if $A$ is false.

We can always prove $F_n$ in $k+1$ lines. Substitute 0 for every unknown in $E_m$ and call the resulting sentence $D$. We have
\[
           A,\qquad A\to(D\to A),\qquad D\to A
\]
by 18, 1a and detachment. Apply 9 a total of $J$ times, starting with $a$, to obtain $D\to C$. Introduce the $q$ witnesses by 11 and detachment. This takes $3+J+2q=k+1$ lines.

To save one line we use the six equations. Each of the six cases $P(t_i,r_i)$ implies $C$ by axiom 4b, $U\land C\to C$, and $L$ applications of 12. Proving the six implications separately would cost $6(L+1)$ lines even before we combine the cases. A solution of the equations lets us use just one projection.

Take a solution with context $G$ and no variables. Substitute throughout $E_m$, keeping the notation for the resulting formulas. With a fresh variable $x$ put
\[
                        B=\exists x\,P(G(x),x).
\]
Substituting $r_i$ for $x$ in $P(G(x),x)$ gives $P(t_i,r_i)$ since $G(r_i)=t_i$. Thus $P(t_i,r_i)\to B$ is an instance of 11. Start with $D_1\to B$. For $2\le i\le m$ use 6 and two detachments to get $E_i\to B$ from $P(t_i,r_i)\to B$ and $D_{i-1}\to B$. Apply 12 to get $D_i\to B$ unless $i=m$.

Now use the projection
\[
                         ((G(x)=x)\land C)\to C.
\]
Applying 12 successively $L+1$ times gives $B\to C$. By 1a and detachment we get $E_m\to(B\to C)$. We can now detach twice from axiom 1b of Appendix~\ref{seq:system} with minor premises
\[
                   E_m\to B,\qquad E_m\to(B\to C).
\]
This gives $E_m\to C$. Introduce the $q$ witnesses by 11 and detachment.

For $E_m\to B$ we used $m$ instances of 11, three lines for each disjunction and $m-2$ applications of 12. For $B\to C$ we used $L+2$ lines. Combining them takes five lines, one each for 1a and 1b and three detachments. The total is
\[
                m+3(m-1)+(m-2)+(L+2)+5+2q=k.
\]

For example, at $q=22$ and $L=2$ we have $J=32$. With all witnesses 0 we get $D\to C$ in $3+32=35$ lines. With witnesses from a solution we get the corresponding instance of $E_m\to C$ in $25+4+5=34$ lines. Adding 44 lines for the witnesses gives 79 lines in the first proof and 78 in the second.

\begin{lemma}\label{tree:extract}
Every proof tree of $F_n$ with at most $k$ lines has exactly $k$ lines. For a single choice of terms for the unknowns the tree contains six instances of 11
\[
                         P(t_i,r_i)\to B
\]
with the same existential formula $B$ for all six.
\end{lemma}

In Appendix~\ref{tree:reverse} we change the evaluation of formulas to show that the $q$ outer existential quantifiers require at least $q$ instances of 11. In a tree of at most $k$ lines the proof of the implication inside them needs $2m+2$ leaves and at least $L+m-1$ unary inferences. Since $2(q+2m+2)-1+L+m-1=k$, we must have equality. This forces all six cases to use the same $B$.

\begin{proof}[Proof of Theorem~\ref{tree:main} counting all lines]
Suppose $k$ lines suffice. Write $B=\exists x\,U(x)$ in Lemma~\ref{tree:extract}. Since $\alpha$ and $\beta$ differ, none of the $L$ quantifiers above the conjunction in $U(x)$ binds $x$. The equality on the left of the conjunction gives all six equalities $t_i=r_i$ by substitution for $x$. Thus $n\in X$ by Lemmas~\ref{seq:lem:interpolation} and~\ref{instances}. By Lemma~\ref{tree:extract} the tree has exactly $k$ lines. The proof by cases gives the converse, and the proof starting with postulate 18 always gives $k+1$ lines.
\end{proof}

\emph{Counting inferences.} Let $k\ge41$ and take $L=1$, $J=19$ and $q=k-19$. For $E_6\to B$ we use ten detachments and four applications of 12. Two more applications of 12 give $B\to C$. With one detachment from 1a, two from 1b and $q$ for the witnesses we get $14+2+3+q=k$ inferences. Starting with postulate~18 takes $1+J+q=k+1$. We finish the proof of Theorem~\ref{tree:main} in Section~\ref{tree:inferences}. Seven logical postulates suffice for the bound of 41 (Corollary~\ref{fragments}).

\section{The length of a shortest proof}\label{decision}

For Kleene's postulates we can decide whether ten lines suffice (Theorem~\ref{short}). How short can a proof of an equation be? Take $0+0=0$. Postulate 18 is $a+0=a$, and we cannot simply replace $a$ by 0. More generally let $t$ be any closed term and put
\[
       A=(a+0=a),\qquad F=(t+0=t),\qquad E=(\forall a\,A)\to F.
\]
Then $E$ is an instance of 10. We have the seven-line proof
\[
 A,\quad E,\quad A\to(E\to A),\quad E\to A,\quad
 E\to\forall a\,A,\quad\forall a\,A,\quad F.
\]
The axiom $E$ is the minor premise in the next to last detachment and the major premise in the last one. Unfolding this proof into a tree gives eight lines since $E$ occurs twice. Corollary~\ref{closed} gives the lower bounds of seven and eight lines for every closed equation. Our tree also uses the fewest possible inferences, three detachments and one application of 9. With at most three inferences a tree has at most seven lines.

How can we search for a short proof when we do not know which terms to substitute? In Appendix~\ref{small} we first find terms when the positions for substitution are given. To find the positions in trees we follow the major premises backwards from the conclusion (Section~\ref{tree:decision}). For sequences we follow bound occurrences of variables forwards from the axioms (Section~\ref{seq:nine}). This gives the ten-line tests of Theorem~\ref{short}. Four inferences need at most nine lines. The tree test can also restrict the inference count.

What changes when we add a finite list of axioms? Discard unused lines. Suppose we have $a$ axiom lines, $b$ detachments and $u$ unary inferences. Let $r$ count uses of lines as premises after their first use. We have $2b+u=a+b+u-1+r$ since we use every line but the last. Thus the proof has $2a-1+u+r$ lines.

Call the original axioms old. Eight lines allow at most four axiom lines. If all are old we have the original problem. Section~\ref{kleene:two} allows any line bound with at most two old axiom leaves in a tree or two distinct old axioms in a sequence. This leaves three old axiom lines and one new one. Since $u+r\le1$, we have a seven-line tree, an eight-line tree with one unary step or an eight-line sequence using one premise twice (Sections~\ref{kleene:sevenmore}--\ref{kleene:addseq}).

\subsection*{Proofs of exactly $k$ lines}
\pdfbookmark[2]{Exactly k lines}{growth-layers}\label{growth:layers}

For $k\ge112$ the sentences with a proof sequence of exactly $k$ lines form a complete computably enumerable set under computable many-one reductions. We can enumerate the proofs. In Theorem~\ref{seq:main}, $F_n$ has a proof of exactly $k$ lines if and only if $n\in X$. For trees Theorem~\ref{tree:main} gives completeness for $k\ge78$ lines or $k\ge41$ inferences.

What if we ask for shortest length $k$? For sequences with $k\ge113$, neither $L_k\setminus L_{k-1}$ nor its complement is computably enumerable. Indeed take $X$ computably enumerable and undecidable. Theorem~\ref{seq:main} at $k$ reduces $X$ to this difference and at $k-1$ reduces the complement of $X$ to it. The same argument works for trees with $k\ge79$ lines or $k\ge42$ inferences.

Given two programs and an input we can supply a proof of length $k+1$ whose conclusion has shortest proof length $k-1$ if the second halts, $k$ if only the first halts and $k+1$ if neither halts (Theorem~\ref{min:layer}). This works for $k\ge290$ lines in a sequence, $k\ge118$ lines in a tree or $k\ge63$ inferences in a tree.

\subsection*{How many lines can we save?}

Fix a list of $d\ge1$ programs. Let $s(n)$ count how many halt on input $n$. Can we compute from $n$ a proof of length $m$ whose conclusion has shortest proof length $m-s(n)$? For instance, with three programs we can give a 436-line proof sequence. If exactly two halt, the shortest length is 434. If none halts, our proof is shortest.

For Kleene's postulates we can take $m=145d+1$ lines in a sequence, $5\lfloor7d/2\rfloor+d+372$ lines in a tree or $22d+200$ inferences in a tree (Theorem~\ref{min:exact}).

Suppose an algorithm gives an $m$-line sequence on input $n$. Let $r(n)$ be $m$ minus the fewest lines in a sequence proving the same sentence. For each $j\ge0$, $\{n:r(n)>j\}$ is computably enumerable. Search for a sequence proving that sentence in fewer than $m-j$ lines. For $r\colon\N\to\{0,\ldots,d\}$ and $m\ge145d+1$ this is the only restriction. Apply Theorem~\ref{min:exact} at $k=m-d$ to these sets for $0\le j<d$. Exactly $r(n)$ indices $j$ satisfy $r(n)>j$.

How close can we come with just $d$ lines? For $d\ge4$ we can compute from $n$ two $d$-line trees of the same sentence, one for Kleene and one for Santos and Kahle with ordinary induction. In each system the most we can save in a tree lies between $s(n)-O(\sqrt{s(n)})$ and $s(n)$ (Theorem~\ref{min:both}).

For Kleene take two proof trees of the same sentence, one with the fewest lines and one with the fewest inferences. Can we decide whether some tree attains both minima? We cannot, even if each given tree misses the other minimum by just one (p.~\pageref{run:minpair}).

\subsection*{Estimating the length of a shortest proof}

Given a proof of length $m$, how well can we estimate the shortest length $\ell$? In either system of Theorem~\ref{sk:apart} count lines in sequences, lines in trees or inferences in trees. Use the same count for both lengths. For $m\ge2305$ take $k=\lceil48\sqrt{m-1}\rceil<m$ in that theorem. The factor $a\ge1$ may depend on $m$. An estimate $u\in[\ell/a,a\ell]$ is at most $ak$ in case 1 and at least $m/a$ in case 2. If $ak<m/a$, then $u^2<km$ in case 1 and $u^2>km$ in case 2. This rules out a factor of $o(m^{1/4})$ for both sequences and trees. If we require a proof of length at most $a\ell$, then $ak<m$ suffices to distinguish the cases, ruling out $o(\sqrt m)$. For many propositional proof systems Alekhnovich, Buss, Moran and Pitassi \cite{ABMP} proved that approximating minimum proof length is NP-hard.

The estimate $m/2$ has absolute error at most $m/2$ since $0\le\ell\le m$. A guarantee of $|u-\ell|<(m-k)/2$ would give $2u<m+k$ in case 1 and $2u>m+k$ in case 2, contradicting Theorem~\ref{sk:apart}. Thus we can reduce the guaranteed error by at most $k/2=O(\sqrt m)$. Both comparisons are strict, so it suffices to compute $u$ to arbitrary precision.

\subsection*{How many symbols can one line cost?}
\pdfbookmark[2]{How many symbols can one line cost?}{growth-cost}

In the three-line example in the introduction we could always take $t=0$. For Kleene's postulates, given a proof in $k+1$ lines, can we bound the number of symbols we need in a proof with one line less? We now count symbols without charging for variable indices.

We number the programs. They take inputs in $\N=\{0,1,\ldots\}$ and return natural numbers if they halt. We code pairs by natural numbers. Count one symbol per term node, equality, connective or quantifier. Discard unused lines. Every line but the last is a premise, so $k$ inferences need at most $2k+1$ lines. If each axiom line has at most $d$ symbols, each line has at most $d+k$ since rule 2 takes a subformula and rules 9 and 12 add one quantifier. For a finite search fix the names in postulates 14--21 and the conclusion. One permutation puts the rest among the first $(2k+1)(d+k)$ available names.

\begin{theorem}\label{growth:cost}
Fix $k\ge112$. Given a program and its input we can compute a sentence $F$ and a $(k+1)$-line proof sequence of $F$. If the program never halts this proof is shortest. If it returns $d\in\N$, the shortest length is $k$ and every $k$-line proof of $F$ uses an axiom with more than $d$ symbols.

Given a program computing $g:\N\to\N$ we can compute $N_0$ and, for each $N\ge N_0$, a sentence $F$ and a $(k+1)$-line proof of $F$ with at most $N$ symbols in all. The shortest length is $k$ and every $k$-line proof of $F$ uses an axiom with more than $g(N)$ symbols.

Both assertions hold for trees for $k\ge78$, or $k\ge41$ if we count only inferences. We count symbols on every line, including the axioms.
\end{theorem}

\begin{proof}
Let $X$ consist of the pairs $(i,n)$ for which program $i$ halts on input $(i,n)$. Use Theorem~\ref{seq:main} or~\ref{tree:main} for $X$ and write $F_{i,n}$ for the conclusions.

Fix a program $e$ which on input $(i,n)$ reads $n$ as a pair $(p,x)$ and runs program $p$ on $x$. If $p$ returns $d$, search for a proof of $F_{i,n}$ of length at most $k$ with at most $d$ symbols on each axiom line. Halt if the search fails and run forever if it succeeds.

Given $n=(p,x)$, supply the proof for $(e,n)$ without running $e$. If $p$ runs forever on $x$, then $e$ runs forever on $(e,n)$ and the shortest length is $k+1$. If $p$ halts, the search starts. Success would give $(e,n)\in X$, so $e$ would halt on $(e,n)$. But success makes it run forever. Thus the search fails, $e$ halts and the shortest length is $k$.

Let $b(i,x)$ count the symbols in the proof we supply for program $i$ on input $x$. We can compute $B(m)=m+\max_{i,x\le m} b(i,x)$ without running any of these programs. Thus $B$ is strictly increasing. Take a program $q$ which on input $m$ returns $\max_{j\le B(m+1)}g(j)$. Put $N_0=B(q)$. For $N\ge N_0$ take $m$ with $B(m)\le N<B(m+1)$. Since $q\le m$, the proof for program $q$ on input $m$ uses at most $N$ symbols and the output is at least $g(N)$.
\end{proof}

Where do we need so many symbols? The \emph{binary depth} of a node in a term is the number of occurrences of $+$ and $\cdot$ strictly above it on the path to the root. The \emph{binary height} of the term is the largest depth of a leaf. Thus $S^n0$ has binary height 0 for every $n$.

In postulates 10 and 11 call $t$ the witness for the substitution in $A(x)$. For vacuous substitutions take $t=0$. If the program in Theorem~\ref{growth:cost} returns $d$, we can modify the construction to require all of the following in every proof of length $k$.
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item Two witnesses have different positive binary heights.
\item Some witness of positive binary height replaces a free occurrence of $x$ at binary depth greater than $d$ in a term of $A(x)$.
\item Some witness has binary height greater than $d$.
\end{itemize}
When $p$ returns $d$, try also the three searches of Lemma~\ref{seq:nine-search} with the same length bound $k$ and with $d+1$ in place of $d$. Let $e$ halt just when all four searches fail. As before, success in any search is impossible. If any of the three assertions failed, the corresponding search would succeed.

\section{First-order logic with equality}\label{eq:system}

Which function symbols are needed for undecidability? In Presburger arithmetic with a relation for the graph of addition one algorithm works for all bounds. With a function symbol for addition even the 45-line problem is undecidable (p.~\pageref{eq:presburger}).

We first consider pure logic with equality. Substitution of equals lets us replace selected occurrences of one term by another. We can now use six separate contexts in place of the single context in Section~\ref{equations}.

Fix a finite language with equality. Use postulates 1--12 of Kleene \cite[Section~19]{K} with the side conditions in Appendix~\ref{seq:system}. The names of bound variables are part of the syntax. For equality take $t=t$ and
\[
                     (A(s)\land s=t)\to A(t),
\]
as in \cite[Definition~6.2]{St}. Here $A(u)$ is obtained by substituting $u$ for the free occurrences of a specified variable in $A$. We allow parameters and require both substitutions to be free.

For example, take a binary function $f$ and let $A(x)$ be $f(x,s)=x$, where $x$ does not occur in $s$ or $t$. From $f(s,s)=s$ and $s=t$ we can get $f(t,s)=t$ in this way. The choice of $A$ tells us which two of the three occurrences of $s$ to replace.

\begin{theorem}\label{eq:main}
Add any finite list of individual nonlogical axioms, possibly empty. A model must satisfy each formula under every assignment. For both sequences and trees the following hold.
\begin{enumerate}
\item If every function symbol has arity at most one, then $\kk=\infty$. In fact one algorithm works for all $k$.
\item If some function symbol has arity at least two, then $\kk\ge5$. If the list has a model, $L_k$ is undecidable for every $k\ge47$, or every $k\ge45$ if there is a constant. This holds even if we are given a proof in $k+1$ lines using only the logical axioms.
\end{enumerate}
\end{theorem}

An individual axiom is one formula, possibly open. Predicate arities are unrestricted. For schemata see Appendix~\ref{eq:examples}.

Decidability in the first case is due to Farmer \cite{FT,F}, following Parikh's result for one unary function. See Kraj\'i\v cek \cite[Theorems~9 and~10]{Kr}. Each term is a word in the unary functions followed by a variable or constant. Since substituting $V(y)$ for $x$ in $U(x)$ gives $UV(y)$, we can use word equations \cite{Mak}. We prove part 1 in Section~\ref{eq:unary} and part 2 after Lemma~\ref{eq:count}.

Write $L\xrightarrow{s,t}R$ if we can get $R$ from $L$ by replacing zero or more occurrences of $s$ by $t$ simultaneously. For example, $f(s,s)\xrightarrow{s,t}f(s,t)$. In a system of replacements all four terms may contain unknowns. We choose one term for each unknown throughout the system. These terms may contain variables. Buss \cite[Section~2]{B} proved undecidability for a related problem of partial substitution in which $s$ is a variable and $L$ is an unknown term.

\begin{lemma}\label{eq:six}
Suppose some function symbol has arity at least two. Given a computably enumerable set $X$, there is a computable sequence of systems of six replacements in 13 unknown terms such that system $n$ has a solution if and only if $n\in X$. If there is a constant, 12 unknowns suffice. We can always solve the last five replacements with $R_1=s_1$, where the first is $L_1\xrightarrow{s_1,t_1}R_1$.
\end{lemma}

We prove Lemma~\ref{eq:six} in Section~\ref{eq:replacements}. We have $L\xrightarrow{s,t}R$ if and only if $L=G(s)$ and $R=G(t)$ for some context $G$. The holes of $G$ are the positions selected for replacement. Using six separate contexts saves the ten unknowns used to combine them on pp.~\pageref{seq:combine}--\pageref{seq:unknowncount}.

In the language of Lemma~\ref{eq:six} take distinct positive integers $h_1,\ldots,h_m$ and put
\[
                    M_j(u)=\neg^{h_j}(u=u).
\]
The $M_j$ are distinct even if we erase the terms, and the truth of $M_j(u)$ is independent of $u$. For replacements $L_j\xrightarrow{s_j,t_j}R_j$ in unknowns $z_1,\ldots,z_q$ write
\[
\begin{aligned}
 E_j&=(M_j(L_j)\land s_j=t_j)\to M_j(R_j),\\
 F&=\exists z_1\cdots\exists z_q\,(E_1\land\cdots\land E_m).
\end{aligned}
\]
Associate the conjunctions to the right. We use only systems in which the terms contain no variables besides the unknowns.

\begin{lemma}\label{eq:count}
For $m,q\ge1$ put $k=2q+4m-3$. With no nonlogical axioms, the following are equivalent for both sequences and trees.
\begin{enumerate}
\item The replacements have a solution.
\item $F$ has a proof with at most $k$ lines.
\item $\forall w\,F$ has a proof with at most $k+1$ lines, where $w$ is new.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix the terms for the unknowns. If the $j$th replacement is possible, put a new variable at the selected positions in both copies of $L_j$ in $M_j(L_j)$. Substituting $s_j$ and $t_j$ gives $M_j(L_j)$ and $M_j(R_j)$, respectively. Thus $E_j$ is an equality axiom. Conversely if $E_j$ is an equality axiom, the substitution taking the first copy of $L_j$ to the first copy of $R_j$ tells us which occurrences of $s_j$ to replace.

Rename variables in a solution to avoid $z_1,\ldots,z_q,w$. Start with $m$ equality axioms. Each conjunction joining them takes one instance of 3 and two detachments. Each existential quantifier takes one instance of 11 and one detachment. The number of lines in the tree is
\[
                          m+3(m-1)+2q=k.
\]
The last major premise is $C\to F$ with $w$ not free in $C$. Apply 9 to get $C\to\forall w\,F$ and detach~$C$.

How do we force the $E_j$ to be axioms? Take a proof of $F$ in at most $k$ lines or of $\forall w\,F$ in at most $k+1$. Discard unused lines and let $a$ count the remaining axiom lines.

Mark the $m$ implications $E_j$, the $m-1$ conjunctions joining them and the $q$ existential quantifiers with their scopes. We distinguish their shapes by keeping just the logical symbols, replacing every atom by the same letter and omitting variable names.

Fix one mark. In any nonempty structure with equality, evaluate formulas as usual except that every formula of this shape is false under every assignment. Both $F$ and $\forall w\,F$ become false since the only signs above the marked occurrence are conjunctions and quantifiers. Free substitution preserves shape, so it still has the same effect as changing the assignment. A true implication is unmarked, so modus ponens preserves validity. Neither quantifier rule has a marked conclusion. Rule 9 introduces an unmarked universal quantifier, and rule 12 introduces an existential quantifier only in the antecedent. In 12 making this new antecedent false makes the implication true.

Some axiom must therefore fail. Call the logical signs written in the schema itself \emph{displayed}. For example, 3 displays two implications and a conjunction. Evaluate the formula parameters by the new convention and first use ordinary operations at the displayed signs. This gives a valid formula, even for substitution of equals. Indeed if $s=t$ is true, both substitutions in $A$ amount to assigning the same element to the variable. Changing negative occurrences to false preserves validity. Thus a mark must occur at a positive displayed sign, where we start with positive sign and reverse it at each negation and on entering an antecedent.

Call the result of deleting all outer antecedents the \emph{tail} of a formula. Among the schemata of this section (see also Appendix~\ref{seq:system}), only 3 and 11 display a positive conjunction or existential quantifier, respectively, each at the tail. Every positive implication displayed in the schemata is reached by following consequents. Thus for the mark $E_j$ the tail of the axiom has the shape of $M_j$. All these tails have different shapes, so $a\ge q+2m-1$.

With $d$ detachments and $u$ unary inferences, $2d+u\ge a+d+u-1$ since every nonfinal line is used. Thus $d\ge a-1$, giving at least $2a-1\ge k$ lines. One more axiom would require at least $k+2$ lines. Each axiom line therefore accounts for one mark and none has a universal tail. Detachment preserves the tail of its major premise and 12 preserves that of its premise. Hence $\forall w\,F$ requires 9. In either case $d=a-1$ with no lines to spare. Thus each nonfinal line is used just once. Tracing $\forall w\,F$ back through major premises we must reach the conclusion of 9. Its consequent is universal, so we reach 9 after just one detachment. Omit 9 and detach from its premise to get $F$.

Now trace $F$ back through the major premises. For the outer existential quantifier the only axiom with the required tail is the corresponding 11. One detachment gives the quantified formula from an instance of its scope. Repeating this $q$ times gives one simultaneous substitution, since a witness cannot contain a variable still bound over an insertion position. For each of the $m-1$ conjunctions the only axiom with the required tail is the corresponding 3. Its two detachments require proofs of both conjuncts. This accounts for all $q+2(m-1)$ detachments. The resulting $E_j$ must themselves be axioms. Each is an equality axiom or a first projection. In the latter case $L_j=R_j$ and no replacements are needed.
\end{proof}

For example, take just a constant $c$ and a binary function $f$ with equality. Can we obtain $f(f(z,z),z)$ from $z$ by changing some occurrences of $c$ to $f(c,c)$? If the term chosen for $z$ has $l$ leaves we need $3l$ leaves and can get at most $2l$. Thus for $m=q=1$ the corresponding sentence $F$ is logically valid but has no three-line proof. With $f(z,z)$ in place of $f(f(z,z),z)$ we have a three-line proof using $z=c$.

\begin{proof}[Proof of Theorem~\ref{eq:main}, second part]
For pure logic apply Lemma~\ref{eq:six} to an undecidable computably enumerable set. With $m=6$ Lemma~\ref{eq:count} gives $k=2q+21$, i.e., 45 or 47 according as $q=12$ or 13. Each unused unknown adds two lines and the final universal quantifier adds one.

Theorem~\ref{uniformtheories} below gives the same upper bounds for any finite list having a model. Lemma~\ref{eq:four} and Corollary~\ref{eq:transfer} give the lower bound for every finite list. For the assertion about a given proof see pp.~\pageref{eq:supplied}--\pageref{eq:suppliedproof}.
\end{proof}

\subsection{Adding axioms}

When can we still use the sentences for the six replacements of Lemma~\ref{eq:six}? If the added axioms have a model, it suffices to exclude six shapes. For $h\ge1$ consider the shape
\[
                (\neg^h A\land B)\to\neg^h C,                 \tag{*}\label{sixshapes}
\]
where $A,B,C$ are atoms, possibly different.

\begin{theorem}\label{uniformtheories}
Fix a finite language with equality and a function symbol of arity at least two. Let $k\ge47$, or $k\ge45$ if there is a constant. Fix six consecutive positive integers $h_1,\ldots,h_6$. For each computably enumerable set $X$ we can construct a computable sequence of logically valid sentences $F_n$ with the following property.

Add any set of nonlogical axioms having a model, provided none of their subformulas has shape \eqref{sixshapes} for any of the six $h_j$. Then $F_n$ has a proof with at most $k$ lines if and only if $n\in X$. The same sentences work for all these sets of axioms and for both sequences and trees.
\end{theorem}

\begin{proof}
Take the systems of Lemma~\ref{eq:six} for $X$ and use the given $h_j$ in Lemma~\ref{eq:count}. Adjust the length to $k$ as in the proof of Theorem~\ref{eq:main}. The two occurrences of $M_j$ in $E_j$ always have the same truth value, so the sentences are logically valid even for $n\notin X$. Start the modified evaluation in a model of the added axioms. Each mark contains some $E_j$ of shape \eqref{sixshapes}. Thus the added axioms stay true and each mark still requires a separate logical axiom.
\end{proof}

For a finite list having a model take the $h_j$ larger than the number of logical symbols in any axiom on the list. Free term substitution leaves the shapes unchanged and universal closure adds only universal quantifiers. Thus for the upper bound we may include all these instances and closures. Any satisfiable set of axioms in negation normal form also works.

In particular, for Robinson arithmetic the problem is undecidable at 45 lines and at 22 inferences (Appendix~\ref{eq:examples}). On p.~\pageref{eq:twobounds} we compare this with Theorem~6.2 of Santos and Kahle \cite{SV}.

In the language of Theorem~\ref{uniformtheories} take a structure with decidable theory. With all true sentences as axioms we have $\kk=\infty$, since a sentence is provable just when it is true and then one line suffices. Keeping just the true sentences without $\to$ gives $\kk\le47$, or $\kk\le45$ with a constant. The models are the same since we can replace $A\to B$ by $\neg A\lor B$. Even a one-element structure gives an example.

In Section~\ref{eq:extra} we obtain $5\le\kk\le47$ for a primitive recursive axiomatization of any satisfiable computably axiomatizable theory in this language.

\subsection{Can we prescribe the last undecidable bound?}

From a fixed proof of a contradiction we can prove any sentence in a bounded number of lines. Thus only finitely many bounds can be undecidable. We can choose the last one by putting the right number of vacuous quantifiers in a single axiom.

\begin{corollary}\label{eq:finiteinterval}
Use the postulates of Section~\ref{eq:system} with equality, one constant and one binary function. Given $N\ge45$, put $P=\forall x\,(x=x)$ and add the axiom
\[
                 \neg B_{N-10},\qquad B_d=P\to\underbrace{\forall x\cdots\forall x}_{d}(P\to P).
\]
For both sequences and trees, $L_k$ is undecidable for $45\le k\le N$ and contains every sentence for $k>N$. Without the constant the same holds with 47 in place of 45.
\end{corollary}

For example, with 35 vacuous quantifiers we get $B_{35}$ in 36 lines by 1a and 35 uses of 9. The added axiom $\neg B_{35}$ and nine more lines give any sentence. For undecidability at 45 lines in this example see the proof of Corollary~\ref{eq:finiteinterval} starting on p.~\pageref{eq:erase}.

With a constant we can add one sentence to make 45 the last undecidable bound for lines and any number from 22 to 39 the last for inferences. With 45 fixed these are the only possibilities even for a finite list of axioms if every sentence must be provable at the next bound in each count (Theorem~\ref{eq:sharpends}).

\subsection{Introducing a function symbol}

Presburger arithmetic with a ternary relation $R$ for the graph of addition has one algorithm for all bounds (Appendix~\ref{eq:examples}). Keep the axioms and introduce $+$ by
\[
                       \forall x\,\forall y\, R(x,y,x+y).
\]
Every model has a unique expansion. It is now undecidable whether 45 lines suffice (p.~\pageref{eq:presburger}). For ZF in the language of membership we have $\kk=\infty$. Introducing a symbol for binary union gives $5\le\kk\le47$ if ZF has a model (Corollaries~\ref{eq:zf} and~\ref{eq:union}).

What if we give no definition? Adjoin a binary function symbol $f$, keeping exactly the old nonlogical axioms. For any set of such axioms having a model, by Theorem~\ref{projection} we have $\kk\le47$, even if the old axioms contain subformulas of shape~\eqref{sixshapes} for every $h$. Yet each formula in the old language has exactly the same possible proof lengths as before. In a proof of such a formula replace each $f(s,t)$ by $s$ from the inside out. This commutes with substitution and can only remove free variables. We can even add the open axiom $f(x,y)=x$ with $x,y$ distinct. It becomes $x=x$, and every old model now has a unique expansion.

\section{Sets of undecidable bounds}\label{bounds}

In Section~\ref{eq:system} we changed the language. What if we keep both the language and the set of theorems fixed? For Kleene's postulates, adding finitely many individual theorems as axioms preserves decidability through eight lines (Theorem~\ref{short}). With a single new axiom schema we can make it undecidable whether three lines suffice.

Why three? With Kleene's rules and decidable axioms test the goal as an axiom and undo 9 or 12 to test for a two-line proof. In three lines we may have to find an $A$ such that $A$ and $A\to B$ are axioms.

For axiom schemata we allow term and formula variables and free substitution of a term for a specified variable in a formula, as in Parikh \cite[Section~2]{P}. We require a decidable axiom test and invariance under variable permutations fixing a finite set pointwise.

\begin{theorem}\label{three}
Adding one schema of propositional tautologies to Kleene's postulates can give $\kk=3$ for both sequences and trees.
\end{theorem}

Put $p=(0=0)$ and $D_n=\neg\neg(S^n0=0\to S^n0=0)$. For the schema used to prove Theorem~\ref{three} (pp.~\pageref{sets:tautology}--\pageref{sets:newaxiom}), every three-line proof of $D_n$ has a new axiom $(U\to(p\to U'))\to D_n$ as major premise. Here $U$ and $U'$ are instances of two schemata of conjunctions. The minor $U\to(p\to U')$ must be an instance of 1a. Thus three lines suffice exactly when the schema gives such an axiom with $U=U'$, an undecidable condition on $n$.

\subsection*{Does it help to be given a proof?}

For Kleene we supplied a proof one line longer than the bound. Can bounded provability be undecidable even if we can decide whether a given proof is shortest?

Fix a computably enumerable first-order theory $T$ in a finite language with equality. A \emph{presentation} of $T$ must give exactly its theorems, including those with free variables. We now use just modus ponens and generalization from $F$ to $\forall x\,F$. We may change even the logical axioms. Require the axiom set to be primitive recursive and invariant under permutations fixing a finite set of variable names pointwise.

We can give every theorem a three-line proof by Craig's trick as in Buss \cite[Section~3]{BS}. Put $H_s=\neg^s\exists v_0\,(v_0=v_0)$ and $G_s=\neg\neg(H_s\to H_s)$. Renumber the variables, free and bound, of $F$ other than $v_0$ as $v_1,v_2,\ldots$ in order of first occurrence to get $F'$. Theorems of $T$ are closed under permutations of variables. Since this renaming extends to a permutation, $F'$ is a theorem if and only if $F$ is.

Take all $G_s$ as axioms and also $G_s\to F$ if a fixed program recognizing theorems accepts $F'$ within $s$ steps. These are all theorems of $T$. Reading $s$ from $G_s$ gives a primitive recursive test. For a theorem $F$ let $s$ be the number of steps to accept $F'$. The three lines are $G_s$, $G_s\to F$ and $F$. Thus $L_3$ is the set of provable sentences. Even if this set is undecidable, we can find the shortest length for any given theorem by testing one and two lines. For each $m\ge3$ we can give $T$ a presentation in which every theorem has an $m$-line proof and all smaller bounds are decidable (Theorem~\ref{sets:ceiling}).

How much can giving a proof change the first undecidable bound? Fix sequences or trees. Let $a_0,a_1,a_2$ be the first undecidable bounds in the three cases below, with $\infty$ as before.
\[
\begin{array}{cl}
 a_0=k_0 & \text{Given a sentence, do $k$ lines suffice?}\\
 a_1 & \text{Given any proof of the sentence, do $k$ lines suffice?}\\
 a_2 & \text{Given a proof with $k+1$ lines, do $k$ lines suffice?}
\end{array}
\]
We can check one and two lines by inspection. The extra information can only help, so $3\le a_0\le a_1\le a_2\le\infty$. If $T$ is decidable, reject nontheorems and find a proof of any theorem by enumeration. Thus $a_0=a_1$ in this case. All triples allowed by these restrictions occur, including $(3,4,5)$\phantomsection\label{bounds:example345} for Peano arithmetic. The same presentation works for sequences and trees (Corollary~\ref{sets:twothresholds}).

For example, take $a_0=a_1=3$ and $a_2=\infty$. Given a proof, we cannot decide whether three lines suffice. Yet we can do this for proofs of at most $j$ lines for each fixed $j>3$. For each $4\le i\le j$ take a test for shortening an $i$-line proof to at most $i-1$ lines. While the length exceeds three, test whether we can shorten the proof. If so, find a shorter proof by enumeration. Otherwise three lines do not suffice. If the tests were uniform in $j$, we could use the length of the given proof for $j$.

Theorem~\ref{sets:promise} treats all pairs of bounds, with at most $j$ lines in the given proof. What if we specify its exact length? For trees it can be undecidable whether three lines suffice given a proof of exactly four lines, but decidable given one of exactly five (Theorem~\ref{sets:exact}).

\subsection*{The effect of adding axioms}

Adding a theorem as an axiom can shorten proofs \cite[p.~29]{P}. Suppose the sentence $B$ has a two-line proof in $\Pp$. Write $\Pp+B$ for the system with $B$ added as an axiom. In a sequence we can prove $B$ once and reuse it. In a tree each use may cost another line. Thus
\[
       L^{\rm seq}_k(\Pp)\subseteq L^{\rm seq}_k(\Pp+B)\subseteq L^{\rm seq}_{k+1}(\Pp).
\]
Even when both $L_k(\Pp)$ and $L_{k+1}(\Pp)$ are decidable, $L_k(\Pp+B)$ can be undecidable. Can $k$ then be the only undecidable bound? In one presentation of $T$ with $\kk=\infty$ we can choose $B$ to make any $k\ge5$ the only undecidable bound for both sequences and trees (Theorem~\ref{sets:select}).

Which sequence and tree thresholds can one presentation have? We can choose them independently in $\{4,5,\ldots\}\cup\{\infty\}$. If either is 3 so is the other.

Take $u,v\in\{3,4,\ldots\}\cup\{\infty\}$. Can we make both thresholds $u$ and change both to $v$ by adding a sentence with a two-line proof? Yes, exactly when $u\le v$ or $v\ge5$. For Peano arithmetic the sentence $\forall v_0(0=0)$ suffices (Corollary~\ref{sets:firstchange}).

The next theorem covers all sublists of $n$ additions. Take $n=0$ for pairs of thresholds and $n=1$ for adding a sentence. Without the permutation condition both can drop from $\infty$ to 4 (Corollary~\ref{sets:names}).

\begin{theorem}\label{thresholds}
Fix a computably enumerable first-order theory $T$ in a finite language with equality. Use modus ponens, generalization and primitive recursive axiom sets invariant under permutations fixing a finite set of variable names pointwise. In a presentation $\Pp$ of $T$ take sentences $B_i$ with two-line proofs, $i\in I=\{0,\ldots,n-1\}$.

For $D\subseteq I$ adjoin $B_i$ for $i\in D$ to get $\Pp_D$. Write $a(D),b(D)$ for its thresholds for sequences and trees. As $\Pp$ and the $B_i$ vary we get exactly the pairs $a,b:2^I\to\N\cup\{\infty\}$ satisfying the following conditions.
\begin{enumerate}
\item $a(D)=3$ if and only if $b(D)=3$.
\item For $f=a,b$ and each $E$ with $f(E)=k<\infty$ there is an $S\subseteq E$ such that
\[
        2|S|+3\le k,\qquad f(D)\le k\quad(S\subseteq D\subseteq E).
\]
For $f=a$ we require also that if $2|S|+3=k$ then $b(D)\le k$ throughout the same interval.
\end{enumerate}
We can fix the same distinct $B_i$ of pure equality for every $T$. For Peano arithmetic finitely many axiom schemata and $B_i$ in the language of arithmetic suffice.
\end{theorem}

\begin{proof}
A detachment in three lines needs two axioms. Otherwise the premises would be $A$ and $\forall x\,A$, neither an implication with the other as antecedent. Thus sequences and trees agree through three lines, proving (1).

Suppose $f(E)=k<\infty$. By Lemma~\ref{sets:oneunknown} we can test for a proof of at most $k$ lines using the added axioms and at most one other axiom, however often it occurs. Apply Theorem~\ref{eq:sublist} with $q=1$. It gives $2|S|+3\le k$ and undecidability at $k$ for every $D$ between $S$ and $E$. At equality for sequences it gives undecidability for trees too. Thus (2) holds.

Conversely, for each $D$ prescribe the finite bounds at or above $a(D)$ for sequences and $b(D)$ for trees as the undecidable bounds. An infinite threshold gives the empty set. These sets are decidable and by (1) they agree at three. By Theorems~\ref{sets:intervals} and~\ref{sets:anylanguage} it suffices to check the following for each $k$. For each convention the family of sublists giving undecidability must be a union of intervals
\[
             [S,E]=\{D:S\subseteq D\subseteq E\},\qquad 2|S|+3\le k.
\]
At equality each interval used for sequences must work for trees too.

For either $f$, take any $E$ with $f(E)\le k$ and use $S$ from (2) at $f(E)$. Throughout $[S,E]$ we have $f(D)\le f(E)\le k$. If $2|S|+3=k$, then $k=f(E)$ and the extra condition for sequences applies. These intervals cover exactly the required sublists.
\end{proof}

For one addition with a common threshold $u$ before and $v<\infty$ after, take $E=I$ in (2). Then $S=\varnothing$ works for $u\le v$ and $S=I$ for $v\ge5$. These are the only possibilities.

For example, suppose both thresholds are infinite for every proper sublist of two additions. We can take $a(I)=8$ and $b(I)=7$ by using $S=I$ in (2). Can we interchange 7 and 8? We must still take $S=I$, so $a(I)=7=2|I|+3$ forces $b(I)\le7$.

For $k\ge5$ take $n=\lfloor(k-3)/2\rfloor$ and $a(I)=b(I)=k$ with both thresholds infinite on proper sublists. Thus we may need all $n$ additions to keep $L_k$ undecidable.

For Kleene's postulates, if adding a finite list makes $L_k$ undecidable, some sublist of at most $\lfloor(k-5)/2\rfloor$ axioms still does. In Theorem~\ref{eq:sublist} take $q=2$, counting distinct old axioms in sequences and old leaves in trees (Lemmas~\ref{kleene:tree-two} and~\ref{kleene:two-old}).

\subsection*{Prescribing all the undecidable bounds}

Which sets $\Spec(\Pp)=\{k:L_k(\Pp)\text{ is undecidable}\}$ can occur?

With modus ponens, generalization and decidable axioms, $\Spec$ is a $\Pi^0_3$ set. That is, for some computable~$R$
\[
             k\notin\Spec\quad\Longleftrightarrow\quad
             \exists p\,\forall q\,\exists r\,R(k,p,q,r).
\]
Enumerate $L_k$ uniformly in $k$. Then $L_k$ is decidable if and only if some program $p$ enumerates its complement among sentences. Let $q$ run through all pairs $(F,s)$ of a sentence and a stage. Let $R$ say that $r\ge s$ and by stage $r$ exactly one enumeration has listed $F$. If both ever list $F$, take $s$ after both appearances.

Call two $\Pi^0_3$ subsets of $\{3,4,\ldots\}$ which agree at three an \emph{admissible pair}.

\begin{corollary}\label{sets:spectrum}
Fix any computably enumerable first-order theory in a finite language with equality. Use modus ponens and generalization and allow primitive recursive axiom sets invariant under permutations fixing a finite set of variable names pointwise. Then the possible pairs $(\Spec^{\rm seq},\Spec^{\rm tree})$ are exactly the admissible pairs. For Peano arithmetic finitely many axiom schemata suffice.
\end{corollary}

\begin{proof}
One and two lines are decidable by inspection. The proof of Theorem~\ref{thresholds} gives agreement at three, and the enumeration argument gives the $\Pi^0_3$ condition. Apply Theorems~\ref{sets:intervals} and~\ref{sets:anylanguage} with no additions. The only interval is $[\varnothing,\varnothing]$. It is available at every $k\ge3$, and the extra condition for sequences applies only at three.
\end{proof}

For example, we can present Peano arithmetic so that exactly the even bounds starting at four are undecidable for sequences and exactly the odd bounds starting at five for trees. We can also make any $m\ge3$ the only undecidable bound for both.

Can one test work for all $k$ if each $L_k$ is decidable? Both answers are possible for every $T$ above, even with finitely many schemata for Peano arithmetic (Corollary~\ref{sets:anyuniform}).

Theorem~\ref{thresholds} restricts the effect of adding a sentence with a two-line proof. For a whole schema there is no such restriction (Section~\ref{sets:identproof}).

\begin{theorem}\label{sets:identity}
Let $(S,U)$ and $(S',U')$ be admissible pairs. With modus ponens and generalization there is a presentation of Peano arithmetic with finitely many axiom schemata and $(\Spec^{\rm seq},\Spec^{\rm tree})=(S,U)$ in which adding the schema $F\to F$ gives $(S',U')$. Each instance already has a proof with at most three lines. We can get the same change by adding the schema $\forall v_0(F\to F)$ to a presentation in which each instance has a two-line proof. With primitive recursive axiom sets this holds for every theory in Theorem~\ref{sets:anylanguage}.
\end{theorem}

\clearpage
\section{Open problems}\label{questions}

\question{open:least}What are $\kk^{\rm seq}$ and $\kk^{\rm tree}$ for Kleene's postulates? Which is smaller, or are they equal? What is the first undecidable inference bound in trees?

Theorems~\ref{seq:main}--\ref{short} give the intervals $[11,112]$, $[11,78]$ and $[5,41]$. Each tree gives an equally long sequence. Either line threshold can be larger in other presentations of Peano arithmetic (Corollary~\ref{sets:spectrum}).

\question{open:above}For Kleene's postulates use $L_k$ and $k_0$ for any of the three counts. Is $L_k$ undecidable for all $k\ge k_0$? Is it undecidable whether we can shorten a proof of length $k_0+1$?

Theorems~\ref{seq:main} and~\ref{tree:main} give undecidability for $k$ at or above the upper bounds. In Theorem~\ref{sets:ceiling} with $m=3$ and $T$ undecidable, $L_3$ is undecidable but every four-line proof can be shortened.

\question{open:layer}For Kleene's postulates is $L_k\setminus L_{k-1}$ complete among differences of computably enumerable sets under computable many-one reductions for every $k\ge113$ lines in a sequence, $k\ge79$ lines in a tree or $k\ge42$ inferences in a tree?

These are the sentences whose shortest proof has length $k$. Theorem~\ref{min:layer} proves completeness for $k\ge290$, $k\ge118$ and $k\ge63$, respectively.

Fix $d\ge1$. For any list of $d$ programs we want to compute from $n$ a proof of length $m$. If exactly $s$ halt on input $n$, a shortest proof of the same sentence must have length $m-s$. For each of the three counts find the least such $m$. Theorem~\ref{min:exact} gives upper bounds.

\question{open:equality}Take pure logic with equality, one constant and one binary function, using the postulates in Section~\ref{eq:system}. Are the thresholds the same as for Presburger arithmetic in $0,S,+$ (Appendix~\ref{eq:examples})?

Both have $5\le k_0\le45$ for sequences and trees. For the role of induction in the lower bound see Corollary~\ref{eq:indlower} and Lemma~\ref{eq:schemas}.

\question{open:replace}With a constant and a binary function, for which pairs $(m,q)$ is the problem of $m$ replacements in $q$ unknowns undecidable? How small can $q+2m$ be?

The line count in Lemma~\ref{eq:count} is $2(q+2m)-3$. Lemma~\ref{eq:six} gives undecidability for $(6,12)$ and Lemma~\ref{eq:one} gives decidability for $(1,1)$ and for $(m,1)$ with the same pair $(s,t)$ throughout.

\question{open:add}Can adding finitely many theorems as axioms raise or lower $\kk^{\rm seq}$ or $\kk^{\rm tree}$ for Kleene's postulates? Which sets of undecidable bounds can we get by adding finitely many schemata of theorems?

For a finite list of individual theorems we still have decidability through eight lines by Theorem~\ref{short}. With one schema of propositional tautologies we can already get $\kk=3$ by Theorem~\ref{three}.

\question{open:finite}In the language with equality, one constant and one binary function, which finite sets of undecidable bounds can we get by adding one inconsistent sentence to the postulates of Section~\ref{eq:system}? Must the set be an interval?

Corollary~\ref{eq:finiteinterval} gives every $N\ge45$ as the last undecidable bound, with every bound from 45 to $N$ undecidable. What is the least possible last undecidable bound? Can there be a gap below 45? Which pairs of last bounds for lines and inferences are possible if we drop the requirement in Theorem~\ref{eq:sharpends} that every sentence be provable at the next bound?

\question{open:sk}For Santos and Kahle with ordinary induction find the first undecidable inference bound in trees, with and without a given proof one inference longer. Both are between 6 and 592 (Theorems~\ref{sk:main} and~\ref{sk:fivelow}). Are they equal?

Is there a $K$ such that Theorem~\ref{sk:apart} holds with $m=k^3$ for every $k\ge K$?

\endgroup

\clearpage
\pdfbookmark[1]{Guide to the results}{guide}
\section*{Guide to the results}\label{guide}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{2pt}
\newcommand{\topic}[1]{\par\addvspace{7pt}{\normalsize\bfseries #1}\par\nobreak}
\newcommand{\result}[2]{\hyperref[#2]{#1~\ref*{#2} (p.~\pageref*{#2})}}

\topic{Can we decide whether a given sentence has a proof of length at most $k$?}

Count lines unless the row specifies inferences. The equality rows cover sequences and trees.

\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccr@{}}
 & Decidable & Undecidable & Theorems\\ \hline
Kleene, sequences & $k\le10$ & $k\ge112$ & \ref{seq:main}, \ref{short}\\
Kleene, trees & $k\le10$ & $k\ge78$ & \ref{tree:main}, \ref{short}\\
Kleene, trees counting only inferences & $k\le4$ & $k\ge41$ & \ref{tree:main}, \ref{short}\\[3pt]
Santos and Kahle, trees counting only inferences & $k\le5$ & $k\ge592$ & \ref{sk:main}, \ref{sk:fivelow}\\[3pt]
Equality, at most unary functions & all $k$ & none & \ref{eq:main}\\
Equality, higher arity and a constant & $k\le4$ & $k\ge45$ & \ref{eq:main}\\
Equality, higher arity and no constant & $k\le4$ & $k\ge47$ & \ref{eq:main}
\end{tabular*}
\end{center}

See \result{Appendix}{seq:system} for Kleene and \result{Appendix}{sk:appendix} for Santos and Kahle with ordinary induction. For logic with equality use \result{Section}{eq:system} with a finite language and a finite list of individual axioms having a model. Higher arity means some function has arity at least two.

In each undecidable range even a proof of length $k+1$ does not suffice to decide the question. In the last two rows this also holds for tree inferences, starting at 22 with a constant and 23 without (pp.~\pageref{eq:supplied}--\pageref{eq:suppliedproof}). For inconsistent axioms see \result{Corollary}{eq:finiteinterval} and \result{Theorem}{eq:sharpends}.

\emph{How much can we save?} For Kleene see \result{Theorem}{min:exact} for one step per program that halts and \result{Theorem}{min:layer} for shortest lengths $k-1,k,k+1$. Can one tree minimize both lines and inferences? See p.~\pageref{run:minpair}.

\emph{Does a second proof help?} We have two equally long trees of the same sentence, one in each arithmetic system. We know that both are shortest or both can be shortened by a factor of 1000. By \result{Theorem}{sk:apart} we cannot decide which. How many lines can we save in both systems? See \result{Theorem}{min:both}.

\emph{How many symbols can one fewer line cost?} See \result{Theorem}{growth:cost} and \result{Theorem}{min:cost}.

\emph{Shortening a proof in Buss's calculus.} Count each sequent once or each time it occurs (\result{Theorem}{buss:shortening}).

\topic{Where do the bounds come from?}

Appendix~\ref{seq:sec:bound} encodes tilings by six replacements in 12 unknowns (pp.~\pageref{tiles:unknowns}--\pageref{tiles:total}). Without a constant we use 13 unknowns (\result{Section}{eq:replacements}). \result{Lemma}{eq:count} counts the proof lines.

For Kleene we combine contexts to get 22 unknowns (pp.~\pageref{seq:combine}--\pageref{seq:unknowncount}, \result{Lemma}{seq:lem:interpolation}). Sections~\ref{seq:construction}--\ref{tree:construction} give short proofs. Appendices~\ref{seq:reverse}--\ref{tree:reverse} rule out shorter ones. For the postulates needed see \result{Corollary}{fragments}.

\emph{How do we decide whether ten lines suffice for Kleene?} See Appendix~\ref{small}, especially \result{Lemma}{seq:nine-search}.

\emph{Which added axioms can we discard?} See \result{Theorem}{eq:sublist} and \result{Section}{kleene:two}.

\topic{What changes if we keep the theorems fixed?}

Use modus ponens and generalization with axiom sets as in Section~\ref{bounds}.

\emph{Does giving a proof help?} See \result{Corollary}{sets:twothresholds}. For proofs of at most $j$ lines see \result{Theorem}{sets:promise}. For trees of exactly $j$ lines see \result{Theorem}{sets:exact}.

\emph{Which bounds can be undecidable?} See \result{Corollary}{sets:spectrum}. Can one test work for all bounds? See \result{Corollary}{sets:anyuniform}.

\emph{What if we add theorems as axioms?} For one sentence in arithmetic see \result{Theorem}{sets:jointchange}. For each sublist of two-line theorems see \result{Theorem}{thresholds} for the first undecidable bound and Theorems~\ref{sets:intervals} and~\ref{sets:anylanguage} for the whole set of undecidable bounds. For the schema $F\to F$ see \result{Theorem}{sets:identity}.

\topic{Which problems are open?}

See Problems~\ref{open:least}--\ref{open:sk} on p.~\pageref{open:least}. In Problem~\ref{open:layer} we want to save one step for each program that halts on the given input and no more. How short a proof can we give? For the appendices see p.~\pageref{app:contents}.
\endgroup

\clearpage
\appendix
\setcounter{secnumdepth}{2}
\numberwithin{theorem}{section}
\numberwithin{equation}{section}

\pdfbookmark[1]{Contents of the appendices}{appcontents}
\section*{Contents of the appendices}\label{app:contents}
\begingroup
\setlength{\parskip}{0pt}
\setlength{\parindent}{0pt}
\fontsize{10pt}{11.6pt}\selectfont
\newcommand{\appgroup}[1]{{\normalsize\bfseries #1\par}\smallskip}
\newcommand{\appentry}[2]{\par\addvspace{3pt}\hyperref[#1]{\makebox[1.6em][l]{\textbf{\ref*{#1}}}\textbf{#2}\dotfill\pageref*{#1}}\par}
\newcommand{\appdetail}[2]{\par\hspace*{1.6em}\hyperref[#1]{#2\dotfill\pageref*{#1}}\par}
\newcommand{\appnumbered}[2]{\par\hyperref[#1]{\makebox[2.7em][l]{\ref*{#1}}#2\dotfill\pageref*{#1}}\par}
\begin{minipage}[t]{.48\linewidth}
\appgroup{Kleene's postulates}
\appentry{seq:system}{Axioms and rules}
\appentry{seq:sec:bound}{Six equations}
\appdetail{tiles:unknowns}{Counting the unknowns}
\appdetail{tiles:five}{Leaving out one replacement}
\appdetail{seq:combine}{Combining the contexts}
\appentry{seq:reverse}{Proof sequences, $k\ge112$}
\appnumbered{seq:count}{Conjunctions and quantifiers}
\appnumbered{seq:recover}{Recovering the entries}
\appnumbered{seq:projection}{Projecting a new entry}
\appnumbered{seq:finish}{The common universal premise}
\appnumbered{seq:missing}{The missing left conjunct}
\appentry{tree:reverse}{Proof trees, $k\ge78$}
\appnumbered{tree:count}{Disjunctions and quantifiers}
\appnumbered{tree:cheap}{Proofs of small cost}
\appnumbered{tree:path}{The path of invalid formulas}
\appnumbered{tree:minors}{Proofs of the minor premises}
\appnumbered{tree:finalspine}{The last detachments}
\appnumbered{tree:more}{Three or more detachments}
\appnumbered{tree:recover}{Recovering the equations}
\appnumbered{tree:inferences}{Counting only inferences}
\appnumbered{tree:seven}{Six or seven postulates}
\appentry{small}{Decidability for short proofs}
\appnumbered{kleene:two}{At most two old axioms, any bound}
\appnumbered{tree:decision}{Trees through ten lines}
\appnumbered{seq:nine}{Sequences through ten lines}
\appnumbered{kleene:extra}{Five lines after finite additions}
\appnumbered{kleene:sevenmore}{Seven lines after finite additions}
\appnumbered{kleene:addtrees}{Eight-line trees after additions}
\appnumbered{kleene:addseq}{Eight-line sequences after additions}

\medskip
\appgroup{First-order logic with equality}
\appentry{eq:arity}{Arities of the function symbols}
\appnumbered{eq:unary}{Constants and unary functions}
\appnumbered{eq:wordlen}{A bound for word equations}
\appnumbered{eq:replacements}{Encoding the six replacements}
\appnumbered{eq:projectproof}{Adding a function symbol}
\appnumbered{eq:small}{Proofs with at most four lines}
\appnumbered{eq:few}{How many additions suffice?}
\appnumbered{eq:extra}{Axiom schemata}
\appentry{eq:examples}{Bounds for other theories}

\appdetail{eq:supplied}{Supplying a proof one line longer}
\appdetail{eq:zf}{ZF, ZFC and binary union}
\appdetail{eq:erase}{Adding an inconsistent sentence}
\appdetail{eq:jointpair}{Last bounds for lines and inferences}
\medskip
\appgroup{Changing the presentation}
\appentry{sets:changing}{The choice of axioms}
\appdetail{sets:give}{Supplying a proof}
\appdetail{sets:allowance}{Allowing up to $r$ extra lines}
\appdetail{sets:exact-length}{The exact length of the given proof}
\appdetail{sets:tautology}{Adding a schema to Kleene's system}
\end{minipage}\hfill
\begin{minipage}[t]{.48\linewidth}
\appentry{sets:base}{Adding a theorem as an axiom}
\appentry{sets:rules}{Modus ponens and generalization}
\appdetail{sets:savepart}{Saving one line by adding an axiom}
\appdetail{sets:whichpart}{Which sublists give undecidability?}
\appdetail{sets:least}{The least bound for two families}
\appdetail{sets:languagepart}{Fixing the language and the theory}
\appdetail{sets:selectpart}{Choosing one theorem to add}
\appdetail{sets:oldpart}{How many old axioms do we need?}
\appdetail{sets:namepart}{The names of the variables}
\appentry{sec:reuse}{Bounds for sequences and trees}
\appnumbered{sets:identproof}{Adding the identity schema}
\appentry{sets:individual}{Adding one sentence}
\medskip
\appgroup{Shortest proofs and possible savings}
\appentry{sk:appendix}{The postulates of Santos and Kahle}
\appnumbered{sk:four}{Four terms}
\appnumbered{sk:rank}{How many variables do we need?}
\appnumbered{sk:proofs}{The sentence}
\appnumbered{sk:double}{Doubling the number of lists}
\appnumbered{sk:labels}{Recovering the lists}
\appnumbered{sk:save}{When can we save one inference?}
\appnumbered{sk:factor}{Choosing the lengths}
\appnumbered{sk:walks}{Recognizing a list of tiles}
\appnumbered{sk:masks}{A shift by an unknown amount}
\appnumbered{sk:padding}{Four steps between rows}
\appnumbered{sk:switch}{Changing one variable at a time}
\appnumbered{sk:low}{Proofs with at most five inferences}
\appentry{min:appendix}{The length of a shortest proof}
\appnumbered{min:many}{One step per program that halts}
\appnumbered{min:twin}{Three consecutive lengths}
\appnumbered{min:larger}{A larger saving}
\appnumbered{min:series}{How much can we save?}
\appnumbered{min:symbols}{The cost in symbols for two systems}
\appentry{run:appendix}{Lines and inferences in one tree}
\appnumbered{run:make}{The construction}
\appnumbered{run:prices}{Choosing the lengths}
\appnumbered{run:branch}{Finding a branch}
\appnumbered{run:six}{Finding six consecutive cases}
\appnumbered{run:read}{Reading the equations}
\appnumbered{run:exact}{The exact count}
\appnumbered{run:changes}{How often must we change our answer?}
\medskip
\appgroup{Gentzen's sequent calculus}
\appentry{eq:buss}{Counting sequents in Buss's calculus}
\appnumbered{eq:bussconstruction}{The formula and the upper bounds}
\appnumbered{eq:bussreserve}{The lower bound for distinct sequents}
\appdetail{eq:bussequality}{Reading the equations at equality}
\appnumbered{eq:bussprep}{Initial sequents on disjunctions}
\appdetail{eq:busslocal}{A local count}
\appnumbered{eq:bussrare}{When there are only two columns}
\appnumbered{eq:busstree}{The lower bound for trees}
\appnumbered{eq:bussouter}{Counting distinct sequents for sentences}
\end{minipage}
\endgroup
\clearpage

\makeatletter
\protected\def\appendixgap{\qquad}
\def\ps@appendixpages{\def\@oddhead{\small\itshape\rightmark\hfil}\let\@evenhead\@oddhead\def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot\let\@mkboth\markboth\def\sectionmark##1{\markright{Appendix \thesection\appendixgap ##1}}\def\subsectionmark##1{}}
\def\ps@sharedappendixpage{\ps@appendixpages\def\@oddhead{\small\itshape\let\appendixgap\quad\expandafter\@rightmark\topmark\@empty\@empty\hfil\rightmark}\let\@evenhead\@oddhead}
\makeatother
\pagestyle{appendixpages}

\section{Kleene's postulates}\label{seq:system}

\begingroup
\small
We follow Kleene \cite[Section~19, pp.~81--83]{K}, writing $S$ for successor, $\to$ for implication and 8 for $8^\circ$. Postulates 1--12 give the predicate calculus. We use 4 for either 4a or 4b, and similarly for 5. The propositional axiom schemata are
\[
\begin{aligned}
 1\mathrm a.\ & A\to(B\to A)\\
 1\mathrm b.\ & (A\to B)\to((A\to(B\to C))\to(A\to C))\\
 3.\ & A\to(B\to A\land B)\\
 4\mathrm a.\ & A\land B\to A,\qquad 4\mathrm b.\quad A\land B\to B\\
 5\mathrm a.\ & A\to A\lor B,\qquad 5\mathrm b.\quad B\to A\lor B\\
 6.\ & (A\to C)\to((B\to C)\to(A\lor B\to C))\\
 7.\ & (A\to B)\to((A\to\neg B)\to\neg A)\\
 8.\ & \neg\neg A\to A.
\end{aligned}
\]
Write $A(t)$ or $A[t/x]$ for the result of replacing each free occurrence of $x$ in $A$ by $t$. No variable in $t$ may become bound \cite[Section~18]{K}. The other axiom schemata are
\[
\begin{aligned}
 10.\ &\forall x\, A(x)\to A(t)\\
 11.\ &A(t)\to\exists x\,A(x)\\
 13.\ &(A(0)\land\forall x\,(A(x)\to A(Sx)))\to A(x).
\end{aligned}
\]
The remaining axioms are individual formulas with $a,b,c$ fixed distinct variables.
\[
\begin{aligned}
 14.\ & Sa=Sb\to a=b && 18.\quad a+0=a\\
 15.\ & \neg(Sa=0) && 19.\quad a+Sb=S(a+b)\\
 16.\ & a=b\to(a=c\to b=c) && 20.\quad a\cdot 0=0\\
 17.\ & a=b\to Sa=Sb && 21.\quad a\cdot Sb=a\cdot b+a.
\end{aligned}
\]
The rules are
\[
 2.\ \frac{A\qquad A\to B}{B}\qquad
 9.\ \frac{C\to A(x)}{C\to\forall x\,A(x)}\qquad
 12.\ \frac{A(x)\to C}{\exists x\,A(x)\to C},
\]
where $x$ is not free in $C$ in rules 9 and 12. We call applying rule 2 to $A$ and $A\to B$ \emph{detaching} $A$. We call $A$ the minor premise and $A\to B$ the major premise. The names of bound variables are part of the formula. We use vacuous quantifiers, which are allowed by the formation rules \cite[Section~17]{K}.

In a proof sequence each line is an axiom or follows from earlier lines, which we may reuse. The last line is the conclusion. Unused lines count. A proof tree has axioms at the leaves. Each internal vertex is an application of 2, 9 or 12 to its children. A tree with $a$ leaves and $u$ applications of unary rules has $a-1$ detachments, hence
\[
                              2a-1+u
\]
lines. From the root of the tree follow the major premise at each detachment and the single premise at each unary step until reaching an axiom. Call this path the \emph{spine} of the tree. We describe a spine in the forward direction, starting from its axiom. The rest of the proof consists of the proofs of the minor premises on the spine. We refer to these as the minor proofs.

The following table gives the result of two successive detachments from each propositional schema with at least two displayed antecedents.
\[
\begin{array}{c|ccc}
 &\text{first minor}&\text{second minor}&\text{result}\\ \hline
 1\mathrm a&A&B&A\\
 1\mathrm b&A\to B&A\to(B\to C)&A\to C\\
 3&A&B&A\land B\\
 6&A\to C&B\to C&A\lor B\to C\\
 7&A\to B&A\to\neg B&\neg A
\end{array}
\]
\endgroup

\clearpage
\section{A system of six equations}\label{seq:sec:bound}

Write $L\xrightarrow{s,t}R$ if we get $R$ from $L$ by changing some occurrences of $s$ to $t$ simultaneously, possibly all or none. Equivalently $L=C(s)$ and $R=C(t)$ for some term $C$ with holes as in Section~\ref{equations}. We will express acceptance by a tile system using just six such replacements in 12 unknown terms, however many tiles there are. One assignment to the unknowns must work for all six replacements.

For Lemma~\ref{eq:six} we use the replacements separately. Write the first as $L_1\xrightarrow{s_1,t_1}R_1$. For each input we can solve the last five with $R_1=s_1$ (p.~\pageref{tiles:five}). For Lemma~\ref{seq:lem:interpolation} we combine the contexts into one, using 10 more unknown terms. In this case one assignment and one context solve the first five equations for all inputs (pp.~\pageref{seq:combine}--\pageref{tiles:common}).

We use a square of bits for each position in a list of tiles. The table on p.~\pageref{tiles:comparisons} gives the comparisons that check the choice of tiles and their adjacencies. On pp.~\pageref{tiles:unknowns}--\pageref{tiles:total} we combine the comparisons and count the unknowns.

\subsection*{Tile systems}
\pdfbookmark[2]{Tile systems}{tiles-sec-0}

A tile system consists of a finite set of tiles, two relations $H,V$ on the tiles and four subsets called start, finish, top and input. Number positions starting at zero. We say the system accepts $t$ if there are integers $t<d<m$ and a list $s_0,\ldots,s_{m-1}$ of tiles with the following properties.
\begin{itemize}
\item $s_0$ is a start tile and $s_{m-1}$ is a finish tile.
\item $H(s_i,s_{i+1})$ holds for $i+1<m$ and $V(s_i,s_{i+d})$ for $i+d<m$.
\item The first $d$ tiles are top tiles. Of these, precisely the first $t$ are input tiles.
\end{itemize}
Write the list in rows of length $d$, with the last row possibly incomplete. Notice that $H$ also applies at the end of a row.

\begin{lemma}\label{seq:tiles}
Every computably enumerable set of nonnegative integers is accepted by a tile system.
\end{lemma}

\begin{proof}
By the Davis--Putnam--Robinson--Matiyasevich theorem \cite{Mat}, membership of $t$ in the set is equivalent to solvability of a fixed system of equations
\[
                          z=a+bc
\]
in nonnegative integers, where three variables have prescribed values $0,1,t$. Indeed we can introduce a variable for each addition and multiplication in a polynomial equation, moving the negative terms to the other side.

We check all the equations at once, keeping the values of the variables fixed. For each equation start three counters $D,L,E$ at $z,b,a$, respectively. If $E>0$, decrease both $D$ and $E$ by one, disallowing the step if $D=0$. If $E=0$ and $L>0$, decrease $L$ by one and set $E=c$. Otherwise do nothing. The equality
\[
                          D=E+Lc
\]
holds before an allowed step if and only if it holds afterwards. When it holds, $D+L$ decreases at each step until all three counters are zero. Thus we can reach a stage when all the counters are zero if and only if the initial values solve the system.

Record one stage in each row. For each variable and counter record the value $j$ by putting ones in the first $j$ places and zeros in the rest. We may choose $d$ large enough since no new value exceeds the largest initial value. A decrement shifts the bits one place to the left, putting a zero at the end.

A tile records three vectors of bits $f,u,v$ for the first position of its row, its own position and the next position in its row. The first bits tell us which values are zero. For a decrement we copy the next bit and for an unchanged value the current one. The tile has two marks indicating whether it starts the list and whether it starts a row. Require both marks at the start of the list.

For $H$ require $v\le u$ coordinatewise and $f=u$ at a row start. The following tile cannot start the list. If it starts a row require $v=0$. Otherwise require its first two vectors to be $f,v$.

On top tiles require that a row start also start the list. Check the initializations in $u$, with the bit for $0$ always zero and the bit for $1$ equal to the row start mark. The bit for $t$ specifies the input tiles.

For $V$ require agreement of the row start marks. The upper $f$ tells us whether the step is allowed and which counters to change. Check the lower $u$ by copying unchanged bits from $u$ above and decremented bits from $v$ above. To set $E=c$, copy the bit for $c$ from $u$ above. A finish tile must begin a row and have all its counter bits in $u$ zero.

The row starts are now exactly the multiples of $d$, since this holds in the first row and $V$ preserves the mark. The last row consists of one tile. All earlier rows are complete, so $H$ checks all their vectors, including the zero vector used just beyond the right edge. By induction these rows describe the successive stages, and the first bits in the last row suffice to check that all counters have reached zero. Conversely, given a solution we can record the stages until the counters are zero, taking at least one step, and end with the first tile of the resulting row.
\end{proof}

\subsection*{Encoding the tiles}
\pdfbookmark[2]{Encoding the tiles}{tiles-sec-1}

We will represent the list by a string of squares, one square for each tile. The horizontal test will look back one square and look ahead one position. The vertical test will use a shift of one whole row of tiles and three positions. The difficulty is that we do not know the width of the row. We give the second row a recognizable beginning so that we can recover the width from the shift. Prescribing the beginning of the first row and the end of the list will let us carry out the shift by substitutions in terms.

First add three tiles to the given system. Two are start and top tiles, one an input tile and one not. The third is a finish tile. Allow all horizontal pairs among the three, no horizontal pairs between new and old tiles and no vertical pairs involving any of the three. This does not change the accepted set. Indeed the first tile of an accepting list has a vertical neighbor, so it must be old, and then every tile must be old. The three new tiles will let us solve five of the six replacements for every input.

We now count these three tiles among the old tiles. For an input $s$ to the given system, take $t=s+3$ in the system with spacers. Insert three spacers at the beginning of each row, increasing the width from $b$ to $d=b+3$. Use $\alpha_0,\alpha_1,\alpha_2$ in the first row and $\beta_0,\beta_1,\beta_2$ in every later row. All six are input tiles and only the $\alpha_i$ are top tiles among them. Start at $\alpha_0$. The other tiles carry an old tile, a mark for the first old tile of the row and a guess for the last old tile of the row. They inherit the top, input and finish conditions.

Consecutive spacers must be consecutive members of one of the two triples. Only the last member of a triple can be followed by an old tile. The old tile must be marked and after $\alpha_2$ it must also be an old start tile. Consecutive old tiles must satisfy the old horizontal test and carry the same guess, and the second must be unmarked. An old tile can be followed by a spacer only if the spacer is $\beta_0$ and the old tile agrees with its guess.

The only vertical pairs involving spacers are $\alpha_i,\beta_i$ and $\beta_i,\beta_i$ in that order. Between old tiles preserve the mark on the first old tile of each row and check the old vertical test. At marked tiles check also the old horizontal test from the guess above to the tile below. This checks the pair that becomes consecutive when we delete the spacers.

Indeed $d>t\ge3$, and $\beta_0$ is not a top tile. Thus the first row has just the three indicated spacers, and the vertical tests give the same three spacer positions in each later row. Even the last row reaches an old tile since it ends in one. The guesses are correct in all rows followed by another row. Deleting the spacers therefore gives an accepting list for $s$. Conversely, given such a list, insert the spacers and record the actual last tile of each row. The guess in the last row can be arbitrary.

Give each tile two copies, with and without a flag. Keep the tests just given, taking as top tiles precisely the flagged copies of top tiles. In a vertical pair the lower tile must be unflagged. Use only the flagged copy of $\alpha_0$ as a start tile. Add a dummy $\delta$, neither a start, top nor input tile, which can follow only itself or an unflagged copy of a finish tile. Its only possible successor is itself. Allow all vertical pairs involving $\delta$.

Given an accepting list with spacers, flag the first $d$ tiles and append $d+1$ dummies. Conversely suppose we have a list starting at the flagged $\alpha_0$ and ending in a dummy, with the stated top and input conditions. To recover an accepting list for $s$ we need only check $H$ and $V$ for pairs whose earlier tile is not a dummy. Indeed, stop just before the first dummy. The preceding tile is an unflagged finish tile, so it lies beyond the first $d$ tiles. Removing the flags and deleting the spacers gives an accepting list for $s$.

Write $\alpha_i$ for the flagged copies and $\beta_i$ for the unflagged copies of the indicated spacers. Number the $r$ tiles $10,16,22,\ldots,h$, where $h=6r+4$. We use the numbers also as names for the tiles. Take $\delta=10$ and number the other tiles in any order.

Put $K=h+21$ and $W=K^2$. We use one $K$ by $K$ square for each tile in the list. Read the square by rows, numbering the positions from $0$ to $W-1$ and the rows and columns from $0$ to $K-1$. Thus the column of a position is its residue modulo $K$.

We want to compare a tile $i$ with a tile $j$ by marking a column for $i$ and a row for $j$. We will shift column $i$ one place for $H$ and three places for $V$. We leave five spaces between consecutive tile numbers since we will also use the rows just above and below the marked rows.

Any $K$ consecutive positions meet every column exactly once. For tile $j$ use such an interval ending in column $j-1$. Put
\[
             q_j=(j+1)K+j-1,\qquad J_j=\{q_j-K+1,\ldots,q_j\}.
\]
Thus $J_j$ consists of columns $j,\ldots,K-1$ of row $j$ and columns $0,\ldots,j-1$ of row $j+1$. The intervals are disjoint and lie in rows $10,\ldots,K-20$. We represent tile $j$ by choosing the position $q_j$.

\subsection*{Two positions for each tile}
\pdfbookmark[2]{Two positions for each tile}{tiles-sec-2}

We identify a binary word with the set of positions where it has a one. We call these positions marked. A \emph{mask} is a set of positions in one square, repeated with period $W$. In describing a single square we give positions relative to its beginning.

Put $s_* = W-K$ and $J_*=[s_*-K,s_*-1]$, the next to last row. We will use this same row in every complete square to find the width $d$.

We need a mask $M$ which tells us both where a choice can be made and which pairs of tiles are allowed. First mark the following positions in $J_j$ for each tile $j$.
\[
\begin{array}{ll}
        \text{Column }i+1 & \text{if }H(i,j),\\
        \text{Column }i+3 & \text{if }V(i,j),\\
        \text{Column }2   & \text{if }j\text{ is a top tile but not an input tile}.
\end{array}
\]
Mark both endpoints of every $J_j$, as well as column $\delta$ in each. In $J_\delta$ mark all the other tile columns too. In $J_*$ mark columns $0,1,2,3,4,\delta$ and all columns $i+1,i+3$ for tiles $i$. In row 0 mark column 1 and all the tile columns. In the last row mark only column 0.

Put $Q=5K+9$. Mark the interval $[Q-K,Q]$ and the eight positions
\[
    4K+6,\quad 6K+7,\quad 7K,\quad 7K+1,\quad 8K,\quad 9K+1,\quad W-3K,\quad W-3K+1.
\]
This completes $M$. The interval $[Q-K,Q]$ will tell us where to end the last square. The pairs of marks in columns 0 and 1 will help us prescribe some zeros of a word.

\leavevmode\phantomsection\label{tiles:twobits}The second row of tiles starts with $\beta_0,\beta_1$. Suppose for example that $\beta_0=16$. In $J_{\beta_1}$ column 17 is marked since $H(\beta_0,\beta_1)$ holds. Column 19 is unmarked since $V(\beta_0,\beta_1)$ fails. The subscripts have to agree in a vertical pair of spacers.

How do we recognize $q_j$? Look for a mark and another mark one row up and one column to the right. For $8K<i\le s_*+3$ we have
\[
 i-K+1,i\in M\quad\Longleftrightarrow\quad
   i=q_j\text{ for some tile }j\quad\text{or}\quad i\in\{W-2K,s_*\}.
\]
Indeed the marks in rows $j,j+1$ all lie in $J_j$. Two positions in this interval at distance $K-1$ have to be its endpoints. There is no pair ending at $9K+1$ since column 2 of row 8 is blank, and a pair starting at $9K+1$ would end before $J_\delta$ in row 10. The last three rows give the two pairs ending at $W-2K$ and $s_*$.

Notice also that $q_j-K,q_j-1$ and all positions strictly between $q_j$ and $q_j+K$ are unmarked. The only runs of $K$ marks start at $Q-K$ and $Q-K+1$, since the only mark in column $K-1$ is in $[Q-K,Q]$ and the two positions just outside this interval are blank.

\subsection*{Choosing one tile in each square}
\pdfbookmark[2]{Choosing one tile in each square}{tiles-sec-3}

Write $s$ for the original input, $t=s+3$ for the input with spacers and $n$ for a word length in bits. Positions start at zero. Divide a word of length $n\ge W+1$ into squares of length $W$. We require the last square to be incomplete and to end at $Q+1$, in column $\delta$ of row 5. We take the tile there to be $\delta$. Write $N=n-1$. We will force the length conditions by replacements below.

In each complete square we choose a tile $j$ by a drop from one to zero in a word $P$. The drop forces a word $R$ to mark $J_j$ so we can test earlier tiles against $j$. For $j\ne\delta$ it also forces zeros in column $j$ of a word $F$ so we can test $j$ against later tiles.

Take a word $P$ of length $N$, ending in zero. In each complete square require
\[
 \begin{array}{c|ccccc}
          i&7K&8K&W-3K&W-2K&s_*+3\\ \hline
       P(i)&0&1&0&1&0 .
 \end{array}
\]
Take $P(-1)=0$. A \emph{drop} at $i$ means $P(i-1)=1$ and $P(i)=0$. It requires marks of $M$ at $i-K+1,i$. A rise from zero to one requires a mark at $i$. Here $i$ is a position in the word. Within a square we give positions relative to its start.

For $R$ of length $n$ require
\[
        P(i)=1,\ P(i+K)=0\quad\Longrightarrow\quad i+1\in R
                        \qquad(0\le i,\ i+K+1<N).
\]
In a complete square take the first drop after $8K$. It occurs at or before $W-3K$, so it must be at $q_j$ for some tile $j$. Choose this tile. There are at least $K$ ones before the drop, and at least $K$ zeros starting there since there is no mark for a rise. The comparisons with $i=q_j-K,\ldots,q_j-1$ give $J_j\subseteq R$.

Likewise the first drop after $W-2K$ occurs at or before $s_*+3$, so it must be at $s_*$. The rest of the last row has no mark for a rise. Thus in every complete square $R$ contains $[W-2K+1,s_*]$. Both sets of comparisons are within the stated range since even the last complete square is followed by more than $K+1$ positions.

Let $F$ have length $n$ and start with $K+1$ ones. For each drop of $P$ at $i$ require a zero of $F$ at $i+1$. For $0<i$ and $i+K<N$ compare positions $i,i+K$ in $F$ as follows, reading the mask periodically.
\[
 \begin{aligned}
    F(i)>F(i+K)&\quad\Longrightarrow\quad i-1\in M,\\
    F(i)<F(i+K)&\quad\Longrightarrow\quad i+K\in M.
 \end{aligned}
\]
If the chosen tile is $j\ne\delta$, the zero at $q_j+1$ in column $j$ forces zeros in this column in rows 10 through $K-1$. These are all the rows we need since the first tile interval starts in row 10. Start at the zero in row $j+1$. Below it there is no mark in column $j$, so there is no rise. Above it we need to exclude a fall. In rows 10 through $j$ column $j-1$ is blank. Indeed $j-1$ is 3 modulo 6, so from row 10 on the only mark in this column is $q_j$ itself, one row too late. This rules out a fall even in row 10, where $J_\delta$ has a mark in column $j$.

Conversely, given an accepting list with the $d+1$ dummies, use one square for each tile and end the last square at $Q+1$. In each complete square for tile $j$ put ones in $P$ just on
\[
                      [8K,q_j-1],\qquad [W-2K,s_*-1].
\]
In the partial square take all zeros. We allow extra marks in $R$. Mark $J_j,J_*$ and $s_*$ in each complete square, and $[Q-K+1,Q]$ in the last square. These choices give the required comparisons, since $P(i)=1$ and $P(i+K)=0$ require a drop in the next $K$ positions.

In each square for tile $j$ put ones in $F$ except in column $j$ from row 5 on. The fall from row 4 needs a mark at $4K+j-1$. This is in $[Q-K,Q]$ since $j\ge10$. The rise into row 0 of the next square uses the mark in column $j$.

In each complete square put zeros also at $8K+1,W-2K+1,s_*+1$. We now have a zero just after each change of $P$. The falls in column 1 use column 0 of rows 7 and $K-3$. The rises use column 1 of row 9 and of row 0 in the next square.

In the first dummy square put one more zero at $5K+7$. The fall and rise use the marks at $4K+6,6K+7$. We will need this zero to combine contexts on p.~\pageref{seq:combine}.

\subsection*{Horizontal and vertical adjacency}
\pdfbookmark[2]{Horizontal and vertical adjacency}{tiles-adjacency}

Write $F^{[b]}$ for the first $n-b$ bits of $F$ and use juxtaposition for concatenation. Suppose for the moment that we know the width $d>t$ of the row of tiles. Set $B=dW+3$. We will use a word $I$ of length $B\le n$ to test the first row. At positions $i\in R$ require
\[
\begin{aligned}
       (\lambda F)(i)=1\ \text{or}\ i+1\in M &\qquad(0\le i<N),\\
       (I F^{[B]})(i)=1\ \text{or}\ i\in M &\qquad(0\le i<n-K-1).
\end{aligned}
\]
After the initial square $\lambda$ the first test reads $F$ at $i-W$. After $I$ the second reads $F$ at $i-B$, looking back $d$ squares and three more bits. The second test leaves out the last $K+1$ positions, all in the partial square for the final dummy. Here $\lambda$ is a square of ones except for zeros at $q_j-2$ for all tiles $j$ other than $\alpha_0$. Since $q_j-2\in J_j$ and $q_j-1\notin M$, the first test requires $\alpha_0$ in the first square.

Suppose a tile $g\ne\delta$ immediately precedes $j$ and both squares are complete. Take $i$ in column $g$ of $J_j$. This is not the last position of the interval, since $g\ne j-1$. Looking back $W$ positions we find column $g$ in the preceding square, which is missing from $F$. Thus $i+1$ must be marked in $M$, giving $H(g,j)$.

For the vertical test suppose instead that $g$ precedes $j$ by $d$ places and $j$ is in a complete square. Take $i$ in column $g+3$ of $J_j$. Looking back $B$ positions again gives a zero, forcing the mark at $i$ for $V(g,j)$. In both cases the extra marks in column $\delta$ play no role, since neither $g+1$ nor $g+3$ can equal $\delta$. A vertical pair ending in the final dummy is always allowed. To check the horizontal pair ending there, we will extend the first test beyond the end of $R$.

To test the first row, take a square of ones and put a zero in column 0 of $J_j$ unless $j$ is both a top tile and an input tile. Let $u$ be $t$ copies of this square. Let $v$ be a square of ones except for zeros in column 2 of the first $K-5$ rows and at
\[
                        3K-7,\qquad W-7K-7,\qquad W-6K-7.
\]
These three positions lie outside the tile intervals and $J_*$. We will use them to account for the three extra zeros of $F$ in column 1. Require $|I|=B\le n$ and
\[
                            I\subseteq uv^{d-t}110.
\]
In the first $t$ squares, column 0 of $J_j$ misses $M$, so it must be marked in $u$. In the next $d-t$ squares, column 2 of $J_j$ misses $v$, so it must be marked in $M$. Thus the first $d$ tiles must be top tiles and exactly the first $t$ of them must be input tiles.

Conversely, take $I=uv^{d-t}110$. The start condition gives the test using $\lambda$, and the top and input conditions give the test using $I$. Both $u$ and $v$ have only ones on $J_*$. The last three digits of $I$ come before any mark of $R$ in their square.

Suppose either test looks back to a zero of $F$. On $J_j$ it can only come from an omitted tile column. Indeed a shift across a row boundary uses one of the last three columns, none a tile column. Thus we need just the marks in columns $g+1$ and $g+3$ for the appropriate earlier tiles $g$. The two relations give these marks, and on $J_*$ all such columns are marked. On $J_*$ the extra zeros of $F$ in column 1 can also occur. They use the marks in columns 2 and 4. At $s_*$ the horizontal test looks back to a one in column 0 and the vertical test has the mark at $s_*$ itself.

The extra zero at $5K+7$ of the first dummy square comes before every mark of $R$ in the next square. The vertical shift takes it to $Q+1$ in the last square, beyond the range of the test. Here $R$ is marked only within $[Q-K+1,Q]$, marked throughout in $M$. In the horizontal test on this interval, $i+1\in M$ except at $Q$. There we look back to a one in column 9 of the preceding dummy square.

\subsection*{Locating the second row}
\pdfbookmark[2]{Locating the second row}{tiles-sec-4}

How can we force $B-3$ to be a multiple of $W$? Consider the two squares which should represent the first two tiles of the second row. They contain different intervals $J_{\beta_0}$ and $J_{\beta_1}$, but both contain $J_*$. Its first five positions are marked in $M$. Delete these positions and put
\[
                        J'_*=[W-2K+5,W-K-1].
\]
We need just the two ends of this shorter interval.

Suppose
\[
                    (t+1)W\le B,\qquad B+2W+2K+1<n.
\]
In the vertical test replace $F^{[B]}$ by a word $T$ obtained by erasing some of its marks, including the following erasures. For $r=0,1$, whenever
\begin{equation}\label{shift:gap}
       K+4+rW\le i+3<K+4+(r+1)W,
\end{equation}
erase the mark at $i$ if the residue of $i+3$ modulo $W$ is outside $J'_*\cup J_{\beta_r}$. By starting at $K+4$ we keep the prescribed erasures out of the first $K+1$ bits. We shall need these bits to distinguish two terms.

Now suppose the vertical test holds with $IT$ for an unknown shift $B$. We recover the width $d$ as follows. Write $B-3=dW+\rho$ with $0\le\rho<W$. Take either endpoint $c$ of $J'_*$. Choose $j$ in $[K+4,W+K+4)$ with $j+\rho\equiv c\pmod W$. Both positions
\[
                        B-3+j,\qquad B-3+j+W
\]
are less than $n-K-1$, since $B-3+j+W\le B+2W+K$, and have residue $c$. They lie in complete squares, since the last square ends at $Q+1$ before $J_*$. The second drop at $s_*$ forces $R$ to contain $[W-2K+1,s_*]$ in each complete square. Both endpoints of $J'_*$ are unmarked in $M$. Thus both positions belong to $R\setminus M$. In the part $T$ of $IT$ these positions have indices $j-3$ and $j-3+W$. The erasures require
\[
               j\bmod W\ \in\ (J'_*\cup J_{\beta_0})\cap(J'_*\cup J_{\beta_1})=J'_*.
\]
Thus subtracting $\rho$ modulo $W$ takes both endpoints of $J'_*$ into $J'_*$. Their directed distance is $K-6$ and $W>2K$. The only such pair in $J'_*$ is the two endpoints in the same order. Hence $\rho=0$, and $(t+1)W\le B$ gives $d>t$.

Conversely, given an accepting list, the two squares in question do have tiles $\beta_0,\beta_1$. In each of them $R\setminus M$ lies in the indicated union of intervals. The first $K+4$ positions of the following square miss $R\setminus M$. Hence all the erasures are allowed. This proves the assertion about the width.

\subsection*{Words as terms}\label{tiles:constructor}
\pdfbookmark[2]{Words as terms}{tiles-sec-5}

We now express the tests on words by replacements $U\xrightarrow{s,t}V$. Only six pairs $s,t$ are needed.

In this construction $a$ denotes a fixed closed term. Put $\bar j=S^j0$ and write
\[
       [u,T]=S^4(u)+\bar8\cdot T,\qquad a=\bar1+0,\qquad b=[a,a].
\]
Thus $a,b$ are $\alpha,\beta$ of Section~\ref{equations}. Represent a word by a list formed with this constructor and ending in $a$. Write $wT$ for prefixing a bit string $w$ to a term $T$, using the digits $a,b$ for $0,1$. Thus $b$ also represents the one-letter word $0$. We use the same letter for a word and its term. Put $c=1^Ka$.

We want to prescribe marks relative to the end of the last square. Let $e$ be a word of length $W-1$. Mark position $l$ in $e$ just when $Q+2+l$ modulo $W$ belongs to one of the sets
\[
 \begin{gathered}
   {[Q-K,Q-1]},\qquad \{7K,8K,W-3K,W-2K\},\\
   \{10K+j:j\text{ is a tile other than }\delta\}.
 \end{gathered}
\]
Thus $e$ starts with zero and ends with $1^K0$. Indeed $[Q-K,Q-1]$ gives the marks at $W-K-2,\ldots,W-3$. We abbreviate an ordered pair $(u,v)$ by $uv$ in naming the six replacements
\[
              ab,\quad ac,\quad bc,\quad ae,\quad aD,\quad aT,
\]
where we give $D,T$ below. We may reverse any arrow by reversing its pair.

The point of using $b$ both as a digit and as a word is that the same replacement can mark positions or append a digit. We count length along the list, ignoring the terms inside its digits. For example, $[a,a]$ has length one. Its length path goes from the whole term to the second $a$. More precisely, starting at the root, follow the right factor of the right summand as long as the term is a sum with a product on the right. The number of steps is the length.

Both terms in each of our six pairs are sums. At most one occurrence of a given term can lie on this path, since a term cannot contain itself properly. A replacement at such an occurrence changes the length by the difference of the lengths of the two arguments. Even in an arbitrary term a change off the path cannot create or remove a product on the right of a sum, since both arguments are sums. In a word such a change must be in a digit, since it cannot start at a successor sign or in the factor $\bar8$. In $[a,a]$ replacing the first $a$ by $b$ changes a digit, while replacing the last $a$ by $b$ appends a zero. Between words of the same length we can compare digits separately whenever the two arguments have different lengths.

If $X\xrightarrow{a,b}Y$ and $Y$ is a word, then $X$ is a word of the same length or one less. Indeed, read the arrow backwards. A digit $b$ can change to $a$ and a suffix $b$ can change to $a$. The latter possibility occurs only at a final zero. The same argument applies to a prefix of a word, stopping before the last known digit to avoid this exception.

We can even read bits in an arbitrary term. Read zero at position $i$ just when the first $i+1$ steps have the form $[u,T]$ and the digit at $i$ is literally $a$. Read one otherwise. A replacement of $a$ by a different sum preserves every one within the old length. Indeed, reading backwards from a zero, we cannot lose any of the required constructors since each has a tail on the length path, and no replacement on this path could have occurred before the old end. Nor can we have changed a digit to $a$. Replacing $b$ by $c$ also preserves ones. Its only possible change along the path is to expand a final zero into $K$ ones.

\subsection*{Three paths to the same term}
\pdfbookmark[2]{Three paths to the same term}{tiles-shifts}

For three words $L,B,C$ how can we say that every mark of $B$ is in $L$ or $C$? Here $B$ is a word local to the test. Use three paths to a common term $V$.
\[
\begin{array}{rclcl}
 L&\multicolumn{3}{c}{\xrightarrow{\hspace{12mm}a,c\hspace{12mm}}}&V,\\
 B&\xrightarrow{a,b}&W'&\xrightarrow{b,c}&V,\\
 C&\xrightarrow{b,c}&I'&\xrightarrow{a,b}&V.
\end{array}
\]
First suppose the arrows act on digits. At a zero of both $L$ and $C$ the first path gives $a$ or $c$ and the third gives $a$ or $b$. They must give $a$, which on the second path requires a zero of $B$. Conversely, if the condition holds we can choose the digits independently as follows.
\[
\begin{array}{cc|c|ccc}
 L&C&B&W'&I'&V\\ \hline
 0&0&0&a&a&a\\
 0&1&0\ \text{or}\ 1&b&c&c\\
 1&0&0\ \text{or}\ 1&b&a&b\\
 1&1&0\ \text{or}\ 1&b&b&b
\end{array}
\]
Notice that $L,W',V$ are either the same digit three times or $a,b,c$ in this order. Thus one context takes $a,b,c$ to these three digits. We will keep this property when changes of length are needed. For necessity we allow arbitrary replacements, even inside digits.

Write $[L,B,C]$ for this test, with its own intermediate terms and result each time. The increase in length on the path from $L$ is 0 or $K$, and on the paths from $B$ and $C$ it is $0,1,K-1$ or $K$. To gain $K$ on the second path we must append a zero, giving a suffix $b$, then change this suffix to $c$. Thus a gain of $K$ on either of the first two paths appends $K$ ones. On the third path a gain of $K$ ends in zero, since we change a suffix before appending the zero. In particular, when all three lengths start equal there is no increase.

In reading the test, at a zero of $L$ its digit can only become $a$ or $c$. At a zero of $C$ the third path can only give $a$ or $b$ except if the $b,c$ arrow expands a suffix at that very position. Thus away from this last exception, a zero of both $L,C$ forces a zero of $B$ wherever $B$ has a bit, by preservation of ones. This applies even to arbitrary terms.

There is a useful special case. When $L=C$ is a word, the common result must be $L$. Indeed the first and third paths cannot both gain $K$. At a digit $a$ they can agree only on $a$. At $b=[a,a]$ the first path gives $[x,y]$ with $x,y$ each $a$ or $c$. On the third path $b$ either stays $b$ before the last arrow, allowing $a$ or $b$ in each entry, or becomes $c$. In the latter case the first entry has length 1 or 2 after the last arrow. Thus only $b$ is possible. If $L$ ends in zero the second path can have made no change in its last arrow since there is no occurrence of $c$ in $L$. Hence in this case $[L,B,L]$ is equivalent to $B\xrightarrow{a,b}L$.

\subsection*{Bounding a word by a mask}
\pdfbookmark[2]{Bounding a word by a mask}{tiles-sec-6}

For one square $z$ of a mask, use the two tests
\[
                   A\xrightarrow{a,e}J,\qquad [zA,J,zA].
\]
We have put no condition on $A$. Why must it be a word?

Read the first digit of $zA$. As just seen, the paths starting there agree only on this digit. Reading backwards through $b,c$ and then $a,b$ on the middle path, we get a digit $a$ or $b$ in $J$. Neither arrow can swallow the whole list in this reading, since there are at least $W>K+1$ positions at the common result and at least $W-K+1$ after reversing $b,c$. Reverse the arrow from $A$. Either $A=a$ or we see this same first digit in $A$, since $e$ is too long to occur in a digit. Cancel the first digit throughout. We have the same problem with the tail of $A$ in place of $A$ and with the first bit of $z$ deleted and the bit just read from $A$ appended. Induction on the length of $A$ proves the assertion.

The common result is therefore $zA$. From $A$ to $zA$ the increases in length must add to $W$. Since $W>K$, the arrow from $A$ to $J$ must append $e$, and the middle path must gain just one by appending a zero. The final $b,c$ arrow cannot change a digit since the result is a word. Thus $J$ is a word, and $J=Ae$ since $e$ cannot occur in any digit. The test is equivalent to these three conditions.
\begin{itemize}
\item Every mark of $zA$ after the first square occurs one square earlier as well.
\item The word $zA$ ends in zero.
\item The last $W$ bits include all marks of $e$, measured from the beginning of these $W$ bits.
\end{itemize}
Indeed these conditions suffice to give $Ae\xrightarrow{a,b}zA$.

Use the test on $M'=z_M A_M$, where $z_M$ is one square of $M$. Thus $M'\subseteq M$. The required $K$ consecutive marks of $e$ start at $|M'|-K-2$ in $M'$. Their first position has residue $Q-K$ or $Q-K+1$. With residue $Q-K+1$ all the required marks would be one position later than prescribed in our list of residues. In particular we would have a mark at $8K+1$, which is blank. Hence $|M'|\equiv Q+2\pmod W$.

The marks required by $e$ now have the indicated residues. By going backwards a square at a time we get a mark of $M'$ at every occurrence of each of these residues. Conversely the whole mask ending at $Q+1$ passes the test. In particular $Q+1$ is blank.

Take $z_P$ to be a square of ones with zeros at $7K,W-3K,s_*+3$. Use the mask test on $z_PA_P$ and put $K_P=0z_PA_P$. Write $n$ for the length of $K_P$, so $n\ge W+1$, and $N=n-1$. The word $K_P$ begins and ends in zero and has a zero one position after each of the three indicated positions.

\subsection*{Reading the drops of $P$}
\pdfbookmark[2]{Reading the drops of P}{tiles-partition}

Require
\[
             0P\xrightarrow{a,b}K_P,\qquad [P,M',1^{K-1}K_P].
\]
Call the second test $S_0$. Reading backwards from $K_P$ shows that $0P$ is a word of length $n$ or $n-1$. In $S_0$ the path from $P$ must gain enough to reach $n+K-1$. Thus $|P|=N$, the first path gains $K$ and the third preserves length. We have $0P\subseteq K_P$, so $P$ ends in zero and in each complete square has zeros at $7K,W-3K,s_*+3$.

Write $F_i$ for $F$ with its first $i$ bits deleted. We can use this notation for $i\le K+1$ since we prescribe $K+1$ initial ones. We will prescribe a longer prefix later.

How do we force a zero of $F$ just after each drop of $P$? Put $\bar F=0F_2$. Compare $P$ with its shift $0P$, using
\[
                       [P,P,\bar F],\qquad [0P,0P,\bar F].
\]
Use the \emph{same} intermediate term $I'$ on the two paths from $\bar F$.

The common results have lengths $N,n$, with a possible increase of $K$ in each. Since both come from $I'$ by $a,b$, the lengths differ by at most one. Thus the second result is one longer than the first and ends in zero. The second result cannot end in $K$ appended ones, so the two lengths are $N,n$. This gives $|I'|=N$ and $|\bar F|\le N$, so $|F|\le n$.

Suppose $|F|=n$, as we will prove. At a drop $i$ of $P$ the digits of $P$ and $0P$ are $a$ and $b$. Since $i>0$, a one of $F$ at $i+1$ would give a one of $\bar F$ at $i$. This one persists in both results. Thus the first result has digit $c$ there, since $a$ can give only $a$ or $c$ on the first path. In the second result $b=[a,a]$ gives $[x,y]$ with $x,y$ each $a$ or $c$.

But no digit of $I'$ can give both $c$ and such an $[x,y]$ by $a,b$. Indeed read the arrow to $c=[b,1^{K-1}a]$ backwards. Its second entry $1^{K-1}a$ has no final zero to delete, so the second entry in $I'$ has length $K-1$. Thus $y$ has length $K-1$ or length $K$ with a final zero. Neither $a$ nor $c$ is possible. This proves the required zero after a drop.

\subsection*{The comparisons}\label{tiles:comparisons}
\pdfbookmark[2]{The comparisons}{tiles-comparisons}

Write $R=0R_0$. Put $M^-$ equal to $M'$ with its first $K$ bits deleted and $M^+$ equal to $z_M M'$ with the first bit deleted. Write $J_{M'}=A_Me$ for the intermediate term in the mask test on $M'$. We will use it to test falls in $F$. Require $R\xrightarrow{a,e}J_R$. We want $X=1^KIT$ for the vertical test. For the argument forcing this form see the proof starting on p.~\pageref{tiles:verticalword}. Each row gives one test $[L,B,C]$. We use $R,H,V$ as row labels too. We first determine the lengths, then the forced bits, then check that an accepting list gives a solution.
\[
\begin{array}{c|ccc|l}
       &L&B&C&\text{Purpose}\\ \hline
S_0   &P&M'&1^{K-1}K_P&\text{Force two ones of }P\\
 S_1   &M'&0P&P&\text{Restrict drops}\\
 S_2   &0P&P&M'&\text{Restrict rises}\\
 S_3   &P&0P&0^{K-1}M'&\text{Check a diagonal at each drop}\\
 D_2   &M^-&F_K&F&\text{Test a rise in a column}\\
 R     &0^K R&0^{K+1}P&0P&\text{Compare bits a row apart}\\
 V     &0^K M'&0^K R&X&\text{Check the vertical pairs}\\ \hline
 H     &\lambda F&J_R&M^+&\text{Check the horizontal pairs}\\
 D_1   &J_{M'}&F_1&F_{K+1}&\text{Test a fall in a column}
\end{array}
\]

\noindent\emph{The lengths.} In $S_3$ the first path must gain $K$ to meet the second. Thus the common length is $N+K$. The third path begins at $|M'|+K-1$ and cannot end by appending a zero since the first path appends $K$ ones. So $|M'|=n$ or $n-K+1$. If $|M'|=n-K+1$, the first path in $S_1$ must reach length $n+1$ to meet $0P$. But the third path would have to gain two. Hence $|M'|=n$ and the last position of the word has residue $Q+1$.

In $D_1$ the first path starts at $|J_{M'}|=n-1$ and the third path can reach at most $|F|-1$. Since $|F|\le n$ this proves $|F|=n$. Thus the preceding argument about drops applies.

In $H$ the first path gives length at least $n+W$, so $|R|+W-1+K\ge n+W$ and $|R|>n-K$. In row $R$ the second path gives length at least $n+K$ and the third at most $n+K$. Thus the common length is $n+K$ and the first path, starting at $|R|+K>n$, has to preserve length. Hence $|R|=n$. Now $H$ requires $|J_R|=n+W-1$. The arrow from $R$ may change digits but every mark of $R$ persists. In addition, it must put $e$ at the end of the length path. Thus $J_R$ has a one at $n+l$ for each mark $l$ of $e$, even under our convention for reading arbitrary terms.

\noindent\emph{The bits.} In $S_0$ the zeros at $7K+1,W-3K+1$ in $K_P$ meet the required ones at $8K,W-2K$ in $M'$. Thus $P$ has ones at these latter positions. We have now prescribed the five bits of $P$ in each complete square.

In $S_1,S_2$ the first path starts at length $n$ and cannot gain $K$ since the path from $P$ starts at $n-1$. Thus in $S_1$ the third path just appends a zero as far as length is concerned. A drop at $i<N$ requires $i\in M'$ by $S_1$ and $i-K+1\in M'$ by $S_3$, where the third path preserves length. A rise requires $i\in M'$ by $S_2$. These are precisely the restrictions used to locate the drops.

In $D_1$ the third path gains $K$. Stop before the last digit of $F_{K+1}$, since it may expand. At a fall from $i$ to $i+K$ with $0<i$ and $i+K<N$, the comparison at $i-1$ requires a mark at $i-1$ in $J_{M'}$. Since $J_{M'}$ is $M'e$ with the first square deleted, the residue of this mark gives $i-1\in M$. A rise requires $i+K\in M'$ by $D_2$, where the third path preserves length.

In row $R$ take position $i+K+1<N$, again stopping before the last digit of the third word. Thus $P(i)=1$ and $P(i+K)=0$ require $i+1\in R$. This gives the intervals we needed in $R$.

Finally in $H$ we have starting lengths $n+W,n+W-1,n+W-1$. The two shorter paths gain just one, so for $i<N$ a mark of $R$ requires a mark of $\lambda F$ or of $M^+$ at $i$. The latter gives $i+1\in M$.

This test also checks the pair at the last incomplete square. Suppose the last complete square has tile $g\ne\delta$. The mark of $e$ for $10K+g$ gives a mark of $J_R$ at offset $10K+g$ from the start of the last square, beyond the end of $R$. Looking back one square we see a zero in column $g$ of $F$. Thus $M$ has a mark in column $g+1$ of $J_\delta$, giving $H(g,\delta)$. This accounts for the horizontal test up to the first dummy.

\subsection*{Checking the comparisons on an accepting list}
\pdfbookmark[2]{Checking the comparisons}{tiles-check}

Take $P,R,F$ as constructed above. Use the whole mask $M$ up to the end of the word for $M'$. Use repetitions of $z_P$ ending at length $N$ for $z_PA_P$, changing the last bit to zero. The mask test works since the required marks of $e$ in $z_PA_P$ come one position earlier than in $M'$. They miss the three forbidden positions. In each case the last bit is zero and every mark after the first square occurs a square earlier too. Use $J_R=Re$.

We have $0P\subseteq K_P$. In the two tests with $\bar F$ use the digit table. Wherever $\bar F$ has a one, $P$ and $0P$ agree since $F$ has a zero just after each change of $P$. Thus the two tests use the same digit in $I'$ at each such position. At a zero of $\bar F$ both tests use $a$ in $I'$. On the path from $I'$ to the longer result append a zero, agreeing with the final zero of $0P$.

We will use the digit table in the comparison rows, keeping the property that one context takes $a,b,c$ to $L,W',V$. Here are the two ways in which we use a difference of $K$ in the lengths.
\begin{itemize}
\item If the third word is $K$ longer than the first, use $a,b,c$ at the end of the first word. Thus $W'$ has an extra zero and the result has $K$ extra ones. On the second path append the zero or use a final zero already there, then change it to $c$. On the third path change the last $K$ digits to ones as needed.
\item If the third word is $K$ shorter than the first, we will have $1^K0$ at the end of the first word and a final zero in each of the other two. Take the suffix $1^K0$ unchanged for $W'$ and the result. On the second path change the $K$ digits just before the last zero to ones as needed. On the third path change the final zero to $c$ and append a zero.
\end{itemize}
In each case the table applies to all earlier positions. When the first word is longest and the others are at most one shorter, simply append a zero on each shorter path. The final zero is already in place on each longer one.

Use the first rule in $S_0,S_3,D_2$. In $S_0$ the first $K-1$ ones in the third word are followed by a zero at $K-1$, blank in $M'$. Of the three zeros in each copy of $z_P$, two meet ones of $P$ as shown above, and the third meets column 3 of row 0 of the next square, blank in $M'$. In $S_3$ we have the required mark above and to the right of each drop. In $D_2$ we have the mark at each rise in a column. In $S_1,S_2$ append just one zero, on the third and second paths respectively. The drops and rises of $P$ are marked in $M'$.

Use the second rule in $D_1$ and row $R$. The required ending $1^K0$ is present in $J_{M'}$ and $R$. In $D_1$ a fall from position $i>0$ uses the mark at $i-1$ of the next square in $M'e$. For a fall from row 4 we need $4K+j-1$ or $4K+6$. Both are present even in a partial square, and the fall into the very last bit is outside the comparison. For a fall in column 1 we need $7K$ or $W-3K$, which $e$ supplies if necessary. In row $R$ the first $K+1$ positions of the middle word are zero. For the remaining positions up to the suffix use the comparison of bits of $P$ a row apart.

In $H$ append a zero on each shorter path. The horizontal test handles positions before $N$, and $R$ ends in zero. Of the marks of $e$ in $Re$, the $K$ consecutive ones have marks one place later in $M$. The four marks in column 0 look back to ones in $F$. The remaining marks look back to columns $j\ne\delta$ in row 10 of the last complete dummy square, all marked in $F$. The two appended zeros agree with the final zero of $F$. It remains to check row $V$.

\subsection*{The vertical shift}
\pdfbookmark[2]{The vertical shift}{tiles-vertical}

\phantomsection\label{tiles:verticalword}We want to delete $B$ bits from the end of $F$, make the erasures in \eqref{shift:gap} and insert $1^K I$ at the beginning. Call the resulting word $X$. The initial $K$ ones account for the initial zeros in the other two entries of row $V$. All three words will have length $n+K$.

We know the first three squares of $F$ in the construction from an accepting list, since the first three tiles are the flagged spacers. We use the first
\[
                     r_0=2W+Q-4=2W+5K+5
\]
bits. They include every position where we have to make an erasure, and $r_0<3W$. We will see the reason for this choice on p.~\pageref{tiles:five}. \phantomsection\label{tiles:arguments}Denote this known prefix by $\widehat z$, and obtain $z$ from it by the erasures in \eqref{shift:gap}. Put
\[
                  F=\widehat zY,\qquad T=zT_0.
\]
Thus $F_i$ in the table consists of the part of $\widehat z$ after the first $i$ bits followed by $Y$.

How can we make sure that we insert as many bits as we delete without knowing $B$? Use the same unknown $A$ in
\[
             I=uvA,\qquad D=v^{t+1}A.
\]
Thus $|D|=|I|$. Write $X=1^KuvX_0$. Use the mask test on $vA$ and require
\[
             A\xrightarrow{a,T}X_0,\qquad T_0\xrightarrow{a,D}Y.
\]
The second arrow gives $\widehat zT_0\xrightarrow{a,D}F$. By the mask test $A$ is a word and $vA$ is bounded by repetitions of $v$. Write $B=|I|$, so $B\ge(t+1)W$.

We have $1^KI\xrightarrow{a,T}X$. Can this arrow act inside a digit? Look at the common result in row $V$. On the path from $0^K M'$ a digit $a$ can give $a$ or $c$, and $b$ can give $[x,y]$ with $x,y$ each $a$ or $c$. Any appended digits are $b$. Thus every digit has length at most $K+1$, and for a digit $[x,y]$ the length of $x$ is at most $K$.

Now suppose a digit changes. The digit $a$ can only change to $T$. In $b=[a,a]$ either copy of $a$ can change to $T$. Thus the new digit or its first entry has length at least $r_0>K+1$. The changed digit is neither $a$ nor $b$, so it cannot be replaced as a whole on the path from $X$. Nor can it be lost by expanding a suffix $b$, which has digit $a$. On the path from $X$ neither the digit nor its first entry can decrease in length, contradicting the bounds from $0^K M'$. Thus $X=1^KI$ or $X=1^KIT$.

The paths from $X$ and $0^K M'$ each gain at most $K$ and end at the same length. Thus $n\le |X|\le n+2K$. For $i<n-K-1$ with $i\in R\setminus M$, position $i+K$ in row $V$ forces a one in $X$. We stop before a possible expansion of the last digit, still including every complete square. If $X=1^KI$, then every complete square passes the test for a top tile, since $I$ is bounded by $u$ followed by repetitions of $v$. But the horizontal test requires an unflagged finish tile just before the first dummy.

Thus $X=1^KIT$. Since $B>K$, we have $|T|=|X|-B-K<n$. The arrow from $T_0$ to $Y$ increases length by either 0 or $|D|=B$. Since $|\widehat zT_0|=|T|<n=|F|$, the increase is $B$. Hence $|T|=n-B$, $|X|=n+K$ and $B+r_0\le n$. Every one in $\widehat zT_0$ persists in $F$. So the bits of $T$ are bounded by $F^{[B]}$, and the required erasures in \eqref{shift:gap} hold in $T$. Since $r_0>2W+2K+1$, we can use both endpoints of $J'_*$ as on p.~\pageref{shift:gap}. They give $B=dW+3$ for some $d>t$. Since $v$ starts with $110$, we have $I\subseteq uv^{d-t}110$. This gives the vertical test, completing the recovery of an accepting list.

Conversely, given such a list take
\[
             A=v^{d-t-1}110,\qquad I=uv^{d-t}110,\qquad D=v^d110.
\]
The mask test on $vA$ works. To locate the required marks add 3 to the marked positions of $e$ and reduce modulo $W$. The $K$ consecutive ones use columns 1 through $K-1$ of the last row and column 0 of row 0. The remaining marks are at
\[
             2K-8,\quad 3K-8,\quad W-8K-8,\quad W-7K-8,
             \qquad 5K+j-8\quad(j\ne\delta).
\]
These marks miss the extra zeros and column 2, since $16\le j\le K-21$.

Let $m$ be the number of squares including the partial one. Since $n=(m-1)W+Q+2$, the last $B$ bits of $F$ start at
\[
                         (m-1-d)W+Q-1.
\]
This is position $5K+8$ of the first dummy square. Starting there, the $d$ blocks of length $W$ begin at position $5K+8$ in consecutive dummy squares. With this offset, in each block column 2 of the first $K-5$ rows gives just column $\delta$ in rows 5 through $K-1$ of the square. The other zeros agree too, since
\[
 \begin{aligned}
             5K+8+(3K-7)&=8K+1,\\
             5K+8+(W-7K-7)&=W-2K+1,\\
             5K+8+(W-6K-7)&=s_*+1.
 \end{aligned}
\]
The last three bits of $F$ are $110$. This gives $D$.

Before the dummies we have the whole first row and at least the three spacers and one old tile of the next row. Thus $F^{[B]}$ contains $\widehat z$. Use $\widehat zT_0=F^{[B]}$ and $X_0=AT$. The last bit of $T_0$ is the zero we put at $5K+7$ of the first dummy square, just before $D$. Use the digit table throughout row $V$. After the first $K$ positions we have the vertical test. In the last $K+1$ positions every mark of $R$ belongs to $M'$. This proves the converse.

\subsection*{Counting the unknowns}
\pdfbookmark[2]{Counting the unknowns}{tiles-count}\label{tiles:unknowns}

For a word with a prescribed prefix we count just its unknown tail. Apart from the intermediate terms and the results of the comparisons we have eight unknowns,
\[
              T_0,A,X_0,P,Y,R_0,A_P,A_M.
\]
We will need just four more.

Suppose two tests call for intermediate terms $V_1,V_2$, with
\[
            U_i\xrightarrow{a,c}V_i\xrightarrow{b,c}W_i
            \qquad(i=1,2).
\]
If neither $V_i$ occurs elsewhere, we can use just one unknown $V$ and require
\[
              U_1\cdot U_2\xrightarrow{a,c}V\xrightarrow{b,c}W_1\cdot W_2.
\]
Indeed we can take $V=V_1\cdot V_2$. Conversely, the first arrow forces $V$ to be a product since $a$ is a sum. Both arrows act separately on the two factors since neither $a$ nor $b$ can be the whole product. The same argument works for any fixed bracketing of any number of factors.

Write $(x,y)$ for the product of two terms and use
\[
                     g(x,y,z,u)=((x,(y,z)),u).
\]
Take one unknown $J$ and impose
\[
             B_0\xrightarrow{a,e}J,\qquad B_0=g(R,A_M,A_P,A).
\]
Thus $J$ has the four factors $J_R$ and the intermediate terms for the three mask tests, in this order.

Take products of the columns of the comparison table. After the first seven rows, ending with $V$, take two groups of four rows with bracketing $g$. Write $C_*=1^{W-1}K_P$. In the first group use row $H$ followed by the three mask tests on $M',z_PA_P,vA$. This gives $J$ for the middle column. In the second group use
\[
         [J_R,C_*,C_*],\qquad D_1,\qquad
         [J_U,U,U]\quad (U=z_PA_P,vA),
\]
where $J_U$ denotes the intermediate term of the corresponding mask test. Thus the first column gives $J$. The three added rows work in the construction from an accepting list. The first has equal lengths and every mark of the middle word occurs in the third. In each of the last two, $U$ is one longer than $J_U$ and ends in zero. Use the digit table up to this last zero. At the end of $J_U$ use $a,b,c$ for the first word, $W'$ and the result. The suffix $b$ of $U$ can change to $c$ on either of the other paths.

Denote the three column products by $\mathcal L,\mathcal B,\mathcal C$, using the same bracketing in each column. To include both tests with $\bar F$ put
\[
                     G(U)=((P,U),(0P,U)).
\]
Use three unknowns $W',I',V$ and impose
\[
\begin{aligned}
                  G(\mathcal L)&\xrightarrow{a,c}V,\\
                  G(\mathcal B)&\xrightarrow{a,b}W',&
                  W'&\xrightarrow{b,c}V,\\
               (\bar F,\mathcal C)&\xrightarrow{b,c}I',&
                (I',I')&\xrightarrow{a,b}V.
\end{aligned}
\]
Thus we take two copies of the whole table. The first factor of $I'$ is the intermediate term shared by the two paths from $\bar F$. The other factor can be shared since we can make the same choices in both copies. All our choices allow a single context taking $a,b,c$ to $G(\mathcal L),W',V$. Conversely, the product decompositions are forced by the arrows into the unknowns, starting with the arrow from $B_0$. Keep also the three arrows
\[
          0P\xrightarrow{a,b}K_P,\qquad A\xrightarrow{a,T}X_0,
          \qquad T_0\xrightarrow{a,D}Y.
\]

\leavevmode\phantomsection\label{tiles:total}We have used $8+1+3=12$ unknown terms. For each pair take the product of all the left sides and the product of all the right sides of its arrows in the same order. Use the same bracketing on both sides. This gives one replacement for the pair since the changes in different factors are independent and none can start at a product sign. Thus we have six replacements.

\subsection*{Leaving out one replacement}
\pdfbookmark[2]{Leaving out one replacement}{tiles-five}\label{tiles:five}

To use the six replacements separately, as in Lemma~\ref{eq:six}, put the replacement for $a,D$ first and reverse it, giving
\[
                         Y\xrightarrow{D,a}T_0.
\]
Whatever the input, we can solve the other five with $T_0=D$. This is why we chose $r_0$ as we did.

Take $d=t+2$. Begin with the three spacers $\alpha_0,\alpha_1,\alpha_2$ and complete the first row using the two extra top tiles with no vertical neighbors. Use the input tile $t-3$ times and the other twice. Follow this row by $\beta_0,\beta_1,\beta_2$, the new finish tile and $d-1$ dummies. Make the usual guesses and marks and flag the first row. The horizontal tests hold. The first three vertical pairs are allowed, and we will not need any others.

\leavevmode\phantomsection\label{tiles:prefixlength}Construct $P,R,F,M',K_P$ as before. The number of squares including the partial one is $2d+3$, so
\[
                  n=(2d+2)W+Q+2=2B+r_0.
\]
Use $A=v^{d-t-1}110$ as before, take $T_0=D$ and put $X_0=AT$. Thus $X=1^KIzD$ has exactly $n+K$ bits. All that remains is to check row $V$.

After the first $K$ positions we compare $IzD$ to $R,M'$. The word $I$ gives the tests for the first row. The next $r_0$ positions work since $z$ uses only the first three flagged spacers and the tiles under them are the three indicated spacers. Finally $D$ starts at
\[
                  B+r_0=(d+2)W+Q-1
\]
in this comparison, at $5K+8$, the same position in a square as in the construction from an accepting list. Its zeros in column 2 therefore come in column $\delta$. Wherever $R$ is marked in this column, $M'$ is marked too. With this offset the three extra zeros of $v$ land at $8K+1$, $W-2K+1$ and $s_*+1$ modulo $W$. The first and third miss $R$, and the second is marked in $M'$. The final three bits of $D$ meet only positions outside $R$ or marked in $M'$.

\subsection*{Combining the contexts}\label{seq:combine}
\pdfbookmark[2]{Combining the contexts}{tiles-sec-9}

\begin{proof}[Proof of Lemma~\ref{seq:lem:interpolation}]
Apply Lemma~\ref{seq:tiles} to the given computably enumerable set. Here $s$ is the input called $n$ in Lemma~\ref{seq:lem:interpolation}, $t=s+3$ and $n$ still denotes the word length. In this proof $X$ denotes the word for the vertical test. We will use one context $\mathcal H$ for the pairs $ae,aT,aD$. In each of these replacements we can put the hole at the end of a word.

Consider $B_0\xrightarrow{a,e}J$ and $T_0\xrightarrow{a,D}Y$. If we put a hole at the end of $T_0$, we get $Y$ at $D$ and $T_0e$ at $e$. We want to use one unknown for the pair $(J,T_0e)$. To do so we have to add a row to each of the two groups of four in the comparison table.

Recall that $T_0$ ends in zero in the construction from an accepting list. It has no consecutive zeros, since the only possible columns of zeros in $F$ are 1, 7 and the tile columns.

Put $U=1^{W-1}T_0$. In place of $J$ take a single unknown $J^*$ for $(J,J_0)$. Add the following rows at the ends of the first and second groups, respectively.
\[
                        [U,J_0,1^{W-2}T_0],\qquad [J_0,U,U].
\]
Thus the first group has middle column $J^*$ and the second has first column $J^*$. We never need either factor separately. On an accepting list take $J_0=T_0e$. The second row works since the last two words agree and all three have the same length. In the first row append a zero on the third path. The last bits now all agree. At every earlier position at least one of the outside words has a one since $T_0$ has no consecutive zeros.

Use the unknown $X_0$ in $X=1^KuvX_0$ throughout. For the three pairs require
\[
\begin{aligned}
             \mathcal H(a)&=(B_0,T_0), & \mathcal H(e)&=J^*,\\
             \mathcal H(T)&=((Z_*,X_0),Z_1), & \mathcal H(D)&=(Z_2,Y).
\end{aligned}
\]
Here $Z_*,Z_1,Z_2$ are three new unknowns. Given an accepting list, put a hole at the end of each of the four words $R,A_M,A_P,A$ in $B_0$ and at the end of $T_0$. This gives all five extensions at $e$, gives $AT=X_0$ at $T$ and gives $Y$ at $D$.

Conversely, since $a$ is a sum, the outer product in $\mathcal H(a)$ and the outer product in $B_0$ must belong to $\mathcal H$. Reading the factors gives $B_0\xrightarrow{a,e}J$, $A\xrightarrow{a,T}X_0$ and $T_0\xrightarrow{a,D}Y$. We can ignore the two added rows.

Write $L_{ij},R_{ij}$ for the two sides of the replacement for $ij$, where $ij=ac,bc,ab$. At $ac$ we can prescribe one more value, $W'$ at $b$, as we saw in constructing the comparisons. This saves one unknown.

\leavevmode\phantomsection\label{seq:unknowncount}Take the product of the four contexts as in Levy and Veanes \cite[Theorem~9]{LV}, with bracketing $(((ac,bc),ab),\mathcal H)$. Call the combined context $\mathcal G$ to distinguish it from the term $G(U)$ used to combine columns. The six equations are
\[
\begin{aligned}
 \mathcal G(a)&=(((L_{ac},\bullet),L_{ab}),(B_0,T_0)), & \mathcal G(D)&=(\bullet,(Z_2,Y)),\\
 \mathcal G(c)&=(((R_{ac},R_{bc}),\bullet),\bullet), & \mathcal G(T)&=(\bullet,((Z_*,X_0),Z_1)),\\
 \mathcal G(e)&=(\bullet,J^*), & \mathcal G(b)&=(((W',L_{bc}),R_{ab}),\bullet).
\end{aligned}
\]
Each $\bullet$ stands for a different new unknown term. This gives $12+3+7=22$ unknowns.

Given an accepting list, put at each $\bullet$ the value of the corresponding factor or subproduct. Conversely, since the arguments are sums, the product signs leading to the four factors belong to $\mathcal G$ itself, as we see already at $a$. Reading the factors gives all the required tests.

The six arguments have distinct positive values whatever natural numbers we assign to the unknowns. The values of $a,b$ are 1 and 13. Each list entry with digit of value $j$ and tail of value $l$ has value $j+4+8l$. Thus $e$ has value 5 modulo 8 and $c,D,T$ have value 1 modulo 8. All four values exceed 13. Now $D$ starts with $110$ whereas $c,T$ start with $111$. Cancel the first two ones and compare the remaining values modulo 8. Finally $c$ has just $K$ ones followed by $a$, whereas $T$ starts with at least $K+1$ ones. Indeed the first row of $\widehat z$ consists of ones, column 0 of row 1 is also marked and the erasures begin later. Thus $T$ has greater value than $c$.

\phantomsection\label{tiles:common}Put the equation at $a$ first and the one at $b$ last. Omit the equation at $b$. We can take $\mathcal G$ constant. Take all eight initial unknowns equal to $a$. Put $J^*=(B_0,T_0)$, $Z_2=B_0$, $Z_1=T_0$ and let $Z_*$ be the first factor of $B_0$. Its second factor is $A$, now equal to $X_0$. Thus $\mathcal H$ can have the constant value $(B_0,T_0)$.

Take $V=G(\mathcal L)$ and $W'=I'=a$. Then $L_{ac}=R_{ac}=V$. The only values still prescribed for $bc$ and $ab$ are $R_{bc}$ and $L_{ab}$ respectively. Thus we can fill in the missing factors and subproducts to make each of the five right sides equal to
\[
                   (((V,R_{bc}),L_{ab}),(B_0,T_0)).
\]
Only $D$ and $L_{bc}$ depend on the input. The constant context $\mathcal G$ ignores $D$, and $L_{bc}$, which contains $X$, occurs only in the omitted equation at $b$. Thus the same assignment and context work for all inputs. This proves the lemma with $\alpha=a$ and $\beta=b$.
\end{proof}

\clearpage
\section{Recovering the six instances in a proof sequence}\label{seq:reverse}

We prove Lemma~\ref{seq:extract}. Recall the list $T_0,\ldots,T_{13}$ in Section~\ref{seq:construction}, with $p=13$, $b=12+\epsilon$ and $d=q$. Consider $k=112$. The 13 conjunctions, the 12 universal quantifiers on conjunctions and the 22 existential quantifiers force $13+12+22=47$ lines. Counting one use of each gives 94 lines. One detachment can serve as two uses, but each time this happens we can count another line elsewhere. We need one more line for the last conjunction and another for an axiom ending in a negated equality. This leaves 16 lines. We get the same 16 for every $k$.

We give two counts for the same 16 lines. A formula is on a \emph{separate line} if it is the entire formula on that line. The first time we want six entries on separate lines with different right sides. We do not yet ask that the six entries come from a single choice of terms for the unknowns. Each costs two lines, the entry and an axiom. With only four lines left we can force a universal premise. This premise and a line leading to it take two more lines, and one application of 9 brings the count to 15.

Why count again? It takes at least two more lines to prevent us from recovering the six entries for a single choice of terms. Thus we can start over with these six entries. We will show that all six must come from the same universal premise.

Most of the work is in the first count. Reading a proof backwards, how far can we get if we have a conjunction but only one of its conjuncts on a separate line? The example after Lemma~\ref{seq:strict} shows how we use the order of the entries. Lemma~\ref{seq:test} gives the finite calculation. We defer the proof of Lemma~\ref{seq:strict} to Section~\ref{seq:missing}.

\subsection{Conjunctions and quantifiers}\label{seq:count}

Use the notation of Section~\ref{seq:construction}. We index the conjunctions by $1\le i\le p=13$. In particular $W_0=P_2$ is an entry, and the first conjunction is $C_1=P_2\land P_3$. Take any shortest proof of $F_n$ with at most $k$ lines and choose any justification for each line. No formula occurs twice. We first account for the $3p+b+2d$ lines used to combine the entries of the list. We then show that we need at least $17$ more lines, with equality only if the equations have a solution.

The \emph{shape} of a formula is obtained by replacing all atoms by a single symbol and omitting variable names on quantifiers. We retain whether each quantifier is vacuous. Free substitution preserves shape since it leaves bound occurrences unchanged and does not introduce any new ones. In referring to a formula by its shape we allow the terms and variable names to vary. In particular we write $P$ for the shape of $P(t,r)$, and similarly for $V$ and $R$. Write $Q$ for the shape of a negated equality.

\begin{lemma}\label{seq:required}
For $1\le i\le p$ the proof contains an axiom 3 of shape $A_i\to(T_i\to C_i)$. For $1\le i\le b$ it contains an application of 9 with conclusion of shape $D\to W_i$ for some $D$. For each of the $d$ existential quantifiers in $F_n$ it contains an axiom 11 whose consequent has the shape of that quantifier with its scope.
\end{lemma}

\begin{proof}
Fix the shape of $C_i$, of $W_i$ with $1\le i\le b$ or of an existential subformula of $F_n$. Evaluate formulas in the natural numbers with one change. Give every formula of the chosen shape the value false for every assignment. This makes $F_n$ false. Since shape is preserved by free substitution, substituting a term still has the same effect as assigning its value to the variable.

Modus ponens preserves truth and rule 12 preserves validity since making an existential antecedent false can only help. Rule 9 preserves validity unless it introduces the chosen shape. To check the axioms, first evaluate the formulas substituted for $A,B,C$ by the new rule, using ordinary operations at the displayed symbols of each schema. The result is valid by the substitution property. In particular, in 13 we can apply induction in the natural numbers to the set of values of $x$ for which $A(x)$ is true in the new evaluation. Changing only negative occurrences to false preserves validity, where the outermost sign is positive and we reverse sign at negations and on entering the antecedent of an implication. The only positive conjunction and existential quantifier displayed in the schemata are in 3 and 11. There is no positive universal quantifier.

Since $F_n$ is invalid in the new evaluation, we can start at $F_n$ and go back to an invalid premise as long as one exists. We must stop at an axiom or an application of 9 of the indicated kind.
\end{proof}

For each shape in Lemma~\ref{seq:required}, choose one such path of invalid formulas, \emph{mark} the line where we stopped and \emph{count} the first inference on the path from this line to $F_n$. There is such an inference since the marked line is an implication. Its conclusion contains the chosen shape, since it is invalid in the new evaluation and valid in the ordinary one.

Denote the marked lines for $C_i,W_i$ by $I_i,L_i$, respectively, and those for the existential quantifiers by $K_1,\ldots,K_d$. These $p+b+d$ lines have distinct shapes since their final conjunctions or quantifiers have different shapes. No counted inference is marked. Indeed the only marked inferences are applications of 9 with premise of shape $D\to C_i$, and no marked line has this shape. Call a line \emph{free} if it is neither marked nor the conclusion of a counted inference.

We will now trace lines back in a different way. At each detachment follow the implication premise, and at 9 and 12 follow the only premise. This gives a path back to an axiom.

We say that a formula \emph{ends in} $D$ if deleting zero or more outer antecedents leaves $D$. After deleting all the outer antecedents we obtain its \emph{tail}. Detachment and 12 preserve the tail. Rule 9 puts a universal quantifier on the immediate consequent. Thus the trace of a line with a conjunction or an existential formula as tail uses no 9. If the tail has shape $W_i$, the trace can use 9 only to quantify a formula of shape $C_i$.

For $1\le i\le b$ put the lines with tails of shape $C_i$ or a universal quantification of a conjunction of shape $C_i$ in group $i$. Here we allow either kind of universal quantifier, vacuous or nonvacuous. These groups are disjoint and tracing stays in the same group. A double count is possible only when we detach a marked line from $L_i$ for some $i$. Indeed both antecedents of $I_i$ and the antecedent of $K_j$ are nonimplicational.

\begin{lemma}\label{seq:groups}
If a detachment from $L_i$ is counted twice, the trace of the premise of the 9 giving $L_i$ contains a free axiom and a free inference whose conclusion is an implication with the same tail as this axiom. If group $i$ has no free line, the proof contains the left conjunct in $I_i$ as a separate line. Moreover, any line of shape $W_i$ in such a group is obtained by the four lines in Section~\ref{seq:construction} with exactly the two conjuncts from $I_i$.
\end{lemma}

\begin{proof}
Suppose first that group $i$ has no free line. Trace $L_i$ back to an axiom. It must be $I_i$, the only marked axiom in this group. Write $I_i$ as $A\to(T\to C)$, where $C=A\land T$. To reach the premise of the 9 giving $L_i$ we must first detach $A$. If we use 12 on $I_i$ first, we must detach an existential formula from an unmarked implication, which would be free. Applying 12 after detaching $A$ would itself be free. Thus the first three lines used to form $W_i$ in Section~\ref{seq:construction} are forced.

The same argument applies to the trace of any line of shape $W_i$. It must pass through $L_i$, since another 9 giving a consequent of shape $W_i$ would be free. Applying 12 to $L_i$ would again require a free detachment. Thus we detach $T$ from $L_i$. Both detachments must be the uses counted for $I_i,L_i$, since neither $A$ nor $T$ has marked shape. No conjunction of shape $C_i$ can occur as a separate line. It would have to come from $I_i$, and detaching $T$ before applying 9 would be free.

Now suppose that a detachment from $L_i$ is counted twice. The antecedent $Z$ of $L_i$ is then a marked line. Trace the premise $Z\to D$ of the 9 giving $L_i$, where $D$ has shape $C_i$. The trace cannot pass through $I_i$, whose second antecedent has shape $T_i$, since 12 can only give an existential antecedent. Thus the axiom at the start of this trace is free. All lines on this trace are implications with tail $D$.

If the trace has no free inference, it consists entirely of detachments of marked lines from this axiom. Indeed all the implication premises on the trace are unmarked, so an application of 12 would be free and each detachment must be counted for its other premise.

This is impossible. Postulates 4, 8, 10 and 13 have nonimplicational first antecedents. In 6 the disjunction would have to be $Z$ or be detached. In 3 the first conjunct would have to be detached, but it has shape $A_i$ and cannot be marked. For 1a the first detachment would require a marked line with tail $C_i$, necessarily $I_i$. After the second detachment we would be back at the formula of $I_i$, whose first antecedent is nonimplicational. For 1b the second detachment requires $A\to(B\to C)$ with tail $C_i$, again necessarily $I_i$. But then $A$ has shape $A_i$ and $C$ has shape $C_i$, so $A$ cannot be $Z$. No other axiom has the required tail.
\end{proof}

For each double count with implication premise $L_i$ set aside the axiom at the start of the trace giving $L_i$. If there are $u$ double counts, the $p+b+d$ marked lines have $p+b+d-u$ distinct counted uses, and the $u$ axioms set aside belong to different groups. This accounts for $2(p+b+d)$ distinct lines in all. Call the free lines still available \emph{remaining lines}. There are at most $k-2(p+b+d)=18-\epsilon$. Call a group with no free lines \emph{clean}. Each other group has at least one remaining line since at most one detachment is counted for each $L_i$.

We can also set aside an axiom with tail of shape $Q$. Make every equality true, interpret the propositional connectives as usual and give each quantification the value of its scope, except that a universal quantification of a negated equality is always true. Substitution preserves this value since the evaluation ignores the terms and variable names. Thus 11 holds, and 13 holds by its base case. Rule 9 preserves truth since universal quantification can only increase the value. The only axioms which can fail are 15 and instances of 10 with a negated equality as scope. Some such axiom must occur since $R$ and hence $F_n$ are false. It cannot be marked, counted or set aside for a double count. Exclude it from the remaining lines, leaving at most 16 for odd $k$ and 17 for even $k$. For even $k$ we will reserve one of the 17 for the last conjunction, again leaving 16.

\subsection{Recovering the entries}\label{seq:recover}

For the moment consider only positions 0 through $b$. Given an instance of $W_b$, we could read off these entries in reverse order if all the groups were clean. How many entries can we recover if we allow 16 remaining lines?

One way to avoid writing down a conjunct is to use 12 and detach it with an existential quantifier in front. Put $e=1$ if some line consists of one or more existential quantifiers in front of a formula of shape $T_i$ for some $i$, and $e=0$ otherwise. All $T_i$ have shape $P$. Only in the first group does the left conjunct also have shape $P$. If $e=1$ and group 1 is not clean, discard positions 0 and 1 for now and put $\delta=1$. Otherwise put $\delta=0$.

\begin{lemma}\label{seq:breaks}
Among the groups through $b$ still under consideration we can choose a set of \emph{breaks} so that no break is clean and the following hold.
\begin{enumerate}
\item If group $i$ is not a break and $\forall y\,(A\land T)$ occurs as a line of shape $W_i$, then $A$ occurs as a separate line. So does $T$ if group $i$ is clean or $e=0$.
\item If there are $h$ breaks and $s$ other groups which are not clean, we need at least $2h+s+2e+\delta$ remaining lines. None of these lines has tail of shape $Q$, $P$, an atom, an existential subformula of $F_n$ or a universal quantification of a formula of shape $P$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $e=1$, the existential line in its definition and the axiom on its trace cost two remaining lines outside the groups. The line itself contains no shape from Lemma~\ref{seq:required} and is not an axiom. The axiom has this line as its tail, so it too is free. If $\delta=1$, charge one remaining line in the discarded group.

Among the groups still under consideration take a break at each one with at least two remaining lines. What if group $i$ has just one? Take a break if some line of shape $W_i$ traces to an axiom other than $I_i$ or lacks its left conjunct as a separate line. We must find a second line outside the groups for each such break.

If a line of shape $W_i$ traces to $I_i$, any missing conjunct must have been detached with one or more existential quantifiers in front, by 12. For a missing right conjunct this gives $e=1$. For a missing left conjunct trace the prefixed conjunct to a free axiom outside the groups. The tail of this axiom determines $i$ since the shapes $A_i$ are distinct. We must have $i\ge2$ since otherwise $e=1$ and we would have discarded group 1. Removing the existential quantifiers from the tail leaves a formula of shape $W_{i-1}$. This distinguishes it both from the tails charged for $e=1$ and from the existential subformulas of $F_n$, which give $B_n$.

Suppose now that a line of shape $W_i$ traces to an axiom $M$ other than $I_i$. Then $M$ is free. There can be only one free axiom in this group. Indeed at most one axiom can be set aside, and if we set one aside, the free inference in Lemma~\ref{seq:groups} uses up the one remaining line. Thus either $M$ itself is the remaining line, or $M$ was set aside for a double count with major premise $L_i$ and the remaining line is an implication with the same tail as $M$. In particular no other 9 giving a universal quantification of a conjunction of shape $C_i$ is possible, since its premise could not be marked.

If $M$ already has tail of shape $W_i$, we can therefore use only detachments of marked lines to reach our line. In 1a the second detachment would repeat the first minor. In 1b the second minor has at least two antecedents and ends in the given universal formula, whereas the only possible mark $L_i$ has just one antecedent. All other possibilities require a nonimplicational minor.

Thus $M$ has tail $C$ of shape $C_i$ and our trace uses $L_i$. Write the premise of $L_i$ as $Z\to C$. Before this 9 all the major premises on the trace are unmarked. Hence a detachment with an unmarked minor is free, as is any use of 12. But a 12 would use up the only possible free inference, so $M$ would have been set aside and $Z$ would be marked. The existential antecedent introduced by 12 cannot be $Z$, and detaching it would require a second free inference. Nor can we use 12 after the 9 since detaching the existential formula would require a free inference off the trace leading to $L_i$. Thus we detach $Z$ from $L_i$.

The outer antecedents of $M$ are just the minors detached before the 9 followed by $Z$.

At most one minor is unmarked. If it precedes $Z$ it uses the only free inference, so $Z$ is marked by the double count. We count all earlier detachments for their minors.

In 3 both minors would be unmarked. In 6 the disjunction is unmarked, and we cannot count both earlier detachments for their minors since only $I_i$ can be marked with tail $C$. In 1a the second detachment repeats the first minor unless we apply 9 before it. Then the first minor is $C$. Detaching $C$ is free, but getting $C$ already takes a free inference. Indeed it cannot come from $M$ without first using $C$ or applying 12 to an unmarked line. Starting at $I_i$, the detachment of the second conjunct would be free.

In 1b the first three minors are
\[
                     B\to D,\qquad B\to(D\to R),\qquad B,
\]
where $R$ ends in $C$. If the second minor is marked it is $I_i$. Then $B$ is nonimplicational and $D$ has shape $P$, so neither the first nor the third minor is marked.

If the second minor is unmarked then $B$ is marked. We have no earlier free inference with tail $C$. Can $M$ give the second minor? If $R$ has $t$ outer antecedents, $M$ has $t+3$ and the second minor has $t+2$. Rule 9 would give a universal tail and 12 preserves the count. The one detachment leaves $B\to(D\to R)$ as first antecedent, too long to be $B$ even before any use of 12 on it. Thus the second minor comes from $I_i$. To keep at least two antecedents we could only apply 12, leaving the first antecedent nonimplicational.

Thus $M=G\to D$ is 4, 8, 10 or 13. The nonimplicational $G$ is the only unmarked minor, and $D$ ends in $C$ with all its outer antecedents marked. We will charge a line with tail $G$.

There are at most two possible shapes for $C$ given $G$. For 8 and 10 take the tail after the double negation or universal quantifier. For 13 take the tail of the left conjunct and for 4 the tail of one of the conjuncts. Free substitution preserves these shapes. A conjunction $G$ cannot have shape $C_j$, since neither conjunct of $C_j$ can end in a conjunction. The only other way $G$ could be in a group is in 10 if $G$ is a universal quantification of a conjunction of shape $C_i$. Then $D=C$ and $Z=G$ is unmarked. Thus $M$ was not set aside for a double count and uses up the one remaining line in the group. The earlier line $G$ would have to come from $L_i$ too, requiring $G$ itself as an earlier minor.

Trace $G$ to an axiom or a 9 with tail $G$. This line is free. Indeed in 10 the body of $G$ ends in a conjunction of shape $C_i$ and starts with an antecedent of marked shape. Thus $G$ is not a universal quantification of a formula of shape $P$, and a 9 giving it cannot have $I_i$ as premise, since the immediate consequent of $I_i$ starts with an antecedent of shape $T_i$.

Two charges can coincide only for the same $G$. To serve two indices $G$ must be a conjunction used for both projections in 4, since in 13 its right conjunct is universal and its left conjunct determines the index. Neither projected conjunct can be marked since each ends in the corresponding conjunction and has only marked antecedents, if any. Such a $G$ costs both a free axiom and a free inference. Charge the axiom to the left projection and the inference to the right. Indeed without a free inference the trace of $G$ from an axiom would use only detachments of marked lines. In 3 both conjuncts would have to be marked. In 1a and 1b a marked line would need tail $G$, and all other possibilities require a nonimplicational minor. This proves the count.
\end{proof}

\subsubsection*{The last conjunction when $k$ is even}

When $k$ is odd we already have a group for each conjunction. Suppose $k$ is even, so $B_n=C_{13}$. There is no $L_{13}$. We need to count one more line, corresponding to the last detachment in our three-line proof of $C_{13}$ from its conjuncts. We must do this even if the proof never writes down a formula of shape $C_{13}$ by itself.

Call a tail \emph{final} if it has shape $C_{13}$ with zero or more existential quantifiers in front, vacuous or not. Let $Z$ consist of the remaining lines with final tail. These are all the free lines with such tails. None was used in Lemma~\ref{seq:breaks}. In particular a charge for a missing left conjunct there, after removal of the existential quantifiers, gives $W_i$ with $i<12$. The only marks with final tail are $I_{13}$ and the $K_j$, all with nonimplicational first antecedent.

\begin{lemma}\label{seq:bare}
We can reserve one line in $Z$. For position 13 we have the following alternatives.
\begin{enumerate}
\item We can charge two more lines for a break, disjoint from the charges in Lemma~\ref{seq:breaks} and with the same exclusions on their tails except for final tails.
\item A line of shape $C_{13}$ occurs. Every such line $A\land T$ comes from $I_{13}$, with $A$ and either $T$ or $T$ with an existential prefix occurring earlier. At most one line in $Z$ has an existential tail. If just one line in $Z$ has tail of shape $C_{13}$, both conjuncts occur earlier and $I_{13}$ is the only axiom 3 displaying this shape.
\end{enumerate}
Moreover, if a line of shape $C_{13}$ is counted, at least two remaining implications have this very line as tail.
\end{lemma}

\begin{proof}
Consider any line $H$ of shape $C_{13}$. If there is none, take the first line $H$ consisting of one or more existential quantifiers in front of this shape. Such a line exists since $F_n$ is one. Its trace cannot start with a $K_j$, since we would have to detach an earlier line with final tail, even if we used 12.

First suppose the trace starts with $I_{13}$. Then $H=A\land T$ and we detach the two conjuncts in order, possibly with existential prefixes. The last detachment is free since the major is unmarked and the minor is nonimplicational. This gives the reserve. With just one free line of this tail neither prefix is possible. A use of 12 on $I_{13}$ would require a free detachment of the prefixed $A$, and a use of 12 after the first detachment would itself be free. Another axiom 3 for this shape would also be free.

If the first detachment uses $A$ with an existential prefix, both detachments give lines in $Z$. The trace of the prefixed $A$ gives a free axiom outside $Z$. This tail has shape $W_{12}$ after removal of its existential prefix, so it was unavailable for every earlier charge. We can therefore take a break. Three lines in $Z$ always suffice for a break. Thus if all the lines in question come from $I_{13}$ we are done.

Suppose now that the starting axiom $M$ for $H$ is unmarked. We claim that it gives a break. The axiom is in $Z$ and all majors on the trace are unmarked. At least one inference on the trace is free. Otherwise we use only detachments of marked lines. In 3 neither conjunct of $H$ can be marked. In 1a the second detachment would repeat the first minor. In 1b the second minor would require a mark with final tail and at least two antecedents. This forces $I_{13}$, whose nonimplicational first antecedent must later be detached. In 6 we must detach a disjunction. Each of 4, 8, 10, 11 and 13 requires a nonimplicational minor. This proves the claim about counted lines also, since if $H$ is counted the free inference gives an earlier implication with tail $H$.

Suppose $Z$ has only two lines. We cannot have used 12 on the trace since detaching the resulting existential minor would cost another free inference. Thus just one minor is unmarked. As in Lemma~\ref{seq:breaks} this excludes 3 and 6. In 6 the disjunction is unmarked, and the first two minors have tail $H$, so at most one of their uses can be counted. In 1a the second detachment repeats the first minor. In 11 the minor would be an earlier line with final tail.

Repeat the argument for 1b with minors $B\to D$, $B\to(D\to R)$ and $B$. If the second is marked, it can only be $I_{13}$, again leaving both the first and third unmarked. Otherwise $B$ is marked. As in Lemma~\ref{seq:breaks}, one detachment from $M$ leaves too long a first antecedent to give the second minor. We have no other free axiom or earlier free inference with tail $H$. But the only mark with final tail and at least two antecedents is $I_{13}$, whose first antecedent stays nonimplicational even under 12.

Thus $M=G\to D$ is one of 4, 8, 10 and 13. Detaching $G$ is free, so $D$ ends in $H$ with all its antecedents marked. We charge one more line by tracing $G$ as in Lemma~\ref{seq:breaks}. Here are the details that ensure the charges are distinct.

For 8 the double negation and for 13 the left conjunct determine the final shape. The axiom on the trace is free and could not have been used earlier. In 13 the right conjunct is universal, so it cannot give an earlier charge by 4. For 4 neither $D$ nor $G$ is marked and $G$ is outside the groups, since neither conjunct of any $C_i$ has a final tail. Only the other conjunct of $G$ can determine an earlier charge. As in Lemma~\ref{seq:breaks}, $G$ costs an axiom and a free inference because $D$ is unmarked. This leaves one line for us.

For 10 the body of $G$ has the shape of $D$. Trace $G$ to an axiom or a 9 with tail $G$. It cannot be an earlier charge, since the body ends in a final shape. The axiom is free. A 9 is free unless its premise is marked. No $I_i$ works since its immediate consequent begins with a nonimplicational antecedent, and no $L_i$ works since its consequent is universal. A $K_j$ would require $H$ to have an existential prefix. But to obtain $G$ from this 9 we would need to detach the antecedent of $K_j$, possibly with further existential quantifiers. This gives a separate line with final tail before $H$, a contradiction.
\end{proof}

Here is the convention we will use for the count. Keep all lines of $Z$. If the first alternative of Lemma~\ref{seq:bare} required a line outside $Z$, keep that line also. Make these choices before testing any entries. Reserve one line in $Z$. If there are at least two lines left take a break at 13. If one is left charge it and call 13 imperfect. If none is left call 13 clean. Thus at a clean position 13 both conjuncts occur earlier, and at an imperfect position we can recover at least the left conjunct. In both cases the second alternative of Lemma~\ref{seq:bare} applies.

\subsubsection*{Distinguishing the entries}

We do not yet know the terms in any of the lines given by Lemma~\ref{seq:breaks}. For example, what prevents one line from doing duty for all six $P_i$'s? We show that we can distinguish entries by looking at a single conjunction. In an entry $\forall z\,((t=r)\to R')$ of shape $P$ we call $r$ the \emph{right side}.

Give positions 1 through $b$ still in the list the designation of their groups. Include position 13 in the counts $h,s$ in the even case according to Lemma~\ref{seq:bare}. Call the $s$ positions that are neither clean nor breaks \emph{imperfect}. If position 0 is still in the list call it clean.

At a clean position $j$ \emph{test} the earlier positions back to but excluding the last break, or to the beginning of the remaining list if there is no break. For now, when $e=1$ omit the imperfect positions. For example, if positions 0 through 5 are clean, the test at 5 gives the symbols $2,3,1,4,5$ at positions 0 through 4 in the table of Section~\ref{seq:construction}.

For each distinct symbol in one test we claim that the proof contains a line of shape $P$, with different right sides for different symbols. A single line may serve several occurrences of the same symbol.

The test at 0 is empty. For a clean $j$ with $1\le j\le13$, write $I_j=A\to(T\to A\land T)$. By Lemma~\ref{seq:groups} or~\ref{seq:bare}, $A$ occurs as a line. Its shape is $W_{j-1}$. Read backwards by Lemma~\ref{seq:breaks}, stopping at a break or at the beginning of the remaining list. At each step we get the left conjunct, so we can continue even when we omit the right conjunct. We get the right conjunct at every position tested except 0, where we get the entry as a left conjunct. The terms in the recovered entries are exactly those in $A$.

In fact there is an assignment under which all these right sides have the values prescribed by the original list for some choice of the unknowns. In particular the right sides for different symbols are different terms. At this assignment only symbol 1 can have right side of value 1 and only symbol 6 can have right side of value 13.

To see this, consider a conjunction of shape $C_j$. List the right sides in positions 0 through $j$, including the discarded positions. In addition to requiring both conjuncts to be true, require that no single assignment to the unknowns in $F_n$ give this same list of values. The quantifiers above these terms within the conjunction are vacuous, so this evaluation commutes with free substitution.

In $F_n$ the additional condition always fails. As in Lemma~\ref{seq:required}, some axiom 3 displaying a conjunction of shape $C_j$ must fail. It must be $I_j$, since any other such axiom would be free in group $j$, and in the even case at $j=13$ we have Lemma~\ref{seq:bare}. At an assignment where $I_j$ fails, both $A$ and $T$ are true. Thus the additional condition fails and the two lists agree for some choice of values, as claimed.

\subsubsection*{The last test}

A test at $j$ compares the terms in $I_j$ with those in $F_n$ at one assignment. We can do better if we get past the existential quantifiers of $F_n$.

Put one more position, numbered 14, just past the end of the list. For odd $k$ count the free lines whose tails consist of one or more existential quantifiers in front of a universal quantification of a conjunction of depth at least 27, counting the universal quantifier. Here depth counts the number of times we can pass to the scope of a quantifier or the left side of a conjunction before meeting any other connective or an atom. In particular $W_{13}$ has depth $2\cdot13+1=27$. These are remaining lines and none was charged in Lemma~\ref{seq:breaks}, since any charge there with an existential prefix is for an entry or a left conjunct, of depth at most 25 after the prefix.

For odd $k$ call position 14 clean if there is at most one such line. Otherwise call it imperfect. For even $k$ call 14 clean. In this case a break at 13 makes the test at 14 empty. If 13 is not a break, Lemma~\ref{seq:bare} gives at most one free line whose tail consists of one or more existential quantifiers in front of a formula of shape $C_{13}$. In either parity put $g=0$ if 14 is clean. If 14 is imperfect increase $s$ by one and put $g=1$ to account for the second line.

\begin{lemma}\label{seq:lasttest}
If at most one free line has a tail consisting of one or more existential quantifiers in front of a formula of shape $B_n$, the proof contains an instance of $B_n$ as a line, with a single choice of terms for the unknowns.
\end{lemma}

\begin{proof}
We claim that if $H=\exists x\,A(x)$ occurs as a line and has the shape of an existential subformula of $F_n$, then $A(t)$ occurs as a line for some $t$ free for $x$. Starting at $H$, follow the major premise backwards as long as the minor premise is marked. Every line we reach has tail $H$. None can have been obtained by 9, and 12 would require us to detach an existential formula, which cannot be marked.

No axiom can give $H$ by detaching only marked lines. In 1a the first minor would be marked with tail $H$, so it would have to be a marked 11. After the second detachment we would be back at this implication, whose antecedent is not an implication and hence cannot be marked. In 1b the second minor would be marked with tail $H$ and have at least two antecedents, whereas a marked 11 has only one. In 6 we would have to detach a disjunction. Postulates 4, 8, 10 and 13 all require a nonimplicational first minor. So does 11 here since $A(x)$ starts with a quantifier or a conjunction.

Thus we reach a detachment with unmarked minor. If its major is marked, it is an instance of 11 with consequent $H$, proving the claim. Otherwise this detachment is free, using up our one line. Consider all earlier lines whose tails have one or more existential quantifiers in front of a formula of the shape of $B_n$. Each is a marked 11, a detachment from a marked 11 or an application of 12 to a marked 11. To see this, take the earliest exception. It must be counted, so one of its premises is marked. A detachment from 11 leaves an existential formula, and after 12 neither another 12 nor detaching the existential minor could be counted.

Consequently the unmarked major was obtained by 12 from a marked 11. For some $y,t$ the two lines are
\[
                A(t)\to H,\qquad \exists y\,A(t)\to H.
\]
The minor $\exists y\,A(t)$ also has a tail of this kind, so it must have been obtained by detachment from a marked 11. It has the same number of initial existential quantifiers as $H$, since substitution preserves shape. We marked only one 11 at each such depth, so it was obtained from the very same axiom. Its earlier detachment already gives the required line $A(t)$.

Starting at $F_n$ we can now remove all $d$ existential quantifiers and obtain an instance of $B_n$. We can make the substitutions simultaneously. Give any unused variable the witness 0. For each variable that occurs, free substitution prevents its witness from containing any variable whose quantifier we have yet to remove.
\end{proof}

For a nonempty test at 14 read the preceding entries from this instance of $B_n$ as before. Now for \emph{every} assignment to the variables in the right sides we get the values prescribed by the original list, since it suffices to give the unknowns the values of the substituted terms. In particular the right sides for 1 and 6, when present, always have values 1 and 13 respectively.

\subsubsection*{Counting the implications}

For any term $r$, collect all lines ending in a formula
\[
                           t=r\to R'
\]
of shape $V$ or in a vacuous universal quantification of such a formula. The terms $t$ and formulas $R'$ can vary within a collection. Here $R'$ has the shape of $R$. Different terms $r$ give disjoint collections. Tracing backwards stays in the same collection. At a detachment the major premise has one more antecedent. Rule 12 cannot have introduced the atomic antecedent $t=r$, and the only 9 we can meet puts the vacuous quantifier on $t=r\to R'$.

For each distinct symbol given by one test choose a corresponding line of shape $P$. Their right sides are distinct. Each of the corresponding collections costs at least two remaining lines. One is the chosen line, which contains none of the shapes in Lemma~\ref{seq:required}. The other is the axiom at the start of its trace. This is a different line since no axiom has shape $P$. Both lines have tails of shape $P$ or $Q$, so neither was charged in Lemma~\ref{seq:breaks}, in Lemma~\ref{seq:bare} or at position 14. Neither can be the axiom with tail of shape $Q$ set aside earlier. The only possible antecedent of that axiom is universally quantified, while $V$ has an atomic antecedent.

Partition the natural numbers into
\[
               \{1\},\qquad \{13\},\qquad \N\setminus\{1,13\}.
\]
Each of the original six right sides $r_i$ stays in one class, no matter what values we give the variables. Indeed $\alpha$ and $\beta$ have values 1 and 13, and the other four always avoid both. Thus the same is true for the right sides given by the test at 14.

\begin{lemma}\label{seq:classes}
For each class there is an application of 9 giving $D\to P'$ with $P'$ of shape $P$ whose right side takes a value in this class at some assignment.
\end{lemma}

\begin{proof}
Fix one class. Make every formula $\forall z\,((t=r)\to R')$ of shape $P$ false whenever the value of $r$ belongs to this class. The quantifier is vacuous, so the new evaluation still commutes with free substitution. It makes $F_n$ false since every choice of values for the unknowns gives an entry in this class.

Go back from $F_n$ to an invalid premise as long as possible. By the proof of Lemma~\ref{seq:required} we stop at an application of 9 giving $D\to\forall z\,((t=r)\to R')$. Since its premise is valid, this application can fail only if the value of $r$ belongs to our class for some assignment.
\end{proof}

Put $m=2h+s+g+2e+\delta$. We have charged $m$ of our 16 lines, all with tails other than $P$, $Q$ and atoms. How many more lines of this kind do we have? Write $w$ for this number, putting $w=4$ if there are four or more. We exclude the reserve for even $k$ from the 16 lines. When $w\le3$, among the $w$ lines keep those specified for the last conjunction for even $k$, or for testing position 14 for odd $k$. Call the rest \emph{spare}.

\begin{lemma}\label{seq:vac}
If $w\le1$ we can include the imperfect positions in every test.
\end{lemma}

\begin{proof}
For $e=0$ this follows from Lemmas~\ref{seq:breaks} and~\ref{seq:bare}. Suppose $e=1$. What prevents us from reading a right conjunct $T$ at an imperfect position? The trace goes back to $I_i$ by our choice of breaks. This holds also at position 13 for even $k$ by Lemma~\ref{seq:bare}. But we might have detached $T$ with an existential prefix. Each quantifier added by 12 is vacuous since its variable cannot be free in the consequent, which ends in $A\land T$ or a vacuous universal quantification of $A\land T$.

Call a tail consisting of an entry with a nonempty existential prefix an $E$-tail. No mark has such a tail. We charged just two remaining lines with $E$-tails, both for $e$. Thus we have at most three remaining lines in all with $E$-tails or counted in $w$.

Suppose $Y=\exists x\,B$ occurs separately with an $E$-tail and with the outer quantifier vacuous. It suffices to show that the entry under this prefix occurs separately. There is no second line consisting of an entry with a nonempty existential prefix. Each such line would cost two remaining lines with its own tail by Lemma~\ref{seq:breaks}.

Trace $Y$ back to an axiom $M$. If $M$ is 11 we detached $B$ itself, possibly with an existential prefix. By the preceding count we must have detached the bare entry.

In all other cases we need $M$ and at least one free detachment. Indeed all majors on the trace are unmarked. In 1a the first minor ends in $Y$, in 1b the second does and in 6 both of the first two do. In 4, 8, 10 and 13 the first minor is nonimplicational. All these minors are unmarked, even if we put existential quantifiers in front.

Could we use 12 on this trace? The three lines would be $M$, the 12 and the detachment of the existential minor. This uses up the extra line in $w$. There is no other unmarked minor, ruling out 6. In 1a and 1b this minor has a prefix on a formula ending in $Y$. A prefix on $Y$ is impossible. A prefix on an implication needs a free axiom with this new tail, for which there is no charge. The same holds for a prefix on the first minor in 4, 8, 10 or 13. In 4 and 13 the conjunction has a side ending in the shape of $Y$, so has none of the shapes $C_i$. In 8 we have a double negation, and in 10 a universal formula whose body ends in the shape of $Y$.

Without 12, the second detachment in 1a repeats the first minor. In 6 all three detachments are free, giving four lines including $M$. In 1b the first three minors are $Z\to D$, $Z\to(D\to U)$ and $Z$, where $U$ ends in $Y$. The second is unmarked. As in Lemma~\ref{seq:breaks}, a trace from $M$ to this minor would require just one detachment. The first antecedent would still contain $Z\to(D\to U)$, so could not be $Z$. Thus a second axiom $M'$ with tail $Y$ is needed. With $M$ and the second detachment this uses all three lines. Both $Z\to D$ and $Z$ are therefore marked, so $Z\to D$ is some $L_i$ and $D$ is universal.

But we must obtain $Z\to(D\to U)$ from $M'$ by detaching only marks. In 1a and 6 the first antecedent ends in $Y$, so can neither be detached nor be $Z$. The same applies to the second antecedent in 1b, and with no detachments that antecedent would have to be the universal formula $D$. In every other possibility the first antecedent is nonimplicational.

In 4 and 13 the first minor is a conjunction $G$ with one side ending in the shape of $Y$. This side is unmarked and gives no charge, since removing the existential prefix from its tail leaves an entry. By Lemmas~\ref{seq:breaks} and~\ref{seq:bare} only the other side can give a charge, and its shape fixes the index. Thus at most two remaining lines have tails of the shape of $G$. One is an axiom 3, by making this shape false as in Lemma~\ref{seq:required}. To get $G$ we need a free axiom and a free inference, since detaching marks alone cannot give a conjunction with an unmarked side. Thus we must start with 3 and detach both sides without 12. In 4 this repeats the projected side. In 13 even the other side gives no charge, since it is a universal quantification of an implication.

In 8 the double negation likewise needs two lines and allows no charge. To get the double negation by 7 we must detach a second minor ending in a negation, hence unmarked.

Finally suppose $M$ is $\forall z\,D\to D[t/z]$ in 10, where $D$ ends in the shape of $Y$. Neither a mark nor a charge can end in $\forall z\,D$, so at most one free line has this tail. Starting with an axiom would require a detachment of an unmarked minor as before. A 9 with this tail is free too, since its premise has an $E$-tail. Thus we must use 9 on $Z\to D$ with $Z$ marked and then detach $Z$.

Tracing $Z\to D$ back gives a free axiom ending in $Z\to D$ since 12 cannot introduce the marked antecedent. This axiom differs from $M$, whose antecedent is unmarked and whose consequent has just the shape of $D$, too short to end in $Z\to D$. With $M$, the first detachment from $M$ and the 9 this gives four lines, one too many.
\end{proof}

From now on omit imperfect positions in a test only if $e=1$ and $w\ge2$.

For any $c$ entries on separate lines with distinct right sides, the collections use at least $2c$ lines. Each application of 9 in Lemma~\ref{seq:classes} costs a further line. Indeed it is unmarked, its premise ends in a formula of shape $V$ so it cannot be counted, and it differs from the entries and their axioms. Thus
\begin{equation}\label{seq:ordinary}
                          m+2c+1+w\le16.
\end{equation}
The last test gives us two improvements. First, if $c$ entries have distinct right sides each staying in one class at every assignment, then
\begin{equation}\label{seq:terminal}
                          m+2c+2+w\le16.
\end{equation}
This applies to the test at 14, including the empty test. If two different applications of 9 serve the classes $\{1\}$ and $\{13\}$ we are done. Otherwise the right side in the common application takes both values. Thus it differs from all the right sides among these entries. Its collection costs two lines, the application of 9 and the axiom at the start of its trace. Taking $c=0$ gives $m+w\le14$.

Second, for now let $H$ be the subset of $\{1,6\}$ given by the test at 14 when it is clean, taking $H=\varnothing$ otherwise. If an earlier test gives the set $U$ of symbols, we may use $c=|U\cup H|$ in~\eqref{seq:ordinary}. Indeed at the assignment for the earlier test the right sides are distinct and avoid the values for the symbols in $H\setminus U$. The corresponding right sides from the last test have these values at \emph{every} assignment.

\subsubsection*{Reading past a break}

Suppose the test at $j$ gives the set $U$ of symbols and stops at a break at $i$. Let $G$ consist of the symbols from position $i-1$ back to but excluding the preceding break, or to the beginning of the remaining list, omitting imperfect positions as in a test.

For $1\le i\le11$ we have reached a line $\forall y\,(A\land T)$ of shape $W_i$. If $A$ occurs separately we can continue reading from $i-1$. We lose just the symbol at $i$. At the same assignment as before we get all the symbols in $U\cup G$, since we have only continued to read subformulas of the original line. Thus
\begin{equation}\label{seq:cross}
                    m+2|U\cup G\cup H|+1+w\le16.
\end{equation}
If $T$ occurs separately we can use the same argument with $G$ replaced by the singleton consisting of the symbol at $i$. Both observations apply even to the test at $i+1$, where $U$ is empty.

Say that a line of shape $W_i$ \emph{fits} if, at every assignment, there is a choice of values for the unknowns giving exactly the values of the right sides in this line through position $i$. For odd $k$ with 13 not a break we can use the test at 14 whenever there is a separate line of shape $W_{13}$ that fits, even if 14 is imperfect. We still pay for the imperfection.

Now suppose $w\le3$. Form two sets $F\subseteq L$ of positions with missing conjuncts as follows.
\begin{itemize}
\item For a break at $1\le i\le11$ with $i+1$ clean put $i$ in $L$ if some separate line $\forall y\,(A\land T)$ of shape $W_i$ lacks its left conjunct as a separate line. For $i\in L$ put $i$ in $F$ if some line of shape $W_i$ lacks its right conjunct as a separate line. The two lines need not be the same.
\item For a break at 13 with 14 clean, the left side is available if there is a separate line of shape $W_{12}$ that fits. The right side is available if there is a separate entry whose right side always has value 13, the value of $r_6$. Put 13 in $L$ if the left side is unavailable and in $F$ if both are unavailable.
\item If 13 is not a break but 14 is imperfect and there is no separate line of shape $W_{13}$ that fits, put 13 in $L$ only.
\end{itemize}

If 13 is a break and 14 is clean, the ordinary last test is empty. With the left side available, use $G$ in place of this empty test. We may use~\eqref{seq:terminal} with $c=|G|$ and take $H=G\cap\{1,6\}$. With only the right side available take $H=\{6\}$. These choices work because we can use the same values for the symbols in $H$ at every assignment.

\begin{lemma}
\leavevmode\label{seq:strict}For $w\le3$ we have $|F|\le|L|\le w$. Suppose $e=0$, position 1 is clean and $|L|=w\le3$. If 13 is not a break or $13\in F$, then for any $c$ entries on separate lines with distinct right sides we have
\begin{equation}\label{seq:full}
                           m+|F|+3c\le16.
\end{equation}
Still assuming $e=0$, position 1 clean and $|L|=w\le3$, suppose 13 is a break with 14 clean, $13\notin L$ and $|F|=w$. Then we have the same bound with 17 in place of 16. We can still use 16 if some assignment makes all $c$ right sides different from 13.
\end{lemma}

We prove this in Section~\ref{seq:missing}. The main point is that we can usually recover the index $i$ from the extra line needed to avoid writing down $A$. If we use up all $w$ lines this way, we can then bound the number of entries which cost only two lines.

For example,\phantomsection\label{seq:fourbreaks} take breaks at $4,9,13$, position 3 imperfect and every other position clean. Let $e=\delta=0$ and $w=2$. Then $m=7$. No ordinary test gives more than three symbols, and $7+2\cdot3+1+2=16$. What if we can read past a break?

The tests just after the breaks are empty. Here is what each test would give if the left side were available. At 13 this means we have a separate line of shape $W_{12}$ that fits. We include position 3 since $e=0$.
\[
\begin{array}{c|c|c|c}
\text{test at}&\text{positions read}&\text{symbols}&\text{lines needed}\\ \hline
 5&0,1,2,3&2,3,1,4&7+2\cdot4+1+2=18\\
10&5,6,7,8&2,3,6,4&7+2\cdot4+1+2=18\\
14&10,11,12&2,3,1&7+2\cdot3+2+2=17
\end{array}
\]
The last row uses~\eqref{seq:terminal}. All three counts exceed 16. Thus $4,9,13\in L$, contradicting $|L|\le2$.

\subsection{When can we project a new entry?}\label{seq:projection}

There is another way to save a line in obtaining an entry. If $D=A\land T$ occurs before $T$, we can get $T$ from $D$ in two lines by 4. What did it cost us to obtain $D$ without first writing down $T$?

\begin{lemma}\label{seq:two}
If the collection for a line of shape $P$ contains just two remaining lines, we obtain this line by one detachment from 4, 8, 10 or 13.
\end{lemma}

\begin{proof}
Trace the line back to an axiom. Every unary inference on the trace is a remaining line since its premise belongs to the collection and is unmarked. Thus there is no room for a unary rule, and every detachment except the last must detach a marked line. In 1a the first minor would have tail of shape $P$, in 1b the second would, and in 6 the first would. Each would have to be marked, which is impossible. The only other axioms with possible tail of shape $P$ are 4, 8, 10 and 13. Their first antecedents are not implications, so the first detachment must be the last.
\end{proof}

\begin{lemma}\label{seq:third}
Suppose positions 0 and 1 were kept and 1 is not a break. Suppose also that $w=0$, or that $w=1$ with $e=0$ and position 1 clean. Put $a=1$ if $e=1$ or position 1 is imperfect, and $a=0$ otherwise. Put $b'=1$ if position 13 is a break, and $b'=0$ otherwise. For any $c$ entries of shape $P$ on separate lines with distinct right sides we have
\[
                             m+3c\le16+a+b'.
\]

\end{lemma}

\begin{proof}
Keep the lines specified for the last conjunction for even $k$, including the reserve, and those counted in deciding whether position 14 is clean for odd $k$. Thus at most one line is spare since $w\le1$. Call an entry \emph{tight} if its collection uses just two lines. We want a third line for each tight entry. We will allow one exception at the beginning if $a=1$ and one at the end if $b'=1$.

By Lemma~\ref{seq:two} we get any tight entry $T$ by detachment from 4, 8, 10 or 13. Postulate 10 would require a universal quantification of a formula of shape $P$. Both this line and the axiom or 9 on its trace with the same tail would be spare. In 8 we need two spare lines with tail $\neg\neg T$. Neither could be charged since $T$ has shape $P$.

By the argument on pp.~\pageref{seq:outside}--\pageref{seq:outsideproof}, a separate conjunction outside the groups and the last conjunction, with an unmarked side, must come from 3 with both sides detached. In 13 the induction step is unmarked and cannot give a charge. If the base is marked there is no charge for either side. Otherwise both detachments are free. Either way we need two spare lines, which is impossible. In 4 the projected side $T$ is unmarked and would have to occur earlier. Thus we must project from a conjunction of shape $C_i$.

Only $C_1$ has a left side of shape $P$. If group 1 is clean no separate conjunction of this shape occurs. Otherwise group 1 is imperfect, $e=0$ and $w=0$. It has just one remaining line. At most one separate conjunction of this shape is possible. Indeed if a conjunction itself is counted, the argument below gives at least two remaining lines in the group even without any assumption on its conjuncts. Allow one tight entry in this case for a left projection.

If $e=1$, group 1 is clean and $w=0$. We will allow one of our entries to occur with a nonempty existential prefix. It can only be one since each such line and the axiom on its trace are remaining lines with this same tail. Only the two lines charged for $e$ are available.

So far we have allowed at most one entry, and even this is possible only when $w=0$. For every other tight entry $T$ we have a separate line $D=A\land T$ of shape $C_i$ before $T$, and we have no line consisting of $T$ with an existential prefix.

\subsubsection*{What we need to obtain $D$}

The trace of $D$ cannot start at $I_i$ since we would need $T$, possibly with a prefix. We claim two free lines ending in $D$, an axiom and an inference. If $D$ is free we take the starting axiom and $D$ itself. Otherwise the last step is counted for a marked minor $V$, so we have a line $V\to D$. As in Lemma~\ref{seq:groups}, the trace to this line contains a free axiom and a free inference. Both end in $V\to D$ since 12 cannot introduce the marked antecedent $V$. This argument for a counted $D$ uses no assumption on the availability of the conjuncts.

Suppose $k$ is even and $i=13$. The two lines are in $Z$ of Lemma~\ref{seq:bare}. We must have taken a break at 13 since otherwise the right conjunct, possibly prefixed, would already have occurred. Say we kept $u$ lines for this last conjunction, including the reserve. Thus $u\ge3$. Different entries here give different tails, so there are at most $\lfloor u/2\rfloor\le u-2$ such entries. Apart from one exception, the $u-3$ lines left after the reserve and the two charges give us our third lines.

For $i\le b$ the group has at most three remaining lines, allowing two charges and one spare. We can still count our two lines, even if we set aside an axiom for a double count. To see this, suppose we detached a mark $Y$ from $L_i$, counting this detachment twice. Then Lemma~\ref{seq:groups} gives a free axiom and a free inference both ending in $Y\to D'$ for some $D'$ of shape $C_i$.

The free inference ending in $Y\to D'$ is different from every inference claimed above for a projection in the group. Its conclusion is an implication, and it cannot end in $V\to D$ for a counted $D$ since then $V=Y$, whose counted use gives a universal formula. Thus this inference compensates for the axiom set aside. In particular two projections in the group giving different entries still need four remaining lines, which we do not have.

\subsubsection*{Which group used the spare line?}

Each projection with $i\le b$ needs a spare line giving the index $i$ by the table in Section~\ref{seq:missing}. Suppose otherwise. Then group $i$ has at most two remaining lines and both have been charged. No charge to $i$ outside the group is possible.

We have just one free axiom $M$ in this group. Without a double count, we have just one free inference also. With a double count, the two pairs just found must share their axiom, so $D'=D$. Also $D$ must be free, since otherwise the common axiom would end in both $Y\to D$ and $V\to D$. The two free inferences are $D$ and the one ending in $Y\to D$.

With a double count the last detachment giving $D$ must use $Y$. Indeed, write the major as $X\to D$. We know $X\ne T$. Trace this major back to the first free line we meet. Every intervening line ends in $X\to D$. No mark can end this way, and a counted 12 on $I_i$ still ends in $T\to D$. The free line is either $M$ or the free inference other than $D$, both ending in $Y\to D$. Hence $X=Y$.

Thus all but at most one of the minors on the trace from $M$ to $D$ must be marked. All the majors are unmarked, and a 12 and the detachment of its existential minor would both be free inferences. This is impossible even with a double count since the last minor in that case is marked. We have no 12 on the trace.

Postulate 3 requires $T$ earlier and 1a repeats the first minor. In 6 neither of the first two minors can be marked. Such a mark would be $I_i$, so after detaching the disjunction we would still need $T$.

In 1b write the first three minors as $B\to E$, $B\to(E\to U)$ and $B$, where $U$ ends in $D$. If the second is marked, it is $I_i$, so $B=A$ and $E=T$. Neither $B$ nor $B\to E$ can be marked. Thus the second is unmarked, making $B$ marked. But now we need $B\to(E\to U)$ before the only detachment with unmarked minor. There is no earlier free inference in the group. We cannot start from $M$ since it properly contains this minor even after the first detachment, and the second already requires it. Starting from $I_i$ we must keep both antecedents, so the first antecedent remains nonimplicational even under 12. This contradicts the choice of $B$.

We are left with $M=G\to J$ from 4, 8, 10 or 13. We detach $G$, then only marks to reach $D$. Thus $J$ cannot be marked since $I_i$ requires $T$. In 4 and 13 the conjunction $G$ is outside the groups and the last conjunction. For 4 neither side of any $C_j$ can end in $D$, and in 13 the induction step has the wrong shape. As before 4 repeats $J$ and 13 needs two spare lines. In 8 any remaining line with tail $G$ must be spare and gives $i$ by the table.

In 10 let $G=\forall x\,U$. If $U$ is an implication, its tail has shape $C_i$ and its first antecedent has marked shape. As in Lemma~\ref{seq:breaks}, the axiom or 9 on the trace with tail $G$ is free. This gives a spare line with index $i$.

If $U$ is not an implication, then $J=D$. We have only $M$ and $D$ free in the group since $G$ is unmarked. Thus $G$ itself comes by detachment from $L_i$, as in the clean case of Lemma~\ref{seq:groups}. Indeed another 9 giving a consequent of this shape would be free, and a 12 on $L_i$ would require a free detachment. In particular the quantifier is vacuous, so $U=D$. Write the premise of $L_i$ as $X\to D$. Now $X\ne T$ since we detached $X$ before $T$. As above, tracing $X\to D$ back to a free line gives a line ending in $X\to D$. This can only be $M=G\to D$. Thus $X=G$ and we had to detach $G$ to obtain $G$, a contradiction.

Thus the tight entries still to be considered each require a spare line giving the index of their group, and two of them cannot come from the same group. These lines are outside the collections and outside the lines kept for the last conjunction. Adding the $m$ charges gives $m+3c-a-b'\le16$.
\end{proof}

\subsubsection*{Checking the list}

\begin{lemma}\label{seq:test}
We can find six entries on separate lines with distinct right sides.
\end{lemma}

\begin{proof}
Suppose otherwise. We have a finite question about the list
\[
                      23145\quad 23645\quad 2316.
\]
We can often discard a choice of breaks early if we guess two things about the end. How much have we spent there? Which of the symbols 1 and 6 can we add to all earlier tests?

Try $(e,\delta)=(0,0),(1,0),(1,1)$, each $m$ from $2e+\delta$ through 14, each $w$ from 0 through $\min\{4,14-m\}$ and each $H\subseteq\{1,6\}$. Use one row of the following table. Keep a balance $k'=m-2e-\delta$ and two counts $l,f$ of positions we can already put in $L,F$, respectively. The last three columns give an amount to subtract from $k'$ and the initial values of $l,f$.
\[
\begin{array}{c|l|c|ccc}
z&\text{positions 13 and 14}&H&\text{cost}&l&f\\ \hline
0&13\text{ not a break, test at }14\text{ available}&\text{any}&0&0&0\\
1&13\text{ a break, }14\text{ imperfect}&\varnothing&4&0&0\\
2&13\text{ a break, }14\text{ clean, left available}&\text{any}&2&0&0\\
3&13\text{ a break, }14\text{ clean, only right available}&\{6\}&2&1&0\\
4&13\text{ a break, }14\text{ clean, neither available}&\varnothing&2&1&1\\
5&13\text{ not a break, test at }14\text{ unavailable}&\varnothing&2&1&0
\end{array}
\]
Never allow $k'<0$ or $l>w$. We may leave part of $k'$ unused. In particular in row 0 we need not subtract anything for position 14 even if it is imperfect. Try all six rows even for $w=4$. In this case we need not count missing conjuncts. If 13 is a break and 14 is clean, row 4 alone would suffice regardless of availability, since the initial values of $l,f$ have no effect. We include rows 2 and 3 also in the count below.

We read the list from left to right. At a clean position $j$, let $U$ be the set of symbols given by the test at $j$. We check $U$ before adding the symbol at $j$. We may also be able to read past the preceding break. We will check those larger sets for admissibility too.

Call a set $U$ admissible if~\eqref{seq:ordinary} holds with $c=|U\cup H|$. Once we have passed position 1, if the hypotheses of Lemma~\ref{seq:third} hold we require also $m+3c\le16+a+b'$. Take $a=1$ if $e=1$ or position 1 is imperfect and $a=0$ otherwise. Put $b'=1$ in rows 1 through 4 and $b'=0$ otherwise. Use the original $m,w$ throughout.

Start at position $2\delta$ with $U$ empty. Try the following choices at each position $j$ through 13 in rows 0 and 5, or through 12 in the other rows. At $j<1+e$ allow only a clean position.
\begin{itemize}
\item If $j$ is clean require $|U|<6$ and $U$ admissible. Check the preceding break as described below and add the symbol at $j$ to $U$.
\item If $j$ is imperfect subtract one from $k'$. Add its symbol to $U$ unless $e=1$ and $w\ge2$.
\item For a break subtract two from $k'$ and start $U$ over. Do not allow a break at 13 here since the table already accounts for it.
\end{itemize}

At a break at $i\le11$ with $w\le3$ and $U$ nonempty, save the old $U$ as $G$ and the singleton consisting of the symbol at $i$ as $J$. A separate left conjunct would give us $G$ and a separate right conjunct $J$. Start with both sets empty and clear them at any other break. Clear both also if an imperfect position immediately follows the break, since the test for membership in $L$ requires $i+1$ clean.

At each clean position make the following two checks in order.
\begin{enumerate}
\item If $G$ is nonempty and $U\cup G$ is inadmissible, increase $l$ by one and clear $G$.
\item If $G$ is now empty, $J$ nonempty and $U\cup J$ inadmissible, increase $f$ by one and clear $J$.
\end{enumerate}
By~\eqref{seq:cross} and Lemma~\ref{seq:third}, the first failure puts the break in $L$. Only then do we test the right conjunct. A second failure puts the break in $F$. The failures may come at different clean positions. Clearing each set keeps us from counting the same failure twice.

In row 0 take the test at 14 and in row 2 take the reading to the left of 13. In both cases require $|U|<6$, $U$ admissible and
\[
                 m+2|U|+2+w\le16,\qquad U\cap\{1,6\}=H
\]
with $U$ as at a clean position. Do not check any further crossing at this step.

One last check uses Lemma~\ref{seq:strict}. For every clean position tested before 14, and for the test at 14 in row 0, let $c=|U\cup H|$. Keep the largest value $v$ of $3c$, subtracting one from $3c$ before taking the maximum if we are in row 2 and $6\in U\cup H$. Start with $v=0$.

Suppose $e=0$, position 1 is clean and $l=w\le3$. In rows 0, 4 and 5 if $f\ge w-1$, and in row 2 if $f=w$, require
\[
                             m+v+f\le16.
\]
Indeed we have $|L|=w$ and $|F|\ge f$. In row 4 we already put 13 in $F$. For a test in row 2 with $6\notin U\cup H$, the assignment for that test makes all $|U\cup H|$ right sides different from 13. Thus the second bound in Lemma~\ref{seq:strict} applies with 16. The condition $f\ge w-1$ merely saves some checks.

No branch passes all the tests. The accompanying program \texttt{count.py} checks this enumeration of clean positions, imperfect positions and breaks. The Lean proof checks the finite calculation independently. For a check on the enumeration, count a visit at each start allowed by the table with $k'\ge0$ and $l\le w$, and each time we append an allowed choice, including the visit for the final check. Test a clean position before appending it. For $(e,\delta)=(0,0),(1,0),(1,1)$ the counts are $865\,117$, $100\,320$ and $201\,924$, respectively, for a total of $1\,167\,361$.
\end{proof}

\subsection{The common universal premise}\label{seq:finish}

We use the six entries just found to force a universal premise. Once we have this premise we can recover all six entries for a single choice of terms.

\begin{lemma}\label{seq:higher}
The proof contains a line $U=\forall y\,P'$ with $P'$ of shape $P$.
\end{lemma}

\begin{proof}
Suppose otherwise. We will charge three remaining lines for each of the six entries, with at most one exception in all. For even $k$ we will also find a line in $Z$ to reserve, possibly changing our previous choice. Since $3\cdot6-1>16$, this will prove the lemma.

Each collection already costs two remaining lines. If it costs just two, apply Lemma~\ref{seq:two}. Since free substitution preserves shape, 10 would give the required universal premise. Thus the minor premise $D$ is a conjunction or a double negation. We look for a third line with tail $D$. Such lines are outside all six collections, and distinct premises have disjoint sets of lines.

Suppose first that no remaining implication has tail $D$. Trace $D$ back to an axiom. This axiom has tail $D$ and must be marked. Indeed an unmarked axiom with tail $D$ would be a remaining implication unless set aside for a double count. In that case the free inference on the trace to the corresponding $L_i$ in Lemma~\ref{seq:groups} gives a remaining implication with the very same tail. Thus $D=A\land T$ and the axiom is $I_i$, written as $A\to(T\to D)$.

We must detach $A$ and then $T$. Applying 12 to $I_i$ would require a free detachment of an existential minor to obtain $T\to D$, and applying 12 to $T\to D$ would itself be free. Either gives a remaining implication with tail $D$. Thus $T$ occurs before $D$, and $D$ itself is a remaining line since neither $T$ nor $T\to D$ is marked. Only the first projection can give one of our entries directly from $D$. The second would repeat $T$, and induction would require $T$ to be a universal quantification of an implication with antecedent of shape $P$, whereas $T$ has shape $P$. We charge $D$.

Now suppose there is a remaining implication with tail $D$. Charge this line. What if we need $D$ for two entries? They must come from the two projections or from the first projection and induction. Indeed the right conjunct in induction determines the induction formula and cannot itself have shape $P$. In either case we can charge $D$ also, unless it was counted. With two projections $D$ has shape $P\land P$. With induction its shape is $P\land\forall x\,(P\to P)$, allowing either kind of quantifier on the right. The only shape from Lemma~\ref{seq:required} possible anywhere in these formulas is $C_1$ in the first case. Since a counted conclusion contains the shape for which it was counted, the only possible exception is the one use counted for $I_1$.

It remains to justify the reserve when $k$ is even. Any line of $Z$ with existential tail is available. Otherwise there is a separate line $D$ of shape $C_{13}$. Without one, the first separate existential formula with final tail would trace to an unmarked axiom with existential tail, as in Lemma~\ref{seq:bare}. At most one entry can use $D$, by the second projection. Its left conjunct has shape $W_{12}$, and its right conjunct has shape $P$ and cannot be the induction step. If $D$ is a remaining line, reserve $D$ itself. When a remaining implication with this tail exists we can charge that implication for the projection. Without such an implication the right conjunct has already occurred, so no entry uses $D$. If $D$ was counted, Lemma~\ref{seq:bare} gives two remaining implications with this tail. At most one is needed, leaving the other for the reserve.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{seq:extract}]
Take $U$ as in Lemma~\ref{seq:higher}. Trace it back to an axiom or the first application of 9 encountered. This gives two remaining lines with tail $U$. Indeed $U$ contains none of the shapes in Lemma~\ref{seq:required}, and the premise of such a 9 ends in $P'$ and cannot be marked.

Of the 16 lines we have accounted for 15, namely the six entries, their six axioms, an application of 9 introducing a formula of shape $P$ and the two lines with tail $U$. These lines are disjoint from the reserve and cannot pay for a break or for $e=1$ in Lemmas~\ref{seq:breaks} and~\ref{seq:bare}. In particular, in the outside charge for 10 the tail of the body of the universal formula is a conjunction, possibly with an existential prefix. Either a break or $e=1$ would cost two further lines. Thus there are no breaks and $e=\delta=0$.

Position 14 is clean since an imperfection there would also cost two more lines. By Lemma~\ref{seq:lasttest} we have an instance of $B_n$ as a separate line. Since there are no breaks and $e=0$, Lemmas~\ref{seq:breaks} and~\ref{seq:bare} give all six entries for this choice of terms as separate lines.

We now count the six entries from this instance of $B_n$ and one axiom in each of their collections. These entries need not be the six we used to obtain $U$. Their right sides are distinct by Lemma~\ref{seq:lem:interpolation}. Together with the two lines with tail $U$ this accounts for 14 of the 16 lines. Hence there are at most two applications of 9 giving $D\to P''$ with $P''$ of shape $P$. Each is a remaining line since its premise ends in a formula of shape $V$.

Now apply the argument of Lemma~\ref{seq:classes} to all three classes. There are at most two applications of 9 of the indicated form, so we stop at the same line at least twice. Thus the right side $r$ in that application of 9 takes values in two different classes. It cannot be any of the six right sides. Tracing this line back to an axiom preserves $r$, giving two remaining lines in a seventh collection. This accounts for all 16 lines. Thus the proof has exactly $3p+b+2d+1+16=k$ lines and each of the six collections has just two remaining lines.

Every one of the 16 lines therefore has tail of shape $P$, of shape $Q$ or equal to $U$. Suppose a conjunction or a double negation $D$ occurs as a separate line. Unless $k$ is even and $D$ has shape $C_{13}$, there is no remaining implication with tail $D$. The first case in the proof of Lemma~\ref{seq:higher} would then make $D$ itself one of the 16 lines, which is impossible. In the exceptional case the reserve is the only line in $Z$. By Lemma~\ref{seq:bare} the right conjunct occurred earlier, and the left conjunct has shape $W_{12}$. Thus neither projection nor induction on $D$ can give one of our six entries. By Lemma~\ref{seq:two} all six use 10. Its universal premise has a body of shape $P$, so it too is a remaining line. The only possibility is $U$. Thus every proof with at most $k$ lines is shortest.
\end{proof}

\subsection{The missing left conjunct}\label{seq:missing}

Take $i\in L$. For $1\le i\le11$ we have a line $\forall y\,(A\land T)$ with $A$ missing as a separate line. At $i=13$ we have to start at $F_n$, possibly without any separate line for the last conjunction. In either case we want to count one more line. How can we be sure that we are counting different lines for different indices?

\begin{proof}[Proof of Lemma~\ref{seq:strict}]
First we show how to read an index in $L$ from a spare line. There will be one difficulty. In a conjunction $X\land Y$ each side could give us a different index. We will see which other lines we can count in this case.

Fix the charges in Lemmas~\ref{seq:breaks} and~\ref{seq:bare}, including the two for $e=1$ when applicable. Keep all the lines specified for the last conjunction when $k$ is even, including the reserve. For odd $k$ keep all the lines counted in deciding whether position 14 is clean. Call the lines in the count for $w$ outside these choices \emph{spare}. Since $w\le3$, we have at most $w$ spare lines.

Each group has at most two charges. A break can have one of them outside the group. We recall the possibilities for such a charge, including the last conjunction when $k$ is even.
\begin{itemize}
\item An existential prefix can cover a missing left conjunct.
\item A conjunction $G$ used for 4 or 13 occurs as a separate line. For one of its unmarked conjuncts take the tail, then delete any initial existential quantifiers. This gives the shape of the conjunction being charged. In 13 we use the left conjunct.
\item For 8 and 10 apply the same test after removing the double negation or universal quantifier.
\end{itemize}
We need to delete an existential prefix on the conjunction being charged only for the last conjunction when $k$ is even. In particular a given shape of $G$ outside the groups allows at most two charges, one determined by each conjunct. We call a conjunction \emph{outside} if its shape is different from every $C_i$.

\subsubsection*{Reading an index in $L$ from a spare line}

For any formula $E$ put $j(E)=i$ if its tail has shape $C_i$ or is a universal quantification, vacuous or not, of a formula of shape $C_i$. Leave $j(E)$ undefined otherwise. For each spare line take its tail, remove any initial existential quantifiers and use the table on the result.
\[
\begin{array}{c|l}
\text{formula}&\text{index}\\ \hline
X\land Y\text{ of shape }C_j&j\\
\neg\neg X,\ \forall z\,X&j(X)\\
E\text{ in all other cases}&j(E)
\end{array}
\]
For $i\in L$ we can use a spare line giving $i$. We can also use a line giving $i-1$ if $i\ge2$ and its tail has a nonempty existential prefix. This includes a prefix on the missing left conjunct. For $i\le11$ we put $i$ in $L$ only when $i+1$ is clean, and position 12 is never in $L$. Thus no two indices in $L$ are consecutive and any one line can serve only one of them. For 13 we can use a spare line with undefined index also, except for the following lines which we keep for a different count.
\begin{itemize}
\item The tail is an outside conjunction, possibly with an existential prefix.
\item The tail is $\neg\neg X$ or $\forall z\,X$ where the tail of $X$ is an outside conjunction.
\end{itemize}
The spare lines of the two kinds just listed have undefined index. Call these lines the \emph{pool}.

Suppose a break $i$ under consideration is not accounted for in this way. First consider $1\le i\le11$. There is a separate line $W=\forall y\,D$ of shape $W_i$ where $D=A\land T$ and $A$ is missing as a separate line. Use the first line consisting of this same $D$ under a vacuous universal quantifier, allowing a change of binder. Group $i$ has at most two remaining lines.

Suppose $A$ occurs with a nonempty existential prefix. We have $i\ge2$ since at a break at 1 we have $e=0$. We need two remaining lines with this tail, the axiom at the start of its trace and an inference. Indeed no mark has this tail, and we cannot obtain this line by detaching only marked lines. In 11 the minor would begin with a universal or an existential quantifier. In 1a and 1b we would need a mark with this tail, and the other possibilities require a nonimplicational minor. Only the charge for the missing left conjunct at $i$ is possible here since $A$ has shape $W_{i-1}$. Thus one of our two lines is spare and gives $i-1$. This excludes all such prefixes on $A$.

We want to use the same argument for a break at 13 when $k$ is odd. Since $13\in L$ and 13 is a break, position 14 is clean. If there is even one line kept for the last test, it was counted in $w$ and is unavailable as a spare line for the earlier breaks. We can therefore count that line for 13. Otherwise take the instance of $W_{13}$ given by Lemma~\ref{seq:lasttest} and write it as $\forall y\,(A\land T)$. Here too $A$ is missing, since its right sides would give the prescribed values at every assignment. As before use the first $W$ with this same body under a vacuous quantifier.

No line before this $W$ can consist of an existential prefix on a universal quantification of a conjunction of shape $C_{13}$. Indeed, with no free line kept for the last test, every such line comes directly from a marked 11, as in Lemma~\ref{seq:lasttest}. Repeating this argument we reach the marked 11 for the innermost existential quantifier. The minor detached from this 11 is exactly the instance of $W_{13}$ chosen above. There is only one such mark and no repeated line.

We can therefore proceed for $i=13$ with $k$ odd just as for the earlier groups. The same argument excludes a nonempty existential prefix on $A$. We can also exclude separate lines with a nonempty existential prefix on any of the following formulas, with one case deferred.
\begin{itemize}
\item A formula ending in $D$.
\item A double negation or a universal formula in which the formula under the double negation or quantifier has tail of shape $C_i$.
\item A conjunction one of whose sides has tail of shape $C_i$.
\end{itemize}
When the body of a universal formula in the second case is a conjunction, we need the exclusion only before $W$. For $i=13$ we have just excluded such a prefix before $W$. In all other cases every remaining line with one of these prefixed tails is spare. Indeed none has a final tail or is counted at the last test. The only possible charge would be for a missing left conjunct. This requires a prefix on a formula of shape $W_i$ and a break at $i+1$, whereas $i+1$ is clean.

The axiom on the trace of the prefixed line is free, so in the first two cases we get a spare line giving $i$ by the table. In the last case deletion of the prefix leaves an outside conjunction $X\land Y$. Indeed neither side of any $C_j$ has a conjunction as tail. The same argument as for a prefix on $A$ gives two spare lines with this prefixed tail, since the minor in 11 would now be a conjunction or an existential formula. Both lines are in the pool, and $j(X)$ or $j(Y)$ gives $i$.

\subsubsection*{Using the pool}

We describe exactly how the pool can account for an index. Use a tail shape in the pool which after deletion of any existential prefix is an outside conjunction $X\land Y$. Each side gives at most one index. For $X$ take its tail, delete any initial existential quantifiers and apply $j$ to what is left. Use the same rule for $Y$. In particular a side ending in an existential prefix on $C_{13}$ or $W_{13}$ gives index 13.

Call this the first shape. We use it only if we have a second line in the pool as follows.
\begin{enumerate}
\item It can have the very same tail shape, including any existential prefix.
\item If the first tail has no prefix, the second can have a larger tail containing the first shape in the following way. The larger tail is a conjunction, one of whose sides ends in the first shape, or is $\neg\neg B$ or $\forall z\,B$ with $B$ ending in the first shape. If both sides of a larger conjunction end in outside conjunctions of different shapes, we require two lines in the pool with this larger tail shape.
\end{enumerate}

Why does this suffice? With two lines in the pool we can use just one shape, giving at most two indices. With three lines we can use at most two shapes. Indeed if the three shapes differ we cannot use the largest one, counting logical symbols. To get four different indices we would need two shapes giving two indices each. Neither can serve as the larger tail for the other since a side ending in an outside conjunction gives no index. Thus each of the two shapes needs the third line as its second line in the pool. Even if the third line has one of these shapes as tail shape, we cannot use it for the other. Thus its tail would have to be a conjunction with sides ending in the two different shapes, and would itself require another line of the same shape. This proves the count.

Suppose then that the pool does not account for $i$ either. In particular we have excluded all the prefixed formulas needed above.

\subsubsection*{A trace ending in $D$ or $W$}

Group $i$ has at most three free lines, including any axiom set aside. If three have the same tail $H$, there is a line $Z\to H$ with $Z$ marked, and $H$ is a conjunction. Indeed by Lemma~\ref{seq:groups} the free inference leading to the double count must be one of these three lines. Its tail is the conjunction in the premise of the 9 giving $L_i$.

If there is a line $Z\to D$ with $Z$ marked, trace this line back to its axiom $M$. Call $Z$ the last minor even though we stop at $Z\to D$. Thus in the list of minors we include $Z$, but we charge no line for detaching it. If there is no such marked $Z$ but $L_i=Z\to W$ and either $Z$ occurs before $W$ or $Z$ occurs with an existential prefix before $W$, trace the premise $Z\to D$ of the 9 giving $L_i$ in the same way. In both cases $M$ has tail $D$. It is free since starting at $I_i$ would require $A$, possibly prefixed. All detachment steps have unmarked majors for the same reason. Thus each unmarked minor costs a free inference, with the possible exception of the last minor $Z$. This exception is allowed only in the second case, when at most two free lines can have tail $D$. As usual 12 can put an existential prefix on a minor before its use.

In all other cases trace $W$ itself. There is at most one free inference with tail $W$. Indeed we also need a free axiom in the group since we cannot start at $I_i$. Two such inferences would force us to set aside an axiom, requiring another free inference with a conjunction as tail. No major can be marked since this would give the second case above. An application of 9 would have to be free. Its premise ends in $D$ and cannot be marked. The antecedent of this premise is unmarked since we excluded the first case, so the subsequent detachment would also be free, even if we used 12. Likewise a 12 and the detachment of its existential minor would both be free. Thus we start from a free axiom $M$ with tail $W$ and use only detachments, all but at most one counted for their minor premises.

Let $H$ be the tail of $M$, either $D$ or $W$. Postulate 3 requires $H=D$ and an earlier $A$. Consider 6. The first two minors are implications ending in $H$. The disjunction is unmarked. If $H=W$, at most one use of $L_i$ is counted, so the disjunction costs a second free inference. Suppose $H=D$. If neither of the first two minors is marked, both detachments are free. Thus we already have three free lines with tail $D$, excluding the exception for the last minor. The disjunction would give a fourth.

If either implication is marked, it is $I_i=A\to(T\to D)$. Thus after detaching the disjunction we still have $T\to D$. At most one of the first two detachments can be counted for $I_i$. So together with $M$ and the detachment of the disjunction we again have three free lines with tail $D$. The last minor $T$ is unmarked, a contradiction.

In 1a the first minor ends in $H$. It must occur without an existential prefix. The second detachment repeats this line unless the first minor is $D$ itself and the second minor is the last one. But obtaining $D$ needs a free axiom other than $M$, since $M$ already needs $D$ and $I_i$ requires $A$. It also needs a free inference. Otherwise from this axiom we detach only marked lines. Each of 3, 4, 6, 8, 10 and 13 needs a nonimplicational minor, and in 1a and 1b we would have to detach $I_i$ and later its nonimplicational first antecedent. Thus $M$ and its first detachment bring the total to four.

For 1b the first three minors are
\[
                    B\to E,\qquad B\to(E\to U),\qquad B
\]
where $U$ ends in $H$. The second minor must occur without a prefix. It cannot be marked. For $H=W$ the mark $L_i$ has only one antecedent. For $H=D$ the mark $I_i$ would force the third minor to be $A$, impossible even with a prefix. Thus the second detachment is free.

Trace the second minor back to its axiom. In the case $H=W$ we have used up the one free inference, so we cannot use 9 or 12 on this earlier trace. Their conclusions have only one antecedent in the case of 9 or an existential first antecedent in the case of 12. A 12 would have to be counted, so its premise would be $L_i$, leaving just one antecedent again. In either case we cannot reach a formula with two antecedents. For $H=D$ only 12 and detachment are possible. In particular the starting axiom must end in
\[
                             B'\to(E\to U),
\]
where $B$ is $B'$ possibly with an existential prefix. Thus the second minor cannot come from $M$ itself. Only after removing its first antecedent does $M$ have the required number of antecedents, and the next one is the whole second minor, longer than $B$.

Starting at $I_i$ forces $B$ to be $A$, possibly with an existential prefix. Yet $B$ is the third minor on the original trace. Even if it is the last minor we would need $A$ with or without a prefix.

We are left with a different free axiom. This axiom, $M$ and the second detachment from $M$ give three free lines with tail $H$, so $H=D$. Both $B\to E$ and $B$ must be marked, and there is no earlier free inference on the trace of the second minor. Thus $B\to E$ is some $L_j$, since the other marks have nonimplicational antecedents. In particular $E$ is universal.

But we cannot get $B\to(E\to U)$ from an axiom by detaching only marked lines. In 1a either $U=B$ or the first minor is $E\to U$. In the first case $B=I_i$, so after the third minor on the main trace we would still need $A$. In the second case $E\to U=I_i$, so $U=T\to D$. We have used three free lines with tail $D$, and the last minor $T$ is unmarked. Another detachment would start again from $I_i$, with nonimplicational antecedent. In 1b without any detachment $E$ is an implication. After one detachment $B$ must be $I_i$, forcing the minor just detached to end in $T$. After two or more the second minor would be $I_i$, with the same problem. In 6 the second antecedent is an implication or a disjunction, or we need a marked disjunction. In 3 the first antecedent must be $A$. The other possibilities have the wrong tail or also start with a nonimplicational antecedent.

\subsubsection*{The first minor}

We have $M=G\to J$ from 4, 8, 10 or 13. Here $J$ ends in $H$. The line $G$ itself occurs since we excluded the corresponding existential prefixes for $H=D$ and there was no 12 for $H=W$. For 4 the projected side $J$ is unmarked. If it were $I_i$ we would need $A$. If it were $L_i$ the detachment from $M$ would give a line already marked as an application of 9. For 13 the universal step is unmarked.

Suppose no mark has tail $G$, where $G$ is a double negation or a conjunction with an unmarked side. We need two free lines with tail $G$, an axiom and an inference, before setting any aside. Indeed we cannot obtain $G$ by detaching only marks. In 3 we need the unmarked side and in 1a and 1b a mark ending in $G$. In 7 the second minor ends in a negation, so cannot be marked. The other possibilities require a nonimplicational minor. For $G$ universal the same argument works if we start from an axiom with this tail. We count applications of 9 with tail $G$ separately.

For 8 the double negation determines $i$, so only one of the two lines could be charged. The other is spare and gives $i$. Suppose we have 4 or 13. Then $G$ cannot have shape $C_j$. Neither side of $C_j$ ends in $D$ or any conjunction of this shape, and only the left side for $j=i+1$ could have shape $W_i$. For $i=13$ there is no such conjunction. For $i\le11$ group $i+1$ is clean, so it has no separate conjunction by Lemma~\ref{seq:groups}. Thus $G$ is outside the groups and the final conjunction. We will return to these two cases after treating 10.

Consider 10. Write $G=\forall x\,U$, so $J=U[t/x]$. Suppose first $U$ itself is a conjunction. Then $J=D$ and the only minor is $G$. Since it is unmarked we must have $L_i=G\to W$, with $G$ available before $W$. If $x$ is vacuous this contradicts the choice of $W$. Otherwise the only mark with universal tail in group $i$ has a different tail from $G$. No axiom was set aside in this group since the antecedent of $L_i$ is unmarked. Thus besides $M$ we have at most one free line in the group.

In particular $G$ must come from a 9 on $Z\to U$ with $Z$ marked. Indeed this 9 is free since its premise cannot be marked, so detaching $Z$ must be counted. But the argument of Lemma~\ref{seq:groups} for $Z\to D$ works also with $U$ in place of $D$. We need a free inference with tail $U$. This gives a third line.

Now suppose $U$ is not a conjunction. Then $G$ is outside the groups. If $H=W$, the tail of $U$ has shape $W_i$, so no charge is possible for $G$. To avoid a spare line, $G$ must come from a counted 9 applied to a mark $Z\to U$, followed by detachment of a marked $Z$. The marked premise $Z\to U$ must be $L_i$. Since we counted the 9 for $L_i$ there is no double count here. But again the premise of $L_i$ requires a free axiom and a free inference, both ending in a conjunction of shape $C_i$. With $M$, which ends in $W$, this gives three remaining lines in the group.

If $H=D$, the 9 starting a trace to $G$ cannot be counted. Its premise would have to be $I_i$, say $A_0\to(T_0\to D_0)$. Thus $U=T_0\to D_0$ and $D_0[t/x]=D$. By the restriction on 9 the variable $x$ is not free in $A_0$, so $A_0=A$. To obtain $G$ we would need $A$, possibly with a prefix. Thus at least one remaining line has tail $G$. It can be charged only to $i$, so group $i$ itself has just one remaining line. With only one line of tail $G$ we again need a 9 on $Z\to U$ with $Z$ marked. Tracing this premise preserves $Z\to U$ at the end, since 12 cannot have introduced $Z$. Neither antecedent of $I_i$ is marked, so we require a free axiom in group $i$. As in Lemma~\ref{seq:breaks} there is only one, namely $M$. But $M$ starts with an unmarked antecedent and its consequent has the shape of $U$, too short to end in $Z\to U$.

\subsubsection*{Can two groups share a conjunction?}\label{seq:outside}

Let $G=X\land Y$ be a separate outside conjunction with at least one unmarked side. We claim that some spare line has tail of the shape of $G$. If the shape of $G$ has no second line as required in the count for the pool, the trace of $G$ starts with 3 and uses no 12. In particular both sides occur before $G$.

In Lemma~\ref{seq:vac} only one side could give a charge. Here we must allow both sides. We also use this assertion in Section~\ref{seq:projection}. It uses only the list of possible charges. Its second part applies automatically if there is at most one spare line in the whole proof.

\leavevmode\phantomsection\label{seq:outsideproof}Make every formula of the shape of $G$ false. Since $G$ occurs as a line, the argument of Lemma~\ref{seq:required} gives an axiom 3 with tail of this shape. Call it $I$. Its tail need not be $G$ itself.

If the trace of $G$ starts with 3, we must detach both sides, possibly prefixed. Each unmarked side costs a free inference. If one side is marked, at most one line with tail $G$ can be charged. Thus in either case we need a spare line, and with just one such spare we have no room for 12.

Otherwise we need the starting axiom, $I$ and a detachment with unmarked minor, all with tails of the same shape. Indeed detaching only marks cannot give $G$ and any 12 would require detachment of an unmarked minor. At most two of the three lines can be charged, proving the first claim. With just one spare of this shape no other free line can have a tail of this shape. In particular there is no 12, and just one minor is unmarked.

We may assume that neither $X$ nor $Y$ is marked. Indeed, if one were marked, the starting axiom and the detachment would already need the spare. Then $I$ would be charged. Its tail could not be $G$, since this would require a second charge for the same side. So a different conjunction of the same shape occurs separately with an unmarked side. By the observation about unmarked sides, this other conjunction requires two lines with its own tail. This gives at least four lines of the same tail shape.

In 1a the second detachment would repeat a minor. In 1b the second minor ends in $G$, so it cannot be marked. Nor can we get it from the starting axiom since it is still a proper subformula just before its own detachment. Thus it would have to come from $I$, forcing $I=X\to(Y\to G)$. Since $X$ is unmarked, the second minor must be $I$ itself. But then the next minor is $X$, so we would need two unmarked minors. In 6 both implications end in $G$, so neither can be marked.

Thus our starting axiom is $U\to B$ from 4, 8, 10 or 13, with $B$ ending in $G$. The first minor $U$ occurs earlier. It is outside the groups and the final conjunction and has more logical symbols than $G$. Indeed in 4 one side ends in $G$, and in 13 the base has the shape of $B$. In 8 the formula under the double negation is $B$, and in 10 the body of the universal quantifier has its shape. None of these tails can be in a collection.

In 8 and 10 no charge for $U$ is possible. In 10 even a 9 introducing $U$ would be free since its premise ends in a conjunction of the shape of $G$. In 4 and 13 we need two remaining lines with tail $U$. The projected side or the induction step is unmarked. But the side ending in a conjunction of the shape of $G$ cannot give a charge, so there is at most one charge. If both sides end in outside conjunctions neither can give a charge. In every case we have exactly what we need for the second alternative in our count for the pool.

\subsubsection*{The projection and induction axioms}

Return to $M=G\to J$ from 4 or 13, with $G=X\land Y$. As we saw, $G$ is an outside conjunction with an unmarked side. One of $j(X),j(Y)$ is $i$. Thus the spare line just found belongs to the pool. Since the pool does not account for $i$, we have no second line as required there. Hence $G$ comes from 3, detaching both sides in order.

In 13 the induction step $Y$ is unmarked and is universal, so no charge can be made for this side. If $X$ is marked there can be no charge at all. If $X$ is unmarked there is at most one charge, but then we use three remaining lines. Either way we would need two spare lines with tail $G$.

In 4 the projected side $J$ occurs before $G$. Detaching $G$ from $M$ would repeat $J$. Thus $G$ must be the last minor on a trace ending in $D$, with $J=D$. Since $G$ is unmarked, at most two free lines have tail $D$.

But the earlier line $D$ requires a free axiom other than $M$. It cannot come from $M$ since $G$ occurs later and we have excluded the corresponding existential prefixes. It cannot come from $I_i$ since $A$ is missing. As in the case of 1a, obtaining $D$ also takes a free inference. Together with $M$ this gives three free lines with tail $D$, a contradiction.

\subsubsection*{Passing the last break when $k$ is even}

Suppose $13\in L$ and $k$ is even. We have already kept at least three lines for position 13. If we kept more, at least one was counted in $w$ and is unavailable as a spare line for the other breaks. We can use this one for 13. Assume we kept just three lines and neither the table nor the pool accounts for 13.

How can we recognize a line which gives us the right values if we do not know the witnesses for the existential quantifiers? Use the evaluation from Section~\ref{seq:recover} for $C_{13}$. To be true in this evaluation a conjunction of shape $C_{13}$ must have both sides true, and its list of right sides must disagree with the prescribed values for every choice of the unknowns. Take the first line $H$ of shape $C_{13}$ with zero or more existential quantifiers in front which is false at every assignment in this evaluation. There is such a line since $F_n$ itself will do.

Adding or removing initial existential quantifiers preserves this property. Also if $H=\exists x\,B(x)$, any free instance $B(t)$ has the property, by substitution. Thus in tracing $H$ we cannot use an 11 with consequent $H$, even if we put existential quantifiers on the antecedent by 12.

Suppose $H=A\land T$. In the ordinary evaluation both sides are true at every assignment by soundness. Neither side contains a conjunction of shape $C_{13}$, so both are still true in our new evaluation. Thus at each assignment the list of right sides agrees with the prescribed values for some choice of the unknowns. If $A$ occurred separately the left side at 13 would be available. As before, a nonempty existential prefix on $A$ costs two lines, only one of which can be charged. The other gives index 12 by the table and so accounts for 13.

Trace $H$ to its axiom $M$. No major is marked. In fact none of the implications on this trace, even before any use of 12 on its antecedent, can be $I_{13}$ or a marked 11, by the preceding two paragraphs. Thus $M$ is free. Every detachment with an unmarked minor gives another free line with tail $H$. All these lines are in $Z$, so we have at most three. Postulates 3 and 11 have already been excluded.

Here are the restrictions on the minors that we need. If an implication ending in $H$ occurs with a nonempty existential prefix, the axiom on its trace gives a spare line accounting for 13. Indeed no mark has this prefixed tail and no charge for it is possible. Removing the prefix leaves an implication ending in $H$, giving 13 or no index by the table. The line is outside the pool. The same argument excludes such a prefix on a disjunction or on a double negation or universal formula whose body has final tail. A disjunction itself cannot occur separately either. Its starting axiom would have disjunctive tail, which cannot be marked or charged and again gives a spare line outside the pool.

If a conjunction has a side with final tail, the conjunction is outside. An existential prefix on it needs two spare lines of the same tail shape as before, accounting for 13 by the pool. This leaves only the case of the conjunction itself as a separate line.

\subsubsection*{Which axiom gives $H$?}

We have excluded 6 since we cannot detach a disjunction. In 1a the first minor ends in $H$. If it is $H$ we contradict our choice of $H$, even with an existential prefix. Otherwise it is an implication and has to occur without a prefix. The second detachment repeats it.

Consider 1b, with first three minors $B\to E$, $B\to(E\to U)$ and $B$, where $U$ ends in $H$. As in the trace ending in $D$ or $W$, the second minor must occur without a prefix and is unmarked. The only possible mark would be $I_{13}$ with $H=A\land T$, forcing $B=A$. Thus the second detachment is free. The argument for 1b above shows that the starting axiom for this second minor ends in $B'\to(E\to U)$, where $B$ is $B'$ possibly with an existential prefix. It cannot be $M$ or $I_{13}$. A marked 11 has too few antecedents.

This gives three free lines with tail $H$. Thus both $B\to E$ and $B$ are marked and every antecedent of $U$ is marked. On the trace giving $B\to(E\to U)$ there is no earlier free inference with tail $H$. A 12 would have to be counted and would leave an existential antecedent. It could neither be $B$ nor be detached without a free inference. Thus we again have just detachments of marks. The same check of the axioms as for 1b above applies. Indeed $E$ is universal as before. The only new possibility for the starting axiom, 11, has a nonimplicational antecedent since its consequent has final shape. A marked 11 cannot take the place of $I_i$ as a mark with two antecedents. In 1a, if $U=B$ is a marked 11, we still have to detach its minor to reach $H$, which we have excluded. Nor can $E\to U$ be a marked 11 since $E$ is universal.

We are left with $M=G\to J$ from 4, 8, 10 or 13, with $J$ ending in $H$. In each case the formula $G$ occurs without a prefix and its detachment is free. Thus at least two of our three kept lines are in $Z$. In 4 the projected side $J$ is unmarked since we would otherwise have a mark on our trace. In 13 the induction step is unmarked and the base has the shape of $J$. In both cases we have an outside conjunction with one side ending in a final shape. The argument on pp.~\pageref{seq:outside}--\pageref{seq:outsideproof} now applies. Obtaining this conjunction must give the projected side earlier in 4, and 13 requires two spare lines of this shape, either way a contradiction.

In 8 we need two remaining lines with tail $G$. Only one could be charged, to the last conjunction. The other gives a spare line outside the pool accounting for 13.

Finally suppose $M$ is 10. Write $G=\forall x\,V$, so $J=V[t/x]$. No mark has tail $G$, since $V$ ends in a final shape and we have no $L_{13}$. There is at most one remaining line with tail $G$. Indeed the only possible charge is to the last conjunction, and a spare line with this tail would account for 13.

Trace $G$ to an axiom or a 9 with tail $G$. Could the 9 be counted? Its premise would be a mark $Y\to V$, and we would have to detach $Y$, possibly prefixed. We have $x$ not free in $Y$. If the mark is $I_{13}$, then $Y$ is still the left conjunct after substituting $t$ for $x$, so we would obtain the missing left conjunct or its existential prefix. The only other possibility is a marked 11, say
\[
                       B(u)\to\exists y\,B(y).
\]
But then $x$ is not free in $\exists y\,B(y)$ either. Indeed if $x\ne y$, any free occurrence of $x$ in $B(y)$ would remain free in $B(u)$. Thus $J=\exists y\,B(y)=H$, and detaching the minor $B(u)$, even with a prefix, would give an earlier line of the kind used to choose $H$.

So the axiom or 9 on the trace of $G$ is free. Only detachments of marks can follow. No axiom can give $G$ this way. In 1a and 1b we would need a mark ending in $G$, and the other possibilities require a nonimplicational minor. Thus the 9 has premise $Y\to V$ with $Y$ marked. Tracing this premise backwards preserves $Y\to V$ at the end, since 12 cannot have introduced $Y$. The starting axiom has final tail and is free since no mark with final tail has a marked antecedent. We already used two of the three kept lines for $M$ and its first detachment, and the third for the 9 with tail $G$. Thus this starting axiom must be $M$. But its first antecedent is unmarked, and its consequent has the shape of $V$, too short to end in $Y\to V$.

\subsubsection*{When the last test is unavailable}

Suppose $13\in L$ although 13 is not a break. Then $k$ is odd, 14 is imperfect and no separate line of shape $W_{13}$ fits. We kept at least two lines for the last test. If we kept more, use the third line for 13 since it was counted in $w$. Thus suppose we have just two and neither the table nor the pool accounts for 13.

Use the first line $H$ consisting of zero or more existential quantifiers in front of a formula of shape $W_{13}$ which fits when we remove these quantifiers. We test all assignments, including those to the variables released by removing the quantifiers. Thus $F_n$ qualifies. The prefix of $H$ must be nonempty since no separate line of shape $W_{13}$ fits.

Why can we exclude 11? Substituting a term for the first variable of the prefix just assigns the value of the term to that variable. The resulting formula therefore still qualifies, and adding existential quantifiers in front makes no difference since we remove them before the test. Thus even if we used 12 on the antecedent of 11, we would have an earlier qualifying line.

Trace $H$ back to its axiom $M$. No major on this trace is marked. The only possible mark would be an 11 giving $H$, which we have just excluded. Thus $M$ is free. Could we use 12 on the trace? The 12 would be free, and so would the later detachment of the existential minor since neither premise is marked. Together with $M$ these would give three kept lines. Thus every minor occurs separately, with no prefix added. At most one of them is unmarked.

In 1a the first minor either is $H$ itself or occurs again after the second detachment. In 1b the second minor $B\to(E\to U)$ ends in $H$ and has too many antecedents to be a marked 11. Its detachment uses our one free inference. Tracing this minor back requires a different axiom from $M$, by the same argument as for 1b above. It too would be free, since starting from a marked 11 we could never get two antecedents. In 6 the disjunction and in 8 the double negation would give a spare line with undefined index outside the pool.

In 4 and 13 we have a separate outside conjunction with a side ending in the shape of $H$. If we could use this shape in the pool, that side would give index 13. The projected side in 4 cannot be marked, since otherwise detaching the conjunction would leave a marked 11 on our trace. The induction step in 13 is unmarked and gives no charge. As on pp.~\pageref{seq:outside}--\pageref{seq:outsideproof}, 4 would repeat the projected side and 13 needs two spare lines of this shape.

Finally in 10 write the premise as $\forall x\,V$. No mark or charge has tail $\forall x\,V$. Since $V$ ends in the shape of $H$, its tail starts with an existential quantifier. Thus the table gives no index and any spare line with tail $\forall x\,V$ is outside the pool and can pay for 13. So the trace of the premise must start with a counted 9 on a marked 11. As in the even case, $x$ is free in neither side of this 11. Its minor, even with an existential prefix, would qualify before $H$.

This proves $|F|\le |L|\le w$.

\subsubsection*{Using up all the spare lines}\label{seq:filled}

Now suppose $e=0$, position 1 is clean and $|L|=w\le3$. We will show that each tight entry projected from a group gives a different index of $L\setminus F$. The advantage of $|L|=w$ is that we know what every spare line is paying for.

Count one unit for each spare line outside the pool, and for each line counted in $w$ that we kept for the last conjunction or the last test. A kept unit can pay only for 13. The table assigns at most one index in $L$ to each of the other units. The pool can account for at most as many indices as it has lines. Since together they must account for all of $L$, we have the following consequences.
\begin{itemize}
\item Every unit outside the pool gives a different index in $L$. In particular we have at most one kept unit. A spare line in group $i$ gives $i$, as does one with tail $\neg\neg X$ or $\forall z\,X$ where $X$ has tail of shape $C_i$. Here there is no existential prefix, so none of these lines can be used for $i+1$ instead.
\item Take all the shapes we could use as first shapes in the rule for the pool. All the indices they give belong to $L$ and none is used outside the pool. Indeed for two lines we need a shape giving two indices. For three lines we need two shapes giving three different indices in all. As shown above we cannot have two shapes giving two indices each. In particular no first shape can give zero indices.
\end{itemize}

A first shape cannot have a side of shape $P$ or a side of the shape of an induction step $\forall x\,(B(x)\to B(Sx))$. Such a side gives no index. Thus we would need three lines and another first shape giving two indices. Neither of these two shapes can serve as the larger tail for the other, since each of the sides giving an index, as well as the one exceptional side, does not end in an outside conjunction. Hence the third line must work for both, just as in the proof of the pool count. Again this would require the third line itself to have a second line of the same tail shape.

Let $T'$ be a tight entry. As in Lemma~\ref{seq:third} it comes by detachment from 4, 8, 10 or 13. In 8 and 10 the required double negation or universal formula would need two spare lines outside the pool with undefined index. We can use at most one. For 4 or 13 an outside conjunction $G$ has an unmarked side of shape $P$ or an unmarked induction step. It cannot give a first shape in the pool, so by the argument on pp.~\pageref{seq:outside}--\pageref{seq:outsideproof} it comes from 3 by detaching both sides. In 4 this would repeat $T'$. In 13 only the base could give a charge. If the base is marked we need two spare lines with tail $G$, and if it is unmarked the two detachments and the axiom again require two spare lines of this shape.

Thus $T'$ is projected from a conjunction of shape $C_i$. Since group 1 is clean, it is a right projection. Write the earlier line as $D'=A'\land T'$. As in Lemma~\ref{seq:third} we have two free lines with tail $D'$, an axiom and an inference. For $i\le b$ the compensating inference for any double count in the group is different from both.

\subsubsection*{Which charge could pay for the projection?}

Call a spare line unprefixed if its tail has no existential prefix. First suppose $i\le b$. At most three remaining lines belong to the group, two charges and one spare. Thus the group gives at most one tight entry by Lemma~\ref{seq:third}, since two would need four remaining lines. For $i\in L\setminus F$ we need nothing more. For the other indices we will exclude the projection. We claim that both charges are in the group. Neither an unprefixed spare line outside the group nor a first shape in the pool gives $i$.

If $i\notin L$ no spare line in the group is possible, so the group uses both charges, allowing as usual for the compensating inference. No unprefixed spare line or first shape in the pool can give $i$.

Suppose $i\in F$. There is a separate line $W=\forall y\,D$ of shape $W_i$, where $D=A\land T$ and $T$ is missing. This follows from the definition of $F$ for $i\le11$. For $i=13$ and $k$ odd use the instance of $W_{13}$ in Lemma~\ref{seq:lasttest}. The right side of its last entry would always have value 13. In both cases $D\ne D'$ since $T'$ occurs separately. Tracing $W$ gives a free axiom $M$ with tail $D$ or $W$. The trace cannot start at $I_i$ since $T$ is missing and $e=0$. The axiom $M$ gives a third remaining line even after allowing for a double count, since the compensating inference cannot be this axiom. Thus both charges and one spare are in the group. That spare pays for $i$, proving the claim.

Here is a useful consequence of the claim. There is no separate outside conjunction $G=X\land Y$ with an unmarked side $X$ ending in a formula of shape $C_i$. Indeed $G$ cannot give a first shape in the pool, so it comes from 3 by detaching both sides. No charge can be made for $X$ since the charges for $i$ are inside the group. If $Y$ is marked no charge is possible and we need two spare lines with this tail. If $Y$ is unmarked we need three lines, only one of which can be charged. Again we would have two spare lines, making the shape of $G$ a first shape in the pool. The same holds with the sides interchanged. This applies even when the side in question is a bare conjunction.

For $i\notin L$ we can now repeat the proof in Section~\ref{seq:projection} for a group with just two remaining lines. The argument up to the four possibilities 4, 8, 10 and 13 uses only the count inside the group. In 8 or in 10 with a universally quantified implication, the required line outside the group could neither be charged to $i$ nor be spare, by the claim. The case of 10 with a universal quantifier directly on the conjunction was excluded there within the group. For 4 the projected side ends in $D'$ and cannot be marked since all its antecedents, if any, are marked. For 13 the base has this same shape and likewise cannot be marked. The preceding paragraph excludes both possibilities.

For $i\in F$ use $W$ again. Apart from the two free lines with tail $D'$ there are just $M$ and possibly a compensating inference for a double count. That inference has a conjunction as tail. Thus there is no free inference with tail a universal quantification of a conjunction of shape $C_i$. Any separate line of this latter form must come from $L_i$. In fact the only alternative would be an axiom followed by detachments of marks only, excluded in the proof of Lemma~\ref{seq:breaks}. A 12 on $L_i$ would require a free detachment.

Write the premise of $L_i$ as $Z\to D$. On tracing this premise backwards every line has tail $D$, so neither free line with tail $D'$ can occur. Exactly as in Lemma~\ref{seq:breaks}, only one free inference is possible, and only if $Z$ is marked. The argument there excluding 12 and reducing the starting axiom to 4, 8, 10 or 13 applies without change. In particular in 1a and 1b the earlier lines considered there also have tail $D$. The only way 10 could use a universal quantification directly on a conjunction of shape $C_i$ is with that universal formula as $Z$. This would require it as an earlier line although every such line comes from $L_i$ itself. In the other cases we have the same contradiction to the claim as for $i\notin L$.

\subsubsection*{The last projection for even $k$}

It remains to consider $i=13$ when $k$ is even. This position is a break, since otherwise $T'$ occurs before $D'$ by Lemma~\ref{seq:bare} and $e=0$. First suppose $13\in F$.

As in the proof for the last break, take the first line $H$ with final tail which is a conjunction or an existential formula and is false at every assignment in the modified evaluation for $C_{13}$. If $H=A\land T$, neither conjunct occurs separately, since the left side would be available and the right side of $T$ would have constant value 13. In particular $H\ne D'$. We have a free axiom and a free inference with tail $H$. Indeed the choice of $H$ rules out 11, even with a prefix on the minor. In the conjunction case $I_{13}$ is impossible since $e=0$ and $T$ is missing. The trace cannot use detachments of marks alone, as in Lemma~\ref{seq:bare}.

Hence $Z$ contains at least four lines, two with each tail. We kept at most four lines, the reserve, two charges and at most one unit of $w$. Thus all four have final tail, the unit pays for 13 and neither the table nor the pool can pay for 13 again. In particular there is no spare line with undefined index outside the pool.

Return to the trace of $H$. The exclusions of prefixes and disjunctions in the proof for the last break apply again. For the rest of that proof we used only the bound of three on the number of free lines with tail $H$, except when counting a possible charge outside $Z$. Here we have just two lines with tail $H$ and no charge outside $Z$ for 13. In particular 1b would need three lines ending in $H$, and 4 and 13 are excluded as before by the argument about outside conjunctions. In 8 or 10 the extra line outside $Z$ is again impossible. For 10 a counted 9 is ruled out by the same restriction on free occurrences as above.

Thus if 13 is not a break or $13\in F$, at most $|L|-|F|$ of our $c$ entries are tight. We need $m+w+3c-(|L|-|F|)$ lines, proving~\eqref{seq:full}.

Now let 13 be a break with 14 clean, $13\notin L$ and $|F|=w$. No group can give a tight entry. For even $k$ we kept just three lines for 13, since an extra unit could pay only for 13. Two tight entries projected here would need four lines with final tail. Allowing one gives $m+w+3c\le17$.

Suppose some assignment makes all $c$ right sides different from 13. If an entry with right side always equal to 13 occurs separately, apply this bound to the $c+1$ entries. Otherwise take $H$ as for $13\in F$. If it is a conjunction its right conjunct is missing, even with an existential prefix since $e=0$. Thus $H$ differs from any $D'$ giving a new projection. We again need a free axiom and a free inference with tail $H$, so even one such projection would require four lines with final tail.
\end{proof}

\clearpage
\section{Recovering the six instances in a proof tree}\label{tree:reverse}

We prove Lemma~\ref{tree:extract} using the notation of Section~\ref{tree:construction}. In particular $m=6$, $L=2$ or 3, $J=L+5m$ and $k=J+2q+2$. On a spine we follow major premises at detachments and the only premise at unary steps (Appendix~\ref{seq:system}). We give the comparisons of shapes for $L\ge1$ so that we can use them again in Section~\ref{tree:inferences}.

\subsection{Disjunctions and quantifiers}\label{tree:count}

Fix a proof of $F_n$ with at most $k$ lines. We obtain the \emph{shape} of a formula by replacing each atom by the letter $o$ and omitting the names of bound variables. Unlike Appendix~\ref{seq:reverse}, here we forget whether each quantifier is vacuous. Thus substitution of terms preserves shape. We use the same letters for formulas and their shapes when there is no ambiguity. Put
\[
\begin{aligned}
 C_d&=\forall^d o,\qquad C=C_J,\qquad H=o\land C,\\
 P_b&=\exists^b H,\qquad P=P_L,\qquad D_1=P,\\
 E_i&=P\lor D_{i-1},\qquad D_i=\exists E_i \qquad (2\le i\le m),\\
 X_j&=\exists^j(E_m\to C)\qquad (j\ge0).
\end{aligned}
\]
Thus $F_n$ has shape $X_q$ and $X_0=E_m\to C$. The last disjunction $E_m$ has no existential quantifier of its own in $F_n$. We include $D_m=\exists E_m$ for use in the proof. We will also use $P_b$ with $b>L$ and $X_j$ with $j>q$.

How many of the $J$ quantifiers in $C$ could we have introduced by 9? We first account for the $q$ outer existential quantifiers in $F_n$.

\begin{lemma}\label{tree:height}
The proof uses an 11 with consequent $X_j$ for every $1\le j\le q$. For some $1\le h\le J$ it never uses 9 to introduce $C_h$ on the right.
\end{lemma}

\begin{proof}
Fix $1\le j\le q$. Evaluate formulas in the natural numbers, making every formula of shape $X_j$ false at every assignment. This makes $F_n$ false. The change commutes with substitution since substitution preserves shape. As in Lemma~\ref{seq:required}, the rules preserve validity and the only positive existential quantifier displayed in the schemata is in 11. Thus we need an 11 with consequent of shape $X_j$.

Suppose 9 introduces $C_h$ on the right for every $1\le h\le J$. With $a$ leaves and $u$ unary inferences we have
\[
                     2a-1+J\le2a-1+u\le J+2q+2.
\]
Thus $a\le q+1$. We have room for at most one leaf other than the required 11s.

If an atom is a leaf, all the other leaves are the required 11s. Then every implication in the tree has a quantifier at the start of its consequent. Indeed this holds at the leaves, detachment can give only a quantified formula, 9 gives a universal consequent and 12 preserves the consequent. Thus 9 cannot introduce $C_1$ on the right, since it would need an implication with atomic consequent.

If no atom is a leaf, give every atom the value false, ignore quantifiers and make every disjunction of shape $E_2$ true. Use the usual truth tables elsewhere. The value depends only on shape, so 10, 11 and 13 hold. Axioms 14 through 17 hold also, and 18 through 21 are absent. The rules preserve truth. The only possible failure among the propositional schemata is a 6 with displayed disjunction $E_2$. Since $E_m$ is true and $C$ is false, $F_n$ is false, so we need this 6. Repeating the argument with $E_3$ gives a second 6, but we had room for just one leaf besides the required 11s.
\end{proof}

For the rest of the argument fix $h$ as in Lemma~\ref{tree:height}. Evaluate formulas in the natural numbers with one change. Make every formula of shape $C_h$ false at every assignment.

This evaluation commutes with substitution. All the axioms are still valid and all the rules used preserve validity. Indeed we may first evaluate the formula parameters of a schema by the new rule. Induction in 13 applies to the set of values for which its formula parameter is true. The displayed universal in 13 has implicational scope, and making the displayed universal in 10 false can only help. Thus no line of the proof can have any of the shapes
\[
                         H,\qquad E_i,\qquad C_d\quad(h\le d\le J)
\]
or any quantifier prefix of one of them. In particular $C_d$ is excluded for all $d\ge h$. We call these shapes \emph{forbidden}. They can of course occur inside a line. Unless otherwise indicated take $h\le d\le J$.

\begin{lemma}\label{tree:need}
We need a 6 with displayed disjunction $E_i$ for every $2\le i\le m$, a 12 introducing $D_i$ on the left for every $2\le i<m$ and a 12 introducing $P_b$ on the left for every $1\le b\le L$.
\end{lemma}

\begin{proof}
In addition to making $C_h$ false, make one of $E_i,D_i,P_b$ true, using the indicated ranges of indices. This makes $E_m$ true and $F_n$ false. Changing the value of a positive occurrence to true or a negative occurrence to false preserves truth. The sign is positive at the root of a formula and reverses at a negation or on entering the antecedent of an implication. The only negative disjunction displayed in the schemata is in 6. The only rule introducing an existential quantifier on the left is 12. Hence the three changes require respectively the indicated 6, the 12 for $D_i$ and the 12 for $P_b$.
\end{proof}

Mark all instances of 6 with displayed disjunction $E_i$ for $2\le i\le m$ and all instances of 11 with consequent $X_j$ for $j\ge1$, including $j>q$. Call the remaining axioms ordinary. Call a 12 introducing $D_i$ on the left for $2\le i\le m$ a \emph{guard}. Give a discount of one for each guard with $i<m$. For each subtree define its cost
\[
 p=\#\text{ leaves}-\#\text{ marked leaves}-\#\text{ discounted guards}.
\]
This cost is just for counting. We still count every line when measuring the length. On a spine we add the costs of all its minor proofs and one for an ordinary initial axiom, then subtract any discount on that spine. There is at most one discount, since after a guard the antecedent is forbidden and no more detachments on the spine are possible.

Let $f$ be the number of 12s introducing $P_b$ for $1\le b\le L$. We also use $p,f$ for the same counts within a subtree. For the whole tree,
\[
 a\ge p+(m-1)+q+(m-2),\qquad u\ge f+m-2.
\]
Since $2a-1+u\le L+5m+2+2q$ and $m=6$, we obtain
\begin{equation}\label{tree:countf}
                        L\le f\le L+11-2p.
\end{equation}
In particular $p\le5$. To see the reason for the discounts, look at the proof by cases. The $m$ instances of 11 for the cases cost one each. Each use of 6 costs zero and each of the $m-2$ guards saves one. Thus $E_m\to B$ costs just two. The projection and the lift by 1a and detachment from $B\to C$ to $E_m\to(B\to C)$ cost one each. With 1b this gives five, and the $q$ outer instances of 11 cost nothing.

For example, at $k=78$ the proof by cases has 36 leaves and seven unary steps. We mark five instances of 6 and 22 instances of 11. With the four discounts we get $p=36-5-22-4=5$. Four of the seven unary steps introduce the guards and two give the levels $P_1,P_2$ counted by $f$. The remaining step takes $P(G(x),x)\to C$ to $B\to C$.

We will show that $f<2L$. Thus for some $1\le e\le L$ exactly one application of 12 introduces $P_e$ on the left. This gives us a single path to follow in the tree. We will show that the proof has to use 1b with two minors costing two each. Finally we return to the number of lines to determine the quantifiers.

\subsection{Proofs of small cost}\label{tree:cheap}

To prove $f<2L$ we need to know what we can get for at most four units of cost. The difficulty is that a proof can have many lines even when its cost is zero. We begin with two restrictions on the shapes of these lines.

Call a line free if the proof ending at that line has cost zero. We give a list $K$ of shapes which includes all the free lines. For convenience write $Z$ for any $P_b$ with $b\ge1$ or any $C_d$ with $d\ge h$.

\begin{enumerate}
\item Include each marked 6 or 11, with any number of unary steps. Thus for a marked $U\to V$ include $\exists^s U\to\forall^t V$ for all $s,t\ge0$.
\item Include $R\to V$ with $R=\exists^s E_i$, $s\ge1$ and $i<m$, except when $V=Z$ or $V=T\to Z$.
\end{enumerate}

We use two necessary conditions for membership in $K$.
\begin{enumerate}
\item No $T$ and $T\to U$ both belong to $K$. Indeed every member is an implication, and the only possible implicational antecedents are $P\to Y$ and $X_0=E_m\to C$. No member has antecedent $P$ or a disjunction.
\item If $T\to U$ and $T\to(U\to V)$ belong to $K$, then $T$ is forbidden. Otherwise the second member would have to come from 6, with $T$ a possibly existentially prefixed $P\to Y$. The first member would also come from 6. Its consequent $U$ is a universal or has an implication as antecedent. But in the second member $U$ has nonimplicational antecedent $D_{i-1}$.
\end{enumerate}

For instance, to detach three times from 1b we need the three minor premises
\begin{equation}\label{tree:three}
                       A\to U,\qquad A\to(U\to V),\qquad A.
\end{equation}
If $A$ belongs to $K$, neither of the other two can belong to $K$ by the first test. If $A$ is outside $K$ and provable, at most one of the others belongs to $K$ by the second test.

\begin{lemma}\label{tree:zero}
Every proof in the tree has nonnegative cost and every free line has shape in $K$. A nonimplication of cost one is one of the following.
\begin{enumerate}
\item An atom or axiom 15.
\item A conjunction with both conjuncts in $K$, a disjunction with a disjunct in $K$, or a negation of an existential formula.
\item An existential with scope in $K$.
\item A universal obtained by 9 immediately before the last detachment. Removing that 9 gives the scope at the same cost.
\end{enumerate}
None of $E_i\to C_d$ for $2\le i\le m$, $D_m\to C_d$ and $X_j$ can have cost at most one.
\end{lemma}

\begin{proof}
Induct simultaneously on proof size. A marked 11 cannot lead to a guard. A marked 6 leading to a guard must have detached a possibly existentially prefixed $P\to Y$. This costs at least one since it is outside $K$. An ordinary axiom also pays for any discount on its spine. Thus the cost is nonnegative. Without a discount a free spine is a marked axiom with possible unary steps. Neither marked axiom can detach its first minor for free since the possibly prefixed $X_{j-1}$ needed by 11 is also outside $K$.

Suppose a free spine has a discount. We need to check the two exceptions in the second part of the definition of $K$. In either case we could remove the final unary steps to obtain at cost one
\[
               E_i\to V,\qquad V=Z\text{ or }T\to Z.
\]
In removing final 9s, $C_d$ can become $C_{d'}$, where $h\le d'\le d$, since 9 cannot introduce $C_h$. A marked 6 would require both its minors. The first $P\to V$ and the second $D_{i-1}\to V$ both cost at least one even with extra existential prefixes. This leaves an ordinary axiom with all minors in $K$. There can be no 12 on a detached antecedent since all the minors are implications, and no 9 before a detachment since the endpoint is an implication.

A direct 1a has the wrong consequent. After one detachment from 1a we would need $V$ in $K$, and after two we would recover the first minor, which cannot detach a further $K$ minor by the first test. In 1b two detachments would need $E_i\to U$ in $K$, and three are excluded by the two tests. An unmarked 6 cannot give this disjunction on the left or detach a disjunction. The axioms 4, 8, 10 and 13 require nonimplicational minors. A detachment from 11 gives an existential and a direct 11 with antecedent $E_i$ gives consequent $\exists E_i$. In 3 the last consequent is a conjunction, in 5 a disjunction, in 7 a negation. The individual axioms have incompatible shapes. This proves the exceptions.

A nonimplication of cost one has no discount. Except for individual axioms it ends by detachment. If 9 immediately precedes that detachment we have the universal case of the list. A marked 6 cannot detach its disjunction. A marked 11 needs a possibly prefixed $X_{j-1}$ at cost at most one in a smaller proof. For an ordinary axiom all minors belong to $K$. The preceding inspection leaves 3, 5, 7 and 11. In 7 the minor $T\to\neg U$ in $K$ requires $T$ to begin with an existential quantifier. This proves the list and excludes $X_j$ for $j>0$ since $X_{j-1}$ is outside $K$.

For $E_i\to C_d$ or $D_m\to C_d$ remove final unary steps. The exposed antecedent is a disjunction $E_i$ or the existential $D_m$ and there is no discount. The inspection for $E_i\to V$ applies with $V=C_d$ also to $D_m$, since no $K$ implication has that antecedent. The marked 6 again needs two paid minors. This excludes $X_0$ as well.
\end{proof}

\subsubsection*{Minor premises of total cost one}

Consider an ordinary initial axiom with at most one unit of cost among all the minor proofs on the spine. We make the following comparisons on shapes. Lemma~\ref{tree:zero} and its proof still apply if we keep only the shapes in the postulates and ignore the variable conditions, provided that we exclude the forbidden lines and introductions of $C_h$.

A 12 on a detached antecedent requires an existential minor of cost one. By the proof of Lemma~\ref{tree:zero} this minor was introduced by 11 and detachment, with its scope in $K$. Omit the 12, the 11 and its detachment, retaining the scope. This works on shapes since substitution does not change the shape. The only possible 9 before a detachment gives a universal endpoint.

There cannot be three detachments from 1b since at least two of \eqref{tree:three} are outside $K$. An unmarked 6 cannot have three detachments either. Its disjunction would cost one and have a $K$ disjunct whereas both corresponding implications belong to $K$. In 4 a conjunction of cost one can expose only a $K$ member, which cannot detach a further free minor. Neither a double negation for 8 nor the conjunction for 13 is available at cost one. In 10 the universal comes from 9 immediately before a detachment. Dropping that 9 and the use of 10 leaves the same shape at smaller cost. Deleting the 9 cannot expose a forbidden line since its universal prefix would then already be forbidden. A twice detached 1a also restores its first minor at smaller cost.

\begin{lemma}\label{tree:two}
A proof of $X_j$ of cost at most two has $f\ge mL$. More generally a proof of $E_i\to C_d$ of cost at most two has $f\ge iL$, and so does a proof of $D_i\to C_d$ of cost at most one for $2\le i<m$.
\end{lemma}

\begin{proof}
First, $P_b\to C_d$ at cost one comes from projecting $C$ out of $H$ and using $b$ applications of 12. Indeed after removing final unary steps no antecedent $\exists^s H$ can head an implication in $K$. With only $K$ minors the inspection of Lemma~\ref{tree:zero} leaves just this projection.

Next consider $E_i\to C_d$ at cost at most two before any discount. A 1b with two detachments needs two paid minors and a once detached 1a needs the forbidden $C_d$. The other detours are excluded by the preceding comparisons, since $E_i\to C_d$ at cost one is impossible by the same argument as for $E_m$ in Lemma~\ref{tree:zero}. Only the marked 6 remains, with two minors of cost one,
\[
                    P\to C_{d'},\qquad D_{i-1}\to C_{d'}.
\]
Here $h\le d'\le d$. No extra existential prefix can occur on either minor by Lemma~\ref{tree:zero} since neither scope is in $K$.

For $D_i\to C_d$ at cost one with $2\le i<m$ the same argument forces the guard and this pair of minors. Without the guard the only apparent extra possibility is a 1b with two free minors, but its second minor $D_i\to(T\to C_{d'})$ is excluded from $K$. Thus starting at $E_i\to C_d$ and following the disjunctions gives $i$ separate projections with $L$ introductions each. Take $i=m$ and $d=J$ for $X_0$.

Finally, for $X_j$ with $j>0$ a marked 11 can detach a possibly prefixed $X_{j-1}$. With $s$ extra quantifiers on $X_{j-1}$, pass to the smaller proof of $X_{j-1+s}$ even if $j-1+s>j$. An ordinary axiom has at most one unit for its minors. The same comparisons exclude detours, and every 11 with consequent $X_j$ is marked. Thus we reach $X_0$ since the proof gets smaller at every step, even when the subscript increases.
\end{proof}

Lemma~\ref{tree:zero} rules out $p\le1$. If $p=2$, Lemma~\ref{tree:two} gives $f\ge mL=6L$, while \eqref{tree:countf} gives $f\le L+7$. This is impossible for $L=2,3$, so $p\ge3$. With $p=3$ the count still allows us to use every level twice. We will first rule this out when none of the four discounted guards repeats. We will then see exactly what is left to check if we allow such a repetition or one more unit of cost.

\subsubsection*{Proofs of cost three}

We first make a comparison which we will also use later. When a free implication $A\to T$ comes from a marked 6 we have
\begin{equation}\label{tree:AT}
       A=\exists^a(P\to Y),\qquad
       T=\forall^s\big((D_{i-1}\to Y)\to(E_i\to Y)\big)
                     \qquad(a,s\ge0).
\end{equation}
We call obtaining $A\to T$ from $T$ by 1a and detachment a \emph{lift}.

\begin{lemma}\label{tree:compare}
For the shapes in \eqref{tree:AT}, an implication $A\to(T\to V)$ of cost one can only come from a direct 1a or 3, possibly followed by applications of 12.
\end{lemma}

\begin{proof}
Remove final 12s. The antecedent still has the displayed form with possibly a smaller $a$. A lift needs $T\to V$ in $K$. This is impossible since $T$ is universal if $s>0$, and for $s=0$ its antecedent is an implication. Direct 1b requires $T$ to have antecedent $P$, and a once detached 1b requires $T=P$. Two detachments need two $K$ minors with common antecedent $A$, impossible by the second test for $K$. Direct 6 requires $T=R\to Y$, impossible by size or the universal prefix. A once detached 6 needs $T$ disjunctive. A 7 would need $T=P\to\neg Y$ or have a negation in place of $T\to V$. The other axioms have incompatible antecedents or consequents.
\end{proof}

\begin{lemma}\label{tree:threecost}
If no discounted guard repeats, a proof of $X_j$ of cost at most three has $f\ge mL$. Under the same restriction a proof of $E_i\to C_d$ of cost at most three or of $D_i\to C_d$ of cost at most two for $2\le i<m$ has $f\ge iL$.
\end{lemma}

\begin{proof}
Suppose $f<mL$, so no subtree of cost at most two proves any $X_j$ by Lemma~\ref{tree:two}. Work on shapes as before. Induct on proof size for the four rows, including $X_0$ in the third.
\[
\begin{array}{l@{\qquad}c@{\qquad}c}
 \text{conclusion}&\text{maximum cost}&\text{minimum } f\\ \hline
 P_b\to C_d\quad(0\le b\le L)&2&b\\
 D_i\to C_d\quad(2\le i<m)&2&iL\\
 E_i\to C_d\quad(2\le i\le m)&3&iL\\
 X_j\quad(j>0)&3&mL
\end{array}
\]
Remove final unary steps. Removing a 9 lowers $d$ but keeps $d\ge h$. Removing a 12 in the first row reduces $b$ by one and accounts for one of the required steps. Removing the guard in the second row gives the third row at a cost of at most three.

First consider a minor premise of cost at most two. Up to the deletions below, a conjunction, a disjunction or an existential comes from 3, 5 or 11 respectively with the usual detachments. A double negation is impossible and a universal comes from 9 before the last detachment. Indeed a marked 11 would need a possibly prefixed $X_j$ of cost at most two. A marked 6 cannot detach its disjunction. For an ordinary axiom there is at most one unit for its minors, so the inspection preceding Lemma~\ref{tree:two} applies. This allows us to delete a twice detached 1a, a 10 against a 9 or a 12 against an 11. In 7 a double negation would require two implications with negative antecedent, neither in $K$.

In the four rows we may therefore omit any 12 whose new antecedent is detached, except on a spine starting with a marked 11, which we treat separately. Indeed the existential minor costs at most two. This is clear for an ordinary axiom. A marked 6 giving $E_i\to C_d$ needs two minors, neither free even with existential prefixes. Keep the proof of the scope of the existential minor and omit its 11 and detachment. If the 11 itself detached an existential prefix introduced by 12, cancel that pair first. On shapes we can interchange 9 and 12 if needed. These deletions do not increase $f$ or repeat a guard. Removing a quantifier cannot expose a forbidden line since its quantification would already be forbidden.

If the spine starts from a marked 11 giving $X_j$, pass to the smaller proof of $X_{j-1+s}$, where $s$ is the number of 12s applied to the 11. A marked 6 giving $E_i\to C_d$ uses $P\to C_d$ and $D_{i-1}\to C_d$, each of cost at most two. The two smaller proofs contribute at least $L$ and $(i-1)L$ steps by induction, using $D_1=P$.

For an ordinary axiom we have at most two units for the minors. A twice detached 1a restores the first minor. In 4 or 13 keep the appropriate conjunct, the first in 13. For a 6 with three detachments take the disjunct used in 5 and detach it from the corresponding implication. Keep any subsequent detachments in each case. Each deletion gives a smaller proof of the same shape without increasing cost or $f$, so we can apply induction. The preceding observations exclude 8 and remove 10 against 9. A once detached 1a with consequent $C_d$ needs the forbidden $C_d$. Apart from 1b this leaves only the projection from $H$ in the first row with $b=0$.

After two detachments from 1b, to obtain $G\to C_d$ we need
\[
                    G\to T,\qquad G\to(T\to C_d).
\]
For $G=P_b$ neither is free and we have just one unit. For $G=E_i$ these cost at least one and two respectively, by the check of the exceptions in the definition of $K$. For $G=D_i$ we have just one unit and the second implication is outside $K$. Thus $G\to T$ is free. Since $D_i$ is neither a prefixed $P\to Y$ nor an $X_j$, its proof uses the guard introducing $D_i$. The second implication must use this guard again. Indeed without it a direct 1a would require $D_i=C_d$, a lift would need $T\to C_d$ in $K$ and a twice detached 1b would again require a free implication with antecedent $D_i$. The other possibilities at cost one have the wrong antecedent or consequent. This is where we use the restriction on repeated guards.

Finally suppose we detach at least three times from 1b. By the two tests for $K$, two of the three minors in \eqref{tree:three} cost one each. The other and all subsequent minors are free. Thus we are in the third or fourth row.

Suppose $A$ is free. Use it twice to obtain $U$ and $U\to V$, detach $U$ and retain the later detachments. We now have a proof of the same shape at cost two. The new line $U$ cannot be forbidden. Indeed the proof of the list in Lemma~\ref{tree:zero} needs the exclusion of forbidden lines only for the premises. It excludes all forbidden conjunctions, disjunctions and existentials. For a forbidden universal remove the 9 and repeat, since 9 cannot introduce $C_h$.

Copying $A$ may increase $f$ or repeat a guard, but the cost-two inspection in Lemma~\ref{tree:two} uses neither restriction. Every deletion of an ordinary detour in that argument lowers the cost below two, already impossible by Lemma~\ref{tree:zero}. The final spine must start with a marked 11 or 6. There are at least two detachments, excluding 11. A marked 6 can have only two detachments, and its first minor cannot be the free $A$.

If $A$ is not free, one of the implications in \eqref{tree:three} is free. It comes from a marked 6, since a guard has forbidden antecedent and a marked 11 would need $A=X_j$ at cost one. Thus $A=P\to Y$ with no extra existential prefix, since an existential at cost one must have its scope in $K$.

If $A\to U$ is free, apply Lemma~\ref{tree:compare} with $T=U$ to $A\to(U\to V)$. Direct 1a gives $V=A$ and direct 3 gives a conjunction. Neither can detach further or be the required conclusion.

If $A\to(U\to V)$ is free, then $V=E_s\to Y$ for some $s$. We cannot detach $E_s$, so $Y=C_d$. But the first implication
\[
                     (P\to C_d)\to(D_{s-1}\to C_d)
\]
cannot cost one. Direct 1a would require $C_d=P\to C_d$ and a lift would need $D_{s-1}\to C_d$ in $K$. Direct 1b, 6 or 7 requires an implicational $D_{s-1}$. A once detached 1b requires $C_d$ implicational and a once detached 6 requires $D_{s-1}$ disjunctive. Two detachments from 1b violate the second test for $K$. This finishes the induction.
\end{proof}

\subsubsection*{Can we use every level twice?}

Suppose $f\ge2L$. If we use $s$ discounted guards in addition to the four required by Lemma~\ref{tree:need}, both lower bounds on $a$ and $u$ preceding \eqref{tree:countf} increase by $s$. Hence
\[
                2p+3s+f\le L+11,\qquad p\ge3.
\]
If $s>0$ this forces $L=2$, $p=3$, $s=1$ and $f=4$. If $s=0$ then $f\le L+5<6L$. By Lemma~\ref{tree:threecost} we have $p\ge4$, so $p=4$ and $f\le L+3$.

\phantomsection\label{tree:threerows}In either case we have a proof in the first row of the following table, since $L+3<3L$ for $L=2,3$. We exclude the three rows for every $L\ge1$. We allow $s=0$ or 1, with at most $1+s$ uses of any given discounted guard. The other rows are included so that we can pass to a smaller proof. Indeed a proof by cases of $E_6\to C_d$ needs $D_5\to C_d$. Removing the guard introducing $D_5$ then leads to the last row.
\[
\begin{array}{l@{\qquad}c@{\qquad}c}
 \text{conclusion}&\text{maximum cost}&\text{bound on } f\\ \hline
 X_j\ (j\ge0)\ \text{or}\ E_6\to C_d&4-s&f<3L\\
 D_5\to C_d&3-s&f<2L\\
 E_5\to C_d&4-s&f<2L
\end{array}
\]
Counting unary steps alone would not suffice, since with $L=2$ and $s=0$ we could still have a 9. Instead we allow any number of 9s except those introducing $C_h$ on the right.

\subsubsection*{Substitutions in the minimum proof}

For this argument and the minimum proof argument in Section~\ref{tree:path}, we enlarge the system. A lower bound for the larger system applies to every original proof. Allow substitution instances of the eight individual arithmetic axioms and of 13, and changes of bound names. In particular the conclusion $A(x)$ in 13 can be $A(t)$ for any $t$ free for $x$. This preserves validity and shapes and lets us substitute terms for free variables throughout a proof. In 9 and 12 first rename the variable being quantified away from the substituting terms. Similarly in 10, 11 and 13 rename the variable of the schema before composing substitutions. None of this changes the marks, discounts or forbidden shapes. We return to the original proof tree in Section~\ref{tree:recover} to recover the substitutions in the six instances of 11.

Fix $s$. Of all proofs in the enlarged system meeting the conditions in any one of the three rows, choose one with the fewest lines, breaking ties in favor of smaller cost. Thus no proper subproof of cost at most $4-s$ gives an $X_j$. We can also rule out any change in a subtree that keeps its conclusion, decreases its cost and increases neither the length nor the number of times either unary rule introduces any given shape. \phantomsection\label{tree:deletions}We use the following deletions when there are no intervening unary steps except as indicated.

\begin{enumerate}
\item A twice detached 1a restores its first minor. A projection from a conjunction obtained by 3 keeps the selected conjunct. In a 6 with three detachments and a disjunction obtained by 5 we may keep the chosen disjunct and detach it from the corresponding implication.
\item If 10 instantiates a universal obtained by 9 immediately before detachment, substitute the instantiating term in the proofs before that detachment. The variable condition on 9 leaves the minor of that detachment unchanged. If a 12 is followed by detachment of an existential obtained by an ordinary 11, substitute its witness in the proof before 12. Any 9s following the 12 before detachment can be restored after renaming their variables away from the witness.
\item In \eqref{tree:three} the second implication cannot be a direct 1a, since we could just keep $A$. Neither implication can be a lift. Detach $A$ from the other implication and use the lifted premise to get $V$. If the second implication is a direct 3, giving $A\land U$, then either projection can still be deleted. Keep $A$ or detach it from $A\to U$.
\end{enumerate}

\smallskip
\noindent\emph{Minor premises.} If the last spine starts with an ordinary axiom and has no discount, it leaves at most $3-s$ units for all its minor proofs. In any subproof of cost at most $3-s$, a universal comes from 9 immediately before the last detachment, a disjunction from 5 and an existential from an ordinary 11. A conjunction comes from 3, either by the usual detachments or by the last construction in the list above. Every double negation is a quadruple negation.

We verify this by induction on proof size. If there is a 12 before a detachment on the spine, take the last 12 before that detachment. The existential minor has cost at most $3-s$, since a discount would leave an implication with forbidden antecedent. By induction we can cancel this 12 against an ordinary 11. If a 9 precedes detachment, the last such 9 immediately precedes the detachment and the result is a universal. Otherwise neither marked axiom can give a nonimplication. A marked 6 cannot detach its disjunction, and a marked 11 would require a proof of an $X_j$.

An ordinary initial axiom leaves at most two units for the minors. Use the deletions above. In 13 the conjunction costs at most two, so it must come directly from 3. Indeed \eqref{tree:three} with its 1b costs at least three by the two tests for $K$. Since the second conjunct costs at least one, the first is free. Thus 13 gives a shape in $K$ and we have nothing left for a further paid minor. No free minor can detach by the first test. A double negation $\neg\neg R$ from 7 needs $\neg R\to S$ and $\neg R\to\neg S$. Each costs one since neither is in $K$. The second must be 8, since a lift needs a free negation and a twice detached 1b needs a free implication with negative antecedent. Thus $R=\neg\neg S$. The double negation costs three, leaving no room for 8.

Only three or more detachments from 1b remain to be checked. Write $u,v,w$ for the costs of
\[
                       A\to U,\qquad A\to(U\to V),\qquad A
\]
respectively. Two of $u,v,w$ are one and the third is zero by the two tests for $K$. Further minors are free. A free implication among the first two must come from a marked 6, since $A$ is proved and cannot be an $X_j$. Thus $A=P\to Y$ without an existential prefix, since an existential at cost one has scope in $K$. If $v=0$, then $V=E_i\to Y$ cannot detach. If $u=0$, Lemma~\ref{tree:compare} leaves only direct 3 after the deletions, giving the exceptional conjunction.

If $w=0$, write $A=R\to S$ in $K$. Thus $R$ is neither a negation nor a member of $K$. We make a comparison which we will use once more. Suppose
\[
             u=v=1,\qquad w\le1,\qquad A=R\to S.
\]
In this comparison assume also that $R$ is neither a negation nor a member of $K$. In $A\to(U\to V)$ a direct 1b leaves $V$ with antecedent $R$, a direct 3 gives the exceptional conjunction and a direct 7 gives $\neg R$. A direct 6 leaves a disjunctive antecedent different from all $E_i$, since this 6 costs one. A lift would shorten the proof, and two detachments from 1b violate the second test for $K$. There are two remaining possibilities.
\begin{enumerate}
\item After one detachment from 1b we have $U=R$, $S=S'\to V$ and $R\to S'$ free. Now $(R\to S)\to R$ cannot cost one. A lift requires $R$ in $K$, contrary to the first test. A final 9 requires $R$ universal, impossible for the antecedent of a free implication. No direct axiom gives this smaller $R$, a single detachment from 1b or 6 would make $R$ contain itself properly, and two detachments from 1b again violate the second test.
\item After one detachment from 6 we have $A=R\to V$, $U=W\lor R$ with earlier minor $W\to V$. At cost one $A\to U$ can only come from 5 with $W=A$, since a lift would need a disjunction in $K$. Hence $U$ cannot be $E_i$, so $W\to V$ is free. But a free implication with provable antecedent $R\to V$, where $(R\to V)\ne X_0$, must come from a marked 6, and then its consequent is larger than $V$.
\end{enumerate}
For $w=0$ neither $R$ nor a disjunction can detach for free, and $\neg R$ is not a double negation. This proves the description of the nonimplications.

We will use the corresponding short list for implications. With cost at most two and no final unary steps we can have a direct axiom, one detachment from 1a, 1b, 3, 6, 7 or 16, or two detachments from 1b or 6. Indeed the same cancellations apply and three detachments from 1b would cost at least three.

\smallskip
\noindent\emph{The last spine.} A final 9 just lowers $d$ when removed, keeping $d\ge h$. Removing a final 12 in the middle row on p.~\pageref{tree:threerows} gives the last row. Both contradict minimality. A marked 11 giving $X_j$ needs a smaller proof of $X_{j-1+a}$ if there are $a$ applications of 12 before detachment.

A marked 6 giving $E_i\to C_d$ needs $P\to C_d$ and $D_{i-1}\to C_d$, possibly with extra existential prefixes. Both cost at least one even with these prefixes, so each costs at most $3-s$. Thus we could cancel any extra prefix against an ordinary 11. Both proofs need all $L$ levels by the evaluation of Lemma~\ref{tree:need}, applied to each separately. For $i=6$ this leaves fewer than $2L$ applications for the second proof, putting it in the middle row of the table. For $i=5$ the last row allows fewer than the required $2L$ applications in all.

For an ordinary axiom the description of the minor premises gives all the preceding deletions and excludes a 12 before detachment. A 9 there would give a universal conclusion. An 8 applied to a quadruple negation leaves a double negation. For 13 keep the first conjunct, which has the shape of the conclusion, and any further detachments. This saves at least three units.

Indeed we drop 13 and 3, and also the proof of the universal second conjunct or, in the exceptional case, the 1b. We would have cost at most one for the first or last row, or zero for the middle row, impossible by Lemma~\ref{tree:zero} and its proof. A lift would need the forbidden $C_d$. No direct axiom or other single detachment has a required shape. We are left with 1b.

\smallskip
\noindent\emph{Two detachments from 1b.} To obtain $G\to C_d$ we need
\[
                     G\to T,\qquad G\to(T\to C_d).
\]
For $G=E_5$ or $E_6$ these cost at least one and two respectively by the check of the exceptions in the definition of $K$. We have at most three units for the pair.

For $G=D_5$ we have $2-s$ units and the second implication cannot be free. The costs of the two premises, in order, can only be $(0,1),(0,2),(1,1)$. For $s=1$ only $(0,1)$ is possible.

A free first implication has the guard introducing $D_5$ among its final unary steps. So does a second implication of cost one. Indeed without it the inspection in Lemma~\ref{tree:threecost} leaves only two detachments from 1b, requiring two free implications with antecedent $D_5$. These would use the guard twice, forcing $s=1$. But then the first implication is free, requiring a third use.

Omit these final guards, retaining any final 9s. First rename the variable of a guard away from the variables quantified by these 9s. Omitting a guard raises the cost by one. Thus we need
\[
         G'\to T\quad\text{at cost at most one},\qquad
         G''\to(T\to C_d)\quad\text{at cost at most two},
\]
where $G',G''$ are among $E_6,E_5,D_5$. If $D_5$ remains, its guard is unavailable in that proof. Indeed at least one proof used the guard, and a use in each forces $s=1$. Then the costs were $(0,1)$ and we have just removed both guards.

The second implication must be a lift. We use the preceding deletions, so no 12 on this spine precedes a detachment. Two detachments from 1b would require a free implication with antecedent $G''$. A marked 6 needs both $P\to(T\to C_d)$ and $D_{i-1}\to(T\to C_d)$ paid. The minor $P\to(T\to C_d)$ cannot cost one. After removing final 12s, no $P_b$ heads a free implication, a lift needs $T\to C_d$ free and neither projection from $H$ gives an implication. For either antecedent $G''$ or $P_b$, a direct 1a would require the antecedent to be $C_d$ and 3 would give a conjunction in its place. The other direct and once detached sources have the wrong shape. Three detachments from 1b would cost at least three in all.

Thus $T\to C_d$ costs at most one. Up to an existential prefix, $T$ must be one of
\[
             C_{a+1},\qquad C_a\land B,\qquad B\land C_a,\qquad
             \neg\neg C_a,\qquad D_2,\qquad h\le a\le d.
\]
Indeed remove final unary steps. Without a discount, a marked 6 would need two paid minors. A twice detached 1b or unmarked 6 would need a $K$ member ending in $C_a$ after one or two antecedents. The inspection with free minors for an ordinary axiom leaves only 10, 4, 13 and 8. A discount introducing $D_i$ requires $iL$ applications of 12 at the $L$ levels by Lemma~\ref{tree:two}, so $iL<3L$ gives $i=2$.

None of these choices works for $G'\to T$. A universal $T$ is excluded by the same inspection as for $E_i\to C_d$ and $D_i\to C_d$ without a guard. This applies also to $C_{J+1}$ since only the lower bound $h$ matters. A lift needs $T\in K$, two detachments from 1b need a free implication with antecedent $G'$, and 11 gives $\exists G'$. A once detached 3 gives $U\land G'$ with $U\in K$, so neither conjunct is $C_a$.

Finally a marked 6 needs $P\to T$ paid and $D_{i-1}\to T$ free. Since $D_{i-1}\to T$ is free we cannot have $T=P_b$ for $b\ge1$. In the proof of $P\to T$ remove final 12s. As above no $P_b$ heads a free implication, and a lift would require $T\in K$. A direct 11 gives $P_{b+1}$, a projection from $H$ gives $o$ or $C$ and a once detached 3 gives $U\land P_b$ with $U\in K$. The remaining possibilities give implications or disjunctions. This excludes the pair.

\smallskip
\noindent\emph{Three or more detachments from 1b.} Now $u+v+w$ plus the cost of all subsequent minors is at most three. At cost one the list of possible implications is still long. To restrict it, make $P$ true while keeping $C_h$ false. All the conclusions in our table are now false. We claim that every free line is valid in this evaluation and that an invalid line of cost one is an implication with forbidden antecedent of one of the forms
\[
             P_b\quad(b\ge L),\qquad \exists^a E_i\quad(a\ge1,\ i<m).
\]

Induct on proof size. All axioms are valid. A 12 introducing $P$ can fail to preserve validity, but the preceding implication with antecedent $P_{L-1}$ is outside $K$, so this costs at least one. A discounted guard could give an invalid line for free only from an invalid implication of cost one with a disjunction as antecedent, contrary to induction. Other unary steps preserve validity and the indicated forms.

In a detachment at cost at most one, an invalid major would have forbidden antecedent. If the minor is invalid, the major must be free. Its antecedent is proved at cost one and hence is neither forbidden nor an $X_j$. Thus this major can only be a marked 6 with possible unary steps. Its consequent
\[
                  (D_{i-1}\to Y)\to(E_i\to Y)
\]
is valid even with universal prefixes, since $D_{i-1}$ and $E_i$ are true. This proves the claim.

Suppose first that $u,v,w$ are all positive. Then each is one and all later minors are free. Both implications in \eqref{tree:three} are valid since their antecedent is proved. Hence $A$ is invalid, so $A=R\to S$ with $R$ forbidden and existential. Use the comparison for $u=v=1$, $w\le1$ and $A=R\to S$ above. An implication with antecedent $R$ cannot detach, and a disjunctive antecedent cannot detach for free. Neither antecedent is $E_5$ or $E_6$, and we are in the first or last row since the cost is four. A conjunction or a negation cannot continue either.

Suppose $w=0$. Then $u,v\ge1$. If the whole proof costs at most three the claim again gives validity, a contradiction. Thus the cost is four and no discounted guard repeats. As in Lemma~\ref{tree:threecost}, use $A$ twice to obtain $U$ and $U\to V$, detach $U$ and retain the later detachments. This lowers the cost to three. At worst we double $f$, so the new proof has $f<6L$ for the first row and $f<4L<5L$ for the last row.

Why can we still use the cost-three argument after copying $A$? The last spine has at least two detachments, excluding a marked 11. A marked 6 could have only two and could not have the free $A$ as its first minor. For an ordinary initial axiom, the only step in the proof of Lemma~\ref{tree:threecost} comparing the guards in two different minor proofs was for a conclusion $D_i\to C_d$. We have neither that conclusion nor the marked 6 that could require it as a premise. Each new premise separately still has no repeated guard. Any ordinary deletion lowers the cost to at most two, impossible by Lemma~\ref{tree:two} with the indicated bounds on $f$. If the three-detachment case copies a free minor once more, its cost-two inspection excludes the resulting spine independently of $f$.

Finally suppose one of the implications in \eqref{tree:three} is free. It again comes from a marked 6, so $A=\exists^a(P\to Y)$. If the other implication costs one, we argue as follows.

\begin{enumerate}
\item For $u=0$ we have $U$ of the form $T$ in \eqref{tree:AT}. By Lemma~\ref{tree:compare}, after any final 12s are removed the second implication comes from 1a or 3. Thus $V$ is a possibly existentially prefixed $P\to Y$ or a conjunction. Neither can detach or be one of the required conclusions.
\item For $v=0$ we have $V=E_i\to Y$. Hence $Y=C_d$ and $i=5$ or 6. For $A\to(D_{i-1}\to C_d)$ remove any final 12s. If an existential prefix remains on $A$, a direct 1a or 3 has the wrong consequent, a lift needs $D_{i-1}\to C_d$ in $K$ and a twice detached 1b violates the second test. With no prefix use the check at the end of Lemma~\ref{tree:threecost}.
\end{enumerate}

It remains to allow cost two for the other implication. Then $w=1$, so $a=0$ by Lemma~\ref{tree:zero}. Write this other implication as $A\to Z$, where
\[
 Z=U\to V\quad\text{if }u=0,\qquad
 Z=D_{i-1}\to C_d\quad\text{if }v=0.
\]
In either case the antecedent of $Z$ is neither $P$ nor a disjunction. A lift would shorten the proof and the other direct and once detached possibilities are excluded as above. This leaves a twice detached 1b with minors
\[
                       A\to W,\qquad A\to(W\to Z).
\]
The second minor cannot be free, since $Z$ would then have a disjunctive antecedent. Thus $A\to W$ is free, from a marked 6. Apply Lemma~\ref{tree:compare} with $T=W$. A direct 1a gives $Z=A$, impossible since the antecedent of $Z$ is not $P$, and 3 gives a conjunction. This excludes the three rows of the table.

Returning to the line count with $L=2,3$, we have proved $f<2L$. By Lemma~\ref{tree:need} there is an $e$ with $1\le e\le L$ such that exactly one 12 introduces $P_e$ on the left. Call this the \emph{exceptional step}.

\subsection{The path of invalid formulas}\label{tree:path}

Keep $C_h$ false and make $P_e$ true. Now all $P_b$ with $b\ge e$, all $E_i$ and all $D_i$ are true. Only the exceptional step can take valid premises to an invalid conclusion. Call a line \emph{active} if it is invalid in this evaluation. Since $F_n$ is invalid, we can go back from it to an invalid premise at each step until we reach the exceptional step. Every active line has that step in its subtree. Thus the active lines form exactly one path. Every subtree off this path has only valid lines. We call these subtrees and their lines \emph{dormant}.

The path cannot pass through a spine starting from a marked 6. Apart from a possible universal prefix, the first detachment gives
\[
                        (D_{i-1}\to Y)\to(E_i\to Y),
\]
which is valid since $D_{i-1}$ and $E_i$ are true. It remains valid with applications of 9 and 12.

If there is a second detachment, at least one of the two minors is dormant, since their proofs are disjoint. Why does this give validity of $Y$ even if the minor has an existential prefix? Before either detachment we have a copy of $Y$ on each side of the implication. Neither 9 nor 12 can bind a free variable of $Y$, since the first such application would violate the variable condition on the other side. Thus the dormant minor gives validity of $Y$, so the result of the second detachment is valid. Since $E_i$ is forbidden there is no third detachment.

We allow a guard on the last disjunction and prove the same lower bound on the cost for all the shapes
\begin{equation}\label{tree:targets}
        G\to C_d\quad (G=E_m,D_m),\qquad X_j\quad (j>0).
\end{equation}
Each is false at every assignment. In particular we will not need to assume that a subproof ends at the particular sentence $F_n$ or that its index $j$ is at most $q$.

Keep the prohibition on introductions of $C_h$ and allow at most one exceptional step. Use the same enlargement by substitutions and changes of bound names as in Section~\ref{tree:cheap}. We will return to the original proof before extracting any terms from it.

Let $r$ be the minimum cost of a proof of any of \eqref{tree:targets} in this enlarged system. We now minimize cost alone, so a simplification may increase the length. The given proof shows $r\le5$. Every proof considered in the minimum has exactly one exceptional step and hence a single path of active lines. In particular no subproof of cost strictly below $r$ can end in any $X_j$.

At the end of a minimum proof of $X_j$ we may have a marked 11. If it was followed by $s$ applications of 12 before detachment, its minor has shape $X_{j-1+s}$. Pass to this smaller proof of the same cost. Continue until the final spine no longer starts with a marked 11.

\subsubsection*{Simplifying a minimum proof}

We give the simplifications we will use. Any change preserving the formula at a vertex and strictly lowering the cost there is impossible. We need not keep the same path of active lines, since the last formula is still invalid and the tree must still have the exceptional step.

We use the three groups of deletions on p.~\pageref{tree:deletions}, including cancellation of 10 against 9 and of an ordinary 11 against 12. As before we check for intervening unary steps. In the case of three detachments from 1b we will need two further observations about the minor premises
\[
                        A\to U,\qquad A\to(U\to V),\qquad A.
\]
\begin{enumerate}
\item A lift can still be deleted if it has final unary steps. We can recover its whole consequent at a cost no greater than that of the lifted implication. Indeed let $Q$ be a closed marked 6, of cost zero. From the formula $Z$ used for the lift, obtain $Q\to Z$ by 1a and detachment. Restore all final 9s, which are legal since $Q$ is closed, and detach $Q$. Any 12s on the old antecedent can be omitted since $A$ is provable and hence none of them was discounted. We still save the initial 1b.
\item Suppose $A$ was introduced by an ordinary 11 and both implications got their antecedent $A$ by 12. Use the witness to cancel both 12s simultaneously. Use 1b with the unprefixed minor in place of $A$. As above any 9s after a 12 can be restored. We save the 11.
\end{enumerate}

There is one more simplification when $A$ is dormant and costs at most one. Detach $A$ from each of the two implications separately and then detach $U$. This drops 1b and duplicates a proof costing at most one and containing no exceptional step. Thus the cost cannot increase.

A proof of cost one can have many lines, so duplicating it can increase the number of lines. How do we know that these duplications must stop?

We assign values to proofs by the shape of the conclusion. For a nonimplication use the positive integers. For $A\to B$ use the strictly increasing functions from the values for $A$ to those for $B$. Write $f<g$ if $f(x)<g(x)$ at every argument $x$. At each detachment apply the function to its argument. By induction on shape choose a value and a strictly increasing integer measure as follows. Start with 1 and the identity measure for nonimplications. For a function take the measure of its value at the chosen argument. For the chosen function send each argument of measure $n$ to the chosen output increased by $n$, with addition defined pointwise. Interpret each unary rule by a strictly increasing function in the same way. Give the axioms other than 1b the chosen values.

Let $f,g,a$ be the values of the three minor proofs in order. After duplication the value at the third detachment becomes $g(a)(f(a))$. So give 1b the function
\[
                     f,g,a\longmapsto g(a)(f(a))+1,
\]
which is strictly increasing in each argument. Each duplication strictly decreases the value at this detachment. A decrease in either premise decreases the value at a detachment. Unary steps also preserve strict decrease. Thus the integer measure at the root decreases.

Thus choose a minimum proof with no marked 11 at the start of its final spine and no further such simplification possible. Indeed this duplication cannot give a new final spine starting with a marked 11. The detachment of $U$ has a major premise itself obtained by detachment, and a marked 11 cannot detach twice. At the end we will check that no simplification preserving the cost was needed in the original proof.

\subsubsection*{Active lines of cost one}

Say that a formula ends in $V$ if removing zero or more initial antecedents leaves $V$.

\begin{lemma}\label{tree:active}
There is no free active line. An active line of cost one has antecedent $P_b$ with $b\ge e$ or a positive existential prefix of $E_i$ with $i<m$. In particular it cannot serve as major in a detachment. No such line ends in any of \eqref{tree:targets}.
\end{lemma}

\begin{proof}
Follow the active path. A marked 6 cannot transmit activity. A marked 11 can use only a possibly prefixed $X_j$, of cost at least two by Lemma~\ref{tree:zero}. The exceptional step itself needs an ordinary initial axiom since the possible antecedents on the marked spines are implications, disjunctions or their prefixes. On an ordinary spine a discount at most offsets the initial axiom. Hence the cost along the path stays positive.

At cost one on the spine containing the exceptional step, all minors are free. With antecedent $\exists^s H$ before the step the inspection of Lemma~\ref{tree:zero} leaves direct instances of 1a, 3, 4, 5 or 11, a 3 with one detachment, or a lift by 1a of a free line. The free line is valid, so the lift is inactive. The once detached 3 has a conjunction on the right. None of the remaining formulas can end in \eqref{tree:targets} after the step.

On any subsequent spine at cost one we need a discounted guard and just one active minor of cost one. Apply the comparisons in Section~\ref{tree:cheap} with one unit for the minors. A 1b with two detachments would need $E_i\to U$ in $K$. An unmarked 6 cannot supply this disjunction. By induction along the path the active minor must be an implication. The only remaining forms are a lift of the shorter active line or a 3 with one detachment giving a conjunction on the right. Neither gives a new ending of the indicated shapes.
\end{proof}

\subsection{Proofs of the minor premises}\label{tree:minors}

At the end of the proof we want to rule out detours such as obtaining our implication by projecting a conjunction. The following observation explains one reason we have to be careful. From the three premises
\[
                   A\to U,\qquad A\to(U\to A\land U),\qquad A
\]
we can prove $A\land U$ by 1b and three detachments. Thus even if 3 supplies the conjunction, the last two steps need not be the usual detachments from 3. Either projection still gives a shorter proof by the simplifications of Section~\ref{tree:path}.

\begin{lemma}\label{tree:minor}
Consider a subproof of cost $c<r$ in the chosen minimum proof.
\begin{enumerate}
\item A conjunction, disjunction or existential comes from 3, 5 or an ordinary 11 with the usual detachments, except that a conjunction can also come from \eqref{tree:three} with second minor a direct 3. This exception costs at least three. At cost three the first minor comes from a marked 6 by zero or more applications of 9. It is free, with $A=P\to Y$ and $U$ of the form $T$ in \eqref{tree:AT}.
\item A universal comes from 9 immediately before the last detachment, except possibly at cost four. In this case its shape can also be
\[
                   \forall^s((D_{i-1}\to Y)\to(E_i\to Y)),\qquad s\ge1.
\]
\item A double negation comes from 7 or, only at cost four, from 8 applied to a quadruple negation.
\end{enumerate}
\end{lemma}

\begin{proof}
We have $c\le4$. Induct first on $c$ and then on proof size. At cost one use Lemma~\ref{tree:zero} and its proof. A double negation is impossible at this cost since a $K$ implication with negated consequent has an existential antecedent.

There is no final guard. The minor costs sum to at most $c-1$ for an ordinary initial axiom and at most $c$ for a marked one. Thus a detached antecedent prefixed by 12 would have an existential minor which by induction comes from an ordinary 11. Cancel these steps as in Section~\ref{tree:path}. If 9 precedes a detachment then the last such 9 immediately precedes the detachment, giving the universal case. Otherwise neither marked axiom gives a nonimplication. The disjunction of a marked 6 cannot detach and a marked 11 would give a cheaper $X_j$.

There are now no unary steps before detachment. A twice detached 1a, a projection 4, an instantiation by 10 and a 6 with three detachments are removed by the induction hypothesis and the simplifications. This leaves the stated introductions, 1b with at least three detachments, 13 and 8.

\smallskip
\noindent\emph{Postulate 1b.} Write $u,v,w$ for the costs of the three proofs in \eqref{tree:three}. They sum to at most three. If $A$ is dormant then $w\ge2$ by the last simplification of Section~\ref{tree:path}. If it is active then $w\ge1$ by Lemma~\ref{tree:active}. By the second test at most one of the two implications is free. A free implication here must come from a marked 6. A guard would have a forbidden antecedent and a marked 11 would require a cheaper $X_j$.

If the second implication is free then $V=E_i\to Y$, which cannot detach or be a nonimplication. If the first is free then $A,U$ have the forms $A,T$ in \eqref{tree:AT}. When $a>0$ the existential $A$ comes from an ordinary 11 by induction. Hence the second implication cannot have a final 12, by simultaneous cancellation.

For $u=0,v=1$ Lemma~\ref{tree:compare} leaves just direct 3 after the simplifications. For $u=0,v=2$ we have $w=1$ and $A$ is an active implication. The second proof has at most one unit for its minors. By the comparisons of Section~\ref{tree:cheap} the only new possibility is a twice detached 1b. One of its minors
\[
                 A\to R,\qquad A\to(R\to(T\to V))
\]
must be free. The second minor cannot be free since $T$ is not a disjunction. If $A\to R$ is free then $R$ has the form of $T$ with possibly a different index or prefix. Apply Lemma~\ref{tree:compare} to the second with $R$ in place of $T$ and $T\to V$ in place of $V$. Neither 1a nor 3 fits since $T\to V$ has antecedent $T$ in place of $P$ and is not a conjunction.

The remaining case has $u=v=w=1$. By Lemma~\ref{tree:active}, $A=R\to S$ with $R$ forbidden and beginning with an existential. Only free minors can follow. Examine the second implication $A\to(U\to V)$. The 1a cases have been removed and 3 gives the indicated conjunction. Direct 7 would give $V=\neg R$, which is not a double negation. Direct 1b gives an implication with antecedent $R$ and direct 6 gives a disjunctive antecedent, neither detachable for free.

After one detachment in 1b we would have $U=R$. But $A\to R$ with $A=R\to S$ cannot cost one. Direct axioms with implication antecedent have consequent too large, a lift needs $R$ in $K$ and a once detached 1b or 6 would require $R$ to contain itself properly. Two detachments in 1b are excluded by the second test.

After one detachment in 6 we have $A=R\to V$ and $U=W\lor R$ with earlier minor $W\to V$. The only possibility for $A\to U$ at cost one is 5 with $A=W$. Indeed a lift needs a disjunction in $K$, the second test excludes two detachments from 1b, and no other direct or once detached source gives this disjunction. But now $W\to V$ cannot be free, since a marked 6 with antecedent $R\to V$ has consequent larger than $V$. If the once detached 6 was itself marked then $U=E_i$ has no implicational disjunct. This finishes the 1b cases, including the description of the exceptional conjunction at cost three.

\smallskip
\noindent\emph{Postulate 13.} Its conjunction minor costs at most three. The exceptional conjunction at cost three cannot serve since $T$ in \eqref{tree:AT} does not have shape $\forall(A\to A)$. An ordinary conjunction requires proofs of shapes
\[
                           R,\qquad \forall(R\to R)
\]
with at most two units between them.

The universal costs at least one. If it costs one, remove the last 9 just before detachment and inspect $R\to R$ obtained by detachment at that cost. A once detached 1a requires $R$ in $K$. A twice detached 1b requires $R$ forbidden. After one detachment in 6 the sides cannot coincide since the disjunction is larger than its second disjunct. After two in a marked 6, $R=E_i$ is forbidden. After two in an unmarked 6, $R$ is a disjunction whose two disjuncts head $K$ implications. Such an $R$ cannot be proved at cost one by Lemma~\ref{tree:zero} and the first test. A 3 or 7 used once gives unequal sides. The other axioms cannot give this implication by detachment with free minors.

Hence the proved $R$ has shape in $K$. The same holds if the universal costs two since the proof of $R$ is then free. Thus after 13 we have an implication and need at least one more detachment. If the proof of $R$ costs one, only free minors remain, impossible by the first test. If $R$ is free at most one unit remains. A guarded antecedent cannot detach, the shape of a marked 11 requires a cheaper $X_j$, and the shape of a marked 6 can at most give its two successive consequents, the last an implication with forbidden disjunction antecedent. The consequent of a marked 6 in $K$ may already have a universal prefix. In this case the first detachment gives the exceptional universal in the statement. This costs at least four since the proof through 13 costs at least three and the first minor after 13 cannot be free.

\smallskip
\noindent\emph{Postulate 8.} We need a double negation of cost at most three. A double negation $\neg\neg R$ from 7 has minors
\begin{equation}\label{tree:neg}
                 \neg R\to S,\qquad \neg R\to\neg S.
\end{equation}
Neither is free. At total cost three for the double negation the second must be a direct 8, since a lift would require a free negation. Thus $R=\neg\neg S$. Remove any final 9s from the first implication. Its consequent now has size at most that of $S$, so the antecedent $\neg^3 S$ excludes every direct axiom, including 8 which gives $\neg S$. Two free minors for 1b are impossible. This leaves a lift of a free formula, possibly followed by the 9s just removed. The argument with a closed marked 6 gives a proof of $S$ at cost at most one. One use of 8 on the quadruple negation leaves a double negation and costs at least four. It cannot detach further. This proves the induction.
\end{proof}

We record two consequences for a spine of cost at most $r$ starting with an ordinary axiom and having no discount. First, no detached antecedent is prefixed by 12 since its minor costs less than $r$ and Lemma~\ref{tree:minor} gives the cancellation. If the endpoint is an implication or an $X_j$ with $j>0$, no 9 precedes a detachment either.

Second, remove the final unary steps and suppose we have an implication or an $X_j$ at cost at most three. The only possible detour among those just considered is a 13 giving a $K$ shape. Consider a 1b with three minors of combined cost at most two. We must also rule out a free second implication when the third detachment gives an implication.

If the second implication is free, then $A$ and the first implication each cost one. Thus $A$ is active and is an implication. The free second implication comes from a marked 6, so $A=P\to Y$ and the first implication is
\[
                    (P\to Y)\to(D_{i-1}\to Y).
\]
No direct axiom fits. After one detachment 1b would require $Y$ to contain itself properly and 6 would require $D_{i-1}$ to be a disjunction. We have eliminated lifts. Two detachments from 1b require two free implications with provable common antecedent $A$, which is impossible.

Thus unless we have a simplification the first minor is free, the third active and the second of cost one. Lemma~\ref{tree:compare} then gives a conjunction which cannot detach. The argument for 13 in Lemma~\ref{tree:minor} shows that at cost three a use of 13 can return only a $K$ shape with nothing to spend on a further nonfree minor. We can use these comparisons also for an implication just before a discounted guard, taking its cost before the discount.

\subsection{The last applications of modus ponens}\label{tree:finalspine}

We now know enough about proofs of cost less than $r$ to examine the last applications of modus ponens in a proof of cost $r$. Remove final unary steps of the chosen minimum proof. The remaining target is still one of \eqref{tree:targets}. A marked 6 cannot carry the active path and we have already removed any final use of a marked 11. Every 11 giving $X_j$ with $j>0$ is marked.

Lemma~\ref{tree:minor} removes the projection, disjunction and 1a detours and the usual 10 against 9. Applying 10 to the exceptional universal costs at least five in all. It must remove the last universal, and the resulting implication can only give a target by detaching $D_{i-1}\to Y$ with $Y=C_d$. No free minor has this shape. A once detached 1a needs the forbidden $C_d$ to give $G\to C_d$. After one detachment 1b, 6 and 7 have implicational antecedents and 3 has a conjunction on the right. No direct axiom gives a target. This leaves 13, 8 and 1b with at least two detachments.

\subsubsection*{Induction and double negation}

For 13 we again need a conjunction of shapes $R$ and $\forall(R\to R)$. The two occurrences of $R$ in the scope of the universal need only have the same shape. Also the conclusion of the enlarged 13 need only agree in shape with the first conjunct.

Suppose we have the exceptional conjunction of Lemma~\ref{tree:minor}. Then $A$ has shape $R$ and $U$ has shape $\forall(R\to R)$. The first minor $A\to U$ cannot be free since $T$ in \eqref{tree:AT} has the wrong shape. The costs of 1b and 3, the first minor and $A$ require all four units available. Thus $A$ is active of cost one, since otherwise we could use the simplification for dormant $A$. Hence $R$ has a forbidden antecedent different from $G$, so cannot detach or be a target.

For an ordinary conjunction let $a,b$ be the costs of the proofs of $R$ and $\forall(R\to R)$ and let $t$ be the total cost of all later minors. Then
\[
                          a+b+t\le3,\qquad b\ge1.
\]
If $b=1$, the inspection of the detachment giving $R\to R$ in Lemma~\ref{tree:minor} gives $R$ in $K$, a forbidden $R$ or a disjunctive $R$. The latter two are impossible since $R$ is proved and a disjunction cannot detach or be a target. If $b\ge2$ then $R$ is again in $K$ unless $a=1$, $b=2$ and $t=0$.

In this exception the active path cannot come from a later free minor. If it comes from the proof of $R$, then $R$ has a forbidden antecedent different from $G$. Otherwise remove the 9 just before the last detachment in the active proof of $\forall(R\to R)$. This gives an active implication of shape $R\to R$ by detachment at cost two. A marked 6 cannot transmit activity. In a twice detached 1b the active minor of cost one would have the provable antecedent $R$. A twice detached unmarked 6 requires $R$ disjunctive. A once detached 1b, 3, 6 or 7 has two unequal sides. Axioms requiring a nonimplicational minor cannot use an active minor of cost one. The remaining possibility is a lift of an active formula of shape $R$, which again gives $R$ a forbidden antecedent different from $G$.

For $R$ in $K$ the guarded case cannot detach and has the wrong antecedent. The shape of a marked 11 needs a cheaper $X_j$ as minor. The shape of a marked 6 can at most expose the disjunction on the left. To reach \eqref{tree:targets} it must therefore use both minors with consequent of shape $C_d$. Both minors would be invalid since $P$ and $D_{m-1}$ are true and $C_d$ is false. This contradicts the single active path.

For 8 we need a double negation of cost at most four. In the iterated 8 case of Lemma~\ref{tree:minor} the two eliminations of the quadruple negation leave $S$, for which we already have a proof of cost at most one by the argument following \eqref{tree:neg}. Otherwise use \eqref{tree:neg}, with the two costs summing to at most three.

For the second implication, at cost one or two the comparisons of Section~\ref{tree:cheap} leave direct 8 or a lift. Direct 8 makes $R$ a double negation, so removing the outer double negation can neither reach the target nor permit further detachment. In the lift case $\neg S$ costs one. By Lemma~\ref{tree:zero} and its proof, $S$ is an atom or the antecedent of a $K$ implication with negated consequent. In the latter case $S$ is a positive existential prefix of $E_i$ with $i<m$. The first minor now costs one and can only give this $S$ by 8. Indeed a lift needs $S$ in $K$ and 11 needs a negated scope. Thus $R=\neg S$ is already available from the lift. This excludes 8.

\subsubsection*{Two detachments from 1b}

Suppose the spine starts with 1b and has exactly two detachments. We must be proving $G\to C_d$, so our two minors are
\begin{equation}\label{tree:pair}
                         G\to T,\qquad G\to(T\to C_d).
\end{equation}
We show that $T=P_b$ for some $b$ and that the two proofs for $G=E_m$ are the ones in Section~\ref{tree:construction} up to the number of quantifiers in $P_b$. For the auxiliary case $G=D_m$ we must also allow a guard on $E_m$.

We first make five comparisons for proofs of small cost. In removing final applications of 12 on a proof with antecedent $G$, the antecedent can only become $G$ or $E_m$. Denote either possibility by $G'$.
\begin{enumerate}
\item An active implication with antecedent $G$ costs at least two by Lemma~\ref{tree:active}. At cost two its consequent has shape $W$ or $W\land G'$ with possible universal prefixes, for an active $W$ of cost one. Indeed a marked 6 cannot carry the active path, and the exceptional step cannot be on this spine. We have just one active minor of cost one and free remaining minors. A twice detached 1b requires a $K$ implication with antecedent $G'$, and a once detached 1b, 6 or 7 has implicational antecedent. By the comparisons of Section~\ref{tree:cheap} this leaves a lift or a 3 with first minor $W$.

\item If $T\to C_d$ is active at cost at most two then $T=P_b$ with $b\ge e$ or $T$ is a positive existential prefix of $E_i$ for $i<m$. A discount gives the second possibility and the exceptional step on this spine gives the first. Otherwise an ordinary axiom has one active minor of cost one. A twice detached 1b needs a $K$ implication sharing its antecedent with an active implication of cost one. Only a discounted antecedent can do so. Final 12s preserve the indicated list. A twice detached unmarked 6 would need a $K$ implication with consequent $C_{d'}$, impossible. The other cases follow as above.

\item If $T\to C_d$ is dormant at cost one, then $T$ is a conjunction with a $C_{d'}$ conjunct, a double negation of $C_{d'}$, a universal over $C_{d'}$ or the antecedent of 13 for $C_{d'}$, possibly preceded by existential quantifiers. Indeed with a discount the proof of Lemma~\ref{tree:two} forces the projection branches through the exceptional step. Without one, only 4, 8, 10 and 13 survive the $K$ tests, since no $K$ implication ends in $C_{d'}$ after one or two antecedents.

\item A proof of $G\to P_b$ with $b\ge1$ costs at least two. At equality it uses the $m-1$ marked 6s and the $m-2$ guards on $E_2,\ldots,E_{m-1}$, with one more guard on $E_m$ if $G=D_m$. Its $m$ proofs at the leaves of this construction are 11s followed by $L+1-b$ applications of 12 each, so $b\le L+1$.

To see this repeat the proof of Lemma~\ref{tree:two} with $P_b$ in place of $C_d$. The forbidden $P_b$ cannot be lifted. The only $P\to P_b$ at cost one comes from 11 with the specified prefixes, since $H$ projects to $o$ or $C$, and two free minors of 1b cannot have antecedent $\exists^s H$. There is no new direct 11 with antecedent $E_i$ or $D_i$. If $G=D_m$ we need the guard on $E_m$ since neither minor of a twice detached 1b with antecedent $D_m$ can be free. The two minors for a marked 6 again cost one each, with no extra existential prefix by Lemma~\ref{tree:zero}.

Also $G\to\exists^s E_i$ for $s\ge1,\ i<m$ costs at least two. A marked 6 would need $P\to\exists^s E_i$ at cost one, impossible by the same inspection, and a direct 11 cannot change the index of the disjunction.

\item A proof of $G\to(T\to C_d)$ costs at least two. At equality it lifts a proof of $T\to C_d$ of cost one, possibly followed by a guard on $E_m$ if $G=D_m$. In the marked 6 case both minors would have to cost one, but $P\to(T\to C_d)$ cannot cost one. Its direct axioms have the wrong consequents and a lift needs $T\to C_d$ in $K$. For an ordinary spine a twice detached 1b requires two paid minors. The other possibilities with one unit for the minors are excluded as in the first comparison.
\end{enumerate}

Now the minors in \eqref{tree:pair} have combined cost at most four. Neither can be free and by comparison 5 the second costs at least two. Suppose the first costs one. It is dormant by comparison 1, so the second is active and costs at most three. By the observations after Lemma~\ref{tree:minor}, the only new possibility for the second is a twice detached 1b. But this requires an active implication with antecedent $G'$ costing at least two and another implication with this antecedent costing at least one, in addition to 1b. A 13 giving a $K$ shape cannot have the required antecedent. A lift from an active $T\to C_d$ of cost at most two is impossible by comparisons 2 and 4 since neither possible $T$ can be obtained from $G$ at cost one.

Thus both costs are two. If the first proof were active, comparison 1 would give $T$ of shape $W$ or $W\land G'$ with possible universal prefixes. This is incompatible with comparison 3 for the dormant proof of $T\to C_d$ forced by comparison 5. In particular $W$ is an implication and $G'$ is never $C_{d'}$.

Consequently the second proof lifts an active $T\to C_d$ of cost one. A discounted antecedent here is excluded by the projection argument of Lemma~\ref{tree:two}, since the two branches of a marked 6 would require two exceptional steps. Hence $T=P_b$, $b\ge e$, and the proof is 4 followed by $b$ uses of 12. Comparison 4 gives the exact disjunction construction for $G\to P_b$. The projection from $H$ gives $C_J$ so $d=J$ and no final 9 has been used. This proves that the cost is five and identifies the proof, with $b$ still to be determined.

\subsection{Three or more detachments}\label{tree:more}

Suppose the final spine starts with 1b and has at least three detachments. Recall that its first three minors and their costs are
\[
\begin{array}{c|ccc}
 \text{minor}& A\to U&A\to(U\to V)&A\\
 \text{cost}&u&v&w.
\end{array}
\]
The result of the third detachment is $V$. We allow any number of further detachments, subject to
\begin{equation}\label{tree:four}
                 u+v+w+\text{total cost of later minors}\le4.
\end{equation}
If $A$ is active, then $V$ is invalid and ends in one of \eqref{tree:targets}. In particular $V$ is an $X_j$ with $j>0$ or an implication whose first antecedent is different from $P$. Indeed its first antecedent is either $G$ or a later detached minor.

\subsubsection*{An implication of cost zero}

Validity here refers to the formulas under the modified evaluation. Each minor costs less than $r$ since the initial 1b costs one. Suppose one of the first two minors is free. Its antecedent $A$ is the third minor, so $A$ is neither forbidden nor an $X_j$. Thus the free implication must come from a marked 6. The other implication costs at most three since $A$ too must cost at least one by the first test for $K$. We first consider the case in which $A$ is active, so the other implication is dormant.

\begin{lemma}\label{tree:free}
In the chosen minimum proof, a dormant subproof of cost $c\le3$ with $c<r$ cannot end in either of the following shapes.
\begin{enumerate}
\item $A\to(T\to W)$, with $A,T$ as in \eqref{tree:AT}, $T$ valid and $W$ invalid, where $W$ is an $X_j$ with $j>0$ or an implication with first antecedent different from $P$.
\item $\exists^a(P\to C_d)\to(D_j\to C_d)$, where $2\le j<m$ and $a\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion remove final 12s, retaining the notation $A$ for the antecedent. We argue by induction on the size of the dormant proof. Use the observations at the end of Section~\ref{tree:minors}. A 13 giving a $K$ shape is excluded since $T$ is not $D_{i-1}\to Y$. The direct and once detached possibilities in the proof of Lemma~\ref{tree:compare} are impossible. A direct 1a would give $W=A$ and a direct 3 a conjunction, while a lift needs $T\to W$ valid.

It remains to check a twice detached 1b with minors
\[
                      A\to R,\qquad A\to(R\to(T\to W)).
\]
The second minor cannot be free since $T$ is not a disjunction. If $A\to R$ is free then $R$ is valid and has the form of $T$ with possibly a different index or prefix. Since $T$ is valid and $W$ invalid, $T\to W$ is invalid. Also $T\ne P$. Thus we can apply the first assertion inductively to the proof of the second minor with $R$ in place of $T$ and $T\to W$ in place of $W$.

Thus both costs are one. Inspect the second proof, again removing any final 12s. Direct 1a would require $T=P$. A lift would require $R\to(T\to W)$ in $K$. Since $T$ is not $D_{i-1}\to Y$, this requires $R$ a positive existential prefix of a discounted disjunction. But $A\to R$ cannot cost one for this $R$ or for $R=P$. Its antecedent, even with prefixes removed, is neither the required antecedent of 11 nor a conjunction, universal or double negation. A lift needs $R$ in $K$ and two free minors of 1b violate the second test.

Direct 1b in the second proof requires $T=P$, and after one detachment it requires $R=P$. Direct 6 needs a disjunctive $T$ and after one detachment it requires $Y=T\to W$, impossible since $T$ contains $Y$. A 3 or 7 cannot give the last implication $T\to W$ and the second test again excludes a twice detached 1b. This proves the first assertion.

For the second write $Q=\exists^a(P\to C_d)$ and again allow removal of prefixes on the left. Direct 1a would require $Q=C_d$ and a lift would need the invalid $D_j\to C_d$. Direct 1b and 6 have too many antecedents. After one detachment 1b would require $Q$ to have two antecedents while 6 would leave a disjunction in place of $D_j$. A 13 giving a $K$ shape is impossible as before.

In a twice detached 1b the second minor $Q\to(R\to(D_j\to C_d))$ cannot be free since $D_j$ is not a disjunction. If $Q\to R$ is free the first assertion applies with $W=D_j\to C_d$. Otherwise the second proof costs one. Direct 1a requires $D_j=P$. A lift needs $R\to(D_j\to C_d)$ in $K$. But a marked 6 has three antecedents before its final parameter unless a universal intervenes, a marked 11 has an existential or universal consequent and the discounted case explicitly excludes the consequent $D_j\to C_d$. Direct 1b again requires $D_j=P$. After one detachment 1b requires $Q$ to have two antecedents. Direct 6 requires $D_j$ disjunctive and a once detached 6 would have common consequent both $C_d$ and $D_j\to C_d$. The other axioms fail as before.
\end{proof}

If $A$ is active and $u=0$, then $A,U$ have the forms $A,T$ of \eqref{tree:AT} and $U$ is valid since $D_{i-1}$ and $E_i$ are true. The first part of Lemma~\ref{tree:free} excludes the dormant proof of $A\to(U\to V)$. If $A$ is active and $v=0$, the marked 6 gives $V=E_i\to Y$ and $U=D_{i-1}\to Y$. No more detachment is possible, so $i=m$ and $Y=C_d$. Now the second part of Lemma~\ref{tree:free} with $j=m-1$ excludes the dormant proof of $A\to U$.

\subsubsection*{The case where the third minor is valid}

Suppose $A$ is dormant. Then $w\ge2$ by the simplification in Section~\ref{tree:path}. If the active minor comes after the first three, at most one unit is left for the two implications. They cannot both be free. The second cannot be free since $E_i$ cannot detach. If the first is free, Lemma~\ref{tree:compare} gives 1a or 3 for the second. If $A$ is existential then Lemma~\ref{tree:minor} and simultaneous cancellation exclude any final 12 on the second, since the first already has a 12 giving it antecedent $A$. Thus 1a just restores $A$ and the conjunction cannot detach.

Suppose one of the two implications is active. It costs at least two since its antecedent is provable and an active implication of cost one has forbidden antecedent. The other is free. If the second is free then $V=E_m\to C_d$ and $A$ is a possibly prefixed $P\to C_d$, impossible for a dormant proof. If the first is free then the second is an active proof of $A\to(T\to V)$ as in Lemma~\ref{tree:compare} at cost two. Again it has no final 12 by simultaneous cancellation. The direct and once detached cases leave only a lift, direct 1a or direct 3, which are excluded as before. A twice detached 1b needs an active minor of cost one with the provable antecedent $A$. This disposes of the dormant case.

\subsubsection*{Three minors of positive cost}

We have $A$ active, the two implications dormant and $u,v,w$ positive. By \eqref{tree:four} there is only one unit left after paying one for each.

First let $A=R\to S$ and $v=1$. Inspect the second implication. The simplifications remove both the lift and direct 1a. A 3 leaves a conjunction and 7 a negation. The second test excludes a twice detached 1b. We list the remaining possibilities.
\begin{enumerate}
\item Direct 1b gives $U=R\to(S\to B)$ and $V=R\to B$. Thus $R$ is $G$ or a later detached minor. This excludes $w=1$ by Lemma~\ref{tree:active}, so $w=2$ and $u=1$.

Inspect $A\to U$. Direct 1a gives $S\to B=R\to S$, making $A$ an identity, impossible for an active line. Here we compare the formulas in the two instances up to bound names. Direct 1b would require $R=R\to(S\to Z')$ for some $Z'$, and after one detachment $S$ would properly contain itself. Direct 6 would require $R=W\to S$ and $S=R\lor W$, and a once detached 6 would require $R=W\lor R$. Direct 7 would require $R=R\to\neg S$. The lifts and twice detached 1b have been excluded and the remaining consequents have the wrong shapes.

\item After one detachment of 1b we have $A=R\to(S'\to V)$ and $U=R$. Hence $A$ ends in one of \eqref{tree:targets}, so $w=2$ and $u=1$ by Lemma~\ref{tree:active}. The earlier minor $R\to S'$ is free. In particular $R$ is not a universal. The implication $A\to R$ of cost one is impossible by the comparison of a proper initial antecedent in the proof of Lemma~\ref{tree:minor}. A lift would require $R$ and $R\to S'$ both in $K$.

\item Direct 6 gives $U=W\to S$ and $V=(R\lor W)\to S$. If $R\lor W=G$ then the 6 is marked. Otherwise we have to detach the disjunction. This costs at least one, so $w=1$. But then $S$, and hence $A$, ends in one of \eqref{tree:targets}, contrary to Lemma~\ref{tree:active}.

\item After one detachment of 6 we have $A=R\to V$, $U=W\lor R$, with earlier minor $W\to V$. Again $A$ ends in one of \eqref{tree:targets}, so $w=2$ and $u=1$. A proof of $A\to U$ at cost one requires 5 with $A=W$, impossible as in Lemma~\ref{tree:minor}. If the 6 was marked then $U=E_i$ has no implicational disjunct.
\end{enumerate}

If $v=2$ then $u=w=1$. Thus $A=R\to S$ with $R$ forbidden and $A$ ending in none of \eqref{tree:targets}. The preceding direct 1b and 6 possibilities for the second premise give $V$ with first antecedent $R$ or a disjunction, neither of which can now be detached for free. The once detached cases require $A$ to end in one of \eqref{tree:targets}. In a twice detached 1b at least one of $A\to B$ and $A\to(B\to(U\to V))$ is free. If the second is free then $V=S$, impossible by the same restriction on the ending of $A$. If the first is free then $A=P\to S$ and $B$ has the form $T$ of \eqref{tree:AT}. Apply Lemma~\ref{tree:compare} to the other minor. Direct 1a requires $A=U\to V$, again impossible by Lemma~\ref{tree:active}. Direct 3 gives a conjunction in place of $U\to V$.

Finally suppose $A$ is a nonimplication. Then $w=2$ and $u=v=1$. Again direct 3 and 7 cannot give the required continuation. A direct or once detached 1b or 6 requires an implicational antecedent before unary steps. The lifts and twice detached 1b are excluded as before. We check the extra possibilities using Lemma~\ref{tree:minor}.
\begin{enumerate}
\item If $A$ is an existential, the second implication either has antecedent $A$ without a final 12 or has a 12 on an antecedent $A'$ of the shape of the minor used in introducing $A$. In the first case an existential antecedent leaves only direct 1a or 3 or a lift, all excluded. In the second case the minor used in introducing $A$ is active of cost one. Thus $A'$ has forbidden antecedent and cannot end in any of \eqref{tree:targets}. A direct 1a under the 12 gives $V$ of shape $A'$ and cannot lead to the target. A lift still admits the simplification of Section~\ref{tree:path}. Direct 1b or 6 would require detaching a forbidden antecedent or a disjunction for free, and the once detached cases require $A'$ to end in one of \eqref{tree:targets}. A twice detached 1b requires the forbidden common antecedent of the second test whereas the shape $A'$ is proved.

\item A double negation is unavailable at cost two. A conjunction of cost two has an active conjunct of cost one and a free conjunct, both implications. Hence it cannot supply 13. If the second implication is a projection, the first must also be a projection since $U$ is a proper subformula of $U\to V$. A final 9 on the first projection would make $U$ universal, impossible for the antecedent of either conjunct. Hence the conjuncts are $U$ and $U\to V$. If $U$ is free, $U\to V$ cannot be active at cost one. If $U\to V$ is free, $U$ must be an active $P\to Y$ and $V$ the valid consequent of a marked 6 with possible universal prefixes, impossible.

\item If the second implication is 10 then $A$ has shape $\forall(U\to V)$. The first cannot also be 10 even with final 9s, by size. No other direct axiom with universal antecedent gives the smaller $U$.

\item If $A$ is a disjunction, the second implication may come from a twice detached unmarked 6 with two free premises. A disjunct is active of cost one. The free implication on that disjunct must be a marked 6. Consequently $U\to V=(D_{i-1}\to Y)\to(E_i\to Y)$ in shape, so $V$ cannot detach and $i=m$, $Y=C_d$. But the first implication must now give $U=D_{m-1}\to C_d$. Direct 1a and 3 from a disjunctive antecedent cannot do this. A second use of an unmarked 6 with two free premises again makes its consequent valid by the marked 6 on the active disjunct, whereas $U$ is invalid.
\end{enumerate}
This excludes all the cases with three or more detachments.

\subsection{Recovering the equations}\label{tree:recover}

\begin{proof}[Proof of Lemma~\ref{tree:extract}]
We have proved that $r=5$. After removing the final marked 11s and making the simplifications of Section~\ref{tree:path}, a proof of minimum cost has exactly the form in the two-detachment case of Section~\ref{tree:finalspine}.

No simplification preserving cost was needed. A last duplication of $A$ would give a detachment with both premises obtained immediately by detaching $A$. This could only be a second detachment from 6 or 1b. For 6 the second minor is an 11 or ends with 12. For 1b the second minor ends with a guard or the two preceding detachments use different minors $G\to P_b$ and $P_b\to C$.

Return to the given proof. By \eqref{tree:countf} its cost is at most five and therefore it has minimum cost. Removing marked 11s from $X_q$ we must reach $X_0=E_m\to C$. Each removal decreases the index by at most one, so at least $q$ leaves were removed. Since the antecedent is $E_m$, the auxiliary case $G=D_m$ cannot occur. The remaining proof has $2m+2$ leaves and at least
\[
                  (m-2)+m(L+1-b)+b
                   = L+m-1+(m-1)(L+1-b)
\]
unary inferences. The term $m-2$ counts the guards on $E_2,\ldots,E_{m-1}$. The other two count prefixes on the $m$ uses of 11 and on the projection. Since $b\le L+1$ and
\[
           2(2m+2+q)-1+L+m-1=L+5m+2+2q=k,
\]
we must have $b=L+1$, exactly $q$ removals and no extra unary steps. In particular the length is exactly $k$.

We now use the formulas in the original tree, with Kleene's variable conditions. Each of the $q$ outer 11s was used without a prefix on its antecedent. They give simultaneous witnesses for $z_1,\ldots,z_q$. Indeed if a variable occurs in the matrix, its witness cannot contain a variable bound by a later quantifier on the path to that occurrence since the substitution is free. Thus all disjuncts are instances using the same witnesses. Removing guards and 6s gives the instances of 11
\[
                         P(t_i,r_i)\to B
\]
with the same $B$ for every $i$. Here $t_i,r_i$ include the substitutions for the unknowns.
\end{proof}

\subsection{Counting only inferences}\label{tree:inferences}

What if we count only the detachments and applications of 9 and 12? Fix $k\ge41$ and take
\[
                       L=1,\qquad J=19,\qquad q=k-19.
\]
Thus $q\ge22$. Given a solution we use the proof by cases in Section~\ref{tree:construction}. We need
\[
           \underbrace{10+4}_{E_6\to B}+
           \underbrace{2}_{B\to C}+3+q=k
\]
inferences. We detach once from an instance of 1a and twice from one instance of 1b. The proof starting with postulate 18 takes $1+J+q=k+1$ inferences.

A tree with $i$ inferences, $u$ of them unary, has $i-u+1$ leaves and $2i+1-u$ lines. Suppose $i\le k$. To use the proof of Lemma~\ref{tree:extract} we need
\[
                          2i+1-u\le 2q+33,
\]
so $u\ge6$ suffices since $i\le q+19$. Here $2q+33$ is $2q+L+5m+2$ at $L=1$, independently of the new choice $J=19$. We also need exactly one application of 12 introducing $P=P_1$ on the left.

First we still have Lemma~\ref{tree:height}. Indeed if 9 introduced all $J$ heights we would have at most $k-J+1=q+1$ leaves, and the same proof applies. Fix $h$ as in that lemma. Keep the auxiliary cost $p$ and let $f$ count the applications of 12 introducing $P$. Write $s$ for the number of discounted guards beyond the four required by Lemma~\ref{tree:need}. We have at least $q+9+s+p$ leaves. Thus
\[
                  p+s+u\le11,\qquad u\ge4+s+f,\qquad p+2s+f\le7.
\]
Lemma~\ref{tree:zero} gives $p\ge2$, so $f\le5$. In fact $p\ge3$, since $p=2$ would require $f\ge6$ by Lemma~\ref{tree:two}.

We claim that $u\ge5+f$. Otherwise the only unary steps besides the $f$ applications of 12 are the four required guards. Each of these four guards introduces a vacuous quantifier. Indeed when making $D_j$ true in the proof of Lemma~\ref{tree:need}, we can require its outermost quantifier to be vacuous. Free substitution preserves this condition and the quantifier on $E_j$ in $F_n$ is vacuous.

Give every variable the value zero. For each of the $f$ applications introducing $P$, evaluate the right side of the equality under the existential quantifier at this assignment. Let $S$ be the set of values obtained.

Keep $C_h$ false. In addition make a formula of shape $P$ true if its quantifier is vacuous and the right side of its equality has value outside $S$ at the current assignment. This test commutes with free substitution, so all the axioms remain valid. In particular the extra way for an existential formula to be true can only help in 11.

Now check every line at the zero assignment. Each of the four guards preserves truth by vacuity. In each of the other $f$ applications of 12 the new antecedent is false. Indeed its scope has shape $H$, which is false, and the extra test fails by the choice of $S$. Thus every line is true at this assignment. But for every choice of the $q$ witnesses the six right sides in $F_n$ have distinct values by Lemma~\ref{seq:lem:interpolation}. Since $|S|\le5$, at least one case is true. Hence $E_6$ is true and $C$ is false, a contradiction.

Thus $p+s+f\le6$. Suppose $f\ge2$. For $s>0$ we must have $s=1$, $p=3$ and $f=2$. For $s=0$ Lemma~\ref{tree:threecost} gives $p\ge4$, so $p=4$ and $f=2$. Both cases are excluded by the first row of the table on p.~\pageref{tree:threerows}, since $f<3L$.

Consequently $f=1$, $p\le5$ and $u\ge6$. The one application counted by $f$ is our exceptional step. Starting at Section~\ref{tree:path}, the proof of Lemma~\ref{tree:extract} applies with $L=1$ and the bound $2q+33$ on the number of lines. We obtain a solution and $2i+1-u=2q+33$. Since $u\ge6$, we have $i\ge q+19=k$. Thus $i=k$, completing the proof of Theorem~\ref{tree:main}.

\subsection{Proofs with six or seven postulates}\label{tree:seven}

\begin{corollary}\label{fragments}
Keep the language of Kleene arithmetic. Theorem~\ref{seq:main} holds for every $k\ge112$ with just 1a, 2, 3, 9, 10 and 11.

Let $L=2$ for even $k$ and $L=3$ for odd $k$. For trees counting all lines the $k$-line problem is undecidable for every $k\ge78$ with just 1a, 1b, 2, 4b, 6, 11 and 12, even given a proof with $k+L$ lines. With 9 and 18 also we can supply a proof with $k+1$ lines. If we count only inferences, the second part of Theorem~\ref{tree:main} holds with just the seven postulates. In all these results we can retain any of the remaining postulates.
\end{corollary}

\begin{proof}
Only the supplied proof for trees with seven postulates remains to be given. Use the fixed solution of the first five equations to prove $D_{m-1}\to C$ by cases. Proving $D_{m-1}\to B$ in place of $E_m\to B$ saves four lines. Prove $P(t_m,r_m)\to C$ separately by 4b and $L$ applications of 12. Use 6 and two detachments to obtain $E_m\to C$. Thus we save four lines and spend $L+4$. Introduce the witnesses as before. Counting only inferences with $L=1$, the same construction adds just one inference, since only the projection for the last case needs an extra application of 12. All the lower bounds on proof length hold with the full list of postulates.
\end{proof}

\clearpage
\section{Decidability for short proofs}\label{small}

We prove Theorem~\ref{short}. Call the axioms in Appendix~\ref{seq:system} old and the added formulas new. How can we find all the proofs we need to test if a single line can be arbitrarily long? Recall the seven-line proof of $t+0=t$ for a closed term $t$ in Section~\ref{decision}. We used $E=(\forall a\,(a+0=a))\to(t+0=t)$ first as a minor premise to get $\forall a\,(a+0=a)$ and then as the major premise to get $t+0=t$. To count $E$ only once we have to find one formula for both places. In a tree we count two lines, but even then one choice may determine the other.

First we show how to find missing terms if we know where they have to go. The difficulty is to find these places. With at most two unknown axioms we can do this for any line bound (Section~\ref{kleene:two}). For trees we follow the major premises backwards from the conclusion (Section~\ref{tree:decision}). This also gives sharp lower bounds for the lengths of proofs of closed equations (p.~\pageref{closed}). For sequences we follow bound occurrences of variables forwards from the axioms (Section~\ref{seq:nine}). Here we make one finite check for all conclusions to show that our searches suffice.

How much can we reuse a line? Discard unused lines. Suppose there are $a$ axioms, $b$ detachments and $u$ unary inferences, counting occurrences. Let $r$ count uses of lines as premises after their first use. Every line except the last is used, so
\[
                 2b+u=a+b+u-1+r.
\]
Thus $b=a-1+r$ and the number of lines is $2a-1+u+r$. In a tree $r=0$. For example, the proof of $t+0=t$ has $a=3$, $u=r=1$. Unfolding it gives $a=4$, $u=1$ and $r=0$.

Now add a finite list of formulas as axioms. If we use a new axiom, how many old ones can we still have to find? With eight lines we have $a\le4$. In Section~\ref{kleene:two} we allow \emph{any} line bound if at most two of the axioms are old. This leaves just three old and one new. Since $2a-1=7$, the possibilities are
\[
\begin{array}{cccl}
u&r&\text{lines}&\\ \hline
0&0&7&\text{a tree}\quad(\text{Section~\ref{kleene:sevenmore}})\\
1&0&8&\text{a tree with one unary inference}\quad(\text{Section~\ref{kleene:addtrees}})\\
0&1&8&\text{one line used twice}\quad(\text{Section~\ref{kleene:addseq}}).
\end{array}
\]
Theorems~\ref{kleene:eighttree} and~\ref{kleene:eightsingle} settle the last two cases. Section~\ref{kleene:extra} gives a separate five-line argument that works for other postulates too.

\subsection*{Simple derivations}
\pdfbookmark[2]{Simple derivations}{simple-derivations}

\phantomsection\label{short:simple}Call a Kleene axiom followed by zero or more applications of 9 and 12 a \emph{simple derivation}. Its last formula is \emph{simple}. Write $|A|$ for the number of logical symbols in $A$, counting each equality once. In particular substitution does not change $|A|$. The only changes made by the unary rules are to prefix existential quantifiers to the antecedent of an implication and universal quantifiers to the consequent. Two unary descendants of one formula cannot be detached from one another. If one is an implication so is the other, and the antecedent of either is smaller than both or existential. We count a formula as one of its own descendants.

If we detach simple $A$ from simple $A\to B$, the major premise can use only 9 after its initial axiom. The axiom must be 1a, 1b, 3, 5, 6, 7 or 11. Indeed $A$ cannot be a conjunction, a double negation or a universal formula, and the antecedents in 14, 16 and 17 are not atomic axioms. In particular
\[
                             |A|<|B|.
\]
If $B$ is an implication, $A\to B$ itself must be an axiom.

\subsection*{Equations between terms}
\pdfbookmark[2]{Equations between terms}{short-case-2}

Here $k$ bounds the number of lines. For a bound of $j$ inferences first allow $2j+1$ lines. Only finitely many variable names need be tried. Keep the names in the target, the added axioms and any prescribed exclusions, the three names $a,b,c$ in 14--21 and the active variable of each use of 9--13. Replace all other variables in terms by 0, even at bound occurrences, and use one new name for the remaining quantifiers. These quantifiers are now vacuous. The substitutions and side conditions are preserved. We may then rename the retained variables injectively, fixing the names in the target, any added axioms, the prescribed exclusions and the three names in 14--21, so at most $k+1$ new names suffice.

A \emph{template} is a formula with holes for terms. The same hole can occur several times. We call a template \emph{protected} if each hole is required to avoid all variables bound above any of its occurrences. We can require it to avoid other variables too. We keep all exclusions when removing a quantifier. To test equations between templates, first compare the logical symbols including the names of the quantified variables. This leaves equations between terms. Apply ordinary unification, treating the variables of the arithmetic as constants \cite{MM}. If the equations have no unifier or a most general unifier assigns a hole a term containing a forbidden variable, reject. Such an occurrence persists in every instance. Otherwise fill the remaining holes by 0.

For example, take distinct variables $x,y$ and suppose the quantified side of 10 is $\forall x\,\forall y\,(x=y)$. The other side has template $\forall y\,(\Box=y)$ and the hole must avoid $y$. The formula $\forall y\,(0=y)$ works. The formula $\forall y\,(y=y)$ does not, although the term equation $\Box=y$ by itself has a solution.

Here is another way to bound the search for terms. In any solution mark each term obtained at an explicit node of the equations, including the roots at occurrences of holes. A mark applies to all occurrences of the same syntactic term. Replace each maximal unmarked subterm by 0 everywhere. Equal terms remain equal and the explicit operations are preserved. Every surviving branch has at most as many marked terms as there are nodes in the equations, since a term is different from each of its proper subterms. This bounds the depth and hence the size, since each operation has at most two arguments.

We can test whether a protected template gives an axiom. In 10 and 11 read the body from the quantified side and replace all free occurrences of the quantified variable by one new hole. No old hole in the body can contain this variable. Require the new hole to avoid the variables bound above the insertion positions and compare the result with the other side. In 13 read the body from the antecedent of the implication under the universal quantifier and compare its instances at $0,x,Sx$ with the indicated parts. For the propositional schemata and the individual axioms only comparisons are needed. To test a simple derivation work backwards, removing the quantifier added at each step and recording the side conditions.

The same test works for a proof with one detachment. Undo the unary steps after it and also the applications of 9 on its major premise. In each of the seven possible axiom schemata listed above the consequent determines the possible antecedents, allowing a new protected hole in 11. We therefore have protected templates for every line. When testing several formulas together we solve a single system of equations for all the holes, including those shared between disjoint subtrees. In a sequence we also equate the templates at any line needed more than once.

\subsection{Proofs using at most two old axioms}\label{kleene:two}

Add an arbitrary finite list of formulas to Kleene's postulates. Count a use of one of Kleene's postulates as old and a use of a listed formula as new. In both tests the finite list and the line bound are part of the input. Both tests allow all three rules. In a tree we count old leaves. In a sequence we count distinct old axiom formulas, each of which can be used any number of times.

Write $F$ for the conclusion. We say that we know a formula if we have an effective finite list of possibilities for it. Choose the variable names as at the start of this appendix, keeping all the names in the list of additional formulas. As before, when we obtain a protected template we allow a finite list of such templates.

Call 10, 11 and 13 \emph{special}. Either side of a special axiom, if known, gives a protected template for the whole axiom. In 10 and 11 use a hole for the term when given the quantified side and the finite list of possible bodies when given the instance. To find the possible bodies from an instance, replace a selection of equal subterms by the active variable and check that free substitution gives back the instance. We refer to this as finite abstraction. In 13 either side gives the body.

Fix the rules and their premises, the postulates used and the new formulas at their places in the proof. It suffices to obtain protected templates for just the special axioms. Indeed expand their substitution conditions as at the start of the appendix. A quantifier added later by 9 or 12 is just a constructor in the equations. This leaves equations between terms and formulas and exclusions of free variables. We can use ordinary unification in the two sorts, filling any remaining holes by $0$ and $0=0$, respectively.

We can also bound the size of a witness directly. First shorten terms by marking the explicit term nodes in the protected templates, the target and the known axioms as before. All formulas on the templates now have bounded size. Mark these formulas and their subformulas, doing the same for $F$, the listed formulas and the individual axioms. Also mark the formulas at the connectives displayed by the propositional schemata and the rules. A mark applies to every occurrence of the same formula. Replace maximal unmarked formulas by $0=0$. This preserves the displayed connectives and all required equalities and introduces no free variables. Each branch passes through distinct marked formulas, so we have a bound on its length.

We use two observations about an old axiom $A\to(B\to C)$.
\begin{enumerate}
\item If we know $A,C$, we obtain a protected template for $B$ except in 1a with $A=C$. In 1b, 3, 6, 7 and 16 we read $B$ from $A$ and $C$. In 4, 8 and 13 we read $B\to C$ from $A$. This leaves 10 with $A=\forall x\,(G\to H)$. Then $B=G[t/x]$ and $C=H[t/x]$ for the same term $t$, free for $x$ in both formulas. Use the same new hole for $t$ in both instances.
\item If we know $A,B$, we obtain a protected template for $C$. In 1a, 1b, 3, 6, 7 and 16 the two minors determine $C$. In 4, 8 and 13 we read $B\to C$ from $A$. In 10 we have $A=\forall x\,(G\to H)$, $B=G[t/x]$ and $C=H[t/x]$. Use the same hole for $t$ in both instances.
\end{enumerate}

\begin{lemma}\label{kleene:tree-two}
Given $F$, $k$, $m\le2$ and a list of formulas, we can decide whether $F$ has a proof tree with exactly $k$ lines, $m$ old leaves and the given list of new leaves, read from left to right with the minor premise first.
\end{lemma}

\begin{proof}
Try all tree shapes and placements of the leaves and rules. Evaluate each subtree with no old leaves. Whenever the major premise of a detachment is known, we know both the minor and the result. We can test the subtree for the minor separately and continue with the known result.

After dealing with known majors in this way, follow the path from a single old leaf. Until we meet the path from another old leaf, each detachment removes a known antecedent. If we know the formula at the end of this path, we can reverse every step, including the unary steps. This settles the case of a single old leaf. With two old leaves we can work backwards from $F$ to the detachment where their paths meet. Write $L,L\to G$ for its premises. We know $G$.

Consider either path up to this detachment. If there was a previous detachment on the path, the first such step gives us the antecedent of the original axiom after we remove any quantifiers added by 12. On the major path, if there was no previous detachment, we know the consequent of the original axiom from $G$ by removing any quantifiers added by 9. Thus we have all the templates we need unless the path for $L$ has no detachment.

In this case $L$ is simple. If neither path has a detachment use the test for one detachment at the start of this appendix. Otherwise the original axiom on the major path has the form
\[
                  A_1\to\cdots\to A_r\to(L\to H),\qquad r\ge1,
\]
where we know all the $A_i$ and $H$. Indeed no 9 can act on a major whose result must again be a major. Remove any existential prefixes added by 12 from the previous minors. There is none on $L$ since $L$ is simple. Remove any universal prefix added by 9 from $G$ to get $H$.

For $r\ge2$ the two known minors $A_1,A_2$ give a protected template for the rest of the implication, hence for $L$. For $r=1$ we know $A_1,H$, which again give a template for $L$ except in 1a. With a template for $L$ we can test its simple derivation. In the exception $A_1=H$. The second detachment in 1a returns the same formula for every choice of $L$, so any $L$ will do subject to the exclusions. Start with the closed axiom $p\to(p\to p)$, where $p=(0=0)$, and apply 9 as often as necessary. This keeps the number of lines and satisfies every exclusion on $L$.
\end{proof}

We next allow sharing of lines. Suppose 9 puts a universal quantifier over an unknown term and 10 then removes the quantifier. We may have to substitute in the unknown term itself. The useful observation is that we now have two copies of the same chain of implications, one before substitution and one after. The first detachment at a given position, on either chain, will give us finitely many possibilities for the corresponding antecedent of the first chain.

For example, take a closed formula $D$ from the list. Put $J=P(x)\to(D\land P(x))$. From the axiom $D\to J$ of 3 we can obtain $\forall x\,J$ by 9 and detachment. With 10 and detachment we obtain $P(t)\to(D\land P(t))$. Suppose we now detach a listed formula $P(t)$. We need not know $t$ to find finitely many possibilities for $P(x)$. We can try replacing equal subterms of the listed formula by $x$.

\begin{lemma}\label{kleene:two-old}
Given a finite list of formulas, $F$ and $k$, we can decide whether $F$ has a proof sequence of at most $k$ lines using Kleene's postulates and the list, with at most two distinct axiom formulas outside the list.
\end{lemma}

\begin{proof}
With at most one old axiom, Lemma~\ref{sets:oneunknown} tests all uses of that single unknown formula. If we know either old axiom, check the finitely many possibilities, put it on the list and use the same lemma. Thus neither old axiom is an individual postulate. Fix the rules, premises, postulates and variable names in a shortest proof as above. We need protected templates only for the special axioms. If there are any, choose one, $V$, and write $U$ for the other old axiom. If both are special we apply the argument to each. We have the desired template for $V$ as soon as we know either side of $V$ or have a protected template for a simple descendant of $V$, since we can undo its unary inferences.

Give each line the name of its initial axiom, keeping the name at a unary inference and taking the major's name at a detachment. We know every line named for a listed formula. We also know at least one line named for $U$ or $V$. Indeed $F$ is such a line or one is used as minor with a major named for a listed formula.

As in Lemma~\ref{sets:oneunknown}, for $W=U,V$ write $W_0=W$ and $W_j=A_j\to W_{j+1}$ as long as possible. Give $W$ index zero, keep the index at a unary inference and increase the major's index by one at a detachment. Each line named for $W$ at index $j$ has one of the forms
\[
               \forall^a W_j,\qquad
               (\exists^b A_j)\to\forall^c W_{j+1},
\]
where the prefixes may be empty. Thus a known line gives $W_j$. At the first increase from $j$ to $j+1$ the minor must have a different name. Indeed all earlier lines named for $W$ have index at most $j$, so they are implications or universal formulas larger than $A_j$.

In what follows we omit a case as soon as it gives us $U$ or a protected template for $V$. For example, we can assume that no known minor is detached from $V$, since removing any prefix added by 12 would give its antecedent.

\medskip
\noindent\emph{Following the chain from $U$.} Stop just before the first detachment with major named for $V$, if any, except that if $V$ is an instance of 11 we continue to the end of the proof. We claim that at each first increase from $U_j$ the minor is known or is a simple descendant of $V$. We use $A_j$ for the antecedents along this chain.

Only the case where $V$ is 11 needs checking. Write $V=H[t/x]\to\exists x\,H$. The only other possible minor at the first increase from $U_j$ is $\forall^a\exists x\,H$. To reach index one from $V$, the first minor must have been named for $U$, since a known minor would give the antecedent of $V$. Its index $i$ was at most $j$. Thus $U_i$ was an implication and this minor was an implication or universal formula. In particular 12 was not used on the major, so this minor was $H[t/x]$. Hence $H$ starts with an implication or universal quantifier and
\[
                     |H|\ge |U_i|\ge |U_j|>|A_j|.
\]
Even after removing any possible existential prefix, the proposed minor is too large.

Each known minor gives $A_j$ by removing the prefix added by 12. A simple descendant of $V$ as minor is $A_j$ itself, since it is an implication. If we know $A_0,\ldots,A_{i-1}$, knowing $U_i$ gives $U$ by putting back those implications. We check what can happen when one of the preceding minors comes from $V$.

If $U$ is special and we know $A_0$, we have a protected template for $U$. This gives a template for any $A_j$ coming from $V$, finishing the test for $V$. If $A_0$ comes from $V$, only 11 is possible for $U$. The chain stops with an existential formula whose body is an implication of size at least $|V|$. Knowing this formula gives a template for $A_0$ by 11.

Now suppose $U$ is propositional. In 4 and 8 the first minor would be known and would give $U$. In 1a, 1b, 3, 5, 6 and 7, $U_1$ is an implication or disjunction. If $A_0$ comes from $V$, then $U_1$ is larger than $V$ and contains at least one side of this simple descendant. Knowing $U_1$ would therefore give a side of $V$.

For a second increase write $U=A\to(B\to C)$. If we know $A,B$, we know $U$. In 1b and 7 the two antecedents $A,B$ are implications with the same left side. If one is known and the other comes from $V$, we know the left side of $V$. They cannot both come from $V$ either. The consequent of $B$ is an implication or negation larger than the consequent of $A$, whereas the only change allowed in the consequent of $V$ is a universal prefix.

In 6 the two implications $A,B$ have the same consequent, so both must come from $V$. Then $C=(P\lor Q)\to H$ for $A=P\to H$, $B=Q\to H$. A third increase is impossible since a known minor would give $P$ and a simple descendant of $V$ cannot be disjunctive. In 3 we have $C=A\land B$. In both cases $C$ is larger than $V$, and knowing $C$ would give a simple descendant of $V$.

In 1a we have $C=A$. If $A$ comes from $V$, then $|C|\ge|V|$ and there is no third increase. A known minor would give the antecedent of $V$, and two simple descendants of $V$ cannot detach together.

\medskip
\noindent\emph{The exception in 1a.} Suppose $A$ is known and $B$ is a simple descendant of $V$. We cannot just omit the two detachments since the first minor might be $A$ with an existential prefix. However, every line from $U$ with index at least two is known, since it comes from $A$.

There is no first detachment from $V$. A known minor would give its antecedent, and all lines from $U$ at indices zero and one are implications or universal formulas larger than $V$. Thus every line named for $V$ is a simple descendant. The only use of any of them as minor is to supply $B$. Also no line from $U$ at index zero or one can be a minor. A known major would give $B$, and the only other possible antecedents are $A,B$ with existential prefixes allowed.

Replace all lines from $V$ by the same closed axiom $p\to(p\to p)$, where $p=(0=0)$, omitting their unary steps. Replace $B$ by this axiom as well in the lines from $U$ at indices zero and one. This preserves all detachments and introduces no free variables. The changed lines cannot include $F$, since knowing any one of them before the change would give $V$. We now have a known old axiom.

This finishes the proof if there is no detachment from $V$, or if $V$ is 11. Indeed the known line of old origin gives a side of $V$ or some $U_i$. In the latter case we have just seen how to finish if any of the preceding minors came from $V$. Otherwise we recover $U$.

\medskip
\noindent\emph{Pairing the two chains.} Consider the first detachment from $V$, now 10 or 13. Its minor comes from $U$, say at index $i$, and is universal or conjunctive with a possible existential prefix. All preceding antecedents $A_j$, $j<i$, must be known. Indeed if any came from $V$, the preceding calculation either finished the test or gave a formula of size at least $|V|$ even after removing the existential prefix, if any, needed for this detachment. This is too large to be the antecedent of $V$.

If the required universal formula or conjunction comes from $U_i$ itself, then $i>0$ since $U$ is an implication. Also $U$ must be special. Indeed a propositional $U$ with one known minor either is known or gives an implication or disjunction, and two known minors give $U$. Thus we have a protected template for $U$ from $A_0$, hence one for $U_i$. After removing any existential prefix added by 12, this gives one for $V$ since in 10 the holes in the quantified body already avoid the active variable, and in 13 the body occurs under the displayed universal quantifier.

It remains that 9 supplied the required universal quantifier. In this case the minor starts with a universal quantifier, so 12 did not act on its major. Put $J=U_i$. We have
\[
           V=(\forall x\,\forall^a J)\to(\forall^a J)[t/x].
\]
Compare the chains starting with $J$ and $J[t/x]$. The first starts at index $i$ from $U$. For $a=0$ the second starts at index one from $V$. For $a>0$ the consequent of $V$ is universal and cannot advance. Removing the prefixes gives $J[t/x]$, or $J$ itself if the inner prefix binds $x$.

Number the two chains from zero again. For each $r$ reached, consider the first increase from $r$ to $r+1$ on either chain, if any. Its minor must be named for a listed formula. Indeed substitution preserves the logical symbols. All preceding lines named for $U,V$ are implications or universal formulas at least as large as the implication at index $r$ of the first chain, so none can be the required minor. Thus we know the corresponding antecedent on the first chain. If the increase was on the second chain, we know the instance at $x$ of this antecedent, which gives the same conclusion by finite abstraction.

Finally the known line of old origin gives $J$, a later consequent in its chain or an instance of one of these formulas, unless it already gives $U$ or $V$. By finite abstraction and putting back the known antecedents we recover $J$ and hence $U$.
\end{proof}

\subsection{Proof trees with at most ten lines}\label{tree:decision}

We now prove the tree bounds in Theorem~\ref{short} for Kleene's postulates alone. In a tree we can add the lengths of the minor proofs. We still have to find some of them together, since the choice of a formula in one proof can determine a formula in another.

Write $b$ for the number of detachments and $u$ for the number of unary inferences. We first treat nine lines and four inferences. We have to test
\[
                        2b+u+1\le9\qquad\text{or}\qquad b+u\le4,
\]
according as we count all lines or only inferences. We use the same tests for both, with the appropriate allowance at each step. Any shortening we use does not increase either $b$ or $u$. The possibilities are
\[
 b\le2,\qquad b=3\ \text{and}\ u\le2,\qquad b=4\ \text{and}\ u=0.
\]
For $b\le2$ we allow any given bound on $u$. We apply the variable name reduction at the start of the appendix to the whole proof before splitting it into subproblems, and keep the exclusions on holes throughout. When we introduce a hole in a minor, we have already charged a detachment. For example, a proof with four detachments has no unary step under either of the present bounds, leaving at most three detachments and no unary step for that minor. Thus for protected targets we will need only $b\le2$, with any given bound on $u$, and $b=3$ with $u=0$.

Remove final unary steps, checking the variable conditions. Try all placements of the unary rules on the spine and all allocations of the remaining allowance to the minor proofs. Write $F$ for the conclusion after stripping any universal quantifiers due to applications of 9 on the spine before the last detachment. Thus we have to keep track of variables excluded from the last minor. No 9 can precede any earlier detachment, since the result would be universal. We use the fact that a simple formula cannot be a conjunction, disjunction, double negation, universal or existential. A single detachment from simple premises gives an implication, a disjunction or an existential, possibly with a universal prefix.

\subsubsection*{Two observations}
\pdfbookmark[3]{Two observations}{short-case-16}

A universal formula obtained with just one detachment comes from 9 on the major premise. If we immediately use 10 to instantiate the formula we can cancel the two steps. Indeed the minor $G$ is simple and avoids the variable being instantiated. We started with an axiom $G\to U$ from one of the seven schemata at the start of this appendix. We can substitute the term in $U$ alone and still have an axiom. In 11 every free variable of $U$ occurs free in $G$. If there were earlier applications of 9 on this major, put them back after the substitution, which is free under their quantifiers. If one of the earlier applications bound the same variable, the instantiation does nothing to the scope. When 9 on the instantiating axiom requires exclusions on the universal minor, we can keep them too. For a propositional axiom every variable free in $G$ remains free in the universal minor, so we can restore these applications before detaching $G$. For 11 the variable being instantiated is not free in the scope. Thus on a protected target we can instead restore the instance of 10 with this variable itself as the term and test the original proof.

An existential formula obtained with one detachment requires 11 with a simple minor. With at most two detachments and one unary step an existential formula still has a proof from 11 with at most one detachment used to prove the minor. To see this, cancel 10 against 9 as above. A 4, 8 or 13 cannot get its minor with one detachment. Two detachments on the spine would require simple minors, and none of the possible initial axioms works. If 12 precedes the detachment it must be followed by the use of an existential minor from 11 with an axiom minor. In particular when the original major is $K\to\exists z\,H$ from 11, write $K=H[t/z]$. If 12 prefixes the antecedent by $\exists y$ and 11 supplies this minor with witness $v$, we have a proof of
\[
                        K[v/y]=H[t[v/y]/z].
\]
Here $y$ is not free in $\exists z\,H$. This gives the identity even when $y=z$, since the first substitution replaced all free occurrences of $z$ in $H$. At each insertion position the first substitution protects the variables of $t$ and the second protects those of $v$. Thus we can simply use 11 with the new witness. The other possible initial axioms with existential consequent require a conjunction, double negation or universal in place of $K$, impossible since $K[v/y]$ is an axiom.

\subsubsection*{One detachment on the spine}
\pdfbookmark[3]{One detachment on the spine}{short-case-17}

The initial axiom is $K\to F$. For the propositional schemata except 4 we know $K$ from $F$, and for the individual postulates it is fixed. In the protected case we get a protected template. Any quantifier added to $K$ by 12 causes no problem. For the propositional schemata each free variable of $K$ is free in $F$. If it was already bound by a 9 when we used 12, it was absent from the antecedent at that 9. Keep all the exclusions and recur with a smaller allowance.

For 4 and 13 the minor must be a conjunction, possibly with an existential prefix. With at most three detachments for the whole proof the conjunction can only come from 3 with two simple minors. Indeed one detachment cannot give a conjunction, and a 10 using the only possible universal minor cancels as above. An existential prefix would require another detachment. Thus 13 is excluded and a projection gives a simple formula. If we need applications of 9 on the projecting axiom we keep the proof of the selected conjunct and use any closed axiom as the other conjunct. With four detachments and no unary rule we can still project only a formula with at most one detachment, as we check below.

For 10 we have finitely many bodies from a given instance. In the protected test either the universal minor uses just one detachment and we apply the cancellation above, or there are two detachments without unary rules and no universal minor. An existential over a universal cannot come from 11 with a simple minor.

For 11 write $F=\exists z\,H$ and $K=H[t/z]$. With no 12 the minor is protected with one new hole. If 12 prefixes $K$, its existential minor has one detachment with the allowed unary steps, or two detachments and at most one further unary step. By the second observation we can take the last detachment to be from 11. Undo it. If there are two or more applications of 12 we need at least two detachments for the minor, since an existential over an existential cannot be obtained with one detachment. Thus we have exactly two applications of 12, the minor uses two applications of 11 and we undo both. The composition of substitutions in the observation applies since no variable introduced by 12 is free in $F$. Indeed every free variable of $F$ occurs free in $K$, and the first 9 or 12 on such a variable would violate its variable condition. Thus we can obtain $F$ with at least one fewer detachment and one fewer unary rule. If there are $i>0$ applications of 9 before the last detachment, none of their variables is free in $F$ by the same argument. To recover the universal prefix start with $H\to F$ from 11 with witness $z$, obtain $F\to F$ by 12, put back the $i$ applications of 9 and detach $F$. The savings just proved pay for this detachment and 12.

\subsubsection*{Two detachments on the spine}
\pdfbookmark[3]{Two detachments on the spine}{short-case-18}

Write the initial axiom as $A\to(B\to F)$. First allow at most one detachment in the two minor proofs together. Any 10 with a universal minor can be cancelled as above. Postulates 4, 8 and 13 cannot get their first minor with one detachment. In 16 the first minor would have to be an equality of two different variables or an existential over it. No atomic axiom has this form, even allowing substitution for one of the two variables. In 1a use $A=F$ and a closed axiom in place of the second minor. In 3 and 6 both minors are determined, and we apply the template test. All free variables in these minors occur free in $F$.

If 12 prefixes a detached antecedent then the existential minor requires our one spare detachment. It comes from 11 with a simple minor, so only one quantifier was prefixed. When the prefix is on $A$ we can omit it, since in every remaining schema each free variable of $A$ occurs free in $B\to F$. \phantomsection\label{short:DE}In the two remaining cases 1b and 7, with or without a prefix on $B$, write
\[
 A=D\to E,\qquad B=D\to V,\qquad
 (V,F)=(E\to C,D\to C)\quad\text{or}\quad(\neg E,\neg D).
\]
Here $F$ gives $D$ and, in 1b, $C$, possibly as protected templates. Suppose first that 12 prefixes $B$. Then $F$ is given, since we need both three detachments and a unary rule. Write $y$ for the variable of 12 and $t$ for the witness in 11. The substitution affects only $E$, unless it does nothing and we can omit the prefix. Thus we have simple proofs of $D\to E$ and of $D\to V[t/y]$, with $y$ not free in $F$.

Put $T=E[t/y]$. Remove any final 12 from the second proof, leaving $D'\to(T\to C)$ or $D'\to\neg T$ an axiom. There is no final 9. By inspection of the axioms the only problem in reading $T$ from $D'$ and $C$ is 1a or 10. In 1a we have $D'=C$ and may take $E=(0=0)\to D$ and $t=y$, restoring any removed 12. In 10 the consequent would have size $|D'|-1$. But in the first proof the antecedent before any 12 is $D'$ or an existential prefix of it, with $D'$ universal. Hence $|T|=|E|\ge|D'|-1$. But $T\to C$ and $\neg T$ are both larger than $T$, a contradiction. Given $T$, try all possible bodies $E$ by finite abstraction.

If 12 did not prefix $B$, suppose first that the second minor $D\to V$ is simple. Remove its final 12s to reach an axiom $D'\to V$. This gives a protected template for $E$, using the body for 10. The exception is 1a with $D'=C$. Again take $E=(0=0)\to D$. This gives the first minor by 1a and allows us to restore all the removed 12s, since their variables are bound in the initial prefix of $D$ and not free in $C$. All exclusions on the second minor are preserved.

Otherwise remove the final 12s on the second minor and write its detachment as
\[
                   G,\qquad G\to(D'\to V).
\]
Here $G$ is simple, so the major is an axiom. In 1b and 7 read $E$ from $D'$. In 6 we have $D'=Y\to C$ and $E=X\lor Y$. Removing any final 12s on the first minor leaves an axiom $D''\to(X\lor Y)$. Since $D''$ is $D'$ or an existential prefix of $D'$, this must be 5 with $X=D''$.

This leaves 1a with $G=V$. If $V=\neg E$ the simple proof of $G$ can only be axiom 15, so $E$ is $Sa=0$. Otherwise $G=E\to C$. If 12 was used in the simple proof of $G$, then $E$ is existential. In the first minor, after removal of any final 12s, only 4, 8, 10, 11 or 13 can give this consequent. The antecedent gives a protected template for $E$, using finite abstraction in 11 since the target is given whenever a unary step is available in this case. If no 12 was used on $G$, remove any final 9s there. The remaining consequent gives a protected template for $E$ except in 4, 8, 10 and 13. In these cases $E$ is a conjunction, double negation or universal formula. For a universal $E$ and a given target, use finite abstraction on the remaining consequent of 10. In all other cases the first minor after removal of any 12s comes from the same four schemata and its antecedent gives the template. Indeed 9 cannot introduce a conjunction or double negation, and there is no unary step in the protected case here.

\subsubsection*{Three or four detachments on the spine}
\pdfbookmark[3]{Three or four detachments on the spine}{short-case-19}

First let the three minors be simple. An initial 1a restores its first minor after two detachments. A 6 would need a disjunction. Only 1b remains, with minors
\[
                      R\to S,\qquad R\to(S\to F),\qquad R.
\]
The second implication is an axiom, since its consequent is implicational and $R$ cannot be existential. With a protected target we have no unary rules, so we can detach $R$ from both implications separately, using a second copy, and then detach $S$. This reduces to the preceding two-detachment test and uses the same number of detachments. With a given target consider the second implication. In 1a, 3 and 6 we read $R$ from $F$, and in 1a we may take $S=(0=0)\to R$. In 1b and 7 the first implication must also be an axiom since $S$ is implicational. \phantomsection\label{short:minortest}Here we use the following extra minor test. We have $R=K\to L$ and $S=K\to(L\to T)$ or $K\to\neg L$. The axiom $R\to S$ is possible only in the first case with $K=L=T$. Indeed 1a forces this equality, 1b and 7 would require $K$ to contain itself properly, and 6 would require $K=J\to L$ and $L=K\lor J$. These are all the possibilities.

With four detachments in all and no unary rules, suppose one of the three minors itself needs one detachment. In 6 the disjunction then comes from 5 with an axiom minor. Detach this minor directly from the corresponding implication. In 1b if the third minor needs the detachment, both implications are axioms and the same extra minor test applies, since one detachment gives no conjunction, universal, double negation or new equality. Otherwise $R$ is an axiom. Use it twice as before. If the second implication is an axiom this gives two detachments on the spine. If it was itself obtained by detachment, the new spine starts with the axiom used there and has three detachments, with only the last minor $S$ obtained by a detachment. We have just treated this case. With four detachments on the spine, the first three again use 1a or 1b, now with axiom minors. The same replacement in 1b leaves three detachments on the spine.

In particular a conjunction with at most three detachments and no unary step can be obtained by 3 with at most one detachment for either conjunct. Indeed reduce a three-detachment spine as above. With two detachments on the spine only 3 can supply the conjunction, apart from 1a repeating an earlier result. With one detachment on the spine a 4 would merely project an axiom and 13 has no universal second conjunct. An 8 would require two detachments from 7 giving $\neg\neg(A\land B)$. But $\neg(A\land B)\to\neg U$ cannot be an axiom. The same argument excludes $\neg\neg(A\to B)$ with two detachments. This proves the remaining claim for projections. It also excludes 13 with three detachments for its minor.

\subsubsection*{Two detachments on the spine and two in the minor proofs}
\pdfbookmark[3]{Two detachments on the spine and two in the minor proofs}{short-case-20}

Return to $A\to(B\to F)$, now with two more detachments and no unary step. A 4 can only project a previously obtained axiom. The preceding paragraph excludes 8 and 13, and no universal minor is possible for 10. In 16 we still cannot prove $a=b$. An atomic formula obtained with at most two detachments and no unary inference must itself be an axiom, by the same inspection. As before only 1b and 7 can leave us with an unknown formula $E$. Both $D$ and $C$, when present, are given. If the second minor is an axiom, use the test above. If the second minor uses one detachment, keep the same notation $G$, now with $D'=D$. Only the first minor may have changed, since it too may have one detachment. In the case of 6 a one-detachment proof of $D\to(X\lor Y)$ is impossible. In 1a with $G=E\to C$ an axiom we need one extra check. If $E\to C$ is 8 we have $E=\neg\neg C$ regardless of how $D\to E$ was obtained. In 10 use finite abstraction from $C$. In 4 and 13 we need a conjunction $E$. The only way to get $D\to E$ with a conjunctive consequent in one detachment is from 3, with $E=U\land D$ and $U$ an axiom. A projection $E\to C$ gives $U=C$ or $D=C$. In the latter case any closed axiom works for $U$. In 13 we have $U=C[0/x]$ with $x$ the variable in the universal formula $D$.

Finally suppose the second minor uses both detachments, so that $D\to E$ is an axiom. If just one detachment is on its spine we again use $G$, now itself obtained by one detachment. Only 1a with $G=V$ needs a further test. Such a $G$ cannot be a negation. For $G=E\to C$ the possible initial axioms are 1a, 1b, 3, 6 and 7. In 1a we have $C$ an axiom and can take $E=(0=0)\to D$. In 3 and 6 read $E$ from $C$. In 1b and 7 respectively,
\[
 E=X\to(Y\to Z),\quad C=X\to Z,\qquad
 E=X\to\neg Y,\quad C=\neg X.
\]
In the axiom $D\to E$, postulates 4, 8, 10 and 13 give a protected template from $D$. In 1a the consequent of $E$ is $D$. In the first case 1b and 6 determine $Y$ from $D$ and $X$. In the second neither fits, and 7 gives $Y$ as the antecedent of $D$. The other schemata do not have the required form.

If both detachments are on the spine of the second minor, the initial axiom can be 1a, 1b or 6. The first just restores a minor. In 1b the minors are axioms
\[
                      D\to W,\qquad D\to(W\to V).
\]
The second gives a protected template for $E$ by inspection except possibly in 6, where $D=X\to Z$, $V=(X\lor Y)\to Z$. But $D\to E$ must then be 5 with $Y=D$. If the second spine itself starts with 6 we have $D=X\lor Y$ and axioms $X\to V$, $Y\to V$. Either gives a protected template for $E$ unless both are 1a, in which case $X=Y=C$. Take $E=(0=0)\to D$ and use 1a for all three axioms. This completes the tests for nine lines and four inferences.

\subsubsection*{Ten lines}
\pdfbookmark[3]{Ten lines}{short-case-21}

What can we do with one more line? We have already allowed any given number of unary steps with at most two detachments. This leaves just two new possibilities, three detachments with three unary steps and four detachments with one unary step. In the latter case we can now generalize once. We may have to recognize a substitution instance of an axiom even when all we have is a protected template for the instance.

We use the same tests, with the changes below. As before we try all allocations, check the variable conditions and combine the term equations before solving them. If a proof is replaced by a shorter one we test the shorter proof with its own allocation. A replacement will use no more detachments or unary steps than the original. When we put 9 back on the last major we must still check that its variable is not free in the last minor.

\medskip
\noindent\phantomsection\label{short:subst}\emph{Substitution in an axiom.} Let $U$ be an axiom and $t$ free for $x$ in $U$. In 1a, 1b and 3--8, $U[t/x]$ is an axiom. This holds also in 10 and 11. Indeed let $y$ be the quantified variable, $H$ the body and $s$ the witness. If $y=x$ or $x$ is not free in $H$, change only the witness, to $s[t/x]$. Otherwise $y$ is absent from $t$, and we can use $H[t/x]$ with witness $s[t/x]$. The substitutions agree at every position. At any position where $s$ was inserted, $t$ too avoids the intervening bound variables if it replaces an $x$ in $s$. If there was no free occurrence of $y$ in $H$, take the witness $y$.

For 13 the same calculation with $0$ and $Sy$ works unless $x=y$. In that case we have to try
\[
        \big(H[0/x]\land\forall x(H\to H[Sx/x])\big)\to H[t/x].
\]
The given template supplies $H$ under its quantifier, so no hole of $H$ can contain $x$. Use one new hole for $t$. Finally in 14--21 substitute one hole for all free occurrences of $x$ in the individual axiom. These tests suffice, since when the result itself is an axiom we can take $t=x$.

We will also need the version with $U=D\to H$ and $x$ not free in $D$. Besides the ordinary axiom test on $D\to H[t/x]$ we need just the displayed case and 16 with $x=c$, where $D$ is $a=b$ and the consequent is $(a=t)\to(b=t)$. In both cases we can recover $H$. If instead $x$ is not free in $H$, then $D[t/x]\to H$ is always an axiom. In the exceptional case of 13 the substitution now does nothing, and each variable in the antecedent of any individual axiom is free in the consequent.

\medskip
\noindent\emph{Existential minors.} An existential conclusion obtained with at most two detachments, with any given unary allowance, can be obtained by detaching from 11. Indeed two detachments on the spine allow only simple minors, so there is no 12 and no suitable initial axiom. With just the last detachment on the spine, 4, 8 and 13 need a conjunction or double negation. Even prefixing it by 12 cannot help, since a once detached existential requires a simple instance of its body. This also rules out prefixing a universal. Cancel 10 as before, and in 11 compose witnesses if there was a 12. This proves the assertion. Thus the earlier argument for 11 with one or two applications of 12 still works with three unary steps. Three applications of 12 would need three detachments just for the minor.

With three detachments and no unary step an existential conclusion can again be obtained from 11. The three-detachment comparison above reduces the question to at most two detachments on the spine. With two detachments on the spine only 1a can return an existential, restoring the first minor. With just the last detachment, 4 can project only an axiom, 13 and 10 lack their universal formula and 8 would require $\neg\neg\exists x\,H$ from 7, with an axiom $\neg\exists x\,H\to\neg U$. This is impossible. Thus when 12 prefixes a detached antecedent we may take the minor by 11. Omitting that detachment leaves a proof of an instance of the body.

\medskip
\noindent\emph{A protected target with three detachments and one unary step.} We need this test, since in 11 we can now have eight lines to prove the minor. A final unary step takes us back to the old test. A 9 on the last major puts an exclusion on the last minor. In the three-detachment comparison use the direct test below instead of duplicating a minor.

Consider a single detachment from 10 with a universal minor. The only new case has two detachments and one use of 9 in that minor. The 9 must be on its last major. Indeed with two detachments and no unary step there is no universal, and cancelling 10 against the only 9 cannot give one either. If the major before 9 is an axiom we can still cancel, since a once detached minor with no unary step supplies no conjunction, double negation, universal or new atomic equation. Otherwise we have axioms
\[
                   U,\qquad G,\qquad U\to(G\to H)
\]
with $x$ not free in $G$, and we want $H[t/x]$. In 1a this is $U[t/x]$, and any closed axiom works for $G$. In 3 it is $U[t/x]\land G$. Use the substitution test above. In 1b and 7 the substitution does nothing since all free variables of $H$ occur free in $G$. In 6 write $U=X\to T$, $G=Y\to T$. Now $X[t/x]\to T$ is an axiom since $T$ avoids $x$. Use 6 with this axiom and $G$. This exhausts the possibilities. For the other initial axioms with a single detachment the previous tests suffice. In particular 4 can select only a simple conjunct and 13 is impossible.

With two detachments on the spine use $D\to E,D\to V$ for the minors of 1b and 7 as on p.~\pageref{short:DE}. If 12 prefixes the second antecedent, its variable $y$ cannot occur free in $D$ or in $C$ (when present). Undo 11 on the second minor. We need axioms $D\to E$ and $D\to V[t/y]$. Put $B=E[t/y]$, so the second is $D\to(B\to C)$ or $D\to\neg B$.

If $D\to B$ is an axiom, omit both 12 and the detachment from 11 and use the earlier test for the two minors with $B$ in place of $E$. Otherwise we are in one of the exceptions 13 and 16 above. In 13 we read $E$ under the quantifier in $D$, and in 16 it is fixed. Thus we have a protected template for $B$ with one new hole for $t$. Use it to test the second axiom.

Without this prefix the earlier argument needs two changes, both when 1a uses $G=E\to C$ to obtain $D\to G$. If 12 was used on $G$, then $E=\exists y\,T$, and $D\to E$ is an axiom. Only the case where $D\to E$ is 11 previously needed finite abstraction. In this case $D=T[s/y]$, $T\to C$ is an axiom and $y$ is not free in $C$. Thus $D\to C$ is itself an axiom. Conversely take $T=D$ and $s=y$.

If 9 gave $E=\forall y\,T$ in the first minor and $G$ is 10, then $D\to T$ is an axiom, $y$ is not free in $D$ and $C=T[s/y]$. Use the substitution test on $D\to C$ with $D$ fixed as above. In the ordinary case take $T=C$ and $s=y$. If 9 was used on $G$ instead, remove it. When this leaves 10, $E$ is universal and the axiom $D\to E$ gives a template for $E$ from $D$ by 4, 8, 10 or 13.

With three detachments on the spine only 1b needs attention. The minors $R\to S,R\to(S\to F),R$ are simple. The second is an axiom. In 1a take $R=F$ and $S=(0=0)\to R$, and in 3 and 6 read both from $F$. In 1b and 7 the first implication is also an axiom. For 1b write $R=K\to L$, $S=K\to(L\to T)$ and $F=K\to T$. The extra minor test on p.~\pageref{short:minortest} gives $L=T$. For 7 it gives a contradiction. All these are comparisons of protected templates. Check $R$ with any exclusion for the last 9. This finishes the protected test.

\medskip
\noindent\emph{A given target.} For three detachments with three unary steps we have already dealt with the change concerning 11. The arguments for simple minors and for a single spare detachment work with the additional unary step. Indeed any final 12s in a simple derivation just remove an initial existential prefix of the given antecedent when we work backwards. For $G=E\to C$ above we now have a given $D$ and $C$, so the finite abstractions are available. It remains to consider four detachments with one unary step. We may assume the step is on the spine or in one of the minor proofs, since a final unary inference leaves only nine lines.

First consider one detachment on the spine. We have proved the required test with a protected minor for 11. For 10 the conclusion gives finitely many bodies as before. For 4 or 13 we need to know which conjunctions can be obtained with eight lines.

Apart from
\[
                            U[t/x]\land G
\]
with $U,G$ axioms as above, the two conjuncts have proofs using at most four lines each. If the second is universal the first is an axiom. To see this, count the detachments on the spine of the proof of the conjunction. With two detachments 3 gives the assertion since the two proofs have at most five lines between them. A 10 before the second detachment cancels, since its minor has at most four lines. A 1a only repeats a formula.

With three detachments the preceding direct comparison applies. In 1b the second implication must use 3 to give a conjunction, since 1a would require a simple conjunction. Thus we obtain the second conjunct by detaching the simple third minor from the first implication, using at most four lines. If this conjunct is universal we used 9 on the first implication. So the third minor, which is the first conjunct, was an axiom.

With one detachment use the preceding analysis of 10. In 4 the projected conjunct would have to be simple. In 13 the second conjunct required in the minor would have to be both simple and universal. In 8 a double negation of a conjunction would need two detachments from 7, with a simple implication $\neg(X\land Y)\to\neg U$, impossible. If 12 precedes the detachment, remove the existential minor as above and use the substitution in the antecedent of the initial axiom.

Thus in 4 we can use the selected proof with any closed axiom for the other conjunct. To select $U[t/x]$ we can use 10 if we can obtain $\forall x\,U$. Detach $U$ from $U\to(G\to U)$ with closed $G$, apply 9 to $G\to U$, and detach $G$. This gives $\forall x\,U$ in six lines. Every free variable of $\forall x\,U$ is free in $U[t/x]$.

In 13 the second conjunct must be
\[
                         \forall x(H\to H[Sx/x]).
\]
Its four lines require axioms $P$ and $P\to(H\to H[Sx/x])$, with $x$ not free in $P$. The two sides of $H\to H[Sx/x]$ have equal size. This rules out 1b, 3, 6 and 7 by inspection, leaving 1a. Thus $P=H[Sx/x]$, so $x$ is not free in $H$. The first conjunct is an axiom and equals $H$ itself. Thus 13 is possible, but it gives an axiom.

\medskip
\noindent\emph{Two detachments on the spine.} Suppose first that 12 prefixes a detached antecedent. If 12 prefixes the first antecedent we can remove it. Use the witness from 11 and substitute in the antecedent of the initial axiom, since the variable of 12 is not free in its consequent. On the second we again need only consider 1b and 7. In the notation above, the two proofs for
\[
                       D\to E,\qquad D\to V[t/y]
\]
have at most four lines between them. If the first is an axiom use the same distinction as in the protected test. Either $D\to E[t/y]$ is an axiom and we omit 12 and the detachment from 11, or $D$ gives a template for $E[t/y]$. In the latter case use this template in the test for the second proof, which has at most three lines.

Otherwise the second is an axiom. Read $E[t/y]$ from $D$ and, when present, $C$ as before, allowing the usual replacement in 1a. With a given instance we can find the possible bodies by finite abstraction. In 10 we have only a template. Here $D=\forall z\,B$, so $|E|=|E[t/y]|<|V[t/y]|=|B|$. The first proof can then only use 1a to obtain $D\to E$ from an axiom $E$. Indeed 3 would give $E=U\land D$, and 1b, 6 and 7 require an implicational antecedent. Thus test whether $E[t/y]$ is a substitution instance of an axiom and use that axiom in 1a.

Without a 12 on these antecedents, 4 just projects a simple formula and 13 is impossible. In 8 a double negation of an implication would require a simple $\neg(X\to Y)\to\neg U$ as above. In 10 a six-line universal first minor leaves an axiom $B$ for the second. The preceding analysis of instantiation gives either a shorter proof of $B\to F$ or a substitution instance of an axiom. In the latter case it is an axiom, since an exception would require $B$ to be a conjunction or an atomic instance of the antecedent of 14, 16 or 17. No substitution for one variable in these antecedents gives an axiom. With fewer than six lines the old cancellation applies.

In 1b and 7 we must now allow seven lines between the proofs of $D\to E$ and $D\to V$. Remove final 12s from the second, leaving $D'\to V$. As before, either we have an axiom or a detachment
\[
                      G,\qquad G\to(D'\to V).
\]
If 12 supplied the antecedent $G$ of the displayed major, we can remove it by substituting in the antecedent of an axiom. Indeed proving the existential $G$ leaves room only for the axiom and this 12 on the major branch. If $G$ is universal and 10 was used, cancel it. In trying replacements for $E$ we must preserve the exclusions from the removed 12s. It suffices for the replacement to have no free variable outside those of $D$ and $E$, since the variable of each removed 12 is bound in $D$ and not free in $E$. A 9 on the last major leaves no unary step for either minor proof. In this case $D$ and $E$ already avoid its variable.

If the displayed major is an axiom we use the earlier comparisons. In 6 the proof of $D\to(X\lor Y)$ now has at most four lines. It must be simple, since one detachment giving such an implication would have to lift a simple disjunction by 1a. Thus $X$ is still given by stripping a prefix from $D$. In 1a we have $G=V$. A negation with at most four lines must be 15. For $G=E\to C$ the proofs of $D\to E$ and $E\to C$ have at most five lines in all. Remove any final 9s on $E\to C$, recording their exclusions on $E$. Write $E\to C_0$ for what remains.

If $E\to C_0$ is simple, existential $E$ can still be read from $D$ by the earlier argument. Indeed a proof of $D\to E$ with at most four lines and $E$ existential must be simple, just as for a disjunction. If $E\to C_0$ is a projection or 13 and $D\to E$ needs a detachment, then before any final 12 on $D\to E$ we must have $D''\to(U\land D'')$ from 3. In a projection of $D''$ replace $U$ by a closed axiom. In a projection of $U$ we have $U=C_0$, and in 13 it is the instance at zero. The other cases are unchanged.

If $E\to C_0$ needs a detachment, both premises are simple and $D\to E$ is simple. The earlier comparisons for 1b and 7 apply after stripping any final 12s from $D\to E$, and 3 and 6 still give $E$ from $C_0$. In 1a, $C_0$ itself has a simple proof. Take $E=(0=0)\to D$. If we removed a 9 on $E\to C$ then $D\to E$ was an axiom. Whenever the replacement violates the exclusion, some variable was free in $D$ but not in $E$. In this case $D\to E$ must be 4 or 11, and we get a template for the original $E$ from $D$.

Finally, if two detachments give $D'\to V$ on its spine, use the earlier cases 1a, 1b and 6 with simple minors. For 1b we have $D'\to W$ and $D'\to(W\to V)$. Remove any final 12 on the latter, leaving $D''\to(W\to V)$. The only extra comparison is again for 6, when $D''=X\to Z$ and $V=(X\lor Y)\to Z$. In $D\to(X\lor Y)$ remove any final 12. Its remaining antecedent has $D''$ under an existential prefix, possibly empty, and cannot equal $X$. Thus 5 gives $Y$ as the remaining antecedent. If the spine starts with 6 we have $D'=X\lor Y$. Strip any final 12s on $X\to V,Y\to V$. Unless one gives a template, both remaining axioms are 1a with antecedent $C$. Then every free variable of $D$ occurs free in $C$. Take $E=(0=0)\to D$ and restore the applications of 12.

\medskip
\noindent\emph{Three or four detachments on the spine.} First suppose 12 precedes a detachment. The one spare detachment gives the existential minor by 11. On the first antecedent we can again substitute in the initial axiom. A 1a restores the first minor and a 6 requires a disjunction, impossible even after substitution in it. For 1b suppose the prefix is on the second antecedent. We have axioms $R\to S$, $R$ and $R\to(S[t/y]\to F)$, since $y$ is free in neither $R$ nor $F$. Then $R\to S[t/y]$ is an axiom too, since neither exception is possible with $R$ an axiom. Use 1b without the prefix. If 12 prefixes the last antecedent, then $R[t/y]$ is an axiom. In particular $R$ cannot be a conjunction, universal, double negation or the equality $a=b$. Compare $R\to S$ and $R\to(S\to F)$ as in the protected test. In every possible case all free variables of $R$ occur free in $F$. Thus $R[t/y]=R$.

Otherwise 1a restores the first minor and in 6 the last minor comes from 5 with a simple minor. Use the selected disjunct and its corresponding implication, retaining any exclusion from 9. An initial 10 cancels, since its universal minor would have just four lines. In 1b consider
\[
                  R\to S,\qquad R\to(S\to F),\qquad R.
\]
If the second implication was obtained by 12 then $R$ is existential and has a three-line proof by 11. Use the witness in the antecedent before 12 to obtain $S\to F$ in three lines, and detach $R$ from the first implication to obtain $S$ in five. There is no exclusion in this case.

If the second implication is an axiom, the old comparisons apply unless it is 10 or the first implication itself uses a detachment in the comparison for 1b or 7. In 10 we must have $R=\forall x\,H$ and $|S|<|H|$. But $R$ needs at least four lines, so $R\to S$ is an axiom and $|S|\ge |H|$. For 1b and 7 write
\[
 R=K\to L,\qquad (S,F)=(K\to(L\to T),K\to T)\quad\text{or}\quad(K\to\neg L,\neg K).
\]
A single detachment giving $R\to S$ can only lift $S$ by 1a. Indeed 1b would give a consequent of $S$ strictly smaller than $L$, and 6 would require a disjunction containing $K$ to equal $K$. Without an exclusion detach $R$ from the second implication and then detach $S$ directly. With an exclusion, $S$ and $K\to L$ must both be axioms. Test for these two axioms with $K\to L$ avoiding the excluded variable. We know $K$ and, when present, $T$. Read $L$ from the axiom $S$ as in the simple second minor test, taking $L=(0=0)\to K$ in the free case of 1a.

If the second implication needs a detachment, its premises are simple. A 1b makes $S$ smaller than $R$, but $|R|<|S|$ by the first implication. A 6 gives $R=Y\to F$, $S=X\lor Y$ and a simple $X\to F$. By 5 we need $R=X$ or $R=Y$. But $R$ contains $Y$ properly, and if $R=X$ we can detach simple $R$ from $X\to F$, giving $|R|<|F|$ although $R=Y\to F$. Thus 1a lifts $S\to F$. Without an exclusion obtain $S$ from $R$ and the first implication and detach it from $S\to F$. With an exclusion we need axioms $R,R\to S,S\to F$ with $R$ avoiding the variable. A detachment from two axioms cannot supply a conjunction, double negation, universal or new atomic equality. Thus $S\to F$ gives a protected template for $S$, and we test the two axioms giving $S$ together with this exclusion. In both tests with an exclusion we use 1a to restore the lifted implication before using 1b. Thus 9 is still on the major from which we detach $R$.

For four detachments on the spine all minors are simple. Again 1a restores its first minor and 6 would need a simple disjunction. In 1b replace $F$ in the displayed triple by $W\to F$ with $W$ the fourth minor. The second implication is an axiom. A 3 or 7 cannot give this result and a 6 requires $W$ disjunctive. In 1a and 1b we have $R=W\to F$ by the comparison on p.~\pageref{short:minortest}. Detach $W$ from $R$, retaining the exclusion for 9. This completes the ten-line test.\qed

\subsubsection*{Sequences with two axiom lines}
\pdfbookmark[3]{Sequences with two axiom lines}{short-case-5}

We may assume every line is used and no formula occurs twice. Call a line simple in the proof if its given derivation is simple. We can put all such lines first. A proof with a detachment needs at least two axiom lines since no two unary descendants of one axiom can be detached from each other.

\begin{lemma}\label{seq:twoax}
A shortest proof sequence using just two axiom lines has at most two detachments.
\end{lemma}

\begin{proof}
Suppose there is a detachment. Call a detachment \emph{direct} if both premises are simple. Fix one such detachment. Its major comes from an axiom $M=A\to B$ by zero or more uses of 9. Indeed 12 would require an existential minor. Its minor $A$ comes from the other axiom $H$. By the comparison of simple formulas on p.~\pageref{short:simple},
\[
                     |H|\le |A|<|B|<|M|.
\]
Thus every direct detachment uses the same two branches in the same order, and gives $B$ or $B$ with a universal prefix.

Which of these results can be used at another detachment?

If $B$ is not an implication, none of the results can serve as major or admit a unary inference. As minors they are too large for a simple major unless 12 was used. Thus only $B$ itself can serve, and only if $B=\exists x\,D$. Then $M$ is 11, so $D$ has the logical symbols of $A$. In particular it is not existential. The major therefore used 12 just once, and the original antecedent has size $|A|$, which excludes the $H$ branch. On the $M$ branch the result is again $B$, possibly with a universal prefix. The prefix cannot be empty since no line repeats. The resulting universal formula cannot be used at another detachment.

Suppose $B=K\to C$. Two unary descendants of $B$ cannot be detached from each other. None can be detached as minor from a simple major, by size and since none is existential. With a descendant as major we need the simple minor $K$. It must come from $H$ since $|K|<|M|$.

A universal quantification of $B$ with nonempty prefix cannot participate at all, since it is larger than $A$ and $K$ and is neither existential nor an implication.

Suppose there is a detachment with a descendant of $B$ as major. Then $A,K$ are unary descendants of $H$. In 1b and 7 the consequent of $K$ is longer than that of $A$ and starts with an implication or negation. This is impossible since we can add only universals to the consequent of $H$. The remaining possibilities for $M$ are
\[
\begin{array}{ll}
  1\mathrm a & C=A,\\
  3           & C=A\land K,\\
  6           & A=Y\to T,\quad K=Z\to T,\quad C=(Y\lor Z)\to T .
\end{array}
\]
The result is $C$ with zero or more universal quantifiers in front. In 1a there must be at least one, since $A$ was already used to get $B$.

No further detachment is possible with any of these results or their unary descendants. Indeed all are larger than $A$ and none is existential, excluding a simple major. They are also larger than $K$ except possibly in 1a, where a universal formula cannot equal the simple formula $K$. Thus a descendant of $B$ cannot serve as major either. The only possible new majors come from 6 and need a disjunctive or existential minor. Neither occurs. This exhausts the possibilities by induction in proof order.

Now follow the proof back from its last line through any final unary steps. If we reach a detachment, either it is direct or it uses just one direct detachment. Every line is used, so in all cases there are at most two detachments.
\end{proof}

\subsubsection*{The shortest proofs of equations}
\pdfbookmark[3]{The shortest proofs of equations}{short-case-22}

\begin{corollary}\label{closed}
The only equations with a proof sequence of at most six lines or a proof tree of at most seven lines are axioms. Thus a closed equation needs at least seven lines in a sequence and eight in a tree. Both bounds are attained by $t+0=t$ for every closed term $t$.
\end{corollary}

\begin{proof}
Let $F$ be a provable equation other than an axiom. It is true under every assignment in the natural numbers. The assignment $a=0$, $b=1$, $c=2$ makes each of the final equations in 14, 16 and 17 false.

Suppose $A\to(B\to F)$ is an axiom. Then $A$ needs at least four lines. Indeed in three lines we cannot obtain a conjunction, a double negation or a universal formula, excluding 4, 8, 10 and 13. This leaves 1a with $A=F$, but a detachment from simple premises cannot give an atom.

Now suppose $A\to F$ is an axiom. Only 4, 8, 10 and 13 are possible, so $A$ is a conjunction, a double negation or a universal over an atom. We need at least two detachments to obtain $A$ or $A$ with an existential prefix. Indeed a detachment from simple premises gives an implication, a disjunction or an existential, possibly with a universal prefix. In the existential case the scope has the logical symbols of a simple formula by 11.

Suppose $A$ has a proof sequence of at most four lines or a proof tree of at most five. In either case two detachments leave no room for a unary step. The first detachment cannot give a conjunction, a double negation or any universal formula. Thus the second cannot use 4, 8, 10 or 13 as major. It must use the result of the first as major, so we have detached two axioms $U,V$ from an axiom $U\to(V\to A)$. Postulate 1a just returns $U$. In 3 both conjuncts are axioms, so neither is $F$ or a universal formula as required for 4 or 13. In 7 to obtain $\neg\neg F$ we need an axiom $\neg F\to\neg B$, impossible since $F$ is atomic. No other postulate gives the required form.

Take a shortest sequence with at most six lines. By Lemma~\ref{seq:twoax} we have at most three detachments, and if there are three there are no unary rules. Follow the last major premises back to an axiom. No 9 can occur on this spine since $F$ is atomic. With one detachment on the spine we need $A$ or $A$ with an existential prefix. This takes two earlier detachments, so there is no prefix. These two detachments unfold to a five-line tree for $A$ since the second cannot use the first result as both premises. We just ruled this out.

With two detachments on the spine we start at $A\to(B\to F)$. If there are only two detachments in all, the first minor is simple, so it is $A$ itself. But 4, 8, 10 and 13 require a conjunction, double negation or universal, and 1a requires $F$ itself. With three detachments the first minor has at most one detachment and no unary steps, hence a proof in three lines, again impossible. Finally, with three detachments on the spine each minor is an axiom since every earlier line of the spine is larger. This gives a tree of seven lines.

Take a shortest tree with at most seven lines. No 9 occurs on the spine since $F$ is atomic. With one detachment on the spine the initial axiom is $A\to F$. We have at most five lines for $A$, or at most four for $A$ with an existential prefix if we used 12. Both are impossible. With two detachments on the spine a 12 leaves at most three lines for both minors together, too few for an existential minor. Without 12 we again need an axiom $A\to(B\to F)$ with at most three lines for $A$.

With three detachments on the spine all three minors are axioms. By the three-detachment case above, 1a can be shortened, 6 requires a disjunction and 1b requires axioms $A$ and $A\to(B\to F)$. Again this is impossible.

No axiom is a closed equation. The proof of $t+0=t$ in Section~\ref{decision} takes seven lines. With a separate leaf for each use of the axiom $E$ this gives an eight-line tree.
\end{proof}

\subsection{Sequences with at most ten lines}\label{seq:nine}

How can we bound the places where we may need to substitute a term? If $x$ occurs free in $A(x)$, these occurrences are bound in $\forall x\,A(x)$ in 10 and in $\exists x\,A(x)$ in 11. If we can follow the bound occurrence to the conclusion, its depth in the term cannot decrease. We have to consider where we can lose it. For example, if we detach twice from 1b using
\[
                  P\to Q,\qquad P\to(Q\to R),
\]
we can lose all the bound variables of $Q$. But we had to prove two different formulas containing $Q$. How many lines did this take?

\subsubsection*{Finite searches}
\pdfbookmark[3]{Finite searches}{seq-nine-finite}

Measure the depth of a variable in a term from the root, starting at 0, and in an equality from the root of the term on its side. Fix a depth $d$. Call a variable occurrence \emph{deep} if its depth is at least $d$. A free substitution preserves every bound occurrence at its original depth and adds none.

In Gentzen's $LK$ and $LJ$, Konev \cite[Theorem~3]{Ko} used the depths of bound variables in cut formulas to bound the heights needed for the terms in $\forall$ left and $\exists$ right. In the second search below we use depths in the formulas in 10 and 11 and can ignore all the successors.

Count just $+$ and $\cdot$ on the path to a variable. Call this its \emph{binary depth}. Write $h(t)$ for the largest binary depth of a leaf of $t$, counting occurrences of 0 as leaves too.

\begin{lemma}\label{seq:nine-search}
Given a finite list of additional axioms, a formula $F$ and bounds $k,d$, we have three finite searches for a proof of $F$ within the bound $k$. We can use sequences or trees, and for trees we can also count just the inferences. Each search reports success only for a genuine proof. The respective sufficient conditions for success are that some proof within the bound satisfies the following restrictions on the substitutions of $t$ for $x$ in $A(x)$ in 10 and 11.
\begin{enumerate}
\item All the positive values of $h(t)$ are equal.
\item Whenever $h(t)>0$, each free occurrence of $x$ in $A(x)$ has binary depth less than $d$.
\item Each $h(t)$ is at most $d$.
\end{enumerate}
There is no restriction on 13.
\end{lemma}

\begin{proof}
In a tree with $k$ inferences there are at most $2k+1$ vertices. Thus in all three cases we have a bound on the number of lines. We first bound the logical symbols as at the start of this appendix. Mark $|B|$ for every subformula $B$ at depth at most three on each line. Also mark all numbers up to the largest logical weight of the data, including $F$, the listed axioms and 14--21. On each branch of a formula replace the first subformula of unmarked weight by $0=0$. This commutes with substitution since substitution does not change logical weight. It respects equality of formulas and can only remove free variables. Every displayed logical symbol in the postulates is at depth at most three. For example in 13 we keep the implication under the universal quantifier. Thus we still have a proof. The weights on a branch strictly decrease and each line contributes at most 15 marks. This bounds the number of equalities and hence the number of terms occurring as sides of equalities.

For the first search let $b$ be the common positive height. If there is none, the third search applies with bound 0. If $b$ exceeds all the heights in the data, shorten every term from the bottom up. At each binary operation replace the new subterm by 0 if its height is $b$. This fixes the data and gives every witness height 0. Indeed in a term of height $b$, the first binary node after any initial successors has height $b$ and both its children have smaller heights. The operation commutes with substitution of any term whose shortened form has height 0, using that form for the new substitution. By induction on the term, a substitution of height 0 changes no comparison with $b$ above an insertion. This also applies to the two substitutions in 13. We have reduced the first search to the third with the data heights as a bound.

For the second search mark all binary heights up through the maximum in the data. On each side of each equality mark the height of the subterm at every binary node of binary depth less than $d$. This adds fewer than $2^d$ marks per side, no matter how many successors there are. In every term, including the witnesses, replace by 0 the first binary node of unmarked height on each branch, with everything below it. Test the height on the original subterm. The heights at successive binary nodes strictly decrease, so the number of marks bounds every new binary height.

A substitution of height 0 changes no height, so the shortening commutes with this substitution even at an arbitrarily deep occurrence. This takes care of 13. For any other substitution all the binary nodes strictly above each insertion are marked both before and after substitution. At the insertion itself we get the shortened witness. Off these paths identical terms undergo identical changes. Thus we still have a proof. No free variable has been added.

For the third search substitution in a term of height $j$ gives height between $j$ and $j+d$. Starting above $d$ and the heights in the data, take consecutive intervals of $d+1$ integers until we have one containing no height of a side of an equality in the proof. We need at most one more interval than the number of sides. Replace whole sides above the interval by 0. In each substitution we keep both sides being compared or replace both by 0.

In every case we have bounded the binary heights of the sides and witnesses. It remains to bound the runs of successors. Allow a run of length 0 before any binary operation or leaf. There are at most $2^{b+1}-1$ runs in a term of binary height $b$. Only the leading run of an inserted term joins an existing run. For each run length $a$ on an equality side and leading run length $c$ of a witness, require
\[
                         f(a+c)=f(a)+f(c).
\]
Include $c=0,1$ for 13. We have a bounded number $r$ of equations. Apply Lemma~\ref{eq:sharp} to the solution $f(i)=i$, taking $B$ at least 1 and at least all the run lengths in the data. We get a solution fixing every value at most $B$ and with all values at most $B2^r$. Change every run of length $i$ to length $f(i)$. The equations give exactly the agreement needed for all substitutions. Finally we can bound the names of variables by renaming the finitely many names needed for the term leaves, quantifiers and substitution variables, fixing all names in the data. This completes the searches.
\end{proof}

\subsubsection*{A shortest proof missed by the tests}
\pdfbookmark[3]{A shortest proof missed by the tests}{seq-nine-shortest}

We proceed by induction on the line bound $k\le10$. For $k=0$ the answer is no. Try at most $k-1$ lines for $F$ and for each possible premise of a final unary inference giving $F$. Try a tree with at most $k$ lines by Section~\ref{tree:decision}. Try also a sequence with at most $k$ lines and at most two distinct axiom formulas besides 14--21, by Lemma~\ref{kleene:two-old} with these eight formulas on the list. Take $D$ greater than all term heights in $F$ and 14--21, counting successors. Apply the first two searches of Lemma~\ref{seq:nine-search} with $d=2D$. A bound on ordinary depth also bounds binary depth.

Suppose all these tests fail but $F$ has a proof in $k$ lines. This proof must be shortest. All lines are distinct and each except the last is used as a premise. The last step is a detachment. At least three axioms are outside 14--21. Since the first search failed, at least two lines are instances of 10 or 11 with witnesses of different positive binary heights. We call these last two schemata the quantifier axioms. Write $a,b,u$ for the numbers of axiom lines, detachments and unary inferences. Since the proof cannot be a tree, $r\ge1$ in our count $b=a-1+r$. Thus
\[
                    3\le a\le b,\qquad a+b+u=k\le10 .
\]
There are 22 triples. For example, if $a=5$, then $b=5$, $u=0$ and $r=1$. Just one line is used twice. We now check once for all, independently of $F$, that these 22 triples give no counterexample. The program \texttt{short-through.js} checks the graphs and their labelings. The Lean proof of the ten-line test is independent of this program.

\subsubsection*{The finite check}
\pdfbookmark[3]{The finite check}{seq-ten-finite-check}

Work backwards from the conclusion, visiting the minor premise first at each detachment. For each premise either reuse a completed line or begin a new one. Number the lines in order of completion. The graph records which lines serve as premises and in which order. A line cannot be used twice as major, since the result would be repeated. Also the two premises of a detachment cannot be obtained by unary steps from the same line $P\to Q$. The minor would then have as many equalities as $P\to Q$, whereas it must be $P$ with a possible existential prefix.

Keep the logical tree of each line, omitting the variable names at quantifiers and replacing each equality by a single letter. Try both unary rules at each unary step. At the axioms try the ten propositional schemata counting both choices in 4 and in 5, then 10, 11, 13 and the four trees for 14--21. Require at least three axioms outside 14--21 and at least two uses of 10 or 11. Omit a choice of 1a if two successive detachments from it as major would repeat the first minor. The requirements on trees are ordinary first order equations, with holes for the unknown trees. In particular substitution does not change the tree. To solve the equations, compare the outer symbols, equate corresponding arguments and replace a hole throughout by a tree equated to it. Reject unequal symbols and any equation of a hole with a tree containing it properly.

Make a separate place for each quantifier, each equality and each remaining hole at every occurrence. Identify corresponding places in formulas required to be literally equal. In a substitution identify corresponding quantifiers but draw arrows from the leaves of the body to the corresponding leaves of the result. Thus for 13 we have arrows from the conclusion of the implication to both instances, and literal identifications with the copy under the step quantifier. Discard a labeling if two lines are now identical, with the same identified places throughout.

Mark the leaves of $F$ and of any individual axioms and carry these marks backwards over arrows. All terms in a marked leaf have height less than $D$. Also any quantifier identified with one in $F$ binds only occurrences at depths less than $D$, since a free substitution preserves all the occurrences bound by each retained quantifier, in both directions. Call these quantifiers \emph{visible}.

For example, suppose 10 is used to get
\[
              \forall y\,(t+y=t+y)\quad\text{from}\quad
              \forall x\,\forall y\,(x+y=x+y),
\]
where $y$ does not occur in $t$. If the result is $F$, the inner quantifier is visible. The arrow goes from $x+y=x+y$ to $t+y=t+y$. Following it backwards, the mark on $t+y=t+y$ marks $x+y=x+y$. We know that $x$ is shallow even though its quantifier has disappeared.

There is one more use of 9 and 12. Let $x$ be the variable of the rule. At each leaf of the unchanged side with only visible quantifiers on its path in that side, record $x$. No free occurrence of $x$ in this leaf is deep. Indeed it cannot be free in the whole side, so it is bound by one of the visible quantifiers. These records, like all the marks, are available at every literally identified copy of the leaf.

Check the indicated quantifiers of 10 and 11. Each visible one passes. For any other one with variable $x$, check that every leaf of its body is marked or has a record for $x$. Here we use only forced identifications of the quantifiers to recognize a common name. If all pass we have the depth bound for the second search.

Count each labeling that solves the tree equations in the first applicable column. A line repeats, all the indicated quantifiers are visible, the others pass the depth test, or we need another argument. The first row combines the fifteen triples with $a=3$.\phantomsection\label{short:ten-table}
\[
\begin{array}{c|r|r|r|r|r|r}
(a,b,u)&\text{graphs}&\text{labelings}&\text{repeat}&\text{visible}&\text{depth}&\text{left}\\ \hline
(3,b,u)&1600843&24550&6812&12397&5341&0\\
(4,4,0)&114&935&46&889&0&0\\
(4,4,1)&1102&13818&2077&8956&2430&355\\
(4,5,0)&2081&246&18&228&0&0\\
(4,6,0)&36837&0&0&0&0&0\\
(5,5,0)&561&34617&3830&30760&20&7\\
(4,5,1)&29482&7719&2997&3798&899&25\\
(4,4,2)&5776&93618&15029&52196&22793&3600
\end{array}
\]

\subsubsection*{Local changes}
\pdfbookmark[3]{Local changes}{seq-ten-local-changes}

Suppose we can obtain line $j$ in $n$ more lines from some earlier lines. Use just these as its new premises, then trace back from $F$. Count the lines reached other than $j$ and add $n$. Thus all other uses are paid for. Require fewer than $k$ lines. For a weakening we may also accept $k$ lines if at most one quantifier axiom is left, by the first search.

\medskip
\noindent\emph{Weakening.} By weakening we mean using 1a and detachment, possibly with applications of 9. Suppose 1a gives $P\to R$ from $R$. After any unary steps a detachment gives $R$ with $m$ universal quantifiers. For $m=0$ this repeats a line. Otherwise we can do this in $4+m$ further lines from $R$. Take $K$ to be 1a with both parameters $0=0$. Use 1a to get $K\to R$ from $R$, apply 9 $m$ times and detach $K$. If $R$ itself was reached by such a weakening we may combine the two blocks of quantifiers and pay the four extra lines only once.

\medskip
\noindent\emph{Restoring 1a.} Suppose we apply 12 to $H\to(P\to H)$, allowing one further unary step before or after it. Suppose also that the minor for the resulting implication was obtained by successive uses of 11, one for each 12. No variable introduced by 12 is free in $H$, by the exclusion on the consequent. If a preceding 9 bound the same variable there, its exclusion already gave this on the antecedent. Thus the existential prefixes are vacuous, and the minor before the uses of 11 was $H$. Detach $H$ from the original 1a and reapply any 9. If this 9 followed a 12 on its own variable, the required exclusion follows from that 12.

\medskip
\noindent\emph{Substitution in an axiom.} From an initial $P\to R$ apply 9, detach $P$ and use 10. We may instead substitute the witness in the initial implication. Its antecedent stays $P$, and two lines suffice from $P$. If the implication came by weakening an initial $R$ we need just the substituted $R$. Likewise if $H[v/x]$ gives $\exists x\,H$ by 11 and we detach this from the result of 12 on an initial $H\to K$, substitute $v$ for $x$ in this axiom, leaving $K$ unchanged. This costs two lines from $H[v/x]$. In all three changes we require the axiom receiving the substitution to be propositional, 10 or 11. See the substitution argument on p.~\pageref{short:subst}.

\subsubsection*{The last steps}
\pdfbookmark[3]{The last steps}{seq-ten-last-steps}

In \texttt{short-through.js} the local changes in \texttt{evaluate} account for 3737 of the 3987 labelings in the last column. The four tests in \texttt{finalForm} account for 7, 26, 86 and 131, in order. Of these last 250 labelings, two in the fourth case have nine lines and the other 248 have ten. These tests use only the labeled graph. Why do they suffice?

\medskip
\noindent\emph{No unary steps.} Put $I(X)=X\to X$ and $J(X)=(X\lor X)\to X$. In the seven labelings with five axioms the last formula is obtained in one of two ways.
\begin{itemize}
\item Apply 11 to $I(X)$, $J(X)$ or $I(X)\land I(X)$.
\item Apply 11 to $I(X)$ and conjoin the result with itself.
\end{itemize}
One graph gives two labelings in which we use $I(X)$ twice as a minor. With 3 we get $I(X)\land I(X)$ and with 6 we get $J(X)$. In both cases we finish by 11.

The check recognizes $I(X)$ by comparing both sides of the implication, including all identified places. For a final 11 we test its minor. For a final conjunction we require that the two minors for 3 be the same line, obtained by 11 with minor $I(X)$. Now prove $I(X)$ in five lines by two instances of 1a and one of 1b. Allow three more lines for 3 or 6 and two for 11. With at most ten lines and only one quantifier axiom the first search succeeds.

\medskip
\noindent\emph{A universal consequent.} An initial 11 modified by 9 is universally quantified after weakening and then instantiated by 10. Its instance $P\to\forall z\,K$ supplies the last major and $P$ is an axiom. Then $P\to K$ is itself an 11 by substitution in the initial axiom. If the instantiation variable is $z$, the 9 excluded it from the antecedent, and the original 11 suffices. Get $K$ in three lines and $\forall z\,K$ in five more.

\medskip
\noindent\emph{An existential minor.} From $Y=H[v/x]$ get $\exists x\,H$ by 11. Modify an initial $H\to K$ by one 12 and one 9 in either order and detach this minor to get $R=\forall z\,K$. The initial implication is an 11 or a projection. In either case every free variable of $K$ occurs free in $H$. Thus neither $x$ nor $z$ is free in $K$. Indeed if 9 comes first its exclusion gives this for $z$, and 12 gives it for $x$ unless $x=z$. If 12 comes first its exclusion gives it for $x$, and 9 gives it for $z$ unless $z=x$. So $Y\to K$ is again an axiom of the same kind.

Suppose first that $H\to K$ is an 11, $Y$ is an axiom and the goal is $R\land R$. Get $K$ in three lines. To get $R$ in five more, use $R\to(R\to R\land R)$ instead of the closed axiom in the weakening construction. It has no free $z$. Use it again with two detachments to finish. This costs ten lines. The second search succeeds. The only possible quantifier axioms here are $Y$ and $Y\to K$. All their bound occurrences persist in $K$ since $Y\to K$ is an 11.

In the other cases $R$ is the goal. The same axiom $X$ is detached twice from 3 or 6 to get $Y$. Thus $Y=X\land X$ or, for $X=U\to V$, we have $Y=(U\lor U)\to V$. Every bound occurrence in $X$ persists in $K$. For a projection we must have $Y=X\land X$ and $K=X$, and for an 11 every bound occurrence of $Y$ persists in $K$.

After the four lines giving $Y$ use $Y\to\exists z\,Y$ and detach. Use $Y\to K$, then 12 and 9 with variable $z$, and detach $\exists z\,Y$. Both unary steps are allowed since $z$ is free in neither $K$ nor $\exists z\,Y$. These ten lines pass the second search. The new 11 has witness $z$ of binary height zero. In $X$ and $Y\to K$ any substitution positions required by the search are shallow since the corresponding bound occurrences persist in $K$.

\medskip
\noindent\emph{An instantiation followed by 11.} Here the check requires four distinct axiom lines, an axiom $A$ outside 14--21, a 1a, a 10 and an 11. Use the 1a to weaken $A$, apply 9 and detach to get $\forall x\,A$. Use 10 to instantiate, and finish by 11. There is at most one more unary step. This step may occur on $A$ itself, in the proof of the minor used for weakening, as another 9 before instantiation, on the 10 as a 9, on the instance, or on the last 11 as a 9.

First suppose there was no unary step on $A$ itself. If two successive universals on $A$ have the same variable the instantiation just retains the inner one. Otherwise, except for induction on $x$, the instance of $A$ is an axiom. For 13 with induction variable $y\ne x$, a nonvacuous free substitution must avoid $y$ in its witness because of the step quantifier, so it commutes with both substitutions in 13. Any required universal prefix can be added in five more lines, and any unary inference on the instance or on the last 11 can be kept with its original exclusion. This takes at most eight lines. For induction on $x$ the bound occurrences of $A$ all persist in $F$. Each free occurrence of $x$ in $A$ has a corresponding bound occurrence at the same depth under the step quantifier. Hence the 10 passes the depth test, and the 11 does also since its quantified side occurs in $F$.

It remains to consider an extra unary step on $A$ itself, so $k=10$. Write $G$ for its result, and write
\[
                  G[t/x]=T=V[s/w],\qquad F=\exists w\,V.
\]
Again induction on $x$ is covered by the depth argument. For later use, any such diagram with $x$ not free in $T$ gives a proof in ten lines. Use $A$ and its unary step. Put $L=(\forall x\,G)\to T$. Take $L$ itself as the minor for weakening. Use $G\to(L\to G)$, detach $G$, use 9, detach $L$ to get $\forall x\,G$ and reuse $L$ as major premise to get $T$. Two more lines suffice for the final 11.

Let $z$ be the variable of the unary step on $A$. If $x=z$ we have $T=G$. If substituting $t$ in $A$ respects the exclusion, we can get $T$ in two lines. Otherwise $z$ occurs in $t$ and a free $x$ was on the side from which $z$ was excluded, the antecedent for 9 or the consequent for 12. There was no free $x$ on the other side, since $t$ is free for $x$ under the added binder $z$. This rules out any remaining 13, since every free variable other than the induction variable occurs on both sides.

The bound occurrences in $A$ all persist in $V$. Thus $A$ itself passes the depth test. The final 11 does also. So assume there is a free occurrence of $x$ in $G$ at depth at least $d=2D$. Its copy of $t$ in $T$ starts deeper than any term position of $V$. It lies properly inside an inserted copy of $s$, so $s$ contains $z$. No insertion of $s$ was made on the side with the extra binder $z$, since $s$ is free for $w$. All terms on that side have height less than $D$.

For $A$ a 10 or 11 the only possibilities are 12 on 10 or 9 on 11. Indeed in 10 all free variables of the antecedent occur free in the consequent, and in 11 the reverse holds. Thus the side with the extra binder is the quantified side of the axiom. The other side in $T$ is $B[r/y]$, where $B$ is the body of the original quantifier on the known side. This follows by substitution in $A$ before adding the extra binder. Replace the witness $r$ by a fresh variable $b$. We can now apply the original unary rule, since $z$ was not free in the unquantified side of $A$ and replacing the witness by $b$ introduces no free $z$. Instantiating $b$ by $r$ gives $T$. The ten-line construction with $b$ in place of $x$ passes the depth test by the bounds for $B$ and $V$.

Finally suppose $A$ is propositional. Each inserted $s$ contains a free $z$, so it received an insertion of $t$. Since $t$ is shorter than $s$, no such insertion can straddle the root of this copy of $s$. Thus the copy comes from a subterm $u$ of $A$ containing a free $x$, with $u[t/x]=s$.

Replace each such $u$ in $A$ by a fresh variable $b$ and replace all remaining free occurrences of $x$ by $b$ as well. Why does this respect the propositional schema? Let $M$ be the greatest term height in $V$. The deep occurrence used above shows that the height of $s$ is at least $d-M>M$. Every occurrence of $s$ in $T$ therefore meets an insertion of $s$. Two overlapping occurrences of the same finite term coincide since a term cannot equal a proper subterm of itself. Thus the subterms $u$ replaced are exactly those containing a free $x$ whose image is $s$. Identical formula parameters are modified identically, since the surrounding propositional connectives bind no variable.

The unary step still applies. Instantiating $b$ by $t$ now gives $V[t/w]$, with both substitutions free. At the replaced roots this follows since $t$ is a subterm of $s$, and elsewhere it follows from the original substitution for $x$. Now the two quantifier axioms in the ten-line construction have the very same witness $t$. Thus the first search succeeds. This completes the check.

\subsection{Five lines with additional axioms}\label{kleene:extra}

In a proof with at most four lines we can use at most two axioms after discarding unused lines. If one is new, there is at most one old axiom to find. This gives Corollary~\ref{eq:transfer} in Section~\ref{eq:few}. Here we show that the difference between four and five lines comes down to two questions about pairs of axioms.

\begin{lemma}\label{pairtest}
Suppose the rules are modus ponens and generalization, or modus ponens and rules 9 and 12. Suppose we can recognize the axioms and permuting variable names outside a fixed finite set preserves them. For arbitrary formulas assume that we can decide the three-line problem for trees and the five-line problem for both sequences and trees.

For each fixed formula $D$, suppose we can decide, given $F$, whether there is a formula $Z$ for which both formulas in the first pair below are axioms, and likewise for the second pair.
\[
       D\to Z,\quad Z\to F
       \qquad\qquad
       Z,\quad D\to(Z\to F).
\]
Then we can still decide the five-line problem for both conventions after adding any finite list of individual formulas as axioms.
\end{lemma}

\begin{proof}
Call the original axioms old and those on the list new. We can test for a proof of $F$ using only old axioms by hypothesis. By Lemma~\ref{sets:oneunknown} we can also test for a proof using the list and at most one old axiom.

Discard unused lines. If there are $r$ axiom lines, we need at least $r-1$ detachments by counting premise uses. We are left with one new and two old axiom lines and two detachments. Every line except the last is used exactly once, so we have a tree even for sequences.

Try each new axiom $D$. If $D$ is the last minor, we need a proof of $D\to F$ in at most three lines. If $D$ is the last major, it has the form $Z\to F$ and we need a proof of $Z$ in at most three lines. By hypothesis and Lemma~\ref{sets:oneunknown} we can test for such a three-line tree in the enlarged system.

If $D$ is the first major, we know both the first minor and the result of the first detachment. Check that the minor is an axiom and the result gives $F$ by detachment with another axiom, trying both orders. Finally suppose $D$ is the first minor. If the first detachment gives the last minor $Z$, we need the first pair in the statement. If it gives the last major $Z\to F$, we need the second pair.
\end{proof}

\begin{theorem}\label{kleene:finitefive}
Add any finite list of individual formulas as axioms to Kleene's postulates. For each $k\le5$ we can decide whether a given formula has a proof with at most $k$ lines, both for sequences and for trees. In particular $\kk\ge6$.
\end{theorem}

\begin{proof}
We can recognize the old axioms and permuting variable names while fixing $a,b,c$ preserves them. By Theorem~\ref{short} for the empty list, Corollary~\ref{eq:transfer} and Lemma~\ref{pairtest} we need only give the two tests for pairs of old axioms.

For the first pair consider $Z\to F$. In 1a, 1b, 3, 5, 6, 7, 8 and the individual axioms we have finitely many choices for $Z$ from $F$. In 11 we have $F=\exists x\,A$ and $Z=A[t/x]$. In 4, 10 and 13, $Z$ is a conjunction or a universal formula. In these three cases $D\to Z$ must be 4, 8, 10 or 13. In 4, 8 and 13 we read $Z$ from $D$. In 10 we have $D=\forall x\,A$ and $Z=A[t/x]$. In either case with $t$ unknown, put a hole for $t$ in $Z$, keeping the exclusions for free substitution. This gives a protected template. Test the two formulas for axiom membership together as at the start of this appendix.

For the second pair apply the first observation in Section~\ref{kleene:two} to $D\to(Z\to F)$ and test the resulting protected template for $Z$ for axiom membership. In 1a with $D=F$ we can take any old axiom for $Z$.
\end{proof}

\subsection{Proofs with at most seven lines after finite additions}\label{kleene:sevenmore}

Through six lines we can use Section~\ref{kleene:two}. Indeed after we discard unused lines the count in Lemma~\ref{pairtest} leaves at most three axiom lines. If any one is new we have at most two old axioms to find. If none is new we use Theorem~\ref{short} for the empty list.

\subsubsection*{Proof trees}
\pdfbookmark[3]{Proof trees}{short-case-23}

\begin{lemma}\label{kleene:seventree}
Add any finite list of individual formulas as axioms to Kleene's postulates. For each $k\le7$ we can decide whether a given formula has a proof tree with at most $k$ lines.
\end{lemma}

\begin{proof}
Test first for an old proof and for a proof with at most two old leaves. By Theorem~\ref{short} for the empty list and Lemma~\ref{kleene:tree-two} this leaves only three old leaves, one new leaf $D$ and three detachments.

If $D$ is a last premise, we know the other premise. Test for an old proof of it with at most five lines. If $D$ is an earlier major, we know its minor and the result. Test for the minor with one or three lines using old axioms. For the rest of the proof use Lemma~\ref{kleene:tree-two}, with the known result as the only new leaf and at most two old leaves.

Thus $D$ is a minor before the last detachment. If its major is obtained by detachment, we need one of the following triples of old axioms.
\[
 (A,\ A\to(D\to R),\ R\to F),\qquad
 (A,\ A\to(D\to(R\to F)),\ R).
\]
Since $A$ is an old axiom the middle axiom can only be 1a, 1b, 3, 6 or 7. In 1a we can replace the second result by the axiom $A$. In 1b and 7 we know $A$ and the second result from $D$. In 6 this result is $(K\lor J)\to C$ where $A=K\to C$ and $D=J\to C$. Only the first triple is possible since no axiom is a disjunction. Now $F$ gives a template for $R$, hence for $K$ and $A$. In 3 we again have the first triple, with $R=A\land D$. As above $F$ gives a template for $R$ except in 4 and 13. In 4 we have $F=A$ or $F=D$. In 13 we have $A=F[0/x]$ where $x$ is the variable of the initial universal quantifier of $D$.

It remains that $D$ is detached from an old axiom $D\to R$. Replace these three lines by a leaf $R$. \phantomsection\label{short:sixslots}There are six positions for this leaf in the resulting five-line tree.
\[
\begin{array}{cll}
 &\text{Position of }R&\text{Other requirements}\\
1&\text{first minor}&R\to Z,\quad Z\to F\\
2&\text{first minor}&Z,\quad R\to(Z\to F)\\
3&\text{first major }R=A\to Z&A,\quad Z\to F\\
4&\text{first major }R=A\to(Z\to F)&A,\quad Z\\
5&\text{last major }R=Z\to F&\text{an old tree for }Z\text{ of at most three lines}\\
6&\text{last minor}&A,\quad A\to(R\to F)
\end{array}
\]
Test $D\to R$ together with the conditions in the last column. Each formula there must be an old axiom except in row 5. There we can test for the indicated tree once we have a template for $Z$, since we need at most one detachment.

Suppose first that we have a template for $R$. The two tests of Theorem~\ref{kleene:finitefive} still work in rows 1 and 2. In 10 with $R=\forall x\,H$ the existing holes in $H$ avoid $x$, so we replace its free occurrences by one new hole as before. In rows 3--5 we read the missing formulas from $R$. In row 6 we have a template for $R\to F$, so we can test for one detachment from old axioms.

In 4, 8, 10 and 13 the axiom $D\to R$ gives such a template. In 11 use the finite list of bodies for $D$, and for an individual axiom $R$ is fixed. This leaves only 1a, 1b, 3, 5, 6 and 7 for $D\to R$. In particular $R$ is an implication or a disjunction.

In row 1, $Z$ cannot be a conjunction since $R\to Z$ is an axiom. Thus $F$ gives a template for $Z$. This in turn gives a template for $R$ since 4, 10 and 13 are impossible for $R\to Z$. In 11 the holes in the quantified body of $Z$ already avoid the quantified variable.

In row 3 again obtain $Z$ from $F$ unless $Z$ is a conjunction. Given a template for $Z$, use the second test of Theorem~\ref{kleene:finitefive} on $D\to(A\to Z)$, using any old axiom for $A$ in 1a. If $Z$ is a conjunction, only 1a and 3 among the six remaining schemata for $D\to R$ can give $D\to(A\to Z)$. In 1a we have $Z=D$. In 3 we have $Z=D\land A$. For $Z\to F$ postulate 4 gives $F=D$ or $F=A$, and 13 is impossible since $A$ cannot be universal.

In row 4 consider $D\to(A\to(Z\to F))$. In 1a we can detach $Z$ directly from $D$. In 1b we have $D=Z\to M$ and $A=Z\to(M\to F)$. The only other possibility is 6, requiring a disjunctive axiom $Z$. In row 5 the second test of Theorem~\ref{kleene:finitefive} gives a template for $Z$ from $D,F$ except in 1a where $F=D$.

Finally in rows 2 and 6 consider the axiom $U\to(V\to F)$ with $R=U$ and $R=V$ respectively. The first minor is an implication or disjunction in row 2 and an old axiom in row 6. In 1a we already have $F=U$. In 3 and 6 we know both minors from $F$. In the remaining cases we have
\[
 U=H\to M,\quad
 (V,F)=
 \begin{cases}
 (H\to(M\to C),H\to C)&\text{in 1b},\\
 (H\to\neg M,\neg H)&\text{in 7}.
 \end{cases}
\]
Thus $R=H\to W$ with $H$ given by $F$. From $D\to(H\to W)$ we obtain a template for $W$ by the second observation in Section~\ref{kleene:two}. This gives $M$ in either row and completes the test.
\end{proof}

\subsubsection*{Proof sequences}
\pdfbookmark[3]{Proof sequences}{short-case-24}

\begin{theorem}\label{kleene:bothseven}
Add any finite list of individual formulas as axioms to Kleene's postulates. For $k\le7$ we can decide whether a given formula has a proof with at most $k$ lines, both for sequences and for trees. In particular $\kk\ge8$.
\end{theorem}

\begin{proof}
Test first for a sequence using only old axioms, a sequence with at most two distinct old axioms and a proof tree, by Theorem~\ref{short} for the empty list and Lemmas~\ref{kleene:two-old} and~\ref{kleene:seventree}. Any remaining shortest sequence needs at least three old axioms and one new one. This leaves room for just three detachments. The six premise uses account for every line except the last exactly once, so we have a tree after all.
\end{proof}

\subsection{Proof trees with eight lines after finite additions}\label{kleene:addtrees}

\begin{theorem}\label{kleene:eighttree}
Add any finite list of individual formulas as axioms to Kleene's postulates. For $k\le8$ we can decide whether a given formula has a proof tree with at most $k$ lines. Thus $\kk\ge9$ for trees.
\end{theorem}

\begin{proof}
The only new case has three old leaves, one new leaf $D$, three detachments and one unary inference. Indeed we have at most four leaves, so we can apply Theorem~\ref{short} for the empty list, Lemma~\ref{kleene:tree-two} and Lemma~\ref{kleene:seventree} in all other cases. If the unary inference is last, undo it and use Lemma~\ref{kleene:seventree}. If it acts on $D$, reserve one line for it. Use its result as the single new leaf in the argument below and put the inference back at this leaf.

Try the finitely many positions and active variables of the rules and schemata as at the start of this appendix. As in Section~\ref{kleene:two} we need protected templates only for the special axioms 10, 11 and 13. In particular if we know either side of a simple implication we are done with its branch. We remove any quantifier added by a unary inference to get the corresponding side of the original axiom. As usual we check all exclusions, even when we remove a quantifier. When a simple premise is arbitrary we can use the closed axiom $p\to(p\to p)$ with $p=(0=0)$, omitting any unary step on that branch.

If $D$ is a last premise or a major, we proceed as in Lemma~\ref{kleene:seventree}. Test the known premise by Theorem~\ref{short} for the empty list within its allotted number of lines. When $D$ is an earlier major use Lemma~\ref{kleene:tree-two} for the rest of the proof, counting its known result once as a new leaf.

\medskip
\noindent\emph{Two minors of the same axiom.} Suppose $D$ and a simple formula $P$ are detached in either order from an old axiom
\[
                          A\to(B\to C).
\]
One of $A,B$ is $P$ and the other is known. Indeed 12 can prefix only the minor coming from $D$, and 9 on the original axiom would prevent a second detachment. The result used at the last detachment is $C$, possibly with a universal prefix from 9 on $B\to C$ or a unary step on $C$. The other premise is simple.

In 1b, 6 and 7 we know at least one side of $P$ from the known minor. In 4, 8, 10 and 13 the first minor must be the known one, so it gives templates for $P,C$. The individual axioms are fixed. This suffices when the last simple premise is major, since we know its consequent $F$. If it is minor, 12 cannot prefix it. We read it from $C$ in 4, 8 and 13 and from its template in 10. In 1b it is the common antecedent of $A,B$. In 6 it would be a disjunction and in 7 the result $C$ cannot be major.

In 1a we have $C=A$. If $A$ is the known minor we know $C$ and can choose $P$ arbitrarily. Otherwise $C=P$. If used as major it is still simple and we have the test for one detachment with simple premises. If used as minor it is simple or universal, so the last major gives a template for it. Indeed a simple major with known consequent gives a template for any minor which is neither a conjunction nor existential. Reverse any 9, then use the consequent to get the antecedent, with a hole for the term in 11. The only exception is 4, which requires a conjunction.

In 3 the result is $A\land B$, possibly with a universal prefix. The same test for the last major applies except in 4. There we know the selected conjunct from $F$ after undoing any 9. If the other conjunct is $P$ we can choose it arbitrarily.

\medskip
\noindent\emph{The remaining positions.} Now $D$ is detached from a simple major starting with the old axiom $U=D'\to B$. We know $D'$ by removing any prefix added by 12. Write $R$ for the result of the detachment, including any unary step before we use it. We have just treated rows 3 and 4 of the table on p.~\pageref{short:sixslots}, together with the case where $D$ is the second minor. The same table gives the remaining positions, allowing the unary inference.

Row 6 requires a simple $A$ and an axiom $A\to(L\to H)$, where we obtain $H$ from $F$ by removing any prefix added by 9. Here $L$ is $R$ with any prefix from 12 removed. Only 1a, 1b, 3, 6 and 7 are possible. From $H$ we know $A$ in 1a, 3 and 6 and its antecedent in 1b and 7.

In rows 1 and 2 we detach $R$ from a simple major starting with an axiom $V=L\to G$. Again $L$ is $R$ with any prefix from 12 removed. If $L$ is a conjunction, a double negation or a universal formula, we have a protected template for it, with one exception. Indeed in 4, 8, 10, 11, 13 and the individual axioms we get a template for $B$ from $D'$, and otherwise $B$ is an implication or a disjunction. A unary step on $B$ gives an implication. The exception is 9 on $U$, giving $L=\forall x\,B$. A hole in a template for $B$ need not avoid $x$.

Thus in 4, 8, 10 and 13 for $V$ we get a template for $V$ itself. For 10 the holes in the quantified body already avoid the quantified variable. For 13 read the body under the universal quantifier in $L$. Of these four postulates only 10 is possible in the exception, giving $G=B[t/x]$ with $x$ not free in $D$. If $B$ is known, as it is in 11, 13 and the individual axioms, this again gives a template. Otherwise $U$ is propositional or 10, and we can omit 9 and detach $D$ directly from the axiom $D\to B[t/x]$. For a propositional schema this follows by substitution. In 10 write $D=\forall y\,C$ and $B=C[r/y]$. Then
\[
                    B[t/x]=C[r[t/x]/y].
\]
Indeed all free occurrences of $x$ in $B$ are in copies of $r$, even when $x=y$. The term on the right is free for $y$ by the two original freedom conditions. Any such shortening is covered by the test for at most two old leaves.

In row 2 we have $G=Z\to H$ with $Z$ simple and $H$ known from $F$. Indeed 9 on $V$ would prevent the last detachment and 12 on $G$ would require an existential $Z$. A template for $V$ suffices. In 1a we can choose $Z$ arbitrarily. In 3 and 6 we know $Z$ from $H$, and in 1b and 7 we know its antecedent. The individual axioms are fixed.

In row 1 we have a known consequent $F$ for the last major. For $V$ we have already treated 10 and 13, leaving only 11 among the special axioms. Its consequent is $\exists x\,Q$. If 12 is not applied to the last major, we obtain a template for $\exists x\,Q$ from that major, removing any universal prefix added by 9 on $V$. This gives one for $V$ since the holes in $Q$ avoid $x$.

If 12 acts on the last major we have
\[
                 R=Q[t/x],\qquad V=R\to\exists x\,Q,\qquad Q\to F
\]
where $Q\to F$ is an axiom and $x$ is not free in $F$. Except in 4 and 11 we know $Q$ from $F$. In 4 we can project $F$ directly from $R$. In 11 we have $F=\exists z\,C$ and $Q=C[r/z]$. As above $R=C[r[t/x]/z]$, so $R\to F$ itself is an instance of 11.

\medskip
\noindent\emph{Row 5.} Here $R=Z\to F$ and we need an old tree for $Z$ with one detachment. Unless 12 acts on $B$, we have $U=D'\to(Z\to H)$ with $H$ known from $F$. We get a template for $Z$ by the first observation in Section~\ref{kleene:two}, and can use the test for one detachment. In the exception 1a we can take a closed axiom for $Z$ instead.

Suppose 12 acts on $B$. Then
\[
       U=D\to(Y\to F),\qquad Z=\exists x\,Y,\qquad x\text{ not free in }F.
\]
To get $Z$ by detachment from two old axioms we must use 11. Thus $C=Y[t/x]$ must be an old axiom for some $t$ free for $x$ in $Y$. If $Y$ is known use the template test for $C$. In 1a we already have $D=F$. By the same observation only 10 for $U$ can still involve an unknown term. Write
\[
             D=\forall y\,(M\to N),\qquad Y=M[w/y],\qquad F=N[w/y].
\]
If $y$ is free in $N$ we know $w$ from $F$. Otherwise $F=N$, and we need only test
\[
                  C=(M[w/y])[t/x]
\]
for axiom membership with the two freedom conditions.

If $w$ avoids $x$, this is a protected template. Put one hole avoiding $x$ at the free occurrences of $y$ in $M$ and another at the remaining free occurrences of $x$. This includes $x=y$.

Suppose $x$ occurs in $w$. We would like to remove it without changing $F$. Put
\[
                     t'=t[0/x],\qquad w'=w[t'/x].
\]
Each inserted copy of $w$ lies outside the scope of every $x$ binder. At each such position $t$ avoids all the binders above it, since $t$ is free for $x$ in $Y$. Thus $w'$ is free for $y$ in $M$ and avoids $x$. Also $t'$ is free for $x$ in $M[w'/y]$. Comparing the insertion positions gives
\[
                    (M[w'/y])[t'/x]=C[0/x].
\]
This reduces to the preceding test whenever $C[0/x]$ is an axiom.

It can happen that $C[0/x]$ is no longer an axiom. For example, put $A(y)=(y+0=y)$ and add the single axiom $D=\forall y\,(A(y)\to F)$, where $F$ is closed and $y\ne a$. Use 10 and detachment to obtain $A(a)\to F$, and then 12 to obtain $(\exists a\,A(a))\to F$. On the other branch use 18, 11 and detachment to obtain $\exists a\,A(a)$. Detaching gives $F$ in eight lines. Here $x=a$, $w=t=a$ and $C=A(a)$ is 18, whereas $C[0/a]$ is $0+0=0$.

Only the individual axioms and induction on $x$ need separate consideration. Indeed in 10 and 11 substitute 0 also in the witnessing term. If the active variable is $x$, the quantified side stays unchanged and the substitution on the other side affects only copies of that term. In 13 induction on any other variable is preserved since the substitutions at that variable commute with substitution of 0 for $x$.

In either remaining case we know $C$. For induction on $x$ read its body under the displayed $\forall x$ in its antecedent. This occurrence is already in $M$. No copy of $w$ could have been inserted under $\forall x$ since $x$ occurs in $w$, and substitution for $x$ leaves its scope unchanged. From $C=Y[t/x]$ we have finitely many possibilities for $Y$ by abstraction. For each we check $Y=M[w/y]$ and $C=Y[t/x]$ directly. This completes the test.
\end{proof}

\subsection{Proof sequences with eight lines after finite additions}\label{kleene:addseq}

\begin{theorem}\label{kleene:eightsingle}
Add any finite list of individual formulas as axioms to Kleene's postulates. For $k\le8$ we can decide whether a given formula has a proof sequence with at most $k$ lines. Thus $\kk\ge9$ for sequences as well.
\end{theorem}

\begin{proof}
It remains to consider $k=8$. As in Theorem~\ref{kleene:bothseven}, test for an old proof, a proof using at most two old axioms, and a proof tree, now using Theorem~\ref{kleene:eighttree}. Again a shortest proof missed by these tests must use at least three old axioms and one new one. Three detachments would give a tree. Thus we have exactly four axiom lines and four detachments. One line is used twice.

Write $D$ for the new axiom and $F$ for the target. We recall our two ways to finish. If we know one old axiom, check each of its finitely many possibilities, put it on the list and use Lemma~\ref{kleene:two-old}. Thus we can omit the individual postulates and every old axiom is an implication. If we have protected templates for all the special axioms, we can test the whole proof at once by Section~\ref{kleene:two}.

Fix the premises of the detachments and the postulates as before. For brevity say a formula is protected if we have a protected template for it. Known formulas are protected. Both properties pass to subformulas and we can put back any propositional connective when we have its arguments.

We need to keep track of these properties only for the lines of the proof and the subformulas displayed by the postulates. Try all identifications of these occurrences. Each time we learn that an occurrence is known or protected, try all the values or templates given by the argument below. We need to do this at most twice per occurrence, once when it becomes protected and once when it becomes known. For an actual proof one branch keeps its formulas among the possibilities at every step. Impose the guessed equalities in the final test. Further coincidences do no harm since we need only a proof within the bound.

Call a special axiom still lacking a template bad. Neither side of a bad axiom is known. We need only consider proofs with at least one bad axiom.

\medskip
\noindent\emph{Chains of implications.} No formula occurs twice, so no line is used twice as major. Starting at each axiom, follow the detachments in which the axiom and then each successive result is the major. Write the axiom as
\[
                      A_1\to\cdots\to A_r\to S
\]
where $r$ is the number of these detachments. Call the $A_i$ the inputs of the chain and $S$ its output. For $r=0$ the output is the axiom itself. An input cannot be on its own chain, since it is smaller than all the lines so far on that chain. Every output except $F$ must be an input of another chain with a later output.

Call a chain reversible if a protected output gives protected inputs. Say the chain itself is protected if its initial axiom is protected. In a reversible chain this follows from a protected output by putting back the implications. Thus if all the chains are reversible we are done, working backwards in order of their outputs.

The four chain lengths add to four, counting detachments. If each is at most one we will see that all four chains are reversible. Otherwise the lengths, in some order, are $2,1,1,0$, $2,2,0,0$, $3,1,0,0$ or $4,0,0,0$. We first consider lengths at most two.

\medskip
\noindent\emph{Chains of length at most two.} Here and below length counts detachments. Among the results of the first two detachments in the whole proof, a universal formula, a conjunction or a double negation is protected, with just two possible exceptions. These are a conjunction obtained by detaching twice from 3 and a double negation obtained by detaching twice from 7. Indeed for the first detachment only $D$ can supply any of these three forms as minor. With $D$ as minor, 4, 8, 10 and 13 give protected results. The other postulates give implications, disjunctions or existential formulas. The same argument applies at the second detachment with a fresh major. With two detachments from one axiom, 1a repeats a line and inspection gives just the stated exceptions.

Consequently every use of 10 or 13 as major protects the axiom. If the first detachment from it is last, we know its consequent. Otherwise the minor comes in time for the preceding observation. In the possible exception for 13, the right conjunct had to be supplied as a universal minor for 3, so it too is protected. This suffices since it contains the induction formula under its quantifier. Similarly in 10 the holes in the body already avoid the variable being replaced. It follows that a bad axiom used as major must be 11. Its output is an unprotected existential formula since a template for the quantified side of 11 protects the whole axiom.

A chain of length two is therefore protected or starts with 1b, 3, 6 or 7, with one possible exception. Indeed projection from 3 repeats a line, leaving only 8 following two detachments from 7. In this case the last two detachments give
\[
                \neg\neg(Y\to F)\quad\longmapsto\quad Y\to F\quad\longmapsto\quad F,
\]
where the first formula is the output of 7. If $D$ starts either chain we already have a template for $Y\to F$. Otherwise $D$ is one of the three minor premises besides the double negation. The two minors of 7 have common antecedent $\neg(Y\to F)$, and the last minor is $Y$. In each case we know $Y\to F$.

Every chain of length one is reversible. For 10, 11 and 13 we just saw this, and for the propositional postulates it follows by inspection except in 4. Suppose we project from an unprotected conjunction. It cannot come from 3 since we would repeat a line, so it must be the third result. By the preceding paragraph it cannot be the output of a chain of length two. To obtain it from a fresh major, 10 and 13 are excluded and 4 would require an earlier unprotected conjunction, again giving a projection from 3. This leaves 8 applied to an unprotected double negation from 7. Then all three axioms used as majors, 7, 8 and 4, are old since each has an unprotected subformula. None is special, so we are done.

For chains of length two, 3 and 6 are reversible since the output gives both inputs. This leaves just two rows.
\[
\begin{array}{c|cc|c}
 & \multicolumn{2}{c|}{\text{inputs}} & \text{output}\\ \hline
1\mathrm b & P\to Q & P\to(Q\to R) & P\to R\\
7 & P\to Q & P\to\neg Q & \neg P
\end{array}
\]
In either row the inputs are distinct implications. Any one entry gives $P$, and the output and either input together give the initial axiom. We may assume that one of the chains uses such a row and lacks a template. Call this chain $T$.

\medskip
\noindent\emph{Lengths $2,1,1,0$.} First suppose a bad axiom is used as major. Its existential output cannot go into $T$, so it goes into the other chain of length one. By reversibility the latter output is unprotected and must go into $T$. Both chains of length one therefore start with old axioms. Now $T$ ends in $F$, so we know $P$. The other input of $T$ cannot be $D$, since that would give its whole initial axiom. Nor can it be either of the other old axioms. Its antecedent $P$ is known, whereas one of those axioms is bad and the other has the unprotected existential formula as antecedent.

Otherwise a bad axiom $V$ is the chain of length zero. There is just one old axiom $U$ starting a chain of length one. If $V$ goes into this chain, the result is unprotected and must go into $T$. Now the output of $T$ is $F$ or goes into the chain from $D$. Thus we know the output and $P$. The other input cannot be known or equal to $V$ or $U$, since $U$ has antecedent $V$. This exhausts the possible inputs.

Thus $V$ goes into $T$. We cannot know $P$, so the output of $T$ must go into the chain from $U$. The other input of $T$ must be $U$ itself, since the result from $U$ comes too late and $V$ cannot be both inputs. Hence $P$ equals the output of $T$, impossible in both rows.

\medskip
\noindent\emph{Lengths $2,2,0,0$.} Of the two chains of length two, call the one that finishes first the earlier chain. Its output is an input of the last chain. Each input of the last chain is protected or is an implication with known antecedent, by reversibility or the table. Thus a bad axiom $V$ has to be an input of the earlier chain.

If the earlier output is an implication with known antecedent, we are done. Indeed its chain cannot be protected since it has input $V$. Only 1b and 6 give implications. In 1b we know the common antecedent, and in 6 we know the disjunction of the two antecedents. Either gives the antecedent of $V$.

Thus the earlier output is protected. Its chain cannot be reversible, so we can take it for $T$. We cannot know $P$, hence neither input nor the output of $T$ is known. It follows that $D$ must be the other input of the last chain. The input of $T$ besides $V$ has to be one of the first two lines of this last chain. Its antecedent $P$ is therefore $D$ or the output of $T$, again impossible.

\medskip
\noindent\emph{A chain of length at least three.} There is at most one other detachment. If the long chain is protected we are done. Indeed any other detachment has protected result, and to apply reversibility in 4 we need only observe that a conjunction available for projection is $D$ or comes from the protected chain.

The first minor on the long chain is an axiom or the result of a single detachment on two axioms. Hence a universal formula, conjunction or double negation there is protected, ruling out 4, 8, 10 and 13. Again 1a repeats a line. We are left with the following two possibilities for the first three detachments.
\[
\begin{array}{c|ccc|c}
 & \multicolumn{3}{c|}{\text{inputs}} & \text{third result}\\ \hline
1\mathrm b & P\to Q & P\to(Q\to S) & P & S\\
6 & P\to S & Q\to S & P\lor Q & S
\end{array}
\]

Suppose the first three detachments of the proof are on this chain. Then the three inputs displayed are axioms. In 1b they are distinct and hence include $D$. We know $P$, so we know one side of each old axiom among them. If all four detachments are on this 1b chain, the fourth minor must reuse one of the four axioms. None can be bad. In 6 the disjunction has to be $D$. Thus we know both antecedents. If the fourth detachment uses a different chain, its minor must be $S$ and its major has known consequent $F$, so again we are done.

For four detachments on the same chain in 6, write $S=V\to F$. A bad axiom can only be $V$. Neither of the first two inputs can equal $V$, since both properly contain it. Thus they are the same old axiom $P\to(V\to F)$ and $P=Q$. The first observation in Section~\ref{kleene:two} gives a template for $V$ unless $P=F$. In that case $D=F\lor F$. Take any fixed old axiom for $V$ and put $U=F\to(V\to F)$. Starting with
\[
                       U\to(U\to(D\to(V\to F)))
\]
from 6, detach $U$ twice, then $D$, then $V$. This uses eight lines since $U$ is an instance of 1a.

It remains that $S=F$ and a detachment on another chain gives one of the three inputs. Write $U=A\to B$ for its major, so $B$ is the input it supplies.

In 1b we know $P$. Indeed this follows if $D$ is any of the three inputs or if $U=D$. Otherwise $A=D$. The three distinct inputs must now be $U,B$ and the remaining old axiom. If $U$ is one of the first two, then $P=A$. If $U=P$, its consequent $B$ is too small to be any input.

Thus in both rows none of the three inputs can be a bad axiom. In 1b we know $P$, and in 6 we know $S$ and no old axiom is a disjunction. Nor can $U$ be bad. Indeed $A$ is known or is an implication, so the only special possibility with $U$ bad is 11. Its unprotected existential output cannot be any of the inputs. Thus $A$ itself must be a bad axiom. In particular $U$ is old, and $B$ is unprotected by reversibility since $A$ is an implication.

In 1b this leaves just $D,B$ as possible inputs, since $U$ has unknown antecedent and $P$ is known. In 6, if $D$ is the disjunction then all three inputs are known. Otherwise $B$ is the disjunction. Now $U$ cannot be either of the first two inputs since its consequent is unprotected. Thus both must be $D$. This gives $P,Q$ and again determines the disjunction, a contradiction.
\end{proof}

\clearpage
\section{The arities of the function symbols}\label{eq:arity}

For the calculus with equality see Section~\ref{eq:system}. We use the postulate numbers in Appendix~\ref{seq:system}.

\subsection{Functions of arity at most one}\label{eq:unary}

For the first part of Theorem~\ref{eq:main} we allow any finite list of axiom and rule schemata built from fixed symbols, term and formula parameters and free substitutions for specified variables. We allow side conditions requiring absence of a free variable or freedom for a substitution. A formula parameter may occur several times with different substitutions. If every function has arity at most one, we can decide the proof problem with $k$ as part of the input.

We first bound the logical symbols and then the lengths of the terms. Count each connective and quantifier once. Let $b$ be the largest number of displayed logical symbols in a schema, counting the premises and conclusion together and counting nothing inside a formula parameter. Suppose $F$ has $m$ logical symbols and a proof with at most $k$ lines. We show that there is such a proof in which the number of logical symbols on each branch of each formula is at most
\[
                              m+bk.
\]
For each displayed logical symbol used in the proof, record the number of logical symbols in the subformula starting there. Let $S$ consist of all the recorded numbers together with $1,\ldots,m$.

Choose a variable $v$ absent from the proof, the instantiations and the schemata. In every formula replace any nonatomic subformula whose number of logical symbols is outside $S$ by $v=v$. Make the test on the original subformulas, starting at the root and stopping at a replacement. Every displayed symbol is retained. The replacements commute with the specified substitutions since substitution preserves the number of logical symbols and leaves $v=v$ fixed. They preserve the side conditions since they introduce no free occurrences of any old variable. Thus we still have a proof, and $F$ is unchanged. On any branch the numbers we retained strictly decrease. This proves the claim.

Choose the postulates and premise lines. Try all formula trees within the depth bound, including the parameters before substitution. Choose the quantifier and substitution variables and the last symbol of each term. Besides the names in $F$ and the schemata, one new name per choice suffices. We can now test the side conditions since only the last symbol of a term can be a variable.

The rest of each term is a word in the unary functions. Give each term parameter and each term place in a formula parameter one word, the same at every copy. Match premises to cited lines and the conclusion to $F$. For example, to get $W(z)$ by substituting $V(y)$ for $x$ in $U(x)$ we need $y=z$ and $UV=W$. Makanin's theorem \cite{Mak} decides the word equations. For the free semigroup version guess which unknowns are empty and erase them. Reject if just one side becomes empty. Discard equations with both sides empty. For distinct letters $a,b$ combine $U=V$ and $P=Q$ into
\[
                        UaPUbP=VaQVbQ.
\]
The first half of each side differs from its second half at exactly the separator. Thus $U$ and $V$ must have the same length, giving both original equations.

With no unary functions there is nothing to solve. With one, words are determined by their lengths. Introducing unknowns for partial sums gives equations $x_i+x_j=x_l$ in nonnegative integers with some values prescribed. Let $B$ bound the prescribed values.

\begin{lemma}\label{eq:sharp}
Given a solution in nonnegative integers of $r$ equations of the form $x_i+x_j=x_l$, we can keep all the values at most $B$ fixed and get a solution with every value at most $B2^r$. This bound is best possible.
\end{lemma}

\begin{proof}
For the lower bound take $x_0=B$ and $x_{i+1}=x_i+x_i$ for $0\le i<r$.

For the upper bound we can take all values zero if $B=0$. We may set unused coordinates above $B$ to zero. For $B>0$, among the solutions agreeing with the given one wherever its value is at most $B$, take one minimizing $M=\max_i x_i$. Suppose $M>B2^r$. For $t=0,1,\ldots,2^r$ put
\[
                   y_i(t)=\left\lfloor\frac{tx_i}{M}\right\rfloor.
\]
Every coordinate we want to keep fixed gives $y_i(t)=0$ for all these $t$. For each equation record the carry
\[
                   y_l(t)-y_i(t)-y_j(t)\in\{0,1\}.
\]
Two of the $2^r+1$ records agree, say at $s<t$. Then the differences $y_i(t)-y_i(s)$ satisfy all the equations. Subtract them from the $x_i$. We still have a solution in nonnegative integers since $y_i(t)\le x_i$. No coordinate increases, and each coordinate equal to $M$ decreases by $t-s$, a contradiction.
\end{proof}

The search can in fact be bounded by a primitive recursive function even with several unary functions. For completeness we give a short proof of the word bound we use, following the recompression argument of Je\.z \cite{Jez}.

\subsection{A bound for word equations}\label{eq:wordlen}

We allow the empty word as a value of an unknown. The size of an equation $U=V$ is $|U|+|V|$, counting each letter and each occurrence of an unknown once. The length of a solution is the length of the common word after substitution.

\begin{lemma}\label{eq:wordbound}
Every solvable word equation of size at most $d$ has a solution of length at most
\[
 H(d)=(N2^N+2)^{2C},\qquad
 N=20d+2,\quad C=(2W+3)^{2W},\quad W=16d+2.
\]
\end{lemma}

\begin{proof}
Take a shortest solution of a solvable equation of size at most $W$ with at most $d$ occurrences of unknowns. If its length exceeds one, we will obtain an equation satisfying the same two bounds with a shorter solution. We can turn \emph{any} solution of the new equation into a solution of the old one with a bounded increase in length.

We compress the common word twice. First replace each maximal block $a^i$ by a letter $(a,i)$. Next color the new letters red or blue and replace each red-blue pair by a single letter recording the ordered pair. These pairs are disjoint. We choose the coloring below.

Here is how to carry out either compression on the equation. Compress the word assigned to each unknown $X$ separately. If the result has length zero or one, substitute it for $X$. Otherwise write it as $aub$ with $a,b$ letters. Replace each occurrence of $X$ by $aXb$ and assign $u$ to $X$, even if $u$ is empty. In the first compression write each old explicit letter $a$ as $(a,1)$. In the second keep the old letters distinct from the letters representing pairs.

Now combine adjacent explicit letters wherever possible. In the first compression combine $(a,i)(a,j)$ into $(a,i+j)$. In the second combine red-blue pairs. This gives exactly the compression of the common word upon substitution. Indeed, any combination across the boundary of an assigned word involves an exposed end. Adding to a block at an end leaves its underlying letter unchanged, and combining a red-blue pair precludes any further combination with it. Thus no further combination can reach the middle of the word. The same argument applies if only the two ends remain.

Shortening the solution might increase the size of the equation. We use the coloring to bound this size. Each compression adds at most two symbols per occurrence of an unknown and never increases the number of such occurrences. Let $s$ be the size after the first compression, so $s\le W+2d$. There are at least $s-2d-2$ adjacencies of explicit letters, since each occurrence of an unknown spoils at most two adjacencies. Each such adjacency consists of distinct letters. An independent uniform coloring makes a quarter of these adjacencies red-blue on average. Choose a coloring attaining at least the average. Each chosen pair is still explicit when we expose the ends and saves one symbol. The final size is at most
\[
 s+2d-\frac{s-2d-2}{4}\le\frac{3W+16d+2}{4}=W.
\]
If there was even one explicit adjacency, at least one pair in the common word was compressed. If there was none and the common word still had length at least two, we choose its first two letters red and blue, respectively. They are distinct after the first compression. Thus in all cases the solution becomes shorter.

To go backwards, suppose we have any solution after one compression. Decode letters by words, extending by concatenation. We need only decode the old explicit letters correctly and respect the combinations made in the equation. Indeed, undoing these combinations then preserves equality. For each old unknown, read the expression substituted for it, such as $aXb$, in the given solution and decode the result. This supplies a solution before compression, and the resulting common word is just the decoding of the given one.

Decoding each pair costs at most a factor of two. For blocks we cannot afford to expand $(a,i)$ to $a^i$, since $i$ can be large. Instead decode it as $a^{x_i}$. Keep $x_i=i$ for $0\le i\le N$, and require $x_{i+j}=x_i+x_j$ whenever we combined blocks of lengths $i,j$ in the equation. There are at most $N$ additions since the size before combining in either compression is at most $W+4d=N$.

The original lengths give a solution. Apply Lemma~\ref{eq:sharp} with $B=N$ and $r\le N$, using just the indices in the additions and $0,\ldots,N$. We get $x_i\le N2^N$. We can take all unused $x_i$ to be zero.

Finally, rename the letters and unknowns occurring in each equation using two disjoint lists of $W+1$ names. Extra letters in a solution may be erased, so this preserves the minimum length. Padding each side to length $W$ with a blank gives at most $C$ equations. Repeat the two compressions, choosing a shortest solution each time. Since the minimum length strictly decreases, no equation recurs. Within $C$ steps we reach length at most one. Each of the at most $2C$ individual compressions costs at most a factor of $N2^N+2$ to undo, giving the claimed bound.
\end{proof}

Using the two separators as above, we can combine any list into a single equation. We can add letters if necessary and erase them from the recovered solution. Starting with the empty equation, adjoining $n$ equations of size at most $K$ in this way gives size at most $D_n$, where $D_0=0$ and $D_{j+1}=2(K+D_j)+4$. In any solution each occurring unknown has length at most that of the common word. Thus $H(D_n)$ bounds the length needed for every unknown simultaneously.

We can also shorten the words in a proof directly, preserving the concatenations used in the postulate instances. Suppose we want to shorten words while preserving $B$ or fewer specified concatenations $uv$. Use an unknown $X_w$ for each word involved, impose $X_{uv}=X_uX_v$ and fix $X_w=w$ for each such word of length at most $B$. The original words give a solution. There are at most $4B$ equations of size at most $B+3$. Keep all unused short words and erase all unused longer words. Thus $B+H(D_{4B})$ with $K=B+3$ suffices, independently of the alphabet. This bound is primitive recursive.

If we wish to keep the images of words on a subalphabet in that subalphabet, erase all other letters from every image. This preserves all specified concatenations and fixes every word of length at most $B$ on the subalphabet.

For a fixed list of schemata the depth bound gives primitive recursive bounds on the numbers of term places and substitutions. Thus both the number and the size of the word equations have primitive recursive bounds in $k$ and $F$. This gives a primitive recursive test.

\subsection{Encoding the six replacements}\label{eq:replacements}

\begin{proof}
We prove Lemma~\ref{eq:six} first for $0,S,+,\cdot$. Use the set $X$ itself and take $t=n+3$ after inserting the three extra tiles in each row. Use the six separate replacements from Appendix~\ref{seq:sec:bound} (p.~\pageref{tiles:five}). This gives 12 unknowns and six pairs $(s_j,t_j)$, namely
\[
             (D,a),\quad(a,c),\quad(b,c),\quad(a,e),\quad(a,b),\quad(a,T).
\]
Here $a=S0+0$, $b=[a,a]$ and $[u,v]=S^4u+S^80\cdot v$. Each of $c,e,D,T$ starts with a list entry of this form with $u=a$ or $b$.

We now encode the system with a single function symbol of arity at least two. Choose a constant $d$ if there is one. Otherwise take $d$ as a thirteenth unknown. Write $f(u,v)$ for an application of the given symbol, filling any further places with $d$. Put
\[
                    d_0=d,\quad d_1=f(d,d),\quad d_2=f(d,d_1).
\]
Keep the unknowns and encode $0$ by $d$. If $U,V$ are the encodings of $u,v$, respectively, use
\[
\begin{array}{c|c}
 Su&f(f(d_0,d),U)\\
 u+v&f(f(d_1,U),V)\\
 u\cdot v&f(f(d_2,U),V).
\end{array}
\]
Encoding a solution gives one for the new system. If there is no constant we can assign a fresh variable to $d$, since terms in a solution may contain variables. This also works for the last five replacements alone, preserving $R_1=s_1$ since the first row has $R_1=T_0$ and $s_1=D$ and we chose $T_0=D$.

Conversely, fix the term assigned to $d$ and read the table backwards. Use only the first two places of the outer and inner $f$, testing for the exact terms $d_j$. In the successor case ignore the second argument of the inner $f$. Read anything fitting no row as $0$. This includes $d$ by size. Thus each encoded term of the system reads as the original term with its unknowns replaced by their decoded values.

Why does this preserve the replacements? Take either argument of a replacement. It has the form $Su+v$. The first argument of its encoding is $f(d_1,U)$ with $U$ encoding $Su$. Since $U$ is larger than $d$, this first argument is larger than $d_2=f(d,d_1)$, and so is the whole term. Thus neither encoded argument can be one of the $d_j$ or the inner $f(d_j,u)$ in the table. Hence a replacement strictly below the root cannot change which row applies, including the possibility that no row applies. At the root we get the required replacement directly. Induction on the term now gives the replacement after decoding, omitting any changes in ignored positions.
\end{proof}

\subsection{Adding a function symbol}\label{eq:projectproof}

Suppose we keep all the axioms and add a function symbol. Can we decrease $\kk$ without shortening a single proof in the old language?

\begin{theorem}\label{projection}
Let $T$ be any set of nonlogical axioms in a finite language with equality. Adjoin a binary function symbol $f$, keeping the axioms of $T$. We may also add any of the axioms $f(s,t)=s$ for terms $s,t$ of the enlarged language. For both sequences and trees the following hold.
\begin{enumerate}
\item For every formula in the old language the possible proof lengths are unchanged.
\item If $T$ has a model, then $L_k$ in the enlarged language is undecidable for every $k\ge47$, or every $k\ge45$ if there is a constant. For a fixed language and $k$ the same reduction works for every such $T$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of the first part]
Any old proof is still a proof. Conversely replace each $f(s,t)$ by $s$ from the inside out on every line. Each new equation becomes an axiom of reflexivity. The replacement commutes with substitution and can only remove free occurrences of variables, so it preserves the logical postulates and the side conditions on the rules. We get a proof of the same length and the last line is unchanged if it is in the old language.
\end{proof}

\noindent\emph{The second part.} Fix $k\ge47$, or $k\ge45$ if there is a constant. For each computably enumerable set $X$ there is a computable sequence of logically valid sentences $F_n$, independent of $T$, such that $F_n\in L_k$ if and only if $n\in X$. The same reduction still works if we take $\forall x\forall y\,(f(x,y)=x)$ as an axiom and allow all free term substitutions in the old axioms, using the enlarged language, and all universal closures of these instances. The proof of the first part would now give $\forall x\forall y\,(x=x)$, which need not be an axiom.

\begin{proof}
Expand a model of $T$ by interpreting $f$ as first projection. The old axioms could contain all six shapes in Theorem~\ref{uniformtheories}. We will require each marked formula to contain a particular sentence involving $f$ which cannot be introduced by a free substitution. Take
\[
                   D=\forall x\,(f(x,x)=f(x,x)).
\]
If a formula becomes $D$ by a free substitution which changes it, the term substituted must occur in the scope of $\forall x$. Every term there contains $x$, so the substitution was not free. Since $D$ is closed, no substitution changes $D$ either. Thus a free substitution preserves the positions at which $D$ occurs.

In the proof of Lemma~\ref{eq:count} take
\[
            M_j(u)=\neg\big(\neg^{j-1}(u=u)\land D\big),\qquad 1\le j\le6.
\]
Choose a mark as before, but now declare a formula of that shape false only if it contains $D$. Every marked subformula of $F$ contains $D$. Making it false under every assignment makes $F$ false since the only signs above it are conjunctions and existential quantifiers. It also makes $\forall w\,F$ false. The old axioms and the added equations omit $D$, as does the universal closure of $f(x,y)=x$. Thus they remain true in the expanded model.

The observation about substitution gives the same substitution law for this evaluation. Thus the additional instances of the old axioms are true as well. Universal closure preserves truth under all assignments since none of the marks starts with a universal quantifier. The inspection of the logical axioms used only that the six shapes of the $M_j$ are distinct and start with negation. The count is therefore unchanged. To read off a replacement we can again use the first copy of the term in $u=u$. Conversely a context giving the required replacement leaves $D$ fixed. Again the truth value of $M_j(u)$ is independent of $u$. The construction of the sentences uses only the language, $k$ and $X$.
\end{proof}

For the undecidability assertion we can use any fixed sentence $D$ containing no constants and occurring in none of the nonlogical axioms. Indeed every term in $D$ then contains a variable bound in $D$, so a free substitution cannot introduce it. Thus the same upper bounds hold on adding a new function of any arity at least two with any finite list of axioms for which the enlarged theory has a model. Use the same sentence with the appropriate number of arguments and put enough negations in front of it to avoid the new axioms.

For the two presentations $\Pp$ and $\Pp'$ of Theorem~\ref{projection}, if $T$ has a model, then
\[
             \kk(\Pp')\le\min\{\kk(\Pp),47\}.
\]
Indeed a decision procedure in the new language works on the old sentences. We can take just the one open axiom $f(x,y)=x$, in which case every model has a unique expansion.

\subsection{Proofs with at most four lines}\label{eq:small}

We now allow functions of arbitrary arity and restrict the number of lines. Even with three lines we might obtain $\exists x\,A(x)$ from an equality axiom $A(u)$ by postulate 11 and a detachment. We must choose both $u$ and the positions at which equals are substituted in $A(u)$. There is no given bound on the size of $u$.

One replacement $L\xrightarrow{s,t}R$ gives two occurrences of one unary context, in $G(s)=L$ and $G(t)=R$. Levy and Veanes \cite[Corollary~11]{LV} proved undecidability with one unary context, allowing more occurrences. Ganzinger, Jacquemard and Veanes \cite[Theorem~2]{GJV} proved undecidability with one context occurring twice, allowing several arguments. Neither result settles the case of two occurrences with one argument. In the applications below we have just one unknown term besides the context.

\begin{lemma}\label{eq:one}
Let $s,t$ and the $L_i,R_i$ be terms with one unknown $U$. We can decide whether there is a choice of $U$ such that
\[
                         L_i\xrightarrow{s,t}R_i
\]
for every $i$. We may forbid finitely many variables in $U$.
\end{lemma}

\begin{proof}
If $s$ contains $U$, no occurrence of $s$ can start strictly inside a copy of $U$. Try all choices of disjoint replacement sites in the displayed left sides. Equate the terms at the chosen sites with $s$, replace them by $t$ and equate the results with the right sides. These are ordinary term equations. If $t$ contains $U$, reverse the replacements.

Suppose that $s,t$ are fixed, with $|s|\le |t|$ after reversing the replacements if necessary. Here size counts all nodes. At any pair of roots try replacing the whole term, or keeping the root symbol and comparing the children. Stop when either term is $U$. A comparison of $U$ with a fixed term gives only finitely many choices, since in either direction we can list all possible replacement sites in the fixed term. We can drop a comparison of $U$ with itself. Any ordinary equation in $U$ either gives at most one choice or is an identity. Since replacements cannot decrease size, a proper context containing $U$ cannot give $U$. Thus the only problem left is
\[
                        U\xrightarrow{s,t} C_i(U)
\]
for a nonempty list of proper contexts, each with at least one hole. This requires $|s|<|t|$.

We show that if there is a solution then there is one of size at most
\[
                         |t|(|t|+1)^n,
\]
where $n=\max_i|C_i|$, counting a hole as one node.

Given a term $A$, work up its tree from the leaves. At each node, after reducing its children, replace the term there by $s$ if it is $t$. Mark the node in the original tree whenever we make such a replacement. Write $A_0$ for the reduced term and $h(A)$ for the largest number of marks on a path from the root to a leaf. For $j\ge0$ form $A_j$ from the original tree by replacing the subtree at each $(j+1)$st mark from the root by $s$. For $j=0$ this gives $A_0$ as above.

If $A\xrightarrow{s,t}B$ then
\[
      A_0=B_0,\qquad h(B)\le h(A)+1,\qquad
      A_j\xrightarrow{s,t} B_{j+1}\quad(j\ge0).
\]
Indeed, at each replaced occurrence the subtree $s$ has no mark and the new subtree $t$ has just one, at the root. Both reduce to $s$. Hence all marks outside the replaced occurrences are unchanged. To get $B_{j+1}$ from $A_j$, replace by $t$ each $s$ at a $(j+1)$st mark in $A$, and make the original replacements which have at most $j$ marked ancestors. These replacements are disjoint.

Fix a solution $U$. In each $C_i(U)$ every copy of $U$ has a marked ancestor. Otherwise the reduced term $U_0=(C_i(U))_0$ would contain itself properly. There is only one such ancestor, since two would give a path with at least $h(U)+2$ marks. Just before the reduction at this ancestor, $U_0$ is a proper subterm of $t$, so $|U_0|<|t|$.

Thus cutting at the $(n+2)$nd mark in $C_i(U)$ cuts at the $(n+1)$st mark in each copy of $U$. No cut occurs outside the copies since the context has size at most $n$. Consequently
\[
                     (C_i(U))_{n+1}=C_i(U_n).
\]
Taking $j=n$ above gives $U_n\xrightarrow{s,t}C_i(U_n)$ for every $i$. Taking $A=B=U$ gives $U_j\xrightarrow{s,t}U_{j+1}$, so $|U_n|\le |U_0|(|t|+1)^n$. Since the contexts are proper, at least one replacement was made, so $s$ occurs in $U$. Cutting introduces no forbidden variable.

There are only finitely many variable names to try in a solution of bounded size. We can replace all variables absent from the given terms and the list of exclusions by one new variable throughout. This preserves every required replacement.
\end{proof}

\begin{lemma}\label{eq:four}
With no additional axioms in Theorem~\ref{eq:main} we can decide whether a given formula has a proof with at most $k$ lines for each $k\le4$.
\end{lemma}

\begin{proof}
Call an axiom followed by unary inferences simple. We will need to test simplicity for a formula with one unknown term $U$ which must avoid all variables bound above any of its occurrences. We may impose additional exclusions, and we specify a bound on the number of unary inferences. Undo these inferences, retaining the exclusions and checking the side conditions. It remains to test for an axiom.

For the propositional axioms we compare subformulas. For 10 and 11 we know the body on the quantified side. No occurrence of $U$ in it can contain the quantified variable. Replace the free occurrences of this variable by a new term unknown and compare with the other side, imposing the exclusions for free substitution. These tests and the test for reflexivity use ordinary term unification with exclusions. A forbidden letter in a most general solution would persist in every instance. Otherwise all remaining unknowns can be set to a new variable.

For substitution of equals, compare the two formulas on either side of the replacement, matching all connectives, quantifiers, bound variable names and predicate letters. For each pair of corresponding arguments of matching atoms we need a replacement with the same $s,t$. We cannot use a replacement at a position where a variable in $s$ or $t$ would be captured. Try all subsets of the argument positions at which to allow replacements. At the others require ordinary equality. At the chosen positions impose the exclusions on $s,t$ and use Lemma~\ref{eq:one} simultaneously. This suffices since one new variable can mark all the selected sites.

Now take a shortest proof. We may undo final unary inferences and test simple proofs directly. With just one detachment both premises are simple. The major can use only 9 after its axiom, since 12 would require an existential minor and no simple formula is existential. Thus the minor is the antecedent of the major's axiom. It is too small to come from that same axiom by unary inferences. Undo the applications of 9 to the major premise by removing the corresponding universal quantifiers from the target. The possible axioms for the major are 1a, 1b, 3, 5, 6, 7 and 11, since the minor cannot be a conjunction, a universal formula or a double negation. The consequent determines the possible minors in each case, except that in 11 we have one unknown term subject to the exclusions above. Check also that none of the variables used in 9 is free in the minor.

In a tree two detachments require three axiom occurrences, so we are done for trees. In a sequence two detachments leave room only for two axioms $A,A\to B$. In the listed cases $B$ has more logical symbols than $A$. Thus a new result $F$ on the second detachment requires $B=A\to F$. The possibilities for the axiom $A\to(A\to F)$ are 1a with $F=A$, 3 with $F=A\land A$, and 6 with $A=D\to G$ and $F=(D\lor D)\to G$. Each gives a finite test. Three detachments would require five lines.
\end{proof}

\subsection{Adding finitely many axioms}\label{eq:few}

Can adding one axiom make $L_4$ undecidable? We show that the answer is no. We use only the form of the rules. In particular the axiom we add need not be a theorem.

\begin{lemma}\label{sets:oneunknown}
Suppose the rules are modus ponens and the two quantifier rules 9 and 12, or modus ponens and generalization. Suppose we can recognize the axioms and permuting variable names outside a fixed finite set preserves the axioms. Given a finite list of formulas, $k$ and $F$, we can decide whether $F$ has a proof with at most $k$ lines using the listed formulas as axioms and at most one other axiom $A$, which can be used any number of times.
\end{lemma}

\begin{proof}
Discard unused lines. Give each axiom its own name. Pass the name on at a unary inference and pass on the name of the implication at a detachment. Count one symbol for each term node, predicate, connective and quantifier, counting $\forall x$ or $\exists x$ as one symbol. Every line named for a listed formula has size at most $b$, the maximum size of a listed formula plus $k$. Take the maximum over an empty list to be zero.

Write $A_0=A$ and
\[
                          A_i=U_i\to A_{i+1}
\]
as long as possible. Give $A$ index zero. Keep the index at a unary inference and increase it by one at a detachment from an implication named for $A$. A line of index $i$ is $A_i$ with a universal prefix, possibly empty, or, if $A_i$ is an implication, $A_i$ with an existential prefix on the antecedent and a universal prefix on the consequent. Indeed these are the only changes the unary rules can make. Detaching from the latter implication leaves $A_{i+1}$ with a universal prefix.

We need to bound the size of each discarded antecedent $U_i$. Consider the first time the index increases from $i$ to $i+1$. Every earlier line named for $A$ has index at most $i$ and is an implication or a universal formula of size at least $|A_i|$. The minor premise is either $U_i$, which is too small, or an existential formula. Thus it is named for a listed formula. In particular $|U_i|\le b$.

If we use $A$, the last line named for it is either $F$ or a minor premise used against an implication named for a listed formula. Hence its size is at most $\max(|F|,b)$. Putting back at most $k$ antecedents gives
\[
                      |A|\le\max(|F|,b)+k(b+1).
\]
Every other line has size at most $\max(|A|,b)+k$. Every nonlogical symbol of $A$ occurs in $F$ or in a listed formula, since each discarded antecedent came from a line named for a listed formula. We can now search all proofs up to renaming variables outside $F$, the list and the fixed finite set.
\end{proof}

\begin{corollary}\label{eq:transfer}
Under the same assumptions on the rules and axioms, if $L_k$ is decidable for some $k\le4$, then it remains decidable after adding any finite list of axioms.
\end{corollary}

\begin{proof}
Discard unused lines. If a proof uses $a$ axiom lines, $m$ detachments and $g$ unary inferences, it has $a+m+g$ vertices and $2m+g$ edges. Since every vertex except the last has an outgoing edge, $a\le m+1$. Thus a proof of at most four lines uses at most two axioms. If one is new, Lemma~\ref{sets:oneunknown} applies with the new axioms as the list. Take the union with the old set of conclusions.
\end{proof}

Together with Lemma~\ref{eq:four} this gives the lower bound in Theorem~\ref{eq:main}.

Suppose $L_k$ is undecidable after we add a finite list $E$ of axioms. How many do we have to keep? The more old axioms we can handle in a separate test, the fewer new ones we need.

\begin{theorem}\label{eq:sublist}
Suppose the inference rules have one or two premises. Fix $k,q$, a finite list $E$ of additional axioms and either convention. Suppose we have a decision procedure on sentences which accepts only members of $L_k$ for the enlarged system and accepts every sentence having a proof of at most $k$ lines with at most $q$ axiom lines outside $E$.

If $L_k$ is undecidable for the enlarged system, there is an $S\subseteq E$ with
\[
                          2|S|+2q+1\le k
\]
such that $L_k$ is undecidable after adding any $D$ with $S\subseteq D\subseteq E$. For sequences we can require also that in case of equality the tree problem at $k$ is undecidable throughout this interval.
\end{theorem}

\begin{proof}
Otherwise for each such $S$ choose a $D_S$ between $S$ and $E$ giving decidability at $k$. For sequences allow a tree test instead in case of equality. Use the given test and the finitely many chosen tests. Every affirmative answer gives a proof with $E$, since a tree gives a sequence.

Conversely take a sentence in $L_k$ missed by the given test and fix a proof with $E$ of at most $k$ lines. Discard unused lines and choose one index in $E$ for each distinct listed axiom used, giving $S$. With $a$ axiom lines, $m$ binary inferences and $g$ unary inferences, we have $a\ge |S|+q+1$. Counting premise uses gives $a+m+g-1\le2m+g$, so
\[
                      k\ge a+m+g\ge2a-1\ge2|S|+2q+1.
\]
The proof works with $D_S$. In case of equality every line except the last is used exactly once, so even if we chose a tree test it succeeds. Thus we could decide $L_k$ for the enlarged system.
\end{proof}

For sequences we can count distinct axiom formulas outside $E$ since we can always delete repetitions. In trees we count leaves with multiplicity.

Under the hypotheses of Lemma~\ref{sets:oneunknown} we have such a test with $q=1$. Thus $2|S|+3\le k$, and for $k=5$ or 6 we need keep at most one new axiom. For every $k\ge5$ we may need all $\lfloor(k-3)/2\rfloor$ new axioms. In Theorem~\ref{sets:intervals} take a list of this size and require undecidability at $k$ for both conventions just for the full list. We did not need decidability at $k$ before the addition.

For Kleene's postulates we can take $q=2$ by Lemmas~\ref{kleene:tree-two} and~\ref{kleene:two-old}. For trees try each length up to $k$ and each list of at most $k$ new leaves from $E$, allowing repetitions. Thus $2|S|+5\le k$. In particular suppose that after adding a nonempty list we have $\kk^{\rm seq}=9$ and $\kk^{\rm tree}>9$. Then one entry suffices to give $\kk^{\rm seq}=9$, even if we keep any of the others. Indeed if $|S|=2$ then $2|S|+5=9$, so the tree problem at 9 would be undecidable even for the full list. Theorem~\ref{short} rules out $S=\varnothing$, so $|S|=1$. By Theorem~\ref{kleene:eightsingle} the sequence threshold cannot be smaller than 9.

\subsection{Axiom schemata}\label{eq:extra}

With infinitely many extra axioms the finite search in Lemma~\ref{sets:oneunknown} need not work. In Section~\ref{eq:system} postulate 11 can hide a term. When does recognizing axioms with one term unspecified suffice?

\begin{corollary}\label{eq:indlower}
Let $\mathcal A$ be a decidable set of axioms preserved by permutations fixing a finite set of variable names pointwise. Suppose each axiom in $\mathcal A$ is atomic, begins with $\forall$ or has the form $B\to C$, where $B$ is a conjunction, a disjunction, a negation or an existential formula. Suppose we can decide whether a formula with one unknown term $U$ has an instance in $\mathcal A$. Here $U$ must avoid all variables bound above any of its occurrences and we may exclude finitely many more variables. Then adding $\mathcal A$ and any finite list of individual axioms gives $\kk\ge5$ for both sequences and trees.
\end{corollary}

\begin{proof}
By Corollary~\ref{eq:transfer} it suffices to add $\mathcal A$. The hypothesis on $U$ gives the extra test of simplicity in Lemma~\ref{eq:four}. No new implication has a simple antecedent. Thus there is just one new case for the first detachment. We can detach $\forall x\,A(x)$ from an instance of 10 to get $B=A(t)$.

Undo any final unary inferences. For each possible number of applications of 9 to the major premise, remove that many initial universal quantifiers from the result of the detachment to recover $B$. For $x$ try the names in $B$, the fixed names, the names used in these applications of 9 and one new name. These suffice by renaming. To get $A(x)$ replace any number of identical subterms $t$ of $B$ by $x$. If we replace none, try $t=x$. Check that $\forall x\,A(x)$ is an axiom and $A(t)=B$, including the conditions for free substitution and for 9.

Can we detach again within four lines? Of the two axioms, $\forall x\,A(x)$ is universal and $\forall x\,A(x)\to B$ can only give $B$ again. Since $B$ has fewer logical symbols than either axiom, it cannot have either as antecedent.
\end{proof}

We used permutations only for Corollary~\ref{eq:transfer} and universal axioms. Thus we may omit this hypothesis if $\mathcal A$ has no universal axioms and we add no others, as in Corollary~\ref{craigbound}.

For instances of finitely many atomic formulas with term parameters the test is ordinary term unification with exclusions. Another example is the induction schema
\[
                 (A(0)\land\forall x\,(A(x)\to A(Sx)))\to\forall x\, A(x).
\]
Check the displayed connectives and quantifiers and read $A$ and $x$ from the consequent. If $U$ occurs in $A$, it cannot contain $x$. Thus we can form $A(0)$ and $A(Sx)$ leaving $U$ unchanged. Comparing the proposed antecedent with the required one gives ordinary term equations in $U$ with the prescribed exclusions.

What if we can change all the nonlogical axioms?

\begin{corollary}\label{craigbound}
Every satisfiable computably axiomatizable theory in a finite language with equality and a function symbol of arity at least two has an axiomatization in the same language with a primitive recursive set of axioms and $5\le\kk\le47$ for both sequences and trees. With a constant we have $5\le\kk\le45$.
\end{corollary}

\begin{proof}
Use Craig's trick \cite{Craig}. In each axiom $A$ replace $B\to C$ by $\neg B\lor C$ from the inside out to get $A'$. At stage $s$ take
\[
                \exists x\,(x=x)\to\neg^{2s}(A'\land A')
\]
for each $A$ listed by then for which the code of $A$ and the size of $A'\land A'$ are both at most $s$. This gives the same models. The only implication has an existential antecedent, so Theorem~\ref{uniformtheories} gives the upper bound.

Why include the antecedent? It keeps the new axiom from being the major premise of the first detachment. The $2s$ negations before the conjunction tell us how far to run the enumeration. This gives a primitive recursive test. Even with one term unspecified we can read off $s$, list the possibilities for $A$ and compare terms. Thus Corollary~\ref{eq:indlower} applies.
\end{proof}

\section{Bounds for other theories}\label{eq:examples}\thispagestyle{sharedappendixpage}

We use the calculus of Section~\ref{eq:system} and the numbering in Appendix~\ref{seq:system}. For a finite list of individual axioms we can apply Theorem~\ref{eq:main} directly. For axiom schemata we use two tests. Corollary~\ref{eq:indlower} gives a lower bound by recognizing an instance with one term unspecified. For the upper bound we check that the extra axioms remain true in each modified evaluation of Lemma~\ref{eq:count}. A formula parameter in separation, for example, can contain all six shapes in \eqref{sixshapes}.

\begin{lemma}\label{eq:schemas}
Fix the language, $k$ and $h_1,\ldots,h_6$ as in Theorem~\ref{uniformtheories}. Suppose the additional axioms have a model. Treat an individual axiom as a schema with no parameters. A formula parameter may occur several times with different free term substitutions. For each mark in Lemma~\ref{eq:count} with $m=6$ and $q=\lfloor(k-21)/2\rfloor$, suppose the following hold.
\begin{enumerate}
\item In any instance of an additional schema, no positive sign displayed in the schema can start a subformula of the marked shape.
\item If in each formula parameter we replace every subformula of the marked shape by $\neg\forall v\,(v=v)$, the resulting instance is true in the model under every assignment.
\end{enumerate}
Then the same sentences as in Theorem~\ref{uniformtheories} give the same equivalence.
\end{lemma}

\begin{proof}
Replacing marked subformulas commutes with free substitution since substitution preserves shape and the replacing formula is closed. It can only remove free variables. Thus ordinary evaluation of the new instance gives the value obtained by using the modified evaluation inside the parameters and ordinary operations at the displayed signs. We still have to set the displayed signs of the marked shape to false. They are negative, so the formula stays true.
\end{proof}

The second condition is automatic if the changed parameters are allowed in the schema, for instance when we require only absence of free variables or freedom for substitution. We can use this test for any number of schemata if the same six integers work for all of them.

For induction use the natural numbers as the structure. In either of
\[
\begin{gathered}
 (A(0)\land\forall x\,(A(x)\to A(Sx)))\to A(x),\\
 (A(0)\land\forall x\,(A(x)\to A(Sx)))\to \forall x\,A(x)
\end{gathered}
\]
no positive displayed sign has a marked shape. The conjunction is negative and the outer antecedent has a universal right conjunct. Induction applies to the set defined by the changed parameter even if the changed formula is outside a specified class. Thus any restriction of induction to a class of formulas gives the same upper bound. We can also allow universal closures.

The table uses the calculus of Section~\ref{eq:system} for both sequences and trees. We take finite lists of individual axioms, adding induction for Peano and Presburger arithmetic and separation and replacement for ZF and ZFC. The first four rows follow from Theorem~\ref{eq:main}. For induction we use unrestricted formulas and consequent $\forall x\,A(x)$, so Corollary~\ref{eq:indlower} applies.

\[
\begin{array}{llc}
\hline
\text{Theory}&\text{Symbols or conventions}&\kk\\
\hline
\text{Semigroups}&\text{binary product}&[5,47]\\
\text{Monoids, groups}&\text{binary product and identity}&[5,45]\\
\text{Rings with identity, fields}&0,1,+,-,\cdot &[5,45]\\
\text{Robinson arithmetic}&0,S,+,\cdot &[5,45]\\
\text{Peano arithmetic}&0,S,+,\cdot &[5,45]\\
\text{Peano arithmetic}&0,S,\text{ graphs of addition and product}&\infty\\
\text{Presburger arithmetic}&0,S,+ &[5,45]\\
\text{Presburger arithmetic}&0,S,\text{ graph of addition}&\infty\\
\text{Dense linear orders}&< &\infty\\
\text{ZF and ZFC}&\in &\infty\\
\text{ZF and ZFC, if satisfiable}&\in,\cup &[5,47]\\
\hline
\end{array}
\]
We allow free variables in the individual axioms of algebra and arithmetic. For groups we include $\exists y\,(xy=1\land yx=1)$. For rings we use $-$ for additive inverse and can include or omit $0\ne1$. For dense linear orders we can require that there be no endpoints.

In arithmetic take $Sx\ne0$, $Sx=Sy\to x=y$ and the recursion equations for the indicated operations. Robinson arithmetic adds $x\ne0\to\exists y\,(x=Sy)$. In Peano and Presburger arithmetic use induction instead, allowing free parameters and allowing the induction variable to be absent.

In the graph presentations require each graph to be total and single valued. For the graphs $R$ of addition and $P$ of multiplication the recursion axioms become
\[
\begin{aligned}
 &R(x,0,x),&&R(x,y,z)\to R(x,Sy,Sz),\\
 &P(x,0,0),&&(P(x,y,z)\land R(z,x,w))\to P(x,Sy,w).
\end{aligned}
\]

\phantomsection\label{eq:presburger}For Presburger arithmetic we can keep the graph $R$ of addition and every old axiom. Introduce $+$ by the single axiom $\forall x\,\forall y\,R(x,y,x+y)$. Existence and uniqueness for $R$ give a unique expansion of each old model. We can even keep induction restricted to formulas of the old language. In the test for induction in Corollary~\ref{eq:indlower}, reject any displayed $+$ and let $U$ range over terms of the old language. The defining axiom contains none of the six shapes, and Lemma~\ref{eq:schemas} applies in the standard model. Thus $\kk$ changes from $\infty$ to a value between 5 and 45. At 45 lines the problem is undecidable even on logically valid sentences.

For intuitionistic predicate logic and Heyting arithmetic replace postulate 8 by $\neg A\to(A\to B)$. Only the inner implication can have the shape of $E_j$, and then the tail has the shape of $M_j$. In pure logic no simple formula starts with a negation, so this postulate cannot be the major premise of a first detachment. The same holds after adding induction. We can compare the two copies of $A$ by ordinary term equations. Corollary~\ref{eq:transfer} allows the remaining individual axioms. Thus intuitionistic predicate logic with equality has the same bounds on $\kk$ as in Theorem~\ref{eq:main}. For Heyting arithmetic in $0,S,+,\cdot$ we have $5\le\kk\le45$ for both sequences and trees.

For any satisfiable finite list of axioms with no functions of arity above one, adjoining a binary function changes $\kk$ from $\infty$ to a value in $[5,47]$, or $[5,45]$ with a constant (Theorem~\ref{eq:main}). We may leave the function unrestricted or define it to be the first projection, in which case each old model has a unique expansion.

What if we count only inferences in Lemma~\ref{eq:schemas}? Take $j\ge22$ with a constant or $j\ge23$ without one. Put $k=2j+1$, so $q=j-10$. A proof with at most $j$ inferences has at most $k$ lines after we discard unused lines. Conversely a solution gives $q+10=j$ detachments by Lemma~\ref{eq:count}, two for each of the five conjunctions and one for each existential quantifier.

\smallskip
\noindent\phantomsection\label{eq:twobounds}\emph{Two bounds on a proof.} Santos and Kahle \cite[Theorem~6.2]{SV} state that for a finitely axiomatized theory of arithmetic it is decidable whether a formula has a proof in at most $k$ steps. Theorem~\ref{eq:main} and the preceding count show that this conclusion cannot hold independently of the logical postulates. Take Robinson arithmetic with the seven axioms above, or their universal closures. With the postulates of Section~\ref{eq:system} we have undecidability at 45 lines and at 22 inferences, for both sequences and trees.

The search in \cite[p.~348]{SV} requires \emph{one proof satisfying both bounds}, at most $k$ steps and at most $f(k,\#F)$ symbols, where $\#F$ is the code of $F$. Their Theorem~6.1 gives a proof within the symbol bound if $F$ has a proof in at most $k$ steps. This proof could use more than $k$ steps.

For Robinson arithmetic let $X$ be a computably enumerable undecidable set. With $k=45$ the next proof gives us a sentence $F_n$ and a 46-line proof of it for each $n$. We can compute the number of symbols in this proof from $n$. A proof in at most 45 lines exists just when $n\in X$. A computable symbol bound for such a proof whenever $n\in X$ would decide $X$ by finite search. Keep the variable names in $F_n$ and the seven axioms and allow one fresh name per symbol.

\subsection*{Supplying a proof one line longer}
\pdfbookmark[2]{Supplying a proof one line longer}{examples-saving}
\label{eq:supplied}

We finish the proof of Theorem~\ref{eq:main}. Suppose a function has arity at least two and the nonlogical axioms form a finite list having a model. Can we decide whether $k$ lines suffice if we are given a proof in $k+1$ lines using only the logical axioms?

For both sequences and trees the answer is no for every $k\ge45$ if there is a constant and every $k\ge47$ otherwise. For Peano and Presburger arithmetic with $+$ a function symbol we can also take $k\ge45$. Fix $j\ge22$ with a constant or $j\ge23$ without one. Given a proof with $j+1$ inferences we cannot decide whether $j$ suffice.

\begin{proof}
\leavevmode\phantomsection\label{eq:suppliedproof}Use Lemma~\ref{eq:six} with $X$ computably enumerable and undecidable. We can solve the last five replacements with $R_1=s_1$. We will use $R_1=s_1$ to prove the first implication in two lines. A solution to all six replacements will give it in one line.

Put $q=\lfloor(k-21)/2\rfloor$. Take a variable $x$ absent from the system and from the finite list of axioms. Change just $E_1$ in Lemma~\ref{eq:count} to
\[
   \big(\forall x\,(L_1=t_1)\land s_1=t_1\big)\to\forall x\,(R_1=t_1).
\]
For $2\le j\le6$ take the numbers $h_j$ of negations distinct and greater than both 1 and the number of logical symbols in each listed axiom. For the empty list we may take 2 through 6. Keep $x$ out of the terms chosen for the unknowns. If the first replacement holds we have an equality axiom, using the selected positions in $L_1$. If $R_1=s_1$, use 4b and then 9.

We can supply a proof of $F$ in $2q+22$ lines and save a line if $n\in X$. This handles odd $k$. For even $k$ take $\forall w\,F$, adding 9 at the last major premise as in Lemma~\ref{eq:count}. We can find the longer proof by enumerating proofs of the prescribed length in pure logic.

For the converse keep all the marks of Lemma~\ref{eq:count} except the one for $E_1$. For its new evaluation set
\[
                 (\forall x\,A\land B)\to C
\]
false whenever $B$ is an atom and $C$ is an atom or a universal quantifier applied to an atom. Here $A$ is arbitrary and the name $x$ is fixed. Free substitution preserves this test since it leaves bound variable names unchanged. Detachment and 12 still preserve validity. If 9 produces one of these implications, its premise was already set false. The extra axioms keep their ordinary values.

As before some logical axiom must display such an implication at a positive sign. Its tail is an atom or a universal over an atom. Neither tail occurs among those needed for the other marks. Thus we still need $q+11$ axioms and $q+10$ detachments. For $\forall w\,F$ we also need 9 since $F$ starts with an existential quantifier and none of the required tails starts with $\forall\exists$. In particular there is no 9 left for $E_1$.

The rest of the count is unchanged. All the detachments are needed for the conjunctions and existential quantifiers. Thus after inserting the witnesses, $E_1$ must itself be an axiom. In 4a we have $L_1=R_1$. In substitution of equals, reading the left side of the equality under $\forall x$ gives $L_1\xrightarrow{s_1,t_1}R_1$. These are the only possibilities. Hence all six replacements hold and $n\in X$.

For a bound of $j$ inferences take $q=j-10$ and use $F$. A proof with at most $j$ inferences needs at most $2j+1=2q+21$ lines after unused lines are discarded. A solution attains the bound with $j$ detachments. The proof we supply uses one more inference.

Finally both forms of induction at the start of this appendix remain valid in the new evaluation. The right conjunct of the antecedent of induction is a universal formula. The implication in the induction step can only become harder to satisfy. Thus induction on the natural numbers applies to the set defined by the parameter in this evaluation.
\end{proof}

\subsection*{Set theory}
\pdfbookmark[2]{Set theory}{examples-set-5888}

In the usual language of set theory every term is a variable. The only infinite lists of nonlogical axioms we need to consider are separation and replacement.

\begin{corollary}\label{eq:zf}
For ZF and ZFC in the language with equality and membership, $\kk=\infty$ for both sequences and trees. In fact there is a decision procedure with $k$ as part of the input.
\end{corollary}

\begin{proof}
Use free parameters in both schemata. For separation take
\[
       \forall a\,\exists b\,\forall x\,(x\in b\leftrightarrow (x\in a\land A(x))).
\]
For replacement take
\[
\begin{split}
 \forall a\,\big(&\forall x\,(x\in a\to\exists y\,(A(x,y)\land
                 \forall z\,(A(x,z)\to z=y)))\\
 &\to\exists b\,\forall y\,(y\in b\leftrightarrow
                \exists x\,(x\in a\land A(x,y)))\big).
\end{split}
\]
In each schema take the displayed variables distinct. Neither $a$ nor $b$ may occur free in $A$. In replacement $z$ must be free for $y$ in $A(x,y)$ and must not occur free in $A$. Obtain $A(x,z)$ by substituting $z$ for $y$. We allow the displayed arguments of a formula parameter to be absent. Write $U\leftrightarrow V$ for $(U\to V)\land(V\to U)$.

These are schemata of the kind allowed in Section~\ref{eq:unary}. For example, the occurrences of $A(x,y)$ and $A(x,z)$ in replacement undergo exactly the same changes in the proof of the bound $m+bk$. The individual axioms are extensionality, pairing, union, empty set, power set, infinity and foundation. For choice in ZFC we require a set meeting each member of a disjoint family of nonempty sets in exactly one element. Thus the decision procedure in that appendix applies.
\end{proof}

If $x\cup y$ is an abbreviation, expand it before counting lines and Corollary~\ref{eq:zf} still applies. What happens if we can use $x\cup y$ as a term in a proof?

\begin{corollary}\label{eq:union}
Suppose ZF has a model. Add a binary function symbol $\cup$ to ZF with the defining axiom
\[
   \forall x\,\forall y\,\forall z\,(z\in x\cup y\leftrightarrow (z\in x\lor z\in y)).
\]
Then $5\le \kk\le47$ for both sequences and trees, even if we allow $\cup$ in separation and replacement. The same holds for ZFC if it has a model.
\end{corollary}

\begin{proof}
By pairing, union and extensionality every model of the original theory has a unique expansion. We can eliminate $\cup$ from formulas by quantifying over the uniquely determined unions. Thus separation and replacement hold for formulas in the expanded language.

Apply Lemma~\ref{eq:schemas}, taking the $h_j$ larger than the number of logical symbols in any of the individual axioms. It suffices to check separation and replacement in each modified evaluation. None of the displayed signs in either schema starts a marked subformula. Indeed no displayed implication has the shape of an $E_j$, no displayed conjunction joins such implications or their conjunctions, and each displayed existential quantifier has scope beginning with a universal quantifier or a conjunction with an atomic or universal conjunct.

Replacing marked subformulas by the closed false formula in Lemma~\ref{eq:schemas} preserves all the side conditions on the parameter. This proves the upper bound.

For the lower bound apply Corollary~\ref{eq:indlower}. Both schemata start with a universal quantifier. Given a proposed instance with one unknown term $U$, read off the displayed variables and the first copy of $A$. In replacement, if $U$ occurs in this copy it must avoid $y$ because of the quantifier $\exists y$. Thus we can form $A(x,z)$ leaving $U$ unchanged. Comparing with the other occurrences of the parameter gives ordinary term equations in $U$. We can check the side conditions on the displayed terms and impose the corresponding exclusions on $U$. Separation is the same except that there is no substitution. If the schemata are restricted to the old language, use only variables for the terms in this test.
\end{proof}

\subsection*{Adding an inconsistent sentence}\label{eq:erase}
\pdfbookmark[2]{Adding an inconsistent sentence}{examples-inconsistent}

\begin{proof}[Proof of Corollary~\ref{eq:finiteinterval}]
Recall $P=\forall x\,(x=x)$ and $B_d=P\to\forall^d(P\to P)$ from Corollary~\ref{eq:finiteinterval}, where the exponent means $d$ quantifiers on $x$. Add $\neg^{2r+1} B_d$ with $r,d\ge0$. For either sequences or trees the last undecidable bounds for lines and inferences are, respectively,
\[
                      N=2r+d+10,\qquad J=r+d+4,
\]
provided $N\ge45$ with a constant or $N\ge47$ without one. We first count lines.

We can prove any sentence $F$ in $N+1$ lines. We have $B_d$ in $d+1$ lines by 1a and $d$ uses of 9. We get $\neg B_d$ in $2r+1$ lines by $r$ uses of 8 and detachment, starting with the added axiom. By 1a we get $\neg F\to B_d$ and $\neg F\to\neg B_d$ in $d+3$ and $2r+3$ lines, respectively. By 7 and two detachments we get $\neg\neg F$, then by 8 and one more detachment $F$.

Now fix $45\le k\le N$, or $47\le k\le N$ without a constant. Take the sentences of Theorem~\ref{uniformtheories} with $h_j=j$. A solution gives the $k$-line proof in Lemma~\ref{eq:count}. Conversely suppose we have a proof in at most $k$ lines. Discard unused lines. We may suppose the proof uses the added axiom, since otherwise Theorem~\ref{uniformtheories} applies directly.

\smallskip
\noindent\emph{Fewer than $d$ unary inferences.} Some $t$ with $1\le t\le d$ has the following property. No use of 9 introduces the first of exactly $t$ consecutive universal quantifiers immediately above an implication. Indeed each use of 9 rules out at most one $t$.

Repeat the proof of Lemma~\ref{eq:count} in a one-element structure. For each mark make one further change. Make every formula beginning with just such a string of $t$ universal quantifiers above an implication false. Thus $P$ is still true and the consequent of $B_d$ is false since it has a suffix of this form. The added axiom becomes true.

Substitution still preserves values and 9 still preserves truth by the choice of $t$. The new convention can affect a displayed universal quantifier only in 10, where a false antecedent makes the axiom true. Thus each mark still requires a separate logical axiom. With six replacements this gives $q+11$ logical axiom lines. But $k=2q+21$ or $2q+22$, so there are at most $q+11$ axiom lines altogether. This leaves no room for the added axiom.

\smallskip
\noindent\emph{At least $d$ unary inferences.} Since $a$ axioms require at least $a-1$ detachments, $2a-1+d\le 2r+d+10$, so $a\le r+5$. We will get a proof of the same length with $\neg^{2r}B_d$ in place of the added axiom.

We now use $P$ for the shape of a universally quantified atom. Use $H_i$ for any of the shapes
\[
              \neg^i B_h=\neg^i(P\to\forall x_1\cdots\forall x_h(P\to P)),\qquad h\ge0.
\]
We claim that at least four logical axiom lines have no displayed negation starting any $H_i$ with $i>0$. This leaves at most $r$ other logical axiom lines. Each displays at most two negations. Hence for some $1\le i\le2r+1$ no displayed negation of a logical axiom starts an $H_i$.

Fix one such $i$. On every line delete the first negation of each occurrence of a shape $H_i$, testing before any deletions. This commutes with substitution and leaves all free variables unchanged. In each logical axiom the deletions are inside formula parameters. Thus the logical axioms and all inferences are preserved. The last line stays the same since its strings of negations end in atoms. The extra axiom becomes $\neg^{2r} B_d$, which is logically valid and contains no conjunction. Thus Theorem~\ref{uniformtheories} applies.

It remains to find the four axioms. We give four evaluations, each making the last line false and the extra axiom true. For our target sentence we can see the four axioms in the proof by contradiction above. They are the last 8, the 1a giving $B_0$, and the two uses of 1a to introduce the antecedent $\neg F$. We have to allow for every other way of proving our sentence.

Call a formula \emph{odd} if it starts with an odd number of negations, counting the whole initial string. Write $U$ for the class of odd formulas of none of the shapes $H_i$. In every evaluation atoms are true and we ignore universal quantifiers. Ignore existential quantifiers also except in II. Use the ordinary truth tables with these changes.
\begin{enumerate}
\renewcommand{\labelenumi}{\Roman{enumi}.}
\item All negations are true and all conjunctions are false.
\item Existential formulas and implications of shape $H_0$ are false.
\item $\neg A$ is true just when $A\notin U$. When $C$ is odd, make $A\to C$ false if $A\in U$ or $A$ is a conjunction.
\item Use the same rule for negation as in III. Make $A\to C$ false when $A\in U$ and $C$ has shape $H_{2j}$ for some $j\ge0$, or when $A$ is a conjunction and the initial string of negations in $C$ has positive even length.
\end{enumerate}

In I the matrix is a conjunction. In II the sentence has an existential quantifier below at most one universal quantifier. In III and IV look at the first two replacement conditions. Both have a conjunction as antecedent. The numbers of negations on their consequents are consecutive positive integers. Thus each evaluation makes the sentence false. In I, III and IV every $H_i$ is true. In II $H_0$ is false, so $H_{2r+1}$ is true.

All evaluations depend only on shape. Detachment still works, since an implication can only have been changed to false. In 12 the new antecedent is existential, so the implication is never special and in II is always true. In 9 the new consequent is universal. The only possible special conclusion is of shape $B_h$ in II with $h>0$, in which case the premise has shape $B_{h-1}$ and is already false. Each evaluation must therefore make some logical axiom false.

We check that no logical axiom fails in two of these evaluations. First consider 7,
\[
                 (A\to B)\to((A\to\neg B)\to\neg A).
\]
It always holds in I and II. In III and IV it can fail only if $A\in U$, since otherwise $\neg A$ is true. In III one of $A\to B$ and $A\to\neg B$ is then false since just one of $B,\neg B$ is odd. In IV one is false if $B$ has any shape $H_i$. Thus 7 can fail only in IV with neither $A$ nor $B$ of any shape $H_i$. Neither displayed negation starts one of our strings.

In 8, $\neg\neg A\to A$, a failure in I requires $A$ false, so $A$ is neither a negation nor of any shape $H_i$. There is no failure in II. In III and IV every odd formula is true. If $A$ is false, $\neg A$ belongs to $U$, so $\neg\neg A$ is false. The only possible failure is therefore a special implication in III, with $A\in U$. Again neither displayed negation starts one of our strings.

For the remaining schemata, evaluation I can fail only on 3 and evaluation II can fail on 11. Apart from these two cases a failure requires a special implication at a positive displayed sign, as in the proof of Lemma~\ref{eq:count}. In 3 and 5 no positive displayed implication has a suitable consequent. In 6 none has a suitable antecedent. In 10 the antecedent is universal and in 11 the consequent is existential, so neither is special in III or IV. Nor can 10 have shape $H_0$ since an instance of an atom is an atom. In 1b the only possible such implication is the final $A\to C$. In 4 and substitution of equals it is the whole axiom. A fixed implication cannot be special in two evaluations, by the requirements on its antecedent and consequent.

In 1a, $A\to(B\to A)$, we must check both implications. A failure in II requires $A$ of shape $P$ or $\forall x_1\cdots\forall x_h(P\to P)$ with $h\ge0$. In III and IV the outer implication cannot be special. The only possibility would be in IV with $A\in U$ and $B\to A$ of shape $H_0$. But then $A$ starts with a universal quantifier or an implication. For the inner implication to be special in III or IV, $A$ must be a negation or of shape $H_0$. This excludes II and finishes the count.

\smallskip
\noindent\phantomsection\label{eq:jointlast}\emph{Counting only inferences.} Our proof of an arbitrary sentence used $d$ applications of 9 and $r+5$ detachments. For $22\le j\le J$, or $23\le j\le J$ without a constant, use the sentences for $k=2j+1$. A solution gives $j$ detachments since $q=j-10$.

Conversely $j$ inferences give at most $2j+1=2q+21$ lines after discarding unused lines. This suffices with fewer than $d$ unary inferences even if $2j+1>N$. With at least $d$ unary inferences at most $j-d\le r+4$ detachments remain, so again $a\le r+5$ and the same deletion works.
\end{proof}

\subsection*{The last bounds for lines and inferences}\label{eq:jointpair}
\pdfbookmark[2]{The last bounds for lines and inferences}{examples-pair}

For $N=45$ we could choose any $J$ from 22 to 39. Why stop at 39? With finitely many added axioms, if 46 lines suffice for every sentence then so do 40 inferences.

\begin{theorem}\label{eq:sharpends}
Use the postulates of Section~\ref{eq:system} in a language with a constant and a binary function. Fix $N\ge45$. Suppose we want the following two properties.
\begin{enumerate}
\item It is undecidable whether a sentence has a proof with at most $N$ lines, and every sentence has a proof with at most $N+1$ lines.
\item It is undecidable whether a sentence has a proof with at most $J$ inferences, and every sentence has a proof with at most $J+1$ inferences.
\end{enumerate}
We can get both properties by adding one sentence if and only if
\[
                   \left\lfloor\frac{N-1}{2}\right\rfloor\le J\le N-6.
\]
The same sentence works for sequences and trees. The inequalities are necessary for either convention even if we add any finite list of individual axioms. Without a constant the result holds for $N\ge47$.
\end{theorem}

\begin{proof}
For sufficiency take $r=N-J-6$ and $d=2J+2-N$ in the preceding proof. Conversely $J+1$ inferences give at most $2J+3$ lines after discarding unused lines. Thus $N<2J+3$, since otherwise every sentence would be provable in at most $N$ lines.

Why must $J\le N-6$? We cannot expect six axiom lines in every proof, since some sentences are axioms. Instead we turn a short proof of one sentence into a proof of an arbitrary sentence $F$. For every extra inference we will find an extra axiom line in the original proof.

\smallskip
\noindent\emph{Choosing the sentence.} Call any string of universal quantifiers immediately above an atom a prefix, including each suffix of the string. Let $d$ bound the prefix lengths in the added axioms. Put $m=d+2(N+1)+1$ and take a proof of
\[
                      \underbrace{\forall x\cdots\forall x}_{m}(x=x)
\]
in at most $N+1$ lines. On each line $U\to V$ record a length for each side that consists of a prefix and an atom. At most $2(N+1)$ lengths occur, so some $d<t\le m$ is missing. Thus no 9 introduces and no 10 removes the first sign of a prefix of length $t$.

Reserve each axiom line justified by 10 whose antecedent is an atom under more than $t$ universal quantifiers. Let $h$ count the distinct lengths of these prefixes.

\smallskip
\noindent\emph{Converting the proof.} In each maximal prefix of length at least $t$ replace the last $t$ quantifiers and the atom by $F$. Keep an earlier quantifier just when the suffix starting there has one of the $h$ reserved lengths. Leave the inserted copies of $F$ alone.

Since $F$ is closed, these changes commute with substitution and can only remove free variables. The side conditions still hold. Every added axiom is unchanged. Each 10 is still a 10 since we kept its first quantifier. Each 9 is still a 9 or repeats its premise, in which case we omit it. All other justifications still work.

The last formula is $F$ with at most $h$ vacuous quantifiers. Remove each by 10 and detachment. If we can find six axiom lines besides the reserved ones, the new proof uses at most
\[
                          N+1-(h+6)+h=N-5
\]
inferences. This gives $J\le N-6$ since the problem at $J$ is undecidable.

\smallskip
\noindent\emph{Counting six axioms.} In the original proof replace each maximal prefix of length at least $t$ and its atom by $p$. Erase all remaining quantifiers and replace all remaining atoms by $a$. Free term substitution has no effect. Rules 9 and 12 repeat the premise. Each 10 and 11 gives $D\to D$, with $D=p$ on reserved lines. Substitution of equals gives $(D\land a)\to D$.

With $a$ true and $p$ false the ordinary tables make every logical axiom true and the conclusion false. Thus we use some additional axiom $W$. Let $s$ count the letters and connectives in its image.

A formula is \emph{active} if it contains $p$. Call a formula odd or even according to the length of its initial string of negations, possibly empty. All additional axioms are inactive since $t>d$. Use five evaluations, all making $p$ false. Each inactive subformula is true except in II, where it is true just when its size is $s$. For active formulas use the ordinary tables with these changes.
\begin{itemize}
\item In I every negation is true.
\item In II and III there are no changes.
\item In IV and V a negation is true just when its argument is even. If the antecedent of an implication is active and odd, set the implication to false in IV for an odd consequent and in V for an inactive even consequent.
\end{itemize}

Detachment still works. In II a true inactive implication has size $s$, so its smaller antecedent is false. In all other cases a true implication has its ordinary value.

Each evaluation must make some axiom false. All five make $W$ and the reserved lines true. We need only show that no axiom fails twice. An inactive axiom can fail only in II.

\smallskip
\noindent\emph{Checking the active axioms.} Consider 7,
\[
                   (A\to B)\to((A\to\neg B)\to\neg A).
\]
In I the final negation is true. In II, if $A$ is active, a failure makes $A$ true and then both $B$ and $\neg B$ true. Even for inactive $B$ this is impossible since the sizes differ. In III a failure requires $A$ active and $B$ inactive.

In IV and V a failure requires $A$ active and odd. Of the two arrows starting with $A$, IV makes the one with odd consequent false. If $B$ is inactive, V makes the other one false. This leaves just II if $A$ is inactive, III if only $A$ is active and V if both are active.

Postulate 8, $\neg\neg A\to A$, holds in II and III. In I it can fail only if $A$ has no initial negation. In IV and V the antecedent is true only for odd $A$. Then $A$ is true and only IV changes the implication to false.

For the remaining schemata I and III give true since binary connectives obey the ordinary tables even on inactive formulas. In IV and V only changes at positive displayed arrows can cause a failure. In 3, 4, 5, 6 and substitution of equals no such arrow changes. Its antecedent starts with a binary connective or, if active, makes the consequent active and even. In $D\to D$ only IV can fail.

In 1a, $A\to(B\to A)$, only the inner arrow can change, in at most one of IV and V. Then $B$ is active, so both arrows are active and II gives true.

Finally in 1b,
\[
                (A\to B)\to((A\to(B\to C))\to(A\to C)),
\]
only the last $A\to C$ can change at a positive position, again in at most one of IV and V. Then $A$ is active. A failure in II would make $A$, $A\to B$ and $A\to(B\to C)$ true and $C$ false, contradicting three detachments. This proves the count.
\end{proof}

\section{The choice of axioms}\label{sets:changing}\thispagestyle{sharedappendixpage}

Buss \cite[Section~3]{BS} observed that by a trick of Craig one can give a recursive axiomatization of relational arithmetic in which every theorem has a proof of bounded length. For each proof of $A$ with code $m$ take the axiom
\[
                       A\land(S^m0=S^m0).
\]
With conjunction elimination $(A\land B)\to A$ among the logical axioms we get $A$ in three lines. If the rules are modus ponens and generalization, the first undecidable bound is exactly three. Indeed we can check proofs of at most two lines by inspection, and from three lines on we have the undecidable theoremhood problem.

\subsection*{Supplying a proof}
\pdfbookmark[2]{Supplying a proof}{changing-supply}\label{sets:give}

Suppose we know that our sentence is a theorem. Does this make the problem any easier? In this example we can find the length of a shortest proof. It suffices to check whether one or two lines will do. The same idea works for any prescribed bound.

\begin{theorem}\label{sets:ceiling}
Let $T$ be any computably enumerable first-order theory in a finite language with equality and let $m\ge3$. There is a presentation of $T$ with modus ponens, generalization and a primitive recursive axiom set in which every theorem has an $m$-line proof and we can decide the proof problem at each smaller bound. The lengths of shortest proofs are the same for sequences and trees.
\end{theorem}

\begin{proof}
Let $F'$ be obtained from $F$ by renumbering the variables other than $v_0$ in order of first occurrence, starting at 1. Change every occurrence of each variable, including bound occurrences. This renaming extends to a permutation fixing $v_0$, so $F'$ is a theorem if and only if $F$ is.

Put $\Box F=\forall v_0\,F$ and $G_s=\neg\neg(H_s\to H_s)$, where $H_s=\neg^s\exists v_0\,(v_0=v_0)$. Take the axioms
\[
              G_s,\qquad \Box^{m-3}G_s\to F,
\]
the first for every $s$ and the second whenever a fixed program for the theorems of $T$ accepts $F'$ within $s$ steps. Include open theorems. The axiom test is primitive recursive since we can read $s$ from $G_s$.

All these axioms are theorems of $T$. We obtain any theorem $F$ in $m$ lines by generalizing $G_s$ a total of $m-3$ times and detaching. Conversely, the first detachment must use one of the displayed implications as major premise. Removing the quantifiers from its minor leaves a negation, so we must have started with $G_s$ and generalized $m-3$ times. Thus shorter proofs can use only an axiom and generalizations. For $1\le k<m$ try deleting from zero to $k-1$ initial universal quantifiers and check for an axiom.

\end{proof}

Thus if $T$ is undecidable we have $\kk=m$ even though we can find the length of a shortest proof of any given theorem. For Kleene's postulates even giving the proof does not suffice by Theorem~\ref{seq:main}.

Baaz and Zach \cite[p.~31]{BZ} distinguished bounded provability from shortening a given proof. Their example separating the two questions takes all true formulas as axioms. Here we can require a primitive recursive axiom test, and we can say exactly at which bounds giving a proof helps.

Fix either convention for counting lines. Let $A$ be the set of provable sentences and put $L_\infty=A$. Write $R(k,j)$ if the following problem is undecidable.
\begin{quote}
Given a proof of a sentence in at most $j$ lines, decide whether $k$ lines suffice.
\end{quote}
Here $k$ is finite, $j$ may be infinite and the test may depend on both. Equivalently we are promised membership in $L_j$, since we can then find a proof within the bound by enumeration. Off $L_j$ the algorithm need never halt.

Baaz and Zach \cite[p.~29]{BZ} ask about proofs of exactly the given length. For finite $j$ our problem is undecidable if and only if theirs is undecidable in our system for some given length $d$ with $k<d\le j$. Indeed we can use a separate algorithm for each of these finitely many lengths, and a proof with at most $k$ lines already answers yes. In particular the two questions coincide for $j=k+1$.

Let $U$ be the set of undecidable bounds on arbitrary sentences. Put
\[
                  V=\{k:R(k,\infty)\},\qquad C=\{k:R(k,k+1)\}.
\]
We take $\min\varnothing=\infty$ when forming thresholds. How much can the answer depend on the length of the proof we supply? We will characterize the entire relation $R$.

Kraj\'i\v cek \cite[Section~5]{Kr} distinguished a bound on the size of \emph{some} proof from one on the size of a proof with at most $k$ lines. See also \cite{KP} and \cite[Section~4.3]{Pu}. For Peano arithmetic he asked whether one computable function of $k$ and $F$ suffices in the first case \cite[Problem~20]{CK}. Theorem~\ref{growth:cost} concerns the second case. In fact the proofs we supply there already give small proofs at the cost of one extra line.

What if we drop the restriction on the number of lines in the proof whose symbols we count? Fix $k$. Is there a total computable function $f_k$ such that every sentence $F$ provable in at most $k$ lines has a proof with at most $f_k(F)$ symbols, allowing as many lines as we like? Write $W$ for the set of $k$ for which no such function exists.

\begin{theorem}\label{sets:promise}
Fix a computably enumerable first-order theory $T$ in a finite language with equality. Use modus ponens, generalization and primitive recursive axiom sets invariant under variable permutations fixing a finite set pointwise. Then
\[
                            U=V\cup W.
\]
We can prescribe $R$ and $W$ subject only to the following conditions.
\begin{enumerate}
\item $R$ is $\Pi^0_3$, and $R(k,j)$ implies $3\le k<j$.
\item If $R(k,j)$ and $j\le h$, then $R(k,h)$.
\item If $R(k,j)$ and $k\le h\le j$ with $h$ finite, then $R(k,h)$ or $R(h,j)$.
\item $W$ is empty, or $T$ is undecidable and $W=\{m,m+1,\ldots\}$ for some $m\ge3$.
\end{enumerate}
The same presentation works for sequences and trees.
\end{theorem}

For example if $R(5,9)$ holds and $R(5,8)$ fails, then $R(6,9)$, $R(7,9)$ and $R(8,9)$ all hold. In general if $j$ is the least bound with $R(k,j)$ then $R(h,j)$ holds throughout $k\le h<j$. This observation will also give the construction.

\begin{proof}
We have $k\notin W$ if and only if there is a decidable set $D$ of sentences with
\[
                           L_k\subseteq D\subseteq A.
\]
Put $F$ in $D$ if it has a proof with at most $f_k(F)$ symbols. This is a finite search with indices in unary and one separator per line, counting repetitions. With the count of Theorem~\ref{growth:cost}, an $N$-symbol proof uses at most $N$ names. Fix the names in the conclusion and those in the prescribed finite set. By one permutation put the rest among the first $N$ available names. Conversely, given $D$, return zero outside $D$. On $D$ search for any proof and count its symbols.

If $k\notin U$ take $D=L_k$. Thus $W\subseteq U$, and clearly $V\subseteq U$. If $k$ is in neither $V$ nor $W$, test for membership in $D$. A negative answer rules out $k$ lines. A positive answer gives the promise needed to decide membership in $L_k$. Thus $U=V\cup W$.

Since the same $D$ works at every smaller bound, $W$ is closed upwards. If $T$ is decidable take $D=A$ at every bound, so $W$ is empty. In any case $1,2\notin W$ since we can decide $L_1$ and $L_2$ by inspection.

For necessity the key observation is that
\[
            R(k,j)\quad\Longleftrightarrow\quad
            L_j\setminus L_k\text{ is not computably enumerable}.
\]
Indeed, given a test, enumerate proofs within the bound $j$ and list the sentences for which it answers no. Conversely enumerate $L_k$ and $L_j\setminus L_k$ in parallel until the given sentence appears.

If a test works for proofs of at most $h$ lines then it works for every smaller bound on the length of the given proof. For $k\le h\le j$ use
\[
              L_j\setminus L_k=(L_j\setminus L_h)\cup(L_h\setminus L_k).
\]
This proves the second and third conditions. For the first, code $\infty$ by zero and a finite $j$ by $j+1$. Enumerate the $L_j$ uniformly and use a second subscript for the stage. Let $E_{e,s}$ be the set of sentences listed in the first $s$ steps of program $e$. Then $R(k,j)$ fails if and only if
\[
 \exists e\,\forall F\,\forall t\,\exists s\ge t\quad
 \big(F\in E_{e,s}\ \Longleftrightarrow\ F\in L_{j,s}\setminus L_{k,s}\big).
\]
Indeed for each sentence $F$ the three membership tests eventually stabilize.

\medskip
\noindent\emph{Prescribing the proof lengths.} How can $b=\min V$ be smaller than $c=\min C$? Suppose we want $b=5$ and $c=8$. For an undecidable computably enumerable set $X$, give distinct effectively specified sentences $Y_x$ nine-line proofs. Make the shortest length five if $x\in X$ and nine otherwise. Given a theorem we have to decide $X$ at bounds 5, 6, 7 and 8. With a proof just one line longer we only have to decide $X$ at 8.

Let $X_0,X_1,\ldots$ be uniformly computably enumerable sets. We will give $Y_{i,x}$ a proof in $i+3$ lines if $x\in X_i$ and a proof in $d(i,x)$ lines whether or not $x\in X_i$. Here $d$ is primitive recursive and takes values in $\{3,4,\ldots\}\cup\{\infty\}$. We omit the second proof if $d(i,x)=\infty$. We must still prove all the theorems of $T$. We do this by giving each theorem a proof longer than its size. A separate family of formulas will determine $W$.

Use $\Box F$, $H_s$ and $G_s$ from the proof of Theorem~\ref{sets:ceiling}. Put
\[
 Y_{i,x}=\neg\neg G_{\langle i,x\rangle},\qquad H(F)=\neg^6(F\to F),
\]
where $\langle i,x\rangle$ is a primitive recursive pairing function with primitive recursive inverses and $\langle i,x\rangle\ge\max\{i,x\}$. Write $\mathcal R$ for all formulas $H(F)\to F$ preceded by any number of universal quantifiers, possibly none. For a formula $F$ let $|F|$ be its size when we count each variable occurrence in a term once regardless of index, count a quantifier with its variable as one symbol and omit punctuation. In particular $|Y_{i,x}|>i+3$ and $|Y_{i,x}|>x$.

Take as axioms all $G_s$ and all $\forall v\,Y_{i,x}$. The remaining axioms have the form
\[
                             \Box^jG_s\to F.
\]
We can then prove $F$ in $j+3$ lines. In the last row take $m=\min W$. Omit that row if $W=\varnothing$.
\[
\begin{array}{lll}
 F&j&\text{condition}\\ \hline
 Y_{i,x}&i& x\text{ is accepted in } X_i\text{ within }s\text{ steps}\\
 Y_{i,x}&j& d(i,x)=j+3\text{ and }s=0\\
 \text{any formula }F& |F|& F'\text{ is accepted in }T\text{ within }s\text{ steps}\\
 F\in\mathcal R&m-3& F'\text{ is accepted in }T\text{ within }s\text{ steps}.
\end{array}
\]
All axioms are theorems and the third row gives every theorem. The axiom test is primitive recursive since we can read $j,s$ from the antecedent. As before, renumbering variables in the test for theoremhood ensures invariance under permutations fixing $v_0$.

The third row gives every theorem $F$ a proof in $|F|+3$ lines. Could we use these implications in some other way to get large conclusions in short proofs?

Call a formula \emph{initial} at $k$ if we can get it in at most $k$ lines using just an axiom and generalizations. In each initial segment of a proof sequence let $k$ be its length and $w$ the number of its lines which are not implications. Every line $F$ satisfies at least one of the following conditions.
\begin{enumerate}
\item $|F|\le w$.
\item $F$ is initial at $k$.
\item $F=Y_{i,x}$ and either $d(i,x)\le k$ or both $i+3\le k$ and $x\in X_i$.
\item The last row is present, $k\ge m$ and $F\in\mathcal R$.
\end{enumerate}
Moreover, if $\Box^jG_s$ occurs then $w\ge j+1$.

We prove both assertions by induction as we read the proof. Both hold for axioms. Generalization increases $w$ by one and preserves each alternative except possibly the third, where the result is an axiom. It also preserves the extra assertion, since for $j>0$ the premise giving $\Box^jG_s$ must be $\Box^{j-1}G_s$.

Suppose we detach $F$ using $D\to F$. If the major premise satisfies the first condition then so does $F$. If it is initial, it is an axiom. Before the detachment we have at least $j+1$ lines other than implications for $\Box^jG_s$, besides the implication itself. Thus $k\ge j+3$ and the table gives the result. The third condition is impossible for an implication. In the fourth case $D=H(F)$. This minor satisfies only the first condition, since $G_s$, $Y_{i,x}$ and $H(F)$ have respectively two, four and six initial negations. Thus $|F|<|D|\le w$. This proves the extra assertion too, since in a detachment we have obtained either the first condition or one of the last two. Only the first is possible for $\Box^jG_s$, and $|\Box^jG_s|\ge j+1$.

For a theorem $F$ with $|F|>k$, at most $k$ lines suffice exactly when one of the last three conditions holds. Each suffices even for a tree by the construction, and a tree gives a sequence of at most the same length. For $|F|\le k$ use a finite table for each convention. Indeed up to renaming variables other than $v_0$ there are only finitely many such formulas. The table need not be found uniformly in $k$.

Suppose $k<j\le\infty$. For each $i+3\le k$ put
\[
                    D_{i,k,j}=\{x\in X_i:k<d(i,x)\le j\}.
\]
We claim that
\[
                 R(k,j)\quad\Longleftrightarrow\quad
                 \text{some $D_{i,k,j}$ is undecidable}.             \label{eq:cap}\tag{H}
\]
Here $d(i,x)=\infty$ is included when $j=\infty$.

Indeed $Y_{i,x}$ is neither initial nor in $\mathcal R$. For $|Y_{i,x}|>k$ the only way to prove it within $k$ lines is given by the third condition. If $k<d(i,x)\le j$ we can always supply a proof within $j$ lines, using the third row of the table of axioms if $d(i,x)=\infty$. Thus a decision procedure on $L_j$ decides membership in $D_{i,k,j}$ apart from finitely many $x$.

Conversely suppose we have tests for all these sets and are given a proof within $j$ lines. For finite $j$ use a finite table through size $j$, and for infinite $j$ through size $k$. For larger formulas only the third condition can present a difficulty. On $Y_{i,x}$ accept if $d(i,x)\le k$ and otherwise reject if $i+3>k$. For $i+3\le k<d(i,x)$ use the test for $D_{i,k,j}$ if $d(i,x)\le j$. If $d(i,x)>j$, then $j$ is finite and $|Y_{i,x}|>j$. Applying the third condition at $j$ shows that the supplied proof already implies $x\in X_i$. Thus $k$ lines suffice.

To find $W$, suppose first that the last row is absent or $k<m$. Take for $D$ the sentences accepted by the small table, all sentences initial at $k$ and \emph{all} the $Y_{i,x}$. All are theorems, and we have just shown that they include $L_k$. We can decide membership in $D$ without testing any $X_i$.

If the last row is present and $k\ge m$, then for any $D$ with $L_k\subseteq D\subseteq A$ and any sentence $F$,
\[
                    F\in A\quad\Longleftrightarrow\quad (H(F)\to F)\in D.
\]
Indeed if $F$ is a theorem the last row gives the implication in $m$ lines. Conversely $H(F)$ is a theorem for every $F$. Since in this case $T$ is undecidable, no such $D$ is decidable. This gives precisely $W$.

\medskip
\noindent\emph{Choosing the sets $X_i$.} We now have to arrange \eqref{eq:cap} for the prescribed relation $R$. Call an interval $I=[i+3,d)$ \emph{good} if $R(h,d)$ holds throughout $I$. We allow $d=\infty$. Then
\[
 R(k,j)\quad\Longleftrightarrow\quad
 \text{some good interval $[i+3,d)$ contains $k$ and has $d\le j$}.
\]
From right to left use the second condition of the theorem. From left to right take the least $d$ with $R(k,d)$. As observed above, $[k,d)$ is good.

Write $x=\langle t,y\rangle$. Take $d(i,x)=\infty$ for $t=0$ and $d(i,x)=t+3$ otherwise. Empty intervals cause no problem since then $d(i,x)\le i+3$. We want the set of $y$ with $\langle t,y\rangle\in X_i$ to be undecidable exactly when the corresponding interval is good.

For finite $j$ this will suffice. Only finitely many endpoints occur in \eqref{eq:cap}. For $j=\infty$ we need more. If $k\notin V$, every interval containing $k$ fails to be good. For $D_{i,k,\infty}$ we need a \emph{single} algorithm working for all these endpoints. We cannot assume that we can recognize the good intervals.

Use the proof of Lemma~\ref{sets:index} with the following modification. By the second condition, $R(h,d)$ implies $h\in V$. Thus failure of an interval $I$ to be good can be written
\[
              \exists p\,\forall q\,\exists r\,P(I,p,q,r)
\]
with $P$ computable and with one $p$ working for all intervals containing $k$ if $k\notin V$. Indeed let $p$ specify a member $h$ of $I$ and either a witness to $h\notin V$ or, for finite $d$, a witness to the failure of $R(h,d)$.

Fix an undecidable computably enumerable set $K$. Write $y=\langle u,s\rangle$. For fixed $t$, column $u$ consists of the $s$ with $x=\langle t,\langle u,s\rangle\rangle\in X_i$. Put $x$ in $X_i$ if
\[
         u<t\qquad\text{or}\qquad u\in K\qquad\text{or}\qquad
         (\exists p\le u)(\forall q<s)(\exists r)\,P(I,p,q,r).
\]
These sets are uniformly computably enumerable. For fixed $I$ we have changed only the first $t$ columns in the proof of Lemma~\ref{sets:index}. If $I$ is good, column $u$ for $u\ge t$ is full exactly when $u\in K$. A test for membership would let us enumerate the complement of $K$ above $t$ by searching for missing entries. If $I$ fails to be good, all columns from some point on are full, and each earlier one is an initial segment.

Thus each good interval containing $k$ with $d\le j$ gives an undecidable $D_{i,k,j}$ by fixing $t$. If there is no such interval and $j$ is finite, we have only finitely many decidable tests to combine. Finally suppose $j=\infty$ and $k\notin V$. Take the common witness $p$. For the intervals containing $k$, every column with $u\ge p$ or $u<t$ is full. This leaves only finitely many pairs $(u,t)$ for which we need to know the initial segment. Thus each $D_{i,k,\infty}$ is decidable.
\end{proof}

\begin{corollary}\label{sets:twothresholds}
Let $a=\min U$, $b=\min V$ and $c=\min C$ in Theorem~\ref{sets:promise}. For undecidable $T$ the possible triples are exactly $3\le a\le b\le c\le\infty$. For decidable $T$ we require also $a=b$. The same presentation works for both conventions. If $b=c<\infty$ we can give every theorem a proof in $b+1$ lines.
\end{corollary}

\begin{proof}
The restrictions follow from the definitions and the test for theoremhood when $T$ is decidable. For the converse take $R(k,j)$ to hold exactly when $b\le k\le c$ and either $j=\infty$ or $c<j$. Thus $V=\{k:b\le k\le c\}$ and $C=\{k:k=c\}$, where $k$ ranges over finite bounds. Take $W=\{k:k\ge a\}$ for undecidable $T$ and $W=\varnothing$ for decidable $T$. Apply Theorem~\ref{sets:promise}.

For example take $b=3$ and $c=\infty$. Then $R(k,\infty)$ holds for every $k\ge3$ while $R(k,j)$ fails for every finite $j$.

For $b=c<\infty$ we now keep the three minima and give every theorem a proof in $b+1$ lines. The bound $b+1$ is best possible since otherwise the answer at $b$ on theorem inputs would always be yes.

Use the construction in Theorem~\ref{sets:ceiling} with $m=b+1$. Put
\[
               H=\neg\neg G_0,\qquad W_i=\neg\neg\neg\neg G_i.
\]
Here let $\mathcal R$ consist of all formulas $H\to F$ with any number of universal quantifiers in front, possibly none. Fix an undecidable computably enumerable set $X$. Add the following axioms.
\[
\begin{array}{ll}
 \Box^{a-3}G_s\to E & \text{if }E\in\mathcal R\text{ and } E'\text{ is accepted within }s\text{ steps},\\
 \Box^{b-3}G_s\to W_i & \text{if }i\text{ is accepted in }X\text{ within }s\text{ steps}.
\end{array}
\]

Consider a proof of at most $b$ lines. Every detachment must use one of the two new kinds of implications. Indeed, up to the first exception all detached formulas are in $\mathcal R$ or are among the $W_i$. None of these can give $H$ or any $\Box^jG_s$ by generalization. Thus obtaining a minor $\Box^jG_s$ still takes $j+1$ lines, besides the implication and the detachment. This excludes the original implications. The only other possible major has antecedent $H$, which is unavailable.

Below $a$ we need only test whether the sentence is initial. From $a$ up to but excluding $b$, on theorem inputs it suffices also to accept every formula in $\mathcal R$, since this class is closed under generalization. On arbitrary sentences the question for $H\to F$ at any bound at least $a$ is exactly theoremhood of $F$, since $H$ is a theorem. The sentence $W_i$ has a proof in at most $b$ lines exactly when $i\in X$, although we can always supply one in $b+1$ lines. Thus $b\in C$.
\end{proof}

\subsection*{Allowing more lines in the given proof}
\pdfbookmark[2]{Allowing more lines in the given proof}{changing-allowance}\label{sets:allowance}

Suppose the proof we are given has at most $k+r$ lines. For $r\ge1$ write $c_r$ for the first undecidable bound $k$, so that $c_1=c$. What happens if we allow one more line?

\begin{corollary*}
Fix $a,b$ as in Corollary~\ref{sets:twothresholds}. The possible sequences $c_1,c_2,\ldots$ are precisely those with $c_r\ge b$ in which consecutive terms are equal or decrease by one. If $c_1=\infty$ then all the terms are infinite. One presentation suffices for both conventions.
\end{corollary*}

\begin{proof}
Increasing $r$ cannot increase $c_r$. Suppose $k=c_{r+1}<\infty$. Split $R(k,k+r+1)$ at $k+1$ in Theorem~\ref{sets:promise}. Either $R(k,k+1)$ holds, hence $R(k,k+r)$, or $R(k+1,k+r+1)$ holds. In either case $c_r\le k+1$.

Conversely take $V=\{k:k\ge b\}$. Set $R(k,j)$ false for $j\le k$. For finite $j>k$ prescribe
\[
                  R(k,j)\quad\Longleftrightarrow\quad c_{j-k}\le k.
\]
The sequence $(c_r)$ has only finitely many strict decreases, so it is eventually constant and $R$ is decidable. Since $c_r$ is nonincreasing, $R(k,j)$ persists when we increase $j$. For finite $j$ with $R(k,j)$ and $k\le h<j$ we have
\[
                        c_{j-h}\le c_{j-k}+h-k\le h,
\]
so $R(h,j)$ holds. The remaining conditions follow since $V$ is a tail and $c_r\ge b$. Choose $W$ as before and apply Theorem~\ref{sets:promise}.
\end{proof}

\subsection*{The exact length of the given proof}
\pdfbookmark[2]{The exact length of the given proof}{changing-exact}\label{sets:exact-length}

Suppose we want to decide whether a sentence has a proof in at most three lines. Can the problem be decidable given a five-line proof but undecidable given a four-line proof? For sequences the answer is no. We can make a four-line proof into a five-line proof of the same sentence by repeating the first line. In a tree every line other than the conclusion must be used as a premise.

Write $E(k,j)$ if, given a proof of a sentence in \emph{exactly} $j$ lines, it is undecidable whether $k$ lines suffice. Put $E(k,\infty)=R(k,\infty)$. For finite $j$ we have
\[
                 R(k,j)\quad\Longleftrightarrow\quad
                 E(k,d)\text{ for some }d\le j,
\]
since we can use a separate algorithm for each of the finitely many lengths. For sequences we have $E=R$ by repeating the first line.

\begin{theorem}\label{sets:exact}
Under the hypotheses of Theorem~\ref{sets:promise} we can prescribe $E$ for trees subject only to the following conditions.
\begin{enumerate}
\item $E$ is $\Pi^0_3$, and $E(k,j)$ implies $3\le k<j$ and $E(k,\infty)$.
\item If $E(k,j)$ and $k\le h\le j$ with $h$ finite, then $E(h,j)$ or $E(k,d)$ for some $d\le h$.
\end{enumerate}
We can also prescribe $W$ as in Theorem~\ref{sets:promise} and have the same $R$ and $W$ for sequences and trees.
\end{theorem}

Thus the answer to our question is yes for trees. Take $E$ to consist of $(3,4)$ and $(3,\infty)$. For $h\ge4$ we can always use $d=4$ in the second condition.

\begin{proof}
Let $J_j$ be the sentences with a tree of exactly $j$ lines and put $J_\infty=A$. As before $E(k,j)$ holds if and only if $J_j\setminus L_k$ is not computably enumerable. This gives the complexity bound. We need $3\le k<j$, and a test on all trees would work on $j$-line trees.

For condition 2 suppose $E(k,j)$ holds but $E(h,j)$ fails. Test whether $h$ lines suffice. If not, neither do $k$. Otherwise find a proof within $h$ lines by enumeration. We could then test whether $k$ lines suffice unless $R(k,h)$ holds. Thus $R(k,h)$ holds, so $E(k,d)$ for some $d\le h$ since $h$ is finite.

For the converse suppose we want $E(k,j)$ for finite $j$, and let $d$ be least with $E(k,d)$. Then
\[
             E(h,d)\text{ and }E(h,j)\qquad(k\le h<d)
\]
by applying the second condition twice. We will give the same sentences proofs of both lengths. For these sentences the answer will always be yes from bound $d$ on, but we can still use them at smaller bounds when the given proof must have exactly $j$ lines.

As in Theorem~\ref{sets:promise} write $x=\langle t,y\rangle$. For $t>0$ write $t=1+\langle d-4,z-d\rangle$ with $4\le d\le z$, and for $t=0$ put $d=z=\infty$. For row $i$ call $t$ admissible if
\[
         E(h,d),\ E(h,z),\ E(h,\infty)\quad\text{hold for every }h\in[i+3,d).
\]
Thus $E(k,j)$ holds precisely when for some $i$ and admissible $t$ we have $i+3\le k<d$ and $j\in\{d,z,\infty\}$. Indeed for finite $j$ use $i=k-3$ and the pair $d,j$ found above. For $j=\infty$ we can use any such finite pair if one exists. Otherwise the second condition gives $E(h,\infty)$ for all $h\ge k$, so use $t=0$.

In the table of axioms in Theorem~\ref{sets:promise} replace the second row by
\[
           \Box^{\ell-3}G_s\to Y_{i,x},\qquad
           \ell\in\{d,z\},\quad \ell<\infty,\quad s=|Y_{i,x}|.
\]
Use $H_s=\neg^s\exists v_0\,(v_0=v_0)$ so that $|G_s|>s$. Include every $t$ without testing admissibility. For proofs of at most a given length the count is unchanged since $d\le z$. The choice of $s$ keeps us from proving the minor in other ways in a short tree.

Indeed suppose $x\notin X_i$ and a tree of $j<|Y_{i,x}|$ lines proves $Y_{i,x}$. We claim $j\in\{d,z\}$. By the detachment step of the count, any formula of size greater than $j$ obtained by detachment in this tree belongs to $\mathcal R$ or is one of the $Y$'s. The last step must be a detachment. Its major cannot belong to $\mathcal R$, since the minor $H(Y_{i,x})$ has size greater than $j$ and its six initial negations exclude all three remaining possibilities in the count. Thus the major is an implication of size greater than $j$ outside $\mathcal R$, so it has to be an axiom leaf. Only the replacement row applies, since the third row costs more than $j$ lines.

Now $G_s$ and all its universal prefixes have size greater than $j$. None can be detached and only $G_s$ can be an axiom. Thus the minor takes exactly $\ell-2$ lines and $j=\ell$.

Consequently for $k<j$ $E(k,j)$ holds if and only if at least one of the following sets is undecidable.
\[
       B_{i,k,j}=\{x\in X_i:k<d,\ j\in\{d,z,\infty\}\},\qquad i+3\le k.
\]
For $j=\infty$ this is just \eqref{eq:cap}. For finite $j$ use the same proof. When $k<d$ and $j\in\{d,z\}$ we can supply a tree of exactly $j$ lines. When $k<d$ and $j\notin\{d,z\}$ a supplied tree already implies $x\in X_i$ if $|Y_{i,x}|>j$. For smaller formulas use the same finite tables as before.

Choose the $X_i$ as in Theorem~\ref{sets:promise}, using admissibility in place of goodness. If $E(k,j)$ is prescribed, fixing the corresponding admissible $t$ gives an undecidable set of $y$ for which $\langle t,y\rangle\in B_{i,k,j}$. Even for finite $j$ there may now be infinitely many $t$ to consider. But if $E(k,j)$ fails, the same witness to this failure works for every relevant $t$. In writing failure of admissibility as $\exists p\,\forall q\,\exists r\,P(i,t,p,q,r)$, let $p$ specify $(k,j)$ and a witness to the failure of $E(k,j)$. The predicate checks that $i+3\le k<d$ and $j\in\{d,z,\infty\}$. Thus $p$ need not specify which of $d,z,\infty$ failed the test. Write $y=\langle u,s\rangle$ as before. For the relevant $t$, all columns with $u\ge p$ or $u<t$ are full, leaving only finitely many initial segments to specify. This gives precisely $E$.

Finally the sets in \eqref{eq:cap} for sequences at finite $j$ are $\bigcup_{k<h\le j} B_{i,k,h}$. Each constituent can be recovered from the union by testing whether $h$ is one of the two lengths coded by $t$. Thus we obtain the same $R$ for both conventions. The argument for $W$ is unchanged.
\end{proof}

Let $e_r$ be the first undecidable $k$ when the given tree has exactly $k+r$ lines. Thus $e_1=c_1$, and for $r\ge1$ we have
\[
                        c_r=\min_{1\le t\le r}e_t.
\]
Indeed a tree of at most $k$ lines already answers yes. For the remaining lengths $k+t$, $1\le t\le r$, we can choose the algorithm by counting the lines. Conversely any algorithm for trees with at most $k+r$ lines works for each of these exact lengths. How much does knowing the $c_r$ tell us about the $e_r$?

\begin{corollary*}
Fix $a,b$ as in Corollary~\ref{sets:twothresholds}. We can prescribe $e_1,e_2,\ldots$ subject only to the following conditions.
\begin{enumerate}
\item Each $e_r$ is at least $b$ and the set of pairs $(r,k)$ with $e_r\le k$ is $\Pi^0_3$.
\item If $e_r=k<\infty$ and $0<s<r$, then either $c_s\le k$ or $e_{r-s}\le k+s$.
\end{enumerate}
\end{corollary*}

\begin{proof}
We have $e_r\le k$ if and only if $E(i,i+r)$ holds for some $i\le k$. A bounded union of uniformly $\Pi^0_3$ sets is $\Pi^0_3$, since in the complement we can choose one list of witnesses, one for each $i\le k$, before the universal quantifier. For $e_r=k<\infty$ apply the second condition of Theorem~\ref{sets:exact} to $E(k,k+r)$ at $h=k+s$. Either $R(k,k+s)$ or $E(k+s,k+r)$ holds, as required.

Conversely let $E(k,\infty)$ hold exactly when $k\ge b$ and put
\[
              E(k,k+r)\quad\Longleftrightarrow\quad e_r\le k
                       \qquad(r\ge1).
\]
Set $E(k,j)$ false for $j\le k$. Suppose $e_r\le k$ and $0<s<r$. Apply the second condition of the corollary at $e_r$. Either $e_t\le e_r\le k$ for some $t\le s$ or $e_{r-s}\le e_r+s\le k+s$. Hence $E(k,k+t)$ in the first case and $E(k+s,k+r)$ in the second. For $j=\infty$ the condition follows from $E(h,\infty)$ for all $h\ge k\ge b$. Choose $W$ as in Corollary~\ref{sets:twothresholds} and apply Theorem~\ref{sets:exact}.
\end{proof}

For example, suppose $a=b=3$ and $c_r=3$ for every $r\ge1$. Let $I$ be any $\Pi^0_3$ set of positive integers containing 1. We can have $e_r=3$ for $r\in I$ and $e_r=\infty$ otherwise, since $c_s=3$ always gives the first alternative. Taking $I=\{1\}$, we cannot decide whether a given four-line tree can be shortened to three lines. Yet for each fixed $r\ge2$ and each fixed $k$ we can decide whether a given $(k+r)$-line tree can be shortened to at most $k$ lines.

\subsection*{Finite lists of schemata}
\pdfbookmark[2]{Finite lists of schemata}{changing-finite-schemata}

What if we require a finite list of schemata? We first allow the rules to vary, and in Appendix~\ref{sets:rules} we keep modus ponens and generalization.

We allow a finite list of axiom schemata and inference rules as in Parikh \cite[Section 2]{P}. We use term and formula variables in schemata, including ordinary free substitution of a given term for a specified variable in a formula. We require decidable recognition of axioms and of rule applications when the premises and conclusion are given. The language is finite. A term or a formula on one line can be arbitrarily long. In particular, we make no requirement that a proof of a sentence consist entirely of sentences.

For example, an added axiom might be a sentence with a two-line proof. We can then replace it by its proof at a cost of at most one extra line in any sequence proof. Thus if $\Pp'$ is the new system,
\[
                  L^{\rm seq}_k(\Pp)\subseteq L^{\rm seq}_k(\Pp')\subseteq L^{\rm seq}_{k+1}(\Pp).
\]
How far apart can $k_0(\Pp)$ and $k_0(\Pp')$ be?

In Appendix~\ref{sets:base} we use only unary and binary rules.

\begin{theorem}\label{sets:one}
For any $a,b\in\{3,4,\ldots\}\cup\{\infty\}$ there is a proof system with first undecidable bound $a$ in which adding one theorem as an axiom changes the first undecidable bound to $b$. The added axiom has a two-line proof. Every value in $\{2,3,\ldots\}\cup\{\infty\}$ occurs as a first undecidable bound.
\end{theorem}

In fact we can prescribe the two sets of undecidable bounds. Recall that a set is $\Sigma^0_3$ if membership can be written as $\exists p\,\forall q\,\exists r\,R(n,p,q,r)$ with $R$ computable. A set is $\Pi^0_3$ if its complement is $\Sigma^0_3$.

\begin{theorem}\label{sets:all}
With finite lists of axiom and rule schemata as above, the possible sets $\Spec(\Pp)$ are exactly the $\Pi^0_3$ subsets of $\{2,3,\ldots\}$.
\end{theorem}

\begin{theorem}\label{sets:two}
There is a single proof system $\Hh$ with $\Spec(\Hh)=\varnothing$ having the following property. Given any two $\Pi^0_3$ subsets $I,J$ of $\{3,4,\ldots\}$, there are two sentences $A,B$, each with a two-line proof in $\Hh$, such that
\[
               \Spec(\Hh+A)=I,\qquad \Spec(\Hh+A+B)=J.
\]
\end{theorem}

The examples for these three theorems prove precisely the formulas true in the one-element structure in the language $0,S,+,\cdot,=$. The same constructions work for sequences and trees. In particular the difficulty can occur even when deciding theoremhood amounts to evaluating a propositional formula with every atom true.

We prove necessity in Theorem~\ref{sets:all} below. In Appendix~\ref{sets:base} we use the next two lemmas to prove Theorem~\ref{sets:two}. We finish the proofs of Theorems~\ref{sets:one} and~\ref{sets:all} just after Theorem~\ref{sets:change}.

\subsection*{Undecidable rows of a computably enumerable relation}
\pdfbookmark[2]{Undecidable rows of a computably enumerable relation}{changing-undecidable-3716}

\phantomsection\label{sets:pi-three}Since each $L_k$ is computably enumerable uniformly in $k$, the condition that $L_k$ be decidable is $\Sigma^0_3$. Indeed there must exist a program enumerating a second set such that for every sentence and every stage there is a later stage by which the sentence has appeared in exactly one of the two enumerations. Also $L_1$ is decidable by hypothesis. This proves the necessary condition in Theorem~\ref{sets:all}.

Fix a standard numbering of programs in which inserting a numerical parameter in a program is primitive recursive. Write $V(e,i,x)$ if program $e$ halts on input $(i,x)$. Thus varying $e$ gives all computably enumerable binary relations.

\begin{lemma}\label{sets:index}
As $e$ varies, the sets
\[
         \{i:\{x:V(e,i,x)\}\text{ is undecidable}\}
\]
range over all $\Pi^0_3$ sets.
\end{lemma}

\begin{proof}
The result follows from Rogers's theorem that the index set of the computable sets is $\Sigma^0_3$-complete \cite[Corollary~4.3.6]{So}. We include a proof. We have already proved one direction. Given a $\Pi^0_3$ set $I$, write
\[
 i\notin I\quad\Longleftrightarrow\quad
       \exists p\,\forall q\,\exists r\,R(i,p,q,r)
\]
with $R$ computable. Fix a computably enumerable undecidable set $K$. For each $i$ let
\[
 W_i=\{(j,s): j\in K\text{ or }(\exists p\le j)(\forall q<s)(\exists r)\,R(i,p,q,r)\}.
\]
These sets are uniformly computably enumerable. Think of the pairs with first coordinate $j$ as column $j$. Each column is an initial segment, possibly the entire column.

If $i\notin I$, take $p$ as in the first display. Every column from $p$ on is full. Since each of the finitely many earlier columns is decidable, $W_i$ is decidable.

If $i\in I$, column $j$ is full exactly when $j\in K$. Indeed, if $j\notin K$, take $s$ larger than a counterexample $q$ for each $p\le j$. Then $(j,s)\notin W_i$. Thus a decision procedure for $W_i$ would let us enumerate the complement of $K$, a contradiction. Code pairs by natural numbers and take $e$ for the relation $x\in W_i$.
\end{proof}

\subsection*{Common instances of two schemata}
\pdfbookmark[2]{Common instances of two schemata}{changing-common-5697}

What makes the construction possible is that we can recognize an instance of either of two schemata, but we cannot always decide whether they have a common instance with certain prescribed terms. We give the details since the distinction between these two questions is important here.

We need just $0,S,+$ to write the patterns. Here $\langle s,t\rangle$ denotes the term $s+t$ rather than a numerical code. Write $\num n=S^n0$. In a schema, a term can contain variables. All equalities between expressions in the next proof are syntactic.

\begin{lemma}\label{sets:pattern}
There are two formula schemata, one with set of instances $\mathcal C$ and the other of the form $P(u,v,w,\mathbf z)$. Here $\mathbf z$ is a tuple of auxiliary terms. For all terms $u,v,w$ we have
\[
    (\exists\mathbf z)\ P(u,v,w,\mathbf z)\in\mathcal C
 \quad\Longleftrightarrow\quad
  (u,v,w)=(\num e,\num i,\num x)\text{ for some }e,i,x\text{ with } V(e,i,x).
\]
The parameters of $P$ are terms, all of which can be read off from any instance. Membership in both schemata is decidable.
\end{lemma}

\begin{proof}
By the Davis--Putnam--Robinson--Matiyasevich theorem \cite{Mat}, $V$ is given by a fixed finite system of additions, multiplications, constants and equalities with existentially quantified auxiliary numbers. To express this system by term equations allowing substitution we use the construction of Kraj\'i\v cek and Pudl\'ak \cite[Theorem~4.1]{KP}. Fix three different variable names $a,b,c$. Represent a number $n$ by $X=S^na$. To require that $X$ have this form use
\[
                       X[Sa/a]=SX.
\]
Indeed, after cancelling the initial $S$'s we must have $a$. Substituting $0$ for $a$ now gives $\num n$, which we equate to the corresponding input term for each of the three inputs. Addition is immediate since $(S^ya)[S^xa/a]=S^{x+y}a$.

To express $xy=z$, let $X=S^xa$, $Y=S^ya$, $Z=S^za$ and apply the substitutions from left to right in
\[
 D(L)=L[X/a][Sb/b][\langle\langle a,b\rangle,c\rangle/c].
\]
We use one auxiliary term $L$ and the equation
\[
                 D(L)=\langle\langle Z,Y[b/a]\rangle,L\rangle.
\]
Follow the right branches of $L$ until reaching a term which is not a pair. This term becomes a pair under $D$, so it must be $c$. Moreover $D$ takes each term on this path except the first to the preceding term. Thus $L=D^m(c)$ for some $m\ge0$. The first entry of $D^{m+1}(c)$ is $\langle S^{xm}a,S^mb\rangle$. Hence $m=y$ and $z=xy$. Conversely $D^y(c)$ works.

It remains to put the equations into the two schemata. Introducing names for intermediate terms, we can take every equation to have the form $U=U'$ or $U[r/d]=U'$ for a fixed variable name $d$. Write $Z(t)$ for the formula $t=0$. Use a tuple of formulas, i.e., a conjunction with fixed parentheses. Begin both tuples with one $Z(t)$ for each term parameter, including the three inputs. In $P$ each occurrence of a parameter must have the same value. In $\mathcal C$ the initial fields are arbitrary and independent. For each equation append the following fields, taking fresh parameters in the last column for each row.
\[
\begin{array}{c|c|c}
 \text{equation}& P&\mathcal C\\ \hline
 U=U'&Z(U),Z(U')& Z(t),Z(t)\\
 U[r/d]=U'&Z(r),Z(U),Z(U')& Z(t),F,F[t/d]
\end{array}
\]
Here $F$ is a formula, and the substitution must be free. We can read $t$ and $F$ before testing the last field. In a common instance $F$ is an equality with no quantifier, so the test is exactly the required term substitution. This proves the lemma.
\end{proof}

\subsection*{The three-line problem for Kleene's postulates with an extra schema}
\pdfbookmark[2]{The three-line problem for Kleene's postulates with an extra schema}{changing-the-9111}\label{sets:tautology}

Write $\num n=S^n0$ and $Z(t)=(t=0)$. For any computably enumerable set $X$ there are two schemata of conjunctions such that, writing $P(x,\mathbf y)$ for the first and $\mathcal C$ for the set of instances of the second,
\[
       (\exists\mathbf y)\ P(\num n,\mathbf y)\in\mathcal C
              \quad\Longleftrightarrow\quad n\in X.
\]
The term parameters $x,\mathbf y$ can be read off from each instance of $P$. This follows from the construction of Kraj\'i\v cek and Pudl\'ak \cite[Theorem~4.1]{KP}. In Lemma~\ref{sets:pattern} fix the first two arguments of $P$ to select the set $X$.

\begin{proof}[Proof of Theorem~\ref{three}]
Take $X$ computably enumerable and undecidable. Put $p=(0=0)$ and let
\[
       U=P(x,\mathbf y)\land(p\land p),\qquad
       U'=C\land(p\land p)\qquad(C\in\mathcal C).
\]
\phantomsection\label{sets:newaxiom}Put $T(x)=\neg\neg(Z(x)\to Z(x))$. Add just
\[
                   \big(U\to(p\to U')\big)\to T(x).
\]
This is a tautology. We can check its parameters directly. Permutations fixing $a,b,c$ preserve the schema. In at most two lines we can only use an axiom or apply 9 or 12 once to an axiom, since detachment requires two distinct premises. In either unary rule the conclusion gives the premise.

If $U=U'$, the antecedent is an instance of 1a and we get $T(x)$ in three lines. Conversely suppose we prove $T(\num n)$ in at most three lines. It is no axiom, and neither 9 nor 12 can give it. Thus the last step is a detachment. Both premises must be axioms. Indeed a unary consequence of the first axiom is too large to be its minor. To be the major it would need that axiom as antecedent. But its antecedent is either a proper subformula of the axiom or existential, and no axiom is existential.

Among Kleene's postulates \cite[pp.~82--83]{K} only 4, 8, 10 and 13 could give this consequent. For 4 and 13 we would need a conjunctive axiom, for 10 a universal axiom and for 8 an axiom beginning with four negations. There are none.

Thus $U\to(p\to U')$ must be an axiom. Only 1a is possible. Indeed both conjuncts of $U$ are conjunctions, excluding 4 and 13, and the right conjunct of $U'$ is not $p$, excluding 3. The remaining schemata have the wrong antecedent or consequent. Thus we need $U=U'$, possible for $x=\num n$ exactly when $n\in X$.
\end{proof}

\section{Adding a theorem as an axiom}\label{sets:base}\thispagestyle{sharedappendixpage}

We prove Theorem~\ref{sets:two}. Start with a proof system in which every fixed bound is decidable. How can adding two theorems as axioms, one at a time, give two prescribed sets of undecidable bounds? The first axiom will let us test one program at all the bounds $i+3$. The second will let us test another program and at the same time give us short proofs of all the sentences used for the first test.

Take as our theorems the formulas true in the one-element structure for $0,S,+,\cdot,=$. Every equality is true and quantifying a formula does not change its value. Write $Z(t)$ for $t=0$ and $\num i$ for $S^i0$.

Here is one proof system for this theory. Start with $Z(0)$ and $Z(d)$ for each variable $d$. From $Z(t)$ infer $Z(St)$. From $Z(s),Z(t)$ infer $Z(s+t)$ or $Z(s\cdot t)$. Write
\[
        J_+(F)=(0=0\to F),\qquad J_-(F)=(S0=0\to\neg F).
\]
Thus $J_+(F)$ is true exactly when $F$ is true, and $J_-(F)$ exactly when $F$ is false. From $Z(s),Z(t)$ infer $J_+(s=t)$. Use one rule for each row of each truth table, taking both signed premises for a binary connective. For example, from $J_+(F),J_-(G)$ infer $J_-(F\to G)$. Use both signs for negation and preserve the sign under either quantifier. Finally, from $J_+(F)$ infer $F$. These rules prove exactly the required formulas by induction on terms and formulas.

Call these the ordinary rules. At any fixed length the ordinary proofs give only finitely many formulas up to renaming variables. Indeed there are finitely many choices for each line up to renaming the variables not yet used. Also the nesting depth of $S$ in any term on line $j$ is at most $j$, by induction on the rules.

We will use a chain of $i+1$ lines to count off $i$ and then have two lines left to test the program. We add rules for five kinds of formulas
\[
         W(j,x,C),\qquad \delta_0(v),\quad\delta_1(v),
               \qquad D_0(j,x),\quad D_1(j,x).
\]
Here $C$ is a formula and the other arguments are terms. Put $2,4,6,8,10$ negations respectively in front of $H\to H$. For $W$ take $H=Z(j)\land(Z(x)\land C)$, for $\delta_r$ take $H=Z(v)$ and for $D_r$ take $H=Z(j)\land Z(x)$. All five kinds are true. None can be a premise of an ordinary rule.

Add the axiom schema and rules
\[
    W(0,x,C)\quad(C\in\mathcal C),\qquad
    \frac{W(j,x,C)}{W(Sj,x,C)},\qquad
    \frac{Z(0)}{\delta_r(v)}\quad(r=0,1).
\]
The set $\mathcal C$ in Lemma~\ref{sets:pattern} is nonempty. For instance, take all its term parameters to be $0$ and all its formula parameters to be $0=0$. Thus we can get $W(\num i,x,C)$ for any $x$ and some $C\in\mathcal C$ in $i+1$ lines.

There are two ways to finish the proof of $D_r(j,x)$ for $r=0,1$.
\[
   \frac{W(j,x,C)\qquad Z(S0)}{D_r(j,x)}
   \qquad\qquad
   \frac{W(j,x,P(v,j,x,\mathbf z))\qquad\delta_r(v)}{D_r(j,x)} .
\]
The first rule gives $D_r(\num i,x)$ for every $x$ in $i+4$ lines. We pay $i+1$ for $W$, two for $Z(S0)$ and one for the conclusion. The second rule saves a line if $\delta_r(v)$ is an axiom and the required instance exists. We add one more rule
\[
                \frac{W(j,x,C)\qquad\delta_1(v)}{D_0(j,x)}.
\]
Adding $\delta_1(v)$ as an axiom therefore gives every $D_0(\num i,x)$ in $i+3$ lines. This completes the description of $\Hh$. Recognition of each rule is decidable since all the parameters of $P$ are visible in the premise.

Let $A=\delta_0(\num e)$ and $B=\delta_1(\num f)$. Fix a bound $k$. What could give undecidability in $\Hh$, $\Hh+A$ or $\Hh+A+B$? We need only look at the rule with $P(v,j,x,\mathbf z)$ in its premise.

First put aside the ordinary proofs. We can do the same for a chain starting with an ordinary proof of $W(j,x,C)$. Along the chain we put at most $k$ more $S$'s in front of $j$ and leave $x,C$ unchanged. Thus there are only finitely many possible $W$ and $D_r$ formulas from these chains up to renaming. Keep the three names $a,b,c$ in Lemma~\ref{sets:pattern} fixed. We can recognize each class by comparing occurrences of variable names, and proof existence is constant on it. In particular there are only finitely many such sentences $D_r(j,x)$ since both terms must be closed. We use this finiteness only for each fixed $k$.

All remaining $W$ lines come from the axiom schema. They have exactly the form $W(\num i,x,C)$ with $C\in\mathcal C$, and cost $i+1$ lines along this chain. The $\delta_r(v)$ lines are available for all $v$ at length two and are easily tested at length one. The two premises of a final rule require separate lines even for sequences. In fact the entire chain leading to $W$ consists of $W$ formulas, none of which can be a premise of an ordinary rule or help derive $\delta_r(v)$. No conclusion $D_r$ can be used as a premise.

Consequently for $i+4\le k$ all $D_r(\num i,x)$ are available, and for $i+3>k$ none arise by these chains. At $k=i+3$ the following table gives the possible closed $x$ from these chains.
\[
\begin{array}{c|cc}
 &D_0(\num i,x)&D_1(\num i,x)\\ \hline
 \Hh &\varnothing&\varnothing\\
 \Hh+A&\{\num n:V(e,i,n)\}&\varnothing\\
 \Hh+A+B&\text{all closed terms}&\{\num n:V(f,i,n)\}
\end{array}
\]
Indeed the second premise must be an axiom. With just $A$ added we need $C=P(\num e,\num i,x,\mathbf z)\in\mathcal C$, so Lemma~\ref{sets:pattern} gives the middle row. With $B$ added too, we can omit this test for $D_0$ and have the corresponding test with $f$ for $D_1$. The table is the same for both conventions.

Adding or deleting finitely many sentences preserves decidability. Thus $L_k(\Hh)$ is decidable for each $k$, and at $k=i+3$ we have undecidability in $\Hh+A$ and $\Hh+A+B$ exactly when the sets $\{n:V(e,i,n)\}$ and $\{n:V(f,i,n)\}$, respectively, are undecidable. Below three lines all three problems are decidable. Apply Lemma~\ref{sets:index} to $\{i:i+3\in I\}$ and $\{i:i+3\in J\}$. This proves Theorem~\ref{sets:two}.

\subsection*{Proofs with two lines}
\pdfbookmark[2]{Proofs with two lines}{base-proofs-5126}

Why did Theorem~\ref{sets:two} start at three lines? What can happen at two?

\begin{theorem}\label{sets:change}
Let $I,J$ be $\Pi^0_3$ subsets of $\{2,3,\ldots\}$. Allow finite lists of axiom and rule schemata as in Appendix~\ref{sets:changing}. There is a proof system $\Pp$ with $\Spec(\Pp)=I$ and a sentence $B$ with a two-line proof such that $\Spec(\Pp+B)=J$ if and only if
\[
                         2\in J\quad\Longrightarrow\quad 2\in I.
\]
\end{theorem}

\begin{proof}
Suppose $L_2(\Pp)$ is decidable. Besides the old conclusions and $B$ itself we need only test for an inference with all premises equal to $B$. In a tree the inference must be unary. There are finitely many rules and each test is decidable.

For the converse start with the two systems $\Hh+A$ and $\Hh+A+B$ from Theorem~\ref{sets:two} for $I\setminus\{2\},J\setminus\{2\}$. If $2\notin I$ we are done. Otherwise put $D(x)=\neg^{12}(Z(x)\to Z(x))$. Take $h$ such that $\{n:V(h,0,n)\}$ is undecidable. Include the following two rules in both systems.
\[
       \frac{W(0,x,P(\num h,0,x,\mathbf z))}{D(x)}
               \qquad\qquad \frac{Z(S0)}{D(x)}
\]
At two lines the $W$ premise must be an axiom. Thus by Lemma~\ref{sets:pattern} the first rule gives exactly the $D(\num n)$ for $V(h,0,n)$. At three lines the second gives every $D(x)$. If $2\notin J$ include also, in both systems, the rule
\[
                         \frac{\delta_1(v)}{D(x)}.
\]
This gives all $D(x)$ at two lines just when $B$ is added. No $D(x)$ is a premise of any rule, so all the other tests are unchanged.
\end{proof}

Taking $I=J$ proves the remaining direction of Theorem~\ref{sets:all}. Taking singletons or the empty set proves Theorem~\ref{sets:one}. In particular we can have undecidability for just one value of $k$, however large.

\subsection*{Uniform decidability}
\pdfbookmark[2]{Uniform decidability}{base-uniform-6983}

Parikh's question takes $k$ as part of the input. For which proof systems does decidability for each $k$ give a single algorithm taking $k$ and the sentence as inputs? The distinction already arises among the systems $\Hh+A$.

\begin{corollary}\label{sets:decidable-each}
There is a proof system with $k_0=\infty$ for which the problem with $k$ as part of the input is undecidable, even when a proof of length $k+1$ is given.
\end{corollary}

\begin{proof}
Take $V(e,i,n)$ to mean $i\in K$, independently of $n$, with $K$ computably enumerable and undecidable. Each row is empty or full. Thus $\Hh+\delta_0(\num e)$ has $k_0=\infty$.

Given $i$, put $k=i+3$ and take $x=\num{k+1}$. The depth bound on $S$ excludes $x$ from every ordinary proof of at most $k$ lines. A chain starting with an ordinary $W$ cannot introduce $x$ in its second argument either. Thus the table gives
\[
       D_0(\num i,\num{k+1})\in L_k
                  \quad\Longleftrightarrow\quad i\in K .
\]
The rule with premise $Z(S0)$ gives a proof of length $k+1$ effectively in every case.
\end{proof}

\section{Modus ponens and generalization}\label{sets:rules}\thispagestyle{sharedappendixpage}

We now fix the rules
\[
             \frac{F\qquad F\to G}{G},\qquad \frac{F}{\forall x\,F}.
\]
We start with the language $0,S,+,\cdot,=$ and vary the finite list of axiom schemata. We require decidable axiom membership. Each schema may specify finitely many variable names. Permuting all other names preserves the axioms. Later we change the language and finally drop the condition on names.

\begin{theorem}\label{sets:mp}
With these two rules the possible sets $\Spec$ are exactly the $\Pi^0_3$ subsets of $\{3,4,\ldots\}$. Given two such sets $I,J$, the following are equivalent.
\begin{enumerate}
\item There is a presentation $\Pp$ with $\Spec(\Pp)=I$ and a sentence $B$ with a two-line proof such that $\Spec(\Pp+B)=J$.
\item $J\cap\{3,4\}\subseteq I$.
\end{enumerate}
If we add one schema of theorems with two-line proofs, every pair $I,J$ is possible. We can prescribe the set of theorems to be that of any theory in this language with a finite schematic basis containing postulates 1a, 1b and 7 of Appendix~\ref{seq:system} and having a primitive recursive axiom test. This includes Peano arithmetic and first-order logic with equality. In each construction the same presentation works for sequences and trees.
\end{theorem}

In particular, if $a,b\in\{3,4,\ldots\}\cup\{\infty\}$, we can go from $k_0=a$ to $k_0=b$ by adding one sentence with a two-line proof if and only if
\[
                          a\le b\quad\text{or}\quad b\ge5.
\]
Indeed we can take $I$ to consist of $a$ and $J$ to consist of $b$, omitting $\infty$ in either case and including $b$ in $I$ if $b\le4$. Thus starting with a suitable presentation of Peano arithmetic in which every fixed bound is decidable, we can make the first undecidable bound five by adding a single axiom with a two-line proof. We cannot do this with four in place of five.

The necessary condition follows from Corollary~\ref{eq:transfer}. We prove sufficiency on pp.~\pageref{sets:startconstruction}--\pageref{sets:endconstruction}.

\subsection*{A presentation of Peano arithmetic}
\pdfbookmark[2]{A presentation of Peano arithmetic}{rules-a-1842}\label{sets:startconstruction}

How can we keep all the theorems of a given theory without letting its axioms give us short proofs of the test sentences? We can require that to use an ordinary axiom we first have to build it one symbol at a time.

Start with a finite schematic basis for Peano arithmetic with the two given rules. For example, use Kleene's postulates \cite{K} with 9 and 12 replaced by generalization and the schemata
\[
 \forall x(F\to G)\to(F\to\forall x\,G),\qquad
 \forall x(F\to G)\to(\exists x\,F\to G),
\]
with the same restrictions on free variables. Generalization and these schemata give 9 and 12 immediately. Conversely one obtains generalization by introducing a closed theorem as antecedent, applying 9 and detaching. For the two schemata put $Q=\forall x(F\to G)$. From 10 obtain $Q\to(F\to G)$. Rewrite this by propositional logic as $(Q\land F)\to G$ or as $F\to(Q\to G)$, apply 9 or 12 respectively and rearrange. For first-order logic replace the arithmetic axioms by $x=x$, $x=y\to(x=z\to y=z)$ and the congruence axioms for each argument of $S,+,\cdot$.

Here is all we use from the basis. Postulates 1a and 1b give $H\to H$. Given a theorem $G$, postulate 1a gives $F\to G$ for any $F$. Taking $F=\neg G$ and using $\neg G\to\neg G$ in postulate 7 gives $\neg\neg G$. Thus if we put any even number of negations in front of $H\to H$, the resulting formula is a theorem, and so is any implication with that consequent. We need no assumption of consistency.

As before we distinguish kinds of formulas by using different positive even numbers of negations in front of $H\to H$. Put $p=(0=0)$ and $M(H)=\neg\neg(H\to H)$. In place of the ordinary axioms $F$ take
\[
                        M(p),\qquad M(F\land p)\to F.
\]
To obtain $M(F\land p)$ use a stack of formulas, written as a right-associated conjunction ending in $p$. Write a term $t$ on the stack as $t=t$. For each of the following operations taking a stack $H$ to $H'$ use the axiom schema $M(H)\to M(H')$.
\begin{itemize}
\item Put $0$ or a variable on top.
\item Replace a term on top by its successor. Replace the top two terms $s,t$ by $s+t$, $s\cdot t$ or the formula $s=t$.
\item Negate or quantify the top formula, or combine the top two formulas by a binary connective.
\end{itemize}
For example, for addition we use
\[
 M((s=s)\land((t=t)\land H))\to
 M(((s+t)=(s+t))\land H).
\]
The unused part $H$ of the stack can be any formula. We can put any formula on the stack by building its parts in reverse order. An entry $t=t$ can also be used as a formula. This causes no problem since every $M(H)$ is a tautology. Writing each term twice ensures that each operation increases the size by at most a constant. Thus all the ordinary axioms can be proved. All the other schemata in the proof of Theorem~\ref{sets:mp} are theorems of first-order logic.

Already this gives a presentation of Peano arithmetic in which we can decide the proof problem with $k$ as part of the input. Why can't a very long axiom give a very short proof? To detach from this axiom we need almost as long a formula as minor premise.

Count one symbol for each variable, constant, function or predicate sign, connective and quantifier with its variable. Write $s(F)$ or $|F|$ for this size. Then $s(M(p))=9$. A stack operation increases the size of $H$ by at most four and hence that of $M(H)$ by at most eight. Thus every implication axiom $A\to B$ has $A$ of the form $M(H)$ and $s(B)\le s(A)+8$.

Line $i$ of a proof sequence has size at most $9i$ unless it is an implication axiom with zero or more universal quantifiers prefixed. Indeed generalization preserves the assertion. At a detachment with major premise $A\to B$, if this implication is not an axiom it has size at most $9(i-1)$ by induction, and both $A$ and $B$ are smaller. If it is an axiom, the minor premise $M(H)$ cannot be an exception, so $s(B)\le9(i-1)+8$. In either case the whole implication has size at most $18(i-1)+9$.

In a proof of $F$ with at most $k$ lines discard unused lines. Every line is a premise of a detachment or leads by generalizations to such a premise or to $F$, allowing zero generalizations. Thus every line has size at most $\max\{18k,s(F)\}$. We can use the same estimate for trees by listing the lines in proof order. Fix the variable names in $F$ and the schemata. At most $k\max\{18k,s(F)\}$ other names occur. By a permutation we may take the first available ones. This gives a finite search.

The argument applies to any finite schematic presentation extending first-order logic in this language with the same rules and decidable axiom recognition. We may include 1a, 1b and 7 in the original basis since all their instances are theorems. The original axioms $F$ enter the new presentation through the implications $M(F\land p)\to F$.

\subsection*{Additional axiom schemata}
\pdfbookmark[2]{Additional axiom schemata}{rules-additional-4671}

Write $[s,t]$ for the term $s+t$. We use Lemma~\ref{sets:pattern} with this pairing, with inputs $s,z,u,v$ for $e,n,x,\epsilon$ and with the relation
\[
                 V(e,3+2n+\epsilon,x).
\]
The proof is unchanged. Write $P_\epsilon(s,z,u,\mathbf y)$ for the pattern $P$ of Lemma~\ref{sets:pattern} with $v=\num\epsilon$, where $\epsilon=0,1$. Put two extra fields at the start of each tuple. In $\mathcal C$ take $Z(t),Z(t')$ with $t,t'$ arbitrary and in $P_\epsilon$ take $Z(S0),Z(u)$. This lets us choose a particular $C(u)\in\mathcal C$ which can never be an instance of either $P_\epsilon$. Use $Z(0),Z(u)$ in the two extra fields and zeros and $0=0$ for all remaining parameters.

Let $\Box F=\forall v_0\,F$ for a fixed variable $v_0$. Put
\[
\begin{aligned}
 R(i,z,W)&=\neg^d(H\to H),& H&=((i=z)\land W),\\
 D(i,z,W)&=\Box R(i,z,W),& D_i&=D(i,0,C(0)).
\end{aligned}
\]
Here $i,z$ are terms. Take the schemata
\[
     R(i,0,W),\qquad D_i\to D(i,S0,W),\qquad
     D(i,Sz,W)\to D(i,SSz,W).
\]
In the first two schemata $W$ ranges over $\mathcal C$. In the third it is any formula. The first step lets us choose $W$, and each subsequent step keeps it unchanged. Each $D_i$ has a two-line proof.

For $i=[s,l]$ let $T_\epsilon(i,z,u)$ be the formula obtained by putting $t_\epsilon$ negations in front of $H'\to H'$, where $H'=((i=z)\land(u=0))$. Take $d=4$, $t_0=6$, $t_1=8$ and two negations in $M$. Add the following five schemata for each $\epsilon=0,1$. In the last two rows use both choices of consequent, with $w$ any variable and $b$ any term.
\[
\begin{array}{rcl}
 \Box^\epsilon D(i,z,P_\epsilon(s,z,u,\mathbf y))&\to&T_\epsilon(i,z,u),\\
 \Box^\epsilon D_{[b,i]}&\to&T_\epsilon(i,0,u)\quad\text{or}\quad\forall w\,T_\epsilon(i,0,u),\\
 \Box^\epsilon D([b,i],Sz,C(u))&\to&T_\epsilon(i,Sz,u)\quad\text{or}\quad\forall w\,T_\epsilon(i,Sz,u).
\end{array}
\]
Call these the three rows for $T_\epsilon$. Why include the universal generalizations in the last two? Otherwise a short proof obtained from the first row could still save a line at the next bound by generalization.

This finishes the list. We will consider two ways of enlarging it at a fixed closed term $i=[\num e,l]$. We can add just the sentence $D_i$ or the schema $D(i,0,W)$ for $W\in\mathcal C$. All these formulas already have two-line proofs.

\subsection*{Counting the lines}
\pdfbookmark[2]{Counting the lines}{rules-counting-7028}

Make finitely many such additions. Write $A$ for the indices $i$ at which we have added $D_i$, including the set $G$ of indices where we added the whole schema. Write $B$ for the set of indices $i$ such that $[b,i]\in A$ for some $b$. Define
\[
 a_n(i)=
 \begin{cases}
 {\bf1}_{i\notin G}&n=0,\\
 {\bf1}_{i\notin A}&n>0,
 \end{cases}
 \qquad b(i)={\bf1}_{i\notin B}.
\]
\phantomsection\label{mp:costs}Let $k=3+2n+\epsilon$. There are two costs to consider for $T_\epsilon(i,\num n,u)$, where $i=[s,l]$.
\[
\begin{array}{ll}
 k+b(i)&\text{always},\\
 k+a_n(i)&\text{if } s=\num e,\ u=\num x\text{ and } V(e,k,x).
\end{array}
\]
To see the first cost, start with $D_{[b,i]}$, taking $[b,i]\in A$ if possible. This costs $1+b(i)$. Use $n$ detachments to reach the required numeral, taking $W=C(u)$ on the first step if $n>0$. This costs $2n$ lines. Use $\epsilon$ generalizations and finish with a detachment from one of the last two rows.

For the second cost take $W=P_\epsilon(s,\num n,u,\mathbf y)\in\mathcal C$. If $n>0$, the first detachment from $D_i$ lets us choose $W$. If $n=0$ we need $D(i,0,W)$ itself, and $W\ne C(0)$ since the two formulas have different first fields $Z(S0)$ and $Z(0)$. This explains the difference between $A$ and $G$. Finish with the first row. For a prefix of $h$ universal quantifiers the two costs increase by $\max(0,h-1)$ and $h$ respectively.

Fix a bound $j$. We claim that the two costs determine whether $j$ lines suffice whenever the target has more than $cj$ symbols. Use the symbol count above. Let $c$ be at least the size of $M(p)$ and large enough that each of the following increases the size by at most $c$.
\begin{itemize}
\item Generalization and each stack operation.
\item Going from $D(i,Sz,W)$ to $D(i,SSz,W)$.
\item Going from the minor premise to the conclusion in the first or third row for $T_\epsilon$.
\end{itemize}
Such a constant exists since the minor premise in either row already contains all the occurrences of the terms needed in the conclusion. We have imposed no such requirement on the first step from $D_i$ or on the second row.

Call a line large if its size exceeds $c$ times its line number in a sequence, or $c$ times the number of lines in its subtree. We have two useful facts.
\begin{enumerate}
\item No $M(H)$ is large.
\item Every large implication is an axiom.
\end{enumerate}
Prove both by induction. Generalization gives neither form. In a detachment with a large conclusion the implication is even larger, so by induction it is an axiom. The only such axioms which can give an implication are $M(F\land p)\to F$, which would require a large $M(F\land p)$. These axioms and the stack operations are also the only possibilities for giving a large $M(H)$, and either requires an earlier large formula of the same kind.

Now consider a proof with at most $j$ lines and last formula of size greater than $cj$. Trace backwards from the last line. Passing back through generalization preserves largeness. At every large conclusion of a detachment we have to use an axiom as implication and we cannot use $M(F\land p)\to F$.

In particular a large $R(i,z,W)$ must be an axiom, so $z=0$ and $W\in\mathcal C$. A large $D(i,0,W)$ must be an axiom or a generalization of such an $R$. For $z\ne0$ a large $D(i,z,W)$ can only come by one of the two steps increasing $z$. Except at the first step the preceding $D$ must still be large. Thus $z=\num n$ for some $n>0$, $W\in\mathcal C$, and we need $n$ steps from $D_i$. This gives cost $1+{\bf1}_{i\notin A}+2n$. An additional universal prefix costs one line per quantifier since each of the steps gives exactly one initial quantifier.

For a large $T_\epsilon$ with any universal prefix, the only possibilities after removing final generalizations are the three rows for $T_\epsilon$. In the first and third rows the minor premise is large. In particular the first row forces $P_\epsilon(s,z,u,\mathbf y)\in\mathcal C$, giving exactly the stated condition by Lemma~\ref{sets:pattern}. The second row needs only $\Box^\epsilon D_{[b,i]}$. This accounts for the two costs. Apart from the $D$ and $T_\epsilon$ formulas and their universal generalizations, every large conclusion is an axiom or a generalization of one.

In a sequence we have to check that we can charge two lines for each detachment. The successive implications used to increase $z$ are distinct and differ from the final implication. The conclusions on the trace differ by the term $z$, the number of negations or the number of initial quantifiers. None is an implication. There remains only the cost of a possibly small $D_i$ at the first step or $\Box^\epsilon D_{[b,i]}$ in the second row. We charge at most three lines for this premise. Where do we find them?

If the proof used any $M(F\land p)\to F$ to detach $F$, the first such use already required $M(p)$, a stack instruction and the first nonempty stack, all disjoint from our trace. Otherwise all implications are axioms, and the indicated premise can only come from the corresponding $R$ or an added axiom by generalizations. These lines are again disjoint from the trace. The count follows for sequences and trees.

What if the last formula has size at most $cj$? Earlier we bounded every line of a proof. Here we have a bound only for the last line. But up to permutations fixing the names in the schemata there are only finitely many such formulas. We can recognize each class by comparing occurrences of names. Proof existence is constant on a class, so for each fixed $j$ a finite table of answers suffices. We need no algorithm producing the table from $j$.

\subsection*{Realizing a prescribed set of bounds}
\pdfbookmark[2]{Realizing a prescribed set of bounds}{rules-realizing-12633}

For $h\ge1$ the unconditional cost is at most the conditional one. Without a prefix the costs are $k$ or $k+1$. Thus we need to ask about $V$ only for $j=k$, with no prefix, at the finitely many indices $i=[\num e,l]$ satisfying
\[
                  i\in
                  \begin{cases}
                    G\setminus B& k=3,4,\\
                    A\setminus B& k\ge5.
                  \end{cases}
\]
For each such $i$ and every $x>ck$ the numeral $\num x$ alone makes the target large enough to give
\[
 T_\epsilon(i,\num n,\num x)\in L_k\quad\Longleftrightarrow\quad V(e,k,x).
\]
Consequently $L_k$ is decidable if and only if all these rows are decidable.

This calculation also gives the degree of unsolvability at each bound. When just one index contributes at $k$, the decision problem for $L_k$ and the membership problem for the corresponding row of $V$ have the same Turing degree. The algorithm for $L_k$ asks at most one question about the row. In the reverse direction we need only the displayed equivalence and a finite table. Thus we can prescribe the Turing degrees of the $L_k$ for $k\ge3$ to be those of any uniformly computably enumerable family by taking just one schema at an appropriate index.

With no additions $\Spec$ is empty. To obtain any prescribed $\Pi^0_3$ set $I\subseteq\{3,4,\ldots\}$ choose $e$ by Lemma~\ref{sets:index} and add the schema at $i=[\num e,0]$. To change to $J$ choose $f$ the same way and add the schema at $[\num f,i]$. The index $i$ now belongs to $B$ so only the new index matters. We can repeat this as often as we like. Using just individual sentences works in exactly the same way if all the sets are contained in $\{5,6,\ldots\}$.

\phantomsection\label{sets:endconstruction}Finally suppose $F=J\cap\{3,4\}\subseteq I$. Choose $e_0,e_1,e_2$ for $I,J,F$, respectively. Put
\[
           i_0=[\num{e_0},0],\qquad i_1=[\num{e_1},i_0],
                  \qquad i_2=[\num{e_2},S0].
\]
Start with the schemata at $i_0,i_2$, giving $I\cup F=I$. Adjoin just the sentence $D_{i_1}$. This removes the contribution of $i_0$, introduces that of $i_1$ from five lines on and leaves $i_2$ alone. Thus we obtain $(J\cap\{5,6,\ldots\})\cup F=J$, proving Theorem~\ref{sets:mp}.

\begin{corollary}\label{sets:union}
Two presentations of Peano arithmetic with the same rules and with $k_0=\infty$ can have a union with any prescribed $\Pi^0_3$ set of undecidable bounds contained in $\{3,4,\ldots\}$.
\end{corollary}

\begin{proof}
For the first presentation take the one before any additions in the proof of Theorem~\ref{sets:mp}. For the second presentation keep the stack axioms, $R(i,0,W)$ for $W\in\mathcal C$, and the one added schema giving the prescribed set. In this second presentation every large conclusion is an axiom or a generalization of one. Thus each fixed bound is decidable in both presentations, and their union is the desired extension.
\end{proof}

\subsection*{Saving one line by adding an axiom}
\pdfbookmark[2]{Saving one line by adding an axiom}{rules-shortening-15399}\label{sets:savepart}

Suppose $\Pp$ is a presentation in which each $L_k$ is decidable and $B$ is a sentence with a two-line proof. Consider the following problem for proof sequences. Given a shortest proof sequence of a sentence in $\Pp$ with $k+1$ lines, can we save a line by using $B$ as an axiom?

\begin{corollary}\label{sets:saving}
There is a presentation of Peano arithmetic with modus ponens and generalization in which each $L_k$ is decidable and for which, as $B$ varies over the sentences with two-line proofs, the possible sets of bounds $k$ at which the shortening problem is undecidable are exactly the $\Pi^0_3$ subsets of $\{5,6,\ldots\}$. We can also fix $B=\forall v_0\,(0=0)$ and vary the presentation.
\end{corollary}

\begin{proof}
Fix $k$. If we can decide membership in $L_k(\Pp+B)$ we can decide whether adding $B$ saves a line. Conversely suppose we can decide whether adding $B$ saves a line. To test $F$ for membership in $L_k(\Pp+B)$ first check whether $F\in L_k(\Pp)$. If so, answer yes. If $F\notin L_{k+1}(\Pp)$, answer no, since the same two lines proving $B$ can be used for every occurrence of $B$. Otherwise a shortest proof of $F$ in $\Pp$ has $k+1$ lines. Find one by enumeration and use the assumed algorithm. Thus the problem is undecidable precisely when $k\in\Spec(\Pp+B)$.

The restriction on this set follows from Theorem~\ref{sets:mp}. For the converse fix the presentation before any additions in the proof of Theorem~\ref{sets:mp}. A single individual addition gives any prescribed $\Pi^0_3$ subset of $\{5,6,\ldots\}$. To fix $B$ instead, apply Theorem~\ref{sets:jointchange} with both old sets empty and both new sets equal to the prescribed set.
\end{proof}

\subsection*{Uniform decidability for arithmetic}
\pdfbookmark[2]{Uniform decidability for arithmetic}{rules-uniform-17050}

The stack alone gives one algorithm for all $k$. Can each fixed bound be decidable with no such algorithm? Use the full list in the proof of Theorem~\ref{sets:mp}, including the schemata for $R,D,T_\epsilon$. Add the schema at $i=[\num e,0]$ with $V(e,k,x)$ equivalent to $k\in K$ for an undecidable computably enumerable set $K$, independently of $x$. Each row is empty or full. For $k\ge3$ write $k=3+2n+\epsilon$. For $x>ck$, $T_\epsilon(i,\num n,\num x)$ has a proof in at most $k$ lines exactly when $k\in K$. We can supply a proof in $k+1$ lines.

\subsection*{Prescribing the theory}
\pdfbookmark[2]{Prescribing the theory}{rules-prescribing-18747}

How can we use a construction for an artificial set of axioms to get a result about Peano arithmetic? For any fixed $N\ge2$ we can copy all the proof problems through $N$ lines into a presentation of Peano arithmetic. We can even make every larger bound decidable.

To copy a proof, replace each formula $F$ by $e(F)$, where
\[
 e(F\to G)=e(F)\to e(G),\qquad e(\forall x\,F)=\forall x\,e(F),
\]
and $e(F)=\neg\neg(F\to F)$ otherwise. We can recover $F$ from $e(F)$, and $e$ preserves free variables. The first two equalities let us copy detachments and generalizations line for line.

\begin{theorem}\label{sets:transfer}
Let $\Pp$ be a proof system and let $T$ be a theory with a basis containing 1a, 1b and 7. Use the language $0,S,+,\cdot,=$ and the rules of modus ponens and generalization for both. Suppose both axiom sets are primitive recursive and preserved by permutations fixing a finite set of variable names.

For each $N\ge2$ we can choose a presentation $\mathcal Q$ of $T$ and use the computable injection $e$ defined above as follows. The rules and the two conditions on the axioms are the same for $\mathcal Q$, and $e(F)$ is a theorem of $T$ with the same free variables as $F$. For any set $D$ of formulas put $e(D)=\{e(G):G\in D\}$. Then for every $k\le N$ and every sentence $F$,
\[
             F\in L_k(\Pp+D)\quad\Longleftrightarrow\quad e(F)\in L_k(\mathcal Q+e(D)).
\]
Moreover for each $k\le N$, $L_k(\Pp+D)$ is decidable if and only if $L_k(\mathcal Q+e(D))$ is decidable. Both assertions hold for sequences and for trees. We make no effectiveness assumption on $D$.

If the axioms of $\Pp+D$ are primitive recursive and preserved by permutations fixing finitely many names, then
\[
         \Spec(\mathcal Q+e(D))=\Spec(\Pp+D)\cap\{0,\ldots,N\}.
\]
In particular this holds for every finite $D$.

Suppose the basis of $T$ and the axioms of $\Pp$ are each given by finitely many schemata. Suppose also that in each schema of $\Pp$ the recursion defining $e$ stops before reaching a formula parameter. Thus we can follow the displayed implications and universal quantifiers until the next formula has an outermost sign other than $\to$ or $\forall$ for every choice of the parameters. Given a finite set $\Delta$ of possible additions, we can choose one $\mathcal Q$ with finitely many axiom schemata so that the equality of sets of bounds holds for every $D\subseteq\Delta$.
\end{theorem}

\begin{proof}
Every $e(F)$ is a theorem of $T$. Indeed 1a, 1b and 7 suffice to prove $\neg\neg(F\to F)$ as above, and we can generalize a theorem or put any antecedent in front of it. We also need proofs of length $N+1$ for the formulas obtained by deleting any number of initial antecedents from a translated axiom. To recover the ordinary axioms of $T$ we use the stack from the start of this appendix.

Take for $\mathcal R$ the range of $e$. For the assertion about $\Delta$ start instead with the schema $\neg\neg(F\to F)$ for arbitrary $F$ and repeatedly adjoin $B\to C$ and $\forall x\,B$ for all current members $B,C$ and all variables $x$. Finitely many steps suffice to include the translates of all axioms of $\Pp$ and all members of $\Delta$ since the recursion defining $e$ has bounded depth on these formulas. In both cases the members of $\mathcal R$ are theorems of $T$, none starts with four negations, and $(B\to C)\in\mathcal R$ implies $C\in\mathcal R$.

Here we distinguish the stack formulas from the translates by using four negations. Put $M(F)=\neg^4(F\to F)$, where $H=M(p)$, $p=(0=0)$ and $\Box F=\forall v_0\,F$. Let $\mathcal J$ consist of the implications $M(F)\to M(G)$ for the stack operations and $M(B\land p)\to B$ for the axioms $B$ of $T$. Put $m=N-2$. Take as axioms of $\mathcal Q$
\[
\begin{gathered}
     e(A)\quad(A\text{ an axiom of }\Pp),\qquad H,\\
     \Box^m H\to\forall x_1\cdots\forall x_a\,C
             \quad(C\in\mathcal R,\ 0\le a\le N),\\
     \Box^m H\to J\quad(J\in\mathcal J).
\end{gathered}
\]
The variables $x_i$ are arbitrary and may repeat. We can recognize the axioms by primitive recursion since we can invert $e$ and test membership in $\mathcal R$ and $\mathcal J$ directly. We need only add $v_0$ to the names fixed for $\Pp$ and the basis of $T$. In the construction for $\Delta$ all three rows consist of finitely many schemata.

Every axiom is a theorem of $T$. Conversely, generalize $H$ successively $m$ times and detach to get each $J\in\mathcal J$. We can now build $M(B\land p)$ from $H$ and detach each ordinary axiom $B$.

Add $e(D)$ for any set $D$ of formulas. Before the first detachment from one of the last two rows every line is in the range of $e$ or is obtained by generalizations from $H$ or an implication in these two rows. Indeed, detaching from $e(F\to G)$ requires $e(F)$ and gives $e(G)$. The two alternatives are disjoint since $H$ starts with four negations followed by an implication.

The minor of the first such detachment needs $H,\Box H,\ldots,\Box^m H$. These $m+1$ lines are distinct and none is an implication. With the major and the detachment we need $m+3=N+1$ lines even in a sequence.

Thus in a proof of $e(F)$ with at most $N$ lines we can discard all lines outside the range of $e$ and undo the translation to get a proof of $F$. Conversely we can apply $e$ to each line. For a conclusion outside the range we need only test whether removing some initial universal quantifiers leaves $H$ or one of the implications in the last two rows, counting one line for each quantifier removed and one for the axiom. This proves both assertions through $N$.

Now fix $k>N$. Suppose the axioms of $\Pp+D$ satisfy the two conditions in the theorem. In the construction for $\Delta$ take $D\subseteq\Delta$. Write $s(F)$ for the size of $F$, counting one for each term node, equality, connective and quantifier. We claim that a formula of size greater than $s(H)+8k$ has a proof in at most $k$ lines if and only if we can remove $h\ge0$ initial universal quantifiers and obtain
\begin{enumerate}
\item a member of $\mathcal R$, with $1+h\le k$,
\item $H$ or an implication in the last two rows, with $1+h\le k$, or
\item a member of $\mathcal J$, with $N+1+h\le k$.
\end{enumerate}

Each test gives a tree within the bound. In the first case include the innermost $\min(h,N)$ quantifiers in the second row and generalize for the rest. This takes $N+1+\max(0,h-N)\le k$ lines. In the other cases use the axiom or the $N+1$ lines giving $J$ and generalize $h$ times.

For necessity call line $j$ of a sequence large if its size exceeds $s(H)+8j$. We show by induction that every large line passes one of the tests with $j$ in place of $k$. For $j\le N$ we use only the necessity of the tests. A formula passing a test at one bound passes it at every larger bound. No large $M(F)$ can pass any test since $H$ is too small and the other possibilities start with an implication, a quantifier or exactly two negations followed by an implication.

The assertion holds for axioms, and undoing a generalization preserves largeness. In a detachment giving a large line the major is even larger. If it belongs to $\mathcal R$ so does the conclusion. If it comes from the last two rows we have $j\ge N+1$, so the conclusion passes the first or third test.

The only remaining possibility is a detachment from a member of $\mathcal J$. A stack operation increases the size of $F$ by at most four, attained by putting $0=0$ or $x=x$ on top. Hence it increases the size of $M(F)$ by at most eight, and going from $M(B\land p)$ to $B$ decreases size. Thus the minor would be an earlier large $M(F)$, a contradiction. This proves the induction. Every tree gives a sequence of at most the same length, proving the claim for both conventions.

For size at most $s(H)+8k$ there are only finitely many formulas up to permutations fixing $v_0$ and the specified names for both $\Pp+D$ and the basis of $T$. As before, proof existence is constant on each class, giving a finite table for each fixed $k$ and each convention. We need no algorithm producing the table from $k$.
\end{proof}

\subsection*{Which sublists give undecidability?}
\pdfbookmark[2]{Which sublists give undecidability?}{rules-which-26518}\label{sets:whichpart}

Can adding either of two theorems make $L_5$ undecidable and adding both make it decidable again? Can we do this for sequences while keeping $L_5$ decidable for trees throughout? We answer these questions for every finite list and all bounds at once.

Let $I=\{0,\ldots,n-1\}$. Given formulas $B_i$ for $i\in I$, let $\Pp_D$ be obtained from $\Pp$ by adding $B_i$ as an axiom for each $i\in D$. Put
\[
\begin{aligned}
 U_D^{\rm seq}&=\Spec^{\rm seq}(\Pp_D),& \mathcal S_k&=\{D:k\in U_D^{\rm seq}\},\\
 U_D^{\rm tree}&=\Spec^{\rm tree}(\Pp_D),& \mathcal T_k&=\{D:k\in U_D^{\rm tree}\}.
\end{aligned}
\]
Thus $U_D^{\rm seq}$ and $U_D^{\rm tree}$ give the bounds for one sublist, while $\mathcal S_k$ and $\mathcal T_k$ give the sublists for one bound. Write $[S,E]=\{D:S\subseteq D\subseteq E\}$ for $S\subseteq E\subseteq I$.

\begin{theorem}\label{sets:intervals}
Under the assumptions of Lemma~\ref{sets:oneunknown} the following conditions hold.
\begin{enumerate}
\item For each $D$ the sets $U_D^{\rm seq},U_D^{\rm tree}$ form an admissible pair, that is, two $\Pi^0_3$ subsets of $\{3,4,\ldots\}$ agreeing at three.
\item For each $k$ we can write $\mathcal T_k$ as a union of intervals $[S,E]$ with $2|S|+3\le k$.
\item For each $k$ we can write $\mathcal S_k$ as a union of intervals $[S,E]$ with $2|S|+3\le k$, using an interval with $2|S|+3=k$ only if $[S,E]\subseteq\mathcal T_k$.
\end{enumerate}
Conversely let $T$ be as in Theorem~\ref{sets:transfer}, for example Peano arithmetic. For any sets satisfying these conditions we can realize all the pairs with one presentation $\Pp$ of $T$ using modus ponens and generalization and one list of $n$ distinct sentences $B_i$. We can fix the $B_i$ independently of $n$, $T$ and the pairs. In $\Pp_D$ the shortest proof of $B_i$ has one line for $i\in D$ and two otherwise. A finite list of schemata for the given basis suffices to give a finite list for $\Pp$. If we allow a primitive recursive axiom set in $\Pp$, it suffices that the given basis be computably enumerable with the same invariance.
\end{theorem}

If we want the same sets for both conventions, we need just $\Pi^0_3$ sets and the interval condition in (2). For example take $n=2$, $\mathcal S_5=\mathcal T_5=\{\{0\},\{1\}\}$ and all other families empty. Thus either addition alone gives undecidability at five for both conventions. Can we get it just for sequences, keeping $L_5$ decidable for trees throughout? No. In (3) we would need the interval from the empty set to a singleton, forcing undecidability before either addition.

\begin{proof}
The sets are $\Pi^0_3$ by the enumeration argument in Appendix~\ref{sets:changing}. Through three lines the conventions agree. Indeed a detachment in three lines needs two axioms. A unary inference from the first line gives a formula too large to be the minor, and if it gives an implication by 9 or 12 the antecedent is either a proper subformula of the first line or begins with $\exists$. In the latter case the first line is an implication. The first two bounds are decidable by inspection. This gives (1). For (2) and (3) apply Theorem~\ref{eq:sublist} with $q=1$, using Lemma~\ref{sets:oneunknown} for the preliminary test.

\medskip
\noindent\emph{Choosing the rows.} How can we deal with infinitely many bounds using finitely many schemata? There are only $3^n$ intervals $[S,E]$ since each index is in $S$, in $E\setminus S$ or outside $E$. For each interval take three labels $j$, which we call common, sequence and tree. Write $[S_j,E_j]$ for the interval of label $j$ and $r=|S_j|$. Choose $e_j$ by Lemma~\ref{sets:index} so that the $k$th row $\{x:V(e_j,k,x)\}$ is undecidable exactly for the $k$ in the second column below. Take each intersection over $D\in[S_j,E_j]$.
\[
\begin{array}{c|c|cc}
 &\text{Undecidable rows}&\multicolumn{2}{c}{\text{When the row matters in }\Pp_D,\ D\in[S_j,E_j]}\\
 \text{Label}&&\text{Sequences}&\text{Trees}\\ \hline
 \text{Common}&\bigcap_D(U_D^{\rm seq}\cap U_D^{\rm tree})&k\ge2r+3&k\ge2r+3\\
 \text{Sequence}&\bigcap_D U_D^{\rm seq}&k\ge2r+4&\text{never}\\
 \text{Tree}&\bigcap_D U_D^{\rm tree}&k=3,\ r=0&k\ge2r+3
\end{array}
\]
These are finite intersections of $\Pi^0_3$ sets. We need no algorithm choosing the intervals for each $k$.

Our goal is to make $L_k(\Pp_D)$ undecidable exactly when some label with $D\in[S_j,E_j]$ has an undecidable row at $k$ which matters in the indicated column. This suffices. For trees use the tree labels in (2). For sequences use the common labels at equality in (3) and the sequence labels otherwise. No label gives any unwanted undecidability, since at three lines the two sets agree.

\medskip
\noindent\emph{Testing a row in both conventions.} We first give the construction for a common label. Write $k=3+2m+\epsilon$ with $\epsilon=0,1$. In the proof of Theorem~\ref{sets:mp} we used $m$ steps of two lines each to reach $\num m$ from 0. Here we first detach the $r$ sentences indexed by $S_j$. If they have all been added this takes $2r$ lines besides the starting axiom. Thus we can start the counter at $\num r$ and use just $m-r$ more steps. This works precisely when $k\ge2r+3$.

Use the stack axioms at the beginning of this appendix in place of the given basis of $T$. Put $N_d(H)=\neg^d(H\to H)$ and use $M=N_2$ for the stack. As before let $\Box F=\forall v_0\,F$ and $Z(u)=(u=0)$. Put
\[
             A_i=N_4(Z(\num i)),\qquad B_i=\Box A_i
             \qquad(0\le i\le n).
\]
Take the $A_i$ as axioms. Generalization gives each $B_i$ in two lines. No $B_i$ is an axiom unless we add it. We never add $B_n$, so we can always choose an $i$ outside $E_j$.

Use the four inputs $s,z,u,v$ for $e,n,x,\epsilon$ in the proof of Theorem~\ref{sets:mp}, omitting the two extra fields. Fix the first input at $\num{e_j}$ and the fourth at $\num\epsilon$, writing $P_{j,\epsilon}(z,u,\mathbf y)$ for the resulting pattern. Thus
\[
 \begin{aligned}
 &(\exists\mathbf y)\ P_{j,\epsilon}(z,u,\mathbf y)\in\mathcal C\\
 &\qquad\Longleftrightarrow\quad z=\num m,\ u=\num x\text{ for some }m,x\text{ with }V(e_j,3+2m+\epsilon,x).
 \end{aligned}
\]
Number the labels distinctly and put
\[
 W_j(z,F)=N_6\big((\num j=z)\land F\big),\qquad
 Y_{j,\epsilon}(z,u)=N_8\big((\num j=z)\land(\num\epsilon=u)\big).
\]
Write $S_j=\{i_1,\ldots,i_r\}$ in increasing order. Use the schemata
\[
 \begin{aligned}
 &B_{i_1}\to\cdots\to B_{i_r}\to W_j(\num r,Z(u)\land C),\\
 &W_j(z,F)\to W_j(Sz,F),\\
 &\Box^\epsilon W_j(z,Z(u)\land P_{j,\epsilon}(z,u,\mathbf y))\to Y_{j,\epsilon}(z,u).
 \end{aligned}
\]
Here $C$ ranges over $\mathcal C$, $F$ is any formula and $z,u$ are terms. Use both values of $\epsilon$ throughout. If $r=0$ the first schema is just $W_j(0,Z(u)\land C)$. Each increment leaves the second argument unchanged, so to start with the first schema and finish with the third we need a common instance.

How do we make the test disappear if we add a $B_i$ with $i\notin E_j$? Use the same increment with $Z(u)$ in place of $Z(u)\land C$. For each $0\le i\le n$ outside $E_j$ take
\[
      B_i\to W_j(S0,Z(u)),\qquad
      \Box^\epsilon B_i\to Y_{j,\epsilon}(0,u).
\]
The second implication handles $m=0$. Also take
\[
      \Box^\epsilon W_j(z,Z(u))\to Y_{j,\epsilon}(z,u),\qquad
      \forall v\,Y_{j,\epsilon}(z,u)
\]
for arbitrary $v$. The last schema prevents the test for $Y_{j,\epsilon}(z,u)$ from recurring at a larger bound for its generalizations.

Fix $D$ and put $a=|S_j\setminus D|$, $b={\bf1}_{D\subseteq E_j}$. We now have the following costs for $Y_{j,\epsilon}(\num m,u)$, each attainable by a tree.
\[
\begin{array}{ll}
      k+b&\text{always},\\
      k+a&\text{if }m\ge r,\ u=\num x\text{ and }V(e_j,k,x).
\end{array}
\]
For the first choose $i\notin E_j$ with $B_i$ available in $1+b$ lines. If $m>0$, use the implication giving $W_j(S0,Z(u))$ and then $m-1$ increments, costing $2m$ lines. For $m=0$ use $B_i$ itself. Finish with $\epsilon$ generalizations and a detachment, counting the final implication as well.

For the second cost take $C=P_{j,\epsilon}(\num m,u,\mathbf y)\in\mathcal C$. Removing the first $t$ antecedents of the starting axiom gives the remaining suffix in
\[
                  1+2t+|\{i_1,\ldots,i_t\}\setminus D|
\]
lines. At $t=r$ we have $W_j(\num r,Z(u)\land C)$. After $m-r$ increments we have $W_j(\num m,Z(u)\land C)$ in $1+2m+a$ lines. Again use $\epsilon$ generalizations and a final detachment.

\medskip
\noindent\emph{Separating the conventions.} From $X$ and $X\to(X\to Y)$ we get $Y$ by two detachments. From a tree of $\ell$ lines for $X$ we get a sequence of $\ell+3$ lines or a tree of $2\ell+3$ lines for $Y$. For a sequence label we use this to test the row. For a tree label we use it to give every input a short proof sequence.

Keep all the preceding schemata for all three labels with one exception. For a sequence label omit the implication testing $P_{j,\epsilon}$. Thus every label still has the proof in $k+b$ lines. Only common and tree labels keep the test with a single final detachment.

Put $L(u)=Z(u)\lor Z(u)$. For every label include $W_j(0,L(u))$ as an axiom. Only tree labels will use this start to get a $Y_{j,\epsilon}$. For sequence and tree labels take $\eta=0,1$, put $\epsilon=1-\eta$, $t=S^\eta z$ and add
\[
    X\to(X\to Y_{j,\epsilon}(t,u)),\qquad X=\Box^\eta W_j(z,G),
\]
where
\[
 G=\begin{cases}
 Z(u)\land P_{j,\epsilon}(t,u,\mathbf y)&\text{for a sequence label},\\
 L(u)&\text{for a tree label}.
 \end{cases}
\]
Why use $t$ in place of $z$? For $k\ge4$ write $k=4+2q+\eta$. Taking $z=\num q$ we have
\[
              k=4+2q+\eta=3+2(q+\eta)+\epsilon.
\]
Thus $m=q+\eta$ and $t=\num m$. We get exactly the same conclusion as before. At three there is no such pair $q,\eta$.

For a sequence label we can get the required $X$ when $q\ge r$, $u=\num x$ and $V(e_j,k,x)$ holds. Choose the common instance at $t=\num m$ in the starting axiom and increment only to $\num q$. This gives $X$ after $\eta$ generalizations in
\[
                   \ell=1+2q+\eta+a=k-3+a
\]
lines. Thus $k+a$ lines suffice for a sequence, now with $k\ge2r+4$. For a tree label start at zero and use $q$ increments and $\eta$ generalizations. This gives $X$ in $\ell=k-3$ lines and the conclusion in $k$ lines in a sequence for every $u$.

This finishes the list. The stack recovers every axiom in the given basis of $T$. All the new axioms are theorems by the argument for $M$ above and generalization. We can recognize the axioms by primitive recursion, using the given axiom test for stack outputs and reading off the parameters of the new schemata. Permutations fixing the specified names still preserve the axioms.

\medskip
\noindent\emph{Why we cannot save a line.} Call a line in a sequence large if its size exceeds 50 times its line number. Generalization, a stack operation, an increment or passage from $\Box^\epsilon W_j(z,F)$ to the corresponding $Y_{j,\epsilon}(z,u)$ increases size by at most 50. For the test with two detachments we have $|Y|\le|X|+49$, where $Y=Y_{j,\epsilon}(t,u)$. Indeed $X$ already contains $\num j,z,u$ with the required multiplicities, and $t$ adds at most one successor to each copy of $z$. The intermediate implication $X\to Y$ can be bigger, but
\[
                   |X\to Y|\le2|X|+50.
\]

No $M(H)$ is large. Every large implication is an axiom, a suffix obtained by removing some initial antecedents of a starting axiom, or an intermediate implication $X\to Y$. Prove the two assertions together by induction. At a large conclusion of a detachment the major premise is even larger. A stack operation or the use of $M(F\land p)\to F$ would require a large stack formula as minor. Among the remaining possibilities none gives a stack formula, and the only ways to get an implication are to remove another antecedent of a starting axiom or to detach $X$ from $X\to(X\to Y)$.

Trace a large conclusion backwards. Generalization preserves largeness in going back. For a proper suffix which is still an implication, the last consequent determines $j$ and both arguments of $W_j$. The number of remaining antecedents determines $t$, the number removed. Such a suffix is no other axiom, since it has a $B_i$ as first antecedent and the second argument of $W_j$ is a conjunction. Thus the preceding suffixes back to the starting axiom are forced.

For a large $W_j(z,F)$ follow the increments back. At each step the preceding $W_j$ is large. Hence $z=\num m$ and there are just three possibilities, with the following lower bounds.
\[
 \begin{array}{lll}
 F=Z(u)\land C,\ C\in\mathcal C&m\ge r&1+2m+a,\\
 F=Z(u)&m\ge1&1+2m+b,\\
 F=L(u)&m\ge0&1+2m.
 \end{array}
\]
Indeed we must start at $\num r$ by removing the $r$ antecedents, at $S0$ using a $B_i$ with $i\notin E_j$, or at zero with the axiom $W_j(0,L(u))$, respectively.

To check the counts, the successive suffixes ending in the initial $W_j$ are distinct by their numbers of antecedents. Each increment uses two more lines, the implication and its consequent. Both end in a $W_j$ with a new numeral. The same count applies to the step from $B_i$ to $W_j(S0,Z(u))$. Count also the distinct $B_i$ used. For each $i\notin D$ among them, $B_i$ is not an axiom. We must count either $A_i$ if we used generalization or an implication $H\to B_i$ if we used detachment. These extra lines are distinct for different $i$. Neither they nor the $B_i$ end in a $W_j$. A large $\Box W_j$ must come by generalization and gives another distinct line. None of the lines counted so far ends in a $Y_{j,\epsilon}$.

A large $Y_{j,\epsilon}(z,u)$ must come by detachment. With minor $\Box^\epsilon W_j(z,F)$ and an axiom as major, the minor is large. In the first case in the table we need $C=P_{j,\epsilon}(z,u,\mathbf y)$, hence a common instance. In the second there is no test, and the third is impossible with this major. Counting also the final implication and its consequent gives the required $k+a$ or $k+b$ lines.

For the direct implication $\Box^\epsilon B_i\to Y_{j,\epsilon}(0,u)$ with $\epsilon=0$ use the same count for $B_i$. With $\epsilon=1$ the minor $\Box B_i$ is not an axiom. If it comes by generalization we again have the required count. If it comes by detachment it needs at least four lines. Indeed a detachment in three lines needs two axioms, and the only possible axiom with consequent $\Box B_i$ is $M(\Box B_i\land p)\to\Box B_i$, whose antecedent is not an axiom. Thus we need at least $4+b$ lines in all.

It remains to check the two detachments using $X$. The intermediate implication $X\to Y$ is never an axiom. Its minor $X$ contains a $W_j$ with a conjunction for a sequence label, where we omitted the corresponding test, and with a disjunction for a tree label. For a tree label the single test requires a conjunction. The remaining ways to get $Y$ without the stack use an equality in $W_j$ or a $B_i$ in place of $W_j$. Thus a large $X\to Y$ requires the axiom $X\to(X\to Y)$ and the first use of $X$.

If $Y$ is large, the $X$ used to obtain $X\to Y$ was already large by $|Y|\le|X|+49$. Consequently the counts for $W_j$ and $\Box W_j$ apply, giving the lower bound $\ell$ for $X$ above. This forces $z=\num q$ in $X$, and for a sequence label it forces the common instance at $t=\num m$. The axiom with the repeated antecedent and the intermediate implication both end in $Y$, so these cost two more lines. Thus we need at least $\ell+3$ lines for $Y$ in a sequence.

For a tree write the subproof of the major premise first as a sequence. If the last major is $X\to Y$ the subproof alone uses at least $\ell+2$ lines. The minor takes at least one more line and the detachment another, so we need at least $\ell+4\ge k+1$ lines. We already have a proof in at most $k+1$ lines for every input. All the other lower bounds for sequences hold for trees simply by writing a tree as a sequence.

\medskip
\noindent\emph{Deciding the remaining cases.} Fix $K\ge3$. As before, use a finite table up to renaming for formulas of size at most $100K$, one table for each convention. For larger formulas test for an axiom, a suffix, a $W_j$, an intermediate implication or a $Y_{j,\epsilon}$ with the costs just given, allowing final generalizations at one line each. Accept if any cost is at most $K$.

Why use $100K$? If we reach an intermediate implication $X\to Y$ by removing final generalizations, its size exceeds 100 times its line number. Thus $|X\to Y|\le2|X|+50$ ensures that the earlier $X$ was large even in this case. The first detachment from $X\to(X\to Y)$ gives $X\to Y$ in $\ell+2$ lines even in a tree. We can check this cost directly since $X$ displays the entire proposed common instance if one is required. A $Y_{j,\epsilon}$ with a nonempty universal prefix requires only the test for generalizations of an axiom, since the innermost quantifier with its scope already gives an axiom.

Consider now $Y_{j,\epsilon}(z,u)$ without a prefix and of size greater than $100K$. Reject if $z$ is not a numeral. For $z=\num m$ put $k=3+2m+\epsilon$. Reject if $K<k$ and accept if $K>k$.

At $K=k$ accept if $b=0$ or if we have a sequence with a tree label and $k\ge4$. Otherwise we need a common instance, and its test fits in $k$ lines only if $a=0$. Thus the row matters only for $D\in[S_j,E_j]$. The counts now give the last two columns in the table of labels. For a sequence label the test never fits in a tree. In a sequence we need $k=4+2q+\eta$ with $q\ge r$, or equivalently $k\ge2r+4$.

If the finitely many rows which matter at $K$ are decidable, this gives a decision procedure. Conversely, write $K=3+2m+\epsilon$. For each row that matters at $K$ and each $x>100K$ we have in the indicated convention
\[
            Y_{j,\epsilon}(\num m,\num x)\in L_K(\Pp_D)
                  \quad\Longleftrightarrow\quad V(e_j,K,x).
\]
The finitely many exceptions do not affect decidability. This proves the theorem. For a computably enumerable basis first use the construction on p.~\pageref{rules:cebasis}.
\end{proof}

If we want to prescribe just the families through $N$, we need only the interval conditions and agreement at three if $N\ge3$. Take both families empty for $k>N$. This preserves the thresholds in the proof of Theorem~\ref{thresholds} if $N$ is at least every finite value of $a$ and $b$.

\subsection*{The least bound for two given families}
\pdfbookmark[2]{The least bound for two given families}{rules-least}

Suppose we want $L_k$ to be undecidable for just the sublists in $\mathcal A$ for sequences and just those in $\mathcal B$ for trees. How small can we take $k$?

For $E\in\mathcal A$ let $r_{\mathcal A}(E)$ be the least size of a set $S\subseteq E$ such that $[S,E]\subseteq\mathcal A$. To find such an $S$ we need to meet every set
\[
                         E\setminus D,\qquad D\subseteq E,\quad D\notin\mathcal A.
\]
Indeed we have to keep at least one member of $E\setminus D$ to exclude $D$ from the interval. Define $r_{\mathcal B}(E)$ similarly. Let $r$ be the largest of all these numbers, taking $r=0$ if both families are empty.

\begin{corollary}\label{sets:least}
In Theorem~\ref{sets:intervals} the least $k\ge3$ with $\mathcal S_k=\mathcal A$ and $\mathcal T_k=\mathcal B$ is either $2r+3$ or $2r+4$. We get $2r+3$ if and only if both of the following hold.
\begin{enumerate}
\item If $r=0$ then $\mathcal A=\mathcal B$.
\item For each $E\in\mathcal A$ with $r_{\mathcal A}(E)=r$ we can take a minimizing $S$ with $[S,E]\subseteq\mathcal B$.
\end{enumerate}
Every larger $k$ works too. In each case we can make every other bound decidable for both conventions and every sublist.
\end{corollary}

\begin{proof}
An interval covering $E$ can be cut down to one ending at $E$. Thus $2r+3\le k$. At equality we need agreement at three if $r=0$. For each $E\in\mathcal A$ requiring $r$ additions, the interval covering $E$ for sequences must also work for trees.

Conversely take one minimizing interval ending at each member of each family. When $r_{\mathcal A}(E)=r$ and $k=2r+3$ use the choice in (2). We can choose the intervals independently for different $E$, since each lies in the family it has to cover. Above $2r+3$ there are no further restrictions. Take the families empty at all other bounds.
\end{proof}

\medskip
\noindent For example let $I=\{0,1\}$ and take
\[
                \mathcal A=\{\varnothing,\{0\},I\},\qquad
                \mathcal B=\{\{1\},I\}.
\]
Here $r=1$. For $E=I$ only $\{0\}$ works as a minimizing set for sequences and only $\{1\}$ works for trees. Thus the least bound is six. Both families contain $I$, but we need the whole interval to lie in $\mathcal T_k$ at equality. Even the restrictions for passing from any sublist to a larger one in Theorem~\ref{sets:jointchange} would allow five.

Take $S=E$ in Theorem~\ref{thresholds}. We can prescribe all $2^{n+1}$ thresholds independently if $a(D)\ge2|D|+4$ and $b(D)\ge\max\{4,2|D|+3\}$. In fact we can prescribe arbitrary $\Pi^0_3$ sets of bounds starting at $2|D|+4$ for sequences and $\max\{4,2|D|+3\}$ for trees, using the intervals $[D,D]$. For sharpness suppose just one threshold is finite, at $D$. Then the interval covering $D$ at that bound must be $[D,D]$. For sequences equality in $2|D|+3\le k$ is impossible, and for trees we cannot have $k=3$ by agreement at three.

When $n\ge1$ there is just one restriction at $k=2n+3$. If the full list gives undecidability for sequences, then either it gives undecidability for trees or we can delete one entry and still have undecidability for sequences. Indeed an interval $[S,I]$ with $S\ne I$ contains such a deletion. Conversely the deletion and $I$ form a permissible interval. For all other choices we can use one-element intervals. We may take both families empty at every other bound.

If we prescribe the same set for both conventions at each $D$, we can start at $2|D|+3$. For sharpness in Theorem~\ref{eq:sublist} fix $k\ge5$ and take $n=\lfloor(k-3)/2\rfloor$. Let $\mathcal S_k=\mathcal T_k=\{I\}$ and take all other families empty. Even if we omit just one of the $n$ additions, every fixed bound is decidable.

\begin{corollary}\label{sets:sublist}
For every $r\ge1$ there is a presentation of $T$ as in Theorem~\ref{sets:intervals} and a list of $r$ distinct sentences with two-line proofs such that adjoining any $d$ of them gives
\[
                \Spec^{\rm seq}=\Spec^{\rm tree}=\{k:k\ge4r+3-2d\}.
\]
\end{corollary}

\begin{proof}
Take $n=r$ and prescribe both sets at $D$ to be $\{k:k\ge4r+3-2|D|\}$. At each such $k$ we can use $[D,D]$ in Theorem~\ref{sets:intervals} since $4r+3-2|D|\ge2|D|+3$.
\end{proof}

\subsection*{Computably enumerable axiom sets}\label{rules:cebasis}
\pdfbookmark[2]{Computably enumerable axiom sets}{rules-computably-47055}

How much of the hypothesis on the basis do we need? Suppose we allow primitive recursive axiom sets in the presentations we construct. Then the results of Theorems~\ref{sets:mp}, \ref{sets:intervals} and~\ref{sets:identity} hold for any theory in the language $0,S,+,\cdot,=$ with the two indicated rules and a computably enumerable set of axioms containing 1a, 1b and 7, provided permuting variables outside a fixed finite set preserves the axioms.

Keep 1a, 1b and 7. Form $F'$ from $F$ by renaming variables outside the fixed set in order of first occurrence, using the first available names. If $F'$ has appeared by stage $s$ of the enumeration of the old axioms, take the axiom
\[
                  ((\num s=0)\to(\num s=0))\to F.
\]
We can read off $s$ and check this condition by bounded simulation. The normalization makes the test invariant under the permitted permutations. Also $F$ is an old axiom if and only if $F'$ is one. Hence every added implication is an old theorem by 1a. Conversely, its antecedent follows from 1a and 1b, so we can recover every old axiom.

Use this new basis in the construction above and in Section~\ref{sets:identproof}. In checking $M(F\land p)\to F$ we need only test whether $F$ belongs to the basis. The bound on the size of an ordinary axiom used in a proof still follows from the number of operations needed to put it on the stack. The same argument gives the construction in Theorem~\ref{sets:jointchange} whenever the original theory also proves $0=0$.

\subsection*{Fixing both the language and the theory}
\pdfbookmark[2]{Fixing both the language and the theory}{rules-fixing-48651}\label{sets:languagepart}

We used arithmetic even to write the sentences $B_i$. What happens if the language has no function symbols, or even if it has no nonlogical symbols at all?

\begin{theorem}\label{sets:anylanguage}
Fix any computably enumerable first-order theory $T$ in a finite language with equality. Use modus ponens and generalization and allow primitive recursive sets of axioms invariant under permutations of variables outside a fixed finite set. Then the characterizations in Theorems~\ref{thresholds} and~\ref{sets:intervals} hold for presentations of $T$. The same sequence of sentences of pure equality works for every language and every $T$.
\end{theorem}

\begin{proof}
We include open formulas among the theorems of $T$. For a theory given by sentences an open formula is a theorem if its universal closure is a theorem. The set of theorems is computably enumerable, is closed under our two rules and is invariant under permutations of variables.

The two rules only look at implications and universal quantifiers. We will give a bijection from the formulas of arithmetic to the formulas of the given language which commutes with $\to,\neg,\forall$ and preserves the set of free variables. We include $\neg$ because of postulate 7. Both directions will be primitive recursive and will commute with permutations fixing $v_0$.

Here is why this suffices. Take as axioms in the arithmetic language the inverse images of all the theorems of $T$, including those with free variables. These axioms are computably enumerable, include 1a, 1b and 7 and are closed under the two rules. They are invariant under permutations fixing $v_0$ since renaming variables preserves theoremhood in $T$. Use the preceding subsection to obtain a primitive recursive basis. Apply Theorem~\ref{sets:intervals} with this basis and map every line to the given language. Proofs correspond in both directions with the same length, even after any of the additions. Sentences correspond to sentences, so we get exactly the prescribed sets of undecidable bounds.

First we code the given language in arithmetic so that we can regard its formulas as a subset of the arithmetic formulas. Number the function symbols, including constants, and the relation symbols other than equality separately. In this coding only, use brackets for lists. Put $[\,]=0$ and $[t_1,\ldots,t_m]=t_1\cdot[t_2,\ldots,t_m]$. For a list of arguments with code $w$, code the application of the $i$th function by $\num i\cdot w$ and of the $i$th relation by $S\num i=S(0\cdot w)$. Keep the variables, equality, connectives and quantifiers. We can parse these codes since we know the arities and no term code begins with $S$. Even if the language has a constant 0, its code is a product $\num i\cdot0$.

Break up a formula at $\to,\neg,\forall$ until we reach a different symbol. Call the remaining formulas leaves. For example $A\land B$ is a single leaf regardless of $A$ and $B$. Call a leaf \emph{missing} if it does not code a formula of the given language. How can we put all leaves in one-to-one correspondence with those that are left?

Put $E=\exists v_0\,(v_0=v_0)$. This time we code each arithmetic formula $A$ by a formula $A'$ of pure equality with the same free variables. Here is one such code. For terms use
\[
\begin{array}{lll}
 0'=E,& x'=(x=x),&(St)'=E\lor t',\\
 (t+u)'=t'\land u',&(t\cdot u)'=\neg t'\lor u'.&
\end{array}
\]
For formulas use
\[
 (t=u)'=E\land(t'\to u'),\qquad
 (A\land B)'=\neg E\land(A'\to B')
\]
and keep the other connectives and quantifiers. These codes can be read uniquely.

For each missing leaf $A$ put $C_j(A)=\neg^j E\land A'$ and make the shift
\[
                  A\longmapsto C_0(A)\longmapsto C_1(A)\longmapsto\cdots.
\]
Fix all other leaves. Each $C_j(A)$ is a leaf of the given language since it uses only equality on variables. From it we can read $j$ and $A$ and check that $A$ is missing. Thus the lists are disjoint and we invert the map by going back one place. Both maps are primitive recursive by parsing, preserve free variables and commute with permutations fixing $v_0$.

Extend the bijection through $\to,\neg,\forall$. Each $\num i=0$ is missing. Its right side neither codes a term nor begins with $S$. Recall $N_4(U)=\neg^4(U\to U)$. Thus the sentences $B_i$ in the proof of Theorem~\ref{sets:intervals} always become
\[
                    \forall v_0\,N_4(C_0(\num i=0)).
\]
These are the same sentences of pure equality for every $T$.
\end{proof}

\begin{corollary}\label{sets:anyuniform}
Every theory in Theorem~\ref{sets:anylanguage} has two presentations as in that theorem for which each $L_k$ is decidable. In the first, membership is primitive recursive in $k$ and the formula. In the second, no algorithm decides membership given $k$ and a $(k+1)$-line proof of the sentence. Both results hold for sequences and trees. For Peano arithmetic finitely many axiom schemata suffice.
\end{corollary}

\begin{proof}
Use $[s,t]=s+t$ and the primitive recursive basis of Theorem~\ref{sets:anylanguage}. For Peano arithmetic take its finite schematic basis. For the first presentation the stack alone gives a primitive recursive search by the size bound. For the second use the full list in the proof of Theorem~\ref{sets:mp} before any additions. Fix an undecidable computably enumerable set $K$. Add the schema at $i=[\num e,0]$ with $V(e,k,x)$ equivalent to $\lfloor\max\{k-5,0\}/2\rfloor\in K$. Every row is empty or full. At $k=2n+5$ take $T_0(i,\num{n+1},\num x)$ with $x>ck$. By the counts on p.~\pageref{mp:costs} we can supply a $(k+1)$-line proof and $k$ lines suffice exactly when $n\in K$.

For other languages the bijection of Theorem~\ref{sets:anylanguage} is primitive recursive in both directions and takes proofs to proofs of the same length with the same premise uses.
\end{proof}

\subsection*{Choosing one theorem to add}
\pdfbookmark[2]{Choosing one theorem to add}{rules-choosing-54214}\label{sets:selectpart}

In Theorem~\ref{sets:anylanguage} we fixed the list of theorems to add and varied the axioms. What if we fix the axioms and vary the theorem?

\begin{theorem}\label{sets:select}
Every theory in Theorem~\ref{sets:anylanguage} has a presentation $\Pp$ as in that theorem and a primitive recursive sequence of distinct sentences $B_e$ with two-line proofs such that the following hold for both sequences and trees.
\begin{enumerate}
\item Every fixed bound is decidable in $\Pp$.
\item As $e$ varies, the sets $\Spec(\Pp+B_e)$ are exactly the $\Pi^0_3$ subsets of $\{5,6,\ldots\}$. Each $B_e$ gives the same set for sequences and trees.
\item Adding finitely many of these sentences gives the union of the sets for the individual additions.
\end{enumerate}
We can use the same sequence of sentences of pure equality for every language and theory. For Peano arithmetic we can also obtain (1)--(3) with finitely many schemata.
\end{theorem}

\begin{proof}
In the proof of Theorem~\ref{sets:mp} take the presentation before any additions. Use $B_e=D_{[\num e,0]}$. None of the indices $[\num e,0]$ has the form $[b,[\num f,0]]$. Thus when we add the sentences indexed by a finite set $E$ we have $G=\varnothing$ and $A\cap B=\varnothing$ in the notation of that proof. The set of undecidable bounds is
\[
                  \bigcup_{e\in E}\{k\ge5:\{x:V(e,k,x)\}\text{ is undecidable}\}.
\]
Take $E$ empty for (1) and a singleton for (2), using Lemma~\ref{sets:index}. This proves (3) as well. An omitted $B_e$ is never an axiom and follows in two lines by generalization. For Peano arithmetic this construction uses finitely many schemata.

For arbitrary $T$ start with the primitive recursive basis used in the proof of Theorem~\ref{sets:anylanguage}. Use the same patterns in every language and apply the bijection there to the whole presentation and to the $B_e$. Why do the sentences come out the same? On breaking up $B_e$ at $\to,\neg,\forall$ we reach just two copies of the same leaf
\[
                        H_e=([\num e,0]=0)\land C(0).
\]
The left conjunct cannot code an atom since its right side is 0. Thus $H_e$ is always missing and goes to the same formula $C_0(H_e)$ of pure equality.
\end{proof}

Can we decide from $e$ whether adding $B_e$ gives an undecidable five-line problem? Even if we know that all other bounds are decidable, this question is as hard as any $\Pi^0_3$ problem.

\begin{corollary}\label{sets:recognize}
For the presentation and sentences in the proof of Theorem~\ref{sets:select}, the set of indices $e$ for which $k\in\Spec(\Pp+B_e)$ is $\Pi^0_3$-complete for each fixed $k\ge5$. The set of $e$ for which $\kk(\Pp+B_e)<\infty$ is $\Sigma^0_4$-complete.
\end{corollary}

\begin{proof}
The enumeration argument in Section~\ref{bounds} works uniformly in $(e,k)$, giving the first upper bound. Quantifying existentially over $k$ gives the second.

For the converse we give primitive recursive many-one reductions. Let $\mathcal R(n,k)$ be any $\Pi^0_3$ relation and let $p$ be a primitive recursive pairing function with primitive recursive inverses. By Lemma~\ref{sets:index} we can find a program $a$ whose row $p(n,k)$ is undecidable exactly when $\mathcal R(n,k)$ holds. Insert $n$ into the program which on input $(k,x)$ runs program $a$ on $(p(n,k),x)$. Its index $e(n)$ is primitive recursive in $n$ and
\[
             \Spec(\Pp+B_{e(n)})=\{k\ge5:\mathcal R(n,k)\}.
\]
For a fixed $b\ge5$ take $\mathcal R(n,k)$ to be $k=b$ and $n\in X$ for any $\Pi^0_3$ set $X$. Only $b$ can be undecidable. We can supply the proof primitive recursively too. Generalize $R([\num{e(n)},0],0,C(0))$ and apply the bijection of Theorem~\ref{sets:anylanguage}. For a $\Sigma^0_4$ set $Y$ write $n\in Y$ as $\exists m\,Q(n,m)$ with $Q$ a $\Pi^0_3$ relation. Take $\mathcal R(n,k)$ to be $Q(n,k-5)$ for $k\ge5$. Now $\kk$ is finite if and only if $n\in Y$.
\end{proof}

\subsection*{How many axioms does a short proof need?}
\pdfbookmark[2]{How many axioms does a short proof need?}{rules-how-57184}\label{sets:oldpart}

Suppose we can decide the proof problem with the additional restriction that the proof use at most $q$ distinct axioms. Can allowing one more axiom give undecidability? We will get undecidability at $2q+1$ lines, the first bound at which the distinction matters. We can even give the algorithm a finite list of extra axioms. These count towards the length of the proof but are exempt from the limit of $q$.

\begin{theorem}\label{sets:moreold}
Fix $q\ge1$. Suppose that given a finite list $D$ of formulas, $k$ and a formula $F$, we can decide whether $F$ has a proof of at most $k$ lines after adding $D$ to the axioms, using at most $q$ distinct axioms outside $D$. Assume this for both sequences and trees.

With this requirement the characterization in Theorem~\ref{sets:intervals} holds with $2|S|+3$ replaced throughout by $2|S|+2q+1$. This also holds for every theory in Theorem~\ref{sets:anylanguage}. The tests in the converse can be primitive recursive.
\end{theorem}

\begin{proof}
Necessity follows from Theorem~\ref{eq:sublist}. In a tree with at most $q$ old leaves we use at most $q$ distinct old axioms, even if some occur more than once.

For the converse change only the programs in the proof of Theorem~\ref{sets:intervals}. For a label $j$ put $r=|S_j|$. Make row $k$ empty for $k<2r+2q+1$ and also at equality for a sequence label. The table of labels now works with $2r+2q+1$ in place of $2r+3$ and $2r+2q+2$ in place of $2r+4$. All the costs are unchanged.

Why do the empty rows give us an algorithm? Fix any finite list $D$ of additional formulas, not necessarily from our list of $B_i$. Let $b$ bound their sizes. Consider a proof of at most $K$ lines using at most $q$ distinct axioms outside $D$. Read a tree in sequence order with repetitions. As before, no stack formula on line $i$ has size greater than $b+50i$. Every implication larger than this is an old axiom, a suffix of a starting axiom or the intermediate implication in a repeated test. The same induction works since none of the additional axioms is this large.

Given the conclusion $H$ of a detachment, how large could the premises be? An implication of size at most $b+50K$ is harmless. In a stack operation or output the stack formula bounds the parameters. In an increment the conclusion displays both arguments. In removing an antecedent $B_i$ we have $i\le n$. In the first detachment from $X\to(X\to Y)$ we still see $X$. This leaves the detachments giving $Y_{j,\epsilon}(t,u)$. The only parameter we may lose is the common instance $C$ in a test using
\[
                         W_j(z,Z(u)\land C).
\]

Suppose $|Z(u)\land C|>b+50K$. Follow this formula back through the increments, removing any final generalization first. All the formulas we reach are large. Thus $z=\num l$ for some $l\ge r$, and we have used the starting axiom, $l-r$ different increment axioms and the final test axiom. In a repeated test we count $X\to(X\to Y)$ since the last major $X\to Y$ is itself large and must come from this axiom. All the axioms counted are larger than $b$, so none belongs to $D$.

The starting axiom requires $C\in\mathcal C$. Since the same $C$ occurs in the test, the program for this label accepts an input in row
\[
              k=3+2l+\epsilon\quad\text{or}\quad k=4+2l+\eta
\]
according as the test uses one or two detachments. In the first case $k\ge2r+2q+1$, and in the second $k\ge2r+2q+2$. Either way $l-r\ge q-1$. We have found at least $q+1$ distinct old axioms, a contradiction.

To be explicit, any $B_i$ used in a chain, even with one more quantifier, has size at most $2n+13$. A minor of the form $\Box^\eta W_j(z,G)$ in a final test has size at most $2|H|+2(b+50K)+30$ by the formulas for $W_j$ and $Y_{j,\epsilon}$. Thus in all cases both premises have size at most
\[
                      4|H|+2n+2(b+50K)+32.
\]
Undoing generalization decreases size. Discard unused lines and iterate the bound $K$ times starting at the target. We can now search all proofs up to this size, keeping the names in $D$, the target and the finite set fixed by the schemata, and trying at most $K$ times the size bound in new names. These permutations preserve the list and the number of distinct axioms outside it. This is a primitive recursive search. The bijection in Theorem~\ref{sets:anylanguage} carries the test to the given language, since it preserves lengths and equality of formulas.
\end{proof}

\begin{corollary}\label{sets:onemore}
For each $q\ge1$ every theory in Theorem~\ref{sets:anylanguage} has a presentation satisfying the algorithmic requirement of Theorem~\ref{sets:moreold} in which allowing $q+1$ distinct axioms gives undecidability at $2q+1$ lines with no additions. We can make this the only undecidable bound for both conventions without any restriction on the number of axioms. For Peano arithmetic finitely many schemata suffice.
\end{corollary}

\begin{proof}
Take $n=0$ and prescribe the singleton $\{2q+1\}$ for both conventions. After we discard unused lines a proof with at most $2q+1$ lines already has at most $q+1$ axiom lines.
\end{proof}

More generally we can make $2n+2q+1$ the only undecidable bound when all $n$ sentences have been added, with every bound decidable for every proper sublist. This is best possible since the full list must be the lower endpoint of its interval.

\subsection*{The names of the variables}
\pdfbookmark[2]{The names of the variables}{rules-the-62344}\label{sets:namepart}

Why require the axioms to be invariant under permutations fixing a finite set of variable names pointwise? At three lines we can dispense with this assumption. In a detachment using one new axiom the conclusion and this axiom determine the other premise. At four lines we can first generalize the new axiom. Which variable do we use?

The name $v_s$ can tell us that a program halts within $s$ steps. This saves one line in the interval condition for every nonempty $S$.

In particular we will see that one two-line theorem can change both thresholds from $\infty$ to 4 (Theorems~\ref{sets:free} and~\ref{sets:freeconverse}).

\begin{theorem}\label{sets:free}
Use modus ponens and generalization and suppose that axiom membership is decidable. With no assumption on variable names, conditions (1)--(3) of Theorem~\ref{sets:intervals} hold with $2|S|+3$ replaced throughout by
\[
                           h(|S|)=\max\{3,2|S|+2\}.
\]
\end{theorem}

\begin{proof}
The proof of (1) is unchanged. In proving (2) and (3) we used Lemma~\ref{sets:oneunknown} to test for proofs using the listed axioms and at most one other axiom. How much of that test still works?

We can test for proofs using only the list. Here we may still permute names outside the list and the target, since we need only check the rules. We can also allow one other axiom $A$, used any number of times, if we have no generalizations. As in Lemma~\ref{sets:oneunknown} give each axiom its own name and at each detachment pass on the name of the major. Every line named for a listed formula is a subformula of that formula. Those named for $A$ have the form $A_i$ where
\[
                      A_0=A,\qquad A_i=U_i\to A_{i+1}
\]
as long as possible.

At the first detachment from $A_i$ giving $A_{i+1}$ with this name, all earlier lines named for $A$ have index at most $i$. They are all larger than $U_i$. Thus $U_i$ is a subformula of a listed formula. After deleting unused lines, take the last line named for $A$. Unless this $A_j$ is the target, it must be a minor used with a major named for a listed formula. In that case $A_j$ too is a subformula of a listed formula. Putting back $j\le k$ antecedents gives finitely many possibilities for $A$. Check each for axiom membership and use the test for a finite list. The argument works for trees by reading the premises before the conclusion, keeping repetitions.

In a remaining proof in $\Pp_E$ choose one index for each distinct listed axiom used, giving $S\subseteq E$. Write $r=|S|$. With $a$ axiom lines, $m$ detachments and $g$ generalizations, a proof without unused lines has $m\ge a-1$. Either $a\ge r+2$, or $a\ge r+1$ and $g\ge1$. In either case
\[
                       k\ge a+m+g\ge 2a-1+g\ge2r+2.
\]
If $k=2r+2$ each line except the last is used exactly once. Thus for $k\ge3$ we have $h(r)\le k$ and if $h(r)=k$ we can use a tree, also when $k=3$.

Now suppose $E$ belongs to one of the two families at $k$ but no interval $[S,E]$ works. For each $S\subseteq E$ with $h(|S|)\le k$ choose a decidable sublist in $[S,E]$, allowing a tree test instead of a sequence test at equality. Together with the two preliminary tests this decides the problem for $E$. Indeed every remaining proof works in the sublist chosen for its $S$, and every affirmative answer gives a proof for $E$. This contradiction gives (2) and (3).
\end{proof}

\begin{theorem}\label{sets:freeconverse}
For every theory $T$ in Theorem~\ref{sets:anylanguage} the conditions in Theorem~\ref{sets:free} suffice. The characterization of thresholds in Theorem~\ref{thresholds} also holds with $2|S|+3$ replaced by $h(|S|)$. We can use a primitive recursive axiom set and the same list of distinct sentences of pure equality for every $T$ and every choice of the sets. For $i<n$ the shortest proof of $B_i$ in $\Pp_D$ has one line if $i\in D$ and two otherwise.
\end{theorem}

\begin{proof}
As before, take all bounds at or above each finite threshold. Thus it suffices to treat sets of bounds.

Choose the labels and the programs $e_j$ as in the proof of Theorem~\ref{sets:intervals}, replacing $2r+3$ by $h(r)$ and $2r+4$ by $h(r)+1$. Write $V(e_j,k,x)$ as $\exists s\,R(j,k,x,s)$ where $R$ is the primitive recursive test for halting within $s$ steps.

Use the bijection of Theorem~\ref{sets:anylanguage} to take the inverse image of all the theorems of $T$, including open formulas. We can now work in the language of arithmetic. Put $p=((0=0)\to(0=0))$ and $\Box F=\forall v_0\,F$. We will use
\[
 A_i=\neg\neg\forall v_i\,p,\qquad B_i=\Box A_i,\qquad H_z=\neg\neg A_z.
\]
Since $p$ is an instance of $F\to F$, all these sentences are theorems. Take as axioms all $A_i$, all $B_i$ for $i\ge n$ and all $\forall v_i\,H_z$. The $B_i$ for $i<n$ are the sentences we may add. Under the bijection of Theorem~\ref{sets:anylanguage} the leaf $0=0$ always becomes $C_0(0=0)$, so these give the same list in every language.

We want to get every theorem $F$ without giving it too short a proof. Put $G_0=\neg\neg p$ and $G_t=\Box^tG_0$. Take $G_0$ as an axiom and use the \emph{delay axioms}
\[
                           G_{t+5}\to F
\]
whenever $F$ has code at most $t$ and the program for the theorem set accepts it within $t$ steps. Use a numbering in which the code of a formula exceeds the codes of its proper subformulas and is at least every variable index in it, even at a vacuous quantifier. Each delay axiom follows from its consequent. Repeated generalization of $G_0$ gives all the antecedents.

Fix a label $j$ with interval $[S,E]$, write $r=|S|$, and put $\epsilon=1$ for a sequence label and 0 otherwise. For every $k\ge h(r)+\epsilon$ and every $x$ use a distinct code $z$ for $(j,k,x)$ with $z\ge k$, using primitive recursive pairing. Our remaining axioms are chains
\[
                   F_1\to\cdots\to F_m\to H_z.
\]
We specify each by listing its antecedents.

\begin{enumerate}
\item Use $\Box^{k-2}B_n$ alone. For each $c<n$ outside $E$ also use $\Box^{k-3}B_c$ alone.
\item For a tree label and $k\ge4$, use $k-2$ copies of $B_n$ in one chain.
\item Whenever $R(j,k,x,s)$ holds use the following chain. If $S$ is nonempty let $b=\min S$ and start with the $B_i$ for $i\in S\setminus\{b\}$ in increasing order. In either case finish with $1+\epsilon$ copies of
\[
 K=\begin{cases}
 \Box^{k-3-\epsilon}B_{n+s}& r=0,\\
 \Box^{k-2r-2-\epsilon}\forall v_s\,B_b& r>0.
 \end{cases}
\]
\end{enumerate}

For $r>0$ we record $s$ by generalizing $B_b$ once. For $r=0$ we choose $B_{n+s}$. Either way we can read $s$ from the last antecedent. This makes the test for a chain primitive recursive. It also explains why we cannot simply rename the variables. For $r>0$ replacing $\forall v_s$ by $\forall v_t$ can change the answer from yes to no if the program halts after $t$ steps but within $s$. Every chain is a theorem since $H_z$ is a theorem.

\medskip
\noindent\emph{Counting the lines.} To use part or all of a chain, count one line for the axiom and one per detachment. For each antecedent used, count one line per initial universal quantifier added to $B_i$, plus one for $B_i$ if $i\in D$ or $i\ge n$ and two otherwise. Count a repeated antecedent once in a sequence and each time in a tree.

Trace a detachment back along its major premises to a chain or a delay axiom. A delay axiom gives only subformulas of $F$ and requires $G_{t+5}$. Every proof containing $G_u$ contains $G_0,\ldots,G_u$. To see this, read a tree in sequence order if necessary. For $u>0$ the first $G_i$ with $i\ge u$ must come by generalization. A detachment would require an earlier $G_{t+5}$ with $t$ at least the code of $G_i$ and hence at least $i$. Hence $i=u$ and we can repeat the argument with $u-1$.

Suppose we reached a chain. Its successive suffixes used in the proof are distinct. In a sequence we must also pay for the distinct antecedents, which have the form $B_i$ for several indices $i$ and possibly one more formula obtained by prefixing universal quantifiers to a $B_b$ with a different index. For a required $B_i$ which is not an axiom we must have either $A_i$ or an implication with consequent $B_i$. These extra lines are different for different $i$, and none is a suffix of the chain.

If we used an antecedent with extra quantifiers in front of $B_b$, trace it backwards through generalizations until we get to $B_b$ or to a detachment. In the first case we have all the lines charged, counting $B_b$ as above. In the second case the formula obtained by detachment has some number $\ell$ of universal quantifiers in front of $B_b$. This detachment must come from a delay axiom with $t\ge\ell$. Stripping the initial universal quantifiers from $G_t$ gives $\neg\neg p$, different from every $A_i$. Thus the lines $G_0,\ldots,G_{t+5}$ are disjoint from all lines counted so far and more than pay the $\ell+2$ lines needed to reach this formula. For trees apply the same bound to each antecedent separately.

\medskip
\noindent\emph{Which rows matter?} The first chain in (1) costs $k+1$ lines. The chain for $c$ costs $k$ if $c\in D$ and $k+1$ otherwise. The chain in (2) costs $k$ lines in a sequence and $2k-3>k$ in a tree.

In (3) suppose $S\subseteq D$. When $r>0$ a sequence uses $r-1$ lines for the other $B_i$, $k-2r-\epsilon$ for $K$, one for the axiom and $r+\epsilon$ detachments, giving exactly $k$ lines. When $r=0$ we use $k-2-\epsilon$ lines for $K$ and $1+\epsilon$ detachments, again giving $k$ lines including the axiom. In a sequence each missing member of $S$ costs one more line. A tree pays for $K$ twice if $\epsilon=1$.

The code of $H_z$ is at least $z\ge k$. A delay axiom giving $H_z$ would therefore require $G_{t+5}$ with $t\ge k$, which we cannot prove in $k$ lines. Thus at bound $k$ the answer for $H_z$ is $V(e_j,k,x)$ when $D\in[S,E]$ and the row matters in the revised table. In all other cases it is independent of $x$. At smaller bounds the answer is no and at larger bounds it is yes.

For each fixed $m$ we can decide the problem off the set of $H_z$ by induction on $m$. At zero the answer is always no. Use a finite table for formulas of code at most $m$. For larger formulas we can rule out a final detachment whose major premises lead back to a delay axiom. Indeed we would need $G_{t+5}$ with $t>m$. Test for an axiom. For a universal formula remove the quantifier and try the bound $m-1$. This never requires testing an $H_z$ since every $\forall v_i\,H_z$ is an axiom. For an implication try each way it can be a suffix of a chain, using the count above. There are only finitely many possibilities since we can read $z$ from the consequent and, in (3), $s$ even from the last antecedent.

For $H_z$ of code at most $m$ use the same finite table. Otherwise no delay axiom can give $H_z$ within $m$ lines. Thus if $z$ is unused the answer is no. For the remaining $z$ we need at most three rows per interval at $m$. Thus the problem is decidable if all the rows that matter at $m$ are decidable. Conversely each such row reduces to the problem by $x\mapsto H_z$.
\end{proof}

\newpage
\begin{corollary}\label{sets:names}
For every theory in Theorem~\ref{sets:anylanguage} there is a presentation with modus ponens, generalization and a primitive recursive axiom set in which adding one sentence with a two-line proof changes $\Spec$ from $\varnothing$ to $\{4\}$ for both sequences and trees.
\end{corollary}

\begin{proof}
Take $n=1$, $S=E=\{0\}$ and prescribe undecidability only at 4 for both conventions on this interval. Use the common label $j$ for this interval and let $z$ code $(j,4,x)$. Here are the four lines when $R(j,4,x,s)$ holds.
\[
                B_0,\qquad \forall v_s\,B_0,\qquad
                (\forall v_s\,B_0)\to H_z,\qquad H_z.
\]
Before adding $B_0$ we need $A_0$ too. For every $x$ the axiom $\Box^2B_1\to H_z$ in (1) gives five lines.
\end{proof}

\section{Undecidable bounds for sequences and trees}\label{sec:reuse}\thispagestyle{sharedappendixpage}

Since we can use a proof tree as a sequence, we have $L_k^{\rm tree}\subseteq L_k^{\rm seq}$ for each $k$. How does the first undecidable bound for sequences compare with the first undecidable bound for trees?

\begin{theorem}\label{sets:reuse}
For any two $\Pi^0_3$ subsets $S,T$ of $\{2,3,\ldots\}$ we can choose a single finite list of axiom and rule schemata for the theory of the one-element structure of Appendix~\ref{sets:base} with $\Spec^{\rm seq}=S$ and $\Spec^{\rm tree}=T$.
\end{theorem}

\begin{proof}
Return to the one-element structure and the ordinary rules of Appendix~\ref{sets:base}. Take two computably enumerable relations $V_s(n,x),V_t(n,x)$ giving the desired undecidable rows at $k=n+2$ by Lemma~\ref{sets:index}. Use the schemata of Lemma~\ref{sets:pattern} with a common $\mathcal C$ and with patterns $P_s,P_t$ obtained by fixing the indices $s,t$ for which $V_s(n,x)=V(s,n,x)$ and $V_t(n,x)=V(t,n,x)$. As in Appendix~\ref{sets:base}, form $W(z,u,C),T_s(z,u),T_t(z,u)$ by putting $2,10,8$ negations respectively in front of $H\to H$. For $W$ take $H=Z(z)\land(Z(u)\land C)$ and for both targets take $H=Z(z)\land Z(u)$, where $Z(v)$ means $v=0$. Take
\[
    W(0,u,C)\quad(C\in\mathcal C),\qquad
    \frac{W(z,u,C)}{W(Sz,u,C)}.
\]
Write $W=W(z,u,C)$ and $W_r=W(z,u,P_r(z,u,\mathbf y))$ for $r=s,t$. Use the following final rules.
\[
 \frac{W_s\qquad W_s}{T_s(z,u)},\qquad
 \frac{W_t}{T_t(z,u)},\qquad
 \frac{W\qquad W}{T_t(z,u)},\qquad
 \frac{W(Sz,u,C)}{T_r(z,u)}\quad(r=s,t).
\]
In a sequence the same line can supply both occurrences of a repeated premise.

At a fixed bound ordinary proofs give only finitely many exceptions up to renaming. At $z=\num n$ the chain for $W$ costs $d=n+1$ lines. Using it twice in a final rule costs $d+1$ lines in all for sequences and $2d+1\ge d+2$ for trees. The rule with premise $W(Sz,u,C)$ takes $d+2$ lines in all for every closed $u$ in either convention. At $k=d+1$ the choices are
\[
\begin{array}{c|cc}
        &\text{sequences}&\text{trees}\\ \hline
 T_s(\num n,u)&\{\num x:V_s(n,x)\}&\varnothing\\
 T_t(\num n,u)&\text{all closed terms}&\{\num x:V_t(n,x)\}
\end{array}
\]
Thus the two tests are independent.
\end{proof}

\subsection{Proof of Theorem~\ref{sets:identity}}\label{sets:identproof}

How can we use the same premise twice when the only rules are modus ponens and generalization? Take the axiom $A\to(A\to T)$. Given a proof of $A$ with $l$ lines we get $T$ in $l+3$ lines in a sequence. The corresponding tree has $2l+3$ lines. There is one more formula to consider than in Theorem~\ref{sets:reuse}, namely the intermediate implication $A\to T$. This formula still displays $A$, so we can check the proposed premise without a search.

Use the stack presentation of Appendix~\ref{sets:rules} with $M(H)=\neg^2(H\to H)$. Call the prescribed pairs before and after the addition the old and new pairs. By Lemma~\ref{sets:index} choose four indices $e$, one for each pair and each convention, so that the row $\{x:V(e,k,x)\}$ is undecidable exactly at the desired bounds. At three lines we can use the sequence index for both conventions since the two sets in each pair agree at three.

Each step increasing $n$ will cost two lines. To cover both parities write
\[
      k=3+2n+d,\qquad
      \begin{cases}
      n=d=0&\text{if }k=3,\\
      d=1+\epsilon,\quad \epsilon=0,1&\text{if }k\ge4.
      \end{cases}
\]
As in Appendix~\ref{sets:rules} apply Lemma~\ref{sets:pattern} to $V(e,3+2n+d,x)$ with the four inputs $\num e,z,u,\num d$. For each of the four indices $e$ write $P$ for the resulting pattern and $C$ for the other schema, with independent parameters suppressed. Thus $P$ displays $z,u$, and we can make $P=C$ exactly when
\[
             z=\num n,\qquad u=\num x,\qquad V(e,3+2n+d,x).
\]
We will put $P$ and $C$ on opposite sides of an implication.

As before put $p=(0=0)$ and $\Box F=\forall v_0\,F$. Define
\[
 \begin{aligned}
 D(z;P,C)&=\neg^4\big(((S0=z)\land P)\to((S0=z)\land C)\big),\\
 I(z;P,C)&=\neg^4\big(((0=z)\land P)\to((0=z)\land C)\big)\qquad(z\ne0).
 \end{aligned}
\]
Here $z\ne0$ is a syntactic condition. For the version adding $F\to F$ take
\[
               I(0;P,C)=(p\land P)\to(p\land C).
\]
For the version adding $\Box(F\to F)$ put a $\Box$ in front of this implication. We need only finitely many schemata since we can distinguish $0$ from a variable, a successor, a sum or a product.

Write $D(z,W)=D(z;W,W)$ and $I(z,W)=I(z;W,W)$. Take the axiom schemata
\[
 D(0,W),\qquad D(z,W)\to D(Sz,W),\qquad
 I(z,W)\to I(Sz,W)
\]
with $W$ arbitrary. In the first version take also $M(p)\to(F\to F)$, and in the second take $F\to F$. Since $M(p)$ is an axiom, the proposed additions have proofs with three and two lines, respectively.

Before the addition put $\lambda=2$ in the first version and $\lambda=1$ in the second. Afterwards put $\lambda=0$ in both. Our proofs of $D(\num n,W)$ and $I(\num n,W)$ now have lengths
\[
                       1+2n,\qquad 1+2n+\lambda.
\]
We use this saving twice. After the addition we can obtain all the old targets at the shorter length. At the same length we can test the new rows.

\subsection*{Axiom schemata for the two pairs}
\pdfbookmark[2]{Axiom schemata for the two pairs}{reuse-axiom-4869}

For the old pair use the five indices $i=0,1,2,3,4$ and for the new pair use $5,6,7,8,9$. As in Appendix~\ref{sets:base}, $Z(u)$ means $u=0$. Write
\[
          T_i(z,u)=\neg^6(H\to H),\qquad H=((\num i=z)\land Z(u)).
\]
For the old pair abbreviate $T_0$ by $T$ and, for a given $\epsilon$, abbreviate $T_{1+\epsilon},T_{3+\epsilon}$ by $T_s,T_t$, respectively. Use the same notation for the new pair with five added to the indices. The subscript tells us which pair, convention and $\epsilon$ to use when $k\ge4$. The target $T$ is for the common test at three.

First suppose $k\ge4$ and write $T_r$ for $T_r(z,u)$. Put $B=\Box^\epsilon D(z,Z(u))$ and for $r=s,t$ put
\[
 A_r=\begin{cases}
 \Box^\epsilon D(z;P_r,C_r)&\text{for the old pair},\\
 \Box^\epsilon I(z;P_r,C_r)&\text{for the new pair},
 \end{cases}
\]
where $P_r$ uses the index $e$ for the indicated pair and convention $r$, with $d=1+\epsilon$. For both pairs take the following axiom schemata, with $w$ any variable.
\[
\begin{array}{ll}
 A_s\to(A_s\to T_s),\\
 \Box A_t\to T_t, & B\to(B\to T_t),\\
 \Box^2 B\to T_r, & \Box^2 B\to\forall w\,T_r\qquad(r=s,t).
\end{array}
\]
For the old pair include also
\[
                      \Box^{1+\epsilon}I(z,Z(u))\to T_r.
\]

At $z=\num n$ put $l=1+2n+\epsilon$, so $k=l+3$. We can prove $B$ in $l$ lines. When $P_r=C_r$ we can prove $A_r$ in $l$ lines for the old pair and $l+\lambda$ for the new pair.

Using $A_s$ twice to get $T_s$ takes three more lines in a sequence. In a tree even $2l+3$ exceeds $k$. To get $T_t$ from $A_t$ use $\Box A_t\to T_t$. This takes three more lines in either convention, giving $k$ lines for the old pair and $k+\lambda$ for the new pair. In a sequence $B\to(B\to T_t)$ also gives $T_t$ in $k$ lines for every $u$.

From $\Box^2 B$ we get each target and each of its first generalizations in $k+1$ lines for every $u$. The extra schema gives both old targets in $k+\lambda$ lines for every $u$.

Which targets have proofs in $k$ lines? Before the addition consider the old pair. In a sequence $T_s$ tests row $k$ of the sequence program and $T_t$ always succeeds. In a tree $T_s$ always fails and $T_t$ tests row $k$ of the tree program. For the new pair we get only $T_t$ in sequences, for every $u$. After the addition both old targets always succeed and the tests apply to the new pair. We verify this for targets with more than $c4^k$ symbols, with $c$ independent of $k$.

At $k=3$ take $z=0$, $d=0$ and use $T=T(0,u)$ for the corresponding pair. Take
\[
 \begin{array}{ll}
 D(0;P,C)\to T&\text{for the old pair},\\
 I(0;P,C)\to T&\text{for the new pair}.
 \end{array}
\]
For both pairs take $\Box D(0,Z(u))\to T$ and the same axiom with consequent $\forall w\,T$. For the old pair take also $I(0,Z(u))\to T$. Thus at three lines we have the old test before the addition and the new test afterwards. At four lines all these targets and their first generalizations are available.

\subsection*{Lengths of shortest proofs}
\pdfbookmark[2]{Lengths of shortest proofs}{reuse-lengths-7513}

\phantomsection\label{mp:largelines}Discard any detachment with an implication $F\to F$ as major premise, since it simply repeats the minor premise. As in Appendix~\ref{sets:rules} we trace a proof backwards from a large conclusion. This time call a line large if its size exceeds $c4^i$, where $i$ is its line number in a sequence or the number of lines in its subtree.

Why change the cutoff? In going from $A_s$ to $A_s\to T_s$ the increase in size can be unbounded. However $A_s$ displays the terms $z,u$ used in $T_s$, so the size of the implication is at most three times the size of $A_s$ plus a constant. The same estimate works for $B\to T_t$, the steps increasing $z$ and the steps giving the targets or their first generalizations. Take $c$ at least as large as the additive constants in these estimates, the size of $M(p)$ and the increases for the stack operations and generalization. For these detachments a minor premise of size at most $c4^i$ gives a conclusion of size at most $3c4^i+c\le c4^{i+1}$. We must consider $M(p)\to(F\to F)$ separately. Detaching $M(p)$ gives an arbitrarily large identity.

No $M(H)$ is large. Every large implication is an axiom, an identity $F\to F$ or one of the intermediate implications
\[
                          A_s\to T_s,\qquad B\to T_t.
\]
Indeed, in the induction of Appendix~\ref{sets:rules} detaching from an intermediate implication only gives a target, and detaching from $M(p)\to(F\to F)$ gives an identity. Neither gives a stack formula. Neither intermediate implication is an identity, since its two sides differ in form. Nor is either an axiom. Its antecedent cannot be $M(F\land p)$, and the displayed tests for the same target use a different prefix length or a different one of $D,I$.

Only an identity can be a large implication with conjunctive antecedent. Thus a large $(p\land P)\to(p\land C)$ requires $P=C$. Before adding $F\to F$ we need three lines for such an identity, namely $M(p)$, $M(p)\to(F\to F)$ and $F\to F$. Two lines give only an axiom or its generalization. In the second version the identity is an axiom and its first generalization costs two lines before the addition. This proves the count for $I$ at zero.

At a nonzero index a large $D$ or $I$ requires a successor step. Tracing back to zero shows that the index is a numeral and the two fields agree. We start $D$ at zero with its axiom. Each prefix quantifier costs one more line. An intermediate implication displays its entire minor premise, so we can check the instances $P_s,C_s$ and compare them without searching for a common instance.

In a sequence the implications increasing $z$, the successive $D$ or $I$ formulas, their generalizations, the final axiom and its successive detachments are distinct by their forms, indices and numbers of initial quantifiers. None of the steps following $I(0,W)$ repeats either line used to obtain the identity. In a tree the step with a repeated premise requires two proofs of it. When the target is large both copies are large, since the terms of the target occur in the premise. This proves the claimed counts.

For a target with $z$ a numeral in the indicated range and $h\ge1$ initial quantifiers, $k+h$ lines always suffice. The first quantifier is free in the unconditional proof of length $k+1$, and we can save at most one line on the target. An intermediate implication costs two lines more than its minor premise, plus one per prefix quantifier.

The other large conclusions are axioms, identities or their generalizations. An identity costs one line if it is an axiom and three otherwise. Count one line per initial quantifier, except that after adding $\Box(F\to F)$ the innermost quantifier on an identity is free if its name is $v_0$.

Fix a bound $j$. As in Appendix~\ref{sets:rules} the formulas of size at most $c4^j$ give a finite table up to renaming. Among larger conclusions only the targets with $k=j$ and no initial quantifier can require a row test. Conversely if $x>c4^j$ then $\num x$ alone has more than $c4^j$ symbols. Thus the target with $u=\num x$ recovers the row for every such $x$. Changing finitely many answers preserves decidability. This proves Theorem~\ref{sets:identity} for Peano arithmetic.

For the other theories use the bijection of Theorem~\ref{sets:anylanguage}. It takes each of the schemata $F\to F$ and $\Box(F\to F)$ onto the corresponding schema of the given language since it commutes with implication and generalization.

\subsection*{Uniform decidability before the addition}
\pdfbookmark[2]{Uniform decidability before the addition}{reuse-uniform-19278}

Drop the condition in Theorem~\ref{sets:identity} on the lengths of the proofs of the added axioms. Can we start with one algorithm for all $k$ and still prescribe both sets of undecidable bounds after the addition?

\begin{corollary}\label{sets:uniform-before}
For any admissible pair there is a presentation of Peano arithmetic in which one algorithm decides the problem for all $k$ in both conventions and adding $F\to F$ gives the prescribed pair. The same holds for adding $\Box(F\to F)$.
\end{corollary}

\begin{proof}
In Theorem~\ref{sets:identity} choose empty relations for the old pair. Omit $M(p)\to(F\to F)$ in the first version or $F\to F$ in the second.

After the addition $I(0,W)$ is an axiom, so the proof for the targets is unchanged. Among large implications, an identity or an implication with antecedent $M(p)$ must be an axiom. Neither can be an intermediate implication and we have removed the schema giving identities by detachment. With a universal prefix, test for an axiom before removing each initial quantifier at a cost of one line. This covers the added schema $\Box(F\to F)$.

Before the addition no large implication has a conjunctive antecedent. Thus no $I$ at zero is large. In the second version its initial $\Box$ could only come from generalization. Tracing back the successor steps rules out every large $I$. A large $D$ cannot give a conditional old test either, since equality of its two fields would give an element of the empty relation. Thus every minor premise used for a conditional test in $j$ lines has size at most $c4^j$.

Work backwards in a proof of at most $j$ lines. Both premises of a detachment giving $F$ have size at most $b(|F|+4^j)$ for an effective constant $b$. We need only check large implications. Stack operations and ordinary axioms require a stack as minor. Successor steps retain $W$. The unconditional targets display $z,u$, and we just bounded the minors for the conditional tests. The first of two detachments of the same premise retains it in the conclusion.

After discarding unused lines we can bound every line by iterating this estimate $j$ times. Search up to renaming as in Appendix~\ref{sets:rules}. This works for both conventions with $j$ as input.
\end{proof}

\section{Adding one sentence}\label{sets:individual}\thispagestyle{sharedappendixpage}

What changes if we add one sentence instead of all instances of $F\to F$? We get a new restriction at five lines. Recall that an admissible pair consists of two $\Pi^0_3$ subsets of $\{3,4,\ldots\}$ which agree on membership of 3. The first set gives the undecidable bounds for sequences and the second those for trees.

\begin{theorem}\label{sets:jointchange}
Use modus ponens and generalization in the language $0,S,+,\cdot,=$. Require a decidable axiom set invariant under variable permutations fixing a finite set of names pointwise. For admissible pairs $(S,T)$ and $(S',T')$ we can go from the first pair to the second by adding one sentence as an axiom if and only if
\[
 S'\cap\{3,4\}\subseteq S,\qquad T'\cap\{3,4\}\subseteq T,
 \qquad 5\in S'\ \Longrightarrow\ 5\in S\cup T'.
\]
In the construction we can fix the set of theorems to be the theorems of Peano arithmetic or those of first-order logic with equality, and add just $\forall v_0(0=0)$, which already has a two-line proof.
\end{theorem}

For example, starting with both sets empty, we can introduce undecidability at five lines for trees alone or for both conventions, but not for sequences alone. At six lines all four choices are possible.

\begin{proof}
Suppose we obtain $\Pp'$ from $\Pp$ by adding a finite list of sentences as axioms. The restrictions at three and four follow from Corollary~\ref{eq:transfer}. At five we have
\[
      L^{\rm seq}_5(\Pp')=
      L^{\rm seq}_5(\Pp)\cup L^{\rm tree}_5(\Pp')\cup E
\]
where $E$ is the set of sentences having a proof sequence of at most five lines using only the listed axioms and at most one other axiom. This set is decidable by Lemma~\ref{sets:oneunknown}.

To see the equality, discard unused lines. If the sequence uses no new axiom or is a tree, its conclusion belongs to one of the first two sets on the right. Otherwise some line is used twice, so there are at least as many edges as vertices. With $a$ axioms, $m$ detachments and $g$ generalizations we get $a+m+g\le 2m+g$. Thus $2a\le5$. Since one axiom is new, the conclusion belongs to $E$. The reverse inclusion follows since we can use any tree as a sequence. Hence if $5\notin S\cup T'$ then $5\notin S'$, proving necessity.

\subsection*{Proofs with at least six lines}
\pdfbookmark[2]{Proofs with at least six lines}{reuse-proofs-14040}

Keep the stack, $D(0,W)$ and $D(z,W)\to D(Sz,W)$ from the proof of Theorem~\ref{sets:identity}. Use $I(z,W)$ for successors $z$, starting with $I(S0,W)$. We do not need $I(0,W)$. Put $p=(0=0)$ and $\Box F=\forall v_0\, F$. In place of the axioms giving identities take
\[
             p,\qquad H\to I(S0,W),\qquad I(Sz,W)\to I(SSz,W),
             \qquad H=\Box p,
\]
with $W$ arbitrary. We add just $H$, which has a two-line proof by generalization. We use here that both starting theories prove $p$.

Set $\lambda=1$ before the addition and $\lambda=0$ afterwards. Then $H$ costs $1+\lambda$, and for $n\ge1$ our proofs of $D(\num n,W)$ and $I(\num n,W)$ have lengths
\[
                     1+2n,\qquad 1+2n+\lambda.
\]
Thus for $k=4+2n+\epsilon\ge6$ we can use exactly the same tests as in Theorem~\ref{sets:identity}. Take $z$ of the form $Sz'$ in those schemata, including the extra schema for the old pair. Again the old pair gives the tests before the addition and the new pair gives them afterwards.

\subsection*{Three, four and five lines}
\pdfbookmark[2]{Three, four and five lines}{reuse-three,-15011}

At $z=0$ keep the tests for the old pair from the proof of Theorem~\ref{sets:identity}, omitting the extra implications involving $I$. We have the common test at three and separate tests for sequences and trees both at four ($\epsilon=0$) and at five ($\epsilon=1$). Each test uses the corresponding row of the old pair, whether decidable or undecidable.

If the new pair calls for decidability at that bound and in that convention, include also
\[
                       \Box^{k-3}H\to T_i(0,u)
\]
for the corresponding target. This gives all its instances at cost $k+\lambda$, so the test matters only before the addition. At three and four this suffices by the first two conditions of the theorem.

At five we need one more test. Index 5 was reserved for the common test at three for the new pair. We do not need that test, so we can use index 5 for the new tree row at five. Take $z=S0$, $d=0$ and the tree index of the new pair, so $3+2n+d=5$. For $T=T_5(S0,u)$ take
\[
 I(S0;P,C)\to T,\qquad
 \Box D(S0,Z(u))\to T,\qquad
 \Box D(S0,Z(u))\to\forall w\,T.
\]
If $P=C$ the first axiom gives $T$ in $5+\lambda$ lines. The other two give $T$ and $\forall w\,T$, respectively, in six lines for every $u$. If $5\notin S'$ include also
\[
                L\to(L\to T),\qquad L=\Box D(0,Z(u)).
\]
This gives all instances in five lines in a sequence and takes seven in a tree.

After the addition the new test gives undecidability at five for trees exactly when $5\in T'$. For sequences it gives undecidability when $5\in S'\cap T'$. If $5\in S'\setminus T'$, the condition $5\in S'\Rightarrow5\in S\cup T'$ gives $5\in S$, so we get undecidability from the old sequence test for $T_2(0,u)$. If $5\notin S'$, both sequence tests give all instances after the addition.

There are two exceptions to the backwards size estimate of Theorem~\ref{sets:identity}. A large $I(S0,W)$ and a large target obtained using $\Box^{k-3}H$ can have a small minor premise. Even the longest prefix $\Box^2 H$ requires only $p,H,\Box H,\Box^2 H$. If there is no detachment from $M(F\land p)\to F$, the only way to get such a prefix is to start with $p$ or the added $H$ and generalize. Otherwise the first such detachment already requires four lines distinct from all the lines counted for the tests, namely $M(p)$, a stack instruction, the first nonempty stack and the implication used for the detachment. This proves the lower bounds also for sequences.

For the extra test at five the axiom $\Box D(S0,Z(u))\to\forall w\,T$ still gives every first generalization at six. The intermediate implication $L\to T$ cannot be an axiom since the antecedent of the unconditional axiom for $T$ uses $D$ at $S0$ instead of $0$. The argument on p.~\pageref{mp:largelines} for the other large conclusions is unchanged. They have decidable tests at each fixed bound. This proves sufficiency.
\end{proof}

\subsection*{Which thresholds can we change?}
\pdfbookmark[2]{Which thresholds can we change?}{reuse-changing}

\begin{corollary}\label{sets:firstchange}
Let $(a_s,a_t)$ and $(b_s,b_t)$ be pairs of elements of $\{3,4,\ldots\}\cup\{\infty\}$. In each pair suppose that either both entries are 3 or neither is 3. Use modus ponens and generalization with a decidable axiom set invariant under variable permutations fixing a finite set of names pointwise. We can choose a presentation of Peano arithmetic in which adding $\forall v_0(0=0)$ as an axiom changes the thresholds for sequences and trees from $(a_s,a_t)$ to $(b_s,b_t)$ if and only if
\[
\begin{gathered}
            a_i\le b_i\quad\text{or}\quad b_i\ge5\qquad(i=s,t),\\
            b_s=5\quad\Longrightarrow\quad a_s\le5\quad\text{or}\quad b_t\le5.
\end{gathered}
\]
In the construction the sentence already has a two-line proof. Allowing any finite list of sentences gives exactly the same possible changes. Both assertions also hold for first-order logic with equality in the language $0,S,+,\cdot,=$.
\end{corollary}

\begin{proof}
The necessity argument in Theorem~\ref{sets:jointchange} applies to any finite list. If $b_i\le4$, then $b_i$ was already an undecidable bound in convention $i$, so $a_i\le b_i$. If $b_s=5$, then $5\in S\cup T'$ in the notation of the theorem, giving the second condition.

Why might we need more than the first undecidable bound? Suppose we want to go from $(4,\infty)$ to $(5,\infty)$. Since $5\in S'$ and $T'$ is empty, Theorem~\ref{sets:jointchange} requires $5\in S$. Taking $S=\{4,5\}$ and $S'=\{5\}$ works.

To prove sufficiency take the following set for each of the four thresholds $a$.
\[
                 U_a=\{k\in\N:k=a\text{ or }a\le k\le5\}.
\]
Thus $U_\infty=\varnothing$ and $\min U_a=a$ in every case. Both pairs of sets are admissible. For $k\le5$ we have $k\in U_a$ exactly when $a\le k$. Thus at three and four the required inclusions follow from the first condition. If $5\in U_{b_s}$, then either $b_s\le4$, giving $a_s\le b_s$, or $b_s=5$, giving $a_s\le5$ or $b_t\le5$. In either case $5\in U_{a_s}\cup U_{b_t}$. Apply Theorem~\ref{sets:jointchange}.
\end{proof}

\clearpage
\section{The postulates of Santos and Kahle}\label{sk:appendix}

Santos and Kahle \cite[pp.~478--479]{SK} take only $\to,\neg,\forall$ as primitive. They use modus ponens and generalization, from $A$ to $\forall x\,A$. The first six axiom schemata are
\[
\begin{aligned}
 \mathrm{L1}.\ & (A\to(B\to D))\to((A\to B)\to(A\to D)),\\
 \mathrm{L2}.\ & A\to(B\to A),\\
 \mathrm{L3}.\ & (\neg A\to\neg B)\to(B\to A),\\
 \mathrm{L4}.\ & \forall x\,A(x)\to A(t),\\
 \mathrm{L5}.\ & \forall x\,(A\to B)\to(\forall x\,A\to\forall x\,B),\\
 \mathrm{L6}.\ & A\to\forall x\,A.
\end{aligned}
\]
In L4 the term must be free for $x$, and in L6 the variable $x$ must not be free in $A$. Put $A\land B=\neg(A\to\neg B)$ and $\exists x\,A=\neg\forall x\,\neg A$.

L7--L11 are the universal closures of
\[
\begin{aligned}
 \mathrm{L7}.\ & x=x, & \mathrm{L8}.\ & x=y\land y=z\to x=z,\\
 \mathrm{L9}.\ & x=y\to y=x, & \mathrm{L10}.\ & x=y\land u=v\to x+u=y+v,\\ \mathrm{L11}.\ & x=y\to Sx=Sy.
\end{aligned}
\]
Q1--Q7 are the universal closures of
\[
\begin{aligned}
 \mathrm{Q1}.\ & Sx=Sy\to x=y, & \mathrm{Q2}.\ & \neg(0=Sx),\\ \mathrm{Q3}.\ & x+0=x, & \mathrm{Q4}.\ & x+Sy=S(x+y),\\
 \mathrm{Q5}.\ & x\cdot0=0, & \mathrm{Q6}.\ & x\cdot Sy=x\cdot y+x,\\ \mathrm{Q7}.\ & \neg(x=0)\to\exists y\,(x=Sy).
\end{aligned}
\]
We close the formulas as displayed, in order of first occurrence, before choosing names for the variables. For example L9 has two quantifiers even if we give $x$ and $y$ the same name. In Q7 take $y\ne x$, since otherwise the consequent would be $\exists x\,(x=Sx)$. Finally PA1 is
\[
        A(0)\land\forall x\,(A(x)\to A(Sx))\to\forall x\,A(x)
\]
with $x$ free in $A(x)$. We allow parameters.

Santos and Kahle \cite[p.~479]{SK} start with a formula $\varphi$ in which $y$ is free and $x$ is substitutable for $y$. Put $A(x)=\varphi[x/y]$. For ordinary induction take $x=y$ or require that $x$ is not free in $\varphi$. Then $A(0)=\varphi[0/y]$ and $A(Sx)=\varphi[Sx/y]$. On p.~\pageref{sk:indvar} we show why we need the restriction.

We count applications of the two rules in a tree, as in \cite[p.~481, Definition~3.1 and proof of Theorem~3.14]{SK}. A tree with $a$ leaves and $g$ generalizations has $a-1$ detachments and $a-1+g$ inferences. In this system our short trees for Theorems~\ref{sk:main} and~\ref{sk:apart} use only L1, L2 and L4. For Kleene's axioms and rules see Appendix~\ref{seq:system}.

We use the same construction for Theorems~\ref{sk:main} and~\ref{sk:apart} with different choices of lengths. Fix a computably enumerable undecidable set $E$. Given $t$ we construct a sentence and supply a proof tree in each system. If $t\notin E$, even a sequence needs at least as many steps as the given tree, counting inferences for Theorem~\ref{sk:main} and lines or inferences for Theorem~\ref{sk:apart}. Suppose $t\in E$. In Theorem~\ref{sk:main} we shorten the proof for Santos and Kahle from $k+1$ inferences to $k$ for each $k\ge592$. In Theorem~\ref{sk:apart} we obtain trees with at most $k$ lines in both systems. Here the given trees have $m$ lines or $m$ inferences, according to which version of the theorem we use.

Why the quadratic bound in Theorem~\ref{sk:apart}? Give a bit to each of $r$ rows and $c$ columns. For each choice of the bits we make four lists of terms, one for each of four squares. When $t\in E$ all $2^{r+c+2}$ lists are substitution instances of a single list. In the system of Santos and Kahle we can double the number of instances for just 12 inferences. When $t\notin E$, for some square we will need nearly $rc$ variables even to get a small fraction of its lists from one list. The starting point is a question about four terms.

\subsection{Four terms}\label{sk:four}

Put four terms in a square. Can we get all four by substitution in one term? For each variable in the common term we require that its value depend only on the row or only on the column. For example
\[
                     \begin{pmatrix}
                       a+c&a+d\\ b+c&b+d
                     \end{pmatrix}
\]
works, taking $x+y$ with $x=a,b$ in the first and second rows and $y=c,d$ in the first and second columns. There is no restriction on the number of occurrences of a variable.

Let $p$ be a variable. Read a term in $0,p,+$ as a binary tree. Its \emph{mask} is the set of addresses of the leaves $p$, using 0 for left and 1 for right. For example $(p+0)+p$ has mask $\{00,1\}$. The mask of $0$ is empty. The mask of $p$ is $\{\epsilon\}$, where $\epsilon$ is the empty word. To add masks, prefix 0 to the addresses of the first and 1 to those of the second, and take the union. Every mask is a finite antichain in the prefix order.

For a square $\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)$ of terms in $0,p,+$ obtained by these row and column substitutions we have
\begin{equation}\label{sk:balance}
                 [A]+[D]=[B]+[C],
\end{equation}
where brackets denote indicator functions of masks and addition outside the brackets is ordinary addition of functions. Indeed this holds for each variable separately, and prefixing addresses preserves the equation.

\begin{lemma}\label{sk:matrix}
Fix a computably enumerable set $E$. Given $t$ we can construct four squares of terms in $0,p,+$ and unknowns $X_1,\ldots,X_x,Y_1,\ldots,Y_y$, where $x=5$ and $y=59$, with the following properties.
\begin{enumerate}
\item If $t\in E$ we can give the unknowns values in $0,p,+$, using only $0,+$ for the $X$'s, so that all four squares are of the form
\[
                   \begin{pmatrix}
                        U(0,c_0)&U(0,c_1)\\
                        U(b_s,c_0)&U(b_s,c_1)
                   \end{pmatrix}
                \qquad (0\le s<4).
\]
Here $U(z,z')$ is one term in $0,p,+,z,z'$ and $b_s,c_0,c_1$ are terms in $0,p,+$.
\item If we can assign masks to the unknowns, using the empty mask for every $X$ and $\{\epsilon\}$ for $p$, so that \eqref{sk:balance} holds in every square, then $t\in E$.
\end{enumerate}
\end{lemma}

We defer the proof of Lemma~\ref{sk:matrix} to Sections~\ref{sk:walks}--\ref{sk:switch}. The distinction between the two conclusions of the lemma is useful. In building a proof we need actual substitutions. In reading a proof it will suffice to recover masks satisfying the equations.

\subsection{How many variables do we need?}\label{sk:rank}

Take $r$ rows and $c$ columns, where $1\le r\le c$. Give each row and column a bit. Add two rows with bits fixed at 0 and 1, and two columns with bits fixed at 0 and 1. Use two more bits, the \emph{selector}, to choose one of the four squares in Lemma~\ref{sk:matrix}.

For each of the $M=2^{r+c+2}$ choices make a list of $(r+2)(c+2)$ terms. In position $(i,j)$ put the entry of the chosen square in row $x_i$ and column $y_j$, where $x_i,y_j$ are the bits on row $i$ and column $j$. Number both the rows and the columns of each square 0 and 1. Read the positions in the same order each time.

Suppose $t\in E$ and substitute the terms given by the lemma. All our lists are instances of one list. In the first $r$ rows and $c$ columns put $U(z_i,w_j)$, using one variable per row and one per column. For the extra rows use $0,e_0$ in place of $z_i$ and for the extra columns use $c_0,c_1$ in place of $w_j$. Here $e_0$ is a fresh variable. For square $s$ use $0$ or $b_s$ for $z_i$ according as $x_i$ is 0 or 1, use $c_{y_j}$ for $w_j$ and put $b_s$ for $e_0$.

Take $r=c=15$. If $t\in E$, varying the 31 variables $z_i,w_j,e_0$ suffices for all the lists. If $t\notin E$, choose masks as in the next lemma. For some square we then need at least $15^2+15+15=255$ variables to get all its lists. A short proof may give us several lists from which to obtain our instances. How many choices of the bits can we cover with each one?

\begin{lemma}\label{sk:list}
Suppose $1\le r\le c$ and $t\notin E$. Give the $X$'s empty masks and the $Y$'s arbitrary masks. As before give $p$ the mask $\{\epsilon\}$. Put
\[
          q=c+1,\qquad A_k=kc+k+c=(k+1)q-1.
\]
For some selector the following holds. Let $W$ be a set of choices of the row and column bits. Suppose we can get all the lists of masks for $W$ from one list by varying at most $A_k+b$ variables, where $0\le k\le r$ and $0\le b<q$. Then
\[
    |W|\le 2^r+2^{k+c}(1+\delta_b),\qquad
    \delta_0=0,\quad \delta_b=2^{b-q}\ \text{for } b>0.
\]
The common list uses addition of masks, constant masks and variables with masks as values.
\end{lemma}

\begin{proof}
Choose a selector and an address at which the balance equation fails, using Lemma~\ref{sk:matrix}. Write $f(a,b)$ for the value at this address in row $a$ and column $b$ of the selected square. Thus
\[
                     f(1,0)-f(0,0)\ne f(1,1)-f(0,1).
\]
Write the choices in $W$ as strings $(x,y)$, with the $r$ freely chosen row bits in $x$ and the $c$ freely chosen column bits in $y$. Count two strings separately even when they give the same list. Fix one substitution in the common list for each string.

For each $i$ let $B_i$ consist of the $y$ for which there are $(x,y),(x',y)\in W$ with $x,x'$ first differing at $i$. Mark $(i,j)$ if two strings in $B_i$ first differ at $j$.

Each marked pair needs a different variable. Indeed at $(i,j)$ in the common list follow the chosen address to read $f(x_i,y_j)$. All four choices of the two bits occur, so this value varies. We must therefore reach a variable and read the rest of the address in its mask. The two bits determine its entire mask, since they determine the entire entry and we know the path to this occurrence of the variable. Just take the addresses beginning with this path and delete the path from each.

Take the pairs in order of $i$ and then $j$. At a marked pair choose two strings in $B_i$ first differing at $j$. For each take two row strings first differing at $i$. If we read the same variable at a smaller row index, changing the row string leaves its mask unchanged, so both differences in the display vanish. If we read it in the same row at a smaller column index, the two column strings give the same mask for each value of $x_i$, so the two differences agree. Both are impossible.

How many more variables do we need for the extra rows and columns? Look first at a column $j$. At our address at least one of the two extra rows distinguishes $y_j=0$ from $y_j=1$, since otherwise the square balances there. Whenever $y_j$ varies we therefore read a variable whose mask determines $y_j$ and is determined by it. This variable cannot be one counted for a marked pair. At such a pair, varying the row string with the column string fixed has to change the mask for at least one of the two column strings.

Likewise the extra columns let us read $x_i$ whenever $B_i$ is nonempty. The variable we read differs from all the ones just used to read column bits, since we can change $x_i$ while keeping $y$ fixed. Could it be the variable of a marked pair $(h,j)$? If $h<i$, take two row strings first differing at $i$ with the same column string. The entry at $(h,j)$ stays fixed. If $h>i$, changing the row string at its first difference $h$ leaves $x_i$ fixed, so both differences in the display vanish. If $h=i$, the mask depends only on $x_i$, so the two differences agree.

Thus these extra variables are separate from those for the marked pairs. They distinguish the strings in $W$. Indeed they give $y$, and if two row strings with this $y$ first differ at $i$ then $y\in B_i$, so they also give $x_i$. Each of the extra variables takes at most two masks. If we take all $2^{r+c}$ strings, every $B_i$ contains all column strings. Thus all $rc$ pairs are marked and we need at least $rc+r+c$ variables.

Now suppose $|W|>2^{k+c}$, since otherwise we are done. Thus $k<r$ and we need at least $k+c+1$ extra variables.

It remains to count the marks. Write $d_i$ for the number in row $i$, so $n=\sum_i d_i$ is the number of marked pairs. We have $|B_i|\le2^{d_i}$ since the marked positions distinguish every two strings in $B_i$. Likewise for each $y$ there are at most $2^{a_y}$ choices for $x$, where $a_y$ counts the $i$ with $y\in B_i$.

Renumber the rows from 0 in order of decreasing $d_i$, breaking ties arbitrarily. For each $y$, write $2^{a_y}$ as 1 plus the first $a_y$ powers of 2. Replacing their exponents by the indices $i$ for which $y\in B_i$ can only increase the sum. Thus
\[
           |W|\le\sum_y 2^{a_y}\le 2^c+\sum_i 2^i|B_i|
                 \le 2^c+\sum_i 2^{i+d_i}.
\]

Draw a left justified diagram with $d_i$ cells in row $i$. Give the cell in row $i$ and column $j$ weight $2^{i+j}$, starting both indices at 0. If the total weight is $w$, the last bound is $2^c+2^r-1+w$.

We have $n\le A_k+b-(k+c+1)=kc+b-1$. Put $d=\max\{0,b-1\}$. We claim that $w$ is at most the weight of $k$ full rows followed by a row of $d$ cells.

Count the cells on each diagonal $i+j=h$. Once a diagonal has fewer than $h+1$ cells, the counts cannot increase. Indeed choose a missing position $(u,h-u)$. Send each cell on the next diagonal one step to the left if $i\le u$ and one step up if $i>u$. The images lie in the diagram and the only possible collision would be at the missing position. For $h\ge c-1$ the count even decreases as long as it is positive. Every cell on the next diagonal has both neighbors, so if that diagonal is nonempty the two moves together give at least one more cell on diagonal $h$.

Compare our diagram with the proposed one. The row of $d$ cells adds at most one cell to each diagonal. On the first diagonal where we have fewer cells, we have at most as many as in the $k$ full rows alone. This remains true thereafter. Indeed for the full rows the counts never decrease up to diagonal $c-1$ and then decrease by one at a time to zero. Thus any excess cells occur earlier than any deficit. Since we have no more cells in all and the weights increase from one diagonal to the next, this proves the claim.

Hence
\[
\begin{aligned}
 |W|&\le 2^c+2^r-1+(2^k-1)(2^c-1)+2^k(2^d-1)\\
    &=2^{k+c}+2^r+2^k(2^d-2)
      \le2^r+2^{k+c}(1+\delta_b).
\end{aligned}
\]
\end{proof}

\subsection{The sentence}\label{sk:proofs}

Order the lists by reading the $r+c+2$ bits as a binary number. Take first the row bits, then the column bits and finally the selector bits, in order from least to most significant. Fix an integer $L\ge2$. Write $J=\forall v_0\,(v_0=v_0)$ and $C=\neg J$. To a list $a_1,\ldots,a_z$ associate
\[
       A=(a_1=a_1\to\cdots\to a_z=a_z\to 0=0),\qquad
       P=\forall^L(A\to(C\to A)),
\]
associating to the right and using one fresh variable $w$ for all $L$ quantifiers. Join two formulas by putting
\[
              \mathcal J(A,B)=\big(\forall w\,(A\to B\to C)\big)\to C.
\]
Since $C$ is false and $w$ is free in neither $A$ nor $B$, this says that $A$ and $B$ both hold. Why add a vacuous quantifier? It lets us begin with an instance of L4 instead of proving an implication of the form $D\to D$.

For each selector $s$ join consecutive pairs of the formulas $P$ by $\mathcal J$. Repeat with the resulting list. After $r+c$ rounds just one formula $D_s$ remains. Put
\[
                   H=D_0\to D_1\to D_2\to D_3\to C.
\]
Thus $H$ is false precisely when all $M$ formulas $P$ hold. Put
\begin{equation}\label{sk:test}
     Q_t=\forall p\,((\forall Y\,H)\to C),\qquad
     F_t=\big(\forall X\,(Q_t\to C)\big)\to C.
\end{equation}
Here $X,Y$ are the two blocks of variables of Lemma~\ref{sk:matrix}, all distinct and different from $p,v_0,w$. Thus $F_t$ says we can choose the $X$'s and then for every $p$ choose the $Y$'s so that all $M$ formulas $P$ hold. In fact each $A\to(C\to A)$ is an instance of both L2 and 1a. The question is how many times we have to introduce the $L$ quantifiers of $P$.

\subsection{Doubling the number of lists}\label{sk:double}

Suppose $t\in E$. We have $2^{r+c+2}$ formulas to prove and want to use only $O(r+c)$ lines besides the $L$ quantifiers. We can handle the bits one at a time if each costs only a constant number of lines.

Start with one $P$ for the common list of Section~\ref{sk:rank}, using fresh variables $z_i,w_j,e_0$. After $l$ stages, $0\le l\le r+c$, we will have one formula joining the $2^l$ instances for all choices of the first $l$ bits.

For example, to handle the first row bit we want two instances of $P$, one with $z_1$ replaced by 0 and one with $z_1$ replaced by $b_s$. But we have not chosen $s$ yet. Use the variable $e_0$ from the extra row in place of $b_s$ in every row. For a column bit we can substitute $c_0,c_1$ directly.

After all the rows and columns only $e_0$ remains to be replaced. Putting $b_0,b_1,b_2,b_3$ for $e_0$ gives the four formulas $D_s$ with the chosen terms for $X$ and $Y$. Thus at every stage we replace just one variable.

Suppose we have proved $D$ and want to use $d$ instances $A_1,\ldots,A_d$ obtained by substituting terms for a variable $u$. We also have a proof of
\begin{equation}\label{sk:join}
                   Z\to(A_1\to\cdots\to A_d\to C)
\end{equation}
with $u$ not free in $Z$. For each doubling take $d=2$ and $Z=\forall w\,(A_1\to A_2\to C)$. Then \eqref{sk:join} is an instance of L4 or 10. For the last step take $d=4$ and $Z=\forall Y\,H$ with the chosen terms for $X$. Now \eqref{sk:join} follows by $y$ specializations, one for each $Y$. The substitutions are free since the terms for $X$ are closed, those for $Y$ have at most $p$ free and all the other variables we use are fresh.

We want $Z\to C$. If we substitute for $u$ in $D$ to get the $A_i$ separately, our tree will have $d$ copies of the proof of $D$. Instead we use that proof just once, to get
\[
             Z\to\forall u\,D\qquad\text{or}\qquad\forall u\,(Z\to D).
\]
Which do we want? Rule 9 gives the first in Kleene's system. Generalization gives the second for Santos and Kahle. We will detach the two premises of 1b in the opposite order from those of L1.

From proofs of $D\to(A\to B)$ and $D\to A$ we get $D\to B$ in three more lines by L1 or 1b. For L1 use the premises in the order given and for 1b in the reverse order. We will call this the three-line rule. To compose $D\to A$ and $A\to B$, put $D$ in front of $A\to B$ by L2 or 1a and detachment. Then use the three-line rule. This costs five extra lines. In particular we can compose $j$ instances of L4 or 10 at a total cost of $j+5(j-1)=6j-5$ lines.

\emph{Kleene.} Put $V=\forall u\,D$. Get $Z\to D$ by 1a and detachment, then $Z\to V$ by 9. Save this line for the end of the step.

In \eqref{sk:join} insert $V$ just after $Z$ by composing with 1a. This takes six more lines. To remove $A_i$ from
\[
                    Z\to(V\to(A_i\to E))
\]
use $V\to A_i$ from 10. Detach it from 1b to get $(V\to(A_i\to E))\to(V\to E)$. Compose with the displayed implication. This takes eight lines for each $i$. We now have $Z\to(V\to C)$. Use the three-line rule with $Z\to V$ to get $Z\to C$. Thus besides \eqref{sk:join} and the proof of $D$ we need
\[
                        3+6+8d+3=8d+12
\]
lines. Including \eqref{sk:join} gives 29 lines for each doubling and $6y-5+44$ for the last step.

At the first doubling we need only $Z\to P$. Take the matrix of $P$, an instance of 1a. Put $Z$ in front and apply 9 successively $L$ times. This works since $w$ is not free in $Z$. Thus we count just $L+1$ lines for $P$, having already counted two for putting $Z$ in front.

At the other end write $O$ for the antecedent of $F_t$ and $Q$ for $Q_t$ with the chosen terms for the $X$'s. Thus $Q=\forall p\,(Z\to C)$. From $Z\to C$ get $O\to Q$ in three more lines by 1a, detachment and 9, since $O$ is closed. The $x$ specializations give $O\to(Q\to C)$ in $6x-5$ lines. The three-line rule gives $F_t$. Hence our tree has at most
\begin{equation}\label{sk:cost}
                   L+6(x+y)+29(r+c)+41
\end{equation}
lines.

\emph{Santos and Kahle.} Count just the inferences. The three-line rule takes two detachments and composition three. Put $V=\forall u\,(Z\to D)$. From $D$ get $Z\to D$ by L2 and detachment, then $V$ by generalization. Again save this line for the end of the step.

Detach \eqref{sk:join} from L1 to get
\[
                  (Z\to A_1)\to(Z\to(A_2\to\cdots\to A_d\to C))
\]
in one inference. Compose with $V\to(Z\to A_1)$ from L4, at a cost of three more. This replaces the antecedent $Z\to A_1$ by $V$. Each remaining specialization costs five inferences. Indeed to go from $V\to(Z\to(A_i\to E))$ to $V\to(Z\to E)$ compose with L1 and use the three-line rule with $V\to(Z\to A_i)$. Finally detach $V$. The cost besides \eqref{sk:join} is
\[
                  1+1+4+5(d-1)+1=5d+2
\]
inferences. Thus each doubling takes 12 inferences. Combining the four selectors takes $3(y-1)+22$ inferences.

The initial $P$ takes $L$ generalizations. To finish, generalize on $p$ to get $Q$ from $Z\to C$. Use L2 and detachment to get $O\to Q$. The $x$ specializations give $O\to(Q\to C)$ in $3(x-1)$ inferences. Apply the three-line rule. Thus our tree uses
\begin{equation}\label{sk:inferences}
                   L+3(x+y)+12(r+c)+20
\end{equation}
inferences. At least $L$ are generalizations. A tree with $i$ inferences and $g$ generalizations has $2i+1-g$ lines. This gives \eqref{sk:cost} in this system too.

\subsection{Recovering the lists}\label{sk:labels}

Suppose we have a proof sequence of $F_t$ in either system with at most $j$ inferences, where $L\ge2$. Where can it get all $M$ lists? We will show that for each list some line of the proof gives the same list of masks. The closer this line is to the end of the proof, the fewer variables can vary.

Discard unused lines. If there are $a$ axiom lines, $b$ detachments and $g$ unary inferences then $a+b+g-1\le 2b+g$, since the graph joining each inferred line to its premises is connected. Thus $a\le b+1$ and there are at most $j+1$ axiom lines and unary inferences together.

For $1\le h\le L$ consider formulas of the form
\[
                            \forall^h(A\to(C\to B)).
\]
Call this form $B_h$. Allow any binder names, even in $C=\neg\forall v_0\,(v_0=v_0)$. Require each of $A,B$ to be an equality or an implication whose antecedent is an equality. Free substitution preserves and reflects this form. In particular it cannot supply either bound occurrence of $v_0$.

For Santos and Kahle mark each generalization concluding a formula of form $B_h$, each L6 or PA1 with consequent of this form and each L5 with final universal formula of this form. For Kleene mark each application of 9 introducing a consequent of this form.

Each line gets at most one mark under its chosen justification. Fix any $h$ from 1 through $L$ and call the marked formulas of form $B_h$ the \emph{sources} at height $h$. Thus a source can be the consequent of an implication, even when it never occurs on a line by itself. For each source write $A$ as $a_1=b_1\to\cdots\to a_z=b_z\to G$ with $z$ as large as possible. In $a_1,\ldots,a_z$ replace variables bound by the $h$ quantifiers by 0. This gives the source list, possibly empty.

We want to get each of our $M$ lists from one of these source lists. Ordinary numerical values lose too much information. For instance, $0+p$ and $p+0$ have the same value, but the addresses of $p$ are different. We want to remember these addresses and still have induction.

We would like each number to carry a mask and each sum to carry the sum of the masks. But if 0 can carry any mask, how can the base case of induction tell us anything about all these choices? We ignore the mask up to a cutoff. A successor can cross this cutoff, so we use many cutoffs and later choose one that no successor in the lists crosses.

Take $n_0$ larger than every term in the proof, counting symbols. A value consists of a natural number and one mask for every integer $z\ge n_0$. At cutoff $z$ the visible mask is the given mask if the number exceeds $z$, and the empty mask otherwise. Use ordinary arithmetic on the numbers and test equality on the numbers alone. Give zero and every product empty masks. Successor preserves the masks, even the hidden ones. At each cutoff give a sum the sum of the two visible masks. This is also its visible mask, since if the sum is at most $z$ both summands are at most $z$.

Give the full range of values to $p$, to the variables instantiated by L4 and to the existential variable of every Q7 in the proof. For Kleene use $p$ and the variables instantiated by 10 and 11. Every other name has only the value zero with all masks empty. Use these ranges for quantifiers.

Call an assignment admissible if every variable has a value in its range. At a given line we allow only those admissible assignments that give zero with empty masks to each name on which there is no \emph{later} unary inference. Indeed at the last line we give every name zero with empty masks. Going back past a detachment we keep the assignment. Going back past a generalization we need vary only the variable of this rule. For Kleene the same holds for 9 and 12.

Count all unary inferences and all marked axiom lines together. Suppose there are $N$ of them. Number them $0,\ldots,N-1$ starting at the end of the proof. Let $v$ be the number of names given full range. We will use this numbering to bound how many lists one source can give. Then
\begin{equation}\label{sk:budget}
         N+v\le j+2,\qquad
         \text{at most $\min(i,v)$ names can vary at number $i$.}
\end{equation}
Indeed each name of full range other than $p$ needs its own unmarked axiom line. At number $i$ there are at most $i$ later unary inferences.

Use the usual truth conditions with one extra requirement for a universal formula of form $B_h$. Read its list of terms as for a source. At the current assignment take the visible masks of these terms at all cutoffs. We require a single source at height $h$ and a single assignment allowed at its line that give this entire array of visible masks. Thus each source passes at every assignment we need for its line.

The test depends only on free variables and commutes with free substitution. Indeed any term substituted at a position we read avoids the binders of the prefix, so replacing their variables by 0 leaves that term unchanged. Induction on formulas gives the substitution law on arbitrary assignments.

We check truth line by line at the indicated assignments. A true universal formula has true scope at every allowed value of its variable. This gives L4 and 10 since their variables have full range. It also gives the two scopes in L5. Whenever L5, L6, generalization or rule 9 requires the extra test on the universal formula introduced, we have marked that occurrence, so the test holds. In Kleene's system we interpret conjunction, disjunction and existential quantification in the usual way with the indicated ranges. This verifies postulate 11 and rule 12. The individual axioms hold since they test the numbers and the predecessor variable in Q7 has full range.

Consider PA1. The extra test, if required on its conclusion, holds since the conclusion is then a source. The step quantifier cannot have form $B_h$. Even for $h=1$ the two sides of the implication in $B_h$ have different shapes, whereas the two instances of the induction formula have the same shape.

For the ordinary universal condition suppose the base and step hold. If the induction variable has only one value, the base suffices. Otherwise we must first show that the base holds at number 0 with \emph{every} choice of masks. Along any occurrence of the induction variable, a string of successors before the first binary operation or visible reading has length less than every cutoff. Thus the mask is hidden when first read, and equality ignores masks. This works for every assignment to the other variables, hence also under quantifiers. Since successor preserves all masks, ordinary induction on the number now gives the assertion for every value. This argument also gives the conclusion of 13 at every allowed value of its free variable.

In \eqref{sk:test} the matrices of $\forall X,\forall p$ have consequent $C=\neg J$, and the matrix $H$ of $\forall Y$ starts with antecedent $D_0$, an implication with universal antecedent. Thus no suffix of one of these blocks has form $B_h$. Since $F_t$ holds at the assignment giving zero with empty masks to every name and $C$ is false, the antecedent $\forall X\,(Q_t\to C)$ must be false. Thus there are values for the $X$'s making $Q_t$ true.

Now choose $p$. Let $e$ be the total number of successor occurrences in the source lists. Choose $Me+1$ cutoffs above all the numbers of the $X$'s. Give $p$ a number above all these cutoffs and the mask $\{\epsilon\}$ at each. We get values for the $Y$'s making $H$ false. Then all four $D_s$ and all $M$ formulas $P$ hold. Indeed in each join the first antecedent under the quantifier is universal or has universal antecedent. Hence no join requires the extra test. In each $P$ the quantifiers above $B_h$ are vacuous. Thus for each of the $M$ lists we get a source and an admissible assignment giving the required array. In particular the source list has the right length.

A successor can change the visible mask at cutoff $z$ only by taking $z$ to $z+1$. Under our $M$ assignments the $e$ successor occurrences thus cross at most $Me$ cutoffs. Choose a cutoff which is never crossed. Every successor in the source lists now preserves the visible mask. In these lists we may erase successors and replace every product by 0. The only remaining operation on masks is addition. In our target lists each $X$ has empty visible mask and the visible mask of $p$ is $\{\epsilon\}$.

Suppose $t\notin E$. At this height the values of the $X$'s and $Y$'s are the same for all four selectors. Take the selector given by Lemma~\ref{sk:list}. For each of the $2^{r+c}$ choices of row and column bits assign its list to one source which gives it. Count the choices even when two lists agree.

Now do this separately for every height $h$ from 1 through $L$. We may get different values of the unknowns, different cutoffs and even different selectors. Each line is a source for at most one height. For the numbering in \eqref{sk:budget} let $w_i$ count the choices assigned to line number $i$ over all heights, putting $w_i=0$ if there are none. Then
\begin{equation}\label{sk:weights}
                \sum_{i<N}w_i=L2^{r+c},\qquad w_i\le 2^{r+c}.
\end{equation}
We can now apply Lemma~\ref{sk:list} with at most $\min(i,v)$ variables at number $i$. A source near the end of the proof may give only a small fraction of the lists.

\subsection{When can we save one inference?}\label{sk:save}

We used $j$ as a bound on the number of inferences in a proof of $F_t$. Now we use it to prescribe the length of a given proof of a new sentence $G_j$. We want a proof of a prescribed length whether or not $t\in E$. In $F_t$ replace just the two occurrences of $C$ outside $Q_t$ by $T_j$, where
\[
        T_j=(\forall p)^j(R\to(R\to R)),\qquad R=(0=0).
\]
Our new sentence is
\[
         G_j=O_j\to T_j,\qquad O_j=\forall X\,(Q_t\to T_j).
\]

First prove $G_j$ without using $Q_t$. For Santos and Kahle start with $T_0$, an instance of L2. Generalize $j$ times to get $T_j$ and detach from L2. For Kleene start with the same $T_0$, an instance of 1a. Detach from 1a to get $O_j\to T_0$ and apply 9 successively $j$ times. This is allowed since $O_j$ is closed. In either system we have used $j+1$ inferences and $j+3$ lines.

If $t\in E$ we have a second proof. In Section~\ref{sk:double} we got $O\to Q$ and $O\to(Q\to C)$. The very same steps give $O_j\to Q$ and $O_j\to(Q\to T_j)$. Indeed $O_j$ is still closed and we specialize the same five variables. Thus \eqref{sk:cost} and~\eqref{sk:inferences} hold for $G_j$ too.

Suppose $t\notin E$ and $j\ge1$. If we save even one inference or one line, we claim we can recover the lists with the bounds in \eqref{sk:budget} and~\eqref{sk:weights}. How can we force the proof to use $Q_t$? We will make $T_j$ false while keeping $G_j$ true. Then $O_j$ must be false, giving values of the $X$'s for which $Q_t$ is true. First consider trees for Santos and Kahle.

\begin{lemma}\label{sk:miss}
Write $T_i'$ for the form of $T_i$, allowing arbitrary variables in the prefix and arbitrary equalities in the three positions. In any proof tree of $G_j$ for Santos and Kahle with at most $j$ inferences, where $j\ge1$, some height $i$ from 1 to $j$ is missed. That is, no generalization concludes a formula of form $T_i'$, no L6 or PA1 has a consequent of this form and no L5 has a final universal formula of this form.
\end{lemma}

\begin{proof}
Mark these leaves and generalizations at each height from 1 to $j$. There are at most $j+1$ leaves and generalizations together, each with at most one mark. If every height occurs, at most one leaf or generalization is unmarked.

A marked leaf has one of the forms
\[
   A\to T_i',\qquad \forall x\,A\to(\forall x\,B\to\forall x\,C).
\]
In the first $A$ is a negation or has form $T_{i-1}'$. In the second $\forall x\,C$ has form $T_i'$. No marked leaf is a negation or a universal formula, and none has form $T_0'$ since its antecedent would be an equality. Thus we cannot detach two marked leaves or follow a marked leaf by a marked generalization. A proof using only marked leaves and marked generalizations consists of a single leaf.

Follow the major premises back from $G_j$. We see only implications, so we end at a leaf. This leaf cannot be marked. Indeed $O_j$ has none of the forms $T_{i-1}'$ since its matrix has universal antecedent $Q_t$. Also detaching once from a marked L5 gives an implication with the same variable bound by the first quantifier on both sides, whereas in $G_j$ the first binders are the first variable of $X$ and $p$. Consequently each minor proof along this path consists of a single marked leaf.

Which axiom could be the starting leaf? L1, L2, L3 and L5 all have implication consequents, so none gives $G_j$ without a detachment. L4 cannot give it either. Specializing $O_j$ leaves the second variable of $X$ as first binder, whereas $T_j$ starts with $\forall p$. Neither L4 nor L5 can use a marked minor since each requires a universal formula. PA1 requires a negation. L6 already has universal consequent and cannot equal $G_j$ since $T_j$ is shorter than $O_j$. The individual axioms are universal.

In L1 the first minor $A\to(B\to C)$ must be a marked L5. After one detachment the consequent is still an implication. After two detachments $A\to C$ again has the same binder on both sides, and the next minor would have to be universal. In L2 the first minor $A$ must itself be a marked leaf, so $B\to A$ has implication consequent. Detaching again just gives the marked leaf $A$. Finally L3 requires a minor with negated consequent. This exhausts the possibilities and proves the lemma.
\end{proof}

In a proof sequence of $G_j$ with at most $j$ inferences, discard the unused lines. Some height from 1 to $j$ is missed in the remaining sequence. In the notation of Section~\ref{sk:labels} let $a$ count axiom lines and $b$ detachments. If $a=b+1$, each nonfinal line is used once, so the graph is a tree. Otherwise $a\le b$, so if all $j$ heights occur then every axiom and generalization is marked. We have just seen that we cannot even make a first inference this way.

We can also use the lemma if we have at most $j+2$ lines. Indeed the conclusion is no axiom by the proof of the lemma, and its outermost symbol rules out a final generalization. Thus some detachment is necessary. Before the first detachment, starting from a single axiom we can have only the axiom and universal prefixes of it. Only the axiom could be the major premise, and its antecedent is shorter than any available line. Thus we need at least two axiom lines, leaving at most $j$ inferences.

Fix the missing height $i$. In one pass replace each subformula $V$ of form $T_i'$ by $\neg(V\to V)$, including occurrences inside other formulas. This retains exactly the same free variables. Since free substitution preserves and reflects the form $T_i'$, it commutes with this replacement.

Detachment is unaffected, and no generalization introduces a formula of form $T_i'$. What happens to the axioms? In L4 we may replace the whole universal antecedent and in L5 either whole universal premise. In these cases the premise becomes false and the axiom line is true in the interpretation of Section~\ref{sk:labels}. By the choice of $i$ we never replace the final universal formula in L5 or the universal conclusion in L6 or PA1.

The step quantifier of PA1 cannot have form $T_i'$ either, since the two instances of the induction formula have the same logical structure. The individual axioms are unchanged. Thus PA1 remains an instance of PA1, and the earlier argument applies to its new formula parameter.

For Kleene's postulates, a proof of $G_j$ also requires a detachment. Otherwise, since 12 cannot give the universal antecedent $O_j$, we could trace the proof back through applications of 9 to an axiom
\[
                         O_j\to T_n,\qquad 0\le n\le j .
\]

There is none. For $n>0$ only 10 could give a universal consequent from a universal antecedent, and specializing $O_j$ leaves the wrong binder. For $n=0$ we would need a consequent $R\to(R\to R)$, whereas specializing $O_j$ still gives a universal formula. The only other possibility is 1a, which would require $O_j=R\to R$.

Again we need at least two axiom lines. Before the first detachment, starting with one axiom, the antecedent either stays unchanged or acquires an existential quantifier by 12. In the former case it is too short to be a minor premise, and in the latter case no available line starts with an existential quantifier. Thus a saving in either count leaves at most $j$ inferences. Fewer than $j$ are applications of 9. Choose $i$ between 1 and $j$ such that 9 never introduces a consequent of form $T_i'$. Make the same replacement throughout. The only exceptional lines now are instances of 10 with a false antecedent. The step quantifier in 13 is again unaffected.

In both systems the replacement leaves $Q_t$ unchanged. Indeed in the matrix of $P$ the second antecedent is a negation. The scope of $J$ in $C=\neg J$ is an equality. In each join, in $\forall Y\,H$ and in $Q_t$ the first antecedent under the quantifiers is universal or has universal antecedent. Apply the argument of Section~\ref{sk:labels} to the resulting lines, omitting the exceptional axiom lines when marking. Each such line is true at every assignment.

In the modified proof $T_j$ is false and $G_j$ is true, so $O_j$ is false. Since $Q_t$ is universal, no suffix of the block $\forall X$ requires the extra test. We therefore get values of the $X$'s making $Q_t$ true, just as in Section~\ref{sk:labels}. This proves \eqref{sk:budget} and~\eqref{sk:weights}.

\subsection{Choosing the lengths}\label{sk:factor}

Suppose $t\notin E$ and we have shortened the proof of $G_j$ in Section~\ref{sk:save}. In \eqref{sk:budget} we counted $N$ unary inferences and marked axioms, and $v$ variable names with full range. What did it cost to join the lists? We claim
\begin{equation}\label{sk:charge}
                         N+v\le j-3(r+c).
\end{equation}

Keep the replacement at the missed height, so $T_j$ is false. Work in ordinary arithmetic, without masks or the extra test of Section~\ref{sk:labels}. Fix one of the $r+c$ stages of doubling. We will make the joins at this stage false in three ways. Each time $G_j$ becomes false and the rules preserve validity, so some axiom line must fail. We will see that no line can fail twice, even at different stages.

Count stages starting at 1. For this argument allow any universal formula at stage 0. At stage $s$ use the forms
\[
         \Phi=U\to V\to C,\qquad W=\forall w\,\Phi,\qquad D=W\to C,
\]
where $U,V$ have the form at stage $s-1$. Take $D$ as the form at stage $s$. Here $w$ is fixed and $C=\neg J$ as in Section~\ref{sk:proofs}. A join is an implication with universal antecedent. We can therefore recognize its stage by going back through the first parts $U$ until we reach a universal formula. Free substitution again preserves and reflects these forms.

\emph{First way.} Declare every $D$ at stage $s$ false. Detachment is still valid since this only makes implications harder to satisfy. No application of generalization, 9 or 12 can introduce such an implication. The step of induction still implies the usual step.

\emph{Second way.} Declare every $W$ at stage $s$ true. This also makes every $D$ at stage $s$ false. Could $W$ be the step quantifier of induction? At stage 1 $U$ is universal. At later stages $U$ has universal antecedent, whereas $V$ is an implication. Thus $U$ and $V\to C$ cannot be the two instances of the induction formula.

\emph{Third way.} Again declare every $D$ at stage $s$ false, and also declare the following implications false, for the same $W$ and arbitrary $B$.
\[
                   W\to(B\to C),\qquad \neg C\to\neg W.
\]
Why these two? If the last implication of L1 is $W\to C$, the first premise of L1 is $W\to(B\to C)$. If the last implication of L3 is $W\to C$, its first premise is $\neg C\to\neg W$. We want these instances of L1 and L3 to hold this time, so that we can find another axiom.

In each interpretation the changes commute with free substitution. All the inference rules preserve validity. In particular the new exceptions in the third interpretation cannot be introduced by 9 or 12. None of the implications we have made false has identical sides. Thus the exceptional lines of Section~\ref{sk:save} still have a false premise $\neg(V'\to V')$. In L4 and 10 this antecedent is neither $W$ nor $\neg C$. In L5 both implications end in a universal formula. Thus these lines remain true. At any later stage the first part $U$ is a false implication, so $U\to V\to C$ is true and the join is again false. Hence $H$ is true for all values, $Q_t$ is false and $O_j$ is true. Our conclusion $G_j$ is false.

Which axiom can fail? In the first interpretation we need L1, L3 or 1b with last implication $D$. In L2 and 1a we would need $C\to D$, which is true. L4 and 10 cannot be $D$ since specializing $W$ gives an implication.

In the second interpretation only L4 or 10 with antecedent $W$ and L5 with first or second premise $W$ can fail. Here we see why we put $C$ in the matrix of $P$. Every formula of form $B_h$ is true in this interpretation since $C$ is false. Thus no marked L5 can fail. The two premises of L5 cannot both have form $W$, even at different stages, since $\Phi$ is neither a join nor a universal formula.

In the third interpretation the instances of L1 and L3 with last implication $W\to C$ hold as explained above. So does 1b, since it has the same two premises as L1 in reverse order. The only possibilities left are L1, L2, L3, 1a or 1b with one of the two new implications in last position. In particular L4 and 10 with antecedent $W$ have consequent of form $U'\to V'\to C$ and L5 has a universal formula at the end. The conjunction in PA1 is unaffected since the universal step formula cannot have form $W$.

We can use the first and third interpretations once more. Take $W=\forall Y\,H$, allowing any four joins at stage $r+c$ in place of $D_0,D_1,D_2,D_3$ in $H$. This time declaring $W\to C$ false makes $Q_t$ false at once. The same checks apply. Indeed this $W$ starts with 59 quantifiers, so specializing the first one leaves a universal formula. In each earlier $W$ the first quantifier was followed by an implication.

Where did we get the first $P$? Declare $C\to Z$ false whenever $Z$ is an equality or ends in an equality after a string of implications. In the matrix $A\to(C\to A)$ of $P$, the antecedents in $A$ are equalities and $A$ ends in $0=0$. Thus $A$ is true but $C\to A$ is false. So $P$ is false and again all the joins are false. Neither 9 nor 12 can introduce $C\to Z$, and the rules still preserve validity. Only L2, L3 or 1a with $C\to Z$ as the last displayed implication of the schema can fail. Indeed L1 and 1b would have a false premise $C\to(B\to Z)$. In L2 and 1a the whole axiom cannot be an exception since $B\to C$ does not end in an equality. This gives one more axiom line since $C$ is neither universal nor of form $\neg C$.

Thus the $3(r+c)+3$ axiom lines are distinct. None is counted in $N$, and the only ones that can contribute to $v$ are specializations on the single variable $w$. At most one of these lines is needed to count the names of full range. Hence $N+v+3(r+c)+2\le j+2$ by the count in~\eqref{sk:budget}, proving~\eqref{sk:charge}.

We can decrease the bound on $N+v$ by two more if we count only variables whose masks can vary. Fix a height and take the square and the address at which balance fails in Lemma~\ref{sk:list}. Where in each list for this selector do we see all four entries of the square? At the intersections of the two extra rows with the two extra columns. At least one of these entries is nonzero at the chosen address.

Take any source used at this height. Follow the address in the corresponding term of the source list. After we erase successors and replace products by 0, the only constant mask is empty. So the address leads to a variable with a nonempty mask. The whole mask of this variable is fixed, since we can read it off from the same entry for every choice assigned to this source. The variable must have full range and there must be a later unary inference on it. Thus it takes up one of the $\min(i,v)$ places at number $i$, but we can treat it as a constant in Lemma~\ref{sk:list}.

Thus $w_0=0$. Drop number 0 and decrease $N$ and $v$ by one. At the new number $i$ at most $\min(i+1,v+1)-1=\min(i,v)$ variables need vary, and \eqref{sk:weights} still holds. Let $J_0$ be any integer upper bound for the new $N+v$. We can take
\[
        J_0=j-2-3(r+c)
\]
by \eqref{sk:charge}. If we use only \eqref{sk:budget}, we can take $J_0=j$.

Use $q,A_k,\delta_b$ as in Lemma~\ref{sk:list} and put
\[
               R_s=2A_{r-s}-q-1+2^sL.
\]
For
\[
        12\le r\le c<2r,\qquad q/2\le L-1/4\le 2q
\]
we claim that $J_0\ge\min(R_1,R_2)$. We can suppose $J_0<2^{r-2}$, since $R_1<(2r+4)q\le2^{r-2}$ by induction on $r$.

To count the lists, subtract the error $2^r$ in the lemma from each weight $w_i$, stopping at zero. Write $z_i$ for the result. By \eqref{sk:weights} and $N+v\le J_0$,
\[
                 \sum_{i<N}z_i\ge L2^{r+c}-2^rJ_0>(L-1/4)2^{r+c}.
\]
Put $u=\min(N,v,A_r)$. If $u<c$ then $\min(i,v)<c$ for all $i<N$. By the lemma with $k=b=0$ we get $z_i\le2^c$ and a sum at most $N2^c<2^{r+c}/4$, a contradiction.

Write $u=A_k+b$, $0\le b<q$. First take $b=0$. The extra variables in the proof of Lemma~\ref{sk:list} give $w_i\le2^i$, so the first $c$ weights sum to less than $2^c$. Each block of $q$ numbers starting at $A_h$, $0\le h<k$, contributes at most $(q+1)2^{h+c}$ to the sum of the $z_i$, since $\sum_{a<q}\delta_a<1$. This gives at most $(q+1)2^{k+c}$ through the first $A_k$ numbers. If any remain, $v=A_k$ or $k=r$, so each adds at most $2^{k+c}$. Since $N-A_k\le J_0-2A_k$,
\[
          \sum_{i<N}z_i\le H_k,\qquad H_k=(q+1+J_0-2A_k)2^{k+c}.
\]

What if we stop partway through a block? We claim the sum is at most the larger of $H_k,H_{k+1}$. Take $b>0$ and put $p=J_0-2A_k$. In units of $2^{k+c}$, the first $A_k$ numbers contribute at most $q+1$, the next $b$ at most $b+\delta_b$ since $\sum_{a<b}\delta_a<\delta_b$. If any remain, $v=u$, so each of the remaining $N-u\le p-2b$ contributes at most $1+\delta_b$. Thus
\[
\begin{aligned}
  2^{-k-c}\sum_{i<N}z_i
   &\le q+1+p-b+(p-2b+1)\delta_b\\
   &\le q+1+p+(p-3q+1)\delta_b\\
   &=2^{-k-c}\big((1-\delta_b)H_k+\delta_b H_{k+1}\big).
\end{aligned}
\]
The second inequality says $b(2^{q-b}-1)\ge3(q-b)$. This follows from $2^a-1\ge a$ for $a\ge1$ when $b\ge3$ and from $2^a-1\ge3a$ for $a\ge4$ otherwise.

Hence the sum is at most $H_{r-s}$ for some $0\le s\le r$. Comparing with our lower bound gives
\[
              J_0>2A_{r-s}-q-1+2^s(L-1/4).
\]
The right side increases by $2^s(L-1/4)-2q$ from $s$ to $s+1$, so it is least at 1 or 2. As $J_0$ is an integer, we get $J_0\ge R_1$ or $J_0\ge R_2$, proving the claim.

For both theorems take $r,c$ as nearly equal as possible for a given sum. Then $\epsilon=c-r$ is 0 or 1, so
\[
           R_1=\binom{r+c+1}{2}+2L-4-2\epsilon,\qquad
           R_2=R_1+2L-2q.
\]

First count inferences for Santos and Kahle. Given $k\ge592$ take $j=k$ and write
\[
               k=588+13a+e,\qquad 0\le e<13.
\]
Take $r+c=30+a$ and $L=16+a+e$. Thus at $k=592$ we take $r=c=15$ and $L=20$. If $t\in E$, the inference count in \eqref{sk:inferences} is
\[
                     L+3\cdot64+12(r+c)+20=k.
\]
If $t\notin E$, we have $q=16+\lceil a/2\rceil\le L\le 2q$. Since $\epsilon\le a$,
\[
      R_2\ge R_1\ge493+31a+2e>496+10a+e=J_0.
\]
When $a=0$ use $e\ge4$. At $k=592$ the given tree uses 593 inferences. If $t\notin E$, saving one would give $N+v\le592-3\cdot30-2=500$ after the two decreases. But $R_1=501$ and $R_2=509$, so the lists require $N+v\ge501$. This proves the undecidability in Theorem~\ref{sk:main}.

How much of the two proofs can we specify in advance? For each $k\ge592$ there are two ordered trees with $k+1$ and $k$ inferences, with the rule at each internal vertex and the axiom schema at each leaf specified, that work for \emph{every} computably enumerable set $E$. Given $t$ we can supply a proof with the first skeleton. Its conclusion has a proof with the second skeleton if and only if $t\in E$. If $t\notin E$ even a sequence needs more than $k$ inferences.

The first tree uses two instances of L2, $k$ generalizations and one detachment. For the second follow Sections~\ref{sk:double} and~\ref{sk:save}, using L4 even for a vacuous specialization. Only the formulas depend on $E$ and $t$. \phantomsection\label{sk:lineexample}At $k=592$ we use $20+30+1+1=52$ generalizations for $P$, the doublings, $e_0$ and $p$, respectively. There are $3\cdot30+59+4+5=158$ instances of L4, three per doubling, 59 for $Y$, four for $e_0$ and five for $X$. Thus for $t\in E$ at $k=592$ the second tree saves one inference even though it has $2\cdot592+1-52=1133$ lines compared with 595 in the given tree.

How much logic did we use? Both trees use only L1, L2 and L4. The undecidability in Theorem~\ref{sk:main} therefore holds also for predicate logic without equality, with just one unary predicate, one constant and one binary function, using L1--L6 or even just L1, L2 and L4. Indeed the only atoms we need are $u=u$ with $u$ a term in $0,+$ and variables. If other terms or equalities occur on internal lines, replace each successor term and product by 0 and each equality $u=v$ by $u=u$. These operations commute with substitution and introduce no variables. Now write $P(u)$ for $u=u$ throughout. Conversely any proof in this language gives a proof for Santos and Kahle on writing $u=u$ for $P(u)$.

For both systems we prove a little more than Theorem~\ref{sk:apart}. Take
\begin{equation}\label{sk:range}
        k=2304+d,\qquad d\ge0,\qquad k<m\le k+1+d+\frac{d^2}{1800}.
\end{equation}
Indeed $48^2=2304$, so $k<m\le1+(k/48)^2$ implies $k\ge2304$ and $k^2/2304=k+d+d^2/2304$.

Take $j=m-3$ counting lines and $j=m-1$ counting inferences. In either case $j\le k+d+d^2/1800$. For Section~\ref{min:larger} we will also need a choice that works under this same inequality with $k=2453+d$, without using the stronger bound \eqref{sk:charge}. Write
\[
       d+19=30a+e,\qquad 0\le e<30,
\]
and take
\[
\begin{array}{c|ccc}
  k&r+c&L&J_0\\ \hline
  2304+d&63+a&33+a+e&j-2-3(r+c)\\
  2453+d&68+a&37+a+e&j.
\end{array}
\]
In both cases $q\le L\le2q$. If $t\in E$, the number of lines in either short tree is at most
\[
                 L+6\cdot64+29(r+c)+41=k.
\]
If $t\notin E$, substitution in the formula for $R_1$, using $\epsilon\le1$ in the first row and $\epsilon\le a$ in the second, gives the same contradiction in both rows. Indeed $d\le30a+10$, so
\[
       R_2-J_0\ge R_1-J_0\ge1+\frac{17a}{2}+\frac{a^2}2-\frac{d^2}{1800}>0.
\]
Thus in the first row neither of the given proofs can be shortened. In the second row we get the contradiction using only \eqref{sk:budget}.

\subsection{Recognizing a list of tiles}\label{sk:walks}

It remains to prove Lemma~\ref{sk:matrix}. First we make one square. When $t\in E$ we can pass from its first row to its second in four steps. In Section~\ref{sk:switch} these steps will give us the four squares.

Take the tile system of Lemma~\ref{seq:tiles} for $E$. Number its tiles $0,\ldots,q-1$. We can suppose $q>0$, since with no tiles we can use one tile and allow no start tile.

Write $a,b,c,d$ for $00,01,10,11$, respectively. Call $a^ib$ the \emph{single} at $i$. For now read masks only at singles. We use $\sqcup$ for disjoint union. Identify a set of singles with its set of indices. Thus $a^s A$ adds $s$ to each index in $A$.

Replace each tile in the list by a block of $P=3q$ places. Number the places within a block from 0 to $P-1$. We use the first $q$ to wait for a choice of tile, the next $q$ to make the choice and the last $q$ for a copy of it.

What can we test on singles? We can use any named mask, any prescribed subset of $[0,P)$ and the sets $[0,tP)$ and $\{tP\}$. For a named mask $A$ we can also use
\[
                C_0\sqcup a^s A,\qquad 0\le s\le P,\qquad C_0\subseteq[0,s).
\]
Indeed for each $i<s$ put $p$ at $a^ib$ if $i\in C_0$ and 0 otherwise. Put the term for $A$ at $a^s$ and 0 on the remaining branches.

We can test
\begin{equation}\label{sk:clause}
                     A\subseteq (B\setminus E_0)\cup C\cup D
\end{equation}
for four such expressions $A,B,C,D$ and an unshifted mask $E_0$. Any of the five can be empty. For $A\cap E_0\subseteq C\cup D$ take $B=A$. Thus we can test disjointness and require $A=B\sqcup C$ when at least one of $B,C$ has no shift. In Section~\ref{sk:padding} we do all these tests with four auxiliary masks.

Use eight of the $Y$'s of Lemma~\ref{sk:matrix} for the masks $I,J,L,B,\Delta,D,X,Y_*$. In particular $X$ here is one of the $Y$'s and need not have empty mask. Require
\[
\begin{gathered}
       I=\{0\}\sqcup aJ=J\sqcup L,\qquad
       \{0\}\sqcup aB=B\sqcup\Delta,\\
       \Delta\subseteq I,\qquad \{tP\}\subseteq B.
\end{gathered}
\]
The first equation gives $I=[0,n]$, $J=[0,n)$ and $L=\{n\}$ for some $n$. Indeed $0\in I$, every positive member of $I$ has its predecessor in $I$, and $i+1\in I$ just when $i\in J$. All masks are finite. Similarly $B=[0,\delta)$ and $\Delta=\{\delta\}$.

How can we test just place $s$ in every block? Require $D\subseteq [1,P)\sqcup a^P D$ and write
\[
                 D_s=[0,s)\sqcup a^s D\qquad(0\le s<P).
\]
Then $D$ misses every multiple of $P$, by induction. Thus $D_s$ misses place $s$ of every block. To impose an inclusion at place $s$, include $D_s$ on the right. In building the masks take $D$ to contain all nonmultiples of $P$ up to $n+P$. Then $D_s$ covers every other place up to $n+P$. This suffices since we shift subsets of $I$ by at most $P$.

Require $L\subseteq D_s$ for $s\ne P-1$ and $\Delta\subseteq D_s$ for $s\ne0$. Thus
\[
                     n+1=mP,\qquad \delta=wP,\qquad t<w<m.
\]
We will have $m$ tiles and width $w$.

Require $X\subseteq I$ and $I\subseteq D\cup X$, so $X$ marks place 0 of every block. At place $i<q$ a mark of $X$ means we still have to choose. Choose tile $i$ by marking place $q+i$ or wait by marking place $i+1$. At $q-1$ we must choose. Copy each choice to place $2q+i$. These are the tests
\[
             a^q X\subseteq D_{q+i}\cup X\cup a^{q-1}X,\qquad
             a^q X\subseteq D_{2q+i}\cup X,
\]
omitting $a^{q-1}X$ for $i=q-1$. Indeed at $q+i$ the first test reads $i$ on the left and $i+1$ in the last term when present. Thus each block has a choice.

In the first block require $X$ to miss all places $q+i$ for which $i$ is not a start tile. For each $i$ which is not a finish tile require $a^{P-1-q-i}X\cap L=\varnothing$. Write $U,U'$ for the top tiles in and out of the input set of Lemma~\ref{seq:tiles}, respectively. Require
\[
\begin{aligned}
 X\cap[0,tP)&\subseteq D_{q+i}&& (i\notin U),\\
 X\cap B&\subseteq D_{q+i}\cup[0,tP)&& (i\notin U').
\end{aligned}
\]

If $i,j$ are horizontally incompatible, require
\[
                 a^{P-q+j-i}X\cap X\subseteq D_{q+j}.
\]
This rules out $i$ followed by $j$ since the distance from the copy of $i$ to place $q+j$ of the next block is $P-q+j-i$.

If $i,j$ are vertically incompatible, require
\[
                 a^{q+i-j}X\subseteq D_{2q+i}\cup B\cup Y_*.
\]
Outside $B$ choosing $j$ puts a mark of $Y_*$ at the place for the copy of $i$, since $q+j+(q+i-j)=2q+i$. Now require that \emph{the shift of $X$ by $\delta$ modulo $n+1$ miss $Y_*$}. If $i$ occurred $w$ blocks before $j$, shifting its copy at $2q+i$ by $\delta=wP$ would put it at precisely this mark of $Y_*$.

We can now take any choice in each block and obtain an accepting list. Conversely, given such a list, in a block with tile $i$ mark $0,\ldots,i$, $q+i$ and $2q+i$ in $X$. Put just the required marks in $Y_*$. None lie in $B$, so no test is needed where the shift wraps around. All the conditions hold.

How do we make the shift by $\delta$?

\subsection{A shift by an unknown amount}\label{sk:masks}

Call $a^jba^ib$ the \emph{pair} $(i,j)$. Write $A\perp B$ if no word of $A$ is a prefix of a word of $B$. The single at $j$ is a prefix of every pair $(i,j)$. When reading a mask of pairs we can disregard marks elsewhere. Indeed prefixing $b$ gives a pair only from a single, and prefixing $a$ gives a pair only from a pair.

For a function $g$ on $[0,n]$ use two masks of pairs, $M_g$ for a hit and $H_g$ for waiting. Recall that $L$ consists of the single at $n$. Require
\[
                M_g\sqcup H_g=bI\sqcup aH_g,\qquad L\perp H_g.
\]
At $(i,0)$ we must either hit or wait. If we wait, the same choice occurs at $(i,1)$, and so on. At $n$ we can no longer wait. After a hit we cannot start again since every positive second coordinate reached must be preceded by a wait. Thus for each $i$ we hit just once, say at $g(i)$.

Use two functions $V,W$. Require $b\Delta\subseteq M_W$, giving $W(\delta)=0$. Make one more scan with $X$ in place of $I$, requiring its hit mask $M$ to satisfy $M\subseteq M_V$ and $Y_*\perp M$. Finiteness again forces a hit for each $i\in X$, necessarily at $V(i)$. Thus $V(X)$ misses $Y_*$. These three scans use six masks. We count the auxiliary masks for all the scans, inclusions and prefix tests together below.

\subsubsection*{Walks in both directions}
\pdfbookmark[2]{Walks in both directions}{sk-backwards}

Let $\sigma$ be cyclic successor on $[0,n]$. We will require
\[
        W(V(i))=i\quad (i\le n),\qquad W(\sigma(V(i)))>i\quad (i<n).
\]
Then $V,W$ are inverse permutations. The permutation $W\circ\sigma\circ V$ must take $n-1$ to $n$, then $n-2$ to $n-1$ and so on, leaving 0 for the image of $n$. Thus it is $\sigma$. Hence $V$ commutes with cyclic successor. Since $W(\delta)=0$ we have $V(0)=\delta$, so $V(i)=i+\delta$ modulo $n+1$. Conversely the two opposite shifts satisfy both requirements.

How can we check these two requirements? A \emph{walk} is a word in $a,b$ followed by $d$. Use a mask $R$ of walks containing $bd$. We use new masks of walks, even when we reuse a letter that previously denoted a mask of singles. The current index of a walk beginning with $a^ib$ is $i$. An ordinary advance prefixes $a$, increasing this index by one. To call $g$ on a mask $A$ use
\[
                         M\sqcup H=bA\sqcup aH.
\]
The output is $M$. Require $H_g\perp M$ and $M_g\perp H$. Indeed, on starting a scan from a walk $w$ at $i$, the words $a^jbw$ have pair prefix $a^jba^ib$. The graph of $g$ thus forces waiting at $0,\ldots,g(i)-1$ and a hit at $g(i)$. Write $g(A)$ for the output. Similarly split a mask $A$ as $A_0\sqcup A_n$, requiring $L\perp A_0$ and $J\perp A_n$. This distinguishes $i<n$ from $i=n$ at every index reached.

Split $R$. Require $aR_0\subseteq R$, so ordinary advances reach every index in $[0,n]$. Call $w$ the tail of $a^ibw$. An advance leaves the tail unchanged and a call makes it longer. Suppose from every walk in $R$ at $i$ we can return to $R$ with a longer tail and index at most $j$. Then $j>i$. Otherwise take a longest walk in $R$ at $i$. We could advance back to $i$ with a longer tail.

We want to put two kinds of walks in one mask $T$. Starting at $i<n$ we want to advance and call $V$, getting to $V(i+1)$. We also want to call $V$ and then take cyclic successor, getting to $\sigma(V(i))$. From $T$ we will call $W$ to get back to $R$.

For the first way into $T$ use
\[
            baR_0\sqcup aH\subseteq T\sqcup H,\qquad
                    H_V\perp T,\qquad M_V\perp H.
\]
This is the scan for $V$ on $aR_0$. Inclusion suffices since the graph still forces the hit on every input supplied. For the second way take $Z=V(R_0)$, split $Z$ and require
\[
                          aZ_0\sqcup baZ_n\subseteq T.
\]
Why $ba$ at the wrap? The $b$ gives current index 0. The extra $a$ puts $n+1$ in the second position, outside the graph, so $H_V\perp T$ does not forbid this move.

To return use
\[
                    bT\sqcup aK\subseteq R\sqcup K,\qquad M_W\perp K.
\]
From index $j$ in $T$ we must reach $R$ by index $W(j)$. We may get there early. In either case the tail has grown. Applying the observation about tails to the two routes gives
\[
                 W(V(i+1))>i,\qquad W(\sigma(V(i)))>i\qquad (i<n).
\]

Now go backwards. Take $M=V(A)$ and $N'=W(M)$. Require
\[
                 R_n\subseteq aA\sqcup bM,\qquad
                 N'\subseteq aA\sqcup bM.
\]
Start at $n$ in $R_n$. At a positive index $i+1$ remove the first $a$ to get into $A$, then call $V$ and $W$. We arrive in $N'$ at index $W(V(i))\ge i$. Each round lengthens the tail, so by finiteness we must reach 0. We cannot go down by more than one. Thus we must go from $i+1$ to $i$ for each $i<n$, proving $W(V(i))=i$. For $i=n$ use $W(V(n))>n-1$.

Conversely take the two shifts. Count length in letters $a,b,d$ and put $c_i=2+i(4n+8)$. For $R$ take all walks of index $i\le n$ and length at most $c_i$, requiring $i\ge W(j)$ if the tail starts with $a^jb$ for $j\le n$. This includes $bd$ and allows advances up to $n$.

Use the indicated splits. Take the waits and hits for $V$ on $aR_0$ as $H$ and $T$, adding $aZ_0$ and $baZ_n$ to $T$. These additions have no prefix in $H_V$ and hence miss $H$. Indeed $aZ_0$ is one step past the hit and the second index in $baZ_n$ is outside the graph.

For $K$ take the waits for $W$ on $T$. From index $j$ the tails now start with $a^jb$. The waits have index below $W(j)$, so miss $R$. The hits have index $W(j)$ and lie in $R$, since both routes raise the index by one and add at most $2n+4$ letters.

For $A$ take the walks of index $i<n$ of length less than $c_n+(n-i-1)(2n+2)$. Then $R_n\subseteq aA$ since $n>0$. From index $i$ the two calls add at most $2n+2$ letters and return to $i$. If $i>0$, removing the first $a$ therefore gives a walk in $A$. At $i=0$ the output belongs to $bM$.

Each of the three calls giving $Z,M,N'$ uses two masks. The two splits use four more. Counting also $R,T,H,K,A$ we have used $6+4+5=15$ masks of walks.

\subsection{Four steps between rows}\label{sk:padding}

We are ready to fit the tests into one square. For each test we will give one or more squares of terms. Add the squares entry by entry with the same bracketing throughout. At the address of each summand we recover its balance equation. Conversely, when $t\in E$, how can we pass from the first row to the second?

Write $[A,B,C,D]=(A+B)+(C+D)$, so the four summands have addresses $a,b,c,d$. To represent a mask start with a tree having only $0$ at the leaves and change $0$ to $p$ at its marks. For the resulting term $T$ call the original tree its \emph{blank} and write it as $T^0$.

For $A=B\sqcup C$ use the first square, taking the same tree for all three masks. To equate masks on different trees use the second, where $B^0$ is obtained from $A^0$ by replacing some leaves by subtrees.
\[
            \begin{pmatrix} A&B\\ C&A^0\end{pmatrix},
       \qquad
            \begin{pmatrix} A&A^0\\ B&B^0\end{pmatrix}.
\]
The balance equation gives the required sum or equality since the blanks have empty masks. Conversely at marked leaves of the first square we need only the quadruples $(p,p,0,0)$ and $(p,0,p,0)$ in reading order. At marked leaves of the second we use $(p,0,p,0)$. Where a leaf of the smaller tree grows into a subtree $T$ of the larger we need $(0,0,T,T)$. There are no marks in this subtree since the two masks agree. It will matter how many different subtrees $T$ occur.

To construct the trees put
\[
 F=[0,0,0,0],\qquad B_0=F,\qquad B_{i+1}=[B_i,0,0,0].
\]
Take $N$ larger than $P+tP+1$ and than the lengths of all marked words, including the shifts. Put $W_0=B_N$. Obtain $W_{j+1}$ from $B_N$ by replacing each leaf $a^ib,a^ic$ for $i<N$ by $W_j$, leaving the final $F$ unchanged. In this construction put $m=N+1$ (unrelated to the number of tiles). Use $W_0,W_1,W_{m+1}$ for singles, pairs and walks. Every needed address is available since a walk uses fewer than $N$ letters before its final $d$.

For the shifts we will need only the subtrees
\[
                   F,\quad B_N,\quad W_m.
\]
To prefix $a$ give the new node the same blank branches at $b,c,d$ as the destination. The first difference occurs at $a^N$, where the destination has $F$. There the shifted term has $F$ on its $a$ branch and $0,B_N$ or $W_m$ on its $b,c$ branches. This is the point of the extra $F$. We handle the longer shifts on singles below.

Prefixing $b$ to singles gives exactly the required branch for pairs. For walks the new $b$ branch has tree $W_{m+1}$ in place of $W_m$. Between any two consecutive $W$'s the only growth is by $B_N$, by induction starting with $W_0,W_1$. Use destination blanks for the other branches. For the scan equation $M\sqcup H=bA\sqcup aH$ give the common sum a name and equate it to the right side. Use $[H,A,A^0,0]$ for that side. The comparisons on the first two branches are exactly the ones just made. The third branch, too, differs at most by the change from $W_m$ to $W_{m+1}$.

Similarly for $baA\sqcup aH$ replace the two occurrences of $A$ by the shifted term and its blank. At the $b$ branch compare $W_m$ with the tree of $aA$. At each of the first $N$ levels the side branches compare $W_{m-1}$ with $W_m$. At the end we compare $F$ with $[F,W_m,W_m,0]$, again using just the indicated subtrees.

To test $A\perp B$, with $A$ on the smaller tree, use
\[
             \begin{pmatrix} A&A^0\\ A'&X\end{pmatrix},
           \qquad
             \begin{pmatrix} U&A'\\ B&B^0\end{pmatrix}.
\]
Here $X$ is blank. Balance gives $A'=A$ and $U=A'\sqcup B$. Since $U$ is an antichain this gives $A\perp B$.

Conversely cut the larger tree to a leaf at every mark of $A$. We lose no mark of $B$. Use this tree for the blank $X$, the copy $A'$ and the union $U$. At a cut the second square has quadruple $(p,p,T,T)$ for the subtree $T$ removed. At the uncut places where the smaller tree grows, the first square has $(0,0,T,T)$. Elsewhere we need only the earlier quadruples or four zeros. For singles against pairs or walks, $T$ is $B_N$ or $W_m$, respectively. For pairs against walks, after the common first run and its $b$ or $c$ we compare $B_N$ with $W_m$. Thus $T=W_{m-1}$. We can use these same squares for disjointness on a common tree, with $A'=A$ on this tree and $X=A^0$.

For a prescribed set of positions among the first $s$ singles, write the first $s$ levels along the $a$ branch explicitly, putting $p$ in just the indicated $b$ slots. Finish with the blank $B_{N-s}$. We use $s=1,P,tP+1$. Thus even the terms for the input are obtained by simple repetition.

Four shared blanks suffice. Keep $B_{N-P-tP-1}$. By putting back levels with $[B,0,0,0]$ we get all three tails just described and $W_0=B_N$. Keep also $W_m$ and the two $a$ branches $A_1,A_{m+1}$ of $W_1,W_{m+1}$. Indeed
\[
               W_1=[A_1,W_0,W_0,0],\qquad
               W_{m+1}=[A_{m+1},W_m,W_m,0].
\]
For the seed $bd$ first make $[A_{m+1},W_m,W_m,p]$ with its single mark at $d$, then prefix $b$ as above. Thus we need never take $W_m$ apart. Blank versions of the shifted terms are obtained by using the corresponding expressions with their arguments blanked.

\subsubsection*{Counting the unknowns}
\pdfbookmark[2]{Counting the unknowns}{sk-counting}

For each inclusion $D\subseteq S$, use an auxiliary mask for $S$ and require $S=C\sqcup D$. Put $D$ in the lower left of the square, with $D^0$ on its right. Thus even when $D$ has a larger tree, the extra branches are on the correct side. Indeed at the extra branches the quadruples are $(0,0,T,T)$. Here again we use $N$ larger than all the word lengths, so no marks occur on the extra branches.

We need only one $Y$ for all the remainders $C$. Add the corresponding squares entry by entry and replace the sum of the $C$'s by one $Y$. In building a solution give it the indicated sum. In reading a solution use the marks under the address of the individual summand, deleting this address from each. This again gives a finite antichain. The balance equation at these addresses is just the one needed for that test.

Similarly use one $Y$ for all the common sums $S$ in inclusions and scans. Each $S$ occurs three times, always in the upper left. For an inclusion use the defining square twice and the remainder square once. If the right side is one term, the defining square just copies its mask. For a scan use its two squares and the harmless inclusion $\varnothing\subseteq S$, whose remainder is $S$ itself. Keep the same order and bracketing throughout.

For all the prefix and disjointness tests use one $X$ for the blanks in the first square and two $Y$'s for the copies $A'$ and unions $U$. Again use the same order and bracketing in every occurrence. Thus we need one more $X$ and four more $Y$'s.

It remains to do the tests~\eqref{sk:clause}. Add all the $A$'s in one term. Do the same with $B,C,D,E_0$ using the same bracketing, with four branches at each fork, repeating entries if needed. Continue to use $A,B,C,D,E_0$ for the five terms. We now have just one test. Each word in $A$ must be in at least one of $B\setminus E_0,C,D$. We try them in this order.

Store a list with entry $i$ under $a^ib$, starting at $i=0$. Write $U$ for the list with entries $B,C,D$ and no other marks. We would like a copy $V$ on which all three entries have the same tree as $E_0$. What stands in the way? Where we have prefixed $a^s$ we have tree $B_{N+s}$ in place of $B_N$. A direct comparison could require a different subtree for each $s$. Instead we remove one level at a time.

Put $r=P+1$. For the copy require
\[
                     bU\sqcup aH=H\sqcup a^rbV.
\]
Reading at $a^ib$ and its extensions, we see that for $i<r$ the entry of $H$ equals the mask of $U$. Thus we have the same mask at each of the first $r$ places. At place $r$ we remove the mask of $V$. Anything left would be copied forever, impossible since $H$ is finite. Thus the masks of $U,V$ agree. For the test require
\[
             bA\sqcup aQ=Q\sqcup G,\qquad
             G\subseteq a^rV,\qquad G\cap a^rbE_0=\varnothing.
\]
By the same argument each word in $A$ must be taken out by $G$, this time at one of places $r,r+1,r+2$. At the first of these places it must miss $E_0$. Thus~\eqref{sk:clause} holds. Conversely take out each word at its first opportunity. These two scans use just $V,H,Q,G$ since the common sums were counted with the other scans.

How do we choose the trees? Start with the scan from $A$. Write a list as $[\text{rest},\text{entry},0,0]$, ending with $F$. Use the same list of trees for $Q,G$ and their common sum. Going from $A$ to the first entry and then from one entry to the next, replace each $B_{N+s}$ with $s>0$ by $B_{N+s-1}$. No mark is lost since we chose $N$ larger than all the word lengths. By place $r$ we have the tree of $E_0$, with $B_N$ for every summand, even the empty ones. Keep this tree through place $r+2$.

Finish with blank entries. First replace each $B_N$ by $0$ in the blank of the last entry. Next replace each terminal fork $F$ by $0$, repeating until we have the entry $0$. Include this entry. All blanks, including $B_{N+s}$, can be written out using the shared blanks.

The part of this list starting at place $r$ gives exactly the tree to use for $V$. Use the same blank ending after the three entries of $U$. For $a^rV$ and $a^rbE_0$ fill in all unused places with the blanks from the list. Now do the same construction for the scan from $U$, taking everything out at place $r$. Its entry there has the tree of $V$, since we have shortened the shifted parts of $B,C,D$ and kept the blank ending.

Finally compare the two common sums to $[Q,A,0,0]$ and $[H,U,0,0]$, respectively. At each entry the tree on the latter side extends the first or is the same tree. The only changes use $F$ and $B_N$. Putting $A$ or $U$ at the front gives one extra entry. Here we compare $F$ to $[F,0,0,0]$, using only $F$ once more.

Including the four shared blanks the numbers of $X$ and $Y$ unknowns so far are respectively
\[
                   4+1=5,\qquad 8+4+6+15+4=37.
\]

The trees can be as large as needed because their blanks are unknowns. The square itself is constructed from the tile system and $t$ alone.

\subsection{Changing one variable at a time}\label{sk:switch}

We now explain the four squares in Lemma~\ref{sk:matrix}. The idea is that if the two rows have different column differences, this must already happen at some step in passing from one row to the other.

Call the rows of our square $R_0$ and $R_4$ and insert three rows $R_1,R_2,R_3$ of new $Y$'s between them. When $t\in E$ fill these in as follows. At the places in the quadruples of Section~\ref{sk:padding} where the columns differ we have $(p,0,p,0)$, so leave these places alone. Everywhere else make the same changes in both columns. Four steps suffice.
\begin{enumerate}
\item Replace each $p$ that has to change by $0$.
\item Insert $F$ where needed.
\item Insert $W_{m-1}$ where we want $W_{m-1}$ or $W_m$.
\item Insert $B_N$ where needed, including inside the copies of $W_{m-1}$ that have to grow to $W_m$.
\end{enumerate}
The last step works since consecutive $W$'s differ only by insertions of $B_N$.

Put the first two rows in reverse order when comparing them. This way each of the four comparisons
\[
             (R_1,R_0),\quad(R_1,R_2),\quad(R_2,R_3),\quad(R_3,R_4)
\]
changes just one variable from $0$ to some term $b_s$, where we number the comparisons from 0 to 3. Thus the $s$th comparison has the form in the lemma with a term $U_s(z,w)$ of its own. Use $z$ at the places changing in this step and $w$ at those where the columns differ, with $c_0=p$ and $c_1=0$.

We want the same term in every comparison. Add the four terms with the bracketing
\[
              U=(U_0+U_1)+(U_2+U_3).
\]
To construct square $s$, use this bracketing in each entry. For the top row add the four top rows of the comparisons, column by column. For the bottom row keep just the bottom row of comparison $s$ in its place. Replace each subtree branching off the path to this place by one more $Y$ in each column. There are two such subtrees in each column. When $t\in E$ fill them with the corresponding parts of $U(b_s,c_j)$ in column $j$. We have used
\[
                     37+2\cdot3+2\cdot2\cdot4=59
\]
of the $Y$'s.

Conversely suppose all the squares balance. Reading at the place kept in square $s$ gives balance for comparison $s$, whatever the values used in the other subtrees. Thus the difference between the two indicator functions in a row is the same for all five rows. In particular our original square balances, proving Lemma~\ref{sk:matrix}.

\subsection*{The induction variable}\label{sk:indvar}
\pdfbookmark[2]{The induction variable}{sk-induction}

The conditions printed for PA1 in \cite[p.~479]{SK}, $y$ free in $\varphi$ and $x$ substitutable for $y$, allow $x\ne y$ and
\[
                            \varphi=(0=x\to\neg(0=y)).
\]
In the base $\varphi[0/y]$ the variable $x$ is free. In the step and conclusion it is bound. Thus generalizing PA1 on $x$ and specializing at $S0$ changes just the base. We get
\[
\begin{split}
 &(0=S0\to\neg(0=0))\ \land\\[-3pt]
 &\qquad\forall x\,((0=x\to\neg(0=x))\to(0=x\to\neg(0=Sx)))\\
 &\hspace{10em}\to\forall x\,(0=x\to\neg(0=x)).
\end{split}
\]
The base follows from $\neg(0=S0)$ by L2 and L3. The step follows from $\neg(0=Sx)$ by L2 twice and generalization. We obtain both negations from Q2.

How many inferences suffice for an arbitrary formula? Compose L2 with L3 as in Section~\ref{sk:double} to get $\neg A\to(A\to B)$ in three inferences. Replace $A$ by $\neg A$ and $B$ by $\neg\neg\neg A$, then compose with L3 to get $\neg\neg A\to(\neg\neg A\to A)$ in six. For any $D$, detach the L2 instances $D\to((D\to D)\to D)$ and $D\to(D\to D)$ from L1 to get $D\to D$. Taking $D=\neg\neg A$, this identity and two more detachments from L1 give $\neg\neg A\to A$ in ten.

Given proofs of $A,B$, put $D=A\to\neg B$. Use two inferences for $D\to D$, one for $D\to A$ by L2, then two detachments from L1 for $D\to\neg B$. Compose with $\neg\neg D\to D$ to get $\neg\neg D\to\neg B$. Apply L3 and detach $B$. This proves $A\land B$ in $5+10+3+2=20$ extra inferences.

\leavevmode\phantomsection\label{sk:all}The displayed implication takes two inferences, the base three and the induction step four. Thus we get the conjunction in $3+4+20=27$ inferences and $\forall x\,(0=x\to\neg(0=x))$ in $27+2+1=30$. Each use of $0=0$ takes one inference from L7 and L4. Instantiation at 0 and detachment of $0=0$ give $\neg(0=0)$ in 33 inferences. By L2, L3 and a second proof of $0=0$ we get any formula in 37. This explains the convention in Theorem~\ref{sk:main}.

\subsection{Proofs with at most five inferences}\label{sk:low}

Return to ordinary induction. Suppose the last step detaches $D$ from $D\to F$. Given $F$, how do we find $D$? Even two inferences give infinitely many choices. If $F$ is an axiom, take any axiom $D$ and use L2 to get $D\to F$.

\begin{theorem}\label{sk:fivelow}
For the postulates of Santos and Kahle with ordinary induction we can decide whether a formula has a proof tree with at most $k$ inferences for each $k\le5$.
\end{theorem}

\begin{proof}
Work backwards from $F$, allowing free variables. Test for an axiom by inspection. For a last generalization remove the first quantifier and decrease $k$ by one.

We say $F$ determines $D$ if we can list finitely many possibilities for $D$ up to permutations of the variable names that fix the names in $F$. We can keep any additional names fixed by trying them too. Once we have this list, we can test for a last detachment. Divide the remaining inferences between the premises and test each at its smaller bound.

If $D\to F$ is an axiom then $F$ determines $D$. For L4 undo the substitution. Replace any number of occurrences of a subterm by $x$, prefix $\forall x$ and check the instance. Try the names in $F$ and one fresh name. In PA1 the conclusion gives the induction formula. In L1--L3, L5 and L6 read $D$ directly from $F$. Conversely $D$ determines $F$ except in L2 and L4.

Follow the major premises back to an axiom. We have treated a single detachment. Only L1--L5 allow more, and two from L2 give back the first minor. The \emph{cost} of a formula is the least number of inferences in a proof tree of it. We give the counts for $k=5$. At a smaller bound use only the inferences still available.

\smallskip
\noindent\emph{Two detachments with axiom minors.} L3 needs a minor $\neg A\to\neg B$, never an axiom. In L4 and L5 the first minor can only be Q7, the only universal axiom with implication scope. The second minor would have to be $\neg(t=0)$ or $\forall x\,\neg(x=0)$, neither an axiom.

For L1 the two minors are
\[
                     U\to(V\to W),\qquad U\to V.
\]
If these two minors are axioms then $U=W$. Write $|A|$ for the number of equalities, connectives and quantifiers in $A$, ignoring terms. If the first minor is an axiom other than L2 then $U$ is universal or an implication and $|U|\ge|V|+2$, with equality possible only in L1 and L5. But for an axiom $U\to V$ with $U$ universal or an implication, $|U|\le |V|+2$, with equality only in L3. In L3 the antecedent is an implication between negations, impossible in L1 and L5. Thus the first minor must be L2, as claimed. An axiom $(A\to B)\to A$ would require both $|B|=1$ and $B$ a negation.

Thus two detachments with axiom minors give only axioms and identities. For $U\to U$ take $V=U\to U$ above. This proves decidability through two inferences.

\smallskip
\noindent\emph{Tests with unknown terms.} Here are all the results of exactly one inference.
\begin{equation}\label{sk:onestep}
\begin{array}{cll}
 \text{(a)} & (A\to B)\to(A\to C)& A\to(B\to C)\text{ an axiom},\\
 \text{(b)} & B\to A,\quad \forall x\,A & A\text{ an axiom},\\
 \text{(c)} & \multicolumn{2}{l}{\text{One specialization of L7--L11 or Q1--Q7},}\\
 \text{(d)} & \multicolumn{2}{l}{\forall x\,\neg(x=0)\to\forall x\,\exists y\,(x=Sy)\quad(x\ne y).}
\end{array}
\end{equation}
The rows use respectively L1, L2 or generalization, L4, and L5 with Q7. L6 adds nothing to generalization. Neither L3 nor PA1 has the required axiom minor. For at most one inference include the axioms along with the list~\eqref{sk:onestep}.

Axioms and formulas on the list are preserved by free substitution. For L4 and PA1 this follows since a term introduced under the displayed binder avoids its variable. In (c) the only free variables come from the substituting term, so we need only change this term.

Free substitution also preserves provability of implications within two inferences. Apart from axioms and identities, check a detachment from an axiom with minor on the list. In L1, L2, L3 and L5 a substitution free for the conclusion is free for the minor. In L4, specializing a generalization of an axiom gives an axiom. Only L9, L11 and Q1 give implications after two specializations. Start with fresh distinct variables to get, for arbitrary terms $s,t$,
\[
     s=t\to t=s,\qquad s=t\to Ss=St,\qquad Ss=St\to s=t.
\]

We will also need to decide whether terms can be chosen for the unknowns in a given formula so that it has a proof with at most two inferences. We require each term to avoid all variables binding above its occurrences. For example to test L4 on $\forall x\,A\to B$ take a new unknown $s$, require $A(s)=B$ and exclude from $s$ the variables binding above free occurrences of $x$ in $A$. No earlier unknown in $A$ can contain $x$. Likewise in PA1 read $A$ from $\forall x\,A$ and form $A(0),A(Sx)$ without entering any unknown. For the same reason we can tell whether $x$ occurs free in $A$ in PA1 and L6.

For detachment from L1, L2, L3 or L5 read the minor from the conclusion. In L4 with minor on the list, allow an axiom or two specializations of an individual postulate. Try the variable names up to renaming. The first term substituted cannot introduce a free occurrence of the second variable under its quantifier. If the names coincide only the second term matters. Thus we never substitute inside an unknown. PA1 would need a negated implication on the list.

This gives only equations between terms and exclusions of variables. Match outermost symbols and eliminate an unknown when it equals another term, rejecting a proper occurrence of that unknown in the term. Keep the exclusions under all replacements. Finally set every remaining unknown equal to 0.

\smallskip
\noindent\emph{Universal formulas.} We often need $\forall x\,(P\to Q)$. What can we say about its scope $P\to Q$?
\begin{itemize}
\item With exactly one inference either the scope is an axiom or the universal formula comes by one specialization of L9, L11 or Q1.
\item With exactly two inferences the scope is on the list, except possibly for an instance of the matrix of L8.
\item With exactly three inferences the scope is provable within two inferences, except possibly for instances of the matrices of L8 and L10.
\end{itemize}
Generalization and L6 give the scope directly. PA1 would need a negated implication within two inferences, impossible by the preceding description. In L4 trace back the specializations. Starting with an individual postulate gives the cases displayed. For instance L10 needs three specializations to leave one quantifier. Generalization or L6 followed by specialization merely substitutes in a premise costing at most one inference. The scope of Q7 occurs in row (c) of \eqref{sk:onestep} by substituting $x$ for itself.

If three detachments follow one axiom then all three minors are axioms. The first two detachments give an axiom or identity. In the first case simply detach the third minor from that axiom. In the second the third minor is the result.

For two detachments we have at most one inference for both minor proofs together. L1 gives an implication. In L3 the only way to get $\neg A\to\neg B$ on the list is (c) with Q7, so the result $A$ is an equality. L4 starting with Q7 gives an existential formula, hence a negation. Otherwise the first assertion about universal formulas applies. The specialization gives an axiom or an implication between equalities, so the result has a one-inference proof or is an equality. In L5 the first minor $\forall x\,(D\to(P\to Q))$ needs one inference, so $D\to(P\to Q)$ is an axiom. Specialize the second minor $\forall x\,D$ at $x$ itself and detach. This gives the scope in two inferences.

Thus a three-inference proof of an implication ending in at least two detachments shortens unless these start from L1.

\smallskip
\noindent\emph{Two or more detachments.} Return to the path we began with, taking $3\le k\le5$. We have at most three inferences for all the minor proofs together.

\emph{L4.} The first minor is $\forall x\,(P\to Q)$. For Q7 the result $\exists y\,(t=Sy)$ gives the second minor $\neg(t=0)$. Otherwise specialize a cheaper proof of the scope, saving a step, except in the cases just listed. For L9, L11 and Q1 the consequent of the specialized implication determines the antecedent. L8 and L10 would need a negated implication as second minor, impossible with at most one inference left.

\emph{L5.} We need $\forall x\,(P\to Q)$ and $\forall x\,P$ for target $\forall x\,Q$. Either minor being an axiom leaves only finitely many choices up to renaming. With one inference for the first minor, $Q$ determines $P$ by the first assertion about universal formulas. Otherwise the minors cost two inferences and one. The L8 exception would require a universal formula with negated scope on the list. For $P\to Q$ in (c) or (d) of \eqref{sk:onestep} read $P$ from $Q$. Row (b) makes $Q$ an axiom. In (a) we have $P=A\to B$, $Q=A\to C$ with $A\to(B\to C)$ an axiom. Since $\forall x\,P$ is on the list, either $P$ is an axiom, giving $A=C$ by the count for two axiom minors of L1, or $A$ is an equality, giving $A=C$ by L2. Thus we need only generalize an identity.

\emph{L3.} We need $\neg A\to\neg B$ and $B$ to get $A$. With one inference for the first minor, Q7 gives $A$ of the form $t=0$ and $B$ of the form $\forall y\,\neg(t=Sy)$, determined by $A$. With two inferences for the first minor, either $A=B$ or $\neg B$ is on the list. Indeed apart from an identity only L2 can give $\neg A\to\neg B$ in two inferences. L3 would need $\neg\neg B\to\neg\neg A$ on the list, and L4 gives only axioms or implications between equalities. If $A=B$ use the proof of $B$ directly. Since we have a proof of $B$, soundness in the natural numbers rules out a proof of $\neg B$.

With three inferences for the first minor, $B$ must be an axiom. L2 would require $\neg B$ again. L3 would now require $\neg\neg B\to\neg\neg A$ in two inferences, forcing $A=B$ since $\neg\neg A$ is missing from the list. In L4 our description of universal formulas gives only the list or a consequent that is an equality.

For two detachments giving the first minor we need only check L1. We need $\neg A\to(D\to\neg B)$ and $\neg A\to D$ in at most one inference altogether. If the first is an axiom, $A=B$ by L2. Otherwise $D\to\neg B$ is an axiom, necessarily L4. Now $D$ is universal, so $\neg A\to D$ is L6 or PA1. Thus $A$ determines $D$ up to renaming. We can test for a specialization giving $\neg B$ with $B$ an axiom by the term equations above.

\smallskip
\noindent\emph{Two detachments from L1.} Our target $U\to W$ gives both outside formulas in
\[
                   U\to(V\to W),\qquad U\to V.
\]
How do we find $V$? Let $i$ be the cost of the first minor. We have at most $3-i$ inferences for the second. We first use the list~\eqref{sk:onestep} for $i=1,2$. For $i=0,3$ one minor is an axiom. The main difficulty is that L4 can leave a term undetermined.

\emph{$i=1$.} Row (a) gives $V$ from $U$. Row (b) requires $V\to W$ to be an axiom, so $W$ determines $V$. Neither (c) nor (d) has this form.

\emph{$i=2$.} An identity gives $V$ from $U$. Otherwise consider a last detachment from an axiom. In L1 we read $V$ from $U$, and L3 would require $\neg(V\to W)\to\neg U$ on the list. L4 would give an axiom, contrary to $i=2$. In L2 we need $V\to W$ on the list. In row (b) $W$ is an axiom, and (c) and (d) give $V$ from $W$. In (a) $V=A\to B$, $W=A\to C$ with $A\to(B\to C)$ an axiom. If $A=C$, put $U$ in front of an identity by L2. Otherwise $A$ determines $B$ except in L4, where $B$ involves a single unknown term. We can test the axiom and $U\to V$ together by the term equations.

\emph{$i=0$.} The first minor is an axiom. Here $U$ determines $V$ except in L2, giving an identity, and L4, giving
\[
           U=\forall x\,(P\to Q),\qquad V=P(t),\qquad W=Q(t).
\]
We can assume $Q$ has no free $x$, since otherwise $W$ gives $t$. How can $U\to V$ cost at most three inferences? Since $|V|\le|U|-3$ it is neither an axiom nor an identity. For L2 we need $V$ in at most $k-3\le2$ inferences, testable with $t$ unknown. L3 would need $\neg V\to\neg U$ in at most two inferences, impossible by the checks for L3 above. In L4 the L8 exception is impossible since $U$ is universal. For $U\to V$ on the list, $U$ universal with implication scope leaves only row (b), so $V$ is an axiom.

In L5 we would have $V=\forall x\,D$ and need $\forall x\,((P\to Q)\to D)$ in at most two inferences. The count rules out $(P\to Q)\to D$ as an axiom since $|D|=|P|-1$. In (a) we would have $D=P\to C$, too large. Only (b) fits, so $D$ is an axiom and one generalization gives $V$.

For two detachments giving $U\to V$ only L1 remains. We need $U\to(D\to V)$ and $U\to D$ in at most one inference altogether. If the first is an axiom, try three cases. L2 would give $V=U$, too large. In L4 we have $D=P(s)$ and $V=Q(s)=Q$ since $Q$ has no free $x$. In L5 we have $D=\forall x\,P$ and $V=\forall x\,Q$.

If $U\to(D\to V)$ costs one inference, only (b) of~\eqref{sk:onestep} fits. Thus both $D\to V$ and $U\to D$ are axioms. Since $U$ is universal with implication scope, $D$ is an implication or universal and $|D|\ge|U|-1$. Thus $|D|\ge|V|+2$. The only possibility is equality throughout with $U\to D$ from L4 and $D\to V$ from L3. But then $|Q|=1$ and $D$ ends in an equality although L3 requires a negation.

\emph{$i=3$.} Now $U\to V$ is an axiom. Only L2 and L4 can leave $V$ undetermined. In L2 we have $V=Z\to U$ and in L4 we have $U=\forall x\,P$ and $V=P(t)$. In either case $|V|\ge |U|-1$. If the first minor comes by detachment from L1, $U$ gives $V$. In L3 we need $\neg(V\to W)\to\neg U$ in two inferences. Either $U=V\to W$ or $\neg U$ is on the list. In the latter case put $\neg W$ in front by L2 and use L3 to get $U\to W$. L4 puts the first minor on the list since the L8 matrix ends in an equality.

In L2 we need $V\to W$ within two inferences, already testable for $V=P(t)$. For $V=Z\to U$, an axiom or identity determines $V$, as does a detachment from L1 since $W$ then gives $Z$. L2 gives $W$ on the list. L3 would require $\neg W\to\neg V$ on the list with $V$ an implication. L4 gives only an axiom and L5 needs a universal antecedent.

For two detachments giving the first minor only L1 remains. We need
\[
               U\to(D\to(V\to W)),\qquad U\to D.
\]
The first cannot be an axiom. In L1, L2 and L3 we would have $U$ an implication containing $V$ properly, and L4 violates the size bound. So it is on the list. Row (a) of \eqref{sk:onestep} would give the axiom $(D\to B)\to D$. Thus $D\to(V\to W)$ and $U\to D$ are axioms.

If $D=W$ we are done. Otherwise $|D|\ge |V|+2\ge |U|+1$. This leaves L1, L2, L5 and L6 for $U\to D$. In L5 $D$ is an implication between universals, forcing the excluded L2 for $D\to(V\to W)$. In L6 both inequalities are equalities and $D=\forall x\,U$, forcing $D\to(V\to W)$ to be L5. This makes $U$ an implication and $V$ universal, impossible. If $U\to D$ is L1, $U=A\to(B\to C)$ and $D=(A\to B)\to(A\to C)$, forcing $V=(A\to B)\to A$ by L1. If it is L2, $D=A\to U$ forces either $U=B\to C$ and $V=A\to B$ by L1 or $U=\neg V$ by L3. All contradict the two possibilities for $V$.

\smallskip
\noindent\emph{Further detachments.} For L3 a third detachment requires $A$ an implication and leaves at most two inferences for the first minor. Only an identity could work, so $B=A$. For L4 neither Q7 nor the implications between equalities give a third detachment. L5 always gives a universal formula.

In L1 the third minor is $U$. If $U$ is an axiom detach it separately from the first two minors, then detach $V$. This replaces the L1 leaf by its proper subformula $U$ at the same cost. Exclude this by taking a shortest proof with least total size of the leaves. If the first two minors are axioms then $U=W$ and we can omit all three detachments. This covers a fourth detachment too.

Thus $U$ and one earlier minor cost one inference each. For $U\to(V\to W)$ in (a) we need the axiom $(V\to B)\to V$. In (b) derive $V$ from $U$ and detach it from the axiom $V\to W$. For $U\to V$ in (b) detach $U$ and then the axiom $V$ from the first minor. In (c) or (d) the first minor is L2.

This leaves $U\to V$ in (a) of \eqref{sk:onestep}, with $U=A\to B$, $V=A\to C$. For the first minor L2 gives $U=W$ and L3 would put $\neg W\to\neg V$ on the list with $V$ an implication. Only L1 remains. Then $B=C\to D$, $W=A\to D$. Since $U=A\to(C\to D)$ is on the list, $A,D$ determine $C$ as in the case $i=1$. Thus the target determines the last minor here too.
\end{proof}

\clearpage
\section{The length of a shortest proof}\label{min:appendix}

\subsection{Saving one step for each program that halts}\label{min:many}

Fix a length $m$ and choose how we count length. Suppose we have an algorithm which on input $n$ gives a sentence and a proof of it of length $m$. Write $s(n)$ for the difference between $m$ and the length of a shortest proof of the same sentence. For each $q$ the set $\{n:s(n)>q\}$ is computably enumerable. We just search for a proof of length less than $m-q$. Given an upper bound on the saving, how large do we have to take $m$ for this to be the only restriction?

\begin{theorem}\label{min:exact}
Use Kleene's postulates (Appendix~\ref{seq:system}) and let $d\ge1$. Take $k\ge144d+1$ for lines in a sequence, $k\ge5\lfloor7d/2\rfloor+372$ for lines in a tree or $k\ge21d+200$ for inferences in a tree. Fix any $d$ computably enumerable sets $X_0,\ldots,X_{d-1}$. For each of these measures of length we can compute from $n$ a sentence and a proof of length $k+d$ for which the length of a shortest proof is
\[
                    k+|\{i<d:n\notin X_i\}|.
\]
Consequently for $s\colon\N\to\{0,\ldots,d\}$ we can compute from $n$ a proof of length $k+d$ whose conclusion has shortest proof length $k+d-s(n)$ if and only if $\{n:s(n)>q\}$ is computably enumerable for every $q$.
\end{theorem}

To save one step per program that halts, take $X_i$ to be the inputs on which program $i$ halts, $0\le i<d$. For the equivalence take $X_i=\{n:s(n)>i\}$. Exactly $s(n)$ of these sets contain $n$, counting repetitions.

We can also save the largest index of a program that halts, saving zero if none halts. Number the programs from 1 to $d$ and put $n$ in $X_i$ when any program with index greater than $i$ halts on $n$.

The two constructions use different connectives. In a sequence we use a conjunction and save one line for each true statement $n\in X_i$. In a tree we use a disjunction and choose how much to save by choosing a disjunct. We give the tree proof in Section~\ref{run:prices}.

\begin{proof}[Proof of Theorem~\ref{min:exact} for sequences]
Take one formula $F_i$ for each set and conjoin them. Why can't we just add the lower bounds for the $F_i$? A sequence can use the same line for every $F_i$.

First we count the lines needed for the conjunctions and quantifiers. We will show that the list of entries in each $F_i$ needs at least 16 more lines, at least 17 if $n\notin X_i$. We have to do this without counting any line twice.

Within $F_i$ we repeat a list of equalities so that a short proof has to give us the entries on separate lines. Repetitions cost us nothing for the entries themselves. We also have to recover all the equalities with the \emph{same} terms substituted for the unknowns. For this we will use the quantifier that binds $z$ below.

\subsubsection*{Equations without 0}

We will need to recognize a copy of $F_i$ by looking at its terms. The problem with specifying a term, say $S0$, is that we could get it from $Sx$ by substitution. If every leaf of a term is a bound variable, free substitution can neither change the term nor produce it from a different term. This is why we first eliminate 0 from the equations in Lemma~\ref{seq:lem:interpolation}.

Recall the six arguments on p.~\pageref{seq:unknowncount}. Let $K$ be the side length of the square used for a tile. Write $\bar j=S^j0$ and put
\[
       [u,T]=S^4(u)+\bar8\cdot T,\qquad a=\bar1+0,\qquad b=[a,a].
\]
We prefix a zero to $T$ by taking $[a,T]$ and a one by taking $[b,T]$. The six arguments in order are $a,c,e,D,T,b$. Here $c$ consists of $K$ ones followed by $a$, $e$ begins with zero and has at least two digits, $D$ begins with $110$ and $T$ begins with at least $K+1$ ones, where $K\ge21$. We need only these facts about the four longer terms.

Write the equations as $G(r_j)=t_j$, $1\le j\le6$. Introduce a new variable $z$ and let $M$ be the term obtained by starting with $z$ and doubling six times, using $v+v$ for each doubling. Put $E(0)=M$, leave variables and holes alone and put
\[
 E(Su)=S(E(u)+M),\qquad
 E(u\circ v)=(E(u)+M)\circ(E(v)+M)\qquad(\circ=+,\cdot).
\]
Use $E(r_j),E(t_j)$ in place of $r_j,t_j$. The point of leaving $z$ free is to save the two lines for its existential quantifier in each list. Indeed given a solution of the old equations in closed terms, apply $E$ to the context and to the terms in the solution. Leave $z$ free throughout. The same construction works if we omit equation 6.

Conversely substitute terms for the unknowns and for $z$. Suppose that the six equalities $E(t_j)=E(r_j)$ become instances of one equality $L(x)=B(x)$. We claim that $B(x)=x$. Write $b'$ for $M$ after substitution. Compare $E(a)$ and $E(b)$ after substitution. Both are sums. The left summand of the second sum properly contains $E(a)$. The right summands are
\[
                b'+b',\qquad E(\bar8\cdot a)+b'.
\]
If $B$ is not $x$, it must be a sum with $x$ in both summands. Since $b'$ is a sum and $E(\bar8\cdot a)$ is a product, the term substituted for $x$ in the second instance must contain that product. Thus the product must occur also in the left summand of $E(b)$. But every product in this summand occurs inside $b'$, whereas $E(\bar8\cdot a)$ properly contains $b'$.

Replace $x$ in $L$ by a hole and set any free parameters other than the hole equal to 0, doing the same in our choice of terms and in $b'$.

To decode a term replace $b'$ by 0. At any sum $u+b'$ decode $u$ alone. In every other case keep the outer sign and decode the arguments. These instructions are unambiguous since $u+b'$ properly contains $b'$. They undo $E$ with the decoded terms substituted for the unknowns. Indeed the right summand of an encoded sum is itself of the form $u+b'$, so we keep the outer plus. Decoding also commutes with filling the holes in the context with any of the six arguments. Each of these arguments properly contains $b'$, so no subterm containing a hole can become $b'$ when the holes are filled. We obtain a solution of the six original equations.

We will use two ways to distinguish the six encoded arguments. At any one assignment their six values are distinct. Even at different assignments we can still distinguish three classes. In the next two paragraphs letters for terms in numerical comparisons and congruences denote their values after encoding.

Since $M$ is a multiple of 64, encoding does not change a value modulo 64. Thus
\[
                 a\equiv1,\qquad b\equiv13,\qquad [u,t]\equiv u+4+8t\pmod{64}.
\]
Use the numbers congruent to 1 modulo 64, those congruent to 5 modulo 8 and all other numbers. The first class contains $a$, the second $b,e$. Each of $c,D,T$ starts with two ones, so has residue $13+4+8=25$ modulo 64 and belongs to the third class.

For fixed $u$ the value of $[u,t]$ increases strictly with $t$, since the multiplier $E(\bar8)+M$ is positive. Each digit with any tail exceeds $a$, so $e>b$. To distinguish $D$ from $c,T$, cancel the first two ones. The next digits give different residues modulo 8. To distinguish $c$ from $T$, cancel $K$ ones. This leaves $a$ in one case and a digit with a tail in the other.

\subsubsection*{The proof we give}

Take $p=20$ and write
\[
              k=1+\epsilon+(64+4p)d+2r,\qquad
              \epsilon\in\{0,1\},\qquad r\ge0.
\]
Take distinct variables $v,w,x$ different from $z$ and all the unknowns. Put
\[
\begin{aligned}
       N&=\neg(0=S0),& J&=N\land\forall v\,N,\\
       R_0&=J\to\forall v\,N,& R_1&=J\to\forall w\,N.
\end{aligned}
\]
Write 4a and 4b for the left and right projections in postulate 4. Thus $R_0$ is an instance of 4b. For $R_1$ use $J\to N$ from 4a and apply 9.

For $i<d$ take the six encoded equations for $X_i$. For a typical equation $G(r')=t$ put
\[
 B_i=\underbrace{\forall w\cdots\forall w}_{i}(0=0),\quad
 V_i(t,r')=((t=r'\to B_i)\to R_\epsilon),\quad
 P_i(t,r')=\forall w\,V_i(t,r').
\]
The $i$ extra quantifiers distinguish the lists without costing a line. Indeed $R_\epsilon\to V_i(t,r')$ is an instance of 1a for every $i$.

Number the equations as before, with $b$ last. To specify the repetitions in list $i$, denote each entry $P_i(t,r')$ by its original argument. Interchange $e$ and $T$ so that none of the first four arguments is in the class of $e$. Write
\[
                 a,\ c,\ T,\ D,\ e,\ b
\]
three times and then append $a,c,e$. Call these 21 entries $T_0,\ldots,T_p$. Every six consecutive positions up to and including position 19 have distinct symbols. The last entry $e$ is in a different class from all of the first four. We use this when we can read the two ends of the list but not the middle.

Put
\[
            W_0=T_0,\quad C_j=W_{j-1}\land T_j,\quad W_j=\forall w\,C_j
                 \quad(1\le j\le p).
\]
Prefix $W_p$ with existential quantifiers for the 22 unknowns. In list 0 only, add $r$ vacuous existential quantifiers inside these, using fresh variables. Write $F_i$ for the result. Its only free variable is $z$.

To combine the formulas start with $H_0=R_\epsilon$ and put
\[
             H_{j+1}=\forall z\,(F_j\land H_j)
                 \qquad(0\le j<d).
\]
Our sentence is $H_d$. Putting $F_j$ on the \emph{left} lets us introduce $\forall z$ with one application of 9. Use 3, detach $F_j$, apply 9 and detach $H_j$. Rule 9 applies since $H_j$ is closed.

Prove $R_\epsilon$ once in $1+\epsilon$ lines. When $n\in X_i$ apply $E$ to a closed solution of all six equations, leaving $z$ free. Put $x$ in the holes of the encoded context $G$. We need four lines to prove the universal premise $\forall x\,P_i(G(x),x)$. Start with $R_\epsilon\to V_i(G(x),x)$ by 1a, apply 9 twice and detach $R_\epsilon$. The six entries before repetition take two lines each by 10 and detachment.

We reuse each entry wherever it occurs. If we solve just the first five equations, use $R_\epsilon$ directly for the entry with argument $b$. This takes three lines by 1a, 9 and detachment. Thus the premise and entries cost 16 lines in the first case and 17 in the second.

The terms for the 22 unknowns are free for substitution since their only possible free variable is $z$. Each of the $pd+d$ conjunctions with its universal quantifier costs four lines and the $22d+r$ existential quantifiers cost two lines each. Thus if we solve all six equations in every list the number of lines is
\[
          1+\epsilon+16d+4(pd+d)+2(22d+r)=k.
\]
We can supply a proof of $k+d$ lines by proving the entry with argument $b$ separately in every list. For each list the same solution of the first five equations works for every $n$ (p.~\pageref{tiles:common}). Thus both the sentence and the supplied proof are primitive recursive in $n$. Whenever $n\in X_i$ we can save one line in list $i$.

\subsubsection*{Which lines can we count for $i$?}

Fix a shortest proof and one justification for each line. As in Section~\ref{seq:count}, the tail is what remains after we delete all outer antecedents. In taking shapes we forget terms and variable names but remember which quantifiers are vacuous. Group lines together when their tails have the shape of the same conjunction or of a universal quantification of it. The $p$ conjunctions within each list give the inner groups and the $d$ conjunctions used to form $H_d$ give the outer groups. Mark one 3 and one 9 for each group and one 11 for each existential quantifier of each $F_i$.

For each shape use the evaluation of Lemma~\ref{seq:required}. Making the formula false at any one occurrence makes the sentence false since the path out uses only conjunctions and quantifiers. Follow the failure backwards, mark the line where we stop and count the first inference on the way back to the conclusion.

The inner groups in different lists are distinguished by $B_i$ on the right. Within each list we can count conjunctions down the left side. Stripping off all the initial existential quantifiers of a marked existential shape gives the shape of the full $W_p$ of its list. In an outer group the left conjunct is existential and we can count conjunctions down the right side.

The left conjunct in every group is a nonimplication. So is the right conjunct except in the first outer group. There it has the shape of $R_\epsilon$ and still cannot be marked, since its tail is a universal quantification of a negated equality. This is all we need for the right conjunct in the proof of Lemma~\ref{seq:groups}. If one detachment counts for two marks, we also count the axiom reached by tracing back from its major premise as in Lemma~\ref{seq:groups}. Counting the marks, their uses and these axioms gives $4(pd+d)+2(22d+r)$ lines.

As in Section~\ref{seq:count}, call a line free if it is neither marked nor a counted use. Call a group clean if it has no free lines. The free lines left after compensating for double counts are the remaining lines. We set aside $1+\epsilon$ more lines. Write $Q$ for the shape of a negated equality. First make all equalities true, ignore quantifiers and make every conjunction of the shape of $J$ true. Then each $B_i$ is true, $N$ is false and $J$ is true, so $H_d$ is false. Only 15 and projections from conjunctions of the shape of $J$ can fail. In particular the conjunction in 13 has a universal quantification of an implication as its right conjunct. Thus we can set aside an axiom of shape $Q$, $J\to Q$ or $J\to\forall v\,Q$.

For $\epsilon=1$ use ordinary arithmetic except that every vacuous universal quantification of a negated equality with binder $w$ is false. This commutes with substitution since the binder names do not change. Now $N$ and $\forall v\,N$ are true, whereas $\forall w\,N$ is false. Again $H_d$ is false. We must have a 9 introducing such a universal quantifier. Its premise ends in a negated equality and cannot be marked. Set aside the conclusion too. Neither the axiom nor this 9 is a mark, a counted use of a mark or compensation for a double count.

We show how to divide the remaining lines among the $d$ lists. Write $P_i,V_i$ also for the shapes of the corresponding formulas. As in Section~\ref{seq:recover} collect lines ending in $P_i$ or $V_i$ according to the term $r'$ on the right of $t=r'$. These lines belong to list $i$. In particular we recognize $V_i$ by its last two antecedents. The first of these has shape $t=r'\to B_i$, so 12 cannot have introduced it. Tracing back to an axiom keeps us in the same collection. No line set aside for $R_\epsilon$ belongs to a collection.

We assign the other remaining lines as we need them, using both the inner and the outer groups.
\begin{enumerate}
\item Give a group line to its list. In particular the outer group with left conjunct of the shape of $F_i$ goes to list $i$.
\item For a tail beginning with an existential quantifier strip off all the initial existential quantifiers. If we reach an entry or an inner group use its list. For a double negation or a universal quantifier outside the groups use the list of the entry or group conjunction at the end of the formula under it.
\item For a tail $A\land B$ outside the groups use the list of the entry or group conjunction at the end of $A$ for an axiom and at the end of $B$ for an inference.
\end{enumerate}

Here is the point of the last rule. If both sides of the same conjunction are used, we can give a line to each side even if they belong to different lists.

In detail, suppose $D=A\land B$ occurs separately and at least one of $A,B$ is unmarked. Some remaining inference ends in $D$, even if $D$ is in a group. To see this trace $D$ backwards as long as we are detaching marked minors. All formulas on this trace end in $D$ with only marked antecedents. Rule 9 cannot give such a tail and 12 would give an existential antecedent. If we reach a detachment with an unmarked minor, its major cannot be marked. Indeed the only possible marked major is the 3 for a group with conjunction $D$. Its right conjunct $B$ cannot be marked, as observed above. Yet after detaching $A$ we would have to detach $B$ among the marked minors. Thus the detachment is free, and only axioms were set aside for double counts.

We cannot reach an axiom by these detachments alone. In 3 both sides would be marked. In 1a the first minor would be a mark ending in $D$, hence $A\to(B\to D)$, so that $A$ would have to be marked too, which is impossible. In 1b the second minor would be this mark and the third would be $A$. In 6 we would have to detach a disjunction. In 4, 8, 10 and 13 the first minor cannot be marked. The other axioms have the wrong tail.

If $D$ is outside the groups the starting axiom is also available. So we can use that axiom for the left side and the inference for the right. If $D$ is in a group and either side is an entry of list $i$, this is an inner group of list $i$. We can use the remaining inference for this list.

For 13 we use the axiom for the left side. The right side is a universal quantification of an implication whose two sides have the same shape. It can neither be an entry nor end in one of our conjunctions. For a double negation outside the groups we can always use the starting axiom.

\subsubsection*{Three ways of counting entries}

Fix $i$. From now on consider only the lines assigned to list $i$. Suppose we assigned at most 16 lines to list $i$. We will show that we assigned exactly 16 and that $n\in X_i$. Write $K$ for the number of remaining lines in the collections for $i$. In counting entries we always require different terms on the right of the equalities.

As in Lemma~\ref{seq:classes}, for each of our three classes there must be an application of 9 giving a consequent of shape $P_i$ whose right side takes a value in that class at some assignment. Indeed making such entries false makes $F_i$ false and hence makes $H_d$ false. Each of these applications costs a remaining line in a collection. One application may serve more than one class. Thus $j$ entries on separate lines with distinct right sides cost at least $2j+1$ lines in the collections, counting the entries, their starting axioms and one 9.

We can add one more line if each of the $j$ right sides stays in a single class under all assignments. In that case
\[
                              K\ge2j+2.
\]
Moreover, in case of equality each of the $j$ entries has just two remaining lines in its collection. Indeed if three different applications of 9 are needed then $K\ge2j+3$. Otherwise one 9 serves two classes. Its right side must differ from all $j$, so this 9 and its starting axiom give two lines in another collection.

Finally we can count lines outside the collections. Call an entry \emph{tight} if its collection has only two remaining lines. Of $j$ entries at least $j-(K-2j)$ are tight. Call $U=\forall x\,P'$ a universal premise if $P'$ has shape $P_i$. Each such line costs two lines outside the collections, namely $U$ and the axiom or 9 giving this tail on its trace, as in Section~\ref{seq:finish}.

If there is no universal premise, Lemma~\ref{seq:two} gives only three possibilities for a tight entry. It comes from a conjunction by 4 or 13 or from a double negation by 8. For every different minor premise used this way we have a line ending in this premise assigned to $i$ outside the collections, by the assignment and the trace argument above. In 13 the left side of the conjunction has the shape of the entry. A single conjunction gives at most two entries even if we use both 4 and 13. Indeed its right conjunct in 13 has the form $\forall y\,(A\to B)$ with $A$ of shape $P_i$, so this conjunct cannot itself have shape $P_i$. Also the right conjunct determines $A$.

It is important which lines can give two entries. Their tail must be a conjunction whose left side has shape $P_i$ and whose right side either has shape $P_i$ or has the form $\forall y\,(A\to B)$ just described.

\subsubsection*{Getting past the existential quantifiers}

We will use the following observation twice. Allow at most one remaining line for the outer group of $i$, including any line outside the group assigned by the shape of its conjunction. Allow also at most one remaining line whose tail has one or more existential quantifiers in front of the final $W_p$. We claim that we can recover a copy of $W_p$ with one choice of terms for all the unknowns.

We can remove the existential quantifiers one at a time as in Lemma~\ref{seq:lasttest}. All free lines with a positive existential prefix on the final $W_p$ belong to list $i$ and none was set aside for a double count. The only marks with these tails are the marked instances of 11, one at each depth. Each time we get an instance of the scope on a separate line. Free substitution leaves all the later binders unchanged, so we can compose the substitutions.

How do we get started? In $H_{i+1}=\forall z\,(F_i\land H_i)$ keep the outer quantifier and its variable name $z$. Under it keep only the left conjunct, with its quantifiers and their variable names down to and including the quantifiers on the entries. In each entry keep only the equality $t=r'$ under that quantifier.

Write $C$ for the shape of $F_i\land H_i$. As in Lemma~\ref{seq:required}, make a universal quantification of $C$ false, but only when we have exact agreement in the places we kept. Every leaf of every retained term is a bound variable. Thus free substitution preserves agreement and cannot produce agreement from a different expression. The test makes $H_d$ false, so there must be an application of 9
\[
             \frac{Z\to(A\land B)}{Z\to\forall z\,(A\land B)}
\]
with the specified agreement. In particular $z$ is free in $A$. We want $A$ on a separate line.

If the premise traces to the marked 3, we must have detached $A$, possibly with extra existential quantifiers. Any such quantifier introduced by 12 is vacuous since $A$ also occurs in the consequent. Removing these quantifiers by the argument above gives $A$ itself on a separate line.

Suppose the trace starts at another axiom. As in Lemma~\ref{seq:breaks}, this is the only free axiom in the group. In particular our 9 is the only one introducing a universal quantification of $C$. If $Z$ is marked, the proof of that lemma gives an outside premise of 4, 8, 10 or 13 charged to this group. Indeed in 1b if the second minor is the marked 3, the next antecedent is the left conjunct, which can neither be $Z$ nor be detached as a marked line. For 10 the formula under the quantifier starts with a marked antecedent, so a 9 giving this premise cannot use the marked 3. This holds even for $i=0$ since $R_\epsilon$ cannot have marked shape. Thus we would need a second remaining line.

Suppose $Z$ is unmarked. Then there is no double count in the group, so before the 9 we can only detach marked minors. In 1a we would have to detach the conjunction itself or repeat a line. In 1b the second minor would have to be the marked 3, leaving $Z=A$ contrary to freshness. In 6 the first two minors cannot both be the marked 3. A new 3 requires an unmarked minor. Thus $Z\to(A\land B)$ itself must be 4, 8, 10 or 13. Freshness rules out 4 and 8.

Now make every universal quantification of $C$ or $C\to C$ false. This makes $H_d$ false. Even if we make the step quantifier of 13 false, the axiom still holds. A 9 introducing a universal quantification of $C\to C$ costs a second remaining line, since its premise cannot be marked and its conclusion is assigned to this group. Indeed in a marked 3 the second antecedent is never a conjunction. Thus the offending 9 is the one we found. But in 10 the antecedent has the first forbidden shape, and in 13 its right conjunct has the second. Either way $Z$ is false, a contradiction. This proves the claim.

\subsubsection*{Six entries on separate lines}

We first find six entries with different right sides. We need not yet recover them for a single choice of terms for the unknowns.

Suppose just $j\le5$ different right sides occur in entries on separate lines. Put $K=2j+1+\gamma$, so $\gamma\ge0$. At a common assignment we can read at most $j$ different symbols since the six arguments take distinct values.

Choose the breaks as in Lemma~\ref{seq:breaks}. These are positions $l$ where, given a line of shape $W_l$, we may have to stop before reaching its left conjunct. Put $\eta=1$ if an entry with a nonempty existential prefix occurs separately and put $\eta=0$ otherwise. If $\eta=1$ and group 1 is not clean, leave out positions 0 and 1 and put $\delta=1$. Otherwise keep all 21 positions and put $\delta=0$. With $h$ breaks and $s$ other groups that are not clean among the positions we kept, we can charge
\[
                  t=2h+s
\]
lines besides the $2\eta+\delta$ lines for the existential prefix and the discarded group. Therefore
\[
                   K+t+2\eta+\delta\le16.
\]

We check that these lines were assigned to $i$. The group lines and the lines with existential prefixes belong to $i$ by definition. For a missing left conjunct, removing such a prefix gives a universal quantification of an earlier inner conjunction. The only other charges in the proof of Lemma~\ref{seq:breaks} are for an outside premise of 4, 8, 10 or 13. The relevant side, formula under the double negation or scope ends in the conjunction of the failed group, possibly with marked antecedents. It cannot itself be marked since the only such mark is the 3 whose first antecedent is a nonimplication. In a conjunction use the line assigned to this side as above. For 13 take the left side since substituting 0 for the induction variable preserves its shape. This also checks distinctness for two breaks in the same list. Each side determines its group.

Delete the $h$ break positions. This leaves $h+1$ intervals, some possibly empty. To bound the length of an interval, test at the last clean group, if there is one. As in Section~\ref{seq:recover} this gives us the preceding entries in the interval at a common assignment when $\eta=0$, and at least those at clean positions when $\eta=1$. Indeed at the clean group we get its left conjunct separately. We can continue to the left at every preceding nonbreak, getting the right conjunct too if the group is clean or $\eta=0$. This includes $T_0=W_0$ if we reach it. The numerical test works inside $H_d$ since falsity propagates out through the conjunctions and quantifiers.

Allow $j+1$ positions per interval, one for the test and $j$ for earlier positions. Pay one line for each position after the test. If there is no test, only position 0 can be free of charge. When $\eta=0$ this suffices since the $j+1$ positions just before a test would give too many symbols.

For $\eta=1$ divide the earlier positions in the interval of each test into blocks of six and a remainder. Each has at most $j$ clean positions, counting position 0 as clean. Thus each full block costs at least $6-j$ lines. Except when $\eta=1$, $j=5$ this gives
\[
                 21-2\delta\le j+1+t+j\lfloor t/2\rfloor.
\]
Indeed a full block costs at least two lines and gives at most $j$ extra positions. A break costs two lines and gives $j+2$ positions, counting the break itself.

Here is the least $t$ allowed by this inequality. For example, when $j=3$ and $\delta=0$, taking $t=7$ gives only $4+7+9=20$ positions.
\[
\begin{array}{c|rrrrrr}
 j&0&1&2&3&4&5\\ \hline
 \delta=0&20&13&10&8&6&5\\
 \delta=1&18&12&8&6&6&\text{--}
\end{array}
\]

Whenever $K+t+2\eta+\delta\ge15$ at most one of our 16 lines is left. Thus we can recover $W_p$ by the argument for the existential quantifiers. None of the charges is in the outer group or assigned by its conjunction. None has an existential prefix on the final $W_p$ either. Removing such a prefix from a charged tail gives an entry or an earlier $W_l$.

Suppose $\eta=1$. For $j\le4$ the count with $t\le13-2j-\delta-\gamma$ leaves only $j=2,3$, $\delta=1$, $\gamma=0$, $t=12-2j$. Equality requires $t/2$ breaks since each full block costs at least three lines. Thus the last $j+1$ positions are clean and their symbols are distinct. But $K+t+2\eta+\delta=16$, so we can read all $j+1$ of them from $W_p$, a contradiction.

For $\eta=1$ and $j=5$ each full block needs only one payment. Each break allows seven positions including the break, and each of the other $s$ payments allows at most six. Hence
\[
             21-2\delta\le 6+7h+6s,\qquad 2h+s\le3-\delta-\gamma.
\]
Thus $\delta=\gamma=h=0$ and $s=3$. At least four entries are tight. All five lines outside the collections are accounted for, two with existential tails and three in groups after group 1. There is no universal premise. The two existential tails cannot give tight entries. Each of the three group lines can give at most one, since its left conjunct does not have shape $P_i$.

Thus $\eta=0$, so $\delta=0$. Comparing the first row of bounds with $K+t\le16$ gives
\[
                  14-2j\le t\le15-2j-\gamma.
\]
Thus $K+t\ge15$ and we can read backwards from $W_p$ with the actual terms. There must be a break, or we get all six entries.

Let $u$ be the number of positions after the last break and $v$ the number before the last clean group in the first interval, with $v=0$ if there is none. Thus $v\le j$. Allow $v+1$ positions for the first interval and $j+1$ for each of the next $h-1$ intervals before the last break. Including the $h$ breaks and $s$ other payments gives $21\le u+(v+1)+(h-1)(j+1)+h+s$. Since $t=2h+s$ and $\lfloor t/2\rfloor\le7-j$, we get
\[
   21\le u+v-j+t+j\lfloor t/2\rfloor,\qquad
   u+v\ge(j-2)^2+2+\gamma+(16-K-t).
\]
Among the last $u$ positions each different symbol costs two lines in the collections besides the two extra lines for fixed classes. The last four symbols are distinct and the last six include five different symbols. We have $K\le11$, since $j=5$ requires $t\ge5$. Thus $u\le5$, and $u\le3$ if $K<10$. In the latter case $2u+2\le K$, so $u\le j-1+\gamma$. It follows that $2\le j\le4$ and $v\ge1$.

We claim that if $K+t=16$ no entry is tight. Indeed every remaining line outside the collections was charged, at most two to a group. A universal premise, a double negation of an entry or the relevant side of a conjunction outside the groups in 4 or 13 would require a line assigned by the entry itself. In a group 13 has the wrong right conjunct, so we must project by 4.

By the argument for ordinary groups in Lemma~\ref{seq:third} this costs two lines in the group even with a double count. This excludes group 1 since $v\ge1$ puts it in the first interval. Here the argument works for either projection since neither entry occurs with an existential prefix. In later groups the same argument requires a third line. For an outside premise of 4 or 13 charge the line for the corresponding side as above. In 8 or 10 use the double negation or the scope. If the conjunction itself is under the quantifier in 10, we would have to detach the universal formula to obtain it, as in that lemma.

Thus $K+t=16$ requires $3j\le K=2j+1+\gamma$, giving $j=2$ and $\gamma=1$. Otherwise $K+t=15$, so $K\le9$ by the table. In either case $K<10$ and $u+v\ge(j-2)^2+3$. Hence $u\ge1$. We read $e$ at the end. The first $v$ symbols belong to the other two classes, so their $v$ right sides at the first test must all differ from the right side for $e$. Thus $v<j$. With $u\le j-1+\gamma$ this leaves just
\[
              (j,u,v)=(2,2,1)\quad\text{or}\quad(3,2,2).
\]

If $j=2$, we read $a$ at the beginning and $c,e$ at the end. These are in three different classes. If $j=3$, we have $t=8$ and equality in the count. We need all four breaks, leaving no payments for other groups. The first interval therefore consists of positions 0 through 2 and the second of positions 4 through 7. Testing at 7 gives $e,b,a$ at one assignment. None is in the class of $c$, which we read at the end. This gives four different right sides, a contradiction.

\subsubsection*{Why all six entries must come from one premise}

We now have six entries with different right sides on separate lines. Here $b,c$ will be counts, independent of the letters denoting arguments. Put $c=K-12\ge1$ and let $b$ be the number of lines for $i$ outside the collections after paying for any universal premises. Thus $b+c\le4$. We claim that at most one of the $b$ lines lacks a tail of the kind needed to give two tight entries.

If we have a universal premise then $b\le1$. Otherwise at least $6-c$ of our six entries are tight. If $u$ of the $b$ lines lack the indicated tail, then at most $2(b-u)+u$ tight entries are possible. Thus
\[
                         6+u\le c+2b\le8-c.
\]
Thus $u\le1$, proving the claim.

A line in the outer group or charged to it by the shape of its conjunction lacks such a tail. In the group the left conjunct is existential. In a conjunction outside the group the side used in the charge ends in the outer conjunction. Neither can have the shape required for two entries. Also an existential tail cannot give two entries. Thus we can again recover $W_p$.

Whenever a line of shape $W_j$ occurs with $j\ge2$, both conjuncts under its quantifier occur on separate lines. Otherwise Lemma~\ref{seq:breaks} would give two charges among the $b$ lines for a break at $j$ or for a separate entry with a nonempty existential prefix. Neither line can have the tail required for two entries. In group $j$ the left side has shape $W_{j-1}$, different from $P_i$. An existential prefix, double negation or outside universal quantification is not a conjunction. In a conjunction outside the groups the side used for the break ends in a conjunction, which rules out all the indicated side shapes. Reading back to positions 2 through 7 now gives all six entries with the same choice of terms.

Count again with these six entries. Since their right sides stay in their respective classes, $K\ge14$, so $c\ge2$. Without a universal premise the preceding inequality gives $c\le2$, and with one we have $c+b\le2$. Either way $K=14$ and all six entries are tight. Without a universal premise the $b\le2$ other lines could give at most four of them.

Thus we have exactly one universal premise $U$ and no lines left. All six entries must come from $U$ by 10. The quantifier on an entry cannot bind the variable we instantiate in $U$, since then all six right sides would be identical. Thus the six equalities are instances of one equality. Decoding gives $n\in X_i$.

Thus each list costs at least 16 lines. For each $i$ with $n\notin X_i$ the corresponding list costs at least 17 lines. Since we assigned each line to at most one list, addition gives the desired lower bound.
\end{proof}

\newpage
\subsection{Three consecutive lengths}\label{min:twin}

To tell whether the shortest proof of a sentence has length $k$ we have to answer two questions. Is there a proof of length at most $k$? Is there a proof of length less than $k$? We can search for both proofs. How much freedom do we have in prescribing which searches succeed?

\begin{theorem}\label{min:layer}
Use Kleene's postulates and fix one of the following measures of length and an integer $k$ in the indicated range.
\[
\begin{array}{ll}
 \text{Lines in a proof sequence}& k\ge290\\
 \text{Lines in a proof tree}& k\ge118\\
 \text{Inferences in a proof tree}& k\ge63
\end{array}
\]
For any two computably enumerable sets $X,Y$ we can compute from $n$ a sentence and a proof of length $k+1$ such that the length of a shortest proof is
\[
          \begin{cases}
             k+1& n\notin X\cup Y,\\
             k& n\in X\setminus Y,\\
             k-1& n\in Y.
          \end{cases}
\]
Thus $L_k\setminus L_{k-1}$ is complete among differences of computably enumerable sets under computable many-one reductions.
\end{theorem}

For instance, take $X$ and $Y$ to be the halting sets of two programs. If neither halts, the proof we supply is shortest. If just the first halts, we can save exactly one step. If the second halts, we can save exactly two, whether or not the first halts.

The sets $L_k$ and $L_{k-1}$ are computably enumerable. Our sentence belongs to $L_k\setminus L_{k-1}$ exactly when $n\in X\setminus Y$, giving the required reduction. For sequences apply Theorem~\ref{min:exact} with $d=2$, $k-1$ in place of $k$ and the sets $X\cup Y$ and $Y$. This requires $k-1\ge144\cdot2+1=289$. For trees we can again replace $X$ by $X\cup Y$, so assume $Y\subseteq X$.

\begin{proof}[Proof of Theorem~\ref{min:layer} for trees]
In the proof by cases in Section~\ref{tree:construction} we used one projection from a conjunction. Now we use both projections. Taking the left side will save two steps. Taking the right side will save only one, since we have to put back a missing quantifier. We want the first projection to give a solution for $Y$ and the second a solution for $X$.

\subsubsection*{Two projections}

Take the six equations for $X$ and the six for $Y$ in Lemma~\ref{seq:lem:interpolation}, using the same 22 unknowns for both lists. We need to solve only one system in each short proof. Write $T_X$ for the conjunction of the six equalities $t_i=r_i$ and $T_Y$ for the conjunction of $t'_i=r'_i$. In each list the first and last arguments are $\alpha,\beta$, respectively. Use ten more unknowns $x_i,y_i$ for $2\le i\le6$ and nine more $u,f_2,\ldots,f_5,g_2,\ldots,g_5$. Put
\[
             x_1=t_1,\quad y_1=t'_1,\quad f_1=g_6=u,\qquad f_6=\beta,\qquad g_1=\alpha.
\]
Write $T'_X,T'_Y$ for the conjunctions of $x_i=f_i$ and $y_i=g_i$, respectively. Associate the six equalities to the right in each case.

In the next display $(A,B,C,D)$ means $(A\land B)\land(C\land D)$. Put
\[
\begin{aligned}
 V   &=(t_1=t'_1,\ \beta=\alpha,\ T_X,\ T_Y),\\
 V_i &=(x_i=t'_1,\ f_i=\alpha,\ T_X,\ T'_Y),\\
 V'_i&=(t_1=y_i,\ \beta=g_i,\ T'_X,\ T_Y).
\end{aligned}
\]
Consider one choice of terms for all the unknowns. Suppose $V_i=V$ for all $i$. Then $u=\beta$ and $T'_Y=T_Y$. Thus $(y_i,g_i)=(t'_i,r'_i)$, the terms we want to recover from $V'_i$. Similarly if $V'_i=V$ for all $i$, then $u=\alpha$ and $(x_i,f_i)=(t_i,r_i)$. The shared unknown $u$ makes the two choices incompatible. It also ensures that the pairs $(V_1,V'_1)$ and $(V_6,V'_6)$ are different, since $(u,\alpha)\ne(\beta,u)$.

Write $z_1,\ldots,z_q$ for the $q=22+10+9=41$ unknowns. Take $L\ge3$ in either count. Taking $L=3$ gives $k=118$ for lines and $k=63$ for inferences. Put
\[
\begin{array}{c|cc}
 & J & k\\ \hline
 \text{lines}& L+31&L+33+2q\\
 \text{inferences}& L+19&L+19+q .
\end{array}
\]
Use one fresh variable $w$ for all quantifiers indicated by exponents and put
\[
\begin{aligned}
 R(A)&=(A\land A)\to A,& C_j(A)&=\forall^j R(A),\\
 H_i&=C_J(V_i)\land C_{J-1}(V'_i),& P_i&=\exists^L H_i,\\
 D_1&=P_1,\qquad E_i=P_i\lor D_{i-1},& D_i&=\exists w\,E_i\quad (2\le i\le6).
\end{aligned}
\]
The sentence is
\[
             F_n=\exists z_1\cdots\exists z_q\,(E_6\to C_J(V)).
\]
For the proof we supply take every witness to be 0. Start from $R(V)$ by 4a, use 1a and detachment to put $E_6$ in front, apply 9 a total of $J$ times and introduce the $q$ existential quantifiers by 11 and detachment. This takes $J+3+2q$ lines or $J+1+q$ inferences, giving $k+1$ in the chosen measure.

If $n\in Y$ take a solution for $Y$ with context $G$. Put $y_i=t'_i$, $g_i=r'_i$, $x_i=t_1$ and $f_i=\beta$. This is consistent since $r'_6=\beta$ and $r'_1=\alpha$. Use closed terms for all witnesses. Now $V_i=V$ for all $i$ and $V'_i$ varies only in the equalities $t_1=G(r'_i)$ and $\beta=r'_i$. Use $t_1=G(z)$ and $\beta=z$ in their places with $z$ fresh. This gives one formula $P(z)$ with all six $P_i$ as instances.

Put $B=\exists z\,P(z)$. Use six instances of 11 giving $P_i\to B$, five instances of 6 with two detachments each and four applications of 12 to get $E_6\to B$. Use 4a and $L+1$ applications of 12 to get $B\to C_J(V)$. We can introduce $\exists z$ on the left since the projection keeps only the side independent of $z$. Use 1a and detachment to put $E_6$ in front of this implication, then 1b and two detachments as in Section~\ref{tree:construction}. After introducing all $q$ witnesses we have $q+14$ leaves, $q+13$ detachments and $L+5$ unary steps. This gives length $k-1$.

If $n\in X$ use a solution with context $G$ for $X$, putting $x_i=t_i$, $f_i=r_i$, $y_i=t'_1$ and $g_i=\alpha$. Now $V'_i=V$ for all $i$ and the two varying equalities in $V_i$ are $G(r_i)=t'_1$ and $r_i=\alpha$. Use 4b instead of 4a on $H_i$ with the parameter $z$ in place of $r_i$. Apply 9 once to reach $C_J(V)$ from $C_{J-1}(V)$ on the right. This gives length $k$.

\subsubsection*{The compulsory steps}

Suppose we have a tree of length at most $k$. Here we take shapes as in Appendix~\ref{tree:reverse}. We forget terms, variable names and whether a quantifier is vacuous. Write $A$ for the common shape of $V,V_i,V'_i$ and put
\[
              C_d=\forall^d((A\land A)\to A),\qquad
              H=C_J\land C_{J-1}.
\]
From now on $P_b$ as a shape means $\exists^b H$, regardless of the subscripts on the individual formulas $P_i$. Thus each of our six cases has shape $P=P_L$. Keep the notation $E_i,D_i$ for the disjunctions and their existential quantifications, and $X_j=\exists^j(E_6\to C_J)$.

As in Lemma~\ref{tree:height}, making $X_j$ false forces an 11 with consequent of that shape for each $1\le j\le q$. We claim that some $C_h$ with $1\le h\le J$ is never introduced by 9. Otherwise the $J$ applications of 9 leave room for at most $q+1$ leaves in either count. Indeed with $a$ leaves and $a_1$ unary steps we have $2a-1+a_1$ lines and $a-1+a_1$ inferences.

Look at a 9 introducing $C_1$. Its premise is an implication with an implication as immediate consequent. Going back through 12 and the major premises of detachments, we must reach an axiom of this kind. Each step preserves this property and 9 cannot have given such a formula. This accounts for the only remaining leaf. In particular there is no atomic axiom or 4 projecting $A$ from $A\land A$.

Give every atom value false, ignore quantifiers and make every conjunction of shape $A\land A$ true. Also make every disjunction of shape $E_2$ true. Then $A$ is false, so $C_J$ is false and $F_n$ is false. Postulate 13 still holds by its base case since the right conjunct in its premise is universal. The only possible failure is a 6 displaying $E_2$. Repeating the test with $E_3$ in place of $E_2$ requires a second such leaf, a contradiction.

Now make $C_h$ false in ordinary arithmetic. This cannot interfere with 13 since in an induction step the two sides of the implication have the same shape. For $h=1$ the two sides have shapes $A\land A$ and $A$, and for $h>1$ the scope is universal. As in Section~\ref{tree:count}, $C_d$ for $d\ge h$, $H$, the disjunctions $E_i$ and any quantifications of these shapes are forbidden as lines. Here it suffices that the first conjunct of $H$ is false, even if $h=J$.

Use the tests of Lemma~\ref{tree:need}, with one refinement. In making $D_i$ or $P_b$ true do so only for a vacuous outer quantifier. Substitution preserves vacuity and the corresponding quantifiers in $F_n$ are vacuous. This forces the five 6s for $E_2,\ldots,E_6$ and $L+4$ applications of 12 with vacuous quantifiers, one at each of $P_1,\ldots,P_L,D_2,\ldots,D_5$.

Use the marks, discounts and cost $p$ of Section~\ref{tree:count}. Thus $p$ counts the leaves other than marked 6s and 11s, less the number of applications of 12 at $D_2,\ldots,D_5$. We call the latter applications of 12 guards. Let $f$ count the applications of 12 at $P_1,\ldots,P_L$. We have $a\ge q+9+p$, $a_1\ge f+4\ge L+4$ and
\[
\begin{array}{c|cc}
 \text{lines}& 2p+a_1\le L+16 &p\le6\\
 \text{inferences}& p+a_1\le L+11 &p\le7 .
\end{array}
\]
The proof of Lemma~\ref{tree:zero} gives $p\ge0$. Hence $f\le L+12<6L$. By Lemma~\ref{tree:two} we have $p\ge3$. We check the shape comparisons for the small costs below.

Suppose $f\ge2L$. Let $s$ count the applications of 12 at $D_2,\ldots,D_5$ beyond the four required ones. These are the extra discounts. Each adds one to the lower bounds on both $a$ and $a_1$. Thus
\[
  2p+3s+f\le L+12\quad\text{for lines},\qquad
  p+2s+f\le L+7\quad\text{for inferences}.
\]
Since $L\ge3$ and $p\ge3$, we have $s\le1$. For $s=1$ only the line count is possible, with $p=3$ and $f\le L+3$. For $s=0$, Lemma~\ref{tree:threecost} gives $p\ge4$, so $p=4$ and $f\le L+4$. In both cases $p=4-s$ and $f<3L$. This is the first row of the table under \emph{Can we use every level twice?} in Section~\ref{tree:cheap}. There we excluded each row for all $L\ge1$. Thus $f<2L$, so at some $P_e$ the application of 12 is unique.

We split the proof according to the cost $p$. For $p\le5$ we can determine the form of the tree. For $p\ge6$ we know very little about the binary inferences, but $2p+a_1\le L+16$ for lines and $p+a_1\le L+11$ for inferences leave at most one unary step beyond the $L+4$ required.

\subsubsection*{At most one more unary step}

Suppose $p\ge6$. Take the set of all terms as the domain. For example, adding terms $u,v$ gives the term $u+v$. Interpret $S$ and $\cdot$ similarly. Test equality by comparing numerical values, assigning 0 to any variables in the terms. We evaluate the proof at the assignment sending every variable to the term 0. At this assignment induction holds by its base case alone. At most one inference will require us to vary the assignment.

For a formula $B$ at a given assignment record its shape and the two terms at each equality, evaluating the terms themselves instead of taking their numerical values. In going under a quantifier set its variable to the term 0. Thus a bound occurrence contributes 0 and the names on quantifiers are immaterial. This record commutes with free substitution by induction on $B$. At a quantifier binding a different variable, that variable cannot occur in the inserted term if any substitution takes place in the scope.

Let $T$ be the existential formula introduced as antecedent by the unique 12 at $P_e$. For a set of assignments to be specified let $\mathcal S$ be the set of records of $T$ at these assignments. Give an existential formula of shape $P_e$ an additional way to be true. Declare it true whenever its record is outside $\mathcal S$. This preserves 11. At the indicated assignments $T$ itself has a record in $\mathcal S$, so this change cannot invalidate the 12 introducing $T$. None of the other applications of 12 has this shape.

In each test we will make $C_J(V)$ false at every assignment. We do so by restricting universal truth, which preserves 10. If the proof holds at zero, the outer existential quantifiers give a single choice of the 41 terms and $E_6$ must be false. Thus all six cases are false. In particular the records of their subformulas with $e$ remaining existential quantifiers all belong to $\mathcal S$, since otherwise the additional way of making such a formula true applies. These subformulas display all six pairs $(V_i,V'_i)$ for the same choice of terms.

Suppose first that we have only the $L+4$ required unary steps or that the extra step is a 9 introducing $C_J$. Use only the zero assignment in forming $\mathcal S$, and declare every universal of shape $C_{J-1}$ false. Then $C_J(V)$ is false as required. All the required applications of 12 preserve truth at zero since they are vacuous. In the possible extra 9 the immediate consequent of its premise is false, so its antecedent is false at zero. Thus the proof holds at zero. But $\mathcal S$ contains just one record and the first and last pairs are different. This excludes the case. In particular $p\ge6$ is impossible for lines and for trees of fewer than $k$ inferences.

It remains to consider a single extra unary step of another kind. Let $v$ be its binder. Form $\mathcal S$ by varying $v$ over all terms and keeping all other variables 0. Make a universal formula false if either
\begin{enumerate}
\item its record is that of $C_J(V)$ at some assignment, or
\item its immediate scope is an implication with sides of the same shape.
\end{enumerate}
The second restriction makes the induction step in 13 false at every assignment. Thus the subtree giving the premise of our extra step holds at all the assignments used to form $\mathcal S$. If the step is 12, or is a 9 introducing a universal unaffected by the restrictions, we get its conclusion at zero by varying $v$ in the premise and using the variable condition. The rest of the proof holds at zero.

The one difficulty is a 9 introducing a formula affected by the second restriction. Write its premise as $B\to D(v)$. If $B$ is false at zero there is no difficulty. Otherwise $D(v)$ holds for every term assigned to $v$ with the other variables 0. Restore ordinary universal truth just at the shape of $\forall v\,D(v)$. This changes no subformula of $D(v)$ or $D(v)$ itself since all have smaller shape. Thus the consequent of this 9 is now true at zero, whatever happens to $B$. Check the proof again only at zero. All instances of 13 hold there by their base case, and we have just checked the only 9.

In either case we have proved $F_n$ true at zero. Take the common choice of terms furnished by the outer quantifiers. Each $H_i$ is false and its second conjunct is true. Indeed $R(V'_i)$ is a tautology and none of the $J-1$ universal quantifiers above it is affected by either restriction.

Only the first restriction can make $C_J(V_i)$ false. Thus its record agrees with that of $C_J(V)$ for some assignment which may depend on $i$. We get $f_i=\beta$ for every $i$, so $g_6=u=\beta$ and $g_1=\alpha$. To read the whole list $T'_Y$ as $T_Y$ we need just the assignment for $i=1$.

Where do we read the pair $(y_i,g_i)$? Take the right sides of the first two equalities in the consequent of $R(V'_i)$. Read the same two positions in the record of $T$. As only $v$ varies, they are two contexts $M(v),N(v)$ evaluated at the same term. We have all six pairs in $\mathcal S$. The two arguments $\alpha,\beta$ force $N(v)=v$ by Lemma~\ref{instances}, so $M(g_i)=y_i$ for every $i$. This gives a solution for $Y$. It proves more than required in this case, since $Y\subseteq X$.

\subsubsection*{Cost at most five}

Suppose now $p\le5$. We give the changes to the proof in Appendix~\ref{tree:reverse}. In $C_d$ the formula under the quantifiers is now $(A\land A)\to A$, and in $H$ both conjuncts are universally quantified. We never have to decide how to prove $R(A)$ at the bottom of $C_d$. In removing applications of 9 from $C_d$ with $d\ge h$ we must stop at or above $h$. In particular each of the possible endings $C_d$ still begins with a universal quantifier.

In Lemma~\ref{tree:zero} use the same $K$, taking the alternatives $Z$ to be $P_b$ with $b>0$ or $C_d$ with $d\ge h$. Both tests for $K$ still hold. The only implicational antecedents in $K$ are $P\to Y$ and $X_0$, and the comparison between the minors of two marked 6s uses only that $P$ is existential and $D_{i-1}$ is nonimplicational. Neither test uses the sides of $H$. Thus we get the same nonnegativity and the same restrictions at cost one.

In the proof of Lemma~\ref{tree:two} consider $P_b\to C_d$ at cost one before any discount. Removing final unary steps, the only possible conjunctive antecedent is $H$. Postulate 13 cannot give this implication since the right conjunct of $H$ has at least two universal quantifiers before reaching an implication. Now either projection in 4 is possible. We still need all $b$ applications of 12, but the height on the right can start at $J-1$ as well as at $J$. In particular the two branches of a marked 6 in the proof of the lemma still require all $L$ levels apiece.

The same two projections are possible in the first row of the induction in Lemma~\ref{tree:threecost}. There $b=0$ after removing final unary steps, so either projection gives the required bound. In the argument excluding the three rows in Section~\ref{tree:cheap}, consider the two detachments from 1b. A projection from $H$ now gives $C_J$ or $C_{J-1}$. Neither is an implication and when the projection is used to get $P\to T$, a universal $T$ has already been excluded.

In Section~\ref{tree:path} make $C_h$ false and $P_e$ true. As before all invalid lines lie on the path from the unique 12 at $P_e$ to the root. The exclusion of a spine starting with a marked 6 uses only the truth of $E_i$ and $D_i$. Use the enlarged list of postulates in Section~\ref{tree:path} and minimize over the same targets $X_j$ with $j>0$ and $G\to C_d$ with $G=E_6$ or $D_6$ and $h\le d\le J$. The simplification of a minimum proof uses only the shapes of implications. In Lemmas~\ref{tree:active} and~\ref{tree:minor} the comparison at an antecedent $\exists^s H$ now allows the two projections just described. Neither can give an ending among the targets after the exceptional 12, since the antecedent then starts with an existential quantifier over $H$. Nor can 10 expose the bottom of a separate $C_d$ with $d\ge h$, since this line is forbidden.

In Sections~\ref{tree:finalspine} and~\ref{tree:more}, $C_d$ is still universally quantified and cannot be an induction step. Thus the exclusions of 8, 13 and three or more detachments from 1b are unchanged.

For the five comparisons following \eqref{tree:pair} we need one more check where comparisons 1 and 3 meet. The active implication $W$ of cost one cannot be the bottom $(A\land A)\to A$ of any $C_d$. Its antecedent begins with an existential quantifier, whereas $A\land A$ is a conjunction. So an active first minor of cost two is still incompatible with a dormant second minor of cost two. A discount in comparison 3 is excluded as before, since both branches would have to pass through level $e$. Neither projection can give $P_b$ in comparison 4 or an implication in comparison 5. Hence both minors cost two and we get the same $E_6\to P_b$ construction and the lift of an active $P_b\to C_d$ of cost one, with $e\le b\le L+1$.

Only the last conclusion about $d$ changes. The projection gives height $J$ or $J-1$. In the second case one 9 is needed, either on the projection branch or after the two detachments from 1b. If $h=J$ this second case is impossible.

Thus the cost is five. The last simplification in Section~\ref{tree:recover} is still impossible. The only repeated minor shape is $P\to P_b$, and the additional 9 creates no new detachment. We can therefore count in the original tree.

Write $\epsilon=0$ for the first projection and $\epsilon=1$ for the second. Start at $X_q$ and remove the final detachments from marked 11s. At $X_j$ suppose the marked 11 has $s$ applications of 12 on its antecedent. The minor then has shape $X_{j-1+s}$. Thus if $t$ is the sum of these $s$ we remove $q+t$ leaves and $t$ unary steps before reaching $X_0$. There remain 14 leaves and
\[
             4+6(L+1-b)+b+\epsilon
                 =L+5+5(L+1-b)+\epsilon
\]
unary steps. These count the four guards, the prefixes on the six uses of 11, the prefix on the projection and the possible 9. Hence the excess over $k-1$ is
\[
               5(L+1-b)+\epsilon+
                    \begin{cases}
                     3t&\text{for lines},\\
                     2t&\text{for inferences}.
                    \end{cases}
\]
This leaves only $t=0$ and $b=L+1$.

The $q$ outer uses of 11 now give one simultaneous choice of terms for all the unknowns as in Section~\ref{tree:recover}. In the proof by cases we get six instances of the same formula from the six uses of 11 with consequent $B=\exists z\,P(z)$, with no 12 on their antecedents. We may set all remaining parameters equal to 0. Reading a term in an equality of $P(z)$ therefore gives a context in the six instances. Indeed the substitution is free and no intervening quantifier can bind an occurrence needed for the substitution. All the quantifiers within the six instances are vacuous.

The conjunct used in the projection is independent of $z$ by the side condition on 12. In the second projection the extra quantifier supplied by 9 is vacuous since it occurs in $C_J(V)$. Thus it cannot hide an occurrence of $z$, even if 9 precedes the application of 12 binding $z$.

For the first projection it follows that $V_i=V$ for every $i$. Hence $T'_Y=T_Y$ and the pairs $(y_i,g_i)$ are instances of a single pair of terms. By Lemma~\ref{instances} this gives $n\in Y$. For the second projection we have $V'_i=V$ for every $i$. Hence $T'_X=T_X$ and the pairs $(x_i,f_i)$ give $n\in X$. The length in each case is $k-1+\epsilon$.

Combining the two ranges of $p$, any tree of length at most $k$ gives $n\in X$. No tree has length less than $k-1$ and a tree of length $k-1$ gives $n\in Y$. This proves the theorem.
\end{proof}

\subsection{A larger saving}\label{min:larger}

What if we want to save many more steps when the second program halts? We can prescribe an interval for the third length. Its width depends only on the difference between $k$ and the upper end of the interval.

\begin{theorem}\label{min:interval}
Use the notation and hypotheses of Theorem~\ref{min:layer}. Take an integer $r<k$ and put $\delta=k-r$. Write $m(d)$ for the lower bound on $k$ in Theorem~\ref{min:exact} for the measure of length we chose.

If $r\ge m(\delta+1)$ we can make the shortest length $r$ on $Y$, keeping $k$ on $X\setminus Y$ and $k+1$ outside $X\cup Y$.

For sequences put $\beta=7$ and for trees put $\beta=93$. Let
\[
          a=1553+\left\lceil\sqrt{1800(\delta+450+\beta)}\right\rceil.
\]
If $r\ge a+231$ for sequences or $r\ge a+102$ for trees, we can replace $k-1$ on $Y$ by a length between $r-a-\beta$ and $r$, inclusive, again leaving the other two lengths unchanged.
\end{theorem}

To get $r$ exactly use Theorem~\ref{min:exact} with starting length $r$ and $\delta+1$ sets, one copy of $X\cup Y$ and $\delta$ copies of $Y$. The proof supplied has length $r+\delta+1=k+1$. We save one step on $X\setminus Y$ and all $\delta+1$ steps on $Y$.

For the interval we start with trees on p.~\pageref{min:trees} and turn to sequences on p.~\pageref{min:sequence}. There are two ways to shorten the proof we supply. In one we use the six equations for $X$. In the other we prove a sentence $G$ for $Y$ and put a long string of vacuous quantifiers on it. We will see that introducing these quantifiers cannot help us obtain the lists in $G$.

Put $M=\delta+a+\beta$. Take $E$ in Appendix~\ref{sk:appendix} complete among computably enumerable sets under computable many-one reductions. Given $n$, compute $t$ with $n\in Y$ if and only if $t\in E$, and take $G=F_t$ in \eqref{sk:test}. Use the second row of the last table in Section~\ref{sk:factor}, which requires only \eqref{sk:budget}, with $a$ in place of the short bound $k$ and $M$ in place of $j$. Indeed $a\ge 2453$ and
\[
 M\le 2a-2453+\frac{(a-2453)^2}{1800}
 \quad\Longleftrightarrow\quad
 (a-1553)^2\ge1800(\delta+450+\beta).
\]
This explains our choice of $a$. If $n\in Y$, we have a tree for $G$ with at most $a$ lines.

How will we recognize that $n\in Y$? We will use the test of Section~\ref{sk:labels} on the whole proof. If it gives us the truth of $G$ at every height with \eqref{sk:budget} for $j=M$, the counting argument of Section~\ref{sk:factor} gives $n\in Y$.

How do we get \eqref{sk:budget} with $j=M$ from a proof of length at most $k$? In the part of the argument dealing with $Y$ we will find at least $r-a-\beta$ applications of 9 introducing a vacuous quantifier on a formula of shape $\forall^iG$, where $i$ may be zero. No $\forall^{i+1}G$ has the form $B_h$ of Section~\ref{sk:labels} since the consequent in $G$ is a negation. Also we need not vary the variable of such a 9 to check its premise, since the variable is free in neither side of the implication. Thus we can omit all these applications of 9 in counting both the marks and the names. We are left with at most
\[
                  k+1-(r-a-\beta)=M+1
\]
axiom lines and unary inferences together, just as required in Section~\ref{sk:labels}.

As in Section~\ref{tree:count}, to take shapes replace atoms by $o$ and forget the variable names and whether a quantifier is vacuous.

\subsubsection*{A prescribed interval for trees}\label{min:trees}
\pdfbookmark[3]{A prescribed interval for trees}{min-band-trees}

\begin{proof}[Proof of Theorem~\ref{min:interval} for trees]
In the proof by cases of Section~\ref{tree:construction} we can replace $C$ throughout by any sentence. We use $W$ below, so each case is $P(t_i,r_i)=\exists^L((t_i=r_i)\land W)$.

We will use three features of $G$. It is an implication with negated consequent, it contains only $\neg,\to,\forall$ besides equalities and no two consecutive universal quantifiers have an atom as their joint scope. Indeed the only universal quantification of an atom is $\forall v_0\,(v_0=v_0)$, which occurs immediately inside a negation.

Put $s=r-a-102$ and
\[
 C_j=\forall^{j-1}\forall a\,(a+0=a),\quad H=\forall^{9+s}G,\quad
 D=\neg\neg(H\to C_d),\quad B=D\to C_d,\quad W=\forall^{35}B.
\]
In $C_j$ the letter $a$ denotes the variable of postulate 18, independent of the integer $a$ in Theorem~\ref{min:interval}. We choose $d$ below. Thus $B$ says that either $H$ or $C_d$ holds. We have written it this way so that $D\to(H\to C_d)$ is an instance of 8.

Use $w$ for all quantifiers indicated by exponents. Add three unused unknowns to give 25 in all and take
\[
\begin{array}{c|ccc}
 &L&d&J\\ \hline
 \text{lines}&k-82&k-89&L+30\\
 \text{inferences}&k-43&k-61&L+18 .
\end{array}
\]
We use $d$ in the proof we supply. We need the last column only when we return to the original sentence with $C=C_J$.

From postulate~18 and 1a we get $D\to(a+0=a)$ by detachment. Applying rule~9 a total of $d$ times gives $B$. Let $E'_6$ be $E_6$ with all witnesses 0. By 1a and detachment we get $E'_6\to B$. Apply~rule~9 another 35 times to get $E'_6\to W$, then introduce the 25 existential quantifiers. This takes $d+90$ lines and $d+62$ inferences. Either row of the table gives length $k+1$.

If $n\in X$ the proof by cases takes $L+82$ lines and $L+43$ inferences, saving one step. If $n\in Y$, prove $G$ and get $D\to G$ by 1a and detachment. Apply 9 a total of $9+s$ times to get $D\to H$. With $D\to(H\to C_d)$ from 8, use 1b and two detachments to get $B$. Finish as before with $E_6$ and the witnesses 0. The number of lines is at most
\[
                       a+2+(9+s)+4+2+35+50=r.
\]

\subsubsection*{Finding a quantifier we can change}

Fix a proof tree of length at most $k$. Call a universal shape used if the proof introduces it by 9 or instantiates it by 10. Fix one justification per leaf.

We claim that some shape in the following two lists is unused.
\[
              \forall^h o\quad(2\le h\le d),\qquad
              \forall^h B\quad(2\le h\le35).
\]
Let $e,f$ count the leaves justified by 11 and all other leaves, respectively, and let $u,v$ count the applications of 9 and 12. We have $e\ge25$ by the first part of Lemma~\ref{tree:height}. The counts for lines and inferences are
\[
                2(e+f)-1+u+v,\qquad e+f-1+u+v.
\]
Thus $2f+u+v\le d+40$ for lines and $f+u+v\le d+37$ for inferences.

Suppose all $d+33$ shapes are used. They are distinct and different from $\forall^hG$ for $2\le h\le9$, since $G$ and $B$ are implications and $B$ properly contains $G$. Since $f+u\le d+40$, at most seven more shapes can be used. Also $v\le7$. Thus at least one of the eight indicated heights in $H$ is unused. Make the shape at this height false. Also make true a shape $\exists^b(o\land W)$, $1\le b\le L$, never introduced on the left by 12. Then $H$ is false and $E_6$ true.

Now make false any one shape in the two lists, this time allowing $h=1$ also. This makes $W$ false, so the final sentence is false. As in Section~\ref{tree:count}, only a 9 introducing the shape just made false can fail. Even for $h=1$ the step quantifier in 13 is unaffected since $D$ and $C_d$ have different shapes. Thus all $d+35$ heights are introduced by 9. Substitution in the two counts gives $f\le2$.

Give an implication weight one if its immediate consequent is an atom or an implication. Give all other formulas weight zero. In a tree, the weight of the conclusion plus the number of applications of 9 to implications of weight one is at most the sum of the leaf weights. Indeed 12 preserves weight, 9 loses just what we count and at a detachment the conclusion has weight at most that of the major premise. The first height in each list costs one unit. This requires two leaves of weight one. Neither is an 11, so there is no atomic leaf.

Set all atoms false, keep the unused height of $H$ false and otherwise ignore quantifiers. This makes $W$ false. As in Lemma~\ref{tree:height} make a disjunction of shape $E_i$ true, for any one $i=2,3,4$. Then $E_6$ is true. Only an axiom 6 at the chosen shape can fail. In particular 13 holds by its base premise, and no axiom 18 through 21 occurs. Thus we need three leaves besides the 11s, a contradiction.

\subsubsection*{Returning to Section~\ref{tree:construction}}

We can replace all occurrences of an unused shape in the two lists by any closed formula without changing either count. The replacement commutes with substitution and preserves the conditions on free variables and substitution, since substitution preserves shape and the replacement can only remove free variables. In 13 the displayed universal quantifier has an implication as scope, which is why we started the lists at $h=2$.

If $\forall^h B$ is unused, replace it by $C_{J-35+h}$. This gives precisely the sentence in Section~\ref{tree:construction} with $C=C_J$. We check below that this forces length $k$ and $n\in X$.

Suppose then that each of the 34 shapes $\forall^hB$, $2\le h\le35$, is used. We have $v<L$. Indeed $v\ge L$ would leave $2f+u\le33$ for lines or $f+u\le19$ for inferences, since $e\ge25$. Neither allows 34 applications of 9 and 10 together. Fix a shape $\exists^b(o\land W)$, $1\le b\le L$, never introduced on the left by 12. We also have an unused $\forall^h o$ with $2\le h\le d$.

\subsubsection*{The test for membership in $Y$}

For each $1\le j\le9+s$ some 9 must introduce the shape $\forall^jG$ with a vacuous outer quantifier. To see this, make the unused $\forall^h o$ false, make $\exists^b(o\land W)$ true and make the shape $\forall^jG$ false whenever the outer quantifier is vacuous. Then $H$ and both copies of $C_d$ are false, so $W$ is false and $E_6$ true. The only possible failure is the indicated 9. This includes $j=1$, since $G$ is closed. The step quantifier in 13 is unaffected. The two sides of the implication in its scope have the same shape, whereas in $G$ they start with a quantifier and a negation. In particular the proof costs at least $s+9=r-a-93$.

Now use the test of Section~\ref{sk:labels}. Keep $\forall^h o$ false and $\exists^b(o\land W)$ true. This is allowed since neither shape is introduced by its rule. An instance of 10 with the false universal as antecedent or of 11 with the true existential as consequent is true automatically. The step quantifier of 13 has implication scope, so the same induction argument still applies.

The proof therefore gives a true sentence. Every case is true because of the chosen existential shape. Hence $W$ is true for some choice of the outer witnesses. Thus $B$ is true. Since $C_d$ is false, $H$ is true and so is $G$. Neither change of truth value affects any part of $G$. Omitting the $s+9$ applications of 9 just found gives \eqref{sk:budget} with $j=M$, as explained at the start of this section. Hence $n\in Y$.

\subsubsection*{Checking the counts in Appendix~\ref{tree:reverse}}

It remains to consider the proof of the original sentence with $C=C_J$. In both cases Lemma~\ref{tree:height} applies. Indeed introducing all $J$ heights by 9 would leave room for at most 26 leaves, only one besides the 25 required instances of 11. The cost is nonnegative by Lemma~\ref{tree:zero}.

For lines, \eqref{tree:countf} gives at most $L+11<2L$ applications of 12 introducing $P_b$ with $1\le b\le L$. Thus some level is introduced just once. The proof from Section~\ref{tree:path} through Section~\ref{tree:recover} applies unchanged, giving a solution and exactly $L+82$ lines.

For inferences let $u$ count the unary steps. We claim $u\ge L+5$. Otherwise we have just the $L$ required levels and the four guards of Lemma~\ref{tree:need}. As in Section~\ref{tree:inferences} each of these applications of 12 must introduce a vacuous quantifier, since in forcing the step we can require vacuity. Give every variable the value zero and choose $c$ from the two values $1,13$ of $\alpha,\beta$ so that it differs from the value of the right side of the equality in the unique introduction of $P_L$.

Keep the missing universal height of Lemma~\ref{tree:height} false. In addition make $P_L$ true whenever its entire prefix of $L$ quantifiers is vacuous and the right side has value $c$. This commutes with substitution. At the zero assignment the extra test fails at the unique introduction of $P_L$, and every other 12 preserves truth there by vacuity. Thus every line is true at zero. But one of the two fixed right sides has value $c$ for every choice of witnesses, making $E_6$ true and the conclusion false.

Hence a proof with $i\le k$ inferences has
\[
                         2i+1-u\le 2k+1-(L+5)=L+82
\]
lines. We already have the missing height, so the same line count argument applies. Again we obtain a solution and exactly $L+82$ lines, forcing $i=k$. In either count the solution gives $n\in X$, as required.
\end{proof}

\subsubsection*{A prescribed interval for sequences}\label{min:sequence}
\pdfbookmark[3]{A prescribed interval for sequences}{min-band-sequences}

\begin{proof}[Proof of Theorem~\ref{min:interval} for sequences]
The proof for trees gave us a way to bypass the proof by cases. For sequences we will simply take a disjunction. We use the left disjunct for $X$ and the right one for $Y$. The difficulty is that a short proof of a disjunction need not give a proof of either disjunct.

Write $k=219+2q+\epsilon$ with $\epsilon=0$ or 1. Use Section~\ref{seq:construction} for $X$ with $q$ unknowns, adding unused ones as before. Here $k\ge2400$, so $q\ge25$. As in Section~\ref{seq:construction} write $j$ for entry $P_j$. Put 1 in position zero and use $1,2,3,4,5,6$ cyclically in positions 1 through $p=50$. Put a vacuous universal quantifier on each of the $p$ conjunctions. Denote the resulting sentence $\exists z_1\cdots\exists z_q\,W_p$ by $F$.

Use $G$ chosen with $\beta=7$. Put
\[
         J=r-a-7,\qquad Z=\forall^JG,\qquad H=F\lor Z,\qquad T=\forall^\epsilon H,
\]
using $w$ for all these quantifiers. This is where we use $r\ge a+231$, which gives $J\ge224$. If $n\in X$ we can prove $F$ in $17+4p+2q$ lines. Use $F\to H$ from 5a, apply 9 if $\epsilon=1$ and detach $F$. This takes $k$ lines in all. Using the first five equations we can always give a proof in $k+1$ lines.

If $n\in Y$, prove $G$ in at most $a$ lines. To get $Z$ take a closed instance $E_0$ of 1a, put it in front of $G$ by 1a and detachment, apply 9 successively $J$ times and detach $E_0$. This costs $J+4$ more lines. Finish as before with 5b in place of 5a, for a total of at most $a+J+7=r$ lines.

\subsubsection*{What if every height is used?}

Take a shortest proof with at most $k$ lines and fix a justification for each line. First suppose that for every $2\le h\le J$ the shape $\forall^hG$ is introduced by 9 or instantiated by 10.

We claim that one of the outermost $q-1$ existential shapes of $F$ is missing in 11. Otherwise we have $q-1$ axioms 11 whose antecedents start with an existential quantifier. We also have at least $q-1$ detachments. To see this, follow each of the axioms forward until it is used in a detachment. Every line except the last is used. Rules 9 and 12 preserve the property of being an implication with a nonimplicational antecedent. Two paths therefore cannot meet, since two such implications cannot be detached from each other. The $J-1$ heights use instances of 10 or applications of 9, all different from these 11s and detachments. We have at least
\[
                    2(q-1)+J-1\ge2q+221>k
\]
lines since $J\ge224$, a contradiction.

Make the missing existential shape false. Also make the shape $\forall^h G$ false whenever its outer quantifier is vacuous, for any one $1\le h\le J$. Again we may include $h=1$ since $G$ is closed and its two sides have different shapes. This makes both disjuncts false. Only a 9 introducing this shape with a vacuous outer quantifier can fail. Thus we need at least $J=r-a-7$ lines.

Now apply the test of Section~\ref{sk:labels}, keeping the missing existential shape false. No 11 introduces this shape, and a 12 putting it on the left gives a true implication. Thus every line still holds. Since $F$ is false, $Z$ is true. There are no existential quantifiers in $G$, so we have the truth of $G$ with the original test. As for trees, we can omit the $J$ vacuous applications of 9 just found. This gives \eqref{sk:budget} with $j=M$. Hence $n\in Y$.

\subsubsection*{Making the right disjunct false}

It remains to handle a proof missing a height in both 9 and 10. Replace this shape throughout by $\neg\neg\neg(0=0)$. This preserves length and leaves $F$ unchanged since $F$ has no two consecutive universal quantifiers. We will prove that the length is exactly $k$ and $n\in X$.

Keep the notation $Z,H,T$ for the new formulas. Now $Z$ is false, even in the evaluation in Section~\ref{seq:count} used to force an axiom with tail of shape $Q$, the shape of a negated equality. Take a shortest proof of the new $T$ and fix one justification for each line.

\subsubsection*{How many lines can we spend on the disjunction?}

Use the shapes of Section~\ref{seq:count}, remembering vacuity. Make the marks for $F$ and count their uses as in that appendix, starting at $T$. All the tests making $F$ false still make $T$ false. After the corrections for double counts and the axiom with tail of shape $Q$, at most $k-2(2p+q)-1=18+\epsilon$ lines remain.

Of these reserve $2+\epsilon$ with tail a disjunction or a universal quantification of a disjunction. Indeed making the shape of $H$ false forces a 5 introducing this shape, and if $\epsilon=1$ making the shape of $T$ false forces a 9 introducing it. For one more line trace $T$ back to an axiom as in Section~\ref{seq:count}. If the axiom is not a 5 take this axiom. If it is a 5 take the detachment of its antecedent, possibly with an existential prefix. This detachment has a nonimplicational minor and an unmarked major.

More generally, consider lines whose tails contain a disjunction anywhere. All such lines are remaining lines except possibly detachments with an implicational minor whose tail contains no disjunction. Indeed neither the tail nor the immediate consequent of a mark contains a disjunction, and no correction for a double count has such a tail.

Why did we take $p=50$? Reserving $2+\epsilon$ of the $18+\epsilon$ lines leaves at most 16. Suppose we have $h$ entries on separate lines with distinct right sides. Their collections use at least $2h$ lines. By Lemma~\ref{seq:classes} a 9 introducing a formula of shape $P$ costs one more, as in \eqref{seq:ordinary}. Here $P$ is the common shape of the entries $P(t,r)$ of Section~\ref{seq:construction}. All these lines have tails of shape $P$ or $Q$. By Lemma~\ref{seq:groups} at most $15-2h$ groups can fail to be clean.

Suppose $0\le h<6$. We can fit $16-2h$ disjoint blocks of $h+2$ consecutive positions in our list since
\[
                 (16-2h)(h+2)=50-2(h-3)^2.
\]
At most $15-2h$ groups fail to be clean, so one of these blocks is clean throughout. Apply the test of Section~\ref{seq:recover} at its last position. The marked 3 there gives the preceding left side separately. Reading it back through the other $h+1$ groups gives $h+1$ separate entries with distinct right sides, since their values at one assignment correspond to $h+1$ consecutive symbols in our cycle. Starting with $h=0$ we obtain six such entries.

Now apply the proof of Lemma~\ref{seq:higher} with all the conjunctions universally quantified. The argument uses only the collections, conjunctions and double negations, so none of the lines reserved above can help. Without a universal premise at least five of the six entries would cost three lines each, and the sixth at least two, giving 17 lines. Hence a universal premise $U$ with body of shape $P$ occurs separately.

As in Section~\ref{seq:finish}, the six entries and their six axioms, two lines with tail $U$ and a 9 introducing a formula of shape $P$ account for 15 lines. None of their tails contains a disjunction. Thus among the remaining lines at most $3+\epsilon$ have a disjunction anywhere in the tail.

\subsubsection*{Recovering the left disjunct}

Call a formula $A$ expensive if it is nonimplicational or its tail contains a disjunction. Among lines whose tails contain a disjunction, count one for each of the following.
\begin{enumerate}
\item An axiom other than 5.
\item An application of 12, or a 9 whose new quantified formula has a body other than a disjunction.
\item A detachment with expensive minor.
\end{enumerate}
All these are remaining lines. The forced 5 and the $\epsilon$ forced applications of 9 are excluded. Of the $3+\epsilon$ possible lines this leaves at most two.

Follow the trace of $T$ again, starting at its initial axiom $A_0$. The tails on this trace are $H$ or $T$. Suppose first that $A_0$ is not a 5. This costs one. There is no 12 on the trace, since both the 12 and the detachment of the resulting existential antecedent would count. A 9 can only put the outer quantifier on $H$. In 6 the first two minors both have a disjunction in their tails, so both detachments would count.

Here is a useful observation for the remaining cases. Suppose a detachment on the trace costs the second line. Look at all earlier lines whose tails contain a disjunction. When the tail is itself a disjunction or a universal quantification of one, consider only those for which both disjuncts are nonimplicational. We claim that each line under consideration is an implication with an expensive first antecedent, with the possible exception of $A_0$ itself in case 1b.

Indeed this holds for 5 by the restriction on the disjuncts. The only other possible axiom is $A_0$. In 1a its first antecedent has a disjunction in its tail, and in 4, 8, 10 and 13 it is nonimplicational. No other case besides 1b is possible. Rule 9 can only quantify a disjunction and preserves the antecedent. No 12 is available. In detachment the major is also under consideration, and the minor cannot be expensive. Thus the major must be $A_0$ in case 1b. After this first detachment the next antecedent is $A\to(B\to C)$ with a disjunction in its tail. This proves the claim by induction on the lines.

For 4, 8, 10 and 13 the first detachment counts. Its minor is a conjunction, a double negation or a universal formula containing a disjunction. In 10, if the scope is a disjunction its sides are nonimplicational since substitution gives $H$. Thus the minor contradicts the claim. In 1a the first detachment counts, so by the claim the minor $A$ is an implication. Detaching the next antecedent would repeat $A$, and a 9 before this detachment would quantify an implication. In 1b detaching $A\to(B\to C)$ counts. This minor is shorter than $A_0$, so the claim makes $A$ expensive. Its detachment would count again.

Consequently $A_0$ is a 5. In 5b the minor would be $Z$, possibly with an existential prefix, which is false. In 5a suppose we used 12. Both this step and the detachment count. The minor is $F$ with a nonempty existential prefix. Tracing it back gives an axiom whose tail has more than $q$ initial existential quantifiers. It is unmarked and outside the groups, so it costs a remaining line. But we have already used $15+(1+\epsilon)+2$ such lines, none with this tail. Thus we detach $F$ itself from 5a or from the result of applying 9 to it.

\subsubsection*{Reading the witnesses}

We keep the same marks. After reserving the $2+\epsilon$ lines we have just one line to spare besides the 15. Lemma~\ref{seq:lasttest} applies at the occurrence of $F$, since at most one free line has a tail with an existential prefix on a formula of shape $W_p$. Thus a simultaneous instance of $W_p$ occurs. As in Section~\ref{seq:finish}, a break or an existential prefix on a separate entry costs two more lines. Neither of these charges can use a reserved line. Even for 10 the outside universal formula has a body ending in a conjunction. Hence we recover all six entries separately for this one substitution.

Count again with these six entries. Their six axioms and the two lines with tail $U$ bring the count to 14. The three classes of Lemma~\ref{seq:classes} force a seventh collection of two lines, as in Section~\ref{seq:finish}. This uses all 16 lines. Each entry must therefore come from $U$ by 10. We get a solution as in Section~\ref{seq:construction}, so $n\in X$. The length is exactly $k$. Since the change to $Z$ preserved length, the original proof also has $k$ lines.
\end{proof}

\subsection{How much can we save?}\label{min:series}

Suppose an algorithm gives a proof of length $m$ on each input $n$. Write $r(n)$ for $m$ minus the shortest proof length of the same sentence. Then $0\le r(n)\le m$ and
\[
                         \{n:r(n)>q\}
\]
is computably enumerable for each $q$. Indeed we can search for a proof of the same sentence of length less than $m-q$. Conversely, which functions with these two properties can we get this way?

For example, take $m$ programs and let $s(n)$ count how many halt on input $n$. Can we make $r(n)$ close to $s(n)$? We can do this with an error of at most a constant times the square root of the number that halt. We can even use the same sentence in the two systems of Theorem~\ref{sk:apart}.

Put
\[
             e(0)=0,\qquad e(s)=2404+69\left\lceil\sqrt{s/2}\right\rceil\quad(s>0).
\]

\begin{theorem}\label{min:both}
Take any $m\ge4$ and any $s\colon\N\to\{0,\ldots,m\}$ such that $\{n:s(n)>q\}$ is computably enumerable for every $q$. Choose one count, lines or inferences. We can compute from $n$ a sentence and two proof trees of it of length $m$, one with Kleene's postulates and one with those of Santos and Kahle with ordinary induction. In either system, for trees or for sequences, the difference between $m$ and the shortest proof length lies between
\[
                 s(n)-e(s(n)) \quad\text{and}\quad s(n).
\]
If $s(n)+e(s(n))\le m$ for every $n$, we can instead construct the proofs so that this difference lies between
\[
                       s(n)\quad\text{and}\quad s(n)+e(s(n)) .
\]
In this case for $s(n)>0$ both systems have proof trees with at most $m-s(n)$ lines even if we count inferences in the given proofs.
\end{theorem}

In the example with $m$ programs, if none halts on $n$, both proofs are shortest. If $20{,}000$ programs halt, by the first assertion the most we can save is between $10{,}696$ and $20{,}000$ in each system.

To see the connection with Theorem~\ref{sk:apart}, take $s(n)=m-k$ on a computably enumerable undecidable set and zero elsewhere, and use the second interval. If $e(m-k)\le k$, then on the set both systems have trees with at most $k$ lines. Off the set neither system has a sequence shorter than the proof we supply. Thus we get the undecidability in Theorem~\ref{sk:apart} for this range.

\begin{proof}
We prove the second assertion first. Write $s=s(n)$. To approximate $s$ within a constant times $\sqrt s$ we need only test whether
\[
                     2(i-1)^2<s,\qquad i=1,\ldots,m.
\]
For $s>0$ the largest successful index is $\lceil\sqrt{s/2}\rceil$. We will save at least $2i^2$ steps whenever test $i$ succeeds. How do we keep the saving from being much larger? We put nearly $m-2i^2$ quantifiers on the test. Any proof using this test must pay for the quantifiers, leaving only $O(i^2)$ steps for the test itself. Adding one row and one column to the array of Section~\ref{sk:factor} each time we increase $i$ by one gives a quadratic lower bound when the test fails.

\subsubsection*{One sentence for all the tests}

Reduce each of the $m$ tests to membership in a single complete computably enumerable set. At index $i$ use the sentence $F_i$ of \eqref{sk:test} for the corresponding input, with
\[
   r_i=33+i,\qquad c_i=L_i=34+i.
\]
Allow $\lambda_i$ lines besides the quantifiers. Put
\[
       \lambda_i=2406+65i,\qquad t_i=\max\{0,m-2i^2-\lambda_i\}.
\]
We will use the following observation twice. If test $i$ succeeds, then $i\le\lceil\sqrt{s/2}\rceil$ and $2i^2\le s+4i-3$, so
\begin{equation}\label{min:allowance}
          2i^2+\lambda_i+1\le s+2404+69i\le s+e(s).
\end{equation}

Take $w\ne p$. Put $J_*=\forall p\,(p=p)$ and $U_{m+1}=\neg J_*$. For $i=m,m-1,\ldots,1$ let
\[
      V_i=(\forall p)^{t_i}(J_*\to F_i),\qquad
      U_i=\big(\forall w\,(U_{i+1}\to V_i)\big)\to V_i.
\]
The $t_i$ quantifiers and the quantifier on $w$ are vacuous. Thus $U_i$ says that $V_i$ or $U_{i+1}$ holds, so $D=U_1$ says that at least one $V_i$ holds. Each $V_i$ occurs twice since $U_{i+1}$ occurs only once in $U_i$.

As in Section~\ref{sk:save} put $T_j=(\forall p)^j(R\to(R\to R))$ with $R=(0=0)$. Take $j=m-3$ counting lines and $j=m-1$ counting inferences. This time use just one variable $w$ in place of the block $X$ in Section~\ref{sk:save} and use $D$ in place of $Q_t$. We can supply proofs of
\[
                  G_j(D)=\big(\forall w\,(D\to T_j)\big)\to T_j
\]
of length $m$ in both systems.

Suppose $s>0$. Take $i=\lceil\sqrt{s/2}\rceil$. Since $s+e(s)\le m$, \eqref{min:allowance} gives $t_i=m-2i^2-\lambda_i$. By \eqref{sk:cost} we can prove $F_i$ in at most
\[
                  34+i+6\cdot64+29(67+2i)+41=2402+59i
\]
lines. We get $U_i$ in $t_i+4$ more lines. First put $J_*$ in front of $F_i$ by L2 or 1a and detachment. For Santos and Kahle generalize $t_i$ times and then put $\forall w\,(U_{i+1}\to V_i)$ in front. For Kleene put this antecedent in front first and then apply 9 $t_i$ times.

The quantifier on $w$ lets us go from $U_{u+1}$ to $U_u$ in six more lines. Indeed for any sentences $A,B$ put $Z=\forall w\,(A\to B)$. We have $Z\to(A\to B)$ by L4 or 10. From $A$ get $Z\to A$ in two lines and use L1 or 1b with two detachments to get $Z\to B$. The same six lines take us from $D$ to $G_j(D)$. The total is at most
\[
        2402+59i+t_i+4+6(i-1)+6=t_i+\lambda_i=m-2i^2\le m-s.
\]

\subsubsection*{Which test did a shorter proof use?}

Suppose we have a proof of length $a<m$ in either system. Pass to a sequence and discard unused lines. We can again make $T_j$ false by Section~\ref{sk:save}. With just one quantifier on $D\to T_j$ we still have distinct initial binders $w,p$ on the two sides of $G_j(D)$. The matrix $D\to T_j$ cannot have form $T_0'$ since $D$ is an implication. Specializing $\forall w\,(D\to T_j)$ gives the implication $D\to T_j$, which cannot be $T_n$ for $n>0$ or even $T_0$ since $T_j$ is universal. Thus the exclusions of L4 and 10 still hold. The replacement leaves $D$ unchanged. Indeed the new matrices $J_*\to F_i$ and $U_{i+1}\to V_i$ have as first antecedent a universal formula, an implication with universal antecedent or, when $i=m$, a negation. With any universal prefix these new matrices give neither a $T_l'$ nor a $B_h$. As in Section~\ref{sk:labels} we have at most $a+1$ axiom lines and unary inferences together.

We now mark heights in two different ways. Besides the forms $B_h$ of Section~\ref{sk:labels}, consider
\[
                (\forall p)^l(U\to(V\to\neg W)),\qquad l\ge1,
\]
with $U$ universal. Here it matters that we use the same name $p$ throughout the prefix. Mark the introductions of these forms by the same rule as for $B_h$. The two kinds of marks are disjoint. Also the new form cannot be the induction step in PA1 or 13, since even for $l=1$ the two sides of the implication have different shapes.

Make all formulas of the new form false at every unmarked height $l$. This preserves the proof by the same check as in Section~\ref{sk:labels}, since the form is unchanged by free substitution. No universal formula inside any $F_i$ has the new form. The blocks $\forall X,\forall p$ have immediate consequent $C$. In $\forall Y\,H$ there are four antecedents before $C$. In each join and in each $P$ the quantifiers start with $\forall w$, whereas the new form starts with $\forall p$. The same initial $\forall w$ excludes $\forall w\,(U_{i+1}\to V_i)$. Also $J_*$ stays true.

For each $h\ge1$ use the test at $B_h$ as well. Now $G_j(D)$ is true and $T_j$ is false, so $D$ is true. Thus some $V_i$ is true. Since $F_i$ is an implication with consequent $C=\neg J$, the quantifiers in front of $J_*\to F_i$ give precisely the new forms. Call $i$ available if every height from 1 through $t_i$ is marked in the new way. Thus a true $V_i$ must have $i$ available. The true disjunct can change with $h$, but the set of available indices cannot.

Let $o$ be the least available index. Omit the newly marked lines from the numbering in Section~\ref{sk:labels}, and start the remaining lines at 1 instead of 0. At number $z$ there are at most $z-1$ later unary inferences still numbered. The omitted ones can vary only $p$, so at most $\min(z,v)$ names can vary. Count an extra place at 0 with weight zero. We omitted at least $t_o$ lines, one for each of the first $t_o$ new heights. With the extra place included,
\[
                N+v\le a+3-t_o\le m+2-t_o\le 2o^2+\lambda_o+2.
\]

Suppose every available index fails its test. For each $1\le h\le L_o$ take a true $V_i$. We have $i\ge o$, so $h\le L_i$ and we recover the lists for $F_i$. Put $r=r_o$, $c=c_o$, $L=L_o$. Multiply the weights at this height by $2^{r+c-r_i-c_i}$. Each height then contributes $2^{r+c}$ and no source contributes at two heights.

The count of Section~\ref{sk:factor} applies with $J_0=2o^2+\lambda_o+2$. Indeed the first $c$ weights still have the bounds $2^z$ at number $z$, since the scaling factors are at most 1. For $A_k+b$ use Lemma~\ref{sk:list} with $k'=k+r_i-r$ and the same $b$. The variable allowance can only increase and, after scaling, the term $2^{r_i}$ is at most $2^r$ and $2^{k'+c_i}$ becomes $2^{k+c}$. Also $\delta_b$ can only decrease.

Thus $2o^2+\lambda_o+2\ge\min(R_1,R_2)$. But $q=35+o$ and $L=34+o$, so the minimum is
\[
             R_2=R_1-2=2o^2+137o+2338>2o^2+\lambda_o+2.
\]

Thus some available index $i$ passes its test. Since $t_i\ge m-2i^2-\lambda_i$ and each of its $t_i$ marked heights requires a different axiom or unary inference, we have $t_i\le a+1$. Now \eqref{min:allowance} gives
\[
               m-a\le 2i^2+\lambda_i+1\le s+e(s).
\]

\subsubsection*{Approximating from below}

For arbitrary $s$ between 0 and $m$ take the largest integer $r\ge0$ with
\[
                        r+e(r)\le s.
\]
Since $e$ is nondecreasing, $r>q$ just when $s\ge q+1+e(q+1)$. Thus we can apply the second assertion to $r$. The most we can save is at most $s$ and at least $r$. If $s\ge e(s)$, the choice $s-e(s)$ already satisfies the displayed inequality. Thus $r\ge s-e(s)$, as desired.

For example, when $s=20{,}000$ we can improve the lower bound on the saving from $10{,}696$ to $12{,}168$, since
\[
                12{,}168+2404+69\cdot78=19{,}954\le20{,}000.\qedhere
\]
\end{proof}

\subsection{The cost in symbols for two systems}\label{min:symbols}

\begin{theorem}\label{min:cost}
Count symbols as in Theorem~\ref{growth:cost}. Take $k,m$ as in \eqref{sk:range}. Given a program and its input we can compute two proof trees of the same sentence as in Theorem~\ref{sk:apart}, each with $m$ lines. If the program runs forever both proofs are shortest. If it halts with output $d$, both systems have proof trees with at most $k$ lines, but in either system every proof sequence saving even one line has an axiom line with more than $d$ symbols.

Given a program for a computable function $g:\N\to\N$ we can compute $N_0$ and, for each $N\ge N_0$, a pair of proofs using at most $N$ symbols between them with the properties in the halting case for some $d\ge g(N)$.

We can also count inferences in the proofs we supply and in the saving, still counting all lines in the bound $k$.
\end{theorem}

\begin{proof}
Let $X$ consist of the pairs $(i,n)$ for which program $i$ halts on input $(i,n)$. Use $E=X$ in the proof of Theorem~\ref{sk:apart} in Appendix~\ref{sk:appendix}. Write $F_{i,n}$ for the sentence we get from $(i,n)$.

Take a program $e$ which on input $(i,n)$ decodes $n$ as a pair $(b,h)$ and runs program $b$ on input $h$. If $b$ returns $d$, search both systems for a proof sequence of $F_{i,n}$ of length less than $m$ with at most $d$ symbols on each axiom line. Halt if neither search succeeds and run forever otherwise.

Both searches are finite. Even if we count just inferences we need at most $2m-1$ lines after discarding unused lines, by the graph count in Section~\ref{sk:labels}. A detachment takes a subformula and each unary step adds one quantifier. Thus line sizes are bounded. We need only finitely many names for variables since we can rename them, fixing the names in $F_{i,n}$ and in postulates 14--21 of Appendix~\ref{seq:system}.

Given $(b,h)$, encode the pair by $n$ and supply the two proofs for $(e,n)$. Suppose $b$ halts on $h$. A shorter proof found by either search would imply $(e,n)\in X$ by the construction for \eqref{sk:range}. But this says $e$ halts on $(e,n)$, whereas finding such a proof makes it run forever. So both searches fail, $e$ halts and both systems have trees with at most $k$ lines. If $b$ runs forever then $(e,n)\notin X$ and both proofs are shortest.

As in Theorem~\ref{growth:cost}, compute a strictly increasing bound $B(h)$ on the combined size of the two proofs we supply for any program $i\le h$ on input $h$. Take a program $q$ which on input $h$ returns $\max_{j\le B(h+1)}g(j)$. For $N\ge B(q)$ take $h$ with $B(h)\le N<B(h+1)$. Then $q\le h$, so the proofs for $q$ on input $h$ use at most $N$ symbols between them and the output is at least $g(N)$.
\end{proof}

\clearpage
\section{Counting lines and inferences in the same tree}\label{run:appendix}

We use Kleene's postulates (Appendix~\ref{seq:system}). Suppose we can shorten a proof tree by one line. Suppose we can also save one inference. Can we do both at once?

Write the numbers of lines and inferences as a pair. We can construct a sentence with proof trees having counts
\[
                   (K,I),\qquad (K-1,I),\qquad (K,I-1)
\]
and no tree with at most $K-1$ lines and at most $I-1$ inferences. We can even have the second pair just when one program halts on $n$ and the third just when another halts on $n$.

Which pairs of savings can we prescribe on input $n$? For $x,y\ge0$, saving $x$ lines and $y$ inferences from $(K,I)$ means we have one tree with at most $K-x$ lines and at most $I-y$ inferences. We can always save $(0,0)$. If we can save $(x,y)$ we can save any smaller pair in the coordinatewise order. Given an algorithm for the sentence we can enumerate the inputs on which we can save $(x,y)$ by searching for such a tree.

\begin{theorem}\label{run:joint}
Use Kleene's postulates. Fix positive integers $K,I,b$ and put $r=\lceil\log_2((b+1)^2)\rceil$. Suppose
\[
             K-I\ge15b+13r+127,\qquad
             2I-K\ge9b+6r+54.
\]
For each $n$ let $R_n$ be a subset of $\{0,\ldots,b\}^2$ containing $(0,0)$ and closed downwards. Suppose $\{n:(x,y)\in R_n\}$ is computably enumerable for every $(x,y)$.

We can compute from $n$ a sentence and a proof tree with $K$ lines and $I$ inferences such that the possible savings are exactly $R_n$. For each $(x,y)\in R_n$ there is a tree with exactly $K-x$ lines and $I-y$ inferences. For all nonnegative integers $l,i$ there is a proof tree with at most $l$ lines and at most $i$ inferences if and only if
\[
                     \big(\max(K-l,0),\max(I-i,0)\big)\in R_n .
\]
\end{theorem}

We prove Theorem~\ref{run:joint} in Section~\ref{run:prices}. Take $b=1$. Start with $(0,0)$, add $(1,0)$ if the first program halts on $n$ and $(0,1)$ if the second halts on $n$. If both halt we get the three pairs of counts above.

\begin{corollary*}
\leavevmode\phantomsection\label{run:minpair}Take $k-i\ge154$ and $2i-k\ge67$. Suppose we are given two proof trees of a sentence with counts $(k,i+1)$ and $(k+1,i)$. We know that $k$ is the least number of lines in any proof tree and $i$ is the least number of inferences. It is undecidable whether there is a tree with counts $(k,i)$.
\end{corollary*}

For instance, suppose every proof tree of a given sentence has at least 375 lines and at least 221 inferences. Even given one proof tree with 375 lines and 222 inferences and another with 376 lines and 221 inferences, we cannot decide whether one tree attains both minima. The positive answers can be enumerated by searching for a tree. The proof on pp.~\pageref{run:trio}--\pageref{run:halting} shows that no algorithm can halt just on the negative answers, even if we allow arbitrary behavior on inputs that fail the promise.

Why do $K-I$ and $2I-K$ occur in the theorem? A proof tree with $K$ lines and $I$ inferences has $K-I$ leaves and $2I-K+1$ unary steps. We can prescribe all the savings as soon as we have enough of each. For any fixed ratio $K/I$ strictly between 1 and 2, both differences grow linearly with $I$. For example if $K/I=3/2$, both differences are $I/2$, so $I\ge 30b+26r+254$ suffices.

Some room is necessary on both sides. Suppose $K,I\ge b$ and take $R_n$ to be the two axes in the square. We must have trees with exactly $(K-b,I)$ and $(K,I-b)$, since any further improvement in either count would give a pair outside $R_n$. Counting leaves in the first tree and unary steps in the second gives
\[
                         K-I\ge b+1,\qquad 2I-K\ge 2b-1.
\]
Thus both requirements in the theorem have the right order in $b$. How close can we come to these two necessary bounds?

Theorem~\ref{min:exact} for trees and Theorem~\ref{run:joint} have the same proof up to the choice of lengths. For Theorem~\ref{min:exact} let $s(n)$ count the sets $X_i$ containing $n$. Use one branch of a disjunction for each $0\le z\le d$. If $s(n)\ge z$ we can prove the sentence via branch $z$ in $k+d-z$ steps. This always works for $z=0$. For Theorem~\ref{run:joint} use one branch for each pair of savings, allowing repetitions.

There are two difficulties with the converse. A proof of a disjunction in Kleene's system need not give a proof of any disjunct. Even if it did, the proof for $z=d$ could use $d-1$ extra steps and still save a step. In Appendix~\ref{tree:reverse} we recovered a solution of six equations by accounting for almost every line of the proof. What happens if we have $d-1$ extra steps?

We repeat the six equations. One count singles out a disjunct and shows where to read six consecutive cases for that disjunct. From these we recover a solution of its equations and the form of one particular line in the proof. We use this line in a second count to get the exact lower bound.

\subsection{The construction}\label{run:make}

Use a finite nonempty family of systems of six equations, one for each index $i$. We always take the equations constructed on p.~\pageref{seq:unknowncount} for Lemma~\ref{seq:lem:interpolation}. Thus each system has 22 unknowns, all six arguments $r_j$ are sums and the first and last are $\alpha$ and $\beta$, respectively.

Take a fresh variable $p$. To read the witnesses from a proof we encode terms using just addition and variables. Take three different bracketings of $p+p+p+p$ as tags $T_S,T_+,T_\cdot$. With $W_f(u)=u+T_f$ put
\[
 \begin{aligned}
  \widehat{0}&=p,&\widehat{x}&=x,&
  \widehat{Su}&=W_S(\widehat u),&
  \widehat{u\,f\,v}&=W_+(\widehat u)+W_f(\widehat v)
                       \qquad(f=+,\cdot).
 \end{aligned}
\]
Leave holes unchanged. This operation commutes with filling the holes and substituting terms for the unknowns, using the same $p$ throughout.

In branch $i$ repeat the six encoded equations cyclically up to $m=M+2$ cases, where $M\ge5$. As in Section~\ref{tree:construction}, a case is $P(t,r)=\exists^L((t=r)\land C)$. Use the same recursion for $D_j,E_j$ with $L=L_i\ge4$, $J=J_i\ge1$ and $C=C_J=\forall^{J-1}\forall a\,(a+0=a)$. Take distinct $J_i$. Choose $q_i\ge22$ and put
\[
                     F_i=\exists^{q_i-22}\exists z_1\cdots\exists z_{22}(E_m\to C_J).
\]
Read $E_m$ here with the encoded terms, so the $j$th case is $P(\widehat t_j,\widehat r_j)$ for $1\le j\le6$. The last 22 quantifiers bind the unknowns. The first $q_i-22$ are vacuous. Form a disjunction $V$ of the $F_i$, allowing a single branch. Use every $F_i$, with repetitions allowed provided all occurrences of $F_i$ have the same depth $\ell_i$. Depth counts the disjunctions above an occurrence. Put
\[
          H^*=\forall^N((0=0)\to(0=0)),\qquad\Phi=H^*\to\forall p\,V.
\]

Use a variable $w$ distinct from $p,a,z_1,\ldots,z_{22}$ for the vacuous quantifiers indicated by exponents and for the guards $\exists w$ on the disjunctions $E_j$. Only $p$ can occur free in $F_i$, so $\Phi$ is a sentence.

Suppose the original equations of branch $z$ have a solution. Put $L=L_z$, $J=J_z$, $q=q_z$. Encode the context $G$ and the closed terms in the solution. The only free variable introduced by the encoding is $p$, so we can still use the proof by cases of Section~\ref{tree:construction}. Indeed each implication to $B=\exists x\,P(\widehat G(x),x)$ is an instance of 11. To obtain $F_z$ we use $m$ such leaves, $m-1$ instances of 6, one projection, 1a and 1b and $q$ instances of 11 to introduce the existential quantifiers. The unary steps are $m-2$ guards and $L+1$ applications of 12 for $B\to C_J$.

Now use $\ell_z$ instances of 5 with detachment to obtain $V$. By 1a and detachment obtain $H^*\to V$ and apply 9. Thus the proof has
\[
              2M+7+q+\ell_z\ \text{leaves},\qquad L+M+2\ \text{unary steps}.
\]
These are the two counts we can set independently. Each extra existential quantifier in $F_z$ adds one leaf and one detachment. Each extra level in $P$ adds one unary step. In terms of lines and inferences we get
\[
         L+5M+15+2(q+\ell_z)\quad\text{lines},\qquad
         L+3M+8+q+\ell_z\quad\text{inferences}.
\]
In particular we can supply this proof for a fixed solvable branch while the other branches vary with the input.

For any proof tree write $W$ for one more than the number of lines and $T$ for one more than the number of inferences. Thus $W$ counts each leaf twice and each unary step once, while $T$ counts each once.

\begin{lemma}\label{run:lower}
For each branch $i$ choose a nonnegative integer $\Delta=\Delta_i<M$ with
\[
           2M+2\ell_i+8\ge7\Delta.
\]
Take a proof tree for $\Phi$ with $T<N\le\min_i J_i$. Suppose for every $i$ at least one of the following holds with $\Delta=\Delta_i$.
\begin{equation}\label{run:budget}
           W\le L_i+5M+2q_i+\Delta,\qquad
           2T\le2(L_i+3M+q_i)+\Delta+1 .
\end{equation}
Then for some branch $z$ the equations have a solution and the tree has at least
\[
        L_z+5M+15+2(q_z+\ell_z)\quad\text{lines and}\quad
        L_z+3M+8+q_z+\ell_z\quad\text{inferences}.
\]
\end{lemma}

We prove Lemma~\ref{run:lower} in Sections~\ref{run:branch}--\ref{run:exact}. Section~\ref{run:branch} explains why adding existential quantifiers to the branches need not increase $M$.

\subsection{Choosing the lengths}\label{run:prices}

\begin{proof}[Proof of Theorem~\ref{min:exact} for trees]
Let $s(n)$ count the sets $X_0,\ldots,X_{d-1}$ containing $n$. For $1\le i\le d$ take the equations for $\{n:s(n)\ge i\}$, a finite union of intersections of computably enumerable sets. Take a fixed solvable instance for $i=0$. Use $q_i=22$ throughout.

Going up one level of the disjunction costs one inference or two lines. We therefore put the branches with the largest savings nearest the root, one at a time for inferences and two at a time for lines. The lower bound on $M$ in Lemma~\ref{run:lower} decreases as the depth increases, so we repeat branches to keep the minimum depth at least 1 or 2, respectively.

For inferences take $V_0=F_0\lor F_0$ and $V_j=F_j\lor V_{j-1}$ for $j\ge1$. Thus in $V=V_d$ we have $i+\ell_i=d+1$.

For lines take
\[
 \begin{aligned}
 V_0&=(F_0\lor F_0)\lor(F_0\lor F_0),\\
 V_1&=(F_1\lor F_0)\lor(F_1\lor F_0),\\
 V_j&=(F_j\lor F_{j-1})\lor V_{j-2}\qquad(j\ge2).
 \end{aligned}
\]
In $V=V_d$ we have $i+2\ell_i\le d+4$ by induction on $d$. The two new branches have depth 2 and the others gain one level when $d$ increases by two.

Take $N=k+d+2$, $J_i=N+i$ and
\[
 \begin{array}{c|ccc}
       &\Delta & M & L_i\\ \hline
  \text{lines}& d+19 & \lfloor7d/2\rfloor+61 & k+d-i-(5M+59+2\ell_i)\\
  \text{inferences}&2d+17 & 7d+55 & k+d-i-(3M+30+\ell_i).
 \end{array}
\]
In both rows $\Delta<M$ and $2M+2\ell_i+8\ge7\Delta$, using $\ell_i\ge2$ for lines and $\ell_i\ge1$ for inferences. The bounds in Theorem~\ref{min:exact} give $k\ge5M+67$ or $k\ge3M+35$, respectively, so $L_i\ge4$. Branch 0 gives the supplied proof and branch $s(n)$ gives length $k+d-s(n)$.

Any proof shorter than the one supplied gives $W\le k+d$ for lines or $T\le k+d$ for inferences. Thus $T<N$ and \eqref{run:budget} follows from $i+2\ell_i\le d+4$ or $i+\ell_i=d+1$, respectively. Lemma~\ref{run:lower} gives length at least $k+d-z$ for a solvable branch $z$. Thus $z\le s(n)$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{run:joint}]
Now we want to save $x$ lines and $y$ inferences. In terms of leaves and unary steps the counts we want are
\[
                   K-I-x+y,\qquad 2I-K+1+x-2y .
\]
Take a complete binary disjunction of depth $r$. Assign the $(b+1)^2$ pairs $(x,y)$ to its $2^r$ positions, using every pair and allowing repetitions. For each pair use equations solvable just when $(x,y)\in R_n$, with a fixed solvable instance for $(0,0)$.

Put
\[
      \Delta=15+2r+2b,\qquad M=7b+6r+49,\qquad N=K+2.
\]
Take distinct $J_z\ge N$. For a branch $z$ assigned $(x,y)$, equating the two counts above to $2M+7+q_z+r$ and $L_z+M+2$ gives
\[
        q_z=K-I-2M-7-r-x+y,\qquad L_z=2I-K-M-1+x-2y.
\]
Here $\Delta<M$ and $2M+2r+8=7\Delta+1$. The hypotheses give $K-I\ge2M+29+r+b$ and $2I-K\ge M+5+2b$. Thus $q_z\ge22$ and $L_z\ge4$.

If $(x,y)\in R_n$ we now have a proof with $K-x$ lines and $I-y$ inferences. For any pair which belongs to every $R_n$ we can use fixed solvable equations, so we can supply the corresponding tree. In particular this works for $(0,0)$. Taking $x=\max(K-l,0)$ and $y=\max(I-i,0)$ proves one direction of the theorem.

Conversely take any proof with at most $l$ lines and at most $i$ inferences. We can assume $l<K$ or $i<I$ since $(0,0)\in R_n$. Thus $W\le K$ or $T\le I$, and in either case $T<N$. The respective inequalities in \eqref{run:budget} follow at every branch from
\[
          15+2r+x\le\Delta,\qquad 16+2r+2y\le\Delta+1.
\]
Lemma~\ref{run:lower} gives a branch with solvable equations, say for $(x,y)$. The two lower bounds give $l\ge K-x$ and $i\ge I-y$ for this same pair. The claim follows since $R_n$ is closed downwards.
\end{proof}

For example, suppose $x(n),y(n)\in\{0,\ldots,b\}$ and the sets $\{n:x(n)>q\}$ and $\{n:y(n)>q\}$ are computably enumerable for every $q$. Take
\[
       R_n=\{(a,0):0\le a\le x(n)\}\cup\{(0,r):0\le r\le y(n)\}.
\]
The minimum numbers of lines and inferences are $K-x(n)$ and $I-y(n)$ respectively. No proof improves on the supplied tree in both counts. If instead we take the whole rectangle with opposite corners $(0,0)$ and $(x(n),y(n))$, one proof attains both minima.

\begin{proof}[Proof of the corollary on p.~\pageref{run:minpair}]
\phantomsection\label{run:trio}We need just three branches. Take $V=F_0\lor(F_1\lor F_2)$ and prescribe the following counts.
\[
\begin{array}{c|ccc}
 z &0&1&2\\ \hline
 (K_z,I_z)&(k,i)&(k,i+1)&(k+1,i)\\
 \ell_z&1&2&2\\
 \Delta_z&18&19&19
\end{array}
\]
\leavevmode\phantomsection\label{run:halting}Use fixed solvable equations for branches 1 and 2. For branch 0 take equations solvable just when program $n$ halts on input $n$.

Take $M=61$, $N=k+2$ and $J_z=N+z$. As above take
\[
     q_z=K_z-I_z-2M-7-\ell_z,\qquad L_z=2I_z-K_z-M-1 .
\]
Our hypotheses give $q_z\ge22$ and $L_z\ge4$. Also $2M+2\ell_z+8\ge7\Delta_z$ even at depth 2. For instance at $(k,i)=(375,221)$ the three values of $q_z$ are $24,22,24$ and those of $L_z$ are $5,7,4$. Thus we can supply the two promised trees. If the program halts we get the tree with counts $(k,i)$ as well.

Suppose a tree has fewer than $k$ lines, fewer than $i$ inferences or exactly the counts $(k,i)$. Recall that $W$ and $T$ count one more than the lines and inferences, respectively. Thus $W\le k$, $T\le i$ or $(W,T)=(k+1,i+1)$. In all three cases $T<N$.

Which bound in \eqref{run:budget} can we use? Substitution gives
\[
\begin{array}{clcl}
 \text{branches 0 and 2} & W\le k+1 & \text{or} & T\le i,\\
 \text{branch 1}         & W\le k   & \text{or} & T\le i+1 .
\end{array}
\]
Each row holds in all three cases. By Lemma~\ref{run:lower} the tree has at least $k$ lines and at least $i$ inferences. Only branch 0 allows equality in both. Hence a tree attains both minima if and only if program $n$ halts on input $n$.
\end{proof}

\subsection{Finding a branch}\label{run:branch}

Fix a tree as in Lemma~\ref{run:lower}.

As in Appendix~\ref{tree:reverse} replace atoms by $o$ and forget variable names and vacuity. In particular for each branch, writing $L=L_i$ and $J=J_i$, put
\[
 \begin{aligned}
 C_t&=\forall^t o,\qquad H=o\land C_J,\qquad P_b=\exists^b H,\qquad P=P_L=D_1,\\
 E_r&=P\lor D_{r-1},\qquad D_r=\exists E_r\quad(2\le r\le m).
 \end{aligned}
\]
Since $\min_i J_i>T$, there is some $0\le h<\min_i J_i$ for which 9 never introduces $C_{h+1}$ on the right. Evaluate formulas in the natural numbers, making $C_{h+1}$ false at every assignment. As in Appendix~\ref{tree:reverse} every line is valid. Thus $H,E_r,C_t$ for $t>h$ and all quantifier prefixes of these shapes are forbidden as lines, in every branch.

In branch $i$ put $q=q_i$ and write $X_j=\exists^j(E_m\to C_J)$, so the branch has shape $X_q$. We seek a branch for which all four lists below are complete.
\begin{enumerate}
\item Axiom 6 displaying $E_r$ for each $2\le r\le m$.
\item Rule 12 introducing $D_r$ on the left for each $2\le r<m$. We call this a guard.
\item Rule 12 introducing $P_b$ on the left for each $1\le b\le L$.
\item Axiom 11 introducing $X_j$ for each $1\le j\le q$. We call this a witness leaf at level $j$.
\end{enumerate}

Make the following changes in all branches at once, keeping $C_{h+1}$ false. For each missing occurrence in the first three lists make the corresponding $E_r,D_r$ or $P_b$ true everywhere. For each missing occurrence in the last list make $X_j$ false everywhere. These changes are compatible. Removing the initial existential quantifiers leaves a conjunction or disjunction in the first three lists and an implication in the last. As in Lemma~\ref{tree:need} every line remains valid. In particular making an existential formula false can only cause a new failure at 11 introducing that shape, since in the conclusion of 12 it occurs on the left.

A missing occurrence in the first three lists makes $E_m$ true and hence $X_q$ false. A missing witness level makes $X_q$ false directly or through the remaining quantifiers. No disjunction forming $V$ is made true directly, since its left disjunct is a branch or a disjunction of branches and cannot have shape $P$. Since $H^*$ holds and the conclusion $H^*\to\forall p\,V$ is valid, some branch $z$ has all four lists complete. Fix it and write $J=J_z$, $L=L_z$ and $q=q_z$. For the first count call every occurrence of axiom 6 displaying one of $E_2,\ldots,E_m$ in branch $z$ \emph{selected} and all other leaves \emph{ordinary}. All four lists now refer to this branch.

\subsubsection*{Pairing the leaves}

As in Appendix~\ref{seq:system}, trace a line back through the major premise of each detachment and the only premise of each unary step. This gives its spine. Form a tree of spines by taking the spines of the minor proofs as children in order of detachment. Each spine starts with one leaf. A selected spine starts with
\[
            (P'\to Y)\to((D'\to Y)\to((P'\lor D')\to Y))
\]
where $P',D'$ have shapes $P,D_{r-1}$. The selected spine takes at most two minors since $E_r$ and all its existential prefixes are forbidden. Here and below, 12 can add existential quantifiers to an antecedent before detachment. A 9 before detachment gives a universal formula on detachment and stops the spine.

Whenever a selected spine takes a first minor, contract the edge to that minor's spine. These are disjoint pairs. Indeed the first minor has shape $\exists^v(P\to Y)$, writing $Y$ also for its shape. A selected spine cannot give this shape. Before, between and after its two detachments its antecedent, apart from possible existential prefixes, is an implication, an implication and a disjunction, respectively. Nor can the first minor's spine contain a guard. After a guard no detachment is possible. The antecedent remains a quantified disjunction and cannot have shape $P$.

Thus each vertex contains at most one ordinary leaf and at most one selected leaf. There is at most one guard per vertex. A guard requires an ordinary leaf since a selected spine must take both minors before a guard. Like a guard, a 12 at $P_b$ prevents further detachment since $P_b$ and its existential prefixes are forbidden.

Each witness leaf gives a separate vertex without a guard. Indeed it has shape $X_{j-1}\to X_j$, since substitution preserves shape. Before any detachment, 12 can only add existential quantifiers to $X_{j-1}$ and 9 can only add universal quantifiers to $X_j$. Thus every unary step on this spine lies outside the second and third lists. A detachment ends the spine with an existential or universal formula. Nor can the spine give a first minor of a selected 6. Before detachment its antecedent cannot be $P$. After detachment, removing initial existential quantifiers leaves either a universal formula or an implication with antecedent $E_m$, whereas a first minor would leave an implication with antecedent $P$.

\subsubsection*{How much room is left?}

Count the selected 6s, guards, applications of 12 at $P_b$ and witness leaves, in this order and with repetitions. Write the counts as
\[
             M+1+s,\qquad M+g,\qquad L+p',\qquad q+w .
\]
The $M+g$ guards and $q+w$ witness leaves account for distinct ordinary leaves. This explains the $2q$ in \eqref{run:budget}. Let $a$ count the remaining ordinary leaves and $u$ the unary steps outside the lists. Put $\Delta=\Delta_z$. Substitution in \eqref{run:budget} gives
\[
 \begin{aligned}
  2s+3g+2w+2a+p'+u+2&\le\Delta &&\text{for lines},\\
  2s+4g+2w+2a+2p'+2u+1&\le\Delta &&\text{for inferences}.
 \end{aligned}
\]
In particular $u\le\Delta<M$. Thus for each $i\ne z$ at least one guard of branch $i$ is missing. Indeed all $M$ guards would count towards $u$. Their antecedents have shapes different from $P_b$ and, since $J_i\ne J$, from every $D_r$ of the chosen branch. For each $i\ne z$ fix an index $r_i$ where this guard is missing. We write $D_{r_i}$ for the shape in branch $i$, keeping $D_r$ for branch $z$.

We can already account for some of the $a$ leaves and $u$ unary steps. We claim that
\[
                       a\ge\ell_z+1,\qquad u\ge1 .
\]
For the next three tests keep $C_{h+1}$ false and make $D_{r_i}$ true for each $i\ne z$. Thus all other branches are false. Making $\forall p\,V$ false forces a 9 at this shape, giving $u\ge1$.

We need $\ell_z$ instances of 5. Which path from $F_z$ to the root should we use if $F_z$ occurs several times? Make each shape of a disjunction used to form $V$ false unless a leaf 5 introduces that shape. Every line remains valid since only 5 displays a positive disjunction. As $V$ is true and all other branches are false, we can follow true disjunctions down to some occurrence of $F_z$. Their $\ell_z$ shapes are distinct by proper containment.

For a closing leaf make both $H^*\to V$ and $H^*\to\forall p\,V$ false. Detachment preserves truth. A 9 can give the latter shape only from the former, and 12 cannot introduce this antecedent. We look for these implications at positive displayed arrows of an axiom schema, as in the proof of Lemma~\ref{seq:required}. We reverse sign at a negation and on entering an antecedent. Only 1a and 1b are possible. Indeed in 5 neither disjunct of $V$ could be $H^*$, in 10 removing one quantifier from $H^*$ cannot leave the indicated consequent, and in 11 removing a quantifier from $V$ when $V$ is a single branch still leaves $q-1\ge21$ existential quantifiers. Thus we need a leaf with one of the shapes
\[
  U\to(H^*\to U),\qquad
  (H^*\to B)\to((H^*\to(B\to U))\to(H^*\to U))
\]
where $U$ is the shape of $V$ or of $\forall p\,V$.

These $\ell_z+1$ leaves give separate vertices counted by $a$. On their spines the possible antecedents, apart from existential prefixes added by 12, are branches, disjunctions of branches, $\forall p\,V$, $H^*$ and implications from $H^*$. None can become $P$ or $E_i$ by adding existential quantifiers. Thus we cannot have a guard or give the first minor of a selected 6. This remains true after the last possible detachment. We then have a disjunction of branches, a branch or a universal formula. Stripping a branch of its initial existential quantifiers leaves an implication starting with a disjunction.

For each selected 6, guard or witness leaf occurring just once at its index we now have a test in which it is indispensable. Keep $C_{h+1}$ false and make $D_{r_i}$ true for each $i\ne z$. In the chosen branch make the corresponding $E_r$ or $D_r$ true for a 6 or guard, or $X_j$ false for a witness leaf. The conclusion is false, and only the indicated occurrence can fail.

\subsection{Finding six consecutive cases}\label{run:six}

Call a vertex bad if any of the following holds.
\begin{itemize}
\item It contains one of the $a$ remaining ordinary leaves.
\item It contains one of the $u$ remaining unary steps or a 12 introducing $P_L$.
\item It contains a selected 6, a guard or a witness leaf occurring more than once at the same index in the proof.
\end{itemize}
If an occurrence is required once and appears $v\ge2$ times, then $v\le2(v-1)$. Also at most $p'+1$ steps introduce $P_L$, since the other $L-1$ levels cost a step each. Thus the number $\beta$ of bad vertices satisfies
\[
          \beta+a+g\le 2a+u+(p'+1)+2s+3g+2w\le\Delta-1.
\]
The middle expression is one less than the left side of the line bound in Section~\ref{run:branch}. It is $g+p'+u$ less than the left side of the inference bound, and $u\ge1$. Since $a\ge\ell_z+1$, we get $\beta\le\Delta-\ell_z-2$.

A witness vertex at level $j$ which is not bad has no unary steps. If its 11 has been detached, the vertex has a single child with output of shape $X_{j-1}$ and gives $X_j$. Since the conclusion is an implication this vertex cannot be the root. For the count suppress each such vertex with a child, putting the child in its place. All proof tests still refer to the original tree.

Call the surviving vertices outside the bad list good. A good vertex has one of the following forms.
\begin{enumerate}
\item A selected 6 alone.
\item An ordinary spine ending with a guard.
\item A selected 6 paired with its first minor's spine, taking its second minor and ending with a guard at the same index.
\item A witness leaf alone.
\end{enumerate}
To check the list, the only other possible unary steps introduce $P_i$ for $i<L$. These prevent any later detachment or guard on their spine. On the spine of a first minor they would have to reach $P_L$ to give the required antecedent. On a selected spine they cannot even start.

Good outputs have distinct shapes. We read the guard index from $D_r$, the index of an undetached 6 from its disjunction and the witness level from $X_j$. A witness has an existential consequent, unlike an undetached 6, and its antecedent cannot be $D_r$.

Let $\mathcal K$ consist of the shapes
\[
       (\exists^v(A\to B))\to C\quad(v\ge0),\qquad
       (\exists^v(A\lor B))\to C\quad(v\ge1).
\]
Every good output is in $\mathcal K$ and has its antecedent outside $\mathcal K$. Call this property $(*)$. For a witness leaf it follows from $X_i\notin\mathcal K$ for every $i$, including $i=0$ since $E_m$ is a disjunction. Two outputs satisfying $(*)$ cannot detach.

Even a bad vertex with a guard gives an output satisfying $(*)$. After a guard at $r$ no detachment is possible, so the antecedent is $E_r$ with one or more existential quantifiers. A selected 6 alone and an undetached witness also satisfy $(*)$ even with unary steps. In these two cases removing any initial existential quantifiers from the antecedent leaves an implication.

Call a good vertex \emph{regular} if each child has a guard, is a selected 6 alone or is an undetached witness, allowing unary steps in all three cases. The children themselves may be bad. Thus each child satisfies $(*)$, and if its antecedent has shape $D_i$ for $i\ge2$, it has the guard at $i$. Suppressing the witness vertices as above leaves these children unchanged since $X_j\notin\mathcal K$.

\subsubsection*{What can an ordinary leaf do?}

Consider any vertex with a guard at which all children satisfy $(*)$. Its ordinary spine must either reach an implication with antecedent $E_r$ for the guard or give the first minor of a selected 6. Let us see how.

No detachment can follow a 12 since the minor would be existential. Detachment after 9 would end the spine with a universal formula. Thus we can first consider just detachments. We look for an implication
\[
                            R\to Y
\]
with $R$ of shape $E_r$ or $P_v$, $0\le v\le L$, allowing for final steps by 12. We must also check for a first minor with an existential prefix, of shape $\exists^k(P\to Y)$ with $k\ge1$. Use the postulates in Appendix~\ref{seq:system}.
\begin{itemize}
\item In 1a two detachments restore the first minor, which satisfies $(*)$. It cannot have the required shape or detach with another minor satisfying $(*)$.
\item In 1b, 6 and 7 a single detachment leaves an implicational antecedent. After two, 1b gives $A\to C$ with $A\to B$ satisfying $(*)$, so $A$ can be neither $R$ nor a third minor. In 6 we have $(A\lor B)\to C$ with $A\to C$ satisfying $(*)$, so $A\ne P$ and $A\lor B\ne E_r$. In 7 we have a negation.
\item Axioms 4, 8, 10 and 13 and the arithmetic axioms cannot take a minor in $\mathcal K$. Of these only 4 can start with antecedent $R$, and only for $R$ of shape $P_0=H$.
\item Two detachments from 3 give a conjunction and one from 5 gives a disjunction. Only 11 can give an existential formula. To give the prefixed first minor above it would have to take a minor of shape $\exists^{k-1}(P\to Y)$, outside $\mathcal K$.
\end{itemize}

Thus before final unary steps we have 1a, 3, 4, 5 or 11 directly, or 1a or 3 with one detachment. At a regular vertex $R$ has shape $E_r$ or $P$, so 4 drops out. Also 1a with one detachment would require a child giving $Y$. Use the test for the unique guard. All child proofs remain valid, so if one gives $Y$, the output of the vertex, an implication with consequent $Y$, is valid. The rest of the proof would then give a valid conclusion. This leaves only 3 among the cases with one detachment, giving $Y=U\land R$ with minor $U$.

\subsubsection*{Counting consecutive children}

List the children of each vertex in order of detachment, putting those from the first minor's spine first at a paired vertex. A vertex with $h>0$ children gives $h-1$ consecutive pairs. Summing gives the number of edges minus the number of nonleaves, one less than the number of leaves.

Call a vertex \emph{distinguished} if it is good or has a guard unique at its index. Distinguished outputs satisfy $(*)$ and have distinct shapes. Indeed even with extra existential quantifiers we can read the index of a guard from the disjunction in the antecedent.

No distinguished vertex can occur anywhere in the proof of the first minor of a selected 6. Otherwise use the test for a unique occurrence at this vertex. In this test $P$ remains false at every assignment, since $C_J$ is false and we change no $P_b$ of branch $z$. Thus $P'\to Y$ holds for every $P'$ of shape $P$ and every $Y$. So does any existential prefix of this implication. Indeed the only existential shape we can make false directly in this test is an $X_i$. Removing its initial quantifiers leaves an implication with a disjunction on the left, whereas $P$ is existential. We can therefore omit the whole proof of the first minor, including the occurrence being tested, and get a valid conclusion, a contradiction.

In particular no consecutive pair at a paired vertex starts with a distinguished child. The selected spine takes at most one minor after the first.

\subsubsection*{Which child can come first?}

Call a shape $B$ eligible if some line of the proof has shape $\exists^v B$ for some $v\ge0$. Thus $P_b$, $E_i$, $D_i$ and $D_i\lor D_k$ are ineligible by the test making $C_{h+1}$ false. This still holds if we add existential quantifiers to either disjunct.

We will bound the number of possible first children of consecutive pairs by counting certain shapes in the axioms. In each leaf look at the positive displayed arrows $A\to(B\to C)$. The inner arrow need not be displayed. Record the shape of $A$ if it is the output shape of a distinguished vertex other than a witness and $B$ has eligible shape. Record each shape at most once per leaf. Omit the following records.
\begin{itemize}
\item In 1a ignore the inner arrow $B\to A$ of $A\to(B\to A)$, which could otherwise give a record for $B$ if $A$ were itself an implication.
\item In 6 suppose the first two antecedents have the output shapes of a distinguished vertex with a guard and a distinguished selected 6 alone, in either order. Ignore the record for the guard.
\end{itemize}

Suppose a consecutive pair starts with a distinguished child other than a witness. We claim that its output shape was recorded. Both detachments are on one spine since no such pair starts at a paired vertex. Write $A\to(B\to C)$ for the major at the first detachment. Indeed this major has two arrows since 9 and 12 between the detachments cannot turn a nonimplicational consequent into an implication. The first child gives $A$ since no suppressed witness can occur immediately above an output satisfying $(*)$. The second minor in the original tree gives $B$ with possibly some existential quantifiers added by 12. Thus $B$ has eligible shape even if the vertex giving the second minor was suppressed.

Use the test for the unique occurrence at the first child. Also give $A'\to(B'\to C')$ the value of $B'\to C'$ whenever $A'$ has the shape of $A$ and $B'$ has eligible shape. This preserves detachment and commutes with substitution. Neither 9 nor 12 can introduce such an arrow, and the change can only strengthen a premise. The conclusion remains false.

If the shape of $A$ was never recorded, every leaf outside the proof of $A$ remains valid. Indeed after evaluating the formula parameters, the change at any displayed arrow can only decrease its value. A change at a positive arrow would have given a record except in the two cases above. In particular the step arrow in 13 occurs negatively. In 1a changing the second arrow leaves an implication from a formula to itself. In 6 write the first two antecedents as $U\to V,W\to V$. One of $U,W$ has shape $P\to Y$ and is true at every assignment in the guard test. Thus the corresponding antecedent gives $V$ without using the other one. This proves validity in both exceptions. We can now omit the proof of $A$, since the major already has the value of $B\to C$. This gives a valid conclusion, proving the claim.

Each leaf gives at most one record. Only 1a, 1b, 3, 6 and 7 can give any, and in 1a, 3 and 7 only the first arrow can qualify.
\begin{itemize}
\item In 1b a record at the last displayed arrow excludes both others by $(*)$. Can $A\to B$ and $A\to(B\to C)$ both have the required shapes? If one comes from a guard so must the other, necessarily the same guard by the common antecedent. Their shapes would then agree, which is impossible. If both come from selected 6s alone, the antecedent of $B$ would be an implication in one case and existential in the other.
\item In 6 only the first two arrows can qualify. If both antecedents come from guards, the disjunction is ineligible. If both come from selected 6s alone, the common consequent determines the displayed disjunction and hence the index. Thus we get just one shape. In the mixed case we kept at most one.
\end{itemize}

A selected 6 itself gives no record since $P'\to Y$ is outside $\mathcal K$ and the disjunction has ineligible shape. A witness leaf gives none. Of the $a$ remaining ordinary leaves, omit the $\ell_z$ instances of 5 on the path to $F_z$ and the closing leaf. They give no records since each positive displayed arrow starts with a branch, a disjunction of branches, a universal formula or an implication from $H^*$. Put $x=a-\ell_z-1$.

\subsubsection*{How many records?}

Let $c$ count the children which are not distinguished and let $\beta'$ count the bad vertices with a guard. Then
\[
                         c\le\beta-\beta'-1+2g
\]
since a child is counted only once, the root is bad and unguarded and at most $2g$ guards occur at repeated indices.

Let $t$ count the vertices with a guard and a child outside the three cases in the definition of regularity. Such a child is not distinguished. We have $t\le a-1$. Indeed if $d_0$ detached witnesses remain after suppression, just $a+d_0$ vertices are outside the three cases. One is the root since its antecedent $H^*$ is universal. The $d_0$ detached witnesses each have one child, again outside the three cases since its output has shape $X_i$ even after suppression. This leaves at most $a-1$ for the guards.

We claim that a good vertex with a guard and a record has at least two children counted by $c$. Before the guard there are only detachments. The ordinary leaf must give an implication with antecedent of shape $P$ or $E_i$. This takes at least two detachments. Indeed the first antecedent in a leaf giving a record is an implication, and the second is an implication or has eligible shape.

At a paired vertex the two detachments use children in the proof of the first minor. Neither child can be distinguished. At an ordinary spine alone we need $E_i$ as antecedent. Two detachments from 3 or 7 give a conjunction or a negation. Consider the other possibilities.
\begin{itemize}
\item In 1a the second child cannot be distinguished. Otherwise use its test and omit both detachments, which just restore the first minor. If the first child is distinguished, its output satisfies $(*)$, so it cannot have antecedent $E_i$. A third minor is needed and cannot come from a distinguished child since two outputs satisfying $(*)$ cannot detach.
\item In 1b stopping after two detachments requires $E_i$ as the common antecedent of both minors, so neither child is distinguished. Otherwise we need a third minor $A$. If either of the first two children is distinguished, $A$ is outside $\mathcal K$. The first two children cannot both be distinguished, as in the record count. Here we must also consider a witness. It cannot give the second minor since its consequent is existential. If it gives the first, the antecedent $X_j$ cannot be shared by a guard or a selected 6 alone.
\item In 6 stopping after two detachments would make the leaf a selected 6. The third minor $U\lor W$ is outside $\mathcal K$. Suppose both earlier minors $U\to V,W\to V$ come from distinguished children. Neither can come from a witness since then $V$ would be existential and could not lead to the guard. The two vertices cannot both have guards, since that would make $U\lor W$ ineligible. Thus one of $U,W$ has shape $P\to Y$. Use the test for the other child. The minor starting with the formula of shape $P\to Y$ remains valid and gives $V$ at every assignment. We can omit the proof of the child being tested, a contradiction.
\end{itemize}

Let $x'$ count the paired vertices without a guard. Each uses one of the $x$ ordinary leaves since none of the omitted leaves can be paired. If this leaf gives a record, its first antecedent is an implication. Unary steps alone cannot turn it into $P$ or turn the leaf into an existential formula. Thus the proof of the first minor of the selected 6 uses a detachment. Its minor gives a child counted by $c$, since no distinguished vertex can occur in that proof.

It follows that the total number $R$ of records satisfies
\[
                            R\le x-x'+\beta'+c-t .
\]
Unpaired ordinary leaves without guards give at most $x-x'$ records and the bad vertices with guards at most $\beta'$. Of the $c$ children we have already used one at each of the $t$ vertices. Each remaining record needs a further child.

\subsubsection*{Choosing the six cases}

For $7\le j\le m-1$ we want the selected 6 at $j$ and the guard at $j-1$ to be at regular vertices, each with a child. At $j-2,\ldots,j-5$ we require only that every child at each guard belongs to one of the three cases in the definition of regularity.

Let $e$ count the good paired vertices among the $t$ vertices. Before checking for leaves we exclude at most
\[
                       \beta'+e+x'+(\beta'+t)+4t
\]
choices. Indeed at $j$ the paired vertices with guards cost at most $\beta'+e$, and the paired vertices without guards at most $x'$. The guard at $j-1$ costs at most $\beta'+t$, and each of the last four at most $t$.

How many more choices can the leaves exclude? Each excludes at most one since a leaf cannot have both a selected 6 and a guard. A paired leaf without a guard was already counted with $x'$. A witness leaf excludes nothing.

Each consecutive pair starts with one of the $c$ children, a distinguished witness leaf or a child whose output shape was recorded. This last possibility costs at most $R$, since distinguished outputs have distinct shapes and a child starts at most one pair. Thus the leaves exclude at most $1+c+R$ more choices. Here the witness leaves in the pair count cancel since they exclude nothing.

We have overcounted the excluded choices by at least $e-(\beta-\beta'-a)$. At each of the $e$ vertices the second minor is the last child. If counted by $c$ it starts no pair. Otherwise a child violating regularity lies in the proof of the first minor. Take a leaf in this proof. It cannot be distinguished. The subtrees used this way are disjoint since the $e$ parents are distinguished. A guard at such a leaf is repeated and was already excluded. Thus a new choice can be lost only at a bad unguarded leaf with a selected 6 alone. There are at most $\beta-\beta'-a$ of these, since $a$ of the bad unguarded vertices contain remaining ordinary leaves.

Thus the number $f$ of excluded choices satisfies
\[
 \begin{aligned}
  f&\le\beta'+e+x'+(\beta'+t)+4t+1+c+R-e+(\beta-\beta'-a)\\
   &\le 2\beta'+4t+1+2c+x+\beta-a.
 \end{aligned}
\]
We have $c\le\beta-\beta'-1+2g$ and also $c\le\beta-1$. Adding the first bound three times and the second once gives $4c\le4\beta-3\beta'-4+6g$. Using $t\le a-1$, $x=a-\ell_z-1$ and $\beta'\le\beta-a$, we get
\[
 \begin{aligned}
  2f &\le \beta'+6\beta+8a+6g-2\ell_z-12\\
     &\le 7(\beta+a+g)-2\ell_z-12\le7\Delta-2\ell_z-19<2(M-5).
 \end{aligned}
\]
There are $m-7=M-5$ choices of $j$, so we can fix one which remains. The selected 6 at $j$ and the guard at $j-1$ are unique since repetitions give bad vertices.

The selected 6 at $j$ is paired and its vertex also contains the unique guard at $j$. Write $U=P'\lor D'$ for its displayed disjunction and $Y$ for the common consequent. The second minor $D'\to Y$ comes from a child of this regular vertex. Since $D'$ has shape $D_{j-1}$, this child has the guard at $j-1$. Thus the child is itself regular. Could this child consist of an ordinary spine alone? It has a child, so the only possibility is one detachment from 3, giving $Y$ with right conjunct of shape $E_{j-1}$. But then $P'\to Y$ also comes by one detachment from 3, so the same right conjunct must have shape $P$. One is a disjunction and the other is existential.

Thus the vertex at $j-1$ is paired. By literal agreement at detachment the common consequent there is again $Y$, and $D'$ is the disjunction displayed there with one existential quantifier added by the guard. By 12 this quantifier binds no variable free in $Y$.

\subsection{Reading the equations}\label{run:read}

\begin{lemma}\label{tr:read}
Let $z,j$ be as in Section~\ref{run:six}. Let $U$ be the disjunction displayed in the selected 6 at $j$, and $Y$ the common consequent of its two minors. Then $Y$ is existential and the original equations of branch $z$ have a solution.
\end{lemma}

\begin{proof}
In a formula of shape $E_j$ read the left disjunct. Pass down the right through one existential quantifier and repeat until we have read six left disjuncts. Take the six pairs of terms in the equalities on the left of their conjunctions. Replace variables bound on the way down to each pair by 0. Call the resulting six pairs the list of the formula. Taking the list commutes with free substitution. Indeed a variable bound on the way down is protected from substitution, and no variable of a term inserted there becomes bound.

Use the masks and cutoffs of Section~\ref{sk:labels}, allowing every variable the full range of values. Thus we use all integer cutoffs above the size of every term in the proof. At each cutoff a value has a mask, visible only when its number exceeds the cutoff, with the empty mask visible otherwise. Arithmetic and equality use the numbers. Successor preserves even hidden masks, zero and products have empty masks and a sum has the sum of the visible masks.

Make every $C_{h+1}$ false and $D_{r_i}$ true for each $i\ne z$. Give a disjunction of shape $E_j$ one additional way to be true. Read the visible masks of its list at the current assignment, at all cutoffs. Declare the disjunction true if no single assignment to the variables of $U$ gives the same array of masks for the list of $U$.

These evaluations commute with free substitution and depend only on free variables. The additional way to be true preserves 5. In the unique 6 displaying shape $E_j$ we have $U$ itself, so the current assignment suffices. The two quantifier changes preserve 10 and 11 and cannot interfere with the uses of 9 and 12 in the proof. For 13 use the argument of Section~\ref{sk:labels}. At number 0 changing the masks cannot be detected, since the successors before the first binary operation or visible reading cannot exceed any cutoff. This works under quantifiers too. Induction on numbers with fixed masks gives the assertion, since the step quantifier has implication scope. Thus every line is valid.

Let $s$ count successor occurrences in the list of $U$. Choose $s+1$ cutoffs. Give $p$ a number above them all and the singleton mask $*=\{\epsilon\}$ at each. Since $H^*$ holds, some $F_i$ holds. Indeed no outer disjunction has shape $E_j$. Removing initial existential quantifiers from the left disjunct of an outer disjunction gives an implication or a disjunction. For the same reason no branch prefix was made true. Thus we get values for the unknowns making $E_m$ false, since $C_{J_i}$ is false. This forces $i=z$, since $D_{r_i}$ forces $E_m$ to hold in each other branch. Descending through false disjunctions and their vacuous guards gives a false $E_j$. Hence its list agrees in visible masks with the list of $U$ at a single assignment for all cutoffs.

Each successor in the list of $U$ crosses at most one of the chosen cutoffs. Choose a cutoff crossed by no successor. In the list of $U$ erase successors and replace products by 0. We can now read the masks simply by assigning the visible masks to the variables and adding. On the branch side the terms were written with addition alone, so their masks are obtained by the encoding above with $*$ for $p$ and the visible witness masks for the unknowns. We have all six equations, since any six consecutive cases give all six.

View masks as binary trees with leaves $*$ and the empty mask, reducing a pair of empty masks to the empty mask. To add two masks join their trees at a new root and make the same reduction. This is precisely the addition in Section~\ref{sk:four}. Count all leaves of a reduced tree. Each tag now has four leaves. Decode a sum $u+v$ by the following rules, writing $u',v'$ for the decoded terms.
\[
 \begin{array}{c|c}
    v&\text{result}\\ \hline
    T_S&Su'\\
    T_+\text{ or }T_\cdot&u'\\
    y+T_f,\quad f=+,\cdot&u'\,f\,v'
 \end{array}
\]
Decode everything else to 0. The last row uses $v'=y'$ and cannot overlap the earlier rows by size. This undoes our encoding with the decoded witnesses substituted for the unknowns. In particular the six right masks are distinct, since the decoded arguments have distinct numerical values. The six right terms in the list of $U$ are therefore distinct, since we used a single assignment for the whole list.

Let $P',P''$ be the first two left disjuncts read from $U$. We have $P'\to Y$ and $P''\to Y$ in one of the ways listed for an ordinary leaf. Suppose $Y$ is not existential. If $Y$ is an implication, its consequent is the antecedent of the leaf in 1a and a conjunction with that antecedent on the left in 3. These alternatives are distinct since $P',P''$ are existential. Thus $Y$ determines the antecedent. After one detachment from 3 the antecedent is the right conjunct of $Y$. In these cases the two disjuncts agree, and the intervening guard binds no free variable of either since each occurs in $Y$. This contradicts distinctness, leaving only 5. The two antecedents must use different sides of $Y$, since using the same side would give the same contradiction.

Thus $Y$ is either the disjunction of $P'$ and $P''$ in some order, or $\exists x\,A(x)$ with $A$ of shape $P$. Indeed in the existential case both arrows come from 11.

In either case follow the second minors down to $j-5$. Suppose the next one is $D'\to Y$ with $D'$ of shape $D_i$. Its vertex has the guard at $i$. It may be bad, but each child belongs to one of the three cases in the definition of regularity. In particular each satisfies $(*)$, so the list of possibilities for the ordinary leaf still applies.

There is just one existential quantifier on $E_i$ in $D_i$, added by the guard. As we saw in Section~\ref{run:six}, the first minor in a pair cannot have an existential prefix here. No 9 is possible since $Y$ is not universal. Only 5 and 11 remain, since 1a with one detachment would require a child giving $Y$ and neither conjunct of $H$ in 4 can have the shape of $Y$. The antecedent has shape $P$ since in 5 both disjuncts of $Y$ have this shape and in 11 its scope does. This excludes both an ordinary spine alone and a 12 extending a shorter prefix of $H$ to $P$. Thus the vertex is paired. Its second minor again has consequent $Y$ and now has antecedent of shape $D_{i-1}$. If $i>j-5$, the child giving this minor must have the guard at $i-1$, so we can continue. This gives all six arrows to $Y$. None of the five intervening quantifiers binds a variable free in $Y$.

If $Y$ is a disjunction, the third left disjunct must repeat one of the first two. Neither intervening guard can change the term read from that disjunct. This contradicts the distinctness of the six right terms. Thus $Y=\exists x\,A(x)$ and all six arrows come from 11.

Read the pair in $A$ with its internal bound variables replaced by 0. The six pairs in the list of $U$ are instances of this pair, substituting for $x$ the witness of the corresponding 11 with any variables bound by the intervening guards replaced by 0. Indeed substitution is free in $A$, and these guards cannot bind a free parameter of $Y$. This works even for a guard named $x$. After erasing successors and products, the six mask pairs therefore have the form
\[
                       (I(X_i),B(X_i))
\]
for fixed mask contexts $I,B$ made from addition, constant masks and a hole. Here $X_i$ is the mask of the corresponding modified witness.

We claim that $B$ is just the hole. Use the two arguments $\alpha=a=S0+0$ and $\beta=b=S^4(a)+((S^8 0)\cdot a)$ of Appendix~\ref{seq:sec:bound}. The encodings of $a$ and $b$ differ in both summands. Thus if $B$ is a sum both its summands contain the hole. The right summand of $B$ goes from $*+T_+$ to $\widehat{(S^8 0)\cdot a}+T_+$. Either this summand is the hole or its left child is, since a sum cannot give $*$. Hence the input at $b$ contains the encoded product. But the left summand at $b$ has only $|\widehat a|+20$ leaves and the product has $|\widehat a|+41$. Adding masks cannot decrease the number of leaves of either summand, so the left summand cannot contain this input.

Finally, decoding $I(X_i)$ gives a single term context applied to the six decoded arguments. Indeed each $X_i=B(X_i)$ encodes a sum, so both $X_i$ and its right child have more than four leaves. In the decoder table a right operand containing a hole can never become a tag. If it is the hole itself, its right child is not a tag either. If it is a sum, its right child is either fixed or too large to be a tag. Thus at every sum of the context the same row of the table, or the default 0, applies for all six inputs. Decoding recursively and leaving holes in place gives the desired context. This solves the original equations.
\end{proof}

\subsection{The exact count}\label{run:exact}

By Lemma~\ref{tr:read} branch $z$ has a solution and $Y$ is existential. Thus $P'\to Y$ comes from 11. This gives the line we need for our second count. The unique guard at $j$ gives an implication of shape $D_j\to P_{L+1}$.

Return to the original tree. Keep $z,J,L,h$ and the notation
\[
 H=o\land C_J,\qquad P_b=\exists^b H,\qquad P=P_L,\qquad
 X_s=\exists^s(E_m\to C_J).
\]
We have $N\ge1$ since $T<N$.

\subsubsection*{Which leaves have to occur?}

Start each test with $C_{h+1}$ false and $D_{r_i}$ true for each $i\ne z$. Thus all other branches are false and $H^*$ is true. The modifications below are by shape, so they commute with free substitution. As usual, to make the conclusion false we need only make $F_z$ false. In checking axioms we can first evaluate each formula substituted into a schema by the changed rules and then examine the displayed signs of the schema. A change to false at a negative sign or to true at a positive sign is harmless. This includes the step implication of 13, which occurs negatively.

We have already forced $q$ witness leaves, $\ell_z$ leaves 5, a closing leaf and the 9 at $\forall p\,V$ in Section~\ref{run:branch}.

Next make $H$ true. All cases hold. Only a projection from $H$ can fail, since the right conjunct displayed in 13 is a universal quantification of an implication. We must allow both $H\to o$ and $H\to C_J$. In a separate test, if $P_{L+1}$ is missed by 12, make both $P_{L+1}$ and $D_j$ true. Now $E_m$ holds. The only 12 introducing $D_j$ has consequent of shape $P_{L+1}$, which we have just made true. This is impossible, so 12 also occurs at $P_{L+1}$.

It remains to force two implications. Consider the shapes on the path
\[
              D_j,\ E_{j+1},\ D_{j+1},\ldots,\ D_{m-1},\ E_m .
\]
First make $A\to C_t$ false for every $A$ on this path and $t>h$. In a second test make these same arrows false and also $A\to(B\to C_t)$ for arbitrary $B$. Both tests make $E_m\to C_J$ false.

In each test detachment still preserves truth. Rule 9 cannot cross the missed height $h+1$, so if the test makes the conclusion of a 9 false it also makes the premise false. The same holds for 12 by moving one place back on the path, except at $D_j$, where its consequent $P_{L+1}$ is of neither indicated form. In 6, if the last arrow is made false, the second minor is made false too, since the right disjunct immediately precedes the disjunction on the path. The only other possibilities for a positive displayed arrow are in 1a and 1b.

The outer arrow of 1a cannot be affected, since the first antecedent would have to be both on the path and of shape $C_t$. In the inner position the arrow $A\to C_t$ cannot matter since $C_t$ itself is false. Thus in the first test we need 1b ending in $A\to C_t$, a leaf of type $F$. In the second test the second minor of every such 1b is itself made false. Hence we need 1a or 1b ending in $A\to(B\to C_t)$, a leaf of type $G_a$ or $G_b$, respectively.

Together with the $m-1$ leaves 6 for $E_2,\ldots,E_m$ we have so far, excluding $G$,
\[
                   (m-1)+q+\ell_z+1+1+1=m+2+q+\ell_z
\]
distinct leaves. The last three are the closing leaf, the projection and $F$. They are distinct by their antecedents and final arrows. The unary steps include $L$ for $P_1,\ldots,P_L$, $m-2$ for $D_2,\ldots,D_{m-1}$, one more at $P_{L+1}$ and the closing 9, giving $L+m$ in all. To reach the $2M+7+q+\ell_z$ leaves in the construction we still need $m+1$ leaves, including $G$. Two extra unary steps can take the place of one leaf.

\subsubsection*{The price of a proof}\label{tree:price}

Among $P_1,\ldots,P_L$ choose a $P_\nu$ introduced on the left by 12 the fewest times. Say it is introduced $1+c$ times. Then the $p'$ extra steps in the third list of Section~\ref{run:branch} contribute at least as much to both counts $W,T$ as $2c$ leaves would, since $p'\ge Lc\ge4c$.

Call $E_2,\ldots,E_m,D_2,\ldots,D_{m-1}$ the \emph{sides}. Mark all the 6s at $E_r$ and all the 11s introducing $X_s$ with $s\ge1$. Among the other leaves mark the projections from $H$, the 5s into the outer disjunctions and the closing leaves. Also mark the leaves of type $F$. Write $G$ for either $G_a$ or $G_b$. With $A$ any side and $t>h$, the forms are
\[
\begin{array}{ll}
 F & (A\to U)\to((A\to(U\to C_t))\to(A\to C_t)),\\
 G_a & (B\to C_t)\to(A\to(B\to C_t)),\\
 G_b & (A\to U)\to((A\to(U\to V))\to(A\to V)),\qquad V=B\to C_t.
\end{array}
\]
A $G$ leaf has none of the marks. Indeed the rightmost $C_t$ in $F$ cannot be $B\to C_s$, and $A$ cannot be an implication or a closing antecedent. For each leaf take its justification by 6 or 11 if it has one. For $F$, $G$ and the closing leaves we use the displayed shapes. For instance $F$ can also be an instance of 1a if $U=C_t$. In considering detachments from these leaves we need only their shapes, except for $G_a$, where we will check the actual axiom.

For each $2\le r<m$, let test $r$ make $D_r$ true as well as making $C_{h+1}$ false. As above make $D_{r_i}$ true for each $i\ne z$. All $P_b$ of our branch remain false. The conclusion is invalid in each test. Only a 12 introducing $D_r$ on the left can fail to preserve validity in test $r$.

We will show that besides the marked leaves we need one leaf for each distinct label other than $P$, and two more leaves, allowing for the $2c$ leaves above. Give a subtree label $r$ if it contains such a 12 whose conclusion is invalid in test $r$. A subtree without label $r$ is therefore valid in test $r$, by induction. Give a subtree label $G$ if it contains a $G$ leaf and label $P$ if it contains a 12 at $P_\nu$. If this last step occurs $v$ times in the subtree, put $c'=\max(v-1,0)$. Define the price of the subtree by
\[
 \operatorname{price}=\#\text{ unmarked leaves}-\#\{\text{labels other than }P\}+2c'.
\]
Detachment adds the two prices plus one per shared label, counting $P$ twice. A unary step subtracts one for a new numerical label, adds two for a repetition at $P_\nu$ and otherwise preserves the price. Call a proof of price zero \emph{free}. A marked or $G$ leaf is free. Every other leaf has price one.

\begin{lemma}\label{tree:last-two}
The whole tree has price at least two.
\end{lemma}

\begin{proof}
Call a formula \emph{active} if it is invalid in test $j$. We first record when label $P$ is necessary. Consider
\[
                       \exists^s(D_i\to C_t),\qquad 1\le i<m,
\]
where $D_1=P$. A proof of this shape must have label $P$ if $t>h$ or if the formula is invalid in any test $r$. Indeed change only $C_{h+1}$ to false and $P_\nu$ to true. Without label $P$ the subtree has no 12 at $P_\nu$, so every line in it holds. All $D_i$ are now true. If $t>h$ the displayed shape is false. For arbitrary $t$, truth of the formula in this test implies truth in each test $r$ at the same assignment. The existential prefix uses ordinary witnesses in the new test and we can keep these witnesses in test $r$. The value of the consequent is the same in both tests, including when $t=0$.

Call a shape \emph{exceptional} if it is
\[
 P_b\ (b\ge0),\qquad C_t\ (t>h),\qquad
 U\to C_t\ (t>h,\ U\ne P_b\text{ for all } b).
\]
Call $\forall^s(P_b\to C_t)$ with $s\ge0$ and $t>h$ a lift. No lift is exceptional, and it is valid in every test $r$.

We claim every free proof gives one of the following shapes. Here we allow any number of initial existentials on the antecedent, initial universals on the consequent and initial universals on the whole implication. In adding universals we require that a new consequent $C_t$ never be the missing $C_{h+1}$.
\begin{enumerate}
\item The shapes of marked leaves and $G$ leaves, allowing the prefixes just described.
\item $D_r\to V$ with $2\le r<m$ and label $r$. The consequent is neither exceptional nor a lift. If it is a $C_t$, label $P$ is required.
\item $A\to V$ with $A$ a side, $V$ a lift and label $G$.
\item The following two partial applications, with $A$ a side.
\[
\begin{aligned}
 &(D_{r-1}\to C_t)\to(E_r\to C_t) && (2\le r\le m),\\
 &(A\to(U\to V))\to(A\to V) && (V=C_t\text{ or }B\to C_t,\ t>h).
\end{aligned}
\]
The first requires label $P$. The second comes from $F$ or $G_b$ with a first minor $A\to U$ on the list. Record the labels of that minor, and also $G$ in the $G_b$ case. In the latter case the first minor has no label $G$.
\end{enumerate}

For the projections on the list we require label $P$ whenever the antecedent has reached $P_b$ with $b\ge\nu$. Thus $P_b\to V$ on the list always has $V=C_t$, possibly with $t\le h$. An implication on the list with antecedent a side has nonexceptional consequent, and with antecedent $E_r$ it is necessarily a lift on the right and has label $G$. No shape on the list itself is exceptional. In particular a listed implication with immediate consequent $C_t$, $t>h$, has to be a projection.

The list is closed under detachment with disjoint labels, retaining the labels of both premises. To see this, no shape on the list starts with an existential quantifier. Hence the antecedent being detached cannot have acquired a prefix by 12. We have the following possibilities.
\begin{itemize}
\item A marked 6 takes a projection as first minor. Its second minor would require the same label $P$, whether the antecedent of that minor is $P$ or one of the $D_i$ with $i\ge2$.
\item A $G_a$ takes a projection and gives a lift on the right.
\item An $F$ or $G_b$ takes a first minor $A\to U$. For $F$ the second minor would be $A\to(U\to C_t)$ with $t>h$. This requires $U=P_b$, impossible for the first minor. For $G_b$ both minors would need to avoid label $G$, so both would need the same numerical label.
\end{itemize}
A universal put on the consequent before detachment simply gives a universal on the result. No projection or arrow with a side as antecedent can be applied. For the outer disjunction, closing leaves and marked 11s, none of the required antecedents are on the list. This includes the implication $X_0$, since $E_m\to C$ would have to be a projection, and every implication starting with the closing antecedent $H^*$.

There is also no triple $W,W\to U,W\to(U\to V)$ on the list with pairwise disjoint labels. Both applications to $W$ would have to be among the three possibilities just given. If $W$ is a projection, the first application gives an implication with antecedent an implication or a side, whereas the second requires $U$ to be $D_i\to C_t$ or a side. These cannot agree. In particular $A\to(P_b\to C_t)$ has a lift as consequent, so it cannot be $D_i\to C_t$. If $W$ starts with a side, the first application gives an implication whose antecedent is an implication, whereas the second requires $U$ to start with that same side. An initial universal on the first result never works.

We prove the following statements together by induction on subtrees.
\begin{enumerate}
\item Price is nonnegative. At price zero the shape is on the list and the formula is valid in test $j$.
\item At price at most one a shape $\exists^s(E_r\to V)$ with $V$ exceptional requires label $G$, and $V$ has the form $\forall^v(U\to C_t)$.
\item At price at most one an active formula has one of the following shapes, allowing the same prefixes as on the list.
\[
 D_r\to V\,(2\le r<m),\qquad
 E_r\to(U\to C_t)\ (\text{label }G),\qquad
 (A\to U)\to V\ (A\text{ a side}).
\]
\item At price at most one suppose a formula $E_r\to V$, $r<m$, is active or has exceptional $V$. If label $r$ is absent then its actual consequent is valid in test $r$.
\end{enumerate}

For the first statement detachment at zero price uses two zero price proofs with disjoint labels, so the closure check suffices. The leaves hold in test $j$ and 9 preserves validity. A 12 which does not lower the price respects the list, since introducing $P_\nu$ supplies the required label. It preserves validity unless it introduces $D_j$. In that event the resulting consequent would be $P_{L+1}$, excluded for this antecedent on the list.

Suppose now that a 12 lowers the price by introducing label $r$. Its premise has shape $E_r\to V$. The actual consequent fails validity in test $r$, since the new implication fails there. Thus $V$ cannot be a lift. This rules out a premise of price zero. If the premise has price one, its proof lacks label $r$ since the 12 introduces this label. By the fourth induction statement $V$ is nonexceptional and the premise is valid in test $j$. In particular $r\ne j$ since the unique guard at $j$ has exceptional consequent $P_{L+1}$, so the conclusion remains valid in test $j$. It is on the list, since if $V=C_t$ the argument with $P_\nu$ applies also to failure in test $r$.

For the other three statements follow the spine to its initial axiom. If there is a guard on the spine introducing some $D_r$, $r<m$, no further detachment is possible since that antecedent is forbidden. We have the first active shape, and neither of the other statements applies. Otherwise the price is at least the price of the leaf plus the prices of the minor proofs. Equality requires their labels to be pairwise disjoint. No two minors can share label $P$ since this alone would cost two. If the output is active some minor must be active. It then costs at least one, so every other minor and the leaf have price zero.

Consider first an unmarked leaf other than $G$. All minors are on the list with disjoint labels, so there is no activity. We rule out $\exists^s(E_r\to V)$ with $V$ exceptional. No 12 can precede detachment of the resulting antecedent, since no minor starts with an existential quantifier. A 9 before detachment would give a universal and stop the spine. A final 12 gives the wrong antecedent and we can remove any final 9s, since the missing $C_{h+1}$ cannot be crossed. It remains to inspect detachments from the leaf.
\begin{itemize}
\item With 1a, one detachment gives a consequent on the list. Two restore a shape on the list, and any further detachments stay on it. With 1b, stopping after two detachments would require two minors with antecedent $E_r$, both using label $G$. Three detachments would give the triple $W,W\to U,W\to(U\to V)$ ruled out above.
\item In 3 the conjunction after one detachment cannot be $H$ since its first conjunct is on the list. The unaltered consequent in 3 or 1a is an implication whose consequent cannot be a $C_t$ when the antecedent of the leaf is $E_r$. A disjunction from 5 is nonexceptional. In 6 the only possible displayed disjunction would be $E_r$, which is marked. The third minor for 6 cannot be on the list. Axiom 7 gives a negation after two detachments.
\item With 10 the universal minor on the list gives another shape on the list by removing its first universal. A direct 11 with antecedent $E_r$ has consequent $\exists E_r$, which is nonexceptional. With a detachment its minor would already have to be the exceptional arrow or an existential prefix of it, both impossible on the list. The other axioms neither begin with $E_r$ as antecedent nor take an available minor.
\end{itemize}

Now consider a marked 6. Its first minor has shape $P\to Y$ with a possible existential prefix. It is valid in every test $r$, since $P$ is false. To get activity or to reach the shape in the second statement would require both minors. The second has shape $D_{i-1}\to Y$, also with possible existential prefix, where $E_i$ is the displayed disjunction. At least one minor has price zero. If the first minor is free, $Y=C_t$ and the first minor uses label $P$. If the second minor is free, $Y$ is nonexceptional for $i>2$ and $Y=C_t$ for $i=2$. Thus an exceptional $Y$ requires $Y=C_t$ with $t>h$, forcing label $P$ in both proofs. A nonexceptional $Y$ cannot become exceptional by subsequent 9s. For activity the first minor would have price zero and the second would be active. This too would require label $P$ in both proofs.

For $F$ and $G_b$, a single detachment gives the third active shape. Two detachments with $A=D_r$ give the first one. We check that two detachments with $A=E_r$ cost at least two. The required minors, apart from existential prefixes, are
\[
                   E_r\to U,\qquad E_r\to(U\to V).
\]
If the second is free, its right side must be a lift and $U=P_b$. The first then costs at least one and by the second induction statement it also uses label $G$, contrary to disjointness at price one. Thus the first minor must be free and $U$ must be a lift. For $G_b$ the leaf already uses $G$. For $F$ the shape $U\to C_t$ is exceptional, forcing $G$ also in the second minor. In each case we get the same contradiction.

Consider $G_a$. Only 1a can have shape $G_a$. The first antecedent is an implication, the second is a side and the result after these two antecedents is an implication. Indeed 1b, 6 and 7 have implicational second antecedents, and 3 gives a conjunction. A detachment gives an implication from a side to $B\to C_t$, allowing the indicated prefixes. This meets the second and third statements. For the fourth, the minor is valid in test $r$ if label $r$ is absent. In the actual instance of 1a the first antecedent and the final consequent are the same formula $Q$. Any existential prefix put on the first antecedent by 12 before detachment binds no free variable of $Q$, by the side condition in 12. Such a prefix on an implication is evaluated ordinarily in test $r$. Hence $Q$ is valid there, also after 9s. This proves the fourth statement.

A projection cannot be detached, since its antecedent remains forbidden under any existential prefix. For an outer disjunction leaf or a closing leaf the first minor would have to be a branch, a disjunction of branches, a universal over one of these, or an implication from $H^*$, allowing an existential prefix. No such minor is an active shape. After one detachment the outer disjunction gives a disjunction, possibly under universal quantifiers. At a closing leaf the next antecedent would be $H^*$ or $H^*\to(B\to U)$, unless a previous 9 leaves us with a universal formula. None gives $E_r$ as antecedent.

Two detachments at either closing leaf cost at least two. For the first form neither $U$ nor $H^*$ can be free. Removing the leading universals from $H^*$ leaves an implication with atomic antecedent, absent from the list. For the second form neither minor with antecedent $H^*$ can be free. Any existential prefix put on a minor excludes it from the list as well.

A marked 11 cannot even take its first minor. After allowing for 12 this minor has shape $\exists^s(E_m\to C_J)$ for some $s\ge0$. The second induction statement excludes it since $C_J$ is exceptional and stripping its universals leaves an atom. This completes the induction.

The conclusion is active but starts with the closing antecedent $H^*$. Thus it has price at least two.
\end{proof}

Each test $r$ invalidates the conclusion, so all $M$ numerical labels occur. We also forced a leaf of type $G$. The whole tree has $c'=c$, so at least $M+3-2c$ leaves are unmarked. Adding the $M+1$ required 6s, the $q$ required 11s, the projection, $F$, one closing leaf and the $\ell_z$ outer disjunction leaves gives at least $2M+7+q+\ell_z-2c$ leaves. The unary steps include the $L+p'$ introductions up to $P_L$, the $M$ introductions of $D_i$, the extra introduction of $P_{L+1}$ and one closing step. Since $p'\ge4c$, the extra steps cover the possible loss of $2c$ leaves. Hence the lower bounds are
\[
 L+5M+15+2q+2\ell_z\quad\text{lines},\qquad
 L+3M+8+q+\ell_z\quad\text{inferences}.
\]

This proves Lemma~\ref{run:lower}.\hfill$\square$

\subsection{How often must we change our answer?}\label{run:changes}

Fix $b\ge1$. In Kleene's system we are given a proof tree with $K$ lines and $I$ inferences. Every proof tree of the same sentence has at least $K-b$ lines and at least $I-b$ inferences. The actual minima are not given. Does one tree attain both?

Start by answering yes. Enumerate the proof trees of the sentence, starting with the given tree. Answer yes if some tree seen so far attains both current minima, and no otherwise. Eventually we have seen trees attaining the minima separately and, if possible, together. From then on our answer is correct.

Each change from yes to no requires a decrease in at least one minimum. Each minimum can decrease at most $b$ times, so we change our answer at most $4b$ times. Could we do better by waiting longer?

\begin{theorem}\label{run:alternating}
Use Kleene's postulates. Take $K,I,b\ge1$ satisfying the inequalities of Theorem~\ref{run:joint} with $K,I,b$ replaced by $K+1,I+1,b+1$, respectively. Given a tree with $K$ lines and $I$ inferences, we know that no proof tree has fewer than $K-b$ lines or fewer than $I-b$ inferences. We ask whether one tree attains both minima. Any algorithm that starts by answering yes and eventually gives the correct answer on every promised input must change its answer at least $4b$ times on some input.

Suppose an algorithm supplies the sentence and tree on input $n$. As the algorithm varies, the sets of inputs with answer no are precisely the sets on which an odd number of $4b$ fixed programs halt.
\end{theorem}

\begin{proof}
For $1\le j\le4b$ let program $j$ halt at our $j$th change of answer. Since we start with yes, an odd number of programs halt just when the answer is no.

Conversely fix $4b$ programs and let $s$ of them halt on input $n$. At each odd-numbered halt we want to improve one minimum. At the next halt we want to attain the two minima together.

For $b=1$ we list one tree at each step. Earlier trees remain available. The construction can give other trees as well.
\[
\begin{array}{c|ccccc}
s&0&1&2&3&4\\ \hline
\text{lines}& K&K-1&K-1&K&K-1\\
\text{inferences}& I&I+1&I&I-1&I-1\\
\text{common minimum?}&\text{yes}&\text{no}&\text{yes}&\text{no}&\text{yes}
\end{array}
\]
Going from step 2 to step 3 costs one line and saves one inference. The construction below also gives a tree with $K+1$ lines and $I-1$ inferences. This does not change either minimum.

For arbitrary $b$ use Theorem~\ref{run:joint} with starting counts $(K+1,I+1)$. Start with the four pairs of savings in $[0,1]\times[0,1]$. We will enlarge this rectangle $2b$ times, first adding $b$ columns one at a time, then $b$ rows one at a time.

Use two halts for each enlargement. At the first add the new column or row except for the new upper right corner. At the second fill in the corner. Take $R_n$ to be the set after $s$ halts. It is closed downwards. Membership is computably enumerable since we only add pairs. The pair $(1,1)$ is always present, so we can supply a tree with $K$ lines and $I$ inferences as in Section~\ref{run:prices}.

If the rectangle extends to $(x,y)$, the pairs $(x,0)$ and $(0,y)$ give the separate minima $K+1-x$ and $I+1-y$. Both minima are attained together just when $(x,y)$ is present, that is, when $s$ is even.

Finally put $d=4b-1$ and list all $d$-tuples of programs effectively. For $1\le i\le d$ let program $i$ on input $n$ run the $i$th program in tuple $n$ on $n$. Add one program that always halts. The parity for these $4b$ programs differs from that of tuple $n$ on input $n$ for every $n$. Thus $d$ changes cannot suffice.
\end{proof}

\clearpage
\section{Counting sequents in Buss's calculus}\label{eq:buss}

We modify Buss's construction \cite[Sections~2--4]{B} to count the sequents in a proof tree in two ways. We can count each sequent just once, however often we use it, or we can count each occurrence. Both counts include the initial sequents. For the minimum number of distinct sequents we can just as well use lists. Read the tree with premises before conclusions, keep the first occurrence of each sequent and discard unused lines. Conversely, expanding a list with no unused lines into a tree preserves its set of sequents.

\begin{theorem}\label{buss:shortening}
Use Buss's sequent calculus without equality \cite[Section~3]{B}, with one binary function, seven binary predicates and $c$ constants. For each fixed $c$ and $k$ in the ranges below it is undecidable whether a given proof of $\to F$ of length $k+1$ can be shortened.
\[
\begin{array}{lcc}
 \text{What we count} & F\text{ arbitrary} & F\text{ a sentence}\\ \hline
 \text{Distinct sequents} & c=1,\ k\ge201 & c\ge22,\ k\ge208\\
 \text{Occurrences in a tree} & c=1,\ k\ge215 & c\ge29,\ k\ge215
\end{array}
\]
\end{theorem}

We write $\to$ between the sides of a sequent and $\supset$ for implication. The left list is the antecedent and the right list is the succedent. Either can be empty. The initial sequents are $D\to D$ for arbitrary formulas $D$. Free and bound variables have separate names. Only a bound variable can be quantified, and an instantiating term contains no bound variables. For $\forall$ on the right and $\exists$ on the left the eigenvariable must be absent from the conclusion.

Introduction, weakening and contraction act at the beginning of the list on the left or the end of the list on the right. Exchange interchanges neighbors. Each application of a rule gives one sequent. At a conjunction on the left or a disjunction on the right we use just one operand. In a two-premise logical rule the lists of side formulas, called the contexts, agree. We allow arbitrary cuts. For example, for implication on the left and for cut the rules are
\[
\frac{\Gamma\to\Delta,D\qquad E,\Gamma\to\Delta}{D\supset E,\Gamma\to\Delta}
\qquad
\frac{\Gamma\to\Delta,D\qquad D,\Xi\to\Lambda}{\Gamma,\Xi\to\Delta,\Lambda}.
\]

\subsection{The formula and the upper bounds}\label{eq:bussconstruction}

Buss \cite[Section~2]{B} starts with equations of the form
\[
                          H(t/\!/y)=R.
\]
Here $H$ is an unknown term and $y$ is an ordinary variable. Assign terms to all the unknowns simultaneously. The assigned terms may contain ordinary variables. We must be able to get $R$ from $H$ by simultaneously replacing some occurrences of $y$ by $t$, possibly none.

\medskip
\noindent\emph{Seven equations.} Fix a computably enumerable undecidable set $X$. For each input we want seven equations which have a common solution if and only if the input belongs to $X$. The last six must always have a common solution.

Use the six replacements of Appendix~\ref{seq:sec:bound} on p.~\pageref{tiles:five}, reversing the first so that it replaces $a$ by $D$. Write
\[
 L_i\xrightarrow{a,t_i}R_i\quad(1\le i\le5),\qquad
 U\xrightarrow{b,c}V,\qquad
 (t_1,t_2,t_3,t_4,t_5)=(D,b,c,e,T).
\]
For $a,b,c,e$ and the list notation see p.~\pageref{tiles:constructor}, and for $D,T$ see p.~\pageref{tiles:arguments}. Replace $a$ by $y$ in all these terms, including the ends of the lists. For instance $b$ becomes $[y,y]$. Besides the 12 unknowns use two more, $H$ and $Z$. Take the five equations
\[
 H(t_i/\!/y)=(L_1,\ldots,L_{i-1},R_i,L_{i+1},\ldots,L_5)
                       \qquad(1\le i\le5),
\]
where the parentheses denote a product with a fixed bracketing. For the last replacement use another variable $x$ and take
\[
                       Z(b/\!/x)=U,\qquad Z(c/\!/x)=V.
\]

Given a solution from Appendix~\ref{seq:sec:bound}, make the same change in the assigned terms. More precisely, replace every sum $u+0$ by $y$. In the lists this just replaces $a$ by $y$. A replacement strictly inside such a sum leaves it a sum with right summand 0, and no replacement changes a nonzero term to 0. Thus we can omit the replacements inside these sums and carry out the others as before. Take $H=(L_1,\ldots,L_5)$. To get $Z$ put $x$ in $U$ at just the occurrences of $b$ to be replaced by $c$. The same construction with the lists on p.~\pageref{tiles:five} gives a solution of the last six equations whatever the input.

Conversely, why must $H$ be the product we want? All five $t_i$ are sums. A replacement therefore cannot introduce the outermost product. Applying the same observation at each product used for bracketing shows that $H$ already has five factors with this bracketing. Fix $i$. Four equations give the same $L_i$ in position $i$. At least two of these use different arguments, since $b,c,e$ have distinct lengths $1,K,W-1$, where $K\ge21$ and $W=K^2$. At each occurrence of $y$ in the $i$th factor the two substitutions can agree only by leaving it alone. Thus this factor is $L_i$.

Now put back $a$ for $y$ and the original $b$ for $x$, even in the assigned terms. The five equations give the five replacements from $a$. In the first equation for $Z$, changing an $x$ and leaving it alone both give $b$. In the second they give $b$ or $c$. Thus we have the last replacement too.

\medskip
\noindent\emph{Two ground terms.} Use the table on p.~\pageref{eq:replacements} to pass to one binary function and a constant $d$. This time keep variables in both directions. Each term inserted for $x$ or $y$ encodes a sum. It is neither a $d_j$ for $0\le j\le2$ nor an inner term $f(d_j,U)$ in the table, since its first argument $f(d_1,U)$ is none of $d_0,d_1,d_2$. Thus the same decoding argument applies.

We also want ground terms for $y$ and $x$. Put $d_0=d$ and $d_{j+1}=f(d,d_j)$ for all $j\ge0$ and put
\[
                       p_j=f(d,f(d_{j+3},d_1)).
\]
Number the ordinary variables starting with $y,x$. In both the equations and the assigned terms put $p_j$ for variable $j$. To decode, read each $p_j$ as variable $j$ and then apply the table. No operation in the table produces a $p_j$ at its root or at the inner $f$. Also, no proper subterm of a $p_j$ is a $p_k$ or an encoded sum. Thus if we plug $p_j$ and an encoded sum in turn into the same term, reading the $p_k$'s as variables preserves the substitutions. Indeed a substitution strictly below the root can neither create nor destroy a $p_k$ there. This works for arbitrary terms assigned to the unknowns.

\medskip
\noindent\emph{The formula.} Write $H(t/\!/y)=R$ for any one of the seven equations, using $Z,x$ in place of $H,y$ in the last two. Let $p=p_0$ in the first five equations and $p=p_1$ in the last two. Use a separate predicate $P$ for each equation. Form the disjunction $A$ of the six atoms
\[
       P(U_4,a_4),\quad P(R,t),\quad P(H,p),\quad
       P(U_1,a_1),\quad P(U_2,a_2),\quad P(U_3,a_3)
\]
and put $B=\exists z\exists u\,P(u,z)$. The $U_j$ are four more unknowns. The $a_j$ are free variables. Use new $U_j$ and $a_j$ for each equation.

Let $A_i,B_i$ be the formulas for equation $i$. Let $n\ge42$ be the number of quantifiers in the prefix, independent of the input to $X$. Take
\[
             F=\bigl(\forall v_1\cdots\forall v_n
                   (A_1\land\cdots\land A_7)\bigr)
                        \ \supset\ (B_1\land\cdots\land B_7).
\]
The quantifiers bind the 28 new unknowns, the original 12, and $H,Z$, in that order. Any further quantifiers are vacuous. Associate the disjunctions and conjunctions to the right.

\medskip
\noindent\emph{Counting occurrences.} Suppose an assignment satisfies the equation. In counting sequents we use $A,H,R,t$ for their instances under the assignment. Mark the occurrences of $y$ replaced by $t$ in $H$, using $x$ and $Z$ instead of $y$ and $H$ for the last two equations. After encoding, put $w$ in the marked places and call the resulting term $v(w)$. Then $v(p)=H$ and $v(t)=R$. The $a_j$ do not occur in $v(w)$, since the assigned terms use ground terms for the variables. Take $U_j=v(a_j)$.

Put $C=\exists z\,P(v(z),z)$. For each of $w=t,p,a_1,a_2,a_3,a_4$ we get $P(v(w),w)\to C$ in two sequents, an initial sequent and one application of the right existential rule. Five disjunction inferences give $A\to C$ in $6\cdot2+5=17$ sequents. Here is the other premise of the cut.
\[
\begin{array}{rcl}
 P(v(a_4),a_4)&\to&P(v(a_4),a_4)\\
 P(v(a_4),a_4)&\to&\exists u\,P(u,a_4)\\
 P(v(a_4),a_4)&\to&B\\
 C&\to&B
\end{array}
\]
We can use $a_4$ in the last inference since it occurs in neither $C$ nor $B$. Cutting on $C$ gives $A\to B$ in $17+4+1=22$ sequents. Even if this equation fails under the assignment we can deduce $B$ from each atom separately in three sequents, using $6\cdot3+5=23$ sequents in all.

\medskip
\noindent\emph{Counting distinct sequents.} Why did we put $P(U_4,a_4)$ first? The point is to use the same sequent twice. The first three sequents in the display already give $B$ from this atom. So use only the last five atoms to deduce $C$. This takes $5\cdot2+4=14$ sequents. Cut with $C\to B$ to get $B$ from the disjunction of the last five atoms. Now use the third sequent $P(v(a_4),a_4)\to B$ again and apply the disjunction rule on the left. We have used at most $14+4+1+1=20$ distinct sequents.

If this equation fails, keep the assignment to the shared unknowns, put $U_j=H$ for each $j$ and take $v(w)=H$. The last four atoms give $C$ in $4\cdot2+3=11$ sequents. Use the same four sequents in the display and the cut. Deduce $B$ from $P(R,t)$ in three sequents and apply the disjunction rule twice, again using the third sequent in the display. This gives at most $11+4+1+3+2=21$ distinct sequents.

To combine two conjuncts takes three sequents, one for each conjunction rule on the left and one for conjunction on the right. Thus besides the seven proofs we need $3\cdot6=18$ sequents for the conjunctions, $n$ for the universal quantifiers and one for the implication. We get the following upper bounds for proofs of $\to F$.
\[
\begin{array}{lcc}
 &\text{Tree occurrences}&\text{Distinct sequents}\\
 \text{All seven equations satisfied}&n+173&n+159\\
 \text{Last six equations satisfied}&n+174&n+160
\end{array}
\]
We can find a proof within either bound in the second row by enumerating proof trees, since the last six equations always have a common solution.

\begin{lemma}\label{buss:counts}
If a proof tree for $\to F$ has at most $n+159$ distinct sequents or at most $n+173$ occurrences of sequents, then all seven equations have a common solution.
\end{lemma}

We prove the first assertion in Sections~\ref{eq:bussreserve}--\ref{eq:bussrare} and the second in Section~\ref{eq:busstree}. In both we allow arbitrary cuts.

\begin{proof}[Proof of Theorem~\ref{buss:shortening} except for the sentence bound $208$]
For distinct sequents take $n=k-159$ and for trees take $n=k-173$. In both cases $n\ge42$. We can find a proof of length at most $k+1$ by the construction above. By Lemma~\ref{buss:counts} and the construction, there is a proof of length at most $k$ if and only if the input belongs to $X$. Thus if the proof we found has length at most $k$ we answer yes. If it has length $k+1$ we ask whether it can be shortened. A decision procedure for shortening would therefore decide $X$.

\medskip
\noindent\emph{Sentences in trees.} The only free variables of $F$ are the four $a_j$ for each of the seven equations. Replace them by 28 different new constants. We claim that the shortest tree has the same length as before.

To make the replacements in a proof, start at the end and work up. At a universal on the right or an existential on the left, leave its eigenvariable alone throughout the proof of the premise. The eigenvariable is absent from the conclusion, so the two replacements agree there. All other steps use the same replacement in the premises as in the conclusion.

Conversely, in a proof of the sentence first rename all free variables to avoid the 28 names. Replace the new constants throughout the proof by their respective variables. Send any further constants to the last of these variables. No eigenvariable condition changes, since none of the variables we introduce is now an eigenvariable. Both operations preserve the number of occurrences. The first operation may replace the same variable differently in two branches, so the argument is specific to trees. We treat sentences with the distinct sequent count in Section~\ref{eq:bussouter}.
\end{proof}

\subsection{The lower bound for distinct sequents}\label{eq:bussreserve}

\begin{proof}[Proof of the first assertion of Lemma~\ref{buss:counts}]
We show that a proof with at most $n+159$ distinct sequents gives a solution of all seven equations. In the proof attaining this bound, each predicate costs 20 sequents. The five splits of a disjunction on the left and the last introduction of an existential on the right account for six of the 20. Can we count six atomic initial sequents and their six immediate uses? A proof can start with an initial sequent on a whole disjunction. Also a single quantifier inference can change terms in several disjunctions. We must allow for both possibilities.

List the distinct sequents in order of first appearance, retaining one justification for each. Keep only the lines used to prove $\to F$. Each line now has just one justification, but it can have several uses. In particular, an identity $D\to D$ counts as an initial sequent only when that is its justification.

The \emph{shape} of a formula keeps the predicates, connectives and quantifiers, omitting terms and variable names. A \emph{row} of index $j$ has $j+1$ atoms of the same predicate joined by disjunctions associated to the right. Thus a row of index 0 is one atom, and the disjunction $A_i$ is a full row, of index 5. Call the left disjunction rule a \emph{split}.

\medskip
\noindent\emph{Reserving $n+61$ lines.} Reserve one line for each of the following rules with the indicated shapes.
\[
\begin{array}{lr}
 \text{Implication on the right introducing the shape of }F & 1\\
 \text{Universal on the left at each position of the prefix} & n\\
 \text{Both left rules at each conjunction of the }A_i &12\\
 \text{Right rule at each conjunction of the }B_i &6\\
 \text{Split at each disjunction of the }A_i &35\\
 \text{Right rule at the outer existential of each }B_i &7
\end{array}
\]
The rule and shape distinguish all these lines. At each conjunction on the left we specify which conjunct is used.

Here is how we choose them. Test truth of sequents, requiring that if every formula on the left is true then some formula on the right is true. In the first tests the predicates have constant truth values and quantifiers do nothing. Change one truth rule at a time so that $\to F$ fails. The first line failing the test must introduce the specified connective on the specified side. For example, if we make a conjunction always false, a left rule for it is still sound, and the right rule can fail. Cut is sound for every one of these tests.

For each right conjunction and each outer existential make all atoms true and the specified shape false. Thus the line chosen has no atom on the right. For the two left rules test the conjunction twice, ignoring first one conjunct and then the other in evaluating it. In each test make one predicate of the ignored conjunct false and all others true. We get the rule using that conjunct. To get the implication make all atoms false and implications of the shape of $F$ false. In particular all formulas on the left at the chosen line pass this last test. There can be no row there.

We need the universal rules to leave certain positions alone. Call a quantifier inference binding $x$ \emph{active} if some atom immediately under a disjunction has second term $x$ or $f(x,w)$ with the indicated $x$ bound by this quantifier. In testing for a particular universal on the left, make all atoms false and a universal of the specified shape true provided it does not bind such an occurrence. The universal in $F$ has this property. Indeed the only second term which could involve an unknown is $t$, of the form $f(f(s,u),w)$. A legal substitution from outside the quantifier does not change the test for the variable it binds. Thus the first failure gives the required inactive rule. The other rules in the table are inactive by shape. We need inactivity below to keep track of the four free variables in each row.

For the splits, we also need to trace the atoms back to initial sequents. A weakening, for instance, could put an atom on the left without using the initial sequent on that atom. Say that a formula on the left has a \emph{route} in a line if it satisfies one of the following conditions.
\begin{itemize}
\item It occurs on the left in an initial sequent on that formula, or its outermost symbol is neither a predicate nor a disjunction.
\item It has a route in a premise in which it also occurs on the left.
\item It is introduced by a split and both operands have routes in their respective premises.
\end{itemize}
A route belongs to the formula in the line. If the formula occurs twice we need only one route. An atom with a route requires the initial sequent on that atom.

Fix a predicate $P$ and one of the five suffixes of its row of lengths 2 through 6. Use the free term algebra. Its elements are terms, $f$ forms a new term from two terms, and in testing the end sequent each free variable denotes itself. Make $P$ false and all other predicates true. Evaluate quantifiers as usual. Give a disjunction one additional way to be true, namely that it has the shape of the suffix and the values of its second terms are pairwise distinct. The end sequent fails. Indeed, whatever values the universal variables take, the six second terms
\[
                      a_4,\ t,\ p,\ a_1,\ a_2,\ a_3
\]
have different values. The compound $t$ has a compound first argument and $p$ has first argument $d$.

In testing a line require truth on the left only for formulas with routes. Test validity for all assignments. The first failure must be a split of the specified shape, with distinct second terms and routes for both operands. To see this, a side formula with a route in a premise still has a route in the conclusion. For the other rules use the usual truth arguments, omitting the requirement for an operand on the left if it has no route. At a split, if one operand has no route, use that premise. If both have routes, their disjunction has one and the inference can fail only by the extra way of being true.

Use such a failure for the reserved split. For atoms $D,E$ of the same predicate we have reserved neither $D\lor E\to D\lor E$ nor $D\lor E\to E\lor D$, since both pass the test. Nor have we reserved $D\lor G,D\to D$. At a failing split here the first premise gives $D$ a route, so the side occurrence in the conclusion has one too.

\medskip
\noindent\emph{Initial sequents and their uses.} For each predicate call the second terms of its atomic initial sequents its \emph{columns}. Here $c$ counts the columns for this predicate, independently of the number of constants in Theorem~\ref{buss:shortening}. Write $c+b$ for the number of lines immediately using such an initial sequent. No inference can use two different atomic initial sequents. At a split the succedents agree, at a right conjunction the antecedents agree and at cut the cut formula agrees. The two premises for implication on the left cannot both be atomic initial sequents. Since every initial sequent has a use, $b\ge0$. If $b=0$, each column determines just one initial sequent and that sequent has just one immediate use.

None of these uses is reserved. By shape the only possibility is a split with one premise $D\to D$. The other would have to give $D$ from an atom or disjunction in which no second term is that of $D$. This is impossible. In the term algebra assign the variables their own values and make exactly the atoms with that second term false.

Thus we have at least $2c+b$ more lines for each predicate. Call a line outside the reservations, atomic initial sequents and their immediate uses a \emph{spare}. Every active step is a spare since its premise has a disjunction in a formula.

If a route stops at an initial sequent on a disjunction, we can no longer count the initial sequents on its individual atoms. An initial sequent on a row of index $j$ with $1\le j\le4$ is a \emph{stop}. For each predicate let $s$ count the different indices of its stops. We have $s$ spares, even if we count only one stop per index. Say that index $j$ is \emph{reached} if, starting from such a stop $R\to R$, we can follow $R$ on the left to the second premise of a split introducing $D\lor R$, with $D$ an atom of the same predicate. At each step $R$ need only occur on the left in both the premise and the conclusion. Write $r$ for the number of reached indices. We will count one further spare, called a \emph{representative}, for each of these $r$ indices.

\medskip
\pdfbookmark[3]{Two more lines}{buss-funded}
\noindent\emph{Two more lines.}\phantomsection\label{eq:bussfunded} In the proof with 20 sequents for one predicate, the two remaining lines were an existential on the left and a cut. What can take the place of the cut?

Call a predicate \emph{funded} if the proof contains a left introduction of
\[
                       \exists x\,P(u,v)
\]
in which $x$ occurs in $v$, some assignment gives $v$ a value of the form $f(d,w)$, and the instance of the atom in the premise has a route. We also say that the row is funded. The introduction is a spare. It cannot use an atomic initial sequent since its eigenvariable occurs in the instance and must be absent from the succedent of the conclusion.

Call $\exists x\,P(u,v)$ over a funded predicate \emph{pure} whenever $x$ occurs in $v$. Here we drop both the assignment and the route requirement. A disjunction of two pure formulas is pure too. Give each pure formula the predicate of its leftmost atom. We will also use the word \emph{guard} for a pure formula or an atom of a funded predicate with zero, one or two existential quantifiers.

Follow a pure formula on the left towards the end sequent. As long as it is a side formula it keeps its predicate. At exchange or contraction follow the surviving copy. At a split, if both operands are pure, keep the first predicate on their disjunction and charge the line to the second. If just one is pure, charge the line to its predicate. At any other step consuming a pure formula on the left, including a cut on it, charge that line to its predicate. With a quantifier rule, purity and the predicate are the same before and after substituting a term from outside the pure formula. Thus a charge determines one predicate. For each funded predicate we obtain a charge by starting with the existential just counted. Indeed we can keep following the predicate, using any one of the later uses at each step, until it gets a charge, since the end sequent has empty antecedent.

We charge only for an occurrence we have followed from the left existential. In particular we never charge for consuming the $G$ introduced by weakening in $G,D\to D$ from an atomic initial sequent $D\to D$.

Each charge gives a second spare. By shape it is neither reserved nor one of the left existential introductions counted above. It cannot use an atomic initial sequent $D\to D$. A cut with this premise would repeat the other premise. At a split the other premise would have to be $G\to D$ with $G$ pure. Make exactly the atoms with the second term of $D$ false as before. Each pure existential can avoid this term since changing the value of $x$ changes the value of $v$, so $G$ is true. At implication on the left we would need $G,D\to$ with $G$ pure, impossible with all predicates true. There is no other binary rule which consumes a formula on the left. Neither of the two spares is active, since in a pure formula no atom is immediately under a disjunction.

\medskip
\noindent\emph{Tracking the second terms.} In addition to the stops and representatives we count $y$ more spares per predicate. Take $y=2$ for a funded predicate as above. For an unfunded predicate we will prove
\[
          y\ge1,\qquad y\ge2\ \text{if }s\le1,\qquad y\ge3\ \text{if }s=0.
\]
We will also need $y\ge2$ in the case $c=s=r=2$, $b=0$. We choose these spares and the representatives in Sections~\ref{eq:bussprep} and~\ref{eq:bussrare}. All the lines counted must be different. The representatives are inactive. For an unfunded predicate some of the $y$ lines can be active. We specify below what we will need from them.

Put aside the $y$ lines for each predicate. At each active step still available charge the name of its instantiating term or eigenvariable. Each free variable has its own name and every other term has the common name 0. This 0 is a label, independent of the value of the term. Count a name only once in the whole proof. Let $\epsilon=1$ if 0 is uncharged and $\epsilon=0$ otherwise.

The four names of $a_1,\ldots,a_4$ are private to the predicate. For each predicate \emph{protect} each of its four private names that we have not charged. Also protect 0 if $\epsilon=1$. If $m$ names are protected we have charged $4+\epsilon-m$ private names. Thus we have counted at least
\[
              n+61+(1-\epsilon)+
              \sum_{\text{seven predicates}}(2c+b+s+r+y+4+\epsilon-m)
\]
lines.

Mark a protected free variable with its name. Mark a term with 0 if it has the form $f(f(u,v),w)$ and 0 is protected. Leave all other terms blank. In particular $p_0$ and $p_1$ are always blank. Call the list of marks, including blanks, on the second terms of a row its \emph{profile}. Write $g$ for the number of blank columns. We claim that
\[
               m+g\le c,\qquad 6\le m+(r+1)g,\qquad g\ge1 .
\]
Repeat the five split tests, with just one change. Require for the extra way of being true that the disjunction also have the profile of the specified suffix of the original row. Take the marks of the terms as written and test distinctness on their values. The six original positions have the $m$ protected marks once each and $6-m$ blanks.

Why does the substitution argument for quantifiers still work? A mark can change only when we substitute for $x$ in a second term $x$ or $f(x,w)$ under a disjunction. In the first case the substituted term must have a protected name. In the second case the substitution must put a compound term for $x$ with 0 protected. Both are impossible at the steps where we charged names.

For the active steps set aside in the $y$ lines, we require that passing each test in all premises imply passing it in the conclusion. We allow at most one exception for each unfunded predicate, only in its own five tests. For that step it suffices to prove the following. Assuming the other steps satisfy the conditions just given, the exceptional step either uses an unprotected name or preserves the test, for each of the five tests. In particular exceptions for different predicates do not depend on one another. We verify this last condition at the end of Section~\ref{eq:bussrare}.

Thus for each suffix we get a split with the required profile, distinct second terms and routes for both operands. Start with the split for length six. The second term of the first atom is a column. Follow the route for the remaining row back until we reach either its split or an initial sequent. At another split the first operand has a route, so take its second term as the next column and continue. If we get to a single atom its second term is a column too. If we meet a stop, its index is reached. Restart with the test for the suffix of that length. We keep the required profile, though the terms can change. The lengths at which we restart strictly decrease.

The six positions are now divided into at most $r+1$ blocks. In each block the columns used are distinct. Every protected mark needs a different column, and there is at least one blank position. At most $g$ blanks can occur in any one block. This proves all the claims.

\medskip
\noindent\emph{Fourteen sequents per row.}\phantomsection\label{eq:bussarithmetic} We first show why the stated estimates for $y$ suffice. We give the proofs on pp.~\pageref{eq:bussprep}--\pageref{eq:bussrareend}.

Group the terms for one predicate as
\[
                (4+\epsilon)+(2c+2r-m)+(s-r+b+y).
\]
If $r=0$ the first two terms give at least 12, since $c\ge6$ and $m\le4+\epsilon$. If $r\ge1$ they give at least $12+\epsilon$. Indeed
\[
                2c+2r-m\ge m+2g+2r\ge8.
\]
For $r=1$ use $m+2g\ge6$. For $r=2$ we have
\[
                3(m+2g)\ge2(m+3g)\ge12,
\]
with equality only for $m=0$ and $g=2$. For $r\ge3$ we have $m+2g+2r>8$. Indeed equality would require $r=3$, $m=0$ and $g=1$, contrary to $6\le m+(r+1)g$.

For a funded row $y=2$, so the row costs at least 14. An unfunded row costs at least $14+\epsilon$. For $r=0$ use $s+y\ge3$ and for $r=1$ use $s-r+y\ge2$. For $r\ge2$ the one spare suffices unless $m=0$, $c=g=s=r=2$ and $b=0$. This is where we need the extra spare.

\leavevmode\phantomsection\label{eq:buss159}Including the reservations, the count is at least $n+61+7\cdot14=n+159$. Equality leaves no sequent to charge for the common name 0. Thus $\epsilon=1$, all seven rows are funded and $s=r=0$ in each. Each has exactly six columns, six identities on atoms and six immediate uses. These 84 sequents and the 14 charges for the funded rows account for all the sequents outside the $n+61$.

\medskip
\pdfbookmark[3]{Reading the equations at equality}{buss-equality}
\noindent\emph{Reading the equations at equality.}\phantomsection\label{eq:bussequality} We use just two consequences of attaining the bound. All seven predicates are funded and there are at most 14 spares. Thus there are exactly 14. For each predicate these are a left existential as on p.~\pageref{eq:bussfunded} and a step consuming a pure formula on the left. Thus any cut must be one of the latter seven steps, since cutting with an atomic initial sequent would repeat a premise. In particular every cut formula is pure.

We first show that except for $\to F$ every line has exactly one formula on each side. Work backwards from the end. No contraction is possible since none of the lines counted can be a contraction. An exchange needs at least two formulas on one side of its conclusion. A weakening from an atomic initial sequent would also have two, and there is no other allowance for weakening. A cut at the end is impossible. One premise would be $\to G$ or $G\to$ with $G$ pure, impossible by making all predicates false or all true, respectively. Thus the last step is implication on the right.

Continue backwards. On the left we can have a formula obtained from the antecedent of $F$ by instantiating universals and taking conjuncts or disjuncts, an atom, or a pure formula. On the right we can have a conjunction of the $B_i$ or a single $B_i$, an existential over an atom, an atom, or a pure formula. These assertions follow together with the assertion about the number of formulas. For the logical rules pass to the immediate constituents or the instance. For example, a disjunction on the right has to be pure, so both its disjuncts are pure. A single existential over an atom gives an atom on either side. At a cut giving $D\to E$ the premises must be
\[
                         D\to G,\qquad G\to E .
\]
Indeed the second premise must have $E$ on the right since all its antecedents are true with all predicates true. Thus $G$ is alone on the right in the first premise, which must have $D$ on the left since $\to G$ fails with all predicates false. This also proves the assertions for a line with several uses, since every line has a path to the end.

In fact no disjunction occurs as a formula on the right. It would have to be pure. Trace it back through side occurrences. It cannot start at an initial sequent, and the only right disjunction rule we could afford would immediately use an atomic initial sequent. Neither operand of a pure disjunction is an atom. This rules out cuts on disjunctions, so in tracing the lines back from the end we never get a pure disjunction on the left either.

Fix a predicate $P$. The pure existential introduced on the left for $P$ can leave the antecedent only at a cut. Thus the second of the two extra steps for $P$ is this cut and there is no other cut for $P$. Write its formula as
\[
                         C=\exists x\,P(u(x),v(x)).
\]
Here $x$ occurs in $v(x)$. Follow any single existential over a $P$-atom on the right towards the end. It must either reach the cut on $C$, or become the inner existential of $B$. In the first case it is $C$. In the second case it has the form $\exists u\,P(u,z_0)$, where $z_0$ is the term used to introduce the outer existential of $B$. This term is unique since the outer introduction is reserved and can neither use an atomic initial sequent nor be one of the two extra steps.

Which second term can bypass $C$? Let $e$ be the eigenvariable at the left introduction of $C$, with premise
\[
                       P(u(e),v(e))\to D .
\]
Trace this premise back, keeping its antecedent, taking the first premise at a cut and either premise at a right conjunction. We get to the initial sequent on this atom. Follow the same path forward. The first change of succedent must introduce an existential, since a right conjunction can join only the $B_i$ and their conjunctions, and we cut only on pure existentials. It cannot give $C$. To leave $C$ on this path would require the cut for $P$, which comes later than the left introduction. And $D=C$ would give $C\to C$ at the introduction, a line with no possible use. Indeed only the cut could use it and would repeat the other premise. There must be a change, since $e$ occurs in $v(e)$ and cannot occur in $D$. Thus
\[
                               z_0=v(e).
\]
This term contains $e$ and cannot have the form $f(f(s,t),w)$, since $v(x)$ can take a value with first argument $d$.

\leavevmode\phantomsection\label{eq:bussassignment}Finally, each universal on the left must be reserved. Its body is nonatomic, so it cannot use an atomic initial sequent, and the 14 extra steps are the left existentials and cuts. Read the terms used at the $n$ reserved rules as one assignment to the prefix. To see why the same assignment works throughout the proof, trace the antecedents back from the end again. A cut keeps the antecedent in its first premise and gives a pure existential in its second. Such an existential can give only an atom on going farther back. Thus every row of length at least two on the left comes from the antecedent of $F$ by the specified universal substitutions and by taking conjuncts and disjuncts. In particular, the reserved split of the row of length six for $P$ splits the assigned row itself.

Both operands have routes. There is no initial sequent on a disjunction, so these routes give all six atomic initial sequents of the assigned row. Follow each atom on the right to its first existential. Thus each of the six atoms is an instance of $P(u(x),v(x))$ unless its second term is $z_0$. Neither $t$ nor $p$ can equal $z_0$, and at most one of the four free variables can equal it. Hence $v(x)$ has both a compound instance and a variable instance. It must be $x$. In particular
\[
                           u(p)=H,\qquad u(t)=R
\]
after the assignment, with the corresponding changes for the last two equations. Decoding as above gives a common solution of all seven equations.

It remains to justify the count of representatives and the additional spares for unfunded predicates. We do this in Sections~\ref{eq:bussprep} and~\ref{eq:bussrare}.

\subsection{Initial sequents on disjunctions}\label{eq:bussprep}

Recall from Section~\ref{eq:bussreserve} that a stop is an initial sequent $R\to R$ on a row with two through five atoms. Why can't we just charge the first use of this sequent too? A quantifier rule using it may already be needed for a private variable. We follow $R$ further in this case. There is another difficulty. If two of the sequents we are following are premises of the same inference, we may have to keep following one of them after the inference.

Here and below, a row of index $k$ has $k+1$ atoms. A \emph{proper row} has $1\le k\le4$. Call a formula on the right of type $i$ if it is built from proper rows of predicate $P_i$ by conjunction and quantification. We refer to the leftmost proper row immediately under a quantifier, reading from left to right, and record its predicate and index. For instance, in
\[
                    R\land\exists x\,S
\]
with $R,S$ proper rows we record the pair belonging to $S$. A formula on the right for which we record a pair will always begin with a quantifier or a conjunction. In a conjunction both operands will be nonatomic. When the predicate can vary we use the same convention for recording a pair.

For each reached index $j$ of predicate $P_i$ start at one of the corresponding identities. Follow a use leading to the split in the definition of reached. Keep doing this until an atom has been put in front of the row. As long as we have to reach the split, each step either retains the row on the left or is this split itself. After it we may follow any use. We specify when to continue below. If we do not continue, use the conclusion of the inference as representative.

While we continue we have a sequent $R\to Q$ of one of the following forms.
\begin{enumerate}
\item The initial identity.
\item On the left we have a row of predicate $P_i$ of index $k\ge j$, possibly enlarged by quantification and by disjoining pure formulas on either side. On the right $Q$ is of type $i$, with recorded pair $(i,j)$.
\item On the left we have a conjunction of two or more full rows as in the antecedent of $F$, possibly enlarged by the same operations. On the right $Q$ is built from proper rows, now possibly of several predicates, by conjunction and quantification. Its recorded pair is $(i,j)$.
\end{enumerate}
In this description only shapes are prescribed. In particular the terms in a row can change at a quantifier rule. The index in the second case is unambiguous. The pure formulas have only existentially quantified atoms at the ends of their disjunctions, whereas the row consists of bare atoms.

Process the sequents in proof order, so that at any step we know which of its premises we have followed to that step. At each line choose just one next use for each pair we are still following. In this way each premise carries at most one pair. If a premise is repeated in the same step, count it just once. The two sides of every sequent on the list contain disjunctions. An inference using such a sequent cannot also use an atomic identity. In a cut the cut formula would have to be atomic. In a logical rule with two premises either the common contexts exclude the identity or the common succedent or antecedent would have to be atomic.

First suppose we are following just one premise to the inference.
\begin{itemize}
\item At a quantifier rule continue. Quantification on the right of the initial identity makes the first record of $(i,j)$. Quantification on the left cannot change the initial row before the split. Elsewhere quantification preserves the forms above.
\item At a reserved left disjunction continue by putting an atom in front of the row. The premise can only be the second one. The initial identity is impossible here. Otherwise the other premise would say $A\to R$ for an atom $A$ whose second term does not occur in $R$. Make just the atoms with that second term true in the term algebra.
\item At a reserved left conjunction continue with the third form. A reserved right conjunction, right existential or implication cannot use $R\to Q$, since the corresponding formula on the right in the premise contains no disjunction.
\item At a charge for a funded row continue. The only possibility is a left disjunction with the other operand pure. Indeed neither $R$ nor $Q$ is pure, and $R$ is nonatomic. An implication on the left with $R\to Q$ as first premise would need $D,R\to$ with $D$ pure to consume a pure occurrence. This fails when all atoms are true. In the disjunction case $R$ itself changes, so the initial identity cannot be the premise we are following.
\end{itemize}
Otherwise stop. In particular we can stop at a split which is neither reserved nor charged to a funded predicate.

Now suppose we are following both premises. The right formulas determine the pairs, using the row itself at an initial identity. Thus the pairs could not differ at a left disjunction. At implication on the left the first premise would have one more formula on the right than the second, also impossible. There are two cases.
\begin{itemize}
\item At a right conjunction the left formulas are the same. Continue the pair recorded by the new conjunction, charging the step to the other. If both premises were identities the pairs would be equal. If one is an identity its row is unquantified, so we continue the other pair.
\item At a cut
\[
                       R\to D,\qquad D\to Q
\]
continue the second pair, charging the cut to the first. Neither premise can be an identity, since then the conclusion repeats a premise. If the second premise has the second form, $D$ must be a quantified row with the index recorded on the right of the first premise. Indeed a formula built on the right cannot contain a pure disjunct of the kind used on the left. Thus if both premises have the second form, the index on the right of the second is at most the index of the row in $D$, which is at most the index of the row in $R$. If $R$ has the third form, the conclusion has that form too. The second premise cannot have the third form, since that would put a full row in $D$ on the right of the first premise.
\end{itemize}
A cut of this kind cannot consume a pure formula. Neither the right conjunction nor the cut can be reserved or active. In both cases, if the row on the left of the conclusion still has to reach a split, keep following it there. It is the row on the left that must reach the split, whichever pair we continue.

No path can reach $\to F$ in one of the three forms. This gives different spares for the reached indices, all inactive and separate from the stops and the charges for funded rows. It remains to separate them from the charges for unfunded rows.

\medskip
\pdfbookmark[3]{The splits for an unfunded row}{buss-ordinary}
\noindent\emph{The splits for an unfunded row.}\phantomsection\label{eq:bussordinary} In the proof giving the upper bound, each of the last five atoms can give the same existential formula in one step. The fact that we could then use an eigenvariable on the left was essential. When the predicate is unfunded we will count the extra sequents required in place of this inference.

We need two restrictions on the routes from the split tests. We give the restrictions first, including how to choose between the premises of a cut. All choices are made once in proof order, for all the unfunded rows at the same time.

In testing row $i$ make just the atoms of predicate $P_i$ false. Allow the following additional way for
\[
                            \exists x\,P_l(u,v)
\]
to be true. The row $l$ must be unfunded, $x$ must occur in $v$, and with the other names fixed we must be able to give $x$ a value making $v$ of the form $f(d,w)$. Call this the additional existential clause. It does not change the value of $B_i$, whose outer existential is over a quantified formula and whose inner one does not bind in the second term.

For a \emph{restricted route} use the same rules as for a route in Section~\ref{eq:bussreserve}, with the following changes when passing to a premise with the same formula on the left.
\begin{enumerate}
\item Do not pass through a right existential satisfying the additional existential clause for every assignment.
\item At a cut on a pure formula use only the second premise. Do the same for implication on the left with pure consequent. For disjunction on the left prefer a pure operand if there is one, the second if both are pure. At a cut on a formula which is not pure use only the first premise if the second has just the cut formula on the left.
\item At any other cut, look for an atom on both sides of the conclusion with a restricted route in a premise. If there is one, choose one such premise and use only that premise.
\end{enumerate}
These conditions concern passage through a side formula. To start a route for a disjunction just introduced on the left still requires routes in both premises. All formulas other than atoms and disjunctions are allowed as starting points.

We sometimes require more. Call a restricted route \emph{strict} if we also use the following rule each time we follow an atom $P_l(u,v)$ of an unfunded row. Do not pass through a right introduction of $\exists x\,P_l(U,V)$ with $x$ in $V$ and with $v$ the instance of $V$ used there. If the atom itself occurs on the right as well, any restricted route for it suffices there. In a split both routes must be strict.

For each length from two through six we can find a split into a head and tail of that total length, of predicate $P_i$, with distinct second terms and restricted routes in the two premises. For lengths two through five we can require the route for the tail to be strict.

To see this, give a disjunction the additional way of being true that it is a row of the specified length and predicate, with distinct values of its second terms. Require truth in the antecedent only for formulas with restricted routes. For the stronger result add one more condition to the extra disjunction clause. All the second terms in the tail must have values of the form $f(d,w)$. For an atom or disjunction on the left all of whose second terms have this form, require truth only if it has a strict route. Here we read just the atoms reached through disjunctions alone.

The end sequent fails either test. In the term algebra give the private variables distinct values $p_j$, $j\ge2$. The last four second terms then all have the required form. The second term in the second position has a compound first argument, so cannot equal any of these values. The clauses commute with substitution, since the extra conditions use values of terms and occurrence of a bound variable, and a substituting term contains no bound names.

Look at the first failure. For the side formulas we can carry the requirements from a premise to the conclusion. At a right existential the new formula must be false, so the step is allowed by rule 1. In the stronger test a forbidden instance for a strict route would make the existential true by the additional clause. At an eigenvariable rule a change in the value of that variable leaves all the side formulas and their second terms unchanged. The preferences in rule 2 suffice since pure formulas are true. In the last case of rule 2 the first premise forces truth of the cut formula, which is all the second premise needs. In rule 3 the repeated atom itself settles the sequent. This is why we allowed an atom occurring also on the right to use any restricted route.

The ordinary verification for the principal formulas now applies with two exceptions. For a left existential using the additional clause there cannot be a route for the eigenvariable instance in the premise, since the row would then be funded. So the premise already fails. At a left disjunction, if either operand lacks the required route, its premise fails. If both have the required routes, so does the new disjunction, since if all its second terms have the required form, so do those of each operand. Thus failure can occur only by the extra disjunction clause. This gives the split asserted above.

We will also use the test without any extra disjunction clause. The same verification gives no failures. In particular, if $A$ is an atom of the unfunded predicate $P_i$ and $A\to Q$ occurs with $Q$ of type $i$, then $A$ has a restricted route there. Indeed $Q$ is false in this test, since quantification in $Q$ is over formulas containing a disjunction.

\medskip
\noindent\emph{Charging an atom.} Fix an unfunded $P_i$ and write $A=P_i(u,v)$. We will charge spares to second terms like $v$, counting a line only once. The point of the next list is to describe all the ways to carry $A$ on the left without paying for it.

We call a line \emph{simple for $A$} if it has one of the following forms.
\[
  A\to C,\qquad A\to A,D,\qquad D,A\to A,\qquad D,A\to .
\]
In the first form $C$ can be any of the following.
\[
 \begin{gathered}
 A,\quad A\lor E,\quad E\lor A,\quad A\land E,\quad E\land A,\quad
 E\supset A,\quad \forall x\,A,\\
 \exists x\,E\ \text{with instance }A,\qquad
 \exists x\exists z\,P_i(U,V).
 \end{gathered}
\]
In charging spares to $v$ below we make an exception for simple lines of the second and third forms. In either case there must be no immediate premise $A\to E\lor G$. In the third form $D$ must also be nonatomic and fail the purity test even if all predicates are regarded as funded. This exception lets us carry a companion formula through a cut.

Start with $A\to A$. At an immediate use of any atomic initial sequent, if $A$ occurs on the left in a premise and in the conclusion, the conclusion is simple for $A$. Indeed right introduction with $A$ principal in the premise gives one of the displayed formulas. For a right universal, the eigenvariable cannot occur in the atom retained on the left. Weakening gives one of the middle forms, and left negation or implication using the identity gives the last form if the succedent becomes empty. A cut would repeat a premise. At a split with an initial sequent the left context is empty, so $A$ cannot survive there.

At a reserved step a simple premise carrying $A$ stays simple if $A$ survives. A left rule changes just the formula before $A$, if any. A right existential can change a single existential into a double one. The shape of a reserved right conjunction is impossible as the only conclusion on the right of $A$ alone, by making just $P_i$ true. With two formulas on the right a right rule can change the last, leaving $A$ first. The reserved implication cannot have $A$ on the left.

For each $A$ look for the first line with a restricted route for $A$ which either fails to be simple for $A$ or is a spare outside the exception. If such a line exists, it is a spare outside the exception. It has a permitted premise with a restricted route for $A$, simple for $A$ and either outside the spares or covered by the exception. Use the line as a charge for $v$, subject to a provision about quantifiers below. Also charge for $v$ any split
\[
                             A\lor R,A\to A
\]
where $R$ is a row of the same predicate. The latter is a spare by our choice of reserved splits and by the extra atom on the left of each premise.

These charges determine the atom. For a single premise this follows since $A$ is last on the left in a simple premise for $A$. For two premises of a logical rule, two different surviving atoms would require different last atoms in the common left context. In the special split the conclusion contains just one atom as a formula on the left. At a cut suppose two different atoms $A,D$ survive from simple premises, one from each. Write the cut as
\[
            \Gamma\to\Delta,E,\qquad E,\Xi\to\Lambda .
\]
We can suppose both premises are permitted. Then $\Xi$ cannot be empty. Also $A$ is absent from $\Delta$ and $D$ from $\Lambda$, by rule 3. Thus the second premise must be $E,D\to$, and the first is $A\to E$ or has $E=A$. In the first case the conclusion, in the second case the second premise, is $A,D\to$, impossible.

Neither charge can be one of the two for a funded predicate. For the first charge a left existential counted for a funded predicate would need a premise $D,A\to A$ or $D,A\to$ with $D$ an atom of that predicate with a route. The latter sequent is impossible. The former is outside the exception and cannot be reserved. To be an immediate use of an atomic initial sequent it must be a weakening of $A\to A$, giving no route for $D$.

For the charge consuming a pure formula the permitted premise must carry this formula on the left, by rule 2. Again $D,A\to$ is impossible when $D$ is pure. A premise $D,A\to A$ with $D$ pure is outside the exception and cannot be reserved, since a reserved split starts with an atomic operand. Its only possible use of an atomic initial sequent is the very weakening excluded from charges for pure formulas. The special split consumes no pure formula.

\medskip
\noindent\emph{The provision about quantifiers.} We must still be able to use the profile tests after setting aside the lines charged for second terms. Say a formula is \emph{certainly true} or \emph{certainly false} if this follows by giving all the $P_i$-atoms the value true, leaving all other atoms undetermined. Evaluate from the atoms up, using a connective only when the values already determined force the answer, with two conventions. Quantifiers preserve certainty and a disjunction can be certainly true by either operand but is never declared certainly false. Thus these certainties hold in every profile test for a different predicate.

Use the first charge at a quantifier inference only if some formula on the right is certainly true or some nonatomic formula on the left is certainly false. Then the line passes all the profile tests. For $P_i$ itself this follows because $A$ has a route and is false. For the other predicates use certainty. A certainly false formula on the left cannot be a disjunction, so has a route.

What if the provision excludes the line? Its simple premise shows that the conclusion has one of the forms
\[
\begin{array}{ll}
                  \Gamma,A\to D &\quad D\text{ not certainly true},\\
                  D,\Gamma,A\to &\quad D\text{ not certainly false},
\end{array}                                                    \tag{*}
\]
where $\Gamma$ consists of guards. Indeed a retained $A$ on the right gives certainty. A quantifier acting on the right of $D,A\to A$ does too, since the body must be an atom of $P_i$. In the remaining cases the quantifier acts on the sole right formula or on the first of the two left formulas with empty succedent.

Whenever either line in $(*)$ occurs, charge the first such line for this $A$ to $v$, allowing $D$ and $\Gamma$ to vary. We check that this is a spare, with no quantifier inference and no consumption of a pure formula. In each excluded case one premise would already have one of the two forms.
\begin{itemize}
\item Quantification preserves the two conditions on $D$. If a quantified guard is introduced on the left its instance is a guard too.
\item At a right conjunction use a conjunct not certainly true. At a left conjunction introducing $D$ use the indicated conjunct, which cannot be certainly false. At a reserved split use the atomic operand in the second form. In the first form a conjunction or reserved split could not introduce a guard. The reserved implication cannot have $A$ on the left.
\item A use of an atomic initial sequent retains $A$ in a simple line. Weakening, negation and right disjunction either give certainty or have the wrong number of formulas. Right conjunction was covered above. For left implication giving $(A\supset E),A\to$, the premise $E,A\to$ already qualifies. The other use of an identity at left implication puts no atom on the left.
\item A split consuming a pure formula in the first form splits a guard into guards. With empty succedent the premise containing the pure operand would fail when all atoms are true. The same test excludes left implication with pure consequent and right negation of a pure formula. For right implication with pure antecedent, move this antecedent back to the guards. Its consequent cannot be certainly true.
\item At a cut on a pure formula $G$, in the first form the second premise must have $D$ on the right, since otherwise all its left formulas are true with all atoms true. If it contains $A$ on the left it qualifies. Otherwise use the first premise, since $G$ is not certainly true for an unfunded predicate. In the second form $D$ must be on the left in the first premise, since $\to G$ is impossible. The second premise would then have just guards and possibly $A$ on the left and empty succedent, also impossible.
\end{itemize}
In $(*)$ the only possible unfunded atom on the left is $A$. Indeed in the second form $D$ cannot be an atom, by the all-true test. Thus these charges are unambiguous even if a line qualifies in more than one way.

We need one last charge to $v$. If
\[
                          \Gamma\to A,G
\]
occurs with $\Gamma$ all guards and $G$ pure, use the first such line for $A$. It is a spare. It cannot be an immediate use of an atomic initial sequent, since the only possible rule giving the two right formulas would be weakening, leaving $A$ on the left. Nor can it be reserved. No reserved right rule gives $G$ as its principal formula, and the only possible changes to the guards by left rules are introducing an existential or splitting a pure disjunction. Both give an earlier such line. A right introduction of $G$ cannot quantify over a disjunction. At a cut consuming a pure formula the second premise has nonempty succedent by the all-true test. If this succedent has two formulas use that premise, and if it has one use the first premise. Thus this charge is inactive and separate from the two for a funded predicate. It identifies $A$ on the right and has no unfunded atom on the left.

\medskip
\noindent\emph{Separation from the representatives.} We check that a line just charged to a second term cannot be a representative. The premise $R\to Q$ we followed has no atom on either side as a whole formula. A rule other than cut using it cannot give any of our charges. Indeed the only way to get a separate atom on the left is by weakening, which gives it no route and puts it first, ahead of $R$. A weakening on the right leaves $Q$ first. A cut using the initial identity would repeat its other premise.

For a cut with $R\to Q$ first, $R$ comes first on the left of the conclusion. It is neither a guard nor an atom. It is true with all atoms true, so we cannot get the empty right side of $(*)$ either. A simple second premise carrying $A$ must be $Q,A\to A$ or $Q,A\to$. The latter is impossible with all atoms true. The former gives $R,A\to A$, covered by the exception since $R$ is nonatomic and not pure.

For a cut with $R\to Q$ second, the last formula on the right is $Q$. It is not pure. To give the first form of $(*)$ we would need $\Gamma,A\to R$ as first premise. If $R$ were certainly true, $Q$ would be certainly true too. Indeed a conjunction of full rows of different predicates cannot be certainly true for $P_i$, nor can a pure disjunct. So $R$ would have to be built from a row of $P_i$, giving $Q$ of type $i$. Thus the first premise already qualifies for $(*)$.

There remains the first charge to $v$. The simple premise carrying $A$ must be $A\to A,R$ or $A\to R$. The first gives $A\to A,Q$, again covered by the exception. In the second, $R$ must be a row with $A$ as an immediate operand, by the list of possible right formulas. A disjunction added on either side of a row in the second form has two nonatomic operands, and the conjunctions in the third form join full rows. The cut removes $R$ from the left, so we must already have put an atom in front of the original row. Hence $R$ has at least three atoms, and that last addition put $A$ in front. At that split we had $A\to Q'$ with $Q'$ of type $i$ and with a recorded pair giving the predicate $P_i$ and the index of a proper row. This is still the case if the pair we followed changed at a cut or conjunction, since we can follow the left formula back to the split. Thus $A$ already had a restricted route at a line which is not simple for $A$. This contradicts the choice of the first charge.

\medskip
\noindent\emph{The common succedent.} At a split write
\[
                 A,\Gamma\to\Delta,\qquad R,\Gamma\to\Delta
                 \qquad\text{over}\qquad A\lor R,\Gamma\to\Delta
\]
with $R$ a row of the same predicate, possibly a single atom, and suppose the first $A$ has a restricted route. If we have no charge for $v$, the first premise is simple for $A$, and if a spare it is covered by the exception. Indeed otherwise the first departure would have given either the first charge or $(*)$. Thus $\Gamma$ is empty. The only other possibilities are $A,A\to$, which fails with all atoms true, and $A,A\to A$, in which case we charged the split itself.

Call $\Delta$ \emph{short for $A$} if it is $A,D$ or is a single $C$ with $A\to C$ simple for $A$ and outside the spares. The conclusion just obtained is that $\Delta$ is short for $A$. Note that in the singleton case, if $C$ is existential, $A\to C$ is either the reserved introduction of the outer existential or a right existential applied to $A\to A$. These are the only possibilities for a line of this form outside the spares.

Suppose $\Delta$ is also short for $E=P_i(w,t)$, with $t\ne v$, and $E\to\Delta$ occurs with a strict route for $E$. By the list of simple lines $\Delta$ consists of just one formula. It can only be an existential, a conjunction of $A,E$ in either order or a disjunction of $A,E$ in either order. For a double existential both lines would have to be the same reserved line. For a single existential the strict route for $E$ requires its variable to be absent from the second term. Thus both instances would have the same second term. A conjunction fails in $A\to\Delta$ by making just the atoms with second term $t$ false. Hence
\[
                         \Delta=A\lor E\quad\text{or}\quad E\lor A .
\]
In particular there cannot be a further premise $S\to\Delta$ with $S$ a row omitting both second terms. Make just the atoms with those second terms false.

\medskip
\noindent\emph{Charging a row.} We count one more kind of spare. Charge for a row $R$ of positive index any spare with left side $\Gamma,R$ where $\Gamma$ consists of guards, subject to the following exclusions.
\begin{itemize}
\item Do not use an initial sequent, a line immediately using a stop or a representative.
\item Do not use a rule consuming a pure formula, a left existential binding in the second term of an atom, or a quantifier rule on a formula containing a disjunction.
\end{itemize}
We count such a line only for an unfunded predicate. It identifies its row, has no atom of an unfunded predicate on the left, and does not have an antecedent of guards alone. Thus it is separate from all charges for second terms. It is inactive.

Call a line $\Gamma,R\to\Delta$ \emph{locked by $A$} if $\Gamma$ consists of guards, $v$ is absent from the second terms of $R$, $\Delta$ is short for $A$, $A\to A$ occurs as an initial sequent and there is no charge of the last kind for $v$ from a line of the form $\Gamma'\to A',G$. Here $A'$ has predicate $P_i$ and second term $v$, $\Gamma'$ consists of guards and $G$ is pure. The case to keep in mind is the second premise of the split above, when the head has no charge for its second term.

\phantomsection\label{eq:busslocked}Suppose $R$ has positive index. Follow $R$ back one step as a side formula on a permitted route from a line locked by $A$. Unless the line is charged for $R$, the preceding line is still locked by $A$, with the following two possible exceptions. The inference can use a stop, or the preceding line can be one we followed to this inference in choosing representatives.

Here are the checks.
\begin{itemize}
\item An atomic initial sequent cannot be a premise. At a cut it would give a repetition, and at a rule with common contexts there would be no room to carry $R$. The unary rules cannot give a second occurrence of $R$ from an atomic initial sequent.
\item A reserved left rule cannot change a guard, and the reserved implication cannot have $R$ on the left. A reserved right conjunction or existential cannot have a two-formula succedent starting with $A$. With a singleton $C$ we have $A\to C$ outside the spares. The conjunction is impossible there, and for the outer existential we would have used the same reservation twice.
\item In passing back through a left existential on a guard we get a guard. No quantified guard has a disjunction inside. A right quantifier over a disjunction can act only on the second of two right formulas, by the list for a singleton. It leaves $A$ first.
\item \leavevmode\phantomsection\label{eq:busspurecut}For a rule consuming a pure formula, a split among the guards replaces one guard by another. Going back through right implication or negation, we add a guard. The right side still starts with $A$, or reduces to $A$ alone. The latter uses the fact that $A\to A$ occurs. At a cut on a pure formula $G$ take the second premise. Its left side consists of $G$, some guards and $R$. Its right side is nonempty by the all-true test. If we lose $A$ from the beginning of a two-formula succedent, the first premise has just guards on the left and $A,G$ on the right, giving the excluded charge for $v$. No other rule consuming a pure formula gives a guard or can leave $R$ in place.
\item If the line is a representative and we go back through the other premise, write $S\to Q$ for the premise followed in choosing the representative. We can suppose this is not a stop. Then $Q$ cannot be the single formula of a succedent short for $A$, and $S$ is not a guard. At a right conjunction the only possible short succedent is a conjunction of $A$ and $Q$, so the other premise has just $A$ on the right. A split would require $Q$ itself as short succedent, and a left implication cannot introduce a guard or $R$. At cut, $S\to Q$ cannot come first. Indeed $S$ would have to be $R$ alone and then in order to pass back through the other premise we would need $Q=R$. If it comes second, the succedent must be $A,Q$, so the first premise has $A,S$ on the right. This too is short for $A$.
\end{itemize}

\medskip
\pdfbookmark[3]{A local count}{buss-local}
\noindent\emph{A local count.}\phantomsection\label{eq:busslocal} Let $R$ have index $1\le j\le4$, with distinct second terms, and let $0\le k\le j$. Suppose $R$ has a strict route and there is no stop of this predicate at a positive index from $j-k$ through $j$. Then we have at least $k$ charges, and at least $k+1$ if the line is locked. We can restrict the count to the following.
\begin{itemize}
\item Use just one charge for each of the first $k+1$ second terms which have charges.
\item Use only charges for rows of index from $j-k$ through $j$ on or before the line under consideration.
\end{itemize}
At a split introducing $R$, even for $j=5$, we get the bound $k$ with just a restricted route for the head and a strict route for the tail. In this case we need exclude stops only through $j-1$.

Induct in proof order. An initial sequent is excluded by the hypothesis about stops. In going back through a side formula, the ordinary bound follows from the premise. For the higher bound, a charge for the row at this step adds one to the ordinary bound in the premise. Otherwise use the preceding checks. If a stop is used, it must be on $R$ itself. Indeed cut with an identity repeats a premise. At a split the identity leaves no common antecedent. At a right conjunction and at implication on the left the common antecedent can contain at most the formula of the identity.

Suppose we go back through a premise $R\to Q$ followed in choosing a representative. The right formula has a recorded pair. Going back further while the row stays on the left, at a right conjunction both premises were followed, and at a cut the row must come from the first premise, which was followed too. Otherwise the row stays on the left through right quantification or is shortened by removing the atom put in front at a split. We can therefore follow the given strict route back to the earlier splits which prepended atoms to the original row. The original index is below $j-k$, so there are at least $k+1$ such atoms. Each of the first $k+1$ has a charge for its second term. Otherwise the common right formula at its split would be short for the atom. This is impossible for a formula of type $i$ with a recorded pair.

It remains to consider the split itself. If the head has a charge for its second term, count it and for $k>0$ use the induction hypothesis for $k-1$ on the tail. The extra charge is distinct because the head's second term is absent from the tail. If the line was locked, the tail premise is still locked. If the head has no charge its premise has empty additional antecedent and the tail premise is locked by the head, so the higher bound there gives $k$. In this case the split itself could not already be locked when the head has a strict route. Its succedent would be short both for the locking atom and for the head, with neither second term in the tail.

For $k=0$ this argument needs no induction on the tail. For $j=k=1$ the tail is a single atom. If neither second term has a charge, both premises have empty additional antecedent and the common succedent must be the disjunction of the two atoms in one order or the other. Charge the split for the row itself. Indeed it is not reserved, neither premise is an initial sequent, neither could have been followed for a representative, and none of the other exclusions applies. If the split is locked the first term has a charge as above, so the tail premise is locked by an atom with a different second term. If the tail has no charge, the succedent is short for these two atoms. It is their disjunction, which does not follow from the head. Thus in this case both terms have charges. This proves the local count.

Apply the count at a split given by the tests. Length two gives one charge. If there is no stop of index 1, length three gives two charges. If the only stop index is 1, length five gives two, since indices 2 and 3 are absent. Finally if there are no stops, length five gives three, using $k=3$.

\subsection{When there are only two columns}\label{eq:bussrare}

Suppose $P_i$ is unfunded, has two columns, and both stop indices are reached ($c=s=r=2$). Suppose also that $b=0$, so each column comes from one atomic initial sequent with just one immediate use. We need two more spares. Call the charges for second terms and for rows the \emph{ordinary charges}. Suppose there is just one. By the length two test, if it is for a row it must be the split of two atoms with empty additional antecedent. In particular no step retaining a row as the last formula on the left after some guards is charged for that row.

The stop indices are 1 and 3. Indeed at the split for length three, if we follow the tail back to another split we need three columns. Thus we need a stop of index 1. Similarly lengths five and six require a stop of index 2 or 3 and a stop of index 3 or 4, respectively.

Let $A,E$ be the two atoms of the initial sequents for $P_i$. Write $v,t$ for their second terms. Suppose there is no charge for $v$, and suppose a single disjunction $C$ is short for $A$. Then every occurrence of $A$ on the left with a restricted route is in one of the lines
\[
                            A\to A,\qquad A\to C .
\]
Indeed $A\to C$ is outside the spares, so is obtained by right disjunction from $A\to A$. Since $b=0$ this is the only immediate use. No reserved rule can use $A\to C$ retaining $A$ on the left, by the shapes of the reserved rules. To use another atomic initial sequent in the same step would require $A\to A$ again. And the exception for a simple line is excluded by the premise $A\to C$ itself.

At the split for length two we must use both columns with restricted routes. The premise on $A$ cannot be $A\to A$, since $E\to A$ is impossible. Thus $E\to C$ occurs. This has two consequences.
\begin{enumerate}
\item $C$ cannot be $A\lor R$ or $R\lor A$ for a row $R$ omitting both $v$ and $t$. Make just the atoms with second term $t$ true.
\item If $C$ is $A\lor Q$ or $Q\lor A$ with $Q$ nonatomic, then $t$ has a charge. Otherwise $E\to C$ is simple for $E$, requiring $E$ as an operand of $C$.
\end{enumerate}

We use the split tests for lengths four and six. For either length $j+3$, $j=1,3$, we will find one of the two representatives of this predicate in the following way. The first atom has a restricted route. Go back on the restricted route for the tail. Since there is no stop of index $j+1$, we can expose the second atom too. This uses up the two columns. At least one has no charge for its second term. Use $A$ for the first such atom, interchanging $A,E$ and $v,t$ if necessary.

As soon as we expose $A$ the line with the remaining row is locked by $A$. Follow the restricted route further. As long as we are going back through a side formula, the line stays locked with the two possible exceptions on p.~\pageref{eq:busslocked}. If we still have to remove the second atom, the lock passes to the other premise of that split. After removing both atoms we can split no further since we would need a third column. The row remaining at this point omits both columns. Its identity cannot be locked, since it does not follow from $A$.

We cannot meet even an immediate use of a stop while going back through these locked lines. Such a stop must be on the remaining row $R$ itself, so $R$ has index $j$ and omits both columns. From $R\to R$, keeping $R$ on the left, we could keep $R$ on the right, weaken to $R,D$, consume $R$ by left negation or left implication with empty succedent, quantify $R$, or make it an operand of a conjunction or disjunction. Only the last two connectives could give a short succedent. A conjunction with $R$ does not follow from $A$, and a disjunction would have to be $A\lor R$ or $R\lor A$, excluded by consequence 1 of $E\to C$ above.

Thus we must meet the other exception, a step to which we followed a premise $R\to Q$ in choosing representatives. Here $R$ has index $k=j$ or $j+1$, omits $v$, and has distinct second terms. Also $Q$ is of type $i$, with recorded pair $(i,z)$ where $z\le k$. We have only the following possibilities for the step.
\[
\begin{array}{ll}
 R\to A\lor Q\ \text{or}\ R\to Q\lor A
      &\text{by right disjunction},\\[2pt]
 R\to\Delta
      &\text{by cut with }Q\to\Delta,\quad\Delta\text{ short for }A .
\end{array}                                                     \tag{**}
\]
Indeed $Q$ is neither an atom nor a possible single short formula. Quantifying it cannot give one either. For a right conjunction we would have to conjoin it with $A$, impossible since $R$ omits $v$. A left implication would leave an implication on the left. At cut the premise $R\to Q$ cannot come second by rule 2, and if it comes first, $R$ must be last on the left. This gives the cut displayed.

In either case we have reached the representative of $(i,z)$. Neither step requires us to continue. In particular the cut consumes no pure formula and we could not have been following $Q\to\Delta$ too, since its single right formula would have to be a proper row or have a recorded pair. The two representatives we found for $j=1,3$ are different, since their left indices are in $\{1,2\}$ and $\{3,4\}$, respectively. As $z\le k$, the first is for index 1 and the second for index 3.

If the first is a cut, use that cut. Otherwise write $C=A\lor Q_1$ or $Q_1\lor A$ for its single right formula. By consequence 2 of $E\to C$ above only $v$ has no charge, so we also use $A$ in finding the second representative. At the split exposing $A$ in the test for length six the only possible premise on $A$ is $A\to C$. Indeed the remaining row omits $v$, so cannot imply $A$. Now the singleton $C$ stays unchanged on the way back to the second representative. In the checks for preserving a lock, no right quantifier or conjunction can give this disjunction. At cut on a pure formula the whole succedent stays in the second premise, and at a cut with the other premise followed for a representative the succedent would have two formulas. The second representative must therefore be a cut. Otherwise $C$ would have the same nonatomic operand with two different recorded indices.

We have proved that there is a cut as in $(**)$ with $z=j$. When $j=3$ we have the further information that $\Delta$ is the single disjunction $C$, whose nonatomic operand records $(i,1)$.

\medskip
\noindent\emph{The other premise of the cut.} We will get the missing spare from $Q\to\Delta$ or from an earlier line. Any inactive spare outside the stops, representatives, funded charges and ordinary charges will do. We may also use one active spare for which we verify the provision about the profile tests. The last formula on the left will identify $P_i$.

Start with $B=Q$. As we go back, $B$ will be of type $i$ with recorded pair $(i,j)$ until we arrive at a row of index $j$. We have $B\to\Delta$ with $\Delta$ short for $A$. If $\Delta$ is a singleton it stays the same. If it has two formulas, only the last can change. In the latter case we will use the fact that $B$ is true in both of the following interpretations, with variables denoting themselves.
\begin{enumerate}
\item Make just the $P_i$-atoms with second term different from $v$ true.
\item Make just the $P_i$-atoms with second term $v$ false.
\end{enumerate}
This holds at the start by $R\to Q$, since $R$ omits $v$.

If $\Delta$ is a singleton consider $B\to\Delta$ itself. Otherwise consider the first line of either of the forms
\[
                         \Gamma,B\to A,D,\qquad
                         \Gamma,B\to G ,
\]
where $\Gamma$ consists of guards and $G$ is pure. This choice is possible since $\Delta$ starts with $A$. In this case $B\to G$ is impossible by interpretation 1 and $\Gamma,B\to A$ is impossible by interpretation 2.

Suppose $B$ still has a recorded pair. We claim that unless we have our spare, the line just chosen introduces $B$ by an active left quantifier rule, with no other formula on the left. Here are the details.
\begin{itemize}
\item It is a spare. No reserved left rule introduces a guard or a formula with a recorded pair. At the reserved implication $B$ would have to pass the test making all atoms false. A reserved right conjunction or right existential allows no atom on the right and cannot give $G$ alone there. It cannot give a single formula short for $A$, by the same argument as for locked lines. An immediate use of an atomic initial sequent could not leave $B$ last on the left. In particular $B$ has no atomic operand and is no quantification of an atom. Weakening on the left puts the new formula first.
\item It is neither a stop nor an ordinary charge. Indeed $B$ is neither a guard nor a row, and there is no atom of an unfunded predicate on the left. Nor is the line a representative of $P_i$, since we have found both and each has a row on the left.
\item Suppose it is a representative of another predicate. Write $S\to T$ for the premise we followed. We cannot have $S$ on the left of the chosen line, since it is no guard, and to equal $B$ it would have to come from $P_i$. Also $T$ is neither pure nor a possible single formula short for $A$. Indeed if it is an initial row in which $A$ is an operand then again the predicate is $P_i$. Thus $S\to T$ must be the second premise of a cut giving $\Gamma,B\to A,T$. But then $\Gamma,B\to A,S$ occurs earlier.
\item A step counted for a funded predicate cannot introduce $B$ on the left. Its constituents contain no pure formula and each has a disjunction. Introducing a left existential on a guard or splitting a guard gives an earlier line of the required form. Going back through a right implication with pure antecedent moves a guard to the left, again giving an earlier line. Right negation of a pure formula would require giving $A$ alone from guards and $B$. Neither rule gives a pure formula on the right. Nor can the single short formula be a negation or implication. In the implication case $A\to D$ with $D$ an implication could neither be reserved nor use an atomic initial sequent.
\item At a cut consuming a pure formula $G'$ the second premise has nonempty succedent by the all-true test. If we started with a singleton, the first premise would give $G'$ from $B$ or from nothing, impossible with just $P_i$ true. In the other case, if $B$ is in the first premise, this premise ends in $G'$ or in $A,G'$, contradicting our choice of the first such line. If $B$ is in the second premise we can use that premise unless the first gives $A,G'$ from guards alone. This would give a charge for $v$.
\end{itemize}
Thus we can use the line unless it is active. An active rule on a guard is impossible. An active rule on the right cannot give a single short formula or a pure formula. With two formulas on the right it would give an earlier line still starting with $A$ on the right. A quantifier rule on $B$ puts it first on the left, so $\Gamma$ must be empty. This proves the claim. In the case of two formulas we still have two, since $B\to G$ is impossible.

Replace $B$ by its instance in the premise and repeat. Since $B$ had record $(i,j)$, its instance either keeps that record or is a row of index $j$. When using interpretations 1 and 2, truth is preserved in going to a universal instance. For an existential take a witness and first give the eigenvariable its value. Now let the eigenvariable denote itself. It does not occur in $v$, since $A$ was on the right. A second term different from $v$ therefore stays different from $v$. Indeed if the term uses the eigenvariable its new value contains that variable, and otherwise the value is unchanged. Both interpretations preserve truth since there are only positive connectives and quantifiers.

Unless we have found our spare we must reach a row $W$ of index $j$. We have removed a string of quantifiers from $Q$, using an active rule each time. If there were only universals, $R\to Q$ would imply the validity of $R\to B$ for every successive instance $B$, in particular for the last universal $\forall x\,U$. Each second term $w$ of $R$ must occur as a second term of $U$ unchanged by the substitution for $x$. To see this, make just atoms with second term $w$ true and take $x=f(w,w)$, too large to occur in $w$. Thus we need at least $k+1$ unchanged places in $U$. Since $j\le k$ there are at most that many places in all. This contradicts activity of the last rule.

We can therefore choose a left existential rule in the string. Before showing that it gives the required spare, we need one observation when $j=3$. In this case $W\to C$ occurs before the cut, with $C$ the disjunction found above. Unless it gives the spare, this line must be reserved. Indeed it is inactive and is neither an identity nor an immediate use of an atomic identity. An ordinary charge for this row could only be the split of two atoms. No rule counted for a funded predicate gives the line. The only possibility would be a cut on a pure formula, excluded by the singleton argument above.

Nor is the line a representative. In a step giving just one formula on each side from a premise followed for a representative, one of the two formulas of that premise remains. Here $W$ is a row of $P_i$, and $C$ cannot be the right formula of a premise we followed. It is a disjunction but not a row, since its nonatomic operand has a recorded pair. Thus we could only have a representative of $P_i$. The representative for index 1 has fewer than four atoms on the left and the one for index 3 is the later cut.

The only possible reservation is the split of $W$. Its second terms are distinct and both premises have routes for the operands. Since there is no stop of index 2, the first two atoms of $W$ use both columns. Thus its last two second terms are outside the columns.

\medskip
\noindent\emph{The exceptional existential.} Set aside the left existential rule just chosen and let $e$ be its eigenvariable. Its body consists of a row of length $j+1$ with possibly more quantifiers. For the tests of other predicates the extra disjunction clause never applies inside this formula, so this step preserves all those tests. Consider the tests for $P_i$ after protecting the names. We need check the step only if the name of $e$ is protected.

First, every test whose required profile includes the name of $e$ is preserved. In the conclusion the existential is alone on the left and $e$ is absent, so no disjunction inside the existential has this profile. All the atoms inside it are false. Thus the conclusion passes the test.

For $j=1$ the step also preserves all tests for lengths greater than two, by shape. Use the tests for lengths six and four. In each, the first two positions use both columns since there is no stop of index 4 or 2, respectively. The two pairs of positions have no nonblank mark in common. So both columns are blank. Thus $e$ can only be $a_2$ or $a_3$, since the positions of $a_4$ and $a_1$ are among these first two positions. The length two test therefore includes the name of $e$, as required.

For $j=3$ we can use every test including the name of $e$. This includes the length six test. In particular $e$ is a column. Indeed, for $e=a_4$ use the first place of the length six test, for $e=a_1$ the second place of the length four test, and for $e=a_2$ or $a_3$ use the length two test. As before, in each case the first two places must use columns.

Now the length two test is preserved even if the profile does not include the name of $e$. Neither of the last two second terms in the eigenvariable instance can be $e$, since it would stay $e$ in $W$, where both are outside the columns. Thus neither mark in this pair changes at the substitution. Indeed substituting the variable $e$ for $x$ in $f(x,w)$ cannot give a mark 0. The length two clause tests just this pair, so the usual eigenvariable argument applies.

Consequently the first two positions of the length six test and both positions of the length two test each use both columns. These pairs have no nonblank mark in common, contrary to the protected mark on the column $e$. Thus in this case the name of $e$ cannot be protected. This verifies the provision about profile tests.\phantomsection\label{eq:bussrareend}

We now have all the estimates used on p.~\pageref{eq:bussarithmetic}. Thus a proof with at most $n+159$ distinct sequents has all seven predicates funded and just 14 spares. By the argument on pp.~\pageref{eq:bussequality}--\pageref{eq:bussassignment} the seven equations have a common solution.

\end{proof}

\subsection{The lower bound for trees}\label{eq:busstree}

\begin{proof}[Proof of the second assertion of Lemma~\ref{buss:counts}]
Now suppose we have a proof with at most $n+173$ occurrences of sequents. Can we use the same argument? A tree can have more than $n+159$ distinct sequents. But each time we use a sequent we also count every sequent in the proof of it.

Take a shortest proof. Whenever a sequent occurs more than once, use the same proof of it at each occurrence. Indeed each of these proofs must be shortest, and the shortest lengths strictly decrease on going from a sequent to a premise. Thus we can make the choices in order of increasing length. As before, call a distinct sequent a line. Make the $n+61$ reservations of Section~\ref{eq:bussreserve} and let $S$ be the number of spares. Let $q$ be the number of funded predicates.

We claim that the tree has at least
\[
                   n+61+S+2(42+q)
\]
occurrences of sequents. Here the $42$ comes from the $6\cdot7$ atoms, even when several of them use the same initial sequent.

For a line $L$ let $a(L)$ count the different atoms on the left with routes. Now delete the atomic initial sequents from the tree, leaving these counts unchanged. At each remaining occurrence of a line $L$ take the difference
\[
                  \sum_{M\text{ remaining premise of }L}a(M)-a(L),
\]
counting premises with multiplicity. These differences add to zero, since the end sequent has empty antecedent and every other remaining occurrence is counted once each way.

For each remaining line $L$, every atom counted by $a(L)$ has a route in some premise of the original proof. Thus only the immediate uses of the deleted sequents can give negative differences, and even there the difference is at least $-1$. Indeed if we deleted both premises they were the same atomic initial sequent.

None of the 35 reserved splits lost a premise. Each was chosen at the first failure of its own test. At such a split neither operand can occur on the left in the common context. Otherwise that premise would give the conclusion, since its side formulas with routes still have routes. So each of the five splits per predicate contributes at least 1 to the displayed difference for its first atom. The split of a pair contributes at least 1 more for the second atom. For each funded predicate the left existential on p.~\pageref{eq:bussfunded} gives another loss, since the instance in the premise contains the eigenvariable.

Since the differences sum to zero, these contributions of at least $42+q$ require at least $42+q$ immediate uses, each with a separate occurrence of an atomic initial sequent. These are in addition to the $n+61$ reservations and $S$ spares. This proves the claim.

It follows that
\[
                              S+2q\le28.
\]
A funded predicate uses four of these 28 places, two in $2q$ and two spares. We show that each unfunded predicate needs at least four and equality cannot hold for all seven predicates if any is unfunded.

For each unfunded predicate let $y_0$ count the ordinary spares, i.e., the charges to second terms and rows used in the local count on p.~\pageref{eq:busslocal}. Omit the additional charge in the two-column case. Count $2s$ more spares, a stop for each stop index and one immediate use of it, even if active. We still follow the paths of Section~\ref{eq:bussprep} to apply the local count. This time we count the immediate uses of stops in place of the representatives.

Why can we count these uses? A stop $R\to R$ cannot be used at a reserved split, since the other premise would give $R$ from an atom whose second term does not occur in $R$. No other reserved shape admits this premise. As for atomic initial sequents, no inference can use two different initial sequents. A stop and its immediate use are excluded from charges to rows. Neither can be charged to a second term. This would require an atom last on the left or first on the right. Weakening puts an atom at the wrong end, and a cut with the identity repeats its other premise.

Such a use cannot introduce the charged left existential over an atom or cut on a pure formula. To consume a pure formula $G$ at a split it would need $G\to R$. Make just the atoms with second terms occurring in $R$ false. Then $G$ is true since each pure existential can avoid finitely many second terms. At implication on the left we would need $G,R\to$, impossible with all atoms true.

We show that $y_0+2s\ge4$, with equality possible only when the sole stop index is 2. For $s\ge2$ we have $y_0\ge1$ by the last pair. With one stop of index 2 the last three positions give $y_0\ge2$. If the only stop has index 3 or 4 the last four positions give $y_0\ge3$. Indeed we can use the local count with $k=3$ at the split of length four, since neither 1 nor 2 is a stop index.

For the remaining cases we start one position earlier than on p.~\pageref{eq:busslocal}. At the split of the full row we get
\[
 y_0\ge k\qquad\text{if }1\le k\le5\text{ and no stop index is at least }5-k.
\]
We can use just one charge for each of the first $k+1$ second terms having charges and charges for rows of index at least $5-k$. This gives five spares if there is no stop, three if the only stop has index 1, and two if the only stop has index 2. We will need this last count too.

In the split test require the values of the second terms in positions 1, 3, 4, 5 and 6, occupied by $a_4,p,a_1,a_2,a_3$ respectively, to have the form $f(d,w)$, in addition to distinctness of all six. As before give the free names distinct values $p_j$ with $j\ge2$. We get a strict route for the first atom. The second needs only a restricted route, and the remaining four have the usual strict route requirement. Indeed, for a row on the left all of whose second terms except the first have values of the indicated form, add one requirement to the test on restricted routes. Follow the row through permitted side occurrences to an identity or a split, requiring a restricted route for the head and a strict route for the tail in the latter case. At a split the values in the tail give just this strict route. Passing the row through a side occurrence preserves the requirement.

We make just one addition to the check on locked lines. Suppose there is no charge for the second term of the first atom $A$. The tail premise is locked by $A$. If its succedent consists of one formula $C$ beginning with an existential, keep the extra information that $A$ has a strict route in $A\to C$. This holds at the first split. In passing back through a side formula while keeping the lock we cannot acquire a new single existential. Indeed, in the checks on pp.~\pageref{eq:busslocked}--\pageref{eq:busspurecut} we keep a two-formula succedent starting with $A$, keep the same singleton, or reduce to $A$ alone. In particular, at a cut on a pure formula $G$, loss of the initial $A$ on the right would give an earlier line $\Gamma\to A,G$ with $\Gamma$ all guards, hence a charge for its second term.

If we now reach the split exposing the second atom $D$ while keeping the lock, the second term of $D$ must have a charge. Otherwise the common succedent is short for both atoms. With two formulas on the right the first would have to be both atoms. A double existential would need the same reserved line for both atoms. For a single existential use the strict route for $A$. The bound variable cannot occur in the second term, so both instances would have the same second term. The only other possibilities are the conjunction or disjunction of the two atoms in either order. These fail in the remaining premise when we make just the atoms with those two second terms false.

This proves the estimate by the same induction. If the second term of the first atom has a charge, take it and apply the ordinary bound with $k-1$ to the row of length five. Otherwise use the bound one higher there, with the extra information just checked. After the next split the remaining tail has a strict route, so both bounds are available as before. In particular, if we reach a premise followed in choosing a representative, its stop index is below $5-k$, so the atoms put in front already have the required charges.

\medskip
\noindent\emph{Two triples.} Since $28=7\cdot4$, all the counts must be exact. Each unfunded predicate contributes an initial sequent on a row of three atoms, called a triple, one immediate use of it and two ordinary spares. These, together with the two charges for each funded predicate, exhaust the spares. Suppose some predicate is unfunded. Among the unfunded predicates we can choose one for which at least two of $a_1,a_2,a_3$ are untouched by the counted immediate uses of triples. Indeed, each of these uses can name at most one variable at an active quantifier, and the names are private.

Repeat the tests for the full row and the final triple of this predicate, requiring the profile on just those two names. In both tests the names must occur as second terms in their prescribed positions and nowhere else. The reserved lines, atomic initial sequents and their uses, the two funded charges and the stops are inactive. The counted immediate uses of triples preserve the profile by choice.

Why does an active ordinary spare still pass the test? For another predicate the certainty condition suffices. The extra clause for an existential over an atom cannot make a certainly false formula true, since no atom is certainly false.

For the predicate under test the step must carry an atom $A$ on the left from a premise simple for $A$. If that premise has the atom on the right too, its restricted route suffices for a strict one. Otherwise the premise cannot be one of the exceptions with $A$ on both sides. Nor can it be reserved. A reserved step giving $D,A\to$ would introduce a $D$ true with all atoms true. For $A\to C$ the only possible reserved right rule gives a double existential over an atom, whereas the premise must contain a disjunction.

So the premise immediately uses $A\to A$. This initial sequent is permitted. A cut would repeat the other premise. At a split we would lose $A$ on the left, and at implication on the left a pure consequent $G$ would require $G,A\to$, impossible with all atoms true. Introducing an existential over the atom on the right would leave no disjunction. Thus we have a strict route. The active step preserves this route. The atom is false, so the line cannot fail the test.

Now the full row gives two ordinary spares using only charges to its first three terms and to rows of index at least 3. Neither protected name occurs in those three positions. The triple also gives two, using only charges to its three terms and to rows of index at most 2. Two of its three terms are the protected names. Hence at most one charge to a term is needed in common. Indeed we can fix a single charge for each second term whenever it has one, since in the induction only the charges to rows have to occur before the current line. No charge to a row can be common. This gives at least three ordinary spares, a contradiction.

Thus all seven predicates are funded and $S\le28-2\cdot7=14$. By the argument on pp.~\pageref{eq:bussequality}--\pageref{eq:bussassignment} the seven equations have a common solution.
\end{proof}

\subsection{Counting distinct sequents for sentences}\label{eq:bussouter}

\begin{proof}[Proof of the remaining assertion of Theorem~\ref{buss:shortening}]
In the proof with 20 distinct sequents for one row in Section~\ref{eq:bussconstruction}, $P(v(a_4),a_4)\to B$ serves both at the final split and at the left introduction of $C$. We lose this saving if we replace $a_4$ at the split by a constant. The left existential needs an eigenvariable.

Write $a_{ij}$ for $a_j$ of row $i$. Replace the 21 variables $a_{ij}$ with $j\le3$ by different new constants. Bind the seven $a_{i4}$ by universal quantifiers in front of the implication, in the order of the rows, using new bound variables $x_i$. Call the resulting sentence $F^*$.

In the proofs counting distinct sequents in Section~\ref{eq:bussconstruction} none of the 21 variables is used as an eigenvariable. Thus we can make all 21 replacements throughout these proofs. Introduce the seven universals on the right, starting with $x_7$ and using $a_{i4}$ for $x_i$. This gives at most $n+166$ distinct sequents if all seven equations have a common solution and at most $n+167$ if just the last six do.

It remains to show that a proof of $\to F^*$ with at most $n+166$ distinct sequents gives a common solution of all seven equations. Then we can take $n=k-166\ge42$ and argue as in Section~\ref{eq:bussconstruction}. Keep one justification per sequent as before. We cannot assume the proof ends with the seven right universal rules, or that seven such rules use different eigenvariables.

\medskip
\noindent\emph{Finding seven different names.} In an implication of the shape of $F$ call the second argument of the first atom of row $i$ \emph{position $i$}. In $F$ this is $a_{i4}$. Our aim is to find seven free variables that can play the roles of the $a_{i4}$. Make one list per position for the whole proof. Inspect every quantifier rule whose conclusion has no atom on the left. If the quantifier binds the whole term in position $i$ of such an implication, put the eigenvariable or, if it is a variable, the instantiating term on list $i$.

We claim that we can choose seven different variables, one from each list. To see this, give each variable a value which is a number or a blank. Constants and compound terms have blank value. Make all atoms false and evaluate quantifiers in the usual way. Give an implication of the indicated shape one additional way of being false. Require both of the following.
\begin{itemize}
\item The seven positions have seven different numerical values, giving all names bound by the inner prefix blank value.
\item Each free variable which is the whole term in one of these positions is on the corresponding list.
\end{itemize}
The end sequent fails, since we can give the seven outer variables different numbers. An inference with an atom on the left passes the test. At any other quantifier inference substitution commutes with the test. Indeed whenever we substitute a free variable in one of the seven positions it is on the corresponding list. With any other term we get a blank, so the additional clause cannot apply.

The left implication rule is still valid, since an implication has only acquired a new way of being false. Thus the first failure must be a right implication rule using the additional clause. At the principal implication the only possible bound variables in the seven positions are those of the inner prefix. They would have blank value. Thus we have seven different free variables as required.

Rename the free variables injectively, giving the chosen ones the names $a_{i4}$ and avoiding the other 21 names. Replace the 21 new constants by the corresponding $a_{ij}$ and any further constants by distinct fresh variables. This preserves every step and keeps the sequents distinct. None of the 21 names is an eigenvariable. The end formula is now $F$ with the seven $a_{i4}$ universally quantified, and $a_{i4}$ is on list $i$.

\medskip
\noindent\emph{Seven more charges.} Keep the reservations, representatives and $y$ spares of Sections~\ref{eq:bussreserve}--\ref{eq:bussrare} as before. In the tests using values give the seven outer variables the values used there for the $a_{i4}$. We check the profiles below.

Each rule putting $a_{i4}$ on list $i$ is active and hence a spare. We can use it to charge names. Indeed the representatives and the two charges for a funded predicate are inactive. An active ordinary charge has an atom on the left. The exceptional existential in Section~\ref{eq:bussrare} acts on a row, possibly under quantifiers, with no implication. We next set aside seven right universal rules. We do not yet know whether they use the seven variables we chose from the lists.

Call a universal \emph{special for $i$} if its body consists of zero or more universals followed by an implication of the shape of $F$, and it binds the whole term in position $i$ but no other occurrence making the rule active. For each $i$ set aside one right universal rule on such a formula binding $x_i$, with no atom on the left. To find it make all atoms false and let quantifiers preserve truth except for universals special for $i$ binding $x_i$, which we make false. This test is unchanged by substitutions from outside, since the shape and the occurrences bound by the universal do not change. The first failure gives the desired rule. It too is available for charging names.

Count these seven lines separately. Charge each remaining available active rule as before with one change. For a right rule special for $i$ charge $a_{i4}$ whatever its eigenvariable. Thus if $a_{i4}$ is protected, the rule set aside for $i$ is the only available right rule special for $i$. It must use $a_{i4}$. Indeed some rule puts this variable on list $i$, no rule special for another row can do this, and any other rule doing it would charge $a_{i4}$.

\medskip
\noindent\emph{The profiles.} Test each row using just the protected names among its four private names and 0, as before. In addition to the old marks give a second term bound as a whole by a universal special for $i$ the mark of $a_{i4}$, blank if unprotected. All other second terms which are bound names are blank. Thus the required profiles at the end are unchanged.

For a universal special for $i$ only the test of length six for row $i$ can be affected. At a right rule outside the $y$ charges the eigenvariable is $a_{i4}$ if this name is protected. If it is unprotected, the eigenvariable is blank in this test since none of the 21 other names can be used.

At a left rule on this universal give the bound variable the value of the instantiating term. If the instance of the row passes the test, so does the row with the bound variable. Its first mark is the one required and the values are unchanged. Since the row occurs positively in the antecedent, truth of the instance of the antecedent implies truth of the antecedent. Thus truth of the universal implies truth of the instance of its body.

All other quantifier steps outside the $y$ charges preserve marks as before. For the $y$ charges the certainty argument is unchanged. The exceptional existential binds in a row of length at most four, possibly under quantifiers, with no special universal. Thus Section~\ref{eq:bussrare} still applies.

Adding seven lines to the count on p.~\pageref{eq:buss159} gives $n+166$, so we have equality. All seven predicates are funded and there are no stops. The six columns per predicate cost 84 lines, leaving just 21 spares.

\medskip
\noindent\emph{Removing the seven quantifiers.} For each predicate we have three spares, a left introduction of a pure existential, a step consuming a pure formula on the left and the right universal rule set aside. No spare remains for charging names, so all seven $a_{i4}$ are protected. A cut must be on a pure formula since cutting with an atomic initial sequent would repeat a premise.

Work backwards from the end. Each $\to\forall x_i\,D$ must come from the right universal rule set aside for $i$. As on p.~\pageref{eq:bussequality}, no contraction is available. Exchange or a weakening from an atomic initial sequent would require two formulas on one side. A cut on a pure $G$ would need $\to G$ or $G\to$ as a premise, impossible with all atoms false or all true, respectively.

The eigenvariable is $a_{i4}$. Seven steps back we therefore have exactly $\to F$. The list up to this line has at most $n+159$ distinct sequents, so Lemma~\ref{buss:counts} gives the solution.
\end{proof}

\thispagestyle{appendixpages}\pagestyle{plain}
\section*{Use of AI-assisted tools}

I used Codex to assist with exploring and developing proofs, searching the literature, writing and checking Lean code, and preparing the manuscript.

\end{document}